\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[left=1in,right=1in,top=1in,bottom=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs,array,longtable}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}

\makeatletter
\newcommand{\RateEquationAlias}[2]{%
  \@ifundefined{r@#2}{}{%
    \protected@write\@auxout{}{%
      \string\newlabel{#1}{\csname r@#2\endcsname}}}}
\makeatother

\hypersetup{
 pdftitle={Prescribed spreading delays for almost-periodic lattice Fisher-KPP equations},
 pdfauthor={Yuanyang Hu},
 pdfsubject={Spectral solutions, prescribed delays and compactly supported initial data}
}
\setlist{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cstar}{c_*}
\newcommand{\Estar}{E_*}

\newcommand{\norm}[1]{\left\|#1\right\|}

\DeclareMathOperator{\arcosh}{arcosh}
\title{Prescribed spreading delays for almost-periodic\\
lattice Fisher--KPP equations}
\author{Yuanyang Hu\\
\small School of Mathematics and Statistics, Henan University\\
\small Kaifeng 475004, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We study how spatial variation and the reaction near zero determine
spreading delays in lattice Fisher--KPP equations. For every irrational
frequency and every positive sublinear function, we construct continuous
coefficients arbitrarily close to a positive constant whose delays exceed
every multiple of that function at all sufficiently large times.
For each fixed nonzero finitely supported initial sequence, the estimates
hold uniformly on a compact phase set of Hausdorff dimension one.
Analytic coefficients at suitable Liouville frequencies give the
corresponding estimates along common subsequences.
Bounded corrections to the spatial spectral sums and their first energy
derivatives yield the Bramson logarithmic displacement. We characterise
the admissible initial sequences by an exponentially weighted first
moment, whose finiteness is equivalent to an eventual upper position
bound at one phase and one level. Separate constructions establish the
independent roles of the two spectral bounds.
For the logistic equation, we obtain matching estimates on each fixed
diffusive interval and identify the Gaussian coefficient between the
diffusive and linear scales. The logarithmic displacement extends to
reactions whose difference from linearization satisfies a logarithmic
bound with exponent greater than two. A homogeneous model with exponent
between zero and two exhibits an algebraic lower bound on the delay.
\end{abstract}



\clearpage
\setcounter{tocdepth}{1}
\hypersetup{bookmarksdepth=2}
\tableofcontents
\medskip

\section{Introduction}\label{sec:intro}

\subsection{The equation and the spreading question}

Which properties of an almost-periodic coefficient determine how far
a spreading solution lies behind a line moving at its asymptotic speed?
For a nonzero finitely supported initial sequence, this question asks
both how large the delay can be and which hypotheses determine its
logarithmic term. We study these questions for a lattice Fisher--KPP
equation with a positive reaction coefficient. Spatial variation can
produce delays exceeding every multiple of a prescribed sublinear
function. We formulate the relevant conditions using positive
solutions of the linearised equation. Uniform bounds on the centred
spectral sums introduced below and on their first energy derivatives
yield a fixed logarithmic displacement. Under the same bounds, we
obtain pointwise estimates ahead of the front and determine the exact
Gaussian coefficient between the diffusive and linear scales.
The proofs also identify how these conclusions depend on the initial
sequence and the reaction near zero.

For a sequence $v:\Z\to\R$, define
$(\Delta v)(n)=v(n+1)+v(n-1)-2v(n)$ for $n\in\Z$.
Consider
\begin{equation}\label{eq:main}
 \begin{cases}
 \partial_tu(t,n)=\Delta u(t,n)+a(n)u(t,n)(1-u(t,n)),
                 &\text{for }t>0,\ n\in\Z,\\
 u(0,n)=u_0(n),   &\text{for }n\in\Z.
 \end{cases}
\end{equation}
Here $a:\Z\to\R$ is bounded, $\inf_\Z a>0$, and
$u_0:\Z\to[0,1]$ is nonzero.
For $b\in\ell^\infty(\Z)$ and $k\in\Z$, define
$(\mathsf S^kb)(n)=b(n+k)$ for $n\in\Z$.
We call $a$ Bohr almost periodic if the set
$\{\mathsf S^ka:k\in\Z\}$ has compact closure in
$\ell^\infty(\Z)$, equipped with
$\|b\|_\infty=\sup_{n\in\Z}|b(n)|$.
Its hull is
\begin{equation}\label{eq:bohr-hull-definition}
 \mathscr H_a=
 \overline{\{\mathsf S^ka:k\in\Z\}}^{\,\ell^\infty(\Z)}.
\end{equation}
The diffusion coefficient and the lattice spacing in \eqref{eq:main}
are both one.

Let $\T=\R/\Z$, fix $\alpha\in\R\setminus\Q$, and let
$V\in C(\T;\R)$ be positive. Our constructions have the form
\begin{equation}\label{eq:intro-phase-potential}
 a_\theta(n)=V(\theta+n\alpha)
 \quad\text{for }n\in\Z,\ \theta\in\T.
\end{equation}
The map
$\theta\mapsto a_\theta$ is continuous in $\ell^\infty(\Z)$.
Density of $\{k\alpha:k\in\Z\}$ in $\T$ therefore shows that its image
is the hull of the sequence $n\mapsto V(n\alpha)$. We write $u(t,n;\theta)$ for the solution with
coefficient $a_\theta$ and a fixed initial sequence. When the phase
is fixed, we suppress it from the notation.
Throughout the paper, $\N=\{1,2,\ldots\}$, and integration on $\T$
uses Lebesgue measure of total mass one.

We first consider the following condition on the initial sequence:
\begin{equation}\label{eq:data}
 0\leq u_0(n)\leq1\ \text{for }n\in\Z,\qquad
 u_0\not\equiv0,\qquad
 u_0(n)=0\ \text{for }n\geq J
\end{equation}
for some $J\in\Z$. It includes every nonzero finitely supported
sequence with values in $[0,1]$. For $t\geq0$ and $\eta\in(0,1)$,
define
\begin{equation}\label{eq:level}
 X_\eta(t)=\sup\{n\in\Z:u(t,n)\geq\eta\}.
\end{equation}
We use $\sup\varnothing=-\infty$. Under \eqref{eq:data},
Lemma~\ref{lem:level-finite}, proved below, shows that this supremum
is a finite maximum for all sufficiently large times. In particular,
$u(t,X_\eta(t))\geq\eta$ at those times.
For $\delta\in(0,1/2)$, put $I_\delta=[\delta,1-\delta]$.
Every compact subset of $(0,1)$ is contained in $I_\delta$ for some
$\delta\in(0,1/2)$.
For $n\in\Z$ and $\eta\in(0,1)$, we also define the first arrival time
\begin{equation}\label{eq:arrival}
 \tau_\eta(n)=\inf\{t\geq0:u(t,n)\geq\eta\}.
\end{equation}
If $u_0(n)<\eta$, continuity and Lemma~\ref{lem:local-invasion} give
$0<\tau_\eta(n)<\infty$ and
$u(\tau_\eta(n),n)=\eta$.
Limits in the lattice variables are taken through integers, with
positive integers understood when the variable tends to $+\infty$.

The classical reaction--diffusion equation was introduced by
Fisher~\cite{Fisher} and by Kolmogorov, Petrovsky and
Piskunov~\cite{KPP}. Aronson and Weinberger~\cite{AronsonWeinberger}
proved spreading from localised populations in continuous space.
Weinberger~\cite{Weinberger} developed the corresponding theory for
order-preserving discrete-time models, and Liang and
Zhao~\cite{LiangZhao} established an abstract spreading and
travelling-wave theory for monotone semiflows.

For the homogeneous continuous equation, Bramson~\cite{Bramson}
identified the logarithmic displacement from the minimal-speed
linear position. Hamel, Nolen, Roquejoffre and
Ryzhik~\cite{HNRR} gave a proof by parabolic estimates and comparison,
and established the corresponding delay in periodic
continuous media~\cite{HNRRperiodic}.
Graham~\cite{Graham} proved a logarithmic correction for a class of
nonlocal Fisher--KPP equations. Its nearest-neighbour specialization
covers the lattice diffusion in \eqref{eq:main} with Heaviside
initial data. For the homogeneous lattice equation, Besse, Faye,
Roquejoffre and Zhang~\cite{BFRZ} treated the full class
\eqref{eq:data}.
For $a(n)\equiv a_0>0$, define $\lambda_0>0$ and $c_0$ by
\begin{equation}\label{eq:hom-parameters}
 c_0=2\sinh\lambda_0,\qquad
 a_0=2\lambda_0\sinh\lambda_0-2\cosh\lambda_0+2.
\end{equation}
The second identity determines exactly one $\lambda_0>0$, because
its right-hand side increases from zero to infinity and has derivative
$2\lambda_0\cosh\lambda_0>0$. The result of Besse, Faye,
Roquejoffre and Zhang gives
\begin{equation}\label{eq:hom-bramson}
 X_\eta(t)=c_0t-\frac{3}{2\lambda_0}\log t+O(1)
 \quad\text{as }t\to\infty,\ \text{for }\eta\in(0,1),
\end{equation}
and Theorem~2 of~\cite{BFRZ} approximates the solution on the
nonnegative integers by minimal fronts with bounded additional shifts.
For the homogeneous continuous equation, Alfaro, Giletti and
Xiao~\cite{AGX} gave PDE proofs of logarithmic delay and advance estimates
under upper and lower bounds on the initial tail.

Lee and Torcaso~\cite{LeeTorcasoAnnouncement,LeeTorcaso} derived
logarithmic propagation rates for lattice Fisher--KPP equations in
random media. Berestycki and Nadin~\cite{BerestyckiNadin2012}
obtained spreading bounds for one-dimensional heterogeneous continuous
equations in terms of generalised principal eigenvalues. Liang and
Zhou~\cite{LiangZhou} developed the corresponding lattice theory.
In the almost-periodic setting of \eqref{eq:main}, they proved that
the lower and upper spreading bounds coincide and that the speeds
in the two directions agree. Their exponential supersolutions
and logarithmic lower estimate, combined with the almost-periodic
Hamiltonian, give the associated Legendre-transform rate; see
\cite[Section~4.2, Lemma~4.5 and Section~5]{LiangZhou}.
Zhou and Zhou~\cite{ZhouZhou2026} studied propagation and directional
speed comparison for almost-periodic lattice coefficients with
spatially varying diffusion rates.

The spectral formulation uses the operator on $\ell^2(\Z)$ defined by
\begin{equation}\label{eq:linear-op}
 (\mathcal L_a v)(n)=\Delta v(n)+a(n)v(n)
       \quad\text{for }n\in\Z,\qquad
 \lambda_1(a)=\max\spec_{\ell^2(\Z)}(\mathcal L_a).
\end{equation}
For the phase family, write $\mathcal L_\theta=\mathcal L_{a_\theta}$.

For $m\in\Z$, let $\delta_m$ be the sequence equal to one at $m$
and zero elsewhere. On the complex space $\ell^2(\Z)$, we use
\[
 \langle v,w\rangle=\sum_{n\in\Z}\overline{v(n)}w(n)
 \quad\text{for }v,w\in\ell^2(\Z).
\]
The inner product is linear in the second variable.

For $a=a_\theta$ in \eqref{eq:intro-phase-potential} and
$E>\lambda_1(a)$, let $\phi_E$ be the positive solution of
$\mathcal L_a\phi_E=E\phi_E$, normalised by $\phi_E(0)=1$, that
decays at $+\infty$. We write $\phi_E(n;\theta)$ when the phase
is displayed. Define
\begin{equation}\label{eq:mu}
 \mu_a(E)=\lim_{n\to\infty}\frac{-\log\phi_E(n)}n,
 \qquad
 S_E(n)=-\log\phi_E(n)
 \quad\text{for }n\in\Z,\ E>\lambda_1(a).
\end{equation}
When the phase is displayed, we write
$S_E(n;\theta)=-\log\phi_E(n;\theta)$.
Section~\ref{sec:spectral} constructs $\phi_E$ and proves that the
limit in \eqref{eq:mu} exists and is positive. It also proves that
$\lambda_1(a_\theta)$ and $\mu_{a_\theta}(E)$ are independent of
$\theta$; we denote them by $\lambda_1(V)$ and $\mu_V(E)$, respectively.
Their associated speed is
\begin{equation}\label{eq:speed}
 c_*(V)=\inf_{E>\lambda_1(V)}\frac{E}{\mu_V(E)}.
\end{equation}
For fixed $V$, write $c_*=c_*(V)$. We suppress the dependence
on the fixed frequency $\alpha$ in
$\lambda_1(V)$, $\mu_V(E)$, and $c_*(V)$.

Berestycki and Hamel~\cite{BH} developed a general framework for
transition waves using uniform limits toward prescribed states away
from moving transition regions.
Nadin and Rossi~\cite{NadinRossi} used positive spectral solutions to
construct generalised transition fronts for one-dimensional
almost-periodic continuous equations. They also showed that adding
a sufficiently large constant to the reaction coefficient ensures
the strict endpoint inequality used in their construction.
Liang, Wang, Zhou and Zhou~\cite{LWWZ} developed the corresponding
front construction for \eqref{eq:main}. Their exponent $L(E)$ equals
$\mu_V(E)$. Under the inequality
$c_*<\lim_{E\downarrow\lambda_1(V)}E/\mu_V(E)$, they obtained a
critical generalised transition front and almost-periodic fronts
for a range of larger speeds. Their Proposition~4.4 gives invasion from a single site at
every speed below $c_*$, uniformly in the phase.
Liang, Xu and Zhou~\cite[Theorems~1.1--1.3]{LXZ}
characterised the dependence of spreading speeds on exponentially
decaying initial data for almost-periodic equations on the real line.
They also proved a locally uniform limit for the rescaled logarithm
of the solution under their regularity assumptions on the initial
tail; see \cite[Theorem~3.3 and Corollary~3.1]{LXZ}.
Liang, Xu, Zhou and Zhou~\cite{LXZZ}
studied the upper endpoint for mean front speeds and the transition
widths of solutions with slowly decaying initial tails.

Suppose the infimum in \eqref{eq:speed} is attained at
$E_*>\lambda_1(V)$, and put $\mu_*=\mu_V(E_*)$.
Fix a nonzero finitely supported $u_0:\Z\to[0,1]$ and
$\eta\in(0,1)$. Does this minimisation property imply the location formula
\begin{equation}\label{eq:question-logarithmic-law}
 X_\eta(t)=c_*t-\frac{3}{2\mu_*}\log t+O(1)
 \quad\text{as }t\to\infty
\end{equation}
for the solution with initial value $u_0$? For $n\in\Z$, $\theta\in\T$,
and $E>\lambda_1(V)$, the quantity relevant to this question is
\begin{equation}\label{eq:phase-def}
 \chi_E(n;\theta)=S_E(n;\theta)-\mu_V(E)n.
\end{equation}
For each fixed $E>\lambda_1(V)$, the relation
$\chi_E(n;\theta)=o(|n|)$ as $n\to\pm\infty$ holds uniformly for
$\theta\in\T$; its proof is given in Lemma~\ref{lem:mean}. Fr\k{a}czek and Lema\'nczyk~\cite[Section~2]{FraczekLemanczyk}
constructed continuous functions of integral zero whose signed sums
over an irrational rotation diverge at a prescribed phase.
Dymek~\cite[Conclusion~4.1]{Dymek} obtained sets of such phases
of Hausdorff dimension one for every irrational rotation.
We choose the scales in the construction of
\cite[Section~2]{FraczekLemanczyk} according to the prescribed
sublinear function. The resulting estimates on the signed sums give the stated delays
once the coefficient is constructed from a prescribed positive
spectral solution, as explained in Section~\ref{sec:prescribe}.

Given $\Omega:[1,\infty)\to(0,\infty)$ with $\Omega(t)/t\to0$,
we first choose a nondecreasing positive sublinear function that
eventually dominates $\Omega$. The coefficient is then chosen so that
$\chi_{E_*}(N;0)/\Omega(N)\to\infty$ through all positive integer
lengths in the continuous construction and along a sequence of
lengths in the analytic construction. For finitely supported data,
a continuous coefficient can be chosen to give the corresponding
delay in both directions of invasion. Each directional spreading
speed remains equal to $c_*$.

If both $\chi_{E_*}$ and $\partial_E\chi_E|_{E=E_*}$ are bounded
uniformly in the site and phase,
Theorem~\ref{thm:bounded-corrections-logarithmic} gives
\eqref{eq:question-logarithmic-law} for every nonzero finitely
supported initial sequence and for the larger class specified in
that theorem. It also gives the corresponding first arrival expansion. In particular,
Corollary~\ref{cor:bounded-corrections-two-directions} determines
both ends of the invaded interval for finitely supported initial
sequences. Corollary~\ref{cor:diophantine-logarithmic-position}
gives sufficient regularity and arithmetic assumptions for these
bounded corrections.
Under these coefficient assumptions,
Theorem~\ref{prop:bounded-corrections-moment-characterisation}
characterises the initial sequences for which an eventual upper position
bound holds at one phase and one fixed level.
Theorem~\ref{prop:uniform-initial-family-moments} identifies the two
moment conditions that give estimates uniform over a family of initial
sequences. Proposition~\ref{prop:coefficient-independent-corrections}
constructs coefficients for which either one of the two spectral
corrections is bounded while the other grows beyond a prescribed
sublinear scale. The corresponding nonlinear estimates appear in
Corollary~\ref{cor:coefficient-compact-phase-delays}.

If
$u_0(n)\leq C_1\phi_{E_*}(n;0)$ for all $n\in\Z$, with
$C_1>0$, then
Lemma~\ref{lem:spectral-super} gives
\begin{equation}\label{eq:intro-upper}
 u(t,n)\leq
 \min\{1,C_1\exp(E_*t-S_{E_*}(n;0))\}
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}
At a finite level site, \eqref{eq:intro-upper} gives
$\mu_*(X_\eta(t)-c_*t)+\chi_{E_*}(X_\eta(t);0)
\leq\log(C_1/\eta)$.
Thus a lower bound on $\chi_{E_*}(X_\eta(t);0)$ gives an upper bound
on $X_\eta(t)-c_*t$.
We first prescribe the differences
$S_{E_*}(n+1;0)-S_{E_*}(n;0)$, then choose the constant part of $V$
so that $E_*\mu_V'(E_*)=\mu_V(E_*)$. The strict concavity of $\mu_V$ makes
this energy the unique minimiser. This identifies the delay
relative to the actual spreading speed of the constructed equation.

\subsection{Prescribed sublinear delays}

We prescribe the scale before choosing the coefficient. The continuous
construction allows every irrational frequency; in the analytic
construction, the frequency is chosen with the coefficient.

For $r>0$, let $\mathcal A_r$ be the space of one-periodic functions that
are holomorphic on $|\operatorname{Im}z|<r$, continuous and bounded on
$|\operatorname{Im}z|\leq r$, and real on $\R$. Its norm is
$\norm{F}_r=\sup_{|\operatorname{Im}z|\leq r}|F(z)|$.
Here $\operatorname{Re}z$ and $\operatorname{Im}z$ denote the real and
imaginary parts of $z$.

An irrational number $\alpha$ is Liouville if, for every integer
$M\geq1$, there are $p\in\Z$ and an integer $q\geq2$ such that
$0<|\alpha-p/q|<q^{-M}$.

\begin{theorem}\label{prop:any-rate}
Let $a_0>0$, $\varepsilon_0>0$, and
$\Omega:[1,\infty)\to(0,\infty)$ satisfy $\Omega(t)/t\to0$ as $t\to\infty$.
Let $\lambda_0$ be determined by \eqref{eq:hom-parameters}.
The following choices are possible. In each construction, the
coefficient and frequency are fixed before the initial sequence and level.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{thm:continuous}
For every prescribed $\alpha\in\R\setminus\Q$, there is a
nonconstant $V\in C(\T;\R)$ such that
\begin{equation}\label{eq:close-real}
 \min_{\T}V>0,\qquad \norm{V-a_0}_{C(\T)}<\varepsilon_0.
\end{equation}
For $a(n)=V(n\alpha)$, the function $E\mapsto E/\mu_a(E)$ on
$(\lambda_1(V),\infty)$ has a unique minimiser $\Estar>\max_{\T}V$,
and
\begin{equation}\label{eq:calibrated}
 \mu_a(\Estar)=\lambda_0,\qquad
 \Estar\mu_a'(\Estar)=\lambda_0,\qquad
 \cstar=\Estar/\lambda_0,
\end{equation}
with this value of $\lambda_0$.

For this fixed $V$, let $u$ solve \eqref{eq:main} with
$a(n)=V(n\alpha)$ and any initial datum satisfying \eqref{eq:data}. Given
$\delta\in(0,1/2)$, $c\in(0,\cstar)$, and $R\geq0$, there exists
$T=T(V,\alpha,u_0,\delta,c,R)\geq1$ such that
\begin{equation}\label{eq:alltime-level-interval}
 X_\eta(t)\in\Z\cap
 \big[\lfloor ct\rfloor,
       \lceil\cstar t-R\log(t+2)\rceil-1\big]
 \quad\text{for }t\geq T,\ \eta\in I_\delta.
\end{equation}
For $c\in(0,\cstar)$ and $R\geq0$, the solution also satisfies
\begin{equation}\label{eq:alltime-regions}
 \lim_{t\to\infty}\inf_{\substack{n\in\Z\\0\leq n\leq ct}}u(t,n)=1,
 \quad
 \lim_{t\to\infty}\sup_{\substack{n\in\Z\\n\geq\cstar t-R\log(t+2)}}u(t,n)=0.
\end{equation}
In particular, for every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:continuous-full-limit}
 \lim_{t\to\infty}\sup_{\eta\in I_\delta}
       \left|\frac{X_\eta(t)}t-\cstar\right|=0,\quad
 \lim_{t\to\infty}\sup_{\eta\in I_\delta}
       \frac{X_\eta(t)-\cstar t}{\log(t+2)}=-\infty.
\end{equation}

The prescribed-scale estimates are
\begin{equation}\label{eq:any-rate-full-limit}
 \frac{X_\eta(t)-\cstar t}{\Omega(t)}\to-\infty
 \text{ as }t\to\infty,
\end{equation}
uniformly for $\eta$ in compact subintervals of $(0,1)$.

For every $R\geq0$,
\begin{equation}\label{eq:any-rate-full-tail}
 \sup_{n\geq\cstar t-R\Omega(t)}u(t,n)\to0
 \text{ as }t\to\infty.
\end{equation}

\item\label{thm:analytic}
For every $r>0$, there exist a Liouville irrational number $\alpha$
and a nonconstant $V\in\mathcal A_r$ such that
$\min_\T V>0$ and $\norm{V-a_0}_r<\varepsilon_0$.
For $a(n)=V(n\alpha)$, the quotient $E/\mu_V(E)$ on
$(\lambda_1(V),\infty)$ has a unique minimiser $E_*>\max_\T V$
satisfying \eqref{eq:calibrated}.

For this fixed pair $(\alpha,V)$, let $u$ solve \eqref{eq:main}
with $a(n)=V(n\alpha)$ and any datum satisfying \eqref{eq:data}.
For every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:analytic-first-order}
 \lim_{t\to\infty}\sup_{\eta\in I_\delta}
       \left|\frac{X_\eta(t)}t-\cstar\right|=0,
\end{equation}
and
\begin{equation}\label{eq:liminf}
 \liminf_{t\to\infty}\sup_{\eta\in I_\delta}
       \frac{X_\eta(t)-\cstar t}{\log(t+2)}=-\infty.
\end{equation}
More explicitly, given $\delta\in(0,1/2)$, $c\in(0,\cstar)$,
$R\geq0$, and $T_0\geq1$, there is a real time $t\geq T_0$ for which
\begin{equation}\label{eq:analytic-level-interval}
 X_\eta(t)\in\Z\cap
 \big[\lfloor ct\rfloor,
       \lceil\cstar t-R\log(t+2)\rceil-1\big]
 \quad\text{for }\eta\in I_\delta.
\end{equation}
These delay statements concern the coefficient $V(n\alpha)$ at phase zero.

\end{enumerate}
For either choice, the solution with any datum satisfying
\eqref{eq:data} obeys, for every $\eta\in(0,1)$,
\begin{equation}\label{eq:any-rate}
 \liminf_{t\to\infty}
       \frac{X_\eta(t)-\cstar t}{\Omega(t)}=-\infty.
\end{equation}

\end{theorem}

\begin{remark}\label{cor:arbitrary-sublinear-scale}
Every positive sublinear $\Omega$ has an eventually dominating
nondecreasing function $\widetilde\Omega:[1,\infty)\to[1,\infty)$
with $\widetilde\Omega(t)/t\to0$ as $t\to\infty$, by
Lemma~\ref{lem:sublinear-majorant}. Choosing the coefficient for
$\widetilde\Omega$ gives the assertions for $\Omega$ in
Theorem~\ref{prop:any-rate}.
The same reduction applies to
Theorem~\ref{thm:bilateral-full-time-delay},
Corollary~\ref{cor:bilateral-analytic-delay}, and
Proposition~\ref{prop:large-phase-delay}, with all construction choices
made before the initial sequence and level.
\end{remark}

\begin{corollary}\label{cor:delay-consequences}
Choose $\alpha,V$ as in Theorem~\ref{prop:any-rate}, and let $u$
solve \eqref{eq:main} with $a(n)=V(n\alpha)$ and a datum satisfying
\eqref{eq:data}.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{cor:arrival-main}
For every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:arrival-first-order-uniform}
 \lim_{n\to\infty}\sup_{\eta\in I_\delta}
       \left|\frac{\tau_\eta(n)}n-\frac1{\cstar}\right|=0,
\end{equation}
and
\begin{equation}\label{eq:arrival-delay}
 \limsup_{n\to\infty}\inf_{\eta\in I_\delta}
       \frac{\tau_\eta(n)-n/\cstar}{\log(n+2)}=+\infty.
\end{equation}
If $V$ is chosen as in Theorem~\ref{thm:continuous}, then,
for every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:continuous-arrival-limit}
 \lim_{n\to\infty}\inf_{\eta\in I_\delta}
       \frac{\tau_\eta(n)-n/\cstar}{\log(n+2)}=+\infty.
\end{equation}
All limits in $n$ are through positive integers.

\item\label{cor:profile-main}
Let $W:\R\times\T\to[0,1]$ be any function satisfying
\begin{equation}\label{eq:W-rear}
 \lim_{\xi\to-\infty}\sup_{\theta\in\T}
       |W(\xi,\theta)-1|=0.
\end{equation}
For every $\kappa\in\R$ and every bounded function
$\zeta:[1,\infty)\to\R$,
\begin{equation}\label{eq:no-profile}
 \limsup_{t\to\infty}\sup_{\substack{n\in\Z\\n\geq0}}
 \big|u(t,n)-W(n-\cstar t+\kappa\log t+\zeta(t),n\alpha)\big|=1.
\end{equation}
If $V$ is chosen as in Theorem~\ref{thm:continuous}, then,
for the same $\kappa$ and $\zeta$,
\begin{equation}\label{eq:continuous-profile-error}
 \lim_{t\to\infty}\sup_{\substack{n\in\Z\\n\geq0}}
 \big|u(t,n)-W(n-\cstar t+\kappa\log t+\zeta(t),n\alpha)\big|=1.
\end{equation}

\end{enumerate}
\end{corollary}

To apply the front existence results of Liang, Wang, Zhou and
Zhou~\cite{LWWZ} to the constructed coefficients, we first specify
the notion of a front.

Fix $\theta\in\T$. Let $w:\R\times\Z\to(0,1)$ be an entire
solution of the differential equation in \eqref{eq:main} with
$a=a_\theta$. This means that $w(\cdot,n)\in C^1(\R)$ for each
$n\in\Z$ and, for $t\in\R$ and $n\in\Z$,
\[
 \partial_t w(t,n)=\Delta w(t,n)
       +a_\theta(n)w(t,n)(1-w(t,n)).
\]
Following \cite{BH,LWWZ}, we call $w$ a generalised transition front
if there is a function $N:\R\to\Z$ such that
\begin{equation}\label{eq:intro-front-definition}
 \lim_{R\to\infty}\sup_{\substack{t\in\R,\ n\in\Z\\n\leq N(t)-R}}|w(t,n)-1|=0,
 \qquad
 \lim_{R\to\infty}\sup_{\substack{t\in\R,\ n\in\Z\\n\geq N(t)+R}}w(t,n)=0.
\end{equation}
The front $w$ has average speed $c\in\R$ if
$(N(s+h)-N(s))/h\to c$ as $h\to\infty$, uniformly in $s\in\R$.
For the almost-periodic fronts in the next corollary, the construction
uses an energy $E>\lambda_1(V)$ and a continuous profile
$F_E:\R\times\T\to(0,1)$. The front value at $(t,n)$ is
$F_E(t-S_E(n;\theta)/E,\theta+n\alpha)$, as recalled in
\eqref{eq:front-spectral-representation}. The one-site increments
of $S_E(n;\theta)/E$ depend continuously on the phase.

\begin{corollary}\label{cor:fronts-coexist}
Choose $\alpha$ and $V$ as in Theorem~\ref{thm:continuous} or
Theorem~\ref{thm:analytic}. Then
\begin{equation}\label{eq:coexist-range}
 c_*<\overline c:=\lim_{E\downarrow\lambda_1(V)}E/\mu_V(E).
\end{equation}
For each phase $\theta\in\T$, the differential equation in
\eqref{eq:main} with $a(n)=V(\theta+n\alpha)$ has a time-increasing generalised transition
front of average speed $c_*$ and a time-increasing almost-periodic front
for each $c\in(c_*,\overline c)$. Every generalised transition front with an average speed has
speed at least $c_*$.
The function $V$ in Theorem~\ref{thm:analytic} can additionally be chosen
so that
\begin{equation}\label{eq:coexist-zero-edge}
 \lim_{E\downarrow\lambda_1(V)}\mu_V(E)=0,
 \qquad \overline c=\infty.
\end{equation}
For each of these choices of $\alpha$ and $V$, the delay estimates
of the theorem used to choose them hold for $a(n)=V(n\alpha)$.
\end{corollary}

\subsection{Initial sequences and both directions of propagation}

The first-order conclusions below combine the single-site invasion
estimate of \cite[Proposition~4.4]{LWWZ} with spectral comparison.

Fix $E>\lambda_1(V)$ and $\theta\in\T$. For a bounded nonnegative
sequence $u_0:\Z\to\R$, define
\begin{equation}\label{eq:spectral-moment-general}
 M_E(u_0;\theta)=\sum_{m\in\Z}
               e^{S_E(m;\theta)}u_0(m).
\end{equation}
We also set
\begin{equation}\label{eq:spectral-bound-general}
 B_E(u_0;\theta)=\sup_{m\in\Z}
               e^{S_E(m;\theta)}u_0(m).
\end{equation}
Whenever $M_E(u_0;\theta)<\infty$, the inequality
$B_E(u_0;\theta)\leq M_E(u_0;\theta)$ follows from nonnegativity.
The nonnegative series in \eqref{eq:spectral-moment-general} takes
values in $[0,\infty]$. For data satisfying \eqref{eq:data},
$u_0(n)=0$ for $n\geq J$, so only finitely many terms with $n\geq0$
are nonzero. The estimate \eqref{eq:uniform-tail}, proved below,
gives exponential decay of $e^{S_E(n;\theta)}$ as $n\to-\infty$.
Hence $M_E(u_0;\theta)<\infty$. This condition also allows a nonzero
right tail. For example, it holds if, for some $C_1>0$ and $\varepsilon>0$,
\[
 u_0(n)\leq C_1e^{-S_E(n;\theta)}(1+n)^{-1-\varepsilon}
 \text{ for } n\geq0.
\]
On the negative half-line, boundedness of $u_0$ and
\eqref{eq:uniform-tail} imply summability of the terms in
\eqref{eq:spectral-moment-general}.

Let $E_*$ be an interior minimising energy, and assume
$B_{E_*}(u_0;\theta)<\infty$. By definition,
$u_0(n)\leq B_{E_*}(u_0;\theta)e^{-S_{E_*}(n;\theta)}$ for $n\in\Z$.
Together with $S_{E_*}(n;\theta)=\mu_V(E_*)n+o(n)$ as
$n\to\infty$, this yields
$\sup_{n\geq0}e^{(\mu_V(E_*)-\kappa)n}u_0(n)<\infty$
for every $\kappa\in(0,\mu_V(E_*))$.
This is the condition \eqref{eq:all-potentials-critical-tail}
with critical exponent $\mu_V(E_*)$. Thus the first-order
conclusions in part~\textup{(i)} below follow from
Theorem~\ref{thm:all-potentials-critical-tails}.

\begin{theorem}\label{thm:weighted-critical-data}
Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$, let $\alpha\notin\Q$,
and suppose that
$E_*\in(\lambda_1(V),\infty)$ minimises $E/\mu_V(E)$.
Fix $\theta\in\T$, and let $u_0:\Z\to[0,1]$ be nonzero with
$B_{E_*}(u_0;\theta)<\infty$. Let $u$ solve \eqref{eq:main} with
coefficient $a_\theta$ and initial value $u_0$.
Then the following statements hold.
\begin{enumerate}[label=(\roman*)]
\item For each $\delta\in(0,1/2)$, the level sites are finite integers
at all sufficiently large times, uniformly for $\eta\in I_\delta$, and
\begin{align}
 \lim_{t\to\infty}\sup_{\eta\in I_\delta}
       \left|\frac{X_\eta(t)}t-c_*\right|&=0,
       \label{eq:weighted-first-order}\\
 \lim_{t\to\infty}\inf_{0\leq n\leq ct}u(t,n)&=1
       \quad\text{for }0<c<c_*,
       \label{eq:weighted-invasion}\\
 \lim_{n\to\infty}\sup_{\eta\in I_\delta}
       \left|\frac{\tau_\eta(n)}n-\frac1{c_*}\right|&=0.
       \label{eq:weighted-arrival-first-order}
\end{align}
\item If, in addition, $M_{E_*}(u_0;\theta)<\infty$, then for each
$\delta\in(0,1/2)$ there are $C_1>0$ and $T_1\geq1$, depending on
$V,\alpha,E_*,\theta,u_0,\delta$, such that
\begin{equation}\label{eq:weighted-critical-half-log}
 S_{E_*}(X_\eta(t);\theta)
       \leq E_*t-\tfrac12\log(1+t)+C_1
 \text{ for } t\geq T_1,\ \eta\in I_\delta.
\end{equation}

\item If $\theta=0$ and $V$ is chosen as in
Theorem~\ref{thm:continuous}, the conclusions
\eqref{eq:alltime-level-interval}--\eqref{eq:continuous-full-limit}
hold for every nonzero $u_0:\Z\to[0,1]$ with
$B_{E_*}(u_0;0)<\infty$. If $\theta=0$ and
$V$ is chosen as in Theorem~\ref{thm:analytic}, the conclusions
\eqref{eq:analytic-first-order}--\eqref{eq:analytic-level-interval}
hold under the same condition.
\end{enumerate}
\end{theorem}

To describe propagation in both directions, we assume that, for some
integers $L\leq R$,
\begin{equation}\label{eq:compact-data}
 0\leq u_0\leq1,\qquad u_0\not\equiv0,\qquad
 \supp u_0\subset\{L,L+1,\ldots,R\}.
\end{equation}
For $t\geq0$, $n\in\Z$, $\theta\in\T$ and $\eta\in(0,1)$, define
\begin{equation}\label{eq:compact-level-definitions}
 \begin{gathered}
 \mathcal E_\eta(t;\theta)=\{n\in\Z:u(t,n;\theta)\geq\eta\},\quad
 X_\eta^+(t;\theta)=\sup\mathcal E_\eta(t;\theta),\quad
 X_\eta^-(t;\theta)=\inf\mathcal E_\eta(t;\theta),\\
 \tau_\eta(n;\theta)=\inf\{t\geq0:u(t,n;\theta)\geq\eta\}.
 \end{gathered}
\end{equation}
We write $X_\eta(t;\theta)=X_\eta^+(t;\theta)$ when only the right extreme is used. We set $\sup\varnothing=-\infty$ and $\inf\varnothing=\infty$.
For nonempty compact subsets $A,B$ of $\R$, write
\[
 d_{\mathrm H}(A,B)=
 \max\left\{\sup_{x\in A}\inf_{y\in B}|x-y|,
             \sup_{y\in B}\inf_{x\in A}|x-y|\right\}.
\]
The equality of the two directional spreading speeds for symmetric
constant diffusion and almost-periodic linearisation was established
by Liang and Zhou~\cite{LiangZhou}. The following statement records
the resulting geometry for a fixed finitely supported initial sequence,
together with estimates that are uniform in the phase and the level.

\begin{theorem}\label{thm:compact-support}
Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$, let
$\alpha\notin\Q$, and let $u_0$ satisfy \eqref{eq:compact-data}.
For each $\theta\in\T$, let $u(t,n;\theta)$ solve
\eqref{eq:main} with coefficient $a_\theta$ and initial value $u_0$.
Define $c_*$ by \eqref{eq:speed}. The following statements hold.
\begin{enumerate}[label=(\roman*)]
\item For every $\theta\in\T$, $t>0$ and $\eta\in(0,1)$,
the set $\mathcal E_\eta(t;\theta)$ is finite.
For each $\delta\in(0,1/2)$, there is $T>0$ such that
$\mathcal E_\eta(t;\theta)$ is nonempty whenever
$t\geq T$, $\theta\in\T$ and $\eta\in I_\delta$.
For every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:compact-shape}
 \lim_{t\to\infty}\sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 d_{\mathrm H}\big(t^{-1}\mathcal E_\eta(t;\theta),[-c_*,c_*]\big)=0
\end{equation}
and
\begin{equation}\label{eq:compact-edges-count}
 \begin{split}
 \lim_{t\to\infty}\sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \max\left\{
 \left|\frac{X_\eta^+(t;\theta)}t-c_*\right|,
 \left|\frac{X_\eta^-(t;\theta)}t+c_*\right|\right\}&=0,\\
 \lim_{t\to\infty}\sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \left|\frac{\#\mathcal E_\eta(t;\theta)}t-2c_*\right|&=0.
 \end{split}
\end{equation}
\item For every $\delta\in(0,1/2)$, the first arrival times satisfy
\begin{equation}\label{eq:compact-arrival}
 \lim_{N\to\infty}\sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \max_{s\in\{-1,1\}}
 \left|\frac{\tau_\eta(sN;\theta)}N-\frac1{c_*}\right|=0.
\end{equation}
\item For every real $q\geq0$, the sums below are finite and
\begin{equation}\label{eq:compact-moments}
 \lim_{t\to\infty}\sup_{\theta\in\T}
 \left|t^{-q-1}\sum_{n\in\Z}|n|^q u(t,n;\theta)
            -\frac{2c_*^{q+1}}{q+1}\right|=0,
\end{equation}
where the weight is one when $q=0$. For every $p\in[1,\infty)$,
\begin{equation}\label{eq:compact-Lp}
 \lim_{t\to\infty}\sup_{\theta\in\T}
 \int_\R
 \left|u(t,\lfloor tx\rfloor;\theta)
                  -\mathbf1_{[-c_*,c_*]}(x)\right|^p\dd x=0.
\end{equation}
\end{enumerate}
\end{theorem}

For $E>\lambda_1(V)$, write $\phi_E^+=\phi_E$ for the normalised
positive solution that decays at $+\infty$. Define
\begin{equation}\label{eq:reflected-potential}
 V^{\rm r}(\vartheta)=V(-\vartheta),\qquad
 (\mathcal Rv)(n)=v(-n),
 \quad\text{for }\vartheta\in\T,\ n\in\Z.
\end{equation}
Let $\phi_{E,V^{\rm r}}^+$ denote the positive solution for the
reflected potential. For $n\in\Z$ and $\theta\in\T$, set
\begin{equation}\label{eq:left-mode-definition}
 \phi_E^-(n;\theta)
   =\phi_{E,V^{\rm r}}^+(-n;-\theta),\qquad
 S_E^\pm(n;\theta)=-\log\phi_E^\pm(n;\theta).
\end{equation}
Both $\phi_E^+$ and $\phi_E^-$ are normalised to one at the origin.

The next construction makes the two outward delays large
simultaneously. Its initial-data condition is satisfied in particular
by every nonzero finitely supported sequence with values in $[0,1]$.

For $E>\lambda_1(V)$ and a sequence $u_0:\Z\to[0,1]$, define
\begin{equation}\label{eq:two-sided-spectral-bounds}
 B_E^\pm(u_0;\theta)=
 \sup_{n\in\Z}\frac{u_0(n)}{\phi_E^\pm(n;\theta)}
 \text{ for }\theta\in\T.
\end{equation}
Thus $B_E^+$ is the quantity in \eqref{eq:spectral-bound-general}.
Both quantities are finite for finitely supported data. Define also
\begin{equation}\label{eq:total-population-definition}
 \mathcal M(t;\theta)=\sum_{n\in\Z}u(t,n;\theta)
 \text{ for }t\geq0.
\end{equation}
The sum is a nonnegative series; its finiteness under the assumptions
below follows from the proof. For a nonempty finite set $A\subset\Z$,
write $\operatorname{diam}A=\max A-\min A$. We use the superlevel sets,
extreme sites, and arrival times in
\eqref{eq:compact-level-definitions}, and put
$\mathcal O_\alpha=\{k\alpha\bmod1:k\in\Z\}$.

For $g\in L^1(\T)$, write
\begin{equation}\label{eq:torus-fourier-coefficients}
 \widehat g(\ell)=\int_0^1g(\theta)e^{-2\pi i\ell\theta}\dd\theta
 \text{ for }\ell\in\Z.
\end{equation}

\begin{theorem}\label{thm:bilateral-full-time-delay}
Let $a_0>0$, $\varepsilon_0>0$, and an irrational frequency $\alpha$
be prescribed. Let $\Omega:[1,\infty)\to(0,\infty)$ satisfy
$\Omega(t)/t\to0$ as $t\to\infty$. There is a nonconstant
$V\in C(\T;\R)$ such that
\begin{equation}\label{eq:bilateral-coefficient-properties}
 \min_\T V>0,\qquad
 \norm{V-a_0}_\infty
 \leq\sum_{\ell\in\Z}|\widehat{V-a_0}(\ell)|<\varepsilon_0,
\end{equation}
and $E/\mu_V(E)$ has a unique minimiser $E_*>\max_\T V$.
For this fixed $V$ and the prescribed $\alpha$, consider each fixed
$\theta\in\mathcal O_\alpha$ and each nonzero $u_0:\Z\to[0,1]$ with
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$.
For each such pair $(\theta,u_0)$, let $u(t,n;\theta)$ solve
\eqref{eq:main} with coefficient $a_\theta$ and initial value $u_0$.
The following statements hold for these solutions.
\begin{enumerate}[label=(\roman*)]
\item For every $R\geq0$ and each fixed
$\theta\in\mathcal O_\alpha$,
\begin{equation}\label{eq:bilateral-full-exterior}
 \lim_{t\to\infty}
 \sup_{\substack{n\in\Z\\|n|\geq c_*t-R\Omega(t)}}u(t,n;\theta)=0.
\end{equation}
For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$, the sets
$\mathcal E_\eta(t;\theta)$ are finite and nonempty for all
sufficiently large $t$, uniformly for $\eta\in I_\delta$.
\item For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$,
\begin{equation}\label{eq:bilateral-full-edges}
 \begin{gathered}
 \lim_{t\to\infty}\inf_{\eta\in I_\delta}
 \frac{\min\{c_*t-X_\eta^+(t;\theta),\,
                   c_*t+X_\eta^-(t;\theta)\}}{\Omega(t)}=\infty,
 \end{gathered}
\end{equation}
and
\begin{equation}\label{eq:bilateral-full-size}
 \begin{split}
 \lim_{t\to\infty}\inf_{\eta\in I_\delta}
 \frac{2c_*t-\operatorname{diam}\mathcal E_\eta(t;\theta)}{\Omega(t)}
 &=\infty,\\
 \lim_{t\to\infty}\inf_{\eta\in I_\delta}
 \frac{2c_*t-\#\mathcal E_\eta(t;\theta)}{\Omega(t)}
 &=\infty.
 \end{split}
\end{equation}
\item For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$, the first arrival times satisfy
\begin{equation}\label{eq:bilateral-full-arrivals}
 \lim_{N\to\infty}\inf_{\eta\in I_\delta}
 \min_{s\in\{-1,1\}}
 \frac{\tau_\eta(sN;\theta)-N/c_*}{\Omega(N)}=\infty.
\end{equation}
\item For each fixed $\theta\in\mathcal O_\alpha$, the total
population $\mathcal M(t;\theta)$ is finite
for every $t\geq0$ and satisfies
\begin{equation}\label{eq:bilateral-total-population}
 \begin{gathered}
 \lim_{t\to\infty}\frac{2c_*t-\mathcal M(t;\theta)}{\Omega(t)}=\infty,
 \qquad
 \lim_{t\to\infty}\frac{\mathcal M(t;\theta)}t=2c_*.
 \end{gathered}
\end{equation}
For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$, the two extreme sites satisfy
$X_\eta^+(t;\theta)/t\to c_*$ and
$X_\eta^-(t;\theta)/t\to-c_*$ as $t\to\infty$,
uniformly for $\eta\in I_\delta$.
\end{enumerate}
In particular, all conclusions apply to every datum satisfying
\eqref{eq:compact-data}; for those data, the remaining limits in
Theorem~\ref{thm:compact-support} also hold.
\end{theorem}

The analytic construction uses an even Fourier series and gives the
same two-direction estimates at a common sequence of times.

\begin{corollary}\label{cor:bilateral-analytic-delay}
Let $a_0>0$, $r>0$, and $\varepsilon_0>0$ be prescribed. Let
$\Omega:[1,\infty)\to(0,\infty)$ satisfy
$\Omega(t)/t\to0$ as $t\to\infty$. There exist a Liouville irrational
number $\alpha$ and a nonconstant $V\in\mathcal A_r$ with
$\min_\T V>0$ and $\norm{V-a_0}_r<\varepsilon_0$ for which the
following statements hold. The function $E/\mu_V(E)$ has a unique
minimiser $E_*>\max_\T V$. There are positive integers $N_j\to\infty$
and times $t_j>0$ with $t_j\to\infty$, chosen with $(\alpha,V)$
before the phase, initial datum and level, such that
\begin{equation}\label{eq:bilateral-analytic-times}
 \frac{c_*t_j-N_j}{\Omega(t_j)}\to\infty
 \text{ as }j\to\infty.
\end{equation}
For each fixed $\theta\in\mathcal O_\alpha$ and each nonzero
$u_0:\Z\to[0,1]$ satisfying
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$,
let $u(t,n;\theta)$ solve \eqref{eq:main} with coefficient
$a_\theta$ and initial value $u_0$. The following statements hold
for these solutions.
\begin{enumerate}[label=(\roman*)]
\item For each fixed $\theta\in\mathcal O_\alpha$, the chosen
times $t_j$ satisfy
\begin{equation}\label{eq:bilateral-analytic-tails}
 \sum_{|n|\geq N_j}u(t_j,n;\theta)\to0
 \text{ as }j\to\infty.
\end{equation}
For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$, the sets
$\mathcal E_\eta(t;\theta)$ are finite and nonempty for all
sufficiently large $t$, uniformly for $\eta\in I_\delta$.
\item For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$,
\begin{equation}\label{eq:bilateral-analytic-edges}
 \begin{gathered}
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{\min\{c_*t_j-X_\eta^+(t_j;\theta),\,
                    c_*t_j+X_\eta^-(t_j;\theta)\}}{\Omega(t_j)}
 =\infty.
 \end{gathered}
\end{equation}
The superlevel diameter, cardinality, and total population satisfy
\begin{equation}\label{eq:bilateral-analytic-sizes}
 \begin{split}
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{2c_*t_j-\operatorname{diam}\mathcal E_\eta(t_j;\theta)}
      {\Omega(t_j)}&=\infty,\\
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{2c_*t_j-\#\mathcal E_\eta(t_j;\theta)}{\Omega(t_j)}&=\infty,\\
 \lim_{j\to\infty}
 \frac{2c_*t_j-\mathcal M(t_j;\theta)}{\Omega(t_j)}&=\infty.
 \end{split}
\end{equation}
\item For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$, the first arrival times
at the same integer lengths satisfy
\begin{equation}\label{eq:bilateral-analytic-arrivals}
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \min_{s\in\{-1,1\}}
 \frac{\tau_\eta(sN_j;\theta)-N_j/c_*}{\Omega(N_j)}=\infty.
\end{equation}
\item For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$,
$X_\eta^+(t;\theta)/t\to c_*$ and
$X_\eta^-(t;\theta)/t\to-c_*$ as $t\to\infty$, uniformly
for $\eta\in I_\delta$. Moreover,
$\mathcal M(t;\theta)/t\to2c_*$ as $t\to\infty$.
\end{enumerate}
\end{corollary}

The phase sets in the next statement have the same Hausdorff dimension
as the circle. The estimates are uniform on each finite union of the
chosen compact set and its rotation translates, for each fixed
initial sequence satisfying \eqref{eq:compact-data}.

Given a compact set $\mathcal P_0\subset\T$ and an irrational
number $\alpha$, write
\begin{equation}\label{eq:large-phase-sets-definition}
 \mathcal P_L=\bigcup_{\substack{k\in\Z\\|k|\leq L}}(\mathcal P_0+k\alpha),\qquad
 \mathcal P=\bigcup_{k\in\Z}(\mathcal P_0+k\alpha)
 \text{ for integers }L\geq0.
\end{equation}
Lebesgue measure on $\T$ is denoted by $|\cdot|$, and Hausdorff
dimension by $\dim_{\mathrm H}$.

\begin{proposition}\label{prop:large-phase-delay}
\begin{enumerate}[label=(\roman*)]
\item In Theorem~\ref{thm:bilateral-full-time-delay}, the function $V$
can be chosen together with a compact set $\mathcal P_0$ such that $0\in \mathcal P_0$,
$\mathcal P_0=-\mathcal P_0$, $|\mathcal P_0|=0$ and $\dim_{\mathrm H}\mathcal P_0=1$. The conclusions of
Theorem~\ref{thm:bilateral-full-time-delay} then hold for each fixed
$\theta\in\mathcal P$ and each nonzero datum satisfying
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$.
For each fixed datum satisfying \eqref{eq:compact-data}, each
integer $L\geq0$ and each $\delta\in(0,1/2)$, these conclusions are uniform
for $\theta\in \mathcal P_L$ and $\eta\in I_\delta$ wherever a level occurs.

\item In Corollary~\ref{cor:bilateral-analytic-delay}, the frequency
$\alpha$ and function $V$ can be chosen together with a compact set
$\mathcal P_0\subset\T$ such that $0\in\mathcal P_0$,
$\mathcal P_0=-\mathcal P_0$, $|\mathcal P_0|=0$, and
$\dim_{\mathrm H}\mathcal P_0=1$. With $\mathcal P_L$ and
$\mathcal P$ defined by \eqref{eq:large-phase-sets-definition},
the conclusions of Corollary~\ref{cor:bilateral-analytic-delay}
hold for each fixed
$\theta\in\mathcal P$ and each nonzero $u_0:\Z\to[0,1]$ with
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$.
The sequences $(t_j)$ and $(N_j)$ in
Corollary~\ref{cor:bilateral-analytic-delay} are chosen before the phase,
initial sequence, and level. For every fixed initial sequence
satisfying \eqref{eq:compact-data}, every integer $L\geq0$, and
every $\delta\in(0,1/2)$, the stated subsequential limits are uniform
for $\theta\in\mathcal P_L$ and, wherever a level occurs,
$\eta\in I_\delta$.
\end{enumerate}
\end{proposition}

When the initial sequence must be displayed, we write
$u_\theta(t,n;u_0)=u(t,n;\theta)$ and
$X_{\eta,\theta}(t;u_0)=X_\eta^+(t;\theta)$, where the solution
on the right has initial value $u_0$.
Recall that $\mathcal O_\alpha=\{k\alpha\bmod1:k\in\Z\}$.
The irrationality of $\alpha$ makes $\mathcal O_\alpha$ dense in $\T$.

\begin{theorem}\label{thm:dense-phase-delays}
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item
Choose $\alpha$ and $V$ as in Theorem~\ref{thm:continuous}
or Theorem~\ref{thm:analytic}. For the continuous choice,
\eqref{eq:alltime-level-interval}--\eqref{eq:continuous-full-limit}
hold at every fixed $\theta\in\mathcal O_\alpha$ and for every
initial datum satisfying \eqref{eq:data}. For the analytic choice,
\eqref{eq:analytic-first-order}--\eqref{eq:analytic-level-interval}
hold under the same conditions. In these formulas the solution is
$u_\theta(t,n;u_0)$ with coefficient
$a_\theta(n)=V(\theta+n\alpha)$, and the rightmost site is
$X_{\eta,\theta}(t;u_0)$. The time thresholds may depend on $\theta$.
In particular, if $V$ is chosen as in Theorem~\ref{thm:continuous},
then, for every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$,
\begin{equation}\label{eq:dense-phase-log-delay}
 \lim_{t\to\infty}\sup_{\eta\in I_\delta}
 \frac{X_{\eta,\theta}(t;u_0)-c_*t}{\log(t+2)}=-\infty.
\end{equation}
For the prescribed scale in Theorem~\ref{prop:any-rate},
replace $\log(t+2)$ in \eqref{eq:dense-phase-log-delay} by the
prescribed $\Omega(t)$. The resulting expression has limit
$-\infty$ in the continuous construction and limit inferior
$-\infty$ in the analytic construction. In the analytic construction, the stated limit inferior is
realised along one sequence $t_j>0$ with $t_j\to\infty$.
This sequence and integers $N_j\in\N$ with $N_j\to\infty$
are chosen with $(\alpha,V)$ before the phase, initial datum and level.
For every fixed $\theta\in\mathcal O_\alpha$ and every datum
satisfying \eqref{eq:data}, one also has
\[
 \lim_{j\to\infty}\sup_{n\geq N_j}u_\theta(t_j,n;u_0)=0.
\]
All these assertions apply, in particular, to every nonzero
finitely supported datum with
values in $[0,1]$.

\item\label{cor:prescribed-phase-delays}
For any prescribed $\theta_0\in\T$, replace the constructed coefficient
$V(\vartheta)$ by $V(\vartheta-\theta_0)$. The conclusions of part
\textup{(i)} then hold at each fixed
$\theta\in\theta_0+\mathcal O_\alpha$,
with the same regularity, norm bounds and calibration.

\item\label{cor:all-sublinear-powers}
For the construction parameters in Theorem~\ref{prop:any-rate}, taking
$\Omega(t)=1+t/\log(t+2)$ gives a single continuous coefficient and a
single analytic pair for which, for every datum satisfying
\eqref{eq:data}, each fixed $\theta\in\mathcal O_\alpha$ and every
$\delta\in(0,1/2)$, the continuous choice satisfies
\begin{equation}\label{eq:near-linear-continuous-delay}
 \lim_{t\to\infty}\inf_{\eta\in I_\delta}
 \frac{c_*t-X_{\eta,\theta}(t;u_0)}{t/\log(t+2)}=\infty.
\end{equation}
For every $\delta\in(0,1/2)$ and each fixed
$\theta\in\mathcal O_\alpha$, the analytic choice satisfies
\begin{equation}\label{eq:near-linear-analytic-delay}
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{c_*t_j-X_{\eta,\theta}(t_j;u_0)}{t_j/\log(t_j+2)}=\infty.
\end{equation}
The sequence $(t_j)$ is chosen before the initial
datum, phase and level. Since $t/\log(t+2)$ dominates $t^\gamma$ for
every fixed $\gamma\in(0,1)$, the same conclusions hold with
$t^\gamma$ and $t_j^\gamma$ in the respective denominators.
For each fixed $\theta\in\mathcal O_\alpha$ and every
$\delta\in(0,1/2)$, both constructions retain
$X_{\eta,\theta}(t;u_0)/t\to c_*$, uniformly for $\eta\in I_\delta$.
\end{enumerate}
\end{theorem}

\paragraph{The case of an interior minimiser.}
By Theorem~\ref{thm:all-potentials-critical-tails}, the first-order
conclusions in Theorem~\ref{thm:weighted-critical-data}\textup{(i)}
extend to the following condition on the initial sequence.
Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$, let $\alpha\notin\Q$,
and suppose that $E_*>\lambda_1(V)$ minimises $E/\mu_V(E)$.
By Lemma~\ref{lem:all-potentials-critical-energy}, the critical
exponent in that theorem is $\mu_*:=\mu_V(E_*)$.
Let $u_0:\Z\to[0,1]$ be nonzero and satisfy
\begin{equation}\label{eq:asymptotic-critical-tail}
 \sup_{n\geq0}e^{(\mu_*-\kappa)n}u_0(n)<\infty
 \text{ for every }\kappa\in(0,\mu_*).
\end{equation}

For each $\theta\in\T$, let $u(t,n;\theta)$ solve \eqref{eq:main}
with coefficient $a_\theta(n)=V(\theta+n\alpha)$ and initial value $u_0$.
For every $\delta\in(0,1/2)$, the rightmost level sites are finite
integers for all sufficiently large times, uniformly in phase and level,
and Theorem~\ref{thm:all-potentials-critical-tails} gives
\begin{align}
 \lim_{t\to\infty}\sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \left|\frac{X_\eta^+(t;\theta)}t-c_*\right|&=0,
 \label{eq:asymptotic-critical-first-order}\\
 \lim_{t\to\infty}\inf_{\substack{\theta\in\T\\0\leq n\leq ct}}
 u(t,n;\theta)&=1\quad\text{for }c\in(0,c_*),
 \label{eq:asymptotic-critical-invasion}\\
 \lim_{N\to\infty}\sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \left|\frac{\tau_\eta(N;\theta)}N-\frac1{c_*}\right|&=0.
 \label{eq:asymptotic-critical-arrival}
\end{align}
The condition permits polynomial factors multiplying the critical
exponential decay.

\subsection{Logarithmic displacement}

The spatial spectral sums also identify a regime in which the
logarithmic displacement has a fixed coefficient. Suppose that
$E_*\in(\lambda_1(V),\infty)$ minimises $E/\mu_V(E)$, and write
$\mu_*=\mu_V(E_*)$ and
$P_{E_*}(n;\theta)=\partial_ES_E(n;\theta)|_{E=E_*}$ for
$n\in\Z$ and $\theta\in\T$. The condition used below is
\begin{equation}\label{eq:curved-bounded-corrections}
 \sup_{\substack{n\in\Z\\\theta\in\T}}
 \left(|S_{E_*}(n;\theta)-\mu_*n|
       +|P_{E_*}(n;\theta)-n/c_*|\right)\leq C_1
\end{equation}
for some finite $C_1\geq1$. We fix one such constant.

\begin{remark}\label{rem:r6-one-phase-corrections}
Condition~\eqref{eq:curved-bounded-corrections} can be checked at one
phase for nonnegative integers. Indeed, define
\[
 F(n;\theta)=\bigl(S_{E_*}(n;\theta)-\mu_*n,
                  P_{E_*}(n;\theta)-n/c_*\bigr)
 \quad\text{for }n\in\Z,\ \theta\in\T,
\]
and use $\|(x,y)\|_1=|x|+|y|$ for $(x,y)\in\R^2$.
Suppose $\|F(n;\theta_0)\|_1\leq C_2$ for every $n\geq0$
at some $\theta_0\in\T$. The signed-sum identity gives
$F(n;\theta_0+m\alpha)=F(n+m;\theta_0)-F(m;\theta_0)$.
For each fixed $n\in\Z$, choose positive integers $m\to\infty$
whose phases approach any prescribed $\theta\in\T$.
Then $m,m+n\geq0$, and continuity in the phase gives
$\|F(n;\theta)\|_1\leq2C_2$.
Thus \eqref{eq:curved-bounded-corrections} holds with
$C_1=\max\{1,2C_2\}$. Its converse includes the stated one-phase bound.
\end{remark}

Define
\begin{equation}\label{eq:logarithmic-reference-position}
 b_*(t)=c_*t-\frac{3}{2\mu_*}\log(1+t)
 \quad\text{for }t\geq0.
\end{equation}
The exponentially weighted first moment governs the classical
logarithmic displacement for the homogeneous continuous equation;
see Bramson~\cite{Bramson} and the discussion in
\cite[Section~1]{AGX}.

For a sequence $u_0:\Z\to[0,1]$, put $m_+=\max\{m,0\}$ for
$m\in\Z$ and define
\begin{equation}\label{eq:critical-first-moment}
 M_{*,1}(u_0)=\sum_{m\in\Z}(1+m_+)e^{\mu_*m}u_0(m).
\end{equation}
The factor $1+m_+$ arises from the survival estimate for a moving
Dirichlet boundary. The sum has values in $[0,\infty]$. Boundedness of $u_0$ makes
its part on the negative half-line finite. In particular,
$M_{*,1}(u_0)<\infty$ for every initial sequence satisfying
\eqref{eq:data}, and whenever
$u_0(m)\leq C_4e^{-(\mu_*+\varepsilon)m}$ for $m\geq0$,
with some $C_4,\varepsilon>0$.

For $u_0:\Z\to[0,1]$, define
\begin{equation}\label{eq:critical-zeroth-moment}
 M_{*,0}(u_0)=\sum_{n\in\Z}e^{\mu_*n}u_0(n).
\end{equation}
By \eqref{eq:curved-bounded-corrections} and
\eqref{eq:spectral-moment-general},
\[
 e^{-C_1}M_{*,0}(u_0)\leq M_{E_*}(u_0;\theta)
       \leq e^{C_1}M_{*,0}(u_0)
 \quad\text{for }\theta\in\T.
\]
Let $\mathcal U$ be a nonempty family of nonzero sequences
$u_0:\Z\to[0,1]$, and put
\begin{equation}\label{eq:critical-family-moments}
 M_{\mathcal U}=\sup_{u_0\in\mathcal U}M_{*,1}(u_0),\qquad
 m_{\mathcal U}=\inf_{u_0\in\mathcal U}M_{*,0}(u_0).
\end{equation}
The nonnegative series and the two extrema take values in
$[0,\infty]$. We use $u_\theta(t,n;u_0)$ and $X_{\eta,\theta}(t;u_0)$ when
the initial sequence varies, as defined above. The corresponding
arrival time is denoted by $\tau_{\eta,\theta}(N;u_0)$.

The following theorem gives the logarithmic displacement and characterises
its initial-data condition, both for a fixed sequence and uniformly over a family.

\begin{theorem}\label{thm:logarithmic-moment-classification}
Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$, let
$\alpha\in\R\setminus\Q$, and suppose that
$E_*\in(\lambda_1(V),\infty)$ minimises $E/\mu_V(E)$.
Assume \eqref{eq:curved-bounded-corrections}. For each nonzero
$u_0:\Z\to[0,1]$ and each $\theta\in\T$, let $u(t,n;\theta)$
solve \eqref{eq:main} with coefficient $a_\theta$ and initial value $u_0$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{thm:bounded-corrections-logarithmic}
\label{thm:bounded-corrections-sufficiency}
Suppose that $M_{*,1}(u_0)<\infty$. For every $\delta\in(0,1/2)$,
there are $C_2>0$ and $T\geq1$ such that the following estimates
hold uniformly for $\theta\in\T$. For $t\geq T$ and $n\in\Z$
with $0\leq n\leq b_*(t)-C_2$,
\begin{equation}\label{eq:logarithmic-right-region}
 u(t,n;\theta)\geq1-\delta.
\end{equation}
For $t\geq T$ and $\eta\in I_\delta$, the rightmost level site
is a finite integer and satisfies
\begin{equation}\label{eq:logarithmic-right-position}
 |X_\eta^+(t;\theta)-b_*(t)|\leq C_2.
\end{equation}
For $N\in\N$ and $\eta\in I_\delta$,
\begin{equation}\label{eq:logarithmic-right-arrival}
 \left|\tau_\eta(N;\theta)-\frac N{c_*}
          -\frac{3}{2\mu_*c_*}\log(1+N)\right|\leq C_2.
\end{equation}
The constants may depend on $V,\alpha,E_*,u_0,\delta$ and the
bound in \eqref{eq:curved-bounded-corrections}.

\item\label{prop:bounded-corrections-moment-characterisation}
The condition $M_{*,1}(u_0)<\infty$ is equivalent to the existence
of $\theta_0\in\T$, $\eta_0\in(0,1)$, $C_5\geq0$, and $T_1\geq0$
such that
\begin{equation}\label{eq:moment-characterisation-one-level}
 X_{\eta_0}^+(t;\theta_0)\leq b_*(t)+C_5
 \quad\text{for }t\geq T_1.
\end{equation}

\item\label{prop:uniform-initial-family-moments}
Let $\mathcal U$ be a nonempty family of nonzero sequences
$u_0:\Z\to[0,1]$. The condition $M_{\mathcal U}<\infty$ is equivalent
to the existence of $\eta_0\in(0,1)$, $C_6\geq0$ and $T_2\geq1$
such that, for every $u_0\in\mathcal U$, there is a phase
$\theta_0=\theta_0(u_0)\in\T$ for which
\begin{equation}\label{eq:uniform-family-one-sided-test}
 X_{\eta_0,\theta_0}(t;u_0)\leq b_*(t)+C_6
 \quad\text{for }t\geq T_2.
\end{equation}
The conditions $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$
are equivalent to the existence of $\eta_0\in(0,1)$, $C_7\geq0$
and $T_3\geq1$ such that, for every $u_0\in\mathcal U$, there is
a phase $\theta_0=\theta_0(u_0)\in\T$ for which
\begin{equation}\label{eq:uniform-family-two-sided-test}
 |X_{\eta_0,\theta_0}(t;u_0)-b_*(t)|\leq C_7
 \quad\text{for }t\geq T_3.
\end{equation}
In each equivalence, the level, constant and time threshold are
common to $\mathcal U$; the phase may depend on $u_0$.
When $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$, the constants
and time threshold in \eqref{eq:logarithmic-right-region}--
\eqref{eq:logarithmic-right-arrival} can be chosen uniformly for
$u_0\in\mathcal U$, $\theta\in\T$ and $\eta\in I_\delta$,
for each fixed $\delta\in(0,1/2)$.
\end{enumerate}
\end{theorem}

To illustrate the condition $M_{*,1}(u_0)<\infty$, for $q\geq0$
define $u_0^{(q)}:\Z\to[0,1]$ by
\[
 u_0^{(q)}(n)=
 \begin{cases}
 e^{-\mu_*n}(1+n)^{-q},&\text{for }n\geq0,\\
 0,&\text{for }n<0.
 \end{cases}
\]
The definition gives
$M_{*,1}(u_0^{(q)})=\sum_{n=0}^{\infty}(1+n)^{1-q}$,
which is finite if and only if $q>2$.

For $u_0:\Z\to[0,1]$, define $u_0^{\rm r}(n)=u_0(-n)$ for $n\in\Z$.

\begin{corollary}\label{cor:bounded-corrections-two-directions}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, and fix a nonzero
$u_0:\Z\to[0,1]$ with
$M_{*,1}(u_0)+M_{*,1}(u_0^{\rm r})<\infty$.
For each $\theta\in\T$, let $u(t,n;\theta)$ solve
\eqref{eq:main} with $a(n)=V(\theta+n\alpha)$ and initial value $u_0$.
For every $\delta\in(0,1/2)$, there are $C_3>0$ and $T\geq1$
such that the following estimates hold uniformly for $\theta\in\T$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $t\geq T$ and $n\in\Z$ with $|n|\leq b_*(t)-C_3$,
\begin{equation}\label{eq:logarithmic-bilateral-region}
 u(t,n;\theta)\geq1-\delta.
\end{equation}
\item For $t\geq T$ and $\eta\in I_\delta$, both extreme level
sites are finite integers and satisfy
\begin{equation}\label{eq:logarithmic-bilateral-position}
 |X_\eta^+(t;\theta)-b_*(t)|
       +|X_\eta^-(t;\theta)+b_*(t)|\leq C_3.
\end{equation}
\item For $N\in\N$, $\varepsilon\in\{-1,1\}$ and $\eta\in I_\delta$,
\begin{equation}\label{eq:logarithmic-bilateral-arrival}
 \left|\tau_\eta(\varepsilon N;\theta)-\frac N{c_*}
          -\frac{3}{2\mu_*c_*}\log(1+N)\right|\leq C_3.
\end{equation}
\end{enumerate}
These conclusions apply to every nonzero finitely supported
sequence $u_0:\Z\to[0,1]$.
\end{corollary}

Proposition~\ref{prop:coefficient-independent-corrections} constructs
coefficients for which exactly one of the two summands in
\eqref{eq:curved-bounded-corrections} is uniformly bounded. To display the coefficient
dependence, write $S_{E,V}(n;\theta)$ for the sum $S_E(n;\theta)$
associated with $V$, and put
$P_{E,V}(n;\theta)=\partial_ES_{E,V}(n;\theta)$ for
$E>\lambda_1(V)$, $n\in\Z$, and $\theta\in\T$.
For a coefficient $V_i$ with minimizing energy $E_i$, use
\begin{equation}\label{eq:coefficient-indexed-critical-parameters}
 \mu_i=\mu_{V_i}(E_i),\qquad c_i=E_i/\mu_i
 \quad\text{for }i\in\{1,2\}.
\end{equation}

\begin{proposition}\label{prop:coefficient-independent-corrections}
Fix $\alpha\in\R\setminus\Q$, $a_0>0$, and
$\varepsilon_0>0$. There are two functions
$V_1,V_2\in C(\T;\R)$ such that
$\min V_i>0$ and $\|V_i-a_0\|_\infty<\varepsilon_0$ for $i=1,2$.
For each $i\in\{1,2\}$, the quotient $E/\mu_{V_i}(E)$ has a
unique minimiser $E_i>\max_\T V_i$. The functions
$S_{E_i,V_i}$ and $P_{E_i,V_i}$ satisfy
\begin{align}
 &\sup_{\substack{n\in\Z\\\theta\in\T}}
   |S_{E_1,V_1}(n;\theta)-\mu_1n|<\infty,
 &\limsup_{n\to\infty}
   \big(P_{E_1,V_1}(n;0)-n/c_1\big)=\infty,
 \label{eq:coefficient-first-independent}\\
 &\sup_{\substack{n\in\Z\\\theta\in\T}}
   |P_{E_2,V_2}(n;\theta)-n/c_2|<\infty,
 &\limsup_{n\to\infty}
   \big(S_{E_2,V_2}(n;0)-\mu_2n\big)=\infty.
 \label{eq:coefficient-second-independent}
\end{align}
For each prescribed function $\Psi:[1,\infty)\to[1,\infty)$
with $\Psi(t)/t\to0$ as $t\to\infty$, the functions $V_1,V_2$ can be chosen with constants
$C_1,C_2>0$, positive sequences $\varepsilon_{i,j}\to0$, and
increasing positive integers $N_{i,j}\to\infty$ such that
\begin{gather}
 P_{E_1,V_1}(N_{1,j};0)-N_{1,j}/c_1
       \ge C_1\varepsilon_{1,j}N_{1,j}
 \quad\text{for }j\in\N,
 \label{eq:coefficient-first-quantitative}\\
 S_{E_2,V_2}(N_{2,j};0)-\mu_2N_{2,j}
       \ge C_2\varepsilon_{2,j}N_{2,j}
 \quad\text{for }j\in\N,
 \label{eq:coefficient-second-quantitative}\\
 \frac{\varepsilon_{i,j}^2N_{i,j}}{\Psi(N_{i,j})}
       \to\infty
 \quad\text{as }j\to\infty,\ \text{for }i\in\{1,2\}.
 \label{eq:coefficient-both-quantitative-scales}
\end{gather}
\end{proposition}

For the coefficients $V_i$ in
Proposition~\ref{prop:coefficient-independent-corrections}, define
\begin{equation}\label{eq:coefficient-single-bound-reference}
 b_i(t)=c_it-\frac{3}{2\mu_i}\log(1+t)
 \quad\text{for }t\geq0,\ i\in\{1,2\}.
\end{equation}
For compact sets $\mathcal P_i\subset\T$, $i\in\{1,2\}$,
and $L\in\Z_{\geq0}$, define
\begin{equation}\label{eq:coefficient-compact-phase-translates}
 \mathcal P_{i,L}=\bigcup_{\substack{k\in\Z\\|k|\leq L}}
                 (\mathcal P_i+k\alpha),\qquad
 \mathcal P_i^\infty=\bigcup_{k\in\Z}(\mathcal P_i+k\alpha).
\end{equation}
We display the initial sequence in the solution notation when
needed. For a coefficient $V_i$, a phase $\theta\in\T$,
and $u_0:\Z\to[0,1]$, let
$u_i(t,n;\theta,u_0)$ solve \eqref{eq:main} with coefficient
$V_i(\theta+n\alpha)$. Write
$X^+_{\eta,i}(t;\theta,u_0)$ and
$\tau_{\eta,i}(N;\theta,u_0)$ for its level site and first
arrival time from \eqref{eq:level} and \eqref{eq:arrival}.
For $i\in\{1,2\}$, $\beta>0$, and $u_0:\Z\to[0,1]$, define
\begin{equation}\label{eq:coefficient-exponential-data-sum}
 \mathcal Q_{i,\beta}(u_0)
 =\sum_{m=0}^{\infty}e^{(\mu_i+\beta)m}u_0(m).
\end{equation}

\begin{corollary}\label{cor:coefficient-phase-data-delays}
Fix $\alpha\in\R\setminus\Q$, $a_0>0$, and $\varepsilon_0>0$.
Let $\Omega:[1,\infty)\to(0,\infty)$ satisfy
$\Omega(t)/t\to0$ as $t\to\infty$.
The functions $V_1,V_2$ in
Proposition~\ref{prop:coefficient-independent-corrections} can be
chosen together with compact sets $\mathcal P_1,\mathcal P_2$,
increasing positive integers $N_{i,j}\to\infty$, and increasing
times $t_{i,j}\to\infty$, for $i\in\{1,2\}$, with the following properties:
\[
 0\in\mathcal P_i,\qquad \mathcal P_i=-\mathcal P_i,\qquad
 |\mathcal P_i|=0,\qquad \dim_{\mathrm H}\mathcal P_i=1
 \quad\text{for }i\in\{1,2\}.
\]
All these choices depend only on $\alpha,a_0,\varepsilon_0$ and $\Omega$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{cor:coefficient-exponential-data-delays}
Fix $i\in\{1,2\}$ and a nonzero $u_0:\Z\to[0,1]$ with
$\mathcal Q_{i,\beta}(u_0)<\infty$ for some $\beta>0$.
For every fixed $L\in\Z_{\geq0}$,
\begin{equation}\label{eq:coefficient-compact-time-region}
 \lim_{j\to\infty}
 \sup_{\substack{\theta\in\mathcal P_{i,L}\\
                 0\leq t\leq t_{i,j}\\n\in\Z,\ n\geq N_{i,j}}}
 u_i(t,n;\theta,u_0)=0.
\end{equation}
For every fixed $L\in\Z_{\geq0}$ and $\delta\in(0,1/2)$,
\begin{align}
 \lim_{j\to\infty}
 \inf_{\substack{\theta\in\mathcal P_{i,L}\\\eta\in I_\delta}}
 \frac{b_i(t_{i,j})-X^+_{\eta,i}(t_{i,j};\theta,u_0)}
      {\Omega(t_{i,j})}&=\infty,
 \label{eq:coefficient-compact-position}\\
 \lim_{j\to\infty}
 \inf_{\substack{\theta\in\mathcal P_{i,L}\\\eta\in I_\delta}}
 \frac{\tau_{\eta,i}(N_{i,j};\theta,u_0)-N_{i,j}/c_i
      -\dfrac{3}{2\mu_i c_i}\log(1+N_{i,j})}
      {\Omega(N_{i,j})}&=\infty.
 \label{eq:coefficient-compact-arrival}
\end{align}
These conclusions hold at every fixed phase in the dense set
$\mathcal P_i^\infty$. The coefficients, sets and sequences are
chosen before $u_0$ and $\beta$ are specified.

\item\label{cor:coefficient-compact-phase-delays}
Every fixed nonzero finitely supported $u_0:\Z\to[0,1]$ satisfies
\eqref{eq:coefficient-compact-time-region} for both $i=1,2$ and every
fixed $L\in\Z_{\geq0}$. The limits
\eqref{eq:coefficient-compact-position} and
\eqref{eq:coefficient-compact-arrival} hold for both $i=1,2$,
every fixed $L\in\Z_{\geq0}$ and every $\delta\in(0,1/2)$,
with the displayed uniformity over $\theta\in\mathcal P_{i,L}$ and
$\eta\in I_\delta$.

\item\label{prop:coefficient-single-bound-delays}
Suppose that $\Omega$ is nondecreasing and takes values in $[1,\infty)$.
Fix a nonzero finitely supported $u_0:\Z\to[0,1]$. At phase zero,
suppress $u_0$ in the solution, level-site and arrival-time notation. Then
\begin{equation}\label{eq:coefficient-single-bound-time-region}
 \lim_{j\to\infty}
 \sup_{\substack{0\leq t\leq t_{i,j}\\
                 n\in\Z,\ n\geq N_{i,j}}}
 u_i(t,n;0)=0
 \quad\text{for }i\in\{1,2\},
\end{equation}
and, for $i\in\{1,2\}$ and $\delta\in(0,1/2)$,
\begin{gather}
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{b_i(t_{i,j})-X_{\eta,i}^+(t_{i,j};0)}
      {\Omega(t_{i,j})}=\infty,
 \label{eq:coefficient-single-bound-position}\\
 \lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{\tau_{\eta,i}(N_{i,j};0)-N_{i,j}/c_i
             -\dfrac{3}{2\mu_i c_i}\log(1+N_{i,j})}
      {\Omega(N_{i,j})}=\infty.
 \label{eq:coefficient-single-bound-arrival}
\end{gather}
\end{enumerate}
\end{corollary}

Under \eqref{eq:curved-bounded-corrections}, the comparison functions
also give pointwise bounds ahead of $b_*(t)$. Write
\begin{equation}\label{eq:r6-leading-coordinate}
 z(t,n)=n-b_*(t)
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}

\begin{proposition}\label{prop:r6-leading-edge}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}. For each $\theta\in\T$,
let $u(t,n;\theta)$ solve \eqref{eq:main} with
$a(n)=V(\theta+n\alpha)$ and initial sequence $u_0:\Z\to[0,1]$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item If $M_{*,1}(u_0)<\infty$, there is $C_1>0$, depending only
on $V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections}, such that
\begin{equation}\label{eq:r6-leading-upper}
 u(t,n;\theta)\leq C_1\bigl(1+M_{*,1}(u_0)\bigr)
                  (1+z)e^{-\mu_*z}
\end{equation}
for $t\geq0$, $\theta\in\T$ and $n\in\Z$ with $z=z(t,n)\geq0$.

\item\label{prop:r6-leading-gaussian-lower}
If $u_0$ is nonzero, then for each $M>0$ there are
$C_1,C_2>0$ and $T_M\geq1$ such that
\begin{equation}\label{eq:r6-leading-gaussian-lower}
 u(t,n;\theta)\geq C_1(1+z)e^{-\mu_*z}
                  \exp\left(-C_2\frac{z^2}{1+t}\right)
\end{equation}
for $t\geq T_M$, $\theta\in\T$ and $n\in\Z$ with
$0\leq z=z(t,n)\leq Mt$.
The constant $C_2$ depends only on $M,V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections}. The constant $C_1$ and the
time threshold may also depend on one pair $(m,a)$ with
$m\in\Z$ and $0<a\leq u_0(m)$.
In particular, for every $A>0$ there are $C_5>0$ and $T_A\geq1$ such that
\begin{equation}\label{eq:r6-leading-lower}
 u(t,n;\theta)\geq C_5(1+z)e^{-\mu_*z}
\end{equation}
for $t\geq T_A$, $\theta\in\T$ and $n\in\Z$ with
$0\leq z=z(t,n)\leq A\sqrt{1+t}$.
These two constants depend only on $A,V,\alpha,E_*$, the bound in
\eqref{eq:curved-bounded-corrections}, and the chosen pair $(m,a)$.
If $u_0(n)=0$ for $n\geq J$, where $J\in\Z$, there are also
$C_3,C_4>0$ such that, for $t\geq T_M$ and $0\leq z=z(t,n)\leq Mt$,
\begin{equation}\label{eq:r6-leading-two-gaussians}
 C_1(1+z)e^{-\mu_*z}e^{-C_2z^2/(1+t)}
 \leq u(t,n;\theta)
 \leq C_3(1+z)e^{-\mu_*z}e^{-C_4z^2/((1+M)(1+t))}.
\end{equation}
Here $C_4$ depends only on $V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections}, while $C_3$ may also depend on $J$.
\end{enumerate}
\end{proposition}

For initial sequences with a right cutoff, the global upper estimate
contains a Gaussian factor.

\begin{proposition}\label{prop:r6-leading-gaussian-upper}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}. Let $u$ solve
\eqref{eq:main} from $u_0:\Z\to[0,1]$ satisfying
$u_0(n)=0$ for $n\geq J$, where $J\in\Z$.
There are $C_1,C_2>0$ such that
\begin{equation}\label{eq:r6-leading-gaussian-upper}
 u(t,n;\theta)\leq C_1(1+z)e^{-\mu_*z}
      \exp\left(-C_2\frac{z^2}{1+t+z}\right)
\end{equation}
for $t\geq0$, $\theta\in\T$ and $n\in\Z$ with $z=z(t,n)\geq0$.
The constant $C_2$ depends only on $V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections}. The constant $C_1$ may also depend
on $J$, and is common to all initial sequences with this cutoff.
For every sequence $t_j\to\infty$, $n_j\in\Z$ with
$z_j=z(t_j,n_j)\geq0$ and $z_j/\sqrt{1+t_j}\to\infty$,
\begin{equation}\label{eq:r6-beyond-diffusive-ratio}
 \lim_{j\to\infty}\sup_{\theta\in\T}
 \frac{u(t_j,n_j;\theta)}{(1+z_j)e^{-\mu_*z_j}}=0.
\end{equation}
\end{proposition}

For $0<\eta<1$, define
\begin{equation}\label{eq:r6-small-level-shift}
 \ell_\eta=\frac1{\mu_*}\left(\log\frac1\eta+
                 \log\left(1+\log\frac1\eta\right)\right).
\end{equation}
The quantity $\ell_\eta$ gives the additional displacement for levels
that approach zero within the range of \eqref{eq:r6-leading-lower}.

\begin{corollary}\label{cor:r6-small-levels}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Proposition~\ref{prop:r6-leading-edge}. Let $u$ be the solution
specified there, with a nonzero initial sequence $u_0:\Z\to[0,1]$
satisfying $M_{*,1}(u_0)<\infty$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{cor:r6-small-level-position-part}
For each $A>0$ and $\delta\in(0,1)$, there are $C_1>0$ and
$T\geq1$ such that
\begin{equation}\label{eq:r6-small-level-position}
 \left|X_\eta^+(t;\theta)-b_*(t)-\ell_\eta\right|\leq C_1
\end{equation}
for $t\geq T$, $\theta\in\T$ and
$e^{-A\sqrt{1+t}}\leq\eta\leq1-\delta$.
The level sets in this range are nonempty and have finite rightmost sites.

\item\label{cor:r6-uniform-family-leading-edge}
Let $\mathcal U$ be a nonempty family of nonzero initial sequences
$u_0:\Z\to[0,1]$ with $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$.
For each $A>0$, the constants and time thresholds in
\eqref{eq:r6-leading-upper} and \eqref{eq:r6-leading-lower}
may be chosen uniformly for $u_0\in\mathcal U$ and $\theta\in\T$.
For each $A>0$ and $\delta\in(0,1)$, the constants and time threshold
in \eqref{eq:r6-small-level-position} may also be chosen uniformly
for the family. Their dependence on $\mathcal U$ is only through
$M_{\mathcal U}$ and $m_{\mathcal U}$.

\item\label{cor:r6-polynomial-small-levels}
For $0<\gamma_0\leq\gamma_1<\infty$,
\begin{equation}\label{eq:r6-polynomial-small-levels}
 X_{t^{-\gamma}}^+(t;\theta)
 =c_*t-\frac{3/2-\gamma}{\mu_*}\log t
       +\frac1{\mu_*}\log\log t+O(1)
 \quad\text{as }t\to\infty,
\end{equation}
uniformly for $\theta\in\T$ and $\gamma\in[\gamma_0,\gamma_1]$.
For a family satisfying the assumptions in part~\textup{(ii)}, the
remainder is also uniform for $u_0\in\mathcal U$.
\end{enumerate}
\end{corollary}

\begin{corollary}\label{cor:r6-small-level-arrival}
Under the hypotheses of Corollary~\ref{cor:r6-small-levels},
fix $A>0$ and $\delta\in(0,1)$. There are constants
$C_1>0$ and $N_0\in\N$ such that
\begin{equation}\label{eq:r6-small-level-arrival}
 \left|\tau_\eta(N;\theta)-\frac N{c_*}
       -\frac{3}{2E_*}\log(1+N)+\frac{\ell_\eta}{c_*}\right|
 \leq C_1
\end{equation}
for integers $N\geq N_0$, phases $\theta\in\T$ and levels
$e^{-A\sqrt{1+N}}\leq\eta\leq1-\delta$.
For a family with $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$,
where these quantities are defined by \eqref{eq:critical-family-moments}, the constants may be chosen
uniformly over its initial sequences.
\end{corollary}

Between the diffusive and linear scales, the quadratic exponent is
determined by $c_*$ and $-\mu_V''(E_*)$. We consider sequences $t_k\to\infty$
and $n_k\in\Z$ for which
\begin{equation}\label{eq:r6-moderate-window}
 z_k=z(t_k,n_k)>0,\qquad
 \frac{z_k}{\sqrt{t_k}}\to\infty,\qquad
 \frac{z_k}{t_k}\to0.
\end{equation}

\begin{corollary}\label{cor:r6-exact-moderate-leading-edge}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}. Let $u$ solve
\eqref{eq:main} from a nonzero sequence $u_0:\Z\to[0,1]$
satisfying $u_0(n)=0$ for $n\geq J$, where $J\in\Z$.
For every sequence satisfying \eqref{eq:r6-moderate-window}, one has
\begin{equation}\label{eq:r6-exact-moderate-leading-edge}
 \lim_{k\to\infty}\sup_{\theta\in\T}
 \left|\frac{t_k}{z_k^2}
 \log\left(\frac{u(t_k,n_k;\theta)}
                  {(1+z_k)e^{-\mu_*z_k}}\right)
 +\frac1{2c_*^3[-\mu_V''(E_*)]}\right|=0.
\end{equation}
\end{corollary}

Corollary~\ref{cor:r6-exact-moderate-leading-edge} also determines
the positions of levels that approach zero beyond the diffusive range.
Let
$\eta:[1,\infty)\to(0,1)$, and define
\begin{equation}\label{eq:r6-moderate-level-function}
 L(t)=\log\frac1{\eta(t)}
 \quad\text{for }t\geq1.
\end{equation}
We impose the conditions
\begin{equation}\label{eq:r6-moderate-level-scale}
 \frac{L(t)}{\sqrt t}\to\infty,
 \qquad \frac{L(t)}t\to0
 \quad\text{as }t\to\infty.
\end{equation}

\begin{corollary}\label{cor:r6-moderate-level-position}
Let $V,\alpha,E_*,u_0$ and $u$ satisfy the hypotheses of
Corollary~\ref{cor:r6-exact-moderate-leading-edge}. Let
$\eta:[1,\infty)\to(0,1)$ satisfy
\eqref{eq:r6-moderate-level-scale}. Then
\begin{equation}\label{eq:r6-moderate-level-position}
 \lim_{t\to\infty}\sup_{\theta\in\T}
 \left|
 \frac{t}{\ell_{\eta(t)}^2}
 \bigl[X_{\eta(t)}^+(t;\theta)-b_*(t)-\ell_{\eta(t)}\bigr]
 +\frac1{2\mu_*c_*^3[-\mu_V''(E_*)]}
 \right|=0.
\end{equation}
The level sets have finite rightmost sites for all sufficiently
large times, uniformly in the phase.
\end{corollary}

\begin{definition}\label{def:DC}
An irrational number $\alpha$ satisfies a Diophantine bound with constants
$\gamma>0$ and $\tau\geq1$ if
\begin{equation}\label{eq:DC}
 \dist(k\alpha,\Z)\geq\gamma|k|^{-\tau}
 \text{ for }k\in\Z\setminus\{0\}.
\end{equation}
\end{definition}

Put $\N_0=\{0,1,2,\ldots\}$ and $d_\T(x)=\dist(x,\Z)$
for $x\in\R$. For $r\in\N_0$ and $0<\beta\leq1$, define
\begin{equation}\label{eq:r6-holder-seminorm}
 [g^{(r)}]_\beta=
 \sup_{\substack{\theta,\vartheta\in\T\\\theta\ne\vartheta}}
 \frac{|g^{(r)}(\theta)-g^{(r)}(\vartheta)|}
      {d_\T(\theta-\vartheta)^\beta}
 \quad\text{for }g\in C^r(\T).
\end{equation}
Here $g^{(0)}=g$. The space $C^{r,\beta}(\T)$ consists of those
$g\in C^r(\T)$ for which this seminorm is finite, with norm
$\sum_{j=0}^r\|g^{(j)}\|_\infty+[g^{(r)}]_\beta$;
$\beta=1$ means that $g^{(r)}$ is Lipschitz continuous.
For $m\in\N_0$, write
$\|g\|_{C^m}=\sum_{j=0}^m\|g^{(j)}\|_\infty$ for $g\in C^m(\T)$.

\begin{corollary}\label{cor:diophantine-logarithmic-position}
Assume \eqref{eq:DC} for constants $\gamma>0$ and $\tau\geq1$.
Let $V\in C^{r,\beta}(\T;\R)$ satisfy $\min_\T V>0$, where
$r\in\N_0$, $0<\beta\leq1$, and $r+\beta>\tau$.
Suppose that $E/\mu_V(E)$ has an interior minimizer $E_*$.
Then the conclusions of
Theorem~\ref{thm:bounded-corrections-sufficiency} and
Corollary~\ref{cor:bounded-corrections-two-directions}
hold under their respective initial-sequence assumptions.
In particular, these conclusions hold for $V\in C^m(\T;\R)$
whenever the integer $m$ satisfies $m>\tau$ and the other
stated assumptions hold.
\end{corollary}

\begin{remark}
Every positive $V\in\mathcal A_r$ with $r>0$ satisfies the
regularity assumption in
Corollary~\ref{cor:diophantine-logarithmic-position}.
Under the assumptions of
Theorem~\ref{thm:bounded-corrections-logarithmic},
\eqref{eq:logarithmic-right-position} determines the coefficient
of the logarithmic displacement:
\[
 \lim_{t\to\infty}
 \sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \left|\frac{c_*t-X_\eta^+(t;\theta)}{\log t}
                         -\frac{3}{2\mu_*}\right|=0
 \quad\text{for }\delta\in(0,1/2).
\]
The bounded scale of the remainder is also reflected in the lattice
geometry. For every sufficiently large integer $k$, the continuous,
eventually increasing function $b_*$ takes the value $k+1/2$ at
a time $t_k$, with $t_k\to\infty$. Since the level sites are integers,
\[
 |X_\eta^+(t_k;\theta)-b_*(t_k)|\geq\frac12
 \quad\text{for all sufficiently large }k,\ \theta\in\T,\
                                      \eta\in I_\delta.
\]
\end{remark}

Fix $m\in\N$ and $\alpha\in\R\setminus\Q$, and assume
\begin{equation}\label{eq:r6-smooth-resonance-condition}
\liminf_{\substack{q\to\infty\\q\in\N}}
 q^m\dist(q\alpha,\Z)
       \log\left(2+\frac1{\dist(q\alpha,\Z)}\right)=0.
\end{equation}

\begin{proposition}\label{prop:r6-smooth-arithmetic-delays}
Assume \eqref{eq:r6-smooth-resonance-condition}.
For every $a_0>0$ and $\varepsilon_0>0$, there is a nonconstant
$V\in C^m(\T;\R)$ such that
$\min_\T V>0$ and $\|V-a_0\|_{C^m}<\varepsilon_0$.
The quotient $E/\mu_V(E)$ has a unique minimiser
$E_*>\max_\T V$. There are increasing sequences of positive
integers $N_j\to\infty$ and times $t_j\to\infty$, chosen from
$V$ and $\alpha$ before the initial sequence, such that
$t_j/N_j\to1/c_*$ and the following conclusions hold.

Let $u(t,n;0)$ solve \eqref{eq:main} with $a(n)=V(n\alpha)$
for any initial sequence
satisfying \eqref{eq:data}. Then
\begin{equation}\label{eq:r6-smooth-delayed-region}
\lim_{j\to\infty}
\sup_{\substack{0\leq t\leq t_j\\n\geq N_j}}
 u(t,n;0)=0.
\end{equation}
For every $\delta\in(0,1/2)$,
\begin{gather}
\lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{c_*t_j-X_\eta^+(t_j;0)}{\log(2+t_j)}=\infty,
\label{eq:r6-smooth-position-delay}\\
\lim_{j\to\infty}\inf_{\eta\in I_\delta}
 \frac{\tau_\eta(N_j;0)-N_j/c_*}{\log(2+N_j)}=\infty.
\label{eq:r6-smooth-arrival-delay}
\end{gather}
\end{proposition}

\begin{remark}
Condition~\eqref{eq:r6-smooth-resonance-condition} follows, for
example, if there are $\beta>m$, a constant $C_1$, and infinitely
many positive integers $q$ for which
$\dist(q\alpha,\Z)\leq C_1q^{-\beta}$.
Indeed, for small $x>0$, the function
$x\log(2+1/x)$ is increasing, so the expression in
\eqref{eq:r6-smooth-resonance-condition} is then bounded by a
constant times $q^{m-\beta}(1+\log q)$ along that subsequence.
Thus such polynomial approximations give the superlogarithmic
delays stated in Proposition~\ref{prop:r6-smooth-arithmetic-delays}.
\end{remark}

\subsection{Exponential rates for compact coefficient families}

We first state the exponential rates for coefficient families that are
compact for pointwise convergence. Circle potentials and Bohr hulls
will follow as special cases. Liang and Zhou~\cite[Section~6]{LiangZhou}
proved deterministic spreading speeds and spatial spectral exponents
for almost every coefficient in stationary ergodic lattice media.
Spreading in uniquely ergodic continuous media is developed in
\cite[Chapter~8]{BerestyckiNadin}.
The estimates below hold uniformly for every coefficient in the
compact family. We first define the positive spectral solutions
used in their proof.
Fix $0<a_-\leq a_+<\infty$, and equip
$[a_-,a_+]^{\Z}$ with the metric
\begin{equation}\label{eq:pointwise-coefficient-metric}
 d_{\mathrm p}(b,c)=\sum_{n\in\Z}2^{-|n|}|b(n)-c(n)|
 \quad\text{for }b,c\in[a_-,a_+]^{\Z}.
\end{equation}
This metric induces pointwise convergence. Let $\mathscr X$ be a
nonempty compact subset with $\mathsf S\mathscr X=\mathscr X$, where
$(\mathsf S b)(n)=b(n+1)$ for $n\in\Z$.
We impose two conditions. First,
\begin{equation}\label{eq:pointwise-family-minimal}
 \overline{\{\mathsf S^k b:k\in\Z\}}^{\,d_{\mathrm p}}
 =\mathscr X
 \quad\text{for every }b\in\mathscr X.
\end{equation}
Second, there is exactly one Borel probability measure $\nu_{\mathscr X}$
on $\mathscr X$ such that
\begin{equation}\label{eq:pointwise-family-invariant}
 \int_{\mathscr X}F(\mathsf S b)\,\mathrm d\nu_{\mathscr X}(b)
 =\int_{\mathscr X}F(b)\,\mathrm d\nu_{\mathscr X}(b)
 \quad\text{for }F\in C(\mathscr X).
\end{equation}
Thus the shift on $\mathscr X$ is minimal and uniquely ergodic.

Lemma~\ref{lem:pointwise-family-spectral} gives a common spectral
maximum $\lambda_{\mathscr X}$ and positive solutions
$\phi_E(\cdot;b)$ of $\mathcal L_b\phi_E=E\phi_E$, normalised
by $\phi_E(0;b)=1$ and tending to zero at $+\infty$. For $E>\lambda_{\mathscr X}$,
set $S_E(n;b)=-\log\phi_E(n;b)$ for $n\in\Z$, and define
\begin{equation}\label{eq:pointwise-family-exponent}
 \mu_{\mathscr X}(E)=
 \int_{\mathscr X}\log\frac{\phi_E(0;b)}{\phi_E(1;b)}
                    \,\mathrm d\nu_{\mathscr X}(b).
\end{equation}
The proof uses the common endpoint $\lambda_{\mathscr X}$ and the
uniform convergence of the averages of
$\log(\phi_E(0;b)/\phi_E(1;b))$ along the shift orbits.
The rate functions and speeds are
\begin{equation}\label{eq:pointwise-family-rates}
 \begin{aligned}
 \mathcal J_{\mathscr X}(v)
   &=\sup_{E>\lambda_{\mathscr X}}
                       \{v\mu_{\mathscr X}(E)-E\},
       &&\text{for }v\geq0,\\
 \mathcal I_{\mathscr X}(v)&=\max\{0,\mathcal J_{\mathscr X}(v)\},
       &&\text{for }v\geq0,\\
 \Lambda_{\mathscr X}(p)
   &=\inf\{E>\lambda_{\mathscr X}:\mu_{\mathscr X}(E)>p\},
       &&\text{for }p>0,\\
 c_{\mathscr X,\beta}
   &=\inf_{0<p<\beta}\frac{\Lambda_{\mathscr X}(p)}p,
       &&\text{for }0<\beta\leq\infty.
 \end{aligned}
\end{equation}
For $v\geq0$, define
\begin{equation}\label{eq:pointwise-family-tail-rates}
 \begin{aligned}
 \mathcal J_{\mathscr X,\beta}(v)
   &=\min_{0\leq s\leq v}
       \{\beta(v-s)+\mathcal J_{\mathscr X}(s)\}
       &&\text{for }0<\beta<\infty,\\
 \mathcal J_{\mathscr X,\infty}(v)
   &=\mathcal J_{\mathscr X}(v),\\
 \mathcal I_{\mathscr X,\beta}(v)
   &=\max\{0,\mathcal J_{\mathscr X,\beta}(v)\}
       &&\text{for }0<\beta\leq\infty.
 \end{aligned}
\end{equation}
Fix a nonzero sequence $u_0:\Z\to[0,1]$. For $b\in\mathscr X$,
let $u_b$ solve \eqref{eq:main} with coefficient $b$ and initial
value $u_0$, and let $z_b(t,\cdot)=e^{t\mathcal L_b}u_0$ on
$\ell^\infty(\Z)$. Write
$\mathcal H_b(t;n,m)=(e^{t\mathcal L_b}\delta_m)(n)$ for
$t\geq0$ and $n,m\in\Z$. The quantities $X_\eta^+(t;b)$ and
$\tau_\eta(n;b)$ are defined by \eqref{eq:level} and
\eqref{eq:arrival}, with $b$ in place of the phase-dependent
coefficient. The same initial sequence is used for every $b\in\mathscr X$.

\begin{theorem}\label{thm:pointwise-family-rates}
Let $0<a_-\leq a_+<\infty$, and let
$\mathscr X\subset[a_-,a_+]^{\Z}$ be nonempty, compact for
$d_{\mathrm p}$ and invariant under $\mathsf S$.
Assume \eqref{eq:pointwise-family-minimal} and the existence of
exactly one invariant Borel probability measure in
\eqref{eq:pointwise-family-invariant}.
For each fixed nonzero initial sequence $u_0:\Z\to[0,1]$,
let $u_b,z_b$ and $\mathcal H_b$ have the definitions preceding
the theorem, for every $b\in\mathscr X$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item For every $A>0$,
\begin{equation}\label{eq:pointwise-family-kernel-rate}
 \lim_{t\to\infty}\sup_{b\in\mathscr X}
 \sup_{\substack{n,m\in\Z\\|n-m|\leq At}}
 \left|\frac{\log\mathcal H_b(t;n,m)}t
   +\mathcal J_{\mathscr X}\!\left(\frac{|n-m|}t\right)\right|=0.
\end{equation}
\item If $u_0$ is finitely supported, then, for every $A>0$,
\begin{equation}\label{eq:pointwise-family-compact-rate}
 \lim_{t\to\infty}\sup_{b\in\mathscr X}
 \sup_{\substack{n\in\Z\\|n|\leq At}}
 \left|\frac{\log u_b(t,n)}t
   +\mathcal I_{\mathscr X}\!\left(\frac{|n|}t\right)\right|=0.
\end{equation}
\item If $-\log u_0(n)/n\to\beta\in(0,\infty]$ as
$n\to\infty$, with $-\log0=+\infty$, then, for every $A>0$,
\begin{subequations}\label{eq:pointwise-family-tail-rate}
\begin{align}
 \lim_{t\to\infty}\sup_{b\in\mathscr X}
 \sup_{\substack{n\in\Z\\0\leq n\leq At}}
 \left|\frac{\log z_b(t,n)}t
       +\mathcal J_{\mathscr X,\beta}\!\left(\frac nt\right)\right|&=0,
       \label{eq:family-tail-linear-rate}\\
 \lim_{t\to\infty}\sup_{b\in\mathscr X}
 \sup_{\substack{n\in\Z\\0\leq n\leq At}}
 \left|\frac{\log u_b(t,n)}t
       +\mathcal I_{\mathscr X,\beta}\!\left(\frac nt\right)\right|&=0.
       \label{eq:family-tail-nonlinear-rate}
\end{align}
\end{subequations}
For the same initial sequence,
\begin{equation}\label{eq:pointwise-family-spreading}
 \begin{aligned}
 \lim_{t\to\infty}\inf_{\substack{b\in\mathscr X\\n\in\Z,\ 0\leq n\leq ct}}
 u_b(t,n)&=1&&\text{for }0<c<c_{\mathscr X,\beta},\\
 \lim_{t\to\infty}\sup_{\substack{b\in\mathscr X\\n\in\Z,\ n\geq ct}}
 u_b(t,n)&=0&&\text{for }c>c_{\mathscr X,\beta}.
 \end{aligned}
\end{equation}
For each $\delta\in(0,1/2)$, the rightmost level sites are
finite integers for all sufficiently large times, uniformly for
$b\in\mathscr X$ and $\eta\in I_\delta$, and
\begin{subequations}\label{eq:pointwise-family-arrivals}
\begin{align}
 \lim_{t\to\infty}\sup_{\substack{b\in\mathscr X\\\eta\in I_\delta}}
 \left|\frac{X_\eta^+(t;b)}t-c_{\mathscr X,\beta}\right|&=0,
       \label{eq:family-tail-level-speed}\\
 \lim_{N\to\infty}\sup_{\substack{b\in\mathscr X\\\eta\in I_\delta}}
 \left|\frac{\tau_\eta(N;b)}N-\frac1{c_{\mathscr X,\beta}}\right|&=0.
       \label{eq:family-tail-arrival-speed}
\end{align}
\end{subequations}
\end{enumerate}
\end{theorem}

\RateEquationAlias{eq:bohr-linear-kernel-rate}{eq:pointwise-family-kernel-rate}
\RateEquationAlias{eq:bohr-compact-nonlinear-rate}{eq:pointwise-family-compact-rate}
\RateEquationAlias{eq:full-nonlinear-exponential-rate}{eq:pointwise-family-compact-rate}
\RateEquationAlias{eq:bohr-tail-logarithmic-rates}{eq:pointwise-family-tail-rate}
\RateEquationAlias{eq:exact-tail-linear-rate}{eq:family-tail-linear-rate}
\RateEquationAlias{eq:exact-tail-nonlinear-rate}{eq:family-tail-nonlinear-rate}
\RateEquationAlias{eq:bohr-tail-invasion-exterior}{eq:pointwise-family-spreading}
\RateEquationAlias{eq:exact-tail-invasion-exterior}{eq:pointwise-family-spreading}
\RateEquationAlias{eq:bohr-tail-positions-arrivals}{eq:pointwise-family-arrivals}
\RateEquationAlias{eq:exact-tail-level-speed}{eq:family-tail-level-speed}
\RateEquationAlias{eq:exact-tail-arrival-speed}{eq:family-tail-arrival-speed}

\subsection{Circle and Bohr specializations}

Let $a:\Z\to\R$ be Bohr almost periodic, and assume
$a_-:=\inf_{n\in\Z}a(n)>0$.
Every $b\in\mathscr H_a$ then satisfies
$a_-\leq b(n)\leq\|a\|_\infty$ for $n\in\Z$.
For the operators on $\ell^2(\Z)$ defined in
\eqref{eq:linear-op}, Lemma~\ref{lem:bohr-spectral-means} gives
$\max\spec(\mathcal L_b)=\lambda_1(a)$ for every
$b\in\mathscr H_a$. For $E>\lambda_1(a)$, let
$\phi_E(\cdot;b)$ be the positive solution of
$\mathcal L_b\phi_E=E\phi_E$ satisfying $\phi_E(0;b)=1$
and $\phi_E(n;b)\to0$ as $n\to\infty$, and put
$S_E(n;b)=-\log\phi_E(n;b)$ for $n\in\Z$.
Lemma~\ref{lem:bohr-spectral-means} gives the uniform limit
\begin{equation}\label{eq:bohr-exponent-definition}
 \mu_a(E)=\lim_{N\to\infty}\frac{S_E(N;b)}N
 \quad\text{for }E>\lambda_1(a),\ b\in\mathscr H_a.
\end{equation}
The limit is positive and independent of $b$.
Define
\begin{equation}\label{eq:bohr-rate-definitions}
 \begin{gathered}
 \mathcal J_a(v)=\sup_{E>\lambda_1(a)}\{v\mu_a(E)-E\},
 \qquad \mathcal I_a(v)=\max\{0,\mathcal J_a(v)\}
       \quad\text{for }v\geq0,\\
 \Lambda_a(p)=\inf\{E>\lambda_1(a):\mu_a(E)>p\}
       \quad\text{for }p>0,\\
 c_*(a)=\inf_{E>\lambda_1(a)}\frac{E}{\mu_a(E)},
 \qquad c_\beta(a)=\inf_{0<p<\beta}\frac{\Lambda_a(p)}p
       \quad\text{for }0<\beta\leq\infty.
 \end{gathered}
\end{equation}
In particular, $c_\infty(a)=c_*(a)$. For $v\geq0$, put
\begin{equation}\label{eq:bohr-tail-rate-definitions}
 \begin{aligned}
 \mathcal J_{a,\beta}(v)
   &=\min_{0\leq s\leq v}
          \{\beta(v-s)+\mathcal J_a(s)\}
       &&\text{for }0<\beta<\infty,\\
 \mathcal J_{a,\infty}(v)&=\mathcal J_a(v),\\
 \mathcal I_{a,\beta}(v)&=\max\{0,\mathcal J_{a,\beta}(v)\}
       &&\text{for }0<\beta\leq\infty.
 \end{aligned}
\end{equation}

For the circle model, fix $\alpha\in\R\setminus\Q$ and
$V\in C(\T;\R)$ with $\min_\T V>0$.
Write $\lambda_1=\lambda_1(V)$ and $\mu=\mu_V$. The strict concavity
in Lemma~\ref{lem:concavity} gives the limits
\begin{equation}\label{eq:full-rate-endpoint-definitions}
 \mu_0=\lim_{E\downarrow\lambda_1}\mu(E),\qquad
 d_0=\lim_{E\downarrow\lambda_1}\mu'(E),\qquad
 v_0=\frac1{d_0},
 \quad\text{with }\frac1\infty=0.
\end{equation}
Here $\mu_0\in[0,\infty)$ and $d_0\in(0,\infty]$. For $v\geq0$, define
\begin{equation}\label{eq:full-rate-definitions}
 \begin{aligned}
 \mathcal J(v)&=\sup_{E>\lambda_1}\{v\mu(E)-E\},\\
 \mathcal I(v)&=\max\{0,\mathcal J(v)\}.
 \end{aligned}
\end{equation}
The function $\mathcal J$ describes the exponential rate of the linear
kernel, and $\mathcal I$ describes that of the nonlinear solution.
The distinction comes from the bound $u\leq1$. Logarithmic limits
for heterogeneous lattice equations are considered in
\cite[Lemma~4.5 and Section~5]{LiangZhou}. Theorem~\ref{thm:pointwise-family-rates} gives the phase-uniform
limits through the identifications below.

For $\theta\in\T$, we also write $u_\theta(t,n)=u(t,n;\theta)$.

To identify the selected speed, extend $\mu_V$ to the spectral endpoint
by setting
$\mu_V(\lambda_1(V))=\mu_0$, where $\mu_0$ is defined in
\eqref{eq:full-rate-endpoint-definitions}. At that endpoint,
the quotient $E/\mu_V(E)$ has value $+\infty$ when $\mu_0=0$.
Define
\begin{equation}\label{eq:all-potentials-critical-energy}
 \begin{gathered}
 G_V(E)=\mu_V(E)-E\mu_V'(E)
 \text{ for }E>\lambda_1(V),\\
 E_{\mathrm c}=\inf\{E>\lambda_1(V):G_V(E)\geq0\},\qquad
 \mu_{\mathrm c}=\mu_V(E_{\mathrm c}).
 \end{gathered}
\end{equation}
The set in this infimum is nonempty. Indeed, the bounds
$0<\mu_V'(E)\leq(E-\lambda_1(V))^{-1}$ and
$\mu_V(E)\to\infty$ as $E\to\infty$, proved below in
\eqref{eq:full-rate-derivative-bound} and
\eqref{eq:full-rate-large-energy}, imply $G_V(E)\to\infty$.
In particular, $E_{\mathrm c}$ is finite.
Lemma~\ref{lem:all-potentials-critical-energy} shows that
$\mu_{\mathrm c}>0$, that $E_{\mathrm c}$ is the unique minimiser
of the extended quotient, and that
$c_*=E_{\mathrm c}/\mu_{\mathrm c}$.
For a nonzero initial sequence $u_0:\Z\to[0,1]$, the condition
used below is
\begin{equation}\label{eq:all-potentials-critical-tail}
 \sup_{n\geq0}e^{(\mu_{\mathrm c}-\kappa)n}u_0(n)<\infty
 \text{ for every }\kappa\in(0,\mu_{\mathrm c}).
\end{equation}

When the initial sequence has a prescribed exponential decay rate,
the same spectral function gives its exact spreading speed.
The transition occurs at $\mu_{\mathrm c}$ for each fixed potential.

For the potential and frequency fixed above, define
\begin{equation}\label{eq:tail-inverse-energy}
 \Lambda_V(p)=\inf\{E>\lambda_1(V):\mu_V(E)>p\}
 \quad\text{for }p>0.
\end{equation}
The strict increase and unboundedness of $\mu_V$ make this number
finite. More explicitly,
\begin{equation}\label{eq:tail-inverse-energy-branches}
 \Lambda_V(p)=
 \begin{cases}
  \lambda_1(V),&\text{for }0<p\leq\mu_0,\\
  \mu_V^{-1}(p),&\text{for }p>\mu_0.
 \end{cases}
\end{equation}
The inverse in the second line is taken on
$(\lambda_1(V),\infty)$. This function is the generalised principal
eigenvalue identified in the proof of
\cite[Proposition~4.4, Step~1]{LWWZ}. Set
\begin{equation}\label{eq:tail-selected-speed}
 c_\beta=
 \begin{cases}
  \Lambda_V(\beta)/\beta,&\text{for }0<\beta<\mu_{\mathrm c},\\
  c_*,&\text{for }\beta\geq\mu_{\mathrm c}.
 \end{cases}
\end{equation}
For a fixed $\beta>0$, the initial-sequence condition is
\begin{equation}\label{eq:exact-exponential-tail-data}
 \begin{gathered}
 u_0:\Z\to[0,1],\qquad
 u_0(n)>0\text{ for all }n\geq N_0
       \text{ for some }N_0\in\N,\\
 \lim_{n\to\infty}-\frac{\log u_0(n)}n=\beta.
 \end{gathered}
\end{equation}

For a fixed nonzero sequence $u_0:\Z\to[0,1]$, we also allow the
exponential decay rate to be infinite. With the convention
$-\log0=+\infty$, the condition is
\begin{equation}\label{eq:tail-rate-data-extended}
 \lim_{n\to\infty}-\frac{\log u_0(n)}n=\beta
 \quad\text{for a fixed }\beta\in(0,\infty].
\end{equation}
Only positive indices occur in this limit. The values at nonpositive
indices may be any numbers in $[0,1]$. For finite $\beta$, condition
\eqref{eq:tail-rate-data-extended} includes eventual positivity on
the right and agrees with \eqref{eq:exact-exponential-tail-data}.
For $\beta=\infty$, it includes sequences that vanish at all
sufficiently large positive indices.

For $v\geq0$, define
\begin{equation}\label{eq:tail-rate-functions}
 \begin{aligned}
 \mathcal J_\beta(v)
   &=\min_{0\leq s\leq v}
        \{\beta(v-s)+\mathcal J(s)\}
       &&\text{for }0<\beta<\infty,\\
 \mathcal J_\infty(v)&=\mathcal J(v),\\
 \mathcal I_\beta(v)&=\max\{0,\mathcal J_\beta(v)\}
       &&\text{for }0<\beta\leq\infty.
 \end{aligned}
\end{equation}
Thus $\mathcal I_\infty=\mathcal I$. The minimum for finite
$\beta$ accounts for a starting site at distance $(v-s)t$ and
propagation over distance $st$ during time $t$.
Liang, Xu and Zhou~\cite[Theorem~3.3 and Corollary~3.1]{LXZ}
obtained the logarithmic limit for almost-periodic equations on
the real line through a Hamilton--Jacobi equation.

For $a(n)=V(n\alpha)$, the hull is
$\mathscr H_a=\{a_\theta:\theta\in\T\}$, as observed after
\eqref{eq:intro-phase-potential}. Uniqueness of the normalised
positive spectral solution gives $\mu_a=\mu_V$. Thus
$\lambda_{\mathscr H_a}=\lambda_1(V)$ and
$\mu_{\mathscr H_a}=\mu_V$; the rate functions agree with
\eqref{eq:full-rate-definitions} and \eqref{eq:tail-rate-functions}.
The variational speed $c_{\mathscr H_a,\beta}$ equals $c_\beta$
in \eqref{eq:tail-selected-speed} for finite $\beta$, and
$c_{\mathscr H_a,\infty}=c_*$. In particular, the branch
$\Lambda_V(p)=\lambda_1(V)$ in
\eqref{eq:tail-inverse-energy-branches} is included in these
identifications.

\begin{corollary}\label{cor:rates-specializations}
Fix a nonzero initial sequence $u_0:\Z\to[0,1]$, using that same
sequence for every coefficient or phase below.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{thm:bohr-hull-rates}
Let $a$ be Bohr almost periodic with $\inf_\Z a>0$.
Every conclusion of Theorem~\ref{thm:pointwise-family-rates}
holds with $\mathscr X=\mathscr H_a$,
$\lambda_{\mathscr X}=\lambda_1(a)$ and
$\mu_{\mathscr X}=\mu_a$. Accordingly, its rate functions and
speeds are those in \eqref{eq:bohr-rate-definitions} and
\eqref{eq:bohr-tail-rate-definitions}. The kernel limit is uniform
for $b\in\mathscr H_a$ and $|n-m|\leq At$ for every $A>0$.
The compact-data limit, the two right-tail limits, the invasion and
exterior limits, and the level-position and arrival limits have
the data hypotheses and uniformity stated in that theorem.

\item\label{thm:full-nonlinear-exponential-rate}
Let $\alpha\notin\Q$ and $V\in C(\T;\R)$ satisfy
$\min_\T V>0$. If $u_0$ is finitely supported, then
\eqref{eq:pointwise-family-compact-rate} holds with
$\sup_{b\in\mathscr X}$ replaced by $\sup_{\theta\in\T}$,
$u_b=u_\theta$, and $\mathcal I_{\mathscr X}=\mathcal I$.
Thus the limit is uniform over all phases and $|n|\leq At$
for every $A>0$.

\item\label{thm:exact-tail-logarithmic-rates}
For the same circle model, suppose that
\eqref{eq:tail-rate-data-extended} holds. The two limits in
\eqref{eq:pointwise-family-tail-rate} hold with
$\sup_{b\in\mathscr X}$ replaced by $\sup_{\theta\in\T}$,
$z_b=z_\theta=e^{t\mathcal L_\theta}u_0$, $u_b=u_\theta$,
$\mathcal J_{\mathscr X,\beta}=\mathcal J_\beta$ and
$\mathcal I_{\mathscr X,\beta}=\mathcal I_\beta$.
Both limits are uniform for $0\leq n\leq At$ for every $A>0$.

\item\label{thm:exact-exponential-tail-speed}
For the same circle model, suppose that
\eqref{eq:exact-exponential-tail-data} holds for a fixed $\beta>0$.
Then \eqref{eq:pointwise-family-spreading} and
\eqref{eq:pointwise-family-arrivals} hold with
$b\in\mathscr X$ replaced by $\theta\in\T$ and
$c_{\mathscr X,\beta}=c_\beta$.
For each $\delta\in(0,1/2)$, the rightmost level sites are finite
integers at all sufficiently large times, uniformly for
$\theta\in\T$ and $\eta\in I_\delta$.
\end{enumerate}
\end{corollary}

The next theorem assumes the one-sided bound
\eqref{eq:all-potentials-critical-tail} on the initial sequence.
It applies at both an interior minimiser and the spectral endpoint.

\begin{theorem}\label{thm:all-potentials-critical-tails}\label{thm:asymptotic-critical-data}
Let $\alpha\in\R\setminus\Q$ and $V\in C(\T;\R)$ satisfy
$\min_\T V>0$. Let $u_0:\Z\to[0,1]$ be nonzero and satisfy
\eqref{eq:all-potentials-critical-tail}. For each $\theta\in\T$,
let $u(t,n;\theta)$ solve \eqref{eq:main} with
$a(n)=V(\theta+n\alpha)$ and initial value $u_0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $\delta\in(0,1/2)$, the rightmost level sites are finite
integers for all sufficiently large times, uniformly for
$\theta\in\T$ and $\eta\in I_\delta$, and
\begin{equation}\label{eq:all-potentials-tail-speed}
 \lim_{t\to\infty}
 \sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \left|\frac{X_\eta^+(t;\theta)}t-c_*\right|=0.
\end{equation}
\item For every $c\in(0,c_*)$,
\begin{equation}\label{eq:all-potentials-tail-invasion}
 \lim_{t\to\infty}
 \inf_{\substack{\theta\in\T\\0\leq n\leq ct}}
 u(t,n;\theta)=1.
\end{equation}
\item For every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:all-potentials-tail-arrival}
 \lim_{N\to\infty}
 \sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \left|\frac{\tau_\eta(N;\theta)}N-\frac1{c_*}\right|=0.
\end{equation}
\end{enumerate}
\end{theorem}

When the minimiser satisfies $E_*>\lambda_1(V)$, one has
$E_{\mathrm c}=E_*$ and $\mu_{\mathrm c}=\mu_*$.
Condition \eqref{eq:all-potentials-critical-tail} then becomes
\eqref{eq:asymptotic-critical-tail}, and the theorem gives the
interior-minimum formulas
\eqref{eq:asymptotic-critical-first-order}--\eqref{eq:asymptotic-critical-arrival}.

\subsection{Exponentially small levels and zero exponential rate}

For $\gamma>0$, define $v_\gamma>c_*$ and $w_\gamma>c_*$ by
\begin{equation}\label{eq:small-level-speeds}
 \mathcal I(v_\gamma)=\gamma,\qquad
 \frac{\mathcal I(w_\gamma)}{w_\gamma}=\gamma.
\end{equation}
Their existence and uniqueness follow from
Lemma~\ref{lem:full-rate-properties}. For $\gamma>0$ and $\theta\in\T$,
define $Y_\gamma^\pm(t;\theta)$ for all sufficiently large $t$ and
$T_\gamma(n;\theta)$ for $n\in\Z$ by
\begin{equation}\label{eq:full-small-level-definitions}
 \begin{aligned}
 Y_\gamma^+(t;\theta)
   &=\max\{n\in\Z:u_\theta(t,n)\geq e^{-\gamma t}\},\\
 Y_\gamma^-(t;\theta)
   &=\min\{n\in\Z:u_\theta(t,n)\geq e^{-\gamma t}\},\\
 T_\gamma(n;\theta)
   &=\inf\{t\geq0:u_\theta(t,n)\geq e^{-\gamma|n|}\}.
 \end{aligned}
\end{equation}

\begin{corollary}\label{cor:full-exponentially-small-levels}
Under the hypotheses of Corollary~\ref{thm:full-nonlinear-exponential-rate},
for every $\gamma>0$,
\begin{equation}\label{eq:full-small-level-positions}
 \lim_{t\to\infty}\sup_{\theta\in\T}
       \left|\frac{Y_\gamma^+(t;\theta)}t-v_\gamma\right|=0,
 \qquad
 \lim_{t\to\infty}\sup_{\theta\in\T}
       \left|\frac{Y_\gamma^-(t;\theta)}t+v_\gamma\right|=0,
\end{equation}
and
\begin{equation}\label{eq:full-small-level-arrivals}
 \lim_{N\to\infty}\sup_{\theta\in\T}
       \left|\frac{T_\gamma(N;\theta)}N-\frac1{w_\gamma}\right|=0,
 \qquad
 \lim_{N\to\infty}\sup_{\theta\in\T}
       \left|\frac{T_\gamma(-N;\theta)}N-\frac1{w_\gamma}\right|=0,
\end{equation}
where $N$ tends to infinity through positive integers.
\end{corollary}

Set $c_\infty=c_*$. For $0<\beta\leq\infty$ and $\gamma>0$,
define $v_{\beta,\gamma}>c_\beta$ by the first equation below.
For $0<\gamma<\beta\leq\infty$, define
$w_{\beta,\gamma}>c_\beta$ by the second equation:
\begin{equation}\label{eq:tail-small-level-speeds}
 \begin{aligned}
 \mathcal I_\beta(v_{\beta,\gamma})&=\gamma,\\
 \frac{\mathcal I_\beta(w_{\beta,\gamma})}{w_{\beta,\gamma}}
       &=\gamma.
 \end{aligned}
\end{equation}
Lemma~\ref{lem:tail-rate-formulas} proves existence and uniqueness.
In particular, $v_{\infty,\gamma}=v_\gamma$ and
$w_{\infty,\gamma}=w_\gamma$, with the notation of
\eqref{eq:small-level-speeds}. For the solution in
Corollary~\ref{thm:exact-tail-logarithmic-rates}, use the definitions
of $Y_\gamma^+(t;\theta)$ and $T_\gamma(N;\theta)$ in
\eqref{eq:full-small-level-definitions}, with $N$ a positive integer.

\begin{corollary}\label{cor:exact-tail-small-levels}
Under the assumptions of Corollary~\ref{thm:exact-tail-logarithmic-rates},
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $\gamma>0$, the rightmost sites $Y_\gamma^+(t;\theta)$ are finite integers
for all sufficiently large $t$, uniformly for $\theta\in\T$, and
\begin{equation}\label{eq:exact-tail-small-level-positions}
 \lim_{t\to\infty}\sup_{\theta\in\T}
 \left|\frac{Y_\gamma^+(t;\theta)}t-v_{\beta,\gamma}\right|=0
.
\end{equation}
\item For $0<\gamma<\beta\leq\infty$, the first arrival times satisfy
\begin{equation}\label{eq:exact-tail-small-level-arrivals}
 \lim_{N\to\infty}\sup_{\theta\in\T}
 \left|\frac{T_\gamma(N;\theta)}N
              -\frac1{w_{\beta,\gamma}}\right|=0
.
\end{equation}
\item If $\beta<\infty$ and $\gamma\geq\beta$, then
\begin{equation}\label{eq:exact-tail-small-level-zero-arrivals}
 \lim_{N\to\infty}\sup_{\theta\in\T}
       \frac{T_\gamma(N;\theta)}N=0
.
\end{equation}
If $\gamma>\beta$, then $T_\gamma(N;\theta)=0$ for every phase
and all sufficiently large $N$.
\end{enumerate}
\end{corollary}

Hamel and Roques~\cite[Theorem~1.1]{HamelRoques} established
acceleration of level sets from slowly decaying initial functions
for the homogeneous continuous Fisher--KPP equation.
The case of zero exponential decay rate is expressed by the condition
\begin{equation}\label{eq:zero-exponential-tail-data}
 u_0:\Z\to[0,1],\qquad
 \lim_{n\to\infty}-\frac{\log u_0(n)}n=0,
 \quad\text{with }-\log0=+\infty.
\end{equation}
In particular, this condition makes $u_0(n)$ positive at all
sufficiently large positive indices.

\begin{corollary}\label{cor:zero-exponential-tail}
Let $\alpha\in\R\setminus\Q$ and $V\in C(\T;\R)$ satisfy
$\min_\T V>0$, and fix $u_0$ satisfying
\eqref{eq:zero-exponential-tail-data}. For each $\theta\in\T$,
let $u_\theta$ solve \eqref{eq:main} with coefficient
$V(\theta+n\alpha)$ and initial sequence $u_0$, and set
$z_\theta(t,\cdot)=e^{t\mathcal L_\theta}u_0$ on
$\ell^\infty(\Z)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $A>0$, the linear solution satisfies
\begin{equation}\label{eq:zero-tail-linear-rate}
 \lim_{t\to\infty}
 \sup_{\theta\in\T}\sup_{\substack{n\in\Z\\0\leq n\leq At}}
 \left|\frac{\log z_\theta(t,n)}t-\lambda_1(V)\right|=0
,
\end{equation}
and the nonlinear solution satisfies
\begin{equation}\label{eq:zero-tail-invasion}
 \lim_{t\to\infty}
 \inf_{\substack{\theta\in\T\\n\in\Z,\ 0\leq n\leq At}}
 u_\theta(t,n)=1
.
\end{equation}
\item For every $\delta\in(0,1/2)$, the first arrival times satisfy
\begin{equation}\label{eq:zero-tail-arrival}
 \lim_{N\to\infty}
 \sup_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \frac{\tau_\eta(N;\theta)}N=0
.
\end{equation}
For every $\gamma>0$, one has $T_\gamma(N;\theta)=0$ for
every phase and all sufficiently large $N$.
\item If, in addition, $u_0(n)\to0$ as $n\to\infty$, then, for each
$\delta\in(0,1/2)$, the
rightmost sites $X_\eta^+(t;\theta)$ are finite integers for
all sufficiently large $t$, uniformly for
$\theta\in\T$ and $\eta\in I_\delta$, and
\begin{equation}\label{eq:zero-tail-level-acceleration}
 \lim_{t\to\infty}
 \inf_{\substack{\theta\in\T\\\eta\in I_\delta}}
 \frac{X_\eta^+(t;\theta)}t=\infty
.
\end{equation}
\end{enumerate}
\end{corollary}

The proofs use Theorem~\ref{thm:ap-green}: its global upper bound
controls spectral position estimates, while its phase-uniform Gaussian
expansion identifies the linear propagation rates. Proposition~\ref{prop:linear-moment-exact-limit}
characterises the initial sequences for which the Gaussian time factor
gives a global linear bound. Corollary~\ref{cor:uniform-moment-criteria}
gives the corresponding phase-uniform criterion and the criterion for
uniform convergence in the central limit. The full statements appear
with the kernel and linear estimates in Sections~\ref{sec:parabolic}
and~\ref{sec:localised-data}.

\subsection{Reactions with a uniform derivative at zero}

Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$. We consider a function
$f:\T\times[0,1]\to\R$ that is continuous and satisfies the following
conditions. There is $C_1>0$ such that
\begin{equation}\label{eq:weak-kpp-lipschitz}
 |f(\vartheta,s)-f(\vartheta,r)|\leq C_1|s-r|
 \quad\text{for }\vartheta\in\T,\ r,s\in[0,1].
\end{equation}
Its endpoint values, sign, and upper bound are
\begin{equation}\label{eq:weak-kpp-sign}
 \begin{aligned}
 f(\vartheta,0)&=f(\vartheta,1)=0
                 &&\text{for }\vartheta\in\T,\\
 0<f(\vartheta,s)&\leq V(\vartheta)s
                 &&\text{for }\vartheta\in\T,\ 0<s<1.
 \end{aligned}
\end{equation}
Finally, the derivative at zero is uniform in the phase:
\begin{equation}\label{eq:weak-kpp-linearization}
 \lim_{s\downarrow0}\sup_{\vartheta\in\T}
       \left|\frac{f(\vartheta,s)}s-V(\vartheta)\right|=0.
\end{equation}
For a phase $\theta\in\T$, the equation is
\begin{equation}\label{eq:weak-kpp-equation}
 \begin{cases}
 \partial_t u(t,n)=\Delta u(t,n)+f(\theta+n\alpha,u(t,n)),
       &\text{for }t>0,\ n\in\Z,\\
 u(0,n)=u_0(n),&\text{for }n\in\Z.
 \end{cases}
\end{equation}

The assumptions \eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}
suffice for the first-order speeds and exponential rates in
Theorem~\ref{thm:weak-kpp-conclusions}. Quantitative bounds on
$V(\vartheta)s-f(\vartheta,s)$ will then give logarithmic
displacement and moment criteria.

\begin{theorem}\label{thm:weak-kpp-conclusions}
Let $\alpha\notin\Q$ and $V\in C(\T;\R)$ satisfy
$\min_\T V>0$, and let $f$ satisfy
\eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
For each specified initial sequence and phase, let $u$ solve
\eqref{eq:weak-kpp-equation}. All spectral quantities below are
determined by $V$ and $\alpha$. In parts \textup{(v)}--\textup{(vii)},
also assume that $E_*>\lambda_1(V)$ minimises $E/\mu_V(E)$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{cor:full-rate-general-reactions}
For every fixed nonzero sequence $u_0:\Z\to[0,1]$,
\[
 \lim_{t\to\infty}
 \inf_{\substack{\theta\in\T\\n\in\Z,\ |n|\leq wt}}
 u(t,n;\theta)=1
 \quad\text{for }0\leq w<c_*.
\]
For fixed nonzero finitely supported data, the conclusions of
Corollaries~\ref{thm:full-nonlinear-exponential-rate}
and~\ref{cor:full-exponentially-small-levels} hold with the same
$\mathcal J$, $\mathcal I$ and $c_*$.
For each fixed initial sequence satisfying \eqref{eq:compact-data},
the conclusions of Theorem~\ref{thm:compact-support} also hold.
For $V,\alpha$ and $\mathcal P$ chosen as in
Proposition~\ref{prop:large-phase-delay}, the conclusions of that
proposition hold with its initial-data conditions and phase uniformity.

\item\label{cor:all-potentials-critical-tails-reactions}
For each fixed nonzero initial sequence satisfying
\eqref{eq:all-potentials-critical-tail}, the limits
\eqref{eq:all-potentials-tail-speed}--\eqref{eq:all-potentials-tail-arrival}
hold with the phase and level uniformity stated in
Theorem~\ref{thm:all-potentials-critical-tails}.

\item\label{cor:exact-tail-general-reactions}
For each fixed initial sequence satisfying
\eqref{eq:exact-exponential-tail-data}, the invasion, exterior,
level-position and arrival conclusions of
Corollary~\ref{thm:exact-exponential-tail-speed} hold with the
same speed $c_\beta$ and the stated phase and level uniformity.

\item\label{cor:exact-tail-log-rates-reactions}
For each fixed nonzero initial sequence satisfying
\eqref{eq:tail-rate-data-extended}, the nonlinear logarithmic limit
\eqref{eq:exact-tail-nonlinear-rate}, with the circle substitutions
in Corollary~\ref{thm:exact-tail-logarithmic-rates}, and all
conclusions of Corollary~\ref{cor:exact-tail-small-levels} hold.
The function $\mathcal I_\beta$ and the numbers
$v_{\beta,\gamma},w_{\beta,\gamma}$ are those in
\eqref{eq:tail-rate-functions} and \eqref{eq:tail-small-level-speeds}.
For each fixed initial sequence satisfying
\eqref{eq:zero-exponential-tail-data}, all conclusions of
Corollary~\ref{cor:zero-exponential-tail} hold as well;
its assertion about rightmost level sites assumes, as there,
that $u_0(n)\to0$ as $n\to\infty$.

\item\label{item:weak-kpp-weighted-data}
For each fixed $\theta\in\T$ and each nonzero
$u_0:\Z\to[0,1]$ with $B_{E_*}(u_0;\theta)<\infty$,
the estimates \eqref{eq:weighted-first-order},
\eqref{eq:weighted-invasion} and
\eqref{eq:weighted-arrival-first-order} hold.
If $M_{E_*}(u_0;\theta)<\infty$, then
\eqref{eq:weighted-critical-half-log} holds as well.

\item\label{item:weak-kpp-prescribed-delays}
Suppose that $V$ and $\alpha$ are chosen as in
Theorem~\ref{prop:any-rate}. At phase zero, the conclusions of
that theorem and Corollary~\ref{cor:delay-consequences} hold for
every nonzero $u_0:\Z\to[0,1]$ with
$B_{E_*}(u_0;0)<\infty$.

\item\label{item:weak-kpp-bilateral-delays}
Suppose that $V$ and $\alpha$ are chosen as in
Theorem~\ref{thm:bilateral-full-time-delay} or
Corollary~\ref{cor:bilateral-analytic-delay}.
The conclusions of the respective statement hold at each fixed
$\theta\in\mathcal O_\alpha$ for every nonzero datum with
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$.
\end{enumerate}
\end{theorem}

\subsection{Logarithmic displacement for general reactions}

For $\vartheta\in\T$ and $s\in[0,1]$, define
\begin{equation}\label{eq:rx-loss-definition}
 R_f(\vartheta,s)=V(\vartheta)s-f(\vartheta,s).
\end{equation}
The moment characterization below uses a power bound: there are
$\nu>0$ and $C_1>0$ such that
\begin{equation}\label{eq:rx-power-assumption}
 0\leq R_f(\vartheta,s)\leq C_1s^{1+\nu}
 \quad\text{for }\vartheta\in\T,\ s\in[0,1].
\end{equation}

A power bound near zero also appears among the hypotheses in
\cite[Section~1 of the first preprint version]{HNRRperiodic}.
For any fixed $s_0\in(0,1]$, the bound
\eqref{eq:rx-power-assumption} on $0\leq s\leq s_0$ extends to
the whole interval $[0,1]$ after its constant is enlarged.
Indeed, \eqref{eq:weak-kpp-sign} and \eqref{eq:rx-loss-definition} give
\begin{equation}\label{eq:rx-local-power-extension}
 0\leq R_f(\vartheta,s)\leq V(\vartheta)s
 \leq(\max_\T V)s_0^{-\nu}s^{1+\nu}
 \quad\text{for }\vartheta\in\T,\ s_0\leq s\leq1.
\end{equation}
Replacing $C_1$ by $\max\{C_1,(\max_\T V)s_0^{-\nu}\}$ therefore
gives \eqref{eq:rx-power-assumption} on $[0,1]$.

The rate at which the reaction approaches its linearization also
affects the displacement. For the continuous-space equation,
Bouin, Henderson and Ryzhik~\cite[Theorem~6.1]{BouinHendersonRyzhik}
proved logarithmic and algebraic delay bounds under two-sided
logarithmic estimates near zero. Bouin and Henderson~\cite[Theorem~1.2]{BouinHenderson}
determined the leading delay coefficients for their model reaction.
The following condition yields the logarithmic displacement and
pointwise estimates for the lattice equation considered here.

For the function $R_f$ in \eqref{eq:rx-loss-definition}, consider the
condition that there are $p>2$ and $C_1>0$ such that
\begin{equation}\label{eq:r6-log-reaction-assumption}
 0\leq R_f(\vartheta,s)
 \leq \frac{C_1s}{(1+\log(1/s))^p}
 \quad\text{for }\vartheta\in\T,\ 0<s\leq1.
\end{equation}
For every $\nu>0$ and every $p>2$, the quantity
$\sup_{0<s\leq1}s^\nu(1+\log(1/s))^p$ is finite. Thus
\eqref{eq:rx-power-assumption} implies
\eqref{eq:r6-log-reaction-assumption} after the constant is enlarged.

The following table records the assumptions used for each conclusion.
All rows assume \eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
In the last two rows, the coefficient hypotheses are those on
$V,\alpha,E_*$ in Theorem~\ref{thm:bounded-corrections-logarithmic},
including \eqref{eq:curved-bounded-corrections}.
\begin{center}
\small
\begin{tabular}{@{}p{0.46\textwidth}p{0.50\textwidth}@{}}
\toprule
Additional assumptions & Conclusions \\
\midrule
Initial data and phases as specified in
Theorem~\ref{thm:weak-kpp-conclusions}.
& First-order speeds, invasion and exponential rates in that theorem. \\
\addlinespace
The bound \eqref{eq:r6-log-reaction-assumption} with $p>2$;
nonzero data with $M_{*,1}(u_0)<\infty$.
& Logarithmic displacement and pointwise estimates in
Theorem~\ref{thm:r6-log-reaction-displacement}; common constants
for families with $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$. \\
\addlinespace
The power bound \eqref{eq:rx-power-assumption}; nonzero data or
nonempty families of nonzero data.
& Necessary and sufficient moment criteria in
Proposition~\ref{prop:rx-moment-criteria}. \\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}\label{thm:r6-log-reaction-displacement}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}.
Let $f$ satisfy \eqref{eq:weak-kpp-lipschitz}--
\eqref{eq:weak-kpp-linearization} and
\eqref{eq:r6-log-reaction-assumption}.
Fix a nonzero $u_0:\Z\to[0,1]$ with $M_{*,1}(u_0)<\infty$,
and let $u(t,n;\theta)$ solve \eqref{eq:weak-kpp-equation}
for each $\theta\in\T$.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{thm:rx-general-logarithmic}
For every $\delta\in(0,1/2)$, there are $C_2>0$ and $T\geq1$
such that the following bounds hold for every $\theta\in\T$.
For $t\geq T$ and $n\in\Z$ with $0\leq n\leq b_*(t)-C_2$,
\begin{equation}\label{eq:rx-theorem-region}
 u(t,n;\theta)\geq1-\delta.
\end{equation}
For $t\geq T$ and $\eta\in I_\delta$, the rightmost level site
is a finite integer and
\begin{equation}\label{eq:rx-theorem-position}
 |X_\eta^+(t;\theta)-b_*(t)|\leq C_2.
\end{equation}
For $N\in\N$ and $\eta\in I_\delta$,
\begin{equation}\label{eq:rx-theorem-arrival}
 \left|\tau_\eta(N;\theta)-\frac{N}{c_*}
       -\frac{3}{2\mu_*c_*}\log(1+N)\right|\leq C_2.
\end{equation}
\item For every $A>0$, there are $C_2,C_3>0$ and $T\geq1$ such that
\begin{equation}\label{eq:r6-log-reaction-leading-edge}
 C_2(1+z)e^{-\mu_*z}\leq u(t,n;\theta)
       \leq C_3(1+z)e^{-\mu_*z}
\end{equation}
for $t\geq T$, $\theta\in\T$ and $n\in\Z$ with
$0\leq z=n-b_*(t)\leq A\sqrt{1+t}$.
After $C_3$ is enlarged, the upper estimate holds for all
$t\geq0$, $\theta\in\T$ and $n\in\Z$ with $z=n-b_*(t)\geq0$.
\item For a nonempty family $\mathcal U$ of initial sequences
$u_0:\Z\to[0,1]$ with $M_{\mathcal U}<\infty$ and
$m_{\mathcal U}>0$, the constants and time thresholds in
\textup{(i)} and \textup{(ii)} may be chosen uniformly for
$u_0\in\mathcal U$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:r6-log-reaction-levels}
Under the assumptions of Theorem~\ref{thm:r6-log-reaction-displacement},
the conclusions of Corollaries~\ref{cor:r6-small-level-position-part},
\ref{cor:r6-small-level-arrival}, and~\ref{cor:r6-polynomial-small-levels}
hold for the solution of \eqref{eq:weak-kpp-equation}.
For a family with $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$,
the constants and time thresholds are common to all its initial sequences.
\end{corollary}

\begin{corollary}\label{cor:r6-power-reaction-leading-edge}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}. Let $f$ satisfy the weak
KPP conditions \eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization},
and let $u$ solve \eqref{eq:weak-kpp-equation} from
$u_0:\Z\to[0,1]$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every initial sequence with $M_{*,1}(u_0)<\infty$, the
upper bound \eqref{eq:r6-leading-upper} holds with the same constant depending on $V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections} as for the logistic equation.
If there is $J\in\Z$ such that $u_0(n)=0$ for $n\geq J$,
the Gaussian upper estimate
\eqref{eq:r6-leading-gaussian-upper} also holds, with constants
depending only on $V,\alpha,E_*$, the bound in
\eqref{eq:curved-bounded-corrections}, and $J$.

\item Suppose in addition that \eqref{eq:rx-power-assumption} holds for some $\nu>0$.
For every fixed nonzero initial sequence, the lower bound
\eqref{eq:r6-leading-lower} holds, with constants that may
also depend on $f,\nu,C_1$. If $M_{*,1}(u_0)<\infty$, the
small-level position formula \eqref{eq:r6-small-level-position}
holds as well.
\end{enumerate}
\end{corollary}

Under \eqref{eq:rx-power-assumption}, an eventual upper position
bound also characterises the finiteness of $M_{*,1}(u_0)$.
The family statement below includes this criterion for a single datum.

\begin{proposition}\label{prop:rx-moment-criteria}\label{cor:rx-uniform-initial-families}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}.
Let $f$ satisfy \eqref{eq:weak-kpp-lipschitz}--
\eqref{eq:weak-kpp-linearization} and \eqref{eq:rx-power-assumption}
for some $\nu>0$. For each nonzero initial sequence
$u_0:\Z\to[0,1]$ and each $\theta\in\T$, let $u$ solve
\eqref{eq:weak-kpp-equation}.
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*)]
\item\label{item:rx-family-moment-criteria}
For a nonempty family $\mathcal U$ of such initial sequences,
define $M_{\mathcal U}$ and $m_{\mathcal U}$ by
\eqref{eq:critical-family-moments}. Then
$M_{\mathcal U}<\infty$ is equivalent to the common upper
estimate \eqref{eq:uniform-family-one-sided-test}.
The conditions $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$
are equivalent to \eqref{eq:uniform-family-two-sided-test}.
When both moment bounds hold, the estimates
\eqref{eq:rx-theorem-region}--\eqref{eq:rx-theorem-arrival}
are uniform for $u_0\in\mathcal U$, as well as for the phases
and levels specified in Theorem~\ref{thm:rx-general-logarithmic}.

\item\label{prop:rx-exact-moment}
For a fixed nonzero initial sequence, $M_{*,1}(u_0)<\infty$
if and only if there are $\theta_0\in\T$,
$\eta_0\in(0,1)$, $C_1\geq0$ and $T_1\geq0$ such that
\begin{equation}\label{eq:rx-one-level-eventual-bound}
 X_{\eta_0}^+(t;\theta_0)\leq b_*(t)+C_1
 \quad\text{for }t\geq T_1.
\end{equation}
\end{enumerate}
\end{proposition}

Fix $a_0>0$ and $p\in(0,2)$, and let $\lambda_0,c_0$
be the parameters in \eqref{eq:hom-parameters}. Define
\begin{equation}\label{eq:r6-algebraic-reaction}
 f_p(0)=0,\qquad
 f_p(s)=a_0s\left[1-(1+\log(1/s))^{-p}\right]
 \quad\text{for }0<s\leq1.
\end{equation}
Set $\gamma_p=(2-p)/(2+p)\in(0,1)$, and define
\begin{equation}\label{eq:r6-algebraic-envelope}
 B_{\lambda_0}(u_0):=\sup_{n\in\Z}e^{\lambda_0 n}u_0(n)\in[0,\infty]
 \quad\text{for }u_0:\Z\to[0,1].
\end{equation}

\begin{proposition}\label{prop:r6-log-reaction-algebraic-obstruction}
There is $C_1>0$, depending only on $a_0,p$, such that the
following conclusion holds. For every fixed nonzero
$u_0:\Z\to[0,1]$ with $B_{\lambda_0}(u_0)<\infty$,
let $u$ solve $u_t=\Delta u+f_p(u)$ for $t>0$, $n\in\Z$,
with $u(0,n)=u_0(n)$. Then
\begin{equation}\label{eq:r6-algebraic-vanishing}
 \lim_{t\to\infty}
 \sup_{\substack{n\in\Z\\n\geq c_0t-C_1t^{\gamma_p}}}u(t,n)=0.
\end{equation}
For every $\delta\in(0,1/2)$, its rightmost level sites and
first arrival times consequently satisfy
\begin{gather}
 \liminf_{t\to\infty}\inf_{\eta\in I_\delta}
 \frac{c_0t-X_\eta^+(t)}{t^{\gamma_p}}\geq C_1,
 \label{eq:r6-algebraic-position}\\
 \liminf_{N\to\infty}\inf_{\eta\in I_\delta}
 \frac{\tau_\eta(N)-N/c_0}{N^{\gamma_p}}
 \geq\frac{C_1}{c_0^{1+\gamma_p}}.
 \label{eq:r6-algebraic-arrival}
\end{gather}
The convergence in \eqref{eq:r6-algebraic-vanishing} is uniform
over every family $\mathcal U$ with
$\sup_{u_0\in\mathcal U}B_{\lambda_0}(u_0)<\infty$. In particular, the conclusions apply to
every initial sequence satisfying \eqref{eq:data} and to every
nonzero initial sequence with $M_{*,1}(u_0)<\infty$, where
the moment in \eqref{eq:critical-first-moment} is evaluated with
$\mu_*=\lambda_0$.
\end{proposition}

Under \eqref{eq:r6-log-reaction-assumption} with $p>2$,
Theorem~\ref{thm:r6-log-reaction-displacement} gives the logarithmic
displacement for nonzero $u_0:\Z\to[0,1]$ with $M_{*,1}(u_0)<\infty$
and for $V,\alpha,E_*$ satisfying the assumptions of that theorem. For the homogeneous model
\eqref{eq:r6-algebraic-reaction} with $0<p<2$,
Proposition~\ref{prop:r6-log-reaction-algebraic-obstruction}
gives an algebraic lower bound on the delay. For the same model
formula at $p=2$ and a nonzero datum satisfying \eqref{eq:data},
a concrete question is to determine the asymptotic size and leading
coefficient of $c_0t-X_\eta^+(t)$ for each fixed $\eta\in(0,1)$.

Energy derivatives keep the
potential, frequency, and phase fixed. Constants denoted by $C_j$ are
positive unless another sign is specified; their dependence is stated
where they are introduced. Their values may change when an estimate
is enlarged within the same proof.

\section{Positive spectral solutions}\label{sec:spectral}

Let $a(n)=V(\theta+n\alpha)$, where $V\in C(\T;\R)$ and
$\alpha\notin\Q$, and let $\mathcal L_\theta$ be the operator in
\eqref{eq:linear-op}. We construct its positive solution that decays at
$+\infty$ directly from a half-line resolvent. The construction also
gives the energy derivatives needed in the parabolic estimates.
Throughout this section the estimates are uniform in $\theta\in\T$
and in $E$ on each compact subinterval of $(\lambda_1(V),\infty)$.
The assumption $\min_\T V>0$ will be stated explicitly when the
spectral quotient is minimised.

\subsection{Resolvents on the line and the half-line}

\begin{lemma}\label{lem:spectral-top}
The operator $\mathcal L_\theta$ is bounded and self-adjoint on
$\ell^2(\Z)$, and
\begin{equation}\label{eq:spectrum-bounds}
 \min_{\T}V-4\leq\inf\spec(\mathcal L_\theta)
 \leq\lambda_1(V)\leq\max_{\T}V.
\end{equation}
Its spectral maximum $\lambda_1(V)$ is independent of $\theta$, and
$\lambda_1(V)\geq\min_{\T}V$. Every Dirichlet restriction to an interval
has spectral maximum at most $\lambda_1(V)$.
\end{lemma}

\begin{proof}
The two shifts are adjoints of each other, and the multiplication operator
by $V(\theta+n\alpha)$ is real and bounded. For a finitely supported
sequence $v$,
\begin{equation}\label{eq:quadratic}
 \langle\mathcal L_\theta v,v\rangle
 =-\sum_{n\in\Z}|v(n+1)-v(n)|^2
   +\sum_{n\in\Z}V(\theta+n\alpha)|v(n)|^2.
\end{equation}
Since $\sum_n|v(n+1)-v(n)|^2\leq4\sum_n|v(n)|^2$,
\eqref{eq:quadratic} bounds the Rayleigh quotient between
$\min_\T V-4$ and $\max_\T V$. The operator is defined on all of
$\ell^2(\Z)$ and is symmetric there, so it is self-adjoint. By density
of finitely supported sequences, its spectral endpoints satisfy
\eqref{eq:spectrum-bounds}, and
\[
 \lambda_1(\theta)=
 \sup_{\substack{v\in\ell^2(\Z)\\\|v\|_2=1}}
                     \langle\mathcal L_\theta v,v\rangle.
\]

The map $\theta\mapsto\mathcal L_\theta$ is continuous in operator norm,
since
\[
 \norm{\mathcal L_\theta-\mathcal L_\vartheta}
 \leq\sup_{x\in\T}|V(x+\theta)-V(x+\vartheta)|.
\]
The Rayleigh characterisation gives
$|\lambda_1(\theta)-\lambda_1(\vartheta)|
\leq\|\mathcal L_\theta-\mathcal L_\vartheta\|$.
For $k\in\Z$, define the unitary shift by $(U_kv)(n)=v(n+k)$.
A direct substitution shows that
$U_k\mathcal L_\theta U_k^{-1}=\mathcal L_{\theta+k\alpha}$.
Thus $\lambda_1(\theta+k\alpha)=\lambda_1(\theta)$ for every
$k\in\Z$. The orbit of the irrational rotation is dense in
$\T$, so continuity proves that $\lambda_1(\theta)$ has a common
value, denoted by $\lambda_1(V)$.

For $v_N=\mathbf1_{[-N,N]}$, the first term in \eqref{eq:quadratic} is
$-2$, and $\norm{v_N}_2^2=2N+1$. Consequently
$\lambda_1(V)\geq\min V-2/(2N+1)$. Let $N\to\infty$. Finally, extending a
Dirichlet test sequence by zero preserves its Rayleigh quotient in the
full-line operator. The variational bound for every restriction follows.
\end{proof}

Let $I$ be $\Z$, a finite interval, or a half-line of integers, and let
$B_I$ be the Dirichlet restriction of $\mathcal L_\theta$ to $I$. For
$E>\lambda_1(V)$, set $R_I(E)=(E-B_I)^{-1}$.

\begin{lemma}\label{lem:green}
Put $\delta=E-\lambda_1(V)>0$. The resolvent $R_I(E)$ has strictly positive
matrix entries between any two sites in the same interval. There are
$\gamma>0$ and $C_1>0$, independent of $I$ and $\theta$, such that
\begin{equation}\label{eq:green-decay}
 0<R_I(E;n,m)\leq C_1 e^{-\gamma|n-m|}\quad\text{for }n,m\in I.
\end{equation}
The diagonal entries are bounded below by a positive constant independent
of $I,\theta,n$.
\end{lemma}

\begin{proof}
Choose $b>0$ so large that $B_I+b\Id$ is a nonnegative self-adjoint
operator and all its matrix entries are nonnegative. A choice depending
only on $4+\norm{V}_\infty$ suffices. Since
$\norm{B_I+b\Id}\leq\lambda_1(V)+b<E+b$, the Neumann series
\begin{equation}\label{eq:positive-series}
 R_I(E)=\frac1{E+b}\sum_{j=0}^\infty
       \left(\frac{B_I+b\Id}{E+b}\right)^j
\end{equation}
converges in operator norm. All terms have nonnegative entries. The term
corresponding to a nearest-neighbour path from $m$ to $n$ is positive.
The term $j=0$ also gives $R_I(E;n,n)\geq1/(E+b)$.

To obtain a decay bound uniform in the interval $I$, we conjugate
$B_I$ by a bounded exponential weight. Fix $m\in I$ and $K\geq1$, and put
$f_K(n)=\min\{|n-m|,K\}$. Multiplication by $e^{\gamma f_K(n)}$ defines a
bounded invertible operator $W_K$. Adjacent values of $f_K$ differ by at
most one. Therefore
\[
 \norm{W_KB_IW_K^{-1}-B_I}\leq2(e^\gamma-1).
\]
For example, the right-hand side bounds both the row sums and the column
sums of the difference, and hence its $\ell^2$ operator norm. Choose
$\gamma>0$ so that $2(e^\gamma-1)\leq\delta/2$. The resolvent identity and
$\norm{(E-B_I)^{-1}}\leq1/\delta$ give
\[
 \norm{(E-W_KB_IW_K^{-1})^{-1}}\leq2/\delta.
\]
Since this inverse equals $W_KR_I(E)W_K^{-1}$, its $(n,m)$ entry is
$e^{\gamma f_K(n)}R_I(E;n,m)$. Taking $K\geq|n-m|$ therefore gives
\eqref{eq:green-decay} with $C_1=2/\delta$. Every operator in this
argument acts on $\ell^2(I)$ through a bounded weight. The estimate
is independent of the truncation index $K$, which permits this choice
separately for each pair $(n,m)$.
\end{proof}

For $n\in\Z$, write $B_n^+$ for the Dirichlet restriction to
$\{n+1,n+2,\ldots\}$, and define
\begin{equation}\label{eq:ratio-resolvent}
 r_E(n;\theta)=
 \left\langle\delta_{n+1},(E-B_n^+)^{-1}\delta_{n+1}\right\rangle.
\end{equation}
Here $\delta_{n+1}$ is viewed as a vector in
$\ell^2(\{n+1,n+2,\ldots\})$. In particular,
$r_E(n;\theta)>0$. Formula \eqref{eq:ratio-resolvent} fixes the sign
convention for the half-line resolvent; the associated Jacobi-operator
identities are developed in \cite[Section~2.1]{Teschl}.

\begin{lemma}\label{lem:ratios}
The ratios in \eqref{eq:ratio-resolvent} obey
\begin{equation}\label{eq:riccati}
 \frac1{r_E(n;\theta)}
 =E+2-V(\theta+(n+1)\alpha)-r_E(n+1;\theta).
\end{equation}
They are bounded above and below by positive constants. For $k\geq1$,
\begin{equation}\label{eq:product-green}
 \prod_{j=0}^{k-1}r_E(n+j;\theta)
 = (E-B_n^+)^{-1}(n+k,n+1)
 \leq C_1 e^{-\gamma(k-1)}.
\end{equation}
There is a continuous function $r_E:\T\to(0,\infty)$ such that
$r_E(n;\theta)=r_E(\theta+n\alpha)$.
\end{lemma}

\begin{proof}
Separate the first site of $B_n^+$ from the remaining half-line. The
Schur complement of $E-B_{n+1}^+$ is
$E+2-V(\theta+(n+1)\alpha)-r_E(n+1;\theta)$.
This gives \eqref{eq:riccati}. The same block inversion gives, for
$k\geq2$,
\[
 (E-B_n^+)^{-1}(n+k,n+1)
 =r_E(n;\theta)(E-B_{n+1}^+)^{-1}(n+k,n+2).
\]
Iteration proves the product identity; the case $k=1$ is the definition.
Its bound and the bounds on $r_E$ follow from Lemma~\ref{lem:green} and
$\norm{R_I(E)}\leq1/\delta$, where $\delta=E-\lambda_1(V)$.

Translate the half-line to $\{1,2,\ldots\}$. The coefficient is then
$V(\theta+n\alpha+j\alpha)$ at site $j$. This proves the covariance
$r_E(n;\theta)=r_E(0;\theta+n\alpha)$. The resolvent identity implies
continuity in $\theta$, uniformly in the site, because the coefficient
is uniformly continuous on $\T$. We use $r_E(\vartheta)$ to denote
$r_E(0;\vartheta)$.
\end{proof}

\subsection{The exponent and its derivatives}

Set $\sigma_E(\theta)=-\log r_E(\theta)$. Define signed sums by
\begin{equation}\label{eq:signed-sum}
 S_E(n;\theta)=
 \begin{cases}
 \displaystyle\sum_{j=0}^{n-1}\sigma_E(\theta+j\alpha),&\text{for }n\geq1,\\
 0,&\text{for }n=0,\\
 \displaystyle-\sum_{j=n}^{-1}\sigma_E(\theta+j\alpha),&\text{for }n\leq-1.
 \end{cases}
\end{equation}
This convention ensures
$S_E(n+1;\theta)-S_E(n;\theta)=\sigma_E(\theta+n\alpha)$ for every
integer $n$. Let $\phi_E(n;\theta)=e^{-S_E(n;\theta)}$.

\begin{lemma}\label{lem:positive-mode}
The function $\phi_E$ is the unique solution with
$\phi_E(0;\theta)=1$ of
\begin{equation}\label{eq:mode-equation}
 \mathcal L_\theta\phi_E=E\phi_E,\qquad
 \lim_{n\to\infty}\phi_E(n;\theta)=0.
\end{equation}
It is positive on $\Z$ and grows to infinity as $n\to-\infty$. Moreover,
there is $C_1<\infty$ such that
\begin{equation}\label{eq:uniform-tail}
 \frac{\phi_E(n+k;\theta)}{\phi_E(n;\theta)}
 \leq C_1e^{-\gamma k}\quad\text{for }k\geq0,\ n\in\Z.
\end{equation}
\end{lemma}

\begin{proof}
By definition,
$\phi_E(n+1;\theta)/\phi_E(n;\theta)=r_E(n;\theta)$.
Equation \eqref{eq:riccati}, with $n$ replaced by $n-1$, gives
\[
 r_E(n;\theta)+\frac1{r_E(n-1;\theta)}-2
          +V(\theta+n\alpha)=E,
\]
which proves the difference equation at every integer, including zero.
The product estimate \eqref{eq:product-green} proves
\eqref{eq:uniform-tail}, after increasing $C_1$ to cover $k=0$.
Taking $n=0$ gives decay at the right. Taking $n=-k$ gives
$1/\phi_E(-k;\theta)\leq C_1e^{-\gamma k}$, hence growth at the left.

For uniqueness, the restriction of a normalised decaying solution to
$\{1,2,\ldots\}$ solves
$(E-B_0^+)v=\delta_1$. Such a solution is bounded. The difference $w$ of two bounded solutions has zero boundary value
at zero and solves $(E-B_0^+)w=0$. Fix $j\geq1$ and $M\geq j$.
On the finite interval $\{1,\ldots,M\}$, the restriction of $w$
satisfies
$(E-B_{[1,M]})w=w(M+1)\delta_M$.
The inverse on this interval is defined by Lemma~\ref{lem:green}; hence
\[
 |w(j)|\leq |w(M+1)|\,(E-B_{[1,M]})^{-1}(j,M)
 \leq C_1\norm{w}_\infty e^{-\gamma(M-j)}.
\]
Letting $M\to\infty$ gives $w(j)=0$. Since $j$ was arbitrary,
the normalised decaying solution is unique on the positive half-line.
The equation at zero determines its value at $-1$, and the recurrence
then determines every further value on the negative half-line. This
proves uniqueness on $\Z$.
\end{proof}

\begin{lemma}\label{lem:mean}
For $g\in C(\T)$,
\begin{equation}\label{eq:uniform-mean}
 \frac1N\sum_{j=0}^{N-1}g(\theta+j\alpha)
 \to\int_{\T}g(\vartheta)\dd\vartheta
 \quad\text{as }N\to\infty,
\end{equation}
uniformly in $\theta$. Consequently
\begin{equation}\label{eq:mu-mean}
 \mu_V(E)=\int_{\T}\sigma_E(\vartheta)\dd\vartheta>0,
 \qquad S_E(n;\theta)=\mu_V(E)n+o(|n|)
\end{equation}
uniformly in $\theta$ as $n\to\pm\infty$.
\end{lemma}

\begin{proof}
For $g(\theta)=e^{2\pi i\ell\theta}$ with $\ell\neq0$,
\[
 \left|\frac1N\sum_{j=0}^{N-1}e^{2\pi i\ell(\theta+j\alpha)}\right|
 \leq\frac{2}{N|1-e^{2\pi i\ell\alpha}|}\to0.
\]
The convergence is uniform in $\theta$, since the factor depending on
$\theta$ has modulus one. A trigonometric polynomial is a finite sum of
these functions and a constant. Uniform approximation of a continuous
periodic function by trigonometric polynomials proves
\eqref{eq:uniform-mean}. To obtain this approximation, convolve $g$
with the Fej\'er kernels. These kernels are nonnegative, have integral
one, and their integrals outside any fixed neighborhood of zero tend to
zero. Uniform continuity of $g$ then gives uniform convergence of the
convolutions.

Apply this result to $\sigma_E$. For $n=-N<0$, the signed-sum definition gives
$S_E(-N;\theta)=-S_E(N;\theta-N\alpha)$.
The convergence for negative integers therefore follows from the same
uniform averaging estimate. Finally,
\eqref{eq:uniform-tail} gives
$S_E(N;\theta)\geq\gamma N-\log C_1$. Dividing by $N$ proves
$\mu_V(E)\geq\gamma>0$.
\end{proof}

\begin{lemma}\label{lem:lyapunov}
The number $\mu_V(E)$ in \eqref{eq:mu-mean} is the Lyapunov exponent of
the transfer matrices
\begin{equation}\label{eq:transfer}
 A_E(\theta)=
 \begin{pmatrix}E+2-V(\theta)&-1\\1&0\end{pmatrix}.
\end{equation}
More precisely, with
$A_E^{(N)}(\theta)=A_E(\theta+(N-1)\alpha)\cdots A_E(\theta)$,
\[
 \frac1N\log\norm{A_E^{(N)}(\theta)}\to\mu_V(E)
 \quad\text{as }N\to\infty,\ \text{uniformly for }\theta\in\T.
\]
\end{lemma}

\begin{proof}
Let $\phi_E^-(\cdot;\theta)$ denote the positive solution that decays at
$-\infty$, constructed by the same half-line method. Define
$\ell_E(n;\theta)=\phi_E^-(n-1;\theta)/\phi_E^-(n;\theta)$ for $n\in\Z$.
These ratios and their reciprocals are uniformly bounded. Splitting the
full line at $n$ gives the diagonal Green formula
\begin{equation}\label{eq:diagonal-full}
 (E-\mathcal L_\theta)^{-1}(n,n)
 =\frac1{E+2-V(\theta+n\alpha)-r_E(n;\theta)-\ell_E(n;\theta)}.
\end{equation}
The denominator is positive and is at least
$\delta=E-\lambda_1(V)$, because the diagonal resolvent is at most
$1/\delta$.

Let $P_n$ be the matrix whose columns are
\[
 \begin{pmatrix}1\\1/r_E(n-1;\theta)\end{pmatrix},
 \qquad
 \begin{pmatrix}1\\\ell_E(n;\theta)\end{pmatrix}.
\]
By \eqref{eq:riccati} and \eqref{eq:diagonal-full},
$|\det P_n|\geq\delta$. Thus $P_n$ and $P_n^{-1}$ are uniformly bounded.
By \eqref{eq:mode-equation} and
$\phi_E(n+1;\theta)=r_E(n;\theta)\phi_E(n;\theta)$, the transfer
matrix maps the first column of $P_n$ to $r_E(n;\theta)$ times
the first column of $P_{n+1}$. The recurrence for $\phi_E^-$ gives
\[
 A_E(\theta+n\alpha)
       \begin{pmatrix}1\\\ell_E(n;\theta)\end{pmatrix}
 =\frac{\phi_E^-(n+1;\theta)}{\phi_E^-(n;\theta)}
       \begin{pmatrix}1\\\ell_E(n+1;\theta)\end{pmatrix}
 \text{ for }n\in\Z.
\]
Both scalar factors are positive. Multiplication of these identities
from $n=0$ to $n=N-1$ yields
\[
 A_E^{(N)}(\theta)P_0=P_N
       \begin{pmatrix}p_N&0\\0&q_N\end{pmatrix},
 \qquad p_N=\prod_{j=0}^{N-1}r_E(j;\theta)=e^{-S_E(N;\theta)}.
\]
Since each transfer matrix has determinant one,
$p_Nq_N=\det P_0/\det P_N$. The latter ratio is bounded above and below
by positive constants. Equation \eqref{eq:uniform-tail} gives
$p_N\leq C_1e^{-\gamma N}$, so the norm of the product of transfer
matrices is comparable to $p_N^{-1}$ for large $N$, with phase-independent
constants. Divide its logarithm by $N$ and apply Lemma~\ref{lem:mean}.
\end{proof}

\begin{lemma}\label{lem:concavity}
The function $\mu_V$ belongs to $C^2((\lambda_1(V),\infty))$ and satisfies
\begin{equation}\label{eq:strict-concavity}
 \mu_V'(E)>0,\qquad \mu_V''(E)<0
 \quad\text{for }E>\lambda_1(V).
\end{equation}
Adding a constant $d$ to $V$ gives
\begin{equation}\label{eq:shift-spectral}
 \lambda_1(V+d)=\lambda_1(V)+d,\qquad
 \mu_{V+d}(E+d)=\mu_V(E),
\end{equation}
for $d\in\R$ and $E>\lambda_1(V)$.
\end{lemma}

\begin{proof}
The resolvent and its first two derivatives depend continuously on
$(E,\theta)$ in operator norm, locally uniformly for $E>\lambda_1(V)$.
In the notation of \eqref{eq:ratio-resolvent}, write $R=(E-B_0^+)^{-1}$,
$e=\delta_1$, and $m_j=\langle e,R^je\rangle$ for $j=1,2,3$.
The operator $R$ is positive definite. Resolvent differentiation gives
$r_E=m_1$, $\partial_Er_E=-m_2$, and
$\partial_E^2r_E=2m_3$. Hence
\begin{equation}\label{eq:sigma-derivatives}
 \partial_E\sigma_E=\frac{m_2}{m_1}>0,
 \qquad
 \partial_E^2\sigma_E=\frac{m_2^2}{m_1^2}-\frac{2m_3}{m_1}.
\end{equation}
Cauchy--Schwarz applied to $R^{1/2}e$ and $R^{3/2}e$ yields
$m_2^2\leq m_1m_3$. It follows that
\[
 \partial_E^2\sigma_E\leq-\frac{m_2^2}{m_1^2}<0.
\]
For a compact energy interval, the resolvent norm is uniformly bounded
and $m_1=r_E$ has a positive lower bound. Consequently the two
expressions in \eqref{eq:sigma-derivatives} are continuous and uniformly
bounded in the phase and energy. Differentiation under the integral in
\eqref{eq:mu-mean} is therefore justified by uniform convergence of the
difference quotients. Integrating the strict inequalities gives
\eqref{eq:strict-concavity}. Finally,
$\mathcal L_{V+d}=\mathcal L_V+d\Id$, and the same equality holds for
every half-line restriction. Both identities in \eqref{eq:shift-spectral}
follow directly.
\end{proof}

\begin{lemma}\label{lem:minimizer}
Assume $\min V>0$. If $E_*>\lambda_1(V)$ satisfies
\begin{equation}\label{eq:critical-relation}
 E_*\mu_V'(E_*)=\mu_V(E_*),
\end{equation}
then $E_*$ is the unique minimiser of $E/\mu_V(E)$ on
$(\lambda_1(V),\infty)$. Moreover,
\begin{equation}\label{eq:endpoint-gap}
 \frac{E_*}{\mu_V(E_*)}
 <\lim_{E\downarrow\lambda_1(V)}\frac{E}{\mu_V(E)},
\end{equation}
where the limit may be infinite.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:spectral-top}, $E>\lambda_1(V)\geq\min V>0$ on the
whole interval. Define $G(E)=\mu_V(E)-E\mu_V'(E)$. Then
$G'(E)=-E\mu_V''(E)>0$ by Lemma~\ref{lem:concavity}. Since $G(E_*)=0$,
\[
 \frac{\mathrm d}{\mathrm dE}\frac{E}{\mu_V(E)}
 =\frac{G(E)}{\mu_V(E)^2}
\]
is negative to the left of $E_*$ and positive to its right. It follows that $E/\mu_V(E)$ is strictly decreasing on
$(\lambda_1(V),E_*)$ and strictly increasing on $(E_*,\infty)$.
Thus $E_*$ is the unique global minimiser. For any fixed
$E_1\in(\lambda_1(V),E_*)$, the endpoint limit is at least
$E_1/\mu_V(E_1)>E_*/\mu_V(E_*)$. The limit exists by this monotonicity,
which also proves \eqref{eq:endpoint-gap}.
\end{proof}

\section{Kernel estimates and comparison}\label{sec:comparison}\label{sec:parabolic}
\subsection{Comparison and local invasion}

Throughout this subsection, let $a:\Z\to\R$ satisfy
\begin{equation}\label{eq:positive-a}
 0<a_-\leq a(n)\leq a_+<\infty
 \text{ for }n\in\Z.
\end{equation}
We use the discrete Laplacian $\Delta$ defined in Section~\ref{sec:intro}.
A bounded subsolution is continuous in time, locally absolutely
continuous at each site, and satisfies the differential inequality
associated with \eqref{eq:main} for almost every time. A bounded
supersolution satisfies the reverse differential inequality.
Boundedness is understood uniformly in the lattice site on each
bounded time interval.

\begin{lemma}\label{lem:comparison}
For every initial sequence $0\leq u_0\leq1$, problem \eqref{eq:main}
has a unique global solution with $0\leq u(t,n)\leq1$ for
$t\geq0$ and $n\in\Z$. The map $t\mapsto u(t,\cdot)$ belongs to
$C^1([0,\infty);\ell^\infty(\Z))$. Bounded subsolutions and
supersolutions preserve their initial order. If $u_0\not\equiv0$,
then $u(t,n)>0$ for $t>0$ and $n\in\Z$. If also
$u_0\not\equiv1$, then $u(t,n)<1$ for $t>0$ and $n\in\Z$.
\end{lemma}

\begin{proof}
The map $v\mapsto\Delta v+av(1-v)$ is locally Lipschitz on
$\ell^\infty(\Z)$. The integral equation therefore has a unique
local solution by the contraction principle. To establish comparison,
let $w$ be the difference of a supersolution and a subsolution, and
fix a bounded time interval $[0,T]$. The differential inequalities give
\[
 \partial_t w(t,n)\geq w(t,n+1)+w(t,n-1)+b(t,n)w(t,n)
 \text{ for }n\in\Z\text{ and almost every }t\in[0,T],
\]
where $b$ is bounded. Choose $C_1>0$ so that $b+C_1\geq0$,
and set $q(t)=\sup_{n\in\Z}(e^{C_1t}w(t,n))_-$, where
$x_-:=\max\{-x,0\}$ for $x\in\R$. Integrating the differential
inequality at each site and using $w(0,n)\geq0$ yields
\[
 q(t)\leq C_2\int_0^t q(s)\dd s
 \text{ for }t\in[0,T],
\]
with $C_2=2+\|b+C_1\|_\infty$. The function $q$ is bounded and
measurable, so Gronwall's inequality gives $q=0$. This proves
comparison, including for the locally absolutely continuous functions
in the statement.

The constant solutions zero and one now give $0\leq u\leq1$.
This bound allows continuation for every nonnegative time. The local
integral equation gives uniqueness and continuous differentiability
with values in $\ell^\infty(\Z)$.

Suppose $u_0(m)>0$ at some $m\in\Z$. Since the reaction is
nonnegative on $[0,1]$, comparison with the discrete heat equation gives
\[
 u(t,n)\geq e^{-2t}\frac{t^{|n-m|}}{|n-m|!}\,u_0(m)>0
 \text{ for }t>0,\ n\in\Z.
\]
The displayed heat-kernel term is the contribution of a shortest
nearest-neighbour path in the exponential series of the adjacency
operator. For the upper inequality, define $v=1-u$. Its equation is
\[
 \partial_t v(t,n)=\Delta v(t,n)-a(n)u(t,n)v(t,n)
 \text{ for }t\geq0,\ n\in\Z.
\]
Thus $v_t\geq\Delta v-a_+v$. If $v(0,m)>0$ at one site, the
same heat-kernel comparison gives $v(t,n)>0$ for every $t>0$ and
$n\in\Z$, as required.
\end{proof}

\begin{lemma}\label{lem:local-invasion}
For every nonzero datum $0\leq u_0\leq1$, the solution of
\eqref{eq:main} satisfies
\[
 \lim_{t\to\infty}u(t,n)=1
 \text{ for }n\in\Z.
\]
The convergence is uniform on every finite subset of $\Z$.
\end{lemma}

\begin{proof}
Fix $n_0\in\Z$. For an integer $N\geq1$, define
\[
 e_N(n)=
 \begin{cases}
  \displaystyle\cos\frac{\pi(n-n_0)}{2(N+1)},&\text{for }|n-n_0|\leq N,\\
  0,&\text{for }|n-n_0|>N,
 \end{cases}
 \qquad
 \nu_N=2-2\cos\frac{\pi}{2(N+1)}
 \text{ for }n\in\Z.
\]
Then $0\leq e_N\leq1$ and $\Delta e_N=-\nu_N e_N$ at the
sites $|n-n_0|\leq N$. Choose $N$ so large that $\nu_N<a_-$,
and fix $t_0>0$. By Lemma~\ref{lem:comparison}, the finitely many
ratios $u(t_0,n)/e_N(n)$ on this interval have a positive minimum.
Consequently there is $q_0\in(0,1-\nu_N/a_-)$ such that
$q_0e_N(n)\leq u(t_0,n)$ for every $n\in\Z$.

Let $q$ solve
\[
 q'(s)=(a_--\nu_N)q(s)-a_-q(s)^2
 \text{ for }s\geq0,\qquad q(0)=q_0.
\]
Its values lie in $(0,1-\nu_N/a_-)$ and tend to
$1-\nu_N/a_-$ as $s\to\infty$. Define
$v(t,n)=q(t-t_0)e_N(n)$ for $t\geq t_0$ and $n\in\Z$.
At each site $|n-n_0|\leq N$, the eigenfunction identity and
$0\leq e_N\leq1$ give
\[
 \Delta v(t,n)+a(n)v(t,n)(1-v(t,n))
 \geq e_N(n)\big((a_--\nu_N)q(t-t_0)-a_-q(t-t_0)^2\big)
 \text{ for }t\geq t_0.
\]
At all other sites, $v=0$ and $\Delta v\geq0$. Hence $v$ is a
subsolution, and Lemma~\ref{lem:comparison} implies
$u(t,n_0)\geq q(t-t_0)$ for $t\geq t_0$. It follows that
\[
 \liminf_{t\to\infty}u(t,n_0)\geq1-\nu_N/a_-.
\]
Letting $N\to\infty$ and using $u\leq1$ proves convergence at
$n_0$. Applying this conclusion to each member of a finite set proves
the asserted uniformity.
\end{proof}

\begin{lemma}\label{lem:uniform-amplification}
For every $\eta,\vartheta\in(0,1)$ and $a_->0$, there is
$T>0$, depending only on $\eta,\vartheta,a_-$, with the following
property. If $u$ is a solution of \eqref{eq:main} with values in $[0,1]$ and coefficients
satisfying \eqref{eq:positive-a}, then
\begin{equation}\label{eq:uniform-amplification}
 u(s,m)\geq\eta
 \quad\Longrightarrow\quad
 u(s+t,m)\geq\vartheta
 \text{ for }s\geq0,\ t\geq T,\ m\in\Z.
\end{equation}
\end{lemma}

\begin{proof}
Let $v$ solve the constant-coefficient logistic equation with reaction
$a_-v(1-v)$ and initial datum $\eta\delta_0$.
Lemma~\ref{lem:local-invasion} gives $v(t,0)\to1$, so there is
$T>0$ such that $v(t,0)\geq\vartheta$ for every $t\geq T$.
Since $a_-v(1-v)\leq a(n)v(1-v)$ on $[0,1]$, the function
$v(t,n-m)$ is a subsolution for $u(s+t,n)$. Their initial values
are ordered by the hypothesis at $m$ and by nonnegativity at the
other sites. Lemma~\ref{lem:comparison} now gives
\eqref{eq:uniform-amplification}.
\end{proof}

The following estimate uses a bounded truncation of a positive spectral
solution.

\begin{lemma}\label{lem:spectral-super}
Let $E>0$ and $\phi:\Z\to(0,\infty)$ satisfy
$\mathcal L_a\phi=E\phi$. If $C_1>0$ and
$u_0(n)\leq C_1\phi(n)$ for $n\in\Z$, then
\begin{equation}\label{eq:comparison-mode}
 u(t,n)\leq\min\{1,C_1e^{Et}\phi(n)\}
 \text{ for }t\geq0,\ n\in\Z.
\end{equation}
If $\phi(n)\to\infty$ as $n\to-\infty$, every datum satisfying
\eqref{eq:data} admits such a finite constant $C_1$.
\end{lemma}

\begin{proof}
Define $v(t,n)=C_1e^{Et}\phi(n)$ and
$\overline u(t,n)=\min\{1,v(t,n)\}$ for $t\geq0$ and $n\in\Z$.
At a site where $v(t,n)<1$, the equation for $v$ and the inequalities
$\overline u(t,n\pm1)\leq v(t,n\pm1)$ give
\[
 \partial_t\overline u(t,n)-\Delta\overline u(t,n)
       -a(n)\overline u(t,n)(1-\overline u(t,n))
 \geq a(n)v(t,n)^2\geq0.
\]
At a site where $v(t,n)>1$, one has $\overline u(t,n)=1$ and
$\Delta\overline u(t,n)\leq0$, which gives the same supersolution
inequality. For each fixed $n$, the function $v(\cdot,n)$ is strictly
increasing. Thus $\overline u(\cdot,n)$ is locally absolutely
continuous and satisfies the inequality almost everywhere. Applying
Lemma~\ref{lem:comparison} to the bounded function $\overline u$
proves \eqref{eq:comparison-mode}.

For the last assertion, let $J$ be as in \eqref{eq:data}.
Divergence at $-\infty$ and positivity on finite sets give
$\inf_{n<J}\phi(n)>0$. Taking
$C_1\geq(\inf_{n<J}\phi(n))^{-1}$ proves the required domination.
\end{proof}

\begin{lemma}\label{lem:level-finite}
Under \eqref{eq:positive-a} and \eqref{eq:data}, the solution satisfies
$u(t,n)\to0$ as $n\to\infty$, uniformly for $t$ in every bounded
time interval. For each $\eta\in(0,1)$, $X_\eta(t)$ is a finite
integer for all sufficiently large $t$, and $\tau_\eta(n)<\infty$
for every $n\in\Z$.
\end{lemma}

\begin{proof}
Fix $\lambda>0$ and set $E_+=2\cosh\lambda-2+a_+$. Then
$\mathcal L_a e^{-\lambda n}\leq E_+e^{-\lambda n}$ for
$n\in\Z$. A sufficiently large multiple of $e^{-\lambda n}$
dominates the datum in \eqref{eq:data}. The bounded truncation
argument in Lemma~\ref{lem:spectral-super} therefore gives
\[
 u(t,n)\leq C_1e^{E_+t-\lambda n}
 \text{ for }t\geq0,\ n\in\Z.
\]
This proves the uniform tail estimate on bounded time intervals.
By Lemma~\ref{lem:local-invasion}, $u(t,0)\geq\eta$ for all
sufficiently large $t$. At each such time, the superlevel set is a
nonempty subset of $\Z$ bounded above, so it has a largest element.
The same local convergence at each fixed site proves finiteness of
$\tau_\eta(n)$.
\end{proof}

For $0<\eta_1\leq\eta_2<1$, inclusion of the sets defining the
level positions and first arrivals gives
\begin{equation}\label{eq:level-order}
 X_{\eta_2}(t)\leq X_{\eta_1}(t),\qquad
 \tau_{\eta_1}(n)\leq\tau_{\eta_2}(n)
 \text{ for }n\in\Z
\end{equation}
at every time for which the displayed level positions are defined.
Consequently, for $\delta\in(0,1/2)$ and $\eta\in I_\delta$,
$X_{1-\delta}(t)\leq X_\eta(t)\leq X_\delta(t)$ whenever these
positions are defined, and
\mbox{$\tau_\delta(n)\leq\tau_\eta(n)\leq\tau_{1-\delta}(n)$} for $n\in\Z$.

\begin{proposition}\label{prop:large-sum-delay}
Assume \eqref{eq:positive-a}, and let $\phi:\Z\to(0,\infty)$
satisfy $\phi(0)=1$ and $\mathcal L_a\phi=E\phi$ for some
$E>0$. Suppose that, for some $C_1\geq1$,
\begin{equation}\label{eq:tail-mode}
 \phi(n)\to\infty\text{ as }n\to-\infty,\qquad
 \sup_{m\geq n}\phi(m)\leq C_1\phi(n)
 \text{ for }n\in\Z.
\end{equation}
Write $S(n)=-\log\phi(n)=\mu n+\chi(n)$ for $n\in\Z$, where
$\mu>0$ and $\chi(n)=o(n)$ as $n\to\infty$. Let integers
$N_k\to\infty$ satisfy
\begin{equation}\label{eq:large-chi}
 \frac{\chi(N_k)}{\log(N_k+2)}\to\infty
 \text{ as }k\to\infty.
\end{equation}
Put $c=E/\mu$ and
\begin{equation}\label{eq:times}
 t_k=\frac{\mu N_k+\chi(N_k)/2}{E}
 \text{ for all sufficiently large }k.
\end{equation}
For every solution with datum satisfying \eqref{eq:data}, there is
$C_2>0$ such that
\begin{equation}\label{eq:halfline-decay}
 \begin{aligned}
 \sup_{n\geq N_k}u(t_k,n)&\leq C_1C_2e^{-\chi(N_k)/2}\to0,\\
 ct_k-N_k&=\frac{\chi(N_k)}{2\mu}
 \end{aligned}
 \text{ as }k\to\infty.
\end{equation}
The constant $C_2$ may depend on the datum; the sequences $N_k$ and
$t_k$ are chosen from the spectral solution. In particular,
\[
 \liminf_{t\to\infty}\frac{X_\eta(t)-ct}{\log(t+2)}=-\infty
 \text{ for }\eta\in(0,1).
\]
\end{proposition}

\begin{proof}
Since $\chi(N_k)=o(N_k)$, equation \eqref{eq:times} gives
$t_k\sim N_k/c$ and $t_k\to\infty$. Choose $C_2$ so that
$u_0\leq C_2\phi$, as in Lemma~\ref{lem:spectral-super}. Applying
\eqref{eq:comparison-mode} and \eqref{eq:tail-mode} at $t_k$ gives
\[
 \sup_{n\geq N_k}u(t_k,n)
 \leq C_1C_2\exp\big(Et_k-S(N_k)\big)
 =C_1C_2e^{-\chi(N_k)/2}
 \text{ for all sufficiently large }k.
\]
The first assertion of \eqref{eq:halfline-decay} follows from
\eqref{eq:large-chi}; its second assertion follows directly from
\eqref{eq:times}. For fixed $\eta\in(0,1)$, these bounds imply
$X_\eta(t_k)\leq N_k-1$ for all sufficiently large $k$.
Since $\log(t_k+2)=\log(N_k+2)+O(1)$, we obtain
\[
 \frac{X_\eta(t_k)-ct_k}{\log(t_k+2)}
 \leq-\frac{\chi(N_k)}{2\mu\log(t_k+2)}
       -\frac1{\log(t_k+2)}\to-\infty
 \text{ as }k\to\infty,
\]
which proves the last assertion.
\end{proof}

\begin{proposition}\label{prop:alltime-spectral-delay}
Assume \eqref{eq:positive-a}. Let $E>0$ and
$\phi:\Z\to(0,\infty)$ satisfy $\mathcal L_a\phi=E\phi$ and
\eqref{eq:tail-mode}. Write
$S(n)=-\log\phi(n)=\mu n+\chi(n)$ for $n\in\Z$, where
$\mu>0$, and suppose that
\begin{equation}\label{eq:all-length-phase-growth}
 \chi(n)=o(n),\qquad
 \frac{\chi(n)}{\log(n+2)}\to\infty
 \text{ as }n\to\infty.
\end{equation}
Put $c=E/\mu$. For every solution of \eqref{eq:main} with datum
satisfying \eqref{eq:data},
\begin{equation}\label{eq:alltime-spectral-tail}
 \sup_{\substack{n\in\Z\\n\geq ct-R\log(t+2)}}u(t,n)\to0
 \text{ as }t\to\infty\text{ for every }R\geq0.
\end{equation}
Moreover, $(X_\eta(t)-ct)/\log(t+2)\to-\infty$ as $t\to\infty$,
uniformly for $\eta$ in every compact subinterval of $(0,1)$.
\end{proposition}

\begin{proof}
Fix $R\geq0$, and define
$n_R(t)=\lceil ct-R\log(t+2)\rceil$ for all sufficiently large
$t$. Then $n_R(t)/t\to c$ and
$\log(n_R(t)+2)/\log(t+2)\to1$. Choose $C_2>0$ with
$u_0\leq C_2\phi$. By Lemma~\ref{lem:spectral-super} and
\eqref{eq:tail-mode},
\begin{equation}\label{eq:alltime-tail-proof}
 \begin{split}
 \sup_{n\geq n_R(t)}u(t,n)
 &\leq C_1C_2\exp\big(Et-S(n_R(t))\big)\\
 &\leq C_1C_2\exp\big(\mu R\log(t+2)-\chi(n_R(t))\big)
 \end{split}
\end{equation}
for all sufficiently large $t$. By \eqref{eq:all-length-phase-growth},
we may increase the time threshold so that
$\chi(n_R(t))\geq(2\mu R+2)\log(n_R(t)+2)$ and
$\log(n_R(t)+2)\geq\tfrac12\log(t+2)$ throughout this range.
The right-hand side of \eqref{eq:alltime-tail-proof} is then at most
$C_1C_2/(t+2)$, proving \eqref{eq:alltime-spectral-tail}.

Fix $\delta\in(0,1/2)$. At every sufficiently large time the last
bound is less than $\delta$, and Lemma~\ref{lem:level-finite} makes
all the level positions in $I_\delta$ finite. Hence
\[
 X_\eta(t)\leq n_R(t)-1<ct-R\log(t+2)
 \text{ for }\eta\in I_\delta
\]
at each such time. Since $R$ is arbitrary, this proves the uniform
limit.
\end{proof}

Lemma~\ref{lem:spectral-super} also relates a logarithmic lower bound
for the level position to an upper bound for $\chi$.

\begin{proposition}\label{prop:necessary}
Assume \eqref{eq:positive-a}. Let $E>0$ and
$\phi:\Z\to(0,\infty)$ satisfy $\phi(0)=1$,
$\mathcal L_a\phi=E\phi$ and \eqref{eq:tail-mode} for some
$C_1\geq1$. Write $S(n)=-\log\phi(n)=\mu n+\chi(n)$ for
$n\in\Z$, where $\mu>0$ and $\chi(n)=o(n)$ as $n\to\infty$,
and set $c=E/\mu$. Suppose that one datum satisfying \eqref{eq:data}
and one level $\eta\in(0,1)$ satisfy, for some $\kappa,C_2\in\R$,
\begin{equation}\label{eq:assumed-log-lower}
 X_\eta(t)\geq ct-\kappa\log t-C_2
 \text{ for all sufficiently large }t.
\end{equation}
Then
\begin{equation}\label{eq:necessary-chi}
 \chi(n)\leq\mu\kappa\log(n+2)+O(1)
 \text{ as }n\to\infty.
\end{equation}
For every datum satisfying \eqref{eq:data} and every
$\eta\in(0,1)$, one also has
\begin{equation}\label{eq:tau-lower}
 \tau_\eta(n)\geq\frac{S(n)-\log(C_3/\eta)}{E}
 \text{ for all sufficiently large }n,
\end{equation}
where $C_3>0$ is any constant such that $u_0(n)\leq C_3\phi(n)$
for $n\in\Z$. Lemma~\ref{lem:spectral-super} supplies such a
constant.
\end{proposition}

\begin{proof}
Choose $C_3\geq1$ with $u_0\leq C_3\phi$, and put
$C_4=\log(2C_1C_3/\eta)$ and
$s_n=(S(n)-C_4)/E$. Since $\chi(n)=o(n)$, these times are
positive for all sufficiently large $n$ and satisfy $s_n\sim n/c$.
Equations \eqref{eq:comparison-mode} and \eqref{eq:tail-mode} give
$\sup_{m\geq n}u(s_n,m)\leq\eta/2$, so
$X_\eta(s_n)\leq n-1$. Applying \eqref{eq:assumed-log-lower} at
$s_n$ yields
\[
 n-1\geq\frac{S(n)-C_4}{\mu}-\kappa\log s_n-C_2
 =n+\frac{\chi(n)-C_4}{\mu}-\kappa\log s_n-C_2
 \text{ for all sufficiently large }n.
\]
The relation $\log s_n=\log(n+2)+O(1)$ now proves
\eqref{eq:necessary-chi} for every real $\kappa$.

For $n\geq J$, the initial value is zero. By
Lemma~\ref{lem:local-invasion}, the first arrival time at the level
$\eta$ is finite, and continuity gives
$u(\tau_\eta(n),n)=\eta$. Substituting this equality into
\eqref{eq:comparison-mode} gives
$\eta\leq C_3\exp(E\tau_\eta(n)-S(n))$ and proves
\eqref{eq:tau-lower}.
\end{proof}

\subsection{Conjugation and passage times}

The estimates in this section retain the spatial dependence of the
coefficient. Let $V\in C(\T;\R)$ and $\alpha\notin\Q$.
Fix a nonempty compact interval
$\mathcal K\subset(\lambda_1(V),\infty)$ and put
$\delta=\min\mathcal K-\lambda_1(V)>0$. Unless stated otherwise, all
constants are uniform for $E\in\mathcal K$, $\theta\in\T$, and the
lattice sites. We impose $\min_\T V>0$ in the nonlinear spreading statements.

The proofs use a Gaussian estimate in the coordinate determined by
the positive spectral solution. The expansion gives a relative
estimate at its central time and an explicit correction for the
linear Cauchy problem. The accompanying upper bound yields
logarithmic estimates for first arrival times.

For $E>\lambda_1(V)$ and $\theta\in\T$, we use the functions
$\phi_E(\cdot;\theta)$ and $S_E(\cdot;\theta)$ defined in
\eqref{eq:mu}. For $t\geq0$ and $n,m\in\Z$, define
\begin{equation}\label{eq:intro-kernel}
 \begin{aligned}
 \mathcal H_\theta(t;n,m)&=(e^{t\mathcal L_\theta}\delta_m)(n),\\
 p_{E,\theta}(t;n,m)&=e^{-Et}
       \frac{\phi_E(m;\theta)}{\phi_E(n;\theta)}
                      \mathcal H_\theta(t;n,m).
 \end{aligned}
\end{equation}
The kernel $p_{E,\theta}(t;n,m)$ is a transition probability from the
initial site $n$ to the terminal site $m$; it has row sum one.
For integers $n>m$, set $N=n-m$ and
\begin{equation}\label{eq:intro-cumulants}
 \begin{gathered}
 \Sigma_{m,n}(E;\theta)=S_E(n;\theta)-S_E(m;\theta),\\
 \mathsf T_{m,n}=\partial_E\Sigma_{m,n},\quad
 \mathsf A_{m,n}=-\partial_E^2\Sigma_{m,n},\quad
 \mathsf B_{m,n}=\partial_E^3\Sigma_{m,n}.
 \end{gathered}
\end{equation}
The quantities $\mathsf T_{m,n}$, $\mathsf A_{m,n}$, and
$\mathsf B_{m,n}$ depend on $(E,\theta)$. The derivatives are taken
with the coefficient and phase fixed.
Lemma~\ref{lem:energy-analyticity} below proves their existence and
bounds the differentiated increments of $S_E$ uniformly on compact
energy intervals.

For $m\in\Z$, define
\begin{equation}\label{eq:intro-green-diagonal}
 \begin{aligned}
 g_m(E;\theta)&=\langle\delta_m,(E-\mathcal L_\theta)^{-1}\delta_m\rangle,\\
 g_m^{[2]}(E;\theta)&=\langle\delta_m,(E-\mathcal L_\theta)^{-2}\delta_m\rangle,
 \end{aligned}
\end{equation}
and let $\mathcal G(x)=(2\pi)^{-1/2}e^{-x^2/2}$ for $x\in\R$.

\begin{theorem}\label{thm:ap-green}
Let $V\in C(\T;\R)$, let $\alpha\notin\Q$, and let
$\mathcal K\subset(\lambda_1(V),\infty)$ be a nonempty compact interval.
There are constants $C_1\geq1$ and $C_2,C_3>0$, depending only on
$V,\alpha,\mathcal K$, such that the following estimates hold for every
$E\in\mathcal K$, $\theta\in\T$ and $n,m\in\Z$ with $N=n-m\geq2$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The quantities in \eqref{eq:intro-cumulants} satisfy
\begin{equation}\label{eq:ap-green-moment-bounds}
 C_1^{-1}N\leq\mathsf T_{m,n},\mathsf A_{m,n}\leq C_1N,
 \qquad |\mathsf B_{m,n}|\leq C_1N.
\end{equation}
\item For every $t\geq0$,
\begin{equation}\label{eq:ap-green-global}
 p_{E,\theta}(t;n,m)\leq \frac{C_1}{\sqrt N}
 \exp\left[-C_2\min\left\{
       \frac{(t-\mathsf T_{m,n})^2}{N},\ |t-\mathsf T_{m,n}|\right\}\right].
\end{equation}
\item For $t\geq0$ with $|t-\mathsf T_{m,n}|\leq C_3N$, set
$x=(t-\mathsf T_{m,n})/\sqrt{\mathsf A_{m,n}}$. Then
\begin{equation}\label{eq:ap-green-expansion}
 \begin{aligned}
 p_{E,\theta}(t;n,m)
 &=\left[\frac{g_m}{\sqrt{\mathsf A_{m,n}}}
    +\frac{g_m^{[2]}}{\mathsf A_{m,n}}x
    +\frac{g_m\mathsf B_{m,n}}{6\mathsf A_{m,n}^2}(x^3-3x)\right]
       \mathcal G(x)+\mathcal E_{E,\theta}(t;n,m),\\
 |\mathcal E_{E,\theta}(t;n,m)|
 &\leq C_1N^{-3/2}e^{-C_2x^2}.
 \end{aligned}
\end{equation}
Here $g_m$ and $g_m^{[2]}$ are evaluated at $(E;\theta)$.
\end{enumerate}
\end{theorem}

We first establish the passage-time identities used in
Theorem~\ref{thm:ap-green}; its proof is completed by Fourier inversion
in the next subsection. The quantity $\mathsf T_{m,n}$ is the mean
first passage time from $n$ to $m$ for the Markov chain with
transition kernel $p_{E,\theta}$. The successive first-passage durations
from $j+1$ to $j$, for $j=n-1,\ldots,m$, are independent. Their Laplace
transforms are ratios of half-line resolvents. After the first passage to $m$, the
diagonal return kernel contributes $g_m$ and its first temporal
moment $g_m^{[2]}=-\partial_Eg_m$.

The central lower estimate gives the first-order spreading result
in Proposition~\ref{prop:interior-spread}. Combining it with the
diagonal lower bound in Lemma~\ref{lem:uniform-spectral-waiting}
gives the general linear rate in Lemma~\ref{lem:full-linear-kernel-rate}.
The upper estimate yields the spectral position bound
\eqref{eq:weighted-critical-half-log}. Proposition~\ref{prop:optimized-kernel}
also chooses the energy from the observation time and gives a relative
error of order $(n-m)^{-1}$.

Fix $E>\lambda_1(V)$ and use the positive solution
$\phi_E(n;\theta)$ constructed in Section~\ref{sec:spectral}. Define
\begin{equation}\label{eq:Q}
 \begin{split}
 (Q_E f)(n)={}&r_E(n;\theta)\big(f(n+1)-f(n)\big)\\
 &+\frac1{r_E(n-1;\theta)}\big(f(n-1)-f(n)\big)
 \quad\text{for }n\in\Z.
 \end{split}
\end{equation}
Both coefficients are bounded above and below by positive constants.
Thus $Q_E$ is a bounded nearest-neighbour operator on $\ell^\infty(\Z)$,
with nonnegative off-diagonal coefficients and $Q_E1=0$.

\begin{lemma}\label{lem:conjugation}
For every sequence $f$ for which the expressions are defined,
\begin{equation}\label{eq:conjugation}
 \phi_E^{-1}(\mathcal L_\theta-E)(\phi_E f)=Q_Ef.
\end{equation}
If $u$ solves \eqref{eq:main} and
$v(t,n)=e^{-Et}\phi_E(n;\theta)^{-1}u(t,n)$, then, at every site,
\begin{equation}\label{eq:tilted-nonlinear}
 \partial_t v(t,n)=Q_Ev(t,n)
 -V(\theta+n\alpha)e^{Et}\phi_E(n;\theta)v(t,n)^2.
\end{equation}
Equation \eqref{eq:tilted-nonlinear} holds pointwise for
$t>0$ and $n\in\Z$.
\end{lemma}

\begin{proof}
Expanding the left-hand side of \eqref{eq:conjugation} gives the
neighboring coefficients $r_E(n;\theta)$ and
$1/r_E(n-1;\theta)$. By \eqref{eq:mode-equation}, the diagonal coefficient is their
negative sum, which proves \eqref{eq:conjugation}.
Substitute $u=e^{Et}\phi_Ev$ in \eqref{eq:main} and divide by the positive
factor $e^{Et}\phi_E$. The linear terms cancel according to
\eqref{eq:conjugation}, and the quadratic term is exactly the last term
in \eqref{eq:tilted-nonlinear}.
\end{proof}

We next differentiate the logarithm of the spectral solution with
respect to $E$. The resulting sequence gives the mean passage time of
the jump process introduced below.

\begin{lemma}\label{lem:clock}
For $n\in\Z$ and $\theta\in\T$, define
\begin{equation}\label{eq:clock}
 P_E(n;\theta)=\partial_E S_E(n;\theta)
              =-\partial_E\log\phi_E(n;\theta).
\end{equation}
Then
\begin{equation}\label{eq:clock-equation}
 Q_EP_E=-1,
 \qquad
 P_E(n;\theta)=\mu_V'(E)n+o(|n|)
 \quad\text{as }n\to\pm\infty,
\end{equation}
uniformly in the phase. The increments of $P_E$ are positive and bounded
above and below by positive constants. At an interior minimising energy,
\begin{equation}\label{eq:clock-critical}
 \mu_V'(E_*)=1/\cstar.
\end{equation}
\end{lemma}

\begin{proof}
The finite sums defining $S_E(n;\theta)$ may be differentiated term by
term. Their increments are $\partial_E\sigma_E(\theta+n\alpha)$, which
are positive by \eqref{eq:sigma-derivatives} and continuous on $\T$.
Compactness of $\T$ supplies upper and positive lower bounds. Applying
Lemma~\ref{lem:mean} to these increments gives the second assertion in
\eqref{eq:clock-equation}.

Differentiate $\mathcal L_\theta\phi_E=E\phi_E$ at fixed $V$. Since
$\partial_E\phi_E=-P_E\phi_E$,
\[
 (\mathcal L_\theta-E)(-P_E\phi_E)=\phi_E.
\]
Divide by $\phi_E$ and use \eqref{eq:conjugation}, which gives
$Q_EP_E=-1$. Each difference in this calculation involves only three adjacent
sites, where the differentiated spectral equation is valid.
Finally, the minimising relation $E_*\mu_V'(E_*)=\mu_V(E_*)$ and
$\cstar=E_*/\mu_V(E_*)$ give \eqref{eq:clock-critical}.
\end{proof}

For the constant coefficient, $r_{E_*}=e^{-\lambda_0}$ and
\begin{equation}\label{eq:Q-constant}
 \begin{split}
 (Q_{E_*}f)(n)={}&e^{-\lambda_0}\big(f(n+1)-f(n)\big)\\
       &+e^{\lambda_0}\big(f(n-1)-f(n)\big)
       \quad\text{for }n\in\Z.
 \end{split}
\end{equation}
Its drift on the coordinate $n$ is $-2\sinh\lambda_0=-c_0$, and
$P_{E_*}(n)=n/c_0$. The coefficient of the quadratic term in its Fourier
symbol is $\cosh\lambda_0$. For a variable coefficient, the two rates in \eqref{eq:Q} retain
their dependence on $n$. We therefore estimate the transition kernel
through the passage times between adjacent sites.

At an interior minimiser, the identity
$E_*\mu_V'(E_*)=\mu_V(E_*)$ shows that
$\theta\mapsto\partial_E\sigma_{E_*}(\theta)-\sigma_{E_*}(\theta)/E_*$
has integral zero on $\T$. Its signed sums are
$P_{E_*}(n;\theta)-S_{E_*}(n;\theta)/E_*$ for $n\in\Z$.
Lemma~\ref{lem:mean} consequently gives
$P_{E_*}(n;\theta)-S_{E_*}(n;\theta)/E_*=o(|n|)$ uniformly in
$\theta$. Under its stated arithmetic and regularity assumptions,
Proposition~\ref{prop:derivative-correctors} below bounds this
difference uniformly in $n$ and $\theta$.

\begin{lemma}\label{lem:energy-analyticity}
The functions $r_E(\theta)$ and $\sigma_E(\theta)$ are real analytic in
$E>\lambda_1(V)$. On a complex neighborhood of $\mathcal K$ they admit
holomorphic extensions, continuous in $\theta$, with uniform bounds on
each fixed number of energy derivatives. There are constants
$C_9,C_{10},C_{11},C_{12}>0$ such that
\begin{equation}\label{eq:increment-moment-bounds}
 C_9\leq\partial_E\sigma_E(\theta)\leq C_{10},
 \qquad
 C_{11}\leq-\partial_E^2\sigma_E(\theta)\leq C_{12}
 \quad\text{for }E\in\mathcal K,\ \theta\in\T.
\end{equation}
\end{lemma}

\begin{proof}
For $E\in\mathcal K$, each half-line resolvent has norm at most
$\delta^{-1}$. For $|z|<\delta/2$, the resolvent identity gives the uniformly
convergent operator series
\[
 (E+z-B^+)^{-1}
   =(E-B^+)^{-1}
       \sum_{k=0}^\infty\big[-z(E-B^+)^{-1}\big]^k.
\]
Its $j$th energy derivative at $z=0$ is
$(-1)^j j!(E-B^+)^{-j-1}$. The diagonal entry $r_E$ has a positive
lower bound by Lemma~\ref{lem:green}. Indeed, if $r_E\geq C_8>0$ on $\mathcal K\times\T$, the
resolvent identity gives
$|r_{E+z}-r_E|\leq2\delta^{-2}|z|$ for $|z|\leq\delta/2$.
Choosing $|z|<\min\{\delta/2,C_8\delta^2/4\}$ therefore places $r_{E+z}$
in the right half-plane, uniformly in the phase. The principal logarithm defines $\sigma_E=-\log r_E$
there. These expansions also prove continuity of every derivative in
$(E,\theta)$. The strict inequalities in
\eqref{eq:sigma-derivatives}, together with compactness, give
\eqref{eq:increment-moment-bounds}. The same resolvent argument applies
to $g_m$ in \eqref{eq:intro-green-diagonal}; in particular,
$-\partial_E g_m=g_m^{[2]}$.
\end{proof}

We regard $Q_E$ in \eqref{eq:Q} as the generator acting on functions of
an initial site. Its jump rates to the right and left are respectively
$r_E(j;\theta)$ and $r_E(j-1;\theta)^{-1}$. Their sum is
\begin{equation}\label{eq:holding-rate}
 q_j=r_E(j;\theta)+r_E(j-1;\theta)^{-1}
        =E+2-V(\theta+j\alpha).
\end{equation}
These rates have positive lower and finite upper bounds. A chain with
this generator can be constructed by a Poisson process of rate
$\Lambda\geq\sup_jq_j$ and, at each event, a transition with matrix
$\Id+Q_E/\Lambda$. Independent uniform random variables select the
transitions. The construction makes at most finitely many transitions
on every bounded time interval, so the chain is nonexplosive. The row
transition kernel is $e^{tQ_E}$, by the exponential series. For the
general theory of jump chains, holding times and stopping times, see
\cite[Sections~2.6--2.8 and~6.5]{Norris}.

The construction also justifies the strong Markov property at each
first visit used below. The number of transitions before a first visit
is a stopping index for the independent transition and holding-time
variables. On the event that this index equals an integer $k$, the
unused variables are independent of the variables up to index $k$.
Summing over $k$ gives the restart property at every almost surely
finite first visit.

\begin{lemma}\label{lem:transition-kernel}
The transition kernel of $Q_E$ is $p_{E,\theta}$ in
\eqref{eq:intro-kernel}. It is strictly positive for $t>0$ and has
$\sum_m p_{E,\theta}(t;n,m)=1$. Moreover,
\begin{equation}\label{eq:return-estimates}
 \begin{split}
 0<p_{E,\theta}(t;m,m)&\leq e^{-\delta t}\quad\text{for }t>0,\\
 \int_0^\infty p_{E,\theta}(t;m,m)\dd t&=g_m(E;\theta),\\
 \int_0^\infty t\,p_{E,\theta}(t;m,m)\dd t&=g_m^{[2]}(E;\theta).
 \end{split}
\end{equation}
If $n\leq m$, then
\begin{equation}\label{eq:opposite-direction-kernel}
 p_{E,\theta}(t;n,m)\leq C_1 e^{-\delta t-\gamma(m-n)}
 \quad\text{for }t\geq0
\end{equation}
for some $C_1,\gamma>0$.
\end{lemma}

\begin{proof}
Expand the semigroups by successive nearest-neighbour jumps and integrate
between jumps. For a path from $n$ to $m$, the product of the
$Q_E$ jump rates is $\phi_E(m;\theta)/\phi_E(n;\theta)$, since
consecutive factors telescope. Its holding factor is the product of
$\exp(-q_j\Delta t)$ over the visited sites. By
\eqref{eq:holding-rate}, this is $e^{-Et}$ times the holding factor
$\exp((V(\theta+j\alpha)-2)\Delta t)$ in the expansion of
$e^{t\mathcal L_\theta}$. Both path expansions converge absolutely:
the coefficients are bounded, and the contribution of paths with $k$
jumps is bounded by a constant times $C_1^kt^k/k!$ on a bounded time
interval. Thus summation gives \eqref{eq:intro-kernel}. For a semigroup killed on exiting an interval, retain only paths
whose visited sites lie in that interval. The same telescoping identity
and absolute convergence give the corresponding kernel formula.

The Poisson construction gives row sum one; a prescribed path has
positive probability, giving strict positivity. The self-adjoint
spectral bound yields
$|\mathcal H_\theta(t;n,m)|\leq e^{\lambda_1(V)t}$.
At a diagonal entry, the two spectral factors cancel, proving the first
line of \eqref{eq:return-estimates}. Integrating the operator exponential
in $\ell^2$, whose norm is bounded by $e^{-\delta t}$ after multiplication
by $e^{-Et}$, gives the two resolvent identities. Finally, for $m\geq n$,
Lemma~\ref{lem:positive-mode} bounds $\phi_E(m)/\phi_E(n)$ by
$C_1e^{-\gamma(m-n)}$. Substitution in \eqref{eq:intro-kernel} gives
\eqref{eq:opposite-direction-kernel}.
\end{proof}

For the $Q_E$ chain started at $j+1$, let $H_j$ be the time of its
first visit to $j$. The law of $H_j$ is taken at the fixed energy
$E$ and phase $\theta$; these parameters are suppressed from its
notation throughout this section.

\begin{lemma}\label{lem:passage-transform}
Every $H_j$ is finite with probability one. For real $s$ with
$E+s>\lambda_1(V)$,
\begin{equation}\label{eq:one-passage-transform}
 \mathbb E_{j+1}e^{-sH_j}
        =\frac{r_{E+s}(j;\theta)}{r_E(j;\theta)}.
\end{equation}
The identity extends holomorphically to a fixed strip about
$\operatorname{Re}s=0$. Its first three cumulants are
\begin{equation}\label{eq:passage-cumulants}
 \mathbb E H_j=\partial_E\sigma_E(\theta+j\alpha),\quad
 \operatorname{Var}H_j=-\partial_E^2\sigma_E(\theta+j\alpha),\quad
 \mathbb E(H_j-\mathbb EH_j)^3=\partial_E^3\sigma_E(\theta+j\alpha).
\end{equation}
All $H_j$ have a common positive exponential moment bound, uniform in
$j,E,\theta$. For $n>m$, the first visit $\mathsf H_{m,n}$ to $m$ from
$n$ is a sum of $N=n-m$ independent passage times, with the laws of
$H_{n-1},\ldots,H_m$. In particular,
\begin{equation}\label{eq:multiple-passage-transform}
 \mathbb E_n e^{-s\mathsf H_{m,n}}
 =\exp\big[-\Sigma_{m,n}(E+s;\theta)+\Sigma_{m,n}(E;\theta)\big].
\end{equation}
\end{lemma}

\begin{proof}
Before the first visit to $j$, the chain lies in $\{j+1,j+2,\ldots\}$.
Its first-visit density at time $t$ is the killed transition probability
from $j+1$ to $j+1$, multiplied by the rate $r_E(j;\theta)^{-1}$ of
the final jump. This follows by conditioning on the last holding interval,
or directly from the absolutely convergent path expansion. The killed
version of Lemma~\ref{lem:transition-kernel} therefore gives
\begin{equation}\label{eq:passage-density}
 \mathbb P_{j+1}(H_j\in\dd t)
 =\frac{e^{-Et}}{r_E(j;\theta)}
       (e^{tB_j^+})(j+1,j+1)\dd t.
\end{equation}
The integral of this density is $r_E(j;\theta)^{-1}r_E(j;\theta)=1$,
by \eqref{eq:ratio-resolvent}. Thus $H_j$ is finite almost surely. Multiplication by $e^{-st}$ and integration
prove \eqref{eq:one-passage-transform}. In this calculation the generator is fixed at $Q_E$.
Multiplication of the density by $e^{-st}$ replaces its resolvent
parameter $E$ by $E+s$. For negative $s$ the integral
still converges whenever $E+s>\lambda_1(V)$, by the spectral bound.
Choose $h_0\in(0,\delta/2)$. Since the numerator in
\eqref{eq:one-passage-transform} is at most $(\delta-h_0)^{-1}$ when
$s=-h_0$ and the denominator has a positive lower bound,
\[
 \sup_{E\in\mathcal K,\,\theta\in\T,\,j\in\Z}
       \mathbb E_{j+1}e^{h_0H_j}<\infty.
\]
On every smaller closed strip, the integrands and their derivatives
in $s$ are dominated by a constant times $e^{h_0H_j}$.
Differentiation under the integral proves holomorphy on
$|\operatorname{Re}s|<h_0$.

The logarithm of \eqref{eq:one-passage-transform} near zero is
$-\sigma_{E+s}(\theta+j\alpha)+\sigma_E(\theta+j\alpha)$.
Differentiation at zero, with the sign for a Laplace transform,
gives \eqref{eq:passage-cumulants}. A nearest-neighbour path from $n$ to
$m$ must first visit $n-1,n-2,\ldots,m$ in that order. Restarting the
chain at each of these visits, as justified above, proves independence
of the successive durations. Multiplying their transforms proves
\eqref{eq:multiple-passage-transform}.
\end{proof}

The variance in \eqref{eq:intro-cumulants} is consequently positive.
Lemma~\ref{lem:energy-analyticity} proves all the moment bounds stated
in Theorem~\ref{thm:ap-green}. It also proves, by
Lemma~\ref{lem:mean}, that for fixed $E$,
\begin{equation}\label{eq:cumulant-averages}
 \frac{\mathsf T_{m,n}}N\to\mu_V'(E),\qquad
 \frac{\mathsf A_{m,n}}N\to-\mu_V''(E),\qquad
 \frac{\mathsf B_{m,n}}N\to\mu_V'''(E)
 \quad\text{as }N=n-m\to\infty,
\end{equation}
uniformly in $m$ and $\theta$. Uniformity also holds for $E\in\mathcal K$. To see this,
fix one of the derivative families $f_E=\partial_E^j\sigma_E$
with $1\leq j\leq3$. Lemma~\ref{lem:energy-analyticity} makes
$E\mapsto f_E$ continuous from $\mathcal K$ to $C(\T)$.
For each $\varepsilon>0$, choose finitely many members
$f_{E_1},\ldots,f_{E_k}$ such that every $f_E$ lies within
$\varepsilon$ of one of them in the uniform norm.
Both its rotation average and its integral differ from those of the
chosen member by at most $\varepsilon$. Lemma~\ref{lem:mean} applies
uniformly to this finite collection; hence the limiting error for the
whole family is at most $2\varepsilon$. Letting $\varepsilon\downarrow0$
proves the asserted energy uniformity.

\subsection{Fourier inversion and the Gaussian expansion}

\begin{lemma}\label{lem:kernel-transform}
For $n>m$ and $\operatorname{Re}s$ sufficiently close to zero,
\begin{equation}\label{eq:kernel-laplace}
 \int_0^\infty e^{-st}p_{E,\theta}(t;n,m)\dd t
 =g_m(E+s;\theta)
       e^{-\Sigma_{m,n}(E+s;\theta)+\Sigma_{m,n}(E;\theta)}.
\end{equation}
Set $T=\mathsf T_{m,n}$ and
$\Psi_N(\zeta)=\mathbb E_n e^{i\zeta(\mathsf H_{m,n}-T)}$.
There are $h_0,C_2,\Lambda>0$ such that
\begin{equation}\label{eq:characteristic-bound}
 |\Psi_N(\xi-ih)|
 \leq e^{C_2Nh^2}(1+\xi^2/\Lambda^2)^{-N/2}
 \quad\text{for }\xi\in\R,\ |h|\leq h_0.
\end{equation}
For $N\geq2$ and $t\geq0$,
\begin{equation}\label{eq:kernel-fourier}
 p_{E,\theta}(t;n,m)=\frac1{2\pi}\int_\R
 e^{-i\xi(t-T)}g_m(E-i\xi;\theta)\Psi_N(\xi)\dd\xi.
\end{equation}
\end{lemma}

\begin{proof}
Apply the restart property at $\mathsf H_{m,n}$. If $B_m(t)$ denotes
$p_{E,\theta}(t;m,m)$, then
\[
 p_{E,\theta}(t;n,m)
   =\mathbb E_n\big[B_m(t-\mathsf H_{m,n})
                         \mathbf1_{\{\mathsf H_{m,n}\leq t\}}\big].
\]
The exponential moments from Lemma~\ref{lem:passage-transform} and the
bound $B_m(t)\leq e^{-\delta t}$ justify integration and Fubini in a
strip about the imaginary axis. The logarithms in
\eqref{eq:kernel-laplace} are unambiguous on this whole strip:
if $z=E+s$ and $\operatorname{Re}z>\lambda_1(V)$, the spectral measure
$\nu_j$ of the half-line operator at its first site gives
\[
 \operatorname{Re}r_z(j;\theta)
 =\int_\R\frac{\operatorname{Re}z-\xi}{|z-\xi|^2}\,\mathrm d\nu_j(\xi)>0.
\]
Indeed, $\nu_j$ is a probability measure supported in
$(-\infty,\lambda_1(V)]$. Thus the principal logarithm of $r_z$ is
holomorphic there and agrees with the real logarithm at $s=0$. Equations
\eqref{eq:return-estimates} and \eqref{eq:multiple-passage-transform}
give \eqref{eq:kernel-laplace}. For real $s$ sufficiently close to zero, the same identity can be
checked directly: for $n>m$, uniqueness of the right-decaying solution gives
$(E+s-\mathcal L_\theta)^{-1}(n,m)
=g_m(E+s;\theta)\phi_{E+s}(n;\theta)/\phi_{E+s}(m;\theta)$.
Inserting this in the Laplace transform of \eqref{eq:intro-kernel}
produces exactly the same spectral ratios.

Write $d_j=\mathbb EH_j$. The first holding time of the chain started at
$j+1$ is an exponential variable of rate $q_{j+1}$. Indeed, retain from the Poisson construction only the events at which
the chain moves. The waiting time to the first such event has survival
probability $e^{-q_{j+1}t}$. The selected direction has probabilities
equal to its rates divided by $q_{j+1}$, independently of that waiting time. This holding time is independent
of the selected first jump and of all the subsequent variables. Thus
$H_j=U_j+R_j$, where $U_j$ is that exponential variable and $R_j\geq0$
is independent of $U_j$. If the first jump is to $j$, then $R_j=0$.
Choose $h_0$ smaller if necessary so that $2h_0<\inf q_j$ and all the
exponential moment bounds hold at $2h_0$.

Tilting the law of $H_j$ by $e^{hH_j}/\mathbb Ee^{hH_j}$ preserves the
independence of $U_j$ and $R_j$. Under this law, $U_j$ has rate
$q_{j+1}-h$. Hence the modulus of the tilted characteristic function
of $H_j$ is at most
\[
 \frac{q_{j+1}-h}{\sqrt{(q_{j+1}-h)^2+\xi^2}}
 \leq(1+\xi^2/\Lambda^2)^{-1/2},
\]
where $\Lambda$ bounds $q_j+h_0$ from above. Set
$L_j(h)=\log\mathbb E e^{h(H_j-d_j)}$.
Then $L_j(0)=L_j'(0)=0$, and $L_j''(h)$ is the variance of $H_j$
under the tilted law. The common exponential moment at $2h_0$ bounds
its tilted second moment uniformly for $|h|\leq h_0$.
For the denominator, Jensen's inequality gives
$\mathbb E e^{h(H_j-d_j)}\geq1$.
It follows that $\sup_{j,E,\theta,|h|\leq h_0}L_j''(h)<\infty$.
Taylor's formula now gives
$\mathbb E e^{h(H_j-d_j)}\leq e^{C_2h^2}$. Multiplication over the
independent passages proves \eqref{eq:characteristic-bound}.

For $N\geq2$ the right side of \eqref{eq:characteristic-bound} is
integrable in $\xi$. The diagonal resolvent on the imaginary axis is
bounded by $\delta^{-1}$. The kernel, extended by zero to negative times,
is continuous at zero when $n\neq m$, and belongs to $L^1(\R)$ by
\eqref{eq:kernel-laplace}. Its Fourier transform, with convention
$\widehat f(\xi)=\int_\R e^{i\xi t}f(t)\,\dd t$, is
$g_m(E-i\xi;\theta)e^{i\xi T}\Psi_N(\xi)$ by
\eqref{eq:kernel-laplace}. Since this transform is integrable,
the Fourier inversion theorem gives
\eqref{eq:kernel-fourier} at every point of continuity, and hence
for every $t\geq0$.
\end{proof}

\begin{lemma}\label{lem:shifted-inversion}
For $N\geq2$, formula \eqref{eq:kernel-fourier} remains valid with
$\xi$ replaced by $\xi-ih$ everywhere in its integrand, for
$|h|\leq h_0$. Consequently \eqref{eq:ap-green-global} holds.
\end{lemma}

\begin{proof}
Choose $h_0$ also smaller than $\delta/2$.
The integrand is holomorphic between the real line and its translate
by $-ih$. On the vertical sides of a rectangle with real parts $\pm R$,
\eqref{eq:characteristic-bound} bounds it by $C_7(N,t)R^{-N}$,
uniformly in the imaginary coordinate; the resolvent is bounded by
$2/\delta$. For each fixed $N,t$ the integrals over these sides tend to
zero as $R\to\infty$. Absolute convergence on both horizontal lines
then proves the contour shift.

The elementary estimates
\begin{equation}\label{eq:characteristic-integrals}
 \begin{split}
 \int_\R(1+\xi^2/\Lambda^2)^{-N/2}\dd\xi&\leq C_1 N^{-1/2},\\
 \int_{|\xi|\geq a}(1+\xi^2/\Lambda^2)^{-N/2}\dd\xi
      &\leq C_5(a) e^{-C_6(a)N}\quad\text{for }a>0
 \end{split}
\end{equation}
hold for $N\geq2$. To verify the first, use
$\log(1+z^2)\geq z^2/2$ for $|z|\leq1$. Outside this interval, keep
two powers for an integrable function and bound the remaining powers
by $2^{-(N-2)/2}$. The same argument with the cutoff $a/\Lambda$
gives the second estimate; the finitely many small $N$ are covered
by enlarging the constants.

With $y=t-T$, the shifted inversion gives
\[
 p_{E,\theta}(t;n,m)\leq C_1 N^{-1/2}e^{-hy+C_2Nh^2}.
\]
Increase $C_2$ to be positive. Choose
$h=\operatorname{sgn}(y)\min\{h_0/2,|y|/(2C_2N)\}$, taking $h=0$
when $y=0$. If the second entry is the minimum, the exponent is
$-y^2/(4C_2N)$. In the other case $|y|>C_2Nh_0$, and the exponent is
at most $-h_0|y|/4$. This proves \eqref{eq:ap-green-global}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ap-green}]
The bounds in \eqref{eq:ap-green-moment-bounds} follow from
\eqref{eq:increment-moment-bounds} and
Lemma~\ref{lem:energy-analyticity}, and the global upper bound was
proved in Lemma~\ref{lem:shifted-inversion}. We prove the expansion.
In this proof abbreviate
$A=\mathsf A_{m,n}$, $B=\mathsf B_{m,n}$, $T=\mathsf T_{m,n}$,
$g=g_m(E;\theta)$ and $g_2=g_m^{[2]}(E;\theta)$.

The holomorphic logarithms in Lemma~\ref{lem:energy-analyticity}
and the product transform give, for $|\zeta|$ in a fixed small disk,
\begin{equation}\label{eq:log-characteristic-expansion}
 \Psi_N(\zeta)
  =\exp\left(-\frac A2\zeta^2-\frac{iB}{6}\zeta^3+
                  R_N(\zeta)\right),\qquad
 |R_N(\zeta)|\leq C_1N|\zeta|^4.
\end{equation}
To obtain the remainder, expand each holomorphic function
$\sigma_{E-i\zeta}(\theta+j\alpha)$ to third order at $E$.
Lemma~\ref{lem:energy-analyticity} gives one uniform bound for its
fourth derivative. Summing the integral remainders over the $N$
increments gives the bound in
\eqref{eq:log-characteristic-expansion}. Also
\begin{equation}\label{eq:diagonal-transform-expansion}
 g_m(E-i\zeta;\theta)=g+i\zeta g_2+O(|\zeta|^2).
\end{equation}
All constants here are independent of $m,n,E,\theta$.

Choose $a>0$ and $h_1>0$ sufficiently small so that both expansions
hold for $|\xi|\leq a$, $|h|\leq h_1$ and $\zeta=\xi-ih$.
Since $A\geq C_{11}N$ and $|B|\leq C_1N$, the inequalities
$|\zeta|^3\leq C_1(a+h_1)(\xi^2+h^2)$ and
$|\zeta|^4\leq C_1(a+h_1)^2(\xi^2+h^2)$ imply, after decreasing
$a,h_1$, that the real part of the quadratic term dominates the
remainders in the $\xi$ direction. More precisely, for some
$C_4,C_3>0$,
\begin{equation}\label{eq:complex-edgeworth-error}
 \begin{split}
 &\left|g_m(E-i\zeta;\theta)\Psi_N(\zeta)
       -e^{-A\zeta^2/2}
             \left(g+i\zeta g_2-\frac{igB}{6}\zeta^3\right)\right|\\
 &\qquad\leq C_1\big(|\zeta|^2+N|\zeta|^4+N^2|\zeta|^6\big)
                         e^{-C_4N\xi^2+C_3Nh^2},
 \end{split}
\end{equation}
for $\xi,h\in\R$ with $|\xi|\leq a$, $|h|\leq h_1$, and $\zeta=\xi-ih$.
The bound in \eqref{eq:complex-edgeworth-error} follows from
$|e^{z+w}-1-z|\leq C_1(|w|+|z|^2)e^{|z|+|w|}$ with
$z=-iB\zeta^3/6$ and $w=R_N(\zeta)$, and from
\eqref{eq:diagonal-transform-expansion}. The product of its linear
term with $z$ is bounded by $C_1N|\zeta|^4$; its quadratic remainder
contributes $C_1|\zeta|^2$. Multiplication by
$|e^{-A\zeta^2/2}|=e^{-A\xi^2/2+Ah^2/2}$ and the preceding absorption
give \eqref{eq:complex-edgeworth-error}.

Put $y=t-T$ and fix $K>4\max\{C_2,C_3,C_{12},1\}$. Next choose
$\rho>0$ so small that $\rho/K\leq\min\{h_0,h_1\}$.
For $|y|\leq\rho N$, shift to $\zeta=\xi-ih$ with $h=y/(KN)$.
Then
\begin{equation}\label{eq:shift-gaussian-decay}
 -hy+C_jNh^2\leq-\frac{y^2}{2KN}
 \quad\text{for }j\in\{2,3\},
\end{equation}
with the same conclusion when $C_j$ is replaced by $C_{12}/2$.
Integrating \eqref{eq:complex-edgeworth-error} on $|\xi|\leq a$,
and using $|e^{-i\zeta y}|=e^{-hy}$, bounds its contribution by
\[
 C_1 N^{-3/2}\left(1+\frac{|y|^6}{N^3}\right)
                   e^{-y^2/(2KN)}
 \leq C_1 N^{-3/2}e^{-C_5 y^2/N}.
\]
Here $\int_\R |\xi|^j e^{-C_4N\xi^2}\dd\xi$
is a constant times $N^{-(j+1)/2}$; the terms containing $h$ give
exactly the displayed polynomial factor. A polynomial is absorbed by
a Gaussian with a smaller positive exponent.

For $|\xi|>a$, apply
\eqref{eq:characteristic-bound}--\eqref{eq:characteristic-integrals}
to the exact integrand. The shifted return resolvent is bounded.
Its contribution is at most $C_1e^{-C_6N}e^{-y^2/(2KN)}$. The same
bound, with possibly different constants and a polynomial factor
in $N$, applies to the quadratic Gaussian multiplied by the cubic
polynomial in \eqref{eq:complex-edgeworth-error}. Those polynomials
are absorbed into $e^{-C_6N/2}$. These outer contributions are therefore
also at most $C_1N^{-3/2}e^{-C_5 y^2/N}$.

The quadratic Gaussian and its polynomial factors are entire in
$\zeta$ and decay on horizontal lines. Their integrals on the shifted
line equal their real-line integrals. The identities
\[
 \frac1{2\pi}\int_\R e^{-i\xi y-A\xi^2/2}\dd\xi
       =A^{-1/2}\mathcal G(y/\sqrt A),
 \qquad
 \mathcal G'''(x)=(3x-x^3)\mathcal G(x)
\]
now identify the retained terms. The factor $i\xi$ becomes
$-\partial_y$, giving $g_2x\mathcal G(x)/A$; the factor
$-i\xi^3$ becomes $-\partial_y^3$, giving
$gB(x^3-3x)\mathcal G(x)/(6A^2)$. Since $A/N$ has positive upper
and lower bounds, the error just proved is the error in
\eqref{eq:ap-green-expansion}.
Choose the constants in Theorem~\ref{thm:ap-green} with $C_1$
large enough for the moment, global, and remainder bounds, $C_2>0$
below the two resulting Gaussian exponents, and $C_3=\rho$.
These choices give all its estimates with common constants.
\end{proof}

\begin{corollary}\label{cor:central-kernel-lower}
There are $C_1\geq1$ and $N_0\geq2$ such that
\begin{equation}\label{eq:central-kernel-lower}
 \frac1{C_1\sqrt N}\leq
 p_{E,\theta}(\mathsf T_{m,n};n,m)
 \leq\frac{C_1}{\sqrt N}\quad\text{for }N=n-m\geq N_0.
\end{equation}
For each fixed $L>0$, there are $C_2\geq1$ and an integer
$N_L\geq2$ such that
\begin{equation}\label{eq:central-kernel-window}
 \frac1{C_2\sqrt N}\leq p_{E,\theta}(t;n,m)
       \leq\frac{C_2}{\sqrt N},
\end{equation}
for $N=n-m\geq N_L$, $t\geq0$, and $|t-\mathsf T_{m,n}|\leq L\sqrt N$.
The constants may depend on $V,\alpha,\mathcal K$ and, in the second
assertion, on $L$. They are independent of $E\in\mathcal K$, $\theta,m,n,t$.
\end{corollary}

\begin{proof}
Let $C_{13}>0$ be a uniform lower bound for $g_m$, supplied by
Lemma~\ref{lem:green}, and use $C_{11},C_{12}$ from
\eqref{eq:increment-moment-bounds}. At $t=\mathsf T_{m,n}$ the two
correction polynomials in \eqref{eq:ap-green-expansion} vanish.
The leading term is bounded above and below by positive multiples of
$N^{-1/2}$, whereas the remainder is $O(N^{-3/2})$. This proves
\eqref{eq:central-kernel-lower}.

Fix $L>0$. For $|t-\mathsf T_{m,n}|\leq L\sqrt N$, one has
$|x|\leq L/\sqrt{C_{11}}$ and hence
\begin{equation}\label{eq:window-leading-lower}
 \frac{g_m}{\sqrt{\mathsf A_{m,n}}}\mathcal G(x)
 \geq \frac{C_{14}}{\sqrt N},\qquad
 C_{14}:=\frac{C_{13}}{\sqrt{2\pi C_{12}}}
                   \exp\left(-\frac{L^2}{2C_{11}}\right)>0.
\end{equation}
The two correction terms have total absolute value at most $C_{15}/N$
for a constant $C_{15}$, since $|\mathsf B_{m,n}|\leq C_1N$ and $x$
is bounded on this window. Using the constant $C_3>0$ that specifies the time range in
Theorem~\ref{thm:ap-green}, choose $N_L$ so that
$L\sqrt N\leq C_3N$ and $C_{15}/N+C_1 N^{-3/2}\leq C_{14}/(2\sqrt N)$
for every $N\geq N_L$. Theorem~\ref{thm:ap-green} then gives the lower
bound $p_{E,\theta}\geq C_{14}/(2\sqrt N)$. Its global estimate gives
the upper bound. Taking $C_2$ larger than $2/C_{14}$ and the upper
constant proves \eqref{eq:central-kernel-window}.
All choices are uniform in the energy, phase and lattice sites.
\end{proof}

\subsection{Spreading from a small population}

\begin{proposition}\label{prop:interior-spread}
Let $V\in C(\T)$ with $\min V>0$, and suppose that
$E_*\in(\lambda_1(V),\infty)$ minimises $E/\mu_V(E)$.
For the solution $v_\theta$ of the logistic equation with coefficient
$V(\theta+n\alpha)$ and datum $\beta\delta_0$, $\beta\in(0,1]$, one has
\begin{equation}\label{eq:internal-single-site-spread}
 \lim_{t\to\infty}\inf_{\theta\in\T}\inf_{0\leq n\leq wt}
                         v_\theta(t,n)=1
 \quad\text{for }0\leq w<c_*.
\end{equation}
For every datum satisfying \eqref{eq:data},
$X_\eta(t)/t\to c_*$ as $t\to\infty$ for each $\eta\in(0,1)$.
\end{proposition}

\begin{proof}
We first propagate a fixed small positive value along consecutive
blocks of sites, and then apply Lemma~\ref{lem:uniform-amplification}
at every site reached in this way. Write $a_+=\max V$ and fix $w<c_*$. At the interior minimum,
$\mu_V(E_*)=E_*\mu_V'(E_*)$ and $c_*=1/\mu_V'(E_*)$.
The strict concavity in Lemma~\ref{lem:concavity} implies that, for
$E<E_*$ sufficiently close to $E_*$,
\begin{equation}\label{eq:spreading-energy-choice}
 E>\lambda_1(V),\qquad
 M:=E\mu_V'(E)-\mu_V(E)>0,\qquad
 w<c_E:=1/\mu_V'(E)<c_*.
\end{equation}
This follows also by differentiating
$\mu_V(E)-E\mu_V'(E)$, as in Lemma~\ref{lem:minimizer}.
Fix this energy for the rest of the lower construction.

Let $T_N(\theta)=P_E(N;\theta)$ and let $C_{10}$ bound the increments
of $P_E$ above. Equations \eqref{eq:cumulant-averages} and
\eqref{eq:central-kernel-lower}, with $m=0,n=N$, give
\begin{equation}\label{eq:linear-block-gain}
 \begin{split}
 T_N(\theta)&\leq C_{10}N,\\
 \mathcal H_\theta(T_N(\theta);N,0)
   &=e^{ET_N(\theta)-S_E(N;\theta)}
                p_{E,\theta}(T_N(\theta);N,0)
     \geq e^{MN/2}
 \end{split}
\end{equation}
for all sufficiently large integers $N$, uniformly in $\theta$.
Indeed, the exponent divided by $N$ tends uniformly to $M$, and the
positive kernel factor of order $N^{-1/2}$ contributes only $O(\log N)$
to its logarithm.
Fix one such $N$, set $T_{\mathrm{max}}=C_{10}N$, and choose
\[
 0<\kappa\leq\min\{M/(4C_{10}),a_+/2\},\qquad
 0<\eta\leq\min\{\beta,1/2,(\kappa/a_+)e^{-a_+T_{\mathrm{max}}}\}.
\]
Here and below $T_{\mathrm{max}}$ denotes this one fixed block-time bound.
For $0\leq s\leq T_{\mathrm{max}}$ define
$z_\theta(s,n)=\eta e^{-\kappa s}\mathcal H_\theta(s;n,0)$.
The linear comparison with $e^{a_+s}e^{s\Delta}$ gives
$0\leq z_\theta(s,n)\leq\kappa/a_+\leq1/2$.
Since $z_\theta$ solves $z_s=\Delta z+(V-\kappa)z$, its nonlinear
residual satisfies
\begin{equation}\label{eq:small-linear-subsolution}
 (\partial_s-\Delta)z_\theta
       -V(\theta+n\alpha)z_\theta(1-z_\theta)
 =-\kappa z_\theta+V(\theta+n\alpha)z_\theta^2\leq0,
\end{equation}
for $0\leq s\leq T_{\mathrm{max}}$, $n\in\Z$, and $\theta\in\T$.
Since $\eta\leq\beta$, the initial datum of $v_\theta$ dominates
$z_\theta(0,\cdot)=\eta\delta_0$. Comparison therefore gives
$v_\theta(s,n)\geq z_\theta(s,n)$ for $0\leq s\leq T_{\mathrm{max}}$.
At the time $T_N(\theta)$,
\eqref{eq:linear-block-gain} gives
\begin{equation}\label{eq:block-seed}
 v_\theta(T_N(\theta),N)\geq
 \eta e^{-\kappa T_N(\theta)}
       \mathcal H_\theta(T_N(\theta);N,0)\geq\eta.
\end{equation}
The same estimate holds starting from any time and site, with the
phase shifted to that site.

Set $t_0=0$ and
$t_k=\sum_{i=0}^{k-1}T_N(\theta+iN\alpha)$ for $k\geq1$.
The signed-sum identity for $P_E$ gives $t_k=P_E(kN;\theta)$.
In particular, $C_9kN\leq t_k\leq C_{10}kN$, by
\eqref{eq:increment-moment-bounds}; the restart times tend to infinity.
Induction using comparison and
\eqref{eq:block-seed} yields
$v_\theta(t_k,kN)\geq\eta$ for every $k\geq0$.
Let $p_\Delta(t,r)=(e^{t\Delta}\delta_0)(r)$ for $t\geq0$ and
$r\in\Z$, and set $\eta_1=\eta\min_{0\leq r<N}p_\Delta(1,r)$.
The minimum is over a fixed finite set and is positive by the path
argument in Lemma~\ref{lem:comparison}.
At time $t_k+1$, the heat comparison therefore gives
\[
 v_\theta(t_k+1,kN+r)\geq\eta\,p_\Delta(1,r)
           \geq\eta_1>0\quad\text{for }0\leq r<N.
\]
For any $\vartheta\in(0,1)$,
Lemma~\ref{lem:uniform-amplification} now gives a fixed $T_1$ such that
\begin{equation}\label{eq:block-filled}
 v_\theta(t,kN+r)\geq\vartheta
 \quad\text{if }t\geq t_k+1+T_1,
 \quad0\leq r<N.
\end{equation}

Choose $\varepsilon>0$ so that
$w(\mu_V'(E)+\varepsilon)<1$; this is possible by
\eqref{eq:spreading-energy-choice}. Uniform averaging of the increments
of $P_E$ gives a constant $C_2(\varepsilon)$ with
\[
 P_E(\ell;\theta)\leq(\mu_V'(E)+\varepsilon)\ell+C_2(\varepsilon)
 \quad\text{for }\ell\geq0,\ \theta\in\T.
\]
If $n=kN+r\leq wt$, then
$t_k\leq(\mu_V'(E)+\varepsilon)wt+C_2(\varepsilon)$.
The fixed number $\omega=1-w(\mu_V'(E)+\varepsilon)$ is positive.
For every $t$ with $\omega t\geq C_2(\varepsilon)+1+T_1$, the inequality
$t\geq t_k+1+T_1$ holds for every such site, uniformly in $\theta$.
Equation~\eqref{eq:block-filled} therefore proves
\eqref{eq:internal-single-site-spread} by letting $\vartheta\uparrow1$.
The estimate holds for every $t$ satisfying the displayed lower
bound, because \eqref{eq:block-filled} holds at every later time.

For a general datum in \eqref{eq:data}, select a site $m$ with
$u_0(m)>0$ and compare with the single-site solution there. The preceding
estimate, with phase shifted by $m\alpha$, gives
$\liminf_{t\to\infty}X_\eta(t)/t\geq c_*$.
For the reverse inequality, fix $c>c_*$ and choose $E>\lambda_1(V)$
with $E/\mu_V(E)<c$. Uniform averaging gives
$S_E(n;\theta)\geq(\mu_V(E)-\varepsilon)n-C_2(\varepsilon)$ for $n\geq0$,
where $\varepsilon>0$ is chosen so that
$E-c(\mu_V(E)-\varepsilon)<0$. Choose $C_3>0$ so that $u_0(n)\leq C_3\phi_E(n;\theta)$ for
every $n\in\Z$. By Lemma~\ref{lem:spectral-super},
\[
 \sup_{n\geq ct}u(t,n)\leq C_3 e^{C_2(\varepsilon)}
       e^{[E-c(\mu_V(E)-\varepsilon)]t}\to0
 \quad\text{as }t\to\infty.
\]
Let $c\downarrow c_*$. The lower and upper bounds give
$X_\eta(t)/t\to c_*$ as $t\to\infty$.
\end{proof}

In the preceding proof, the choice $w<c_*$ determines an energy
$E<E_*$ and then a block length $N$. The initial amplitude $\eta$ and
the amplification time are fixed after these choices. All of these
parameters remain fixed as $t\to\infty$.

\begin{proposition}\label{prop:spectral-half-log}
Let $V\in C(\T)$ with $\min V>0$, let $E>\lambda_1(V)$, and fix a
phase $\theta$. For a datum satisfying \eqref{eq:data}, set
\begin{equation}\label{eq:weighted-spectral-data}
 M_E=\sum_{m\in\Z}e^{S_E(m;\theta)}u_0(m)\in(0,\infty).
\end{equation}
There is $C_1>0$, depending on $V,\alpha,E$ and independent of
$\theta,u_0,t,n,J$, such that
\begin{equation}\label{eq:spectral-smoothing-upper}
 u(t,n)\leq C_1 M_E(n-J+1)^{-1/2}
                      e^{Et-S_E(n;\theta)}
 \quad\text{for }t\geq0,\ n\geq J+1.
\end{equation}
Consequently, for each fixed $\eta\in(0,1)$,
\begin{equation}\label{eq:arrival-half-log}
 \tau_\eta(n)\geq\frac{S_E(n;\theta)}E
             +\frac1{2E}\log(n-J+1)-C_2
 \quad\text{for }n\geq J+1,
\end{equation}
where $C_2$ may also depend on $u_0,\theta,\eta$.
Put $\mu=\mu_V(E)$ and $c=E/\mu$, and recall that
$\chi_E(n;\theta)=S_E(n;\theta)-\mu n$ for $n\in\Z$.
If, for some $\kappa,C_3\in\R$,
$X_\eta(t)\geq ct-\kappa\log t-C_3$ for all sufficiently large $t$,
then
\begin{equation}\label{eq:stronger-necessary-sum}
 \chi_E(n;\theta)\leq(\mu\kappa-\tfrac12)\log(n+2)+O(1)
 \quad\text{as }n\to\infty.
\end{equation}
If $E=E_*$ is an interior minimising energy, then also
\begin{equation}\label{eq:nonlinear-spectral-half-log}
 S_{E_*}(X_\eta(t);\theta)
       \leq E_*t-\tfrac12\log t+O(1)
 \quad\text{as }t\to\infty.
\end{equation}
\end{proposition}

\begin{proof}
For $m\leq0$, Lemma~\ref{lem:positive-mode} gives
$e^{S_E(m;\theta)}=1/\phi_E(m;\theta)\leq C_1e^{\gamma m}$.
Together with the right cutoff, this proves finiteness of $M_E$.
It is positive because the datum is nonzero. The linear solution with
the same datum and coefficient $V$ has the nonnegative kernel formula
$z(t,n)=\sum_m\mathcal H_\theta(t;n,m)u_0(m)$. Positivity and
\eqref{eq:intro-kernel} give
\[
 u(t,n)\leq z(t,n)
 =e^{Et-S_E(n;\theta)}
       \sum_{m<J}p_{E,\theta}(t;n,m)e^{S_E(m;\theta)}u_0(m).
\]
The equality follows first for finite truncations, then by monotone
convergence; the final sum is bounded by $M_E$, since the transition
probabilities are at most one.
For $n\geq J+1$ and $m<J$ we have $n-m\geq n-J+1\geq2$.
Dropping the exponential in \eqref{eq:ap-green-global} therefore
proves \eqref{eq:spectral-smoothing-upper}.
For $n\geq J+1$, the right cutoff gives $u_0(n)=0$.
Continuity in time therefore gives $u(\tau_\eta(n),n)=\eta$ at the
finite first arrival. Taking logarithms in
\eqref{eq:spectral-smoothing-upper} at that time proves
\eqref{eq:arrival-half-log}.

To prove the necessary condition, the uniform tail bound gives
$\sup_{m\geq n}\phi_E(m;\theta)\leq C_4\phi_E(n;\theta)$.
Choose a fixed $D$ such that $C_1 M_E C_4 e^{-D}<\eta$ and put
\[
 s_n=\frac{S_E(n;\theta)+\tfrac12\log(n-J+1)-D}{E}.
\]
For large $n$, $s_n>0$ and $s_n\sim n/c$.
Equation \eqref{eq:spectral-smoothing-upper}, applied at each $m\geq n$,
gives $\sup_{m\geq n}u(s_n,m)<\eta$, whence $X_\eta(s_n)\leq n-1$.
The assumed lower bound now yields
\[
 n-1\geq\frac{S_E(n;\theta)+\tfrac12\log(n-J+1)-D}{\mu}
                        -\kappa\log s_n-C_3.
\]
Use $S_E(n;\theta)=\mu n+\chi_E(n;\theta)$ and
$\log s_n=\log(n+2)+O(1)$ to obtain
\eqref{eq:stronger-necessary-sum}.
Finally, at an interior minimiser,
Proposition~\ref{prop:interior-spread} gives $X_\eta(t)/t\to c_*>0$.
The superlevel value at that site is at least $\eta$. Apply
\eqref{eq:spectral-smoothing-upper} there and use
$\log(X_\eta(t)-J+1)=\log t+O(1)$ to obtain
\eqref{eq:nonlinear-spectral-half-log}.
\end{proof}

The factor $(n-J+1)^{-1/2}$ in
\eqref{eq:spectral-smoothing-upper} produces the term
$\frac12\log(n+2)$ in the necessary condition
\eqref{eq:stronger-necessary-sum}.

\subsection{Identification of the spreading speed}

Proposition~\ref{prop:interior-spread} proves the first-order result
needed for our constructions. The following proposition also covers
coefficients for which the infimum is approached at the spectral
endpoint. The phase-uniform single-site estimate was proved in
\cite[Proposition~4.4]{LWWZ}; Lemma~\ref{lem:full-rate-interior-invasion}
also derives it from the kernel estimates below.

\begin{proposition}\label{prop:spread}
Let $V\in C(\T)$, $\min V>0$, and $\alpha\notin\Q$. Define $\cstar$ by
\eqref{eq:speed}. For every datum satisfying \eqref{eq:data} and every
$\eta\in(0,1)$,
\begin{equation}\label{eq:first-order}
 \frac{X_\eta(t)}{t}\to\cstar\quad\text{as }t\to\infty.
\end{equation}
\end{proposition}

\begin{proof}
The interior-minimum case follows from
\mbox{Proposition~\ref{prop:interior-spread}}. For the spectral-endpoint
case, Proposition~4.4 of \cite{LWWZ} states that the solution $v$ with initial value $v(0,0)=\beta\in(0,1]$ and
$v(0,n)=0$ for $n\neq0$ satisfies
\begin{equation}\label{eq:cited-spreading}
 \lim_{t\to\infty}\inf_{0\leq n\leq wt}v(t,n;\theta)=1
 \quad\text{for }0\leq w<\cstar,
\end{equation}
uniformly in the phase. There $L(E)$ denotes the Lyapunov exponent. By
Lemma~\ref{lem:lyapunov}, the speed $\inf_{E>\lambda_1}E/L(E)$
therefore equals $\cstar$ in \eqref{eq:speed}. The assumptions of that proposition are exactly
$V>0$, continuity on the compact phase space, and the irrational rotation
used here. Thus \eqref{eq:cited-spreading} applies to the phase family used
here and supplies the lower estimate in this additional case.

The number $\cstar$ is finite and positive. Finiteness follows by
evaluating the quotient at any fixed $E>\lambda_1(V)$. To see positivity,
the lower bound on the diagonal resolvent in
\eqref{eq:positive-series} gives $\mu_V(E)\leq\log(E+b)$, with a fixed
$b$ which may be increased so that $E+b>1$. Therefore
$E/\mu_V(E)\to\infty$ as $E\to\infty$. On every bounded interval of
energies above $\lambda_1(V)$, the same estimate and
$E\geq\min V>0$ bound the quotient away from zero.

Choose a site $m$ with $u_0(m)>0$, and compare $u$ with the corresponding
single-site solution at $m$. Translation shifts the phase and preserves the spectral speed. Equation \eqref{eq:cited-spreading} gives
$\liminf_{t\to\infty}X_\eta(t)/t\geq w$ for every $w<\cstar$.

For the reverse inequality, fix $c>\cstar$ and choose
$E>\lambda_1(V)$ with $E/\mu_V(E)<c$. Lemmas~\ref{lem:positive-mode}
and \ref{lem:spectral-super} give $C_3>0$ such that
$u(t,n)\leq C_3e^{Et}\phi_E(n;\theta)$ for $t\geq0$ and $n\in\Z$.
By \eqref{eq:mu-mean}, choose $\rho>0$ small enough that
$E-c(\mu_V(E)-\rho)<0$ and then a constant $C_2(\rho)$ so that
$S_E(n;\theta)\geq(\mu_V(E)-\rho)n-C_2(\rho)$ for $n\geq0$. Thus
\[
 \sup_{n\geq ct}u(t,n)
 \leq C_3 e^{C_2(\rho)}\exp\big((E-c(\mu_V(E)-\rho))t\big)\to0.
\]
This proves $\limsup X_\eta(t)/t\leq c$. Let $c\downarrow\cstar$ and
$w\uparrow\cstar$.
\end{proof}

Proposition~\ref{prop:spread} gives the same first-order speed for
every phase in the family $V(\theta+n\alpha)$. The subsequent
constructions prescribe the signed sums $\chi_E(n;\theta)$ at
$\theta=0$, and their delay estimates are stated at this phase.

\subsection{The linear equation with finitely supported initial data}

Let $u_0:\Z\to[0,\infty)$ be nonzero and finitely supported. For the solution
$z_t=\mathcal L_\theta z$, $z(0,\cdot)=u_0$, set
\begin{equation}\label{eq:compact-cauchy-cumulants}
 T_n=\partial_ES_E(n;\theta),\qquad
 A_n=-\partial_E^2S_E(n;\theta),\qquad
 B_n=\partial_E^3S_E(n;\theta),
\end{equation}
for $n\in\Z$, $E>\lambda_1(V)$, and $\theta\in\T$.
Define the two finite sums
\begin{equation}\label{eq:compact-cauchy-amplitudes}
 \begin{split}
 M_0(E,\theta)&=\sum_{m\in\Z}
       e^{S_E(m;\theta)}g_m(E;\theta)u_0(m),\\
 M_1(E,\theta)&=\sum_{m\in\Z}e^{S_E(m;\theta)}
       \big(g_m^{[2]}(E;\theta)-g_m(E;\theta)T_m\big)u_0(m).
 \end{split}
\end{equation}
The positivity of the resolvent gives $M_0(E,\theta)>0$.

\begin{proposition}\label{prop:compact-cauchy-expansion}
Let $\mathcal K\subset(\lambda_1(V),\infty)$ be a nonempty compact
interval. There are $C_1,C_2,C_9>0$ and $N_1\in\N$, depending on
$V,\alpha,\mathcal K,u_0$, with the following property.
For $E\in\mathcal K$, $\theta\in\T$, $n\in\Z$ with $n\geq N_1$,
and $t\geq0$ with $|t-T_n|\leq C_9n$, set
$y=(t-T_n)/\sqrt{A_n}$; then
\begin{equation}\label{eq:compact-cauchy-expansion}
 \begin{split}
 e^{-Et+S_E(n;\theta)}z(t,n)
 ={}&\left[
       \frac{M_0}{\sqrt{A_n}}+\frac{M_1}{A_n}y
       +\frac{M_0B_n}{6A_n^2}(y^3-3y)
          \right]\mathcal G(y)+\mathcal R(t,n;E,\theta),\\
 |\mathcal R(t,n;E,\theta)|
 \leq{}&C_1n^{-3/2}e^{-C_2y^2}.
 \end{split}
\end{equation} Here $M_0,M_1$ are evaluated at
$(E,\theta)$. In particular,
\begin{equation}\label{eq:compact-cauchy-center}
 z(T_n,n)=
 \frac{M_0(E,\theta)}{\sqrt{2\pi A_n}}
       e^{ET_n-S_E(n;\theta)}\big(1+O(n^{-1})\big)
 \text{ as }n\to\infty,
\end{equation}
uniformly for $E\in\mathcal K$ and $\theta\in\T$.
\end{proposition}

\begin{proof}
Let $K=\supp u_0$, which is a nonempty finite subset of $\Z$. By
\eqref{eq:intro-kernel},
\begin{equation}\label{eq:compact-cauchy-kernel-sum}
 e^{-Et+S_E(n;\theta)}z(t,n)
   =\sum_{m\in K}e^{S_E(m;\theta)}u_0(m)
                       p_{E,\theta}(t;n,m).
\end{equation}
For each $m\in K$, the cumulants in Theorem~\ref{thm:ap-green} are
\[
 \mathsf T_{m,n}=T_n-T_m,\qquad
 \mathsf A_{m,n}=A_n-A_m,\qquad
 \mathsf B_{m,n}=B_n-B_m.
\]
Since $K$ is finite, Lemma~\ref{lem:energy-analyticity} bounds
$T_m,A_m,B_m$, $e^{S_E(m;\theta)}$, $g_m$, and $g_m^{[2]}$ uniformly
for $m\in K$, $E\in\mathcal K$, and $\theta\in\T$. Moreover,
$C_3^{-1}n\leq A_n\leq C_3n$ and $|B_n|\leq C_3n$ for $n\geq1$.
After reducing $C_9$ and increasing $N_1$, the conditions in
Theorem~\ref{thm:ap-green} hold for every summand in
\eqref{eq:compact-cauchy-kernel-sum} throughout the stated time range.

We record the effect of replacing the cumulants at $m$ by those at zero.
For $A>0$, define
$F(A,s)=A^{-1/2}\mathcal G(s/\sqrt A)$. Its derivatives are
\[
 \partial_sF(A,s)=-A^{-1}\frac{s}{\sqrt A}
                                      \mathcal G(s/\sqrt A),
 \qquad
 \partial_AF(A,s)=\frac{(s/\sqrt A)^2-1}{2A^{3/2}}
                                      \mathcal G(s/\sqrt A).
\]
Its second derivative in $s$ equals
$A^{-3/2}((s/\sqrt A)^2-1)\mathcal G(s/\sqrt A)$.
Apply Taylor's formula first in $s$, between
$t-T_n$ and $t-T_n+T_m$, and then in $A$, between $A_n$ and $A_n-A_m$.
Along these bounded displacements, the variance is comparable to $n$.
The Gaussian factors and their derivatives are bounded by a polynomial
in $|y|$ times $e^{-C_4y^2}$, for some uniform $C_4>0$.
Consequently,
\begin{equation}\label{eq:compact-leading-expansion}
 \frac{1}{\sqrt{A_n-A_m}}
     \mathcal G\left(\frac{t-T_n+T_m}{\sqrt{A_n-A_m}}\right)
 =\left(\frac1{\sqrt{A_n}}-\frac{T_m}{A_n}y\right)\mathcal G(y)
       +O\big(n^{-3/2}e^{-C_5y^2}\big).
\end{equation}
Here and below a smaller positive Gaussian exponent absorbs every fixed
polynomial in $|y|$.

Put $x_m=(t-T_n+T_m)/\sqrt{A_n-A_m}$. The same derivative estimates
give
\begin{align}
 \frac{x_m}{A_n-A_m}\mathcal G(x_m)
   &=\frac{y}{A_n}\mathcal G(y)
          +O\big(n^{-3/2}e^{-C_6y^2}\big),
          \label{eq:compact-return-expansion}\\
 \frac{B_n-B_m}{(A_n-A_m)^2}(x_m^3-3x_m)\mathcal G(x_m)
   &=\frac{B_n}{A_n^2}(y^3-3y)\mathcal G(y)
          +O\big(n^{-3/2}e^{-C_7y^2}\big).
          \label{eq:compact-cubic-expansion}
\end{align}
Indeed, $x_m-y$ is bounded by
$C_8(n^{-1/2}+|y|/n)$, the derivatives of
$x\mathcal G(x)$ and $(x^3-3x)\mathcal G(x)$ have Gaussian bounds,
and the change in $B_n/A_n^2$ is $O(n^{-2})$.

Substitute \eqref{eq:compact-leading-expansion}--\eqref{eq:compact-cubic-expansion}
into \eqref{eq:ap-green-expansion}, multiply by
$e^{S_E(m;\theta)}u_0(m)$, and sum over $m\in K$.
The leading coefficients are exactly $M_0$ and $M_1$ in
\eqref{eq:compact-cauchy-amplitudes}. The finite sum of the remainders
satisfies the bound in \eqref{eq:compact-cauchy-expansion}. This proves
that expansion.

At $t=T_n$, one has $y=0$, so the two displayed correction terms vanish.
The leading term is $M_0/\sqrt{2\pi A_n}$, and the absolute remainder
is $O(n^{-3/2})$. Since $M_0$ has a positive lower bound on the compact
set $\mathcal K\times\T$, division by the leading term gives the
uniform relative estimate \eqref{eq:compact-cauchy-center}.
\end{proof}

\subsection{Choosing the energy from the observation time}

The mean passage time decreases with the spectral parameter. This allows
the Gaussian expansion to be evaluated at its centre for each observation
time in a fixed range. Fix
$\mathcal K=[E_1,E_2]\subset(\lambda_1(V),\infty)$ with $E_1<E_2$.
For $n>m$ and $\theta\in\T$, set
\begin{equation}\label{eq:optimized-time-interval}
 \mathcal T_{m,n}(\theta)
 =[\partial_E\Sigma_{m,n}(E_2;\theta),
   \partial_E\Sigma_{m,n}(E_1;\theta)].
\end{equation}
For $t\in\mathcal T_{m,n}(\theta)$, let $E_{m,n}(t;\theta)$ denote
the solution in $\mathcal K$ of
\begin{equation}\label{eq:optimized-energy}
 \partial_E\Sigma_{m,n}(E_{m,n}(t;\theta);\theta)=t.
\end{equation}
The inequality $\partial_E^2\Sigma_{m,n}<0$ makes this solution unique.
Define also
\begin{equation}\label{eq:optimized-exponent}
 F_{m,n}(t;\theta)
 =E_{m,n}(t;\theta)t
       -\Sigma_{m,n}(E_{m,n}(t;\theta);\theta).
\end{equation}

\begin{lemma}\label{lem:optimized-energy-properties}
For every $n>m$ and $\theta\in\T$, the function
$t\mapsto E_{m,n}(t;\theta)$ is continuous on
$\mathcal T_{m,n}(\theta)$ and continuously differentiable in its
interior. It satisfies
\begin{equation}\label{eq:optimized-energy-derivative}
 \partial_t E_{m,n}(t;\theta)
   =-\frac1{\mathsf A_{m,n}(E_{m,n}(t;\theta);\theta)},
\end{equation}
for $n,m\in\Z$ with $n>m$, $\theta\in\T$, and $t\in\operatorname{int}\mathcal T_{m,n}(\theta)$. Moreover,
\begin{equation}\label{eq:optimized-minimum}
 F_{m,n}(t;\theta)
   =\min_{E\in\mathcal K}
       \{Et-\Sigma_{m,n}(E;\theta)\}
 \quad\text{for }t\in\mathcal T_{m,n}(\theta).
\end{equation}
\end{lemma}

\begin{proof}
For each increment of $\Sigma_{m,n}$,
\eqref{eq:sigma-derivatives} gives
$\partial_E^2\sigma_E<0$. Summing from $m$ to $n-1$ shows that
$\partial_E\Sigma_{m,n}$ is continuous and strictly decreasing on
$\mathcal K$. Its image is exactly the interval in
\eqref{eq:optimized-time-interval}, so its inverse is continuous there.
Since $\partial_E^2\Sigma_{m,n}=-\mathsf A_{m,n}<0$, the inverse
function theorem gives \eqref{eq:optimized-energy-derivative}.

For fixed $t$, the first derivative of
$E\mapsto Et-\Sigma_{m,n}(E;\theta)$ is
$t-\partial_E\Sigma_{m,n}(E;\theta)$, and its second derivative is
$\mathsf A_{m,n}(E;\theta)>0$. Hence this function is strictly convex.
Its derivative vanishes at \eqref{eq:optimized-energy}, including a
one-sided zero at an endpoint. This proves
\eqref{eq:optimized-minimum}.
\end{proof}

\begin{proposition}\label{prop:optimized-kernel}
There are $C_1>0$ and an integer $N_1\geq2$, depending only on
$V,\alpha,\mathcal K$, such that
\begin{equation}\label{eq:optimized-kernel}
 \mathcal H_\theta(t;n,m)
 =e^{F_{m,n}(t;\theta)}
  \frac{g_m(E_{m,n}(t;\theta);\theta)}
       {\sqrt{2\pi\mathsf A_{m,n}(E_{m,n}(t;\theta);\theta)}}
       \big(1+\mathcal R_{m,n}(t;\theta)\big),
\end{equation}
where
\begin{equation}\label{eq:optimized-kernel-error}
 |\mathcal R_{m,n}(t;\theta)|\leq\frac{C_1}{n-m}
 \quad\text{for }\theta\in\T,\ n-m\geq N_1,\
                    t\in\mathcal T_{m,n}(\theta).
\end{equation}
\end{proposition}

\begin{proof}
Fix the parameters in \eqref{eq:optimized-kernel-error} and put
$E=E_{m,n}(t;\theta)$. By definition,
$t=\mathsf T_{m,n}(E;\theta)$. Thus the variable $x$ in
\eqref{eq:ap-green-expansion} is zero. Both correction polynomials
$x$ and $x^3-3x$ vanish, and $\mathcal G(0)=(2\pi)^{-1/2}$.
Theorem~\ref{thm:ap-green} therefore gives
\begin{equation}\label{eq:optimized-centred-probability}
 p_{E,\theta}(t;n,m)
 =\frac{g_m(E;\theta)}
       {\sqrt{2\pi\mathsf A_{m,n}(E;\theta)}}
       +\mathcal E_{E,\theta}(t;n,m),
 \qquad
 |\mathcal E_{E,\theta}(t;n,m)|\leq C_2(n-m)^{-3/2}.
\end{equation}
The diagonal resolvent has a positive lower bound on $\mathcal K$,
and $\mathsf A_{m,n}\leq C_3(n-m)$. Hence the first term on the
right-hand side of \eqref{eq:optimized-centred-probability} is at least
$C_4(n-m)^{-1/2}$ for a number $C_4>0$. Division by this term turns
the absolute error into a relative error bounded by $C_1/(n-m)$.
Finally, \eqref{eq:intro-kernel} gives
$\mathcal H_\theta=e^{Et-\Sigma_{m,n}(E;\theta)}p_{E,\theta}$,
and \eqref{eq:optimized-exponent} identifies the exponential factor.
\end{proof}

\begin{corollary}\label{cor:optimized-log-kernel}
Under the assumptions of Proposition~\ref{prop:optimized-kernel},
there are $C_1>0$ and $N_1\geq2$ such that
\begin{equation}\label{eq:optimized-log-kernel}
 \left|
 \log\mathcal H_\theta(t;n,m)
       -F_{m,n}(t;\theta)+\frac12\log(n-m)
 \right|\leq C_1
\end{equation}
for $\theta\in\T$, $n-m\geq N_1$, and
$t\in\mathcal T_{m,n}(\theta)$.
\end{corollary}

\begin{proof}
Increase $N_1$ until the relative error in
\eqref{eq:optimized-kernel-error} is at most $1/2$.
The upper and lower bounds for $g_m$ and
$\mathsf A_{m,n}/(n-m)$ imply that the logarithm of the prefactor
in \eqref{eq:optimized-kernel} differs from
$-\tfrac12\log(n-m)$ by a bounded quantity. Taking logarithms
in that equation proves \eqref{eq:optimized-log-kernel}.
\end{proof}

For a fixed nonzero finitely supported sequence $u_0\geq0$, the
quantity $M_0$ in \eqref{eq:compact-cauchy-amplitudes} is continuous
and strictly positive on $\mathcal K\times\T$. In particular,
\begin{equation}\label{eq:optimized-data-amplitude}
 0<\inf_{(E,\theta)\in\mathcal K\times\T}M_0(E,\theta)
 \leq\sup_{(E,\theta)\in\mathcal K\times\T}M_0(E,\theta)<\infty.
\end{equation}
For $n>0$ and
$t\in[P_{E_2}(n;\theta),P_{E_1}(n;\theta)]$, write
$E_n(t;\theta)=E_{0,n}(t;\theta)$.

\begin{proposition}\label{prop:optimized-linear-cauchy}
Let $u_0\geq0$ be nonzero and finitely supported. There are $C_1>0$
and an integer $N_1\geq2$, depending on $V,\alpha,\mathcal K,u_0$,
such that
\begin{equation}\label{eq:optimized-linear-cauchy}
 z(t,n;\theta)
 =\frac{M_0(E_n(t;\theta),\theta)}
          {\sqrt{2\pi\mathsf A_{0,n}(E_n(t;\theta);\theta)}}
       e^{E_n(t;\theta)t-S_{E_n(t;\theta)}(n;\theta)}
       \big(1+\mathcal R_n(t;\theta)\big),
\end{equation}
where
\begin{equation}\label{eq:optimized-linear-cauchy-error}
 |\mathcal R_n(t;\theta)|\leq C_1n^{-1}
\end{equation}
for $\theta\in\T$, $n\geq N_1$, and
$P_{E_2}(n;\theta)\leq t\leq P_{E_1}(n;\theta)$.
\end{proposition}

\begin{proof}
Fix $E=E_n(t;\theta)$, so that $t=P_E(n;\theta)$.
The expansion for finitely supported data in
Proposition~\ref{prop:compact-cauchy-expansion}, at its central time,
gives
\[
 z(t,n;\theta)
 =e^{Et-S_E(n;\theta)}
   \left(
    \frac{M_0(E,\theta)}
         {\sqrt{2\pi[-\partial_E^2S_E(n;\theta)]}}
     +O(n^{-3/2})
   \right).
\]
All bounds in that proposition are uniform for $E\in\mathcal K$.
In particular, the displayed error remains uniform after choosing
$E$ from $(t,n,\theta)$. By
\eqref{eq:optimized-data-amplitude}, its leading factor is bounded
below by a positive multiple of $n^{-1/2}$. Division by that factor
gives \eqref{eq:optimized-linear-cauchy-error} and proves the formula.
\end{proof}

\section{Nonlinear spreading}\label{sec:localised-data}

\subsection{Bounds by positive spectral solutions}

For $E>\lambda_1(V)$, $\theta\in\T$ and a bounded nonnegative
sequence $u_0:\Z\to\R$, recall from
\eqref{eq:spectral-moment-general} and
\eqref{eq:spectral-bound-general} that
\[
 M_E(u_0;\theta)=\sum_{m\in\Z}e^{S_E(m;\theta)}u_0(m),
 \qquad
 B_E(u_0;\theta)=\sup_{m\in\Z}e^{S_E(m;\theta)}u_0(m).
\]
We first prove the kernel bound needed to sum over an unbounded
initial support.

\begin{lemma}\label{lem:uniform-time-smoothing}
Let $\mathcal K\subset(\lambda_1(V),\infty)$ be a nonempty compact
interval. There is $C_1\geq1$, depending on $V,\alpha,\mathcal K$, such
that, for $t\geq0$, $n,m\in\Z$, $E\in\mathcal K$, and $\theta\in\T$,
\begin{equation}\label{eq:uniform-time-smoothing}
 p_{E,\theta}(t;n,m)\leq \frac{C_1}{\sqrt{1+t}}.
\end{equation}
\end{lemma}

\begin{proof}
Put $\delta=\min\mathcal K-\lambda_1(V)>0$. By
Lemma~\ref{lem:energy-analyticity}, there is $C_2>0$ such that
$\mathsf T_{m,n}\leq C_2(n-m)$ whenever $n>m$. The constants below
are uniform in the energy and phase. Since $p_{E,\theta}$ is a transition
probability, \eqref{eq:uniform-time-smoothing} holds for $0\leq t\leq1$
after enlarging $C_1$. We therefore fix $t\geq1$.

Suppose first that $N=n-m\geq2$ and $N\geq t/(2C_2)$. By
\eqref{eq:ap-green-global},
\[
 p_{E,\theta}(t;n,m)\leq C_3N^{-1/2}
       \leq C_3(2C_2)^{1/2}t^{-1/2}.
\]
If $2\leq N<t/(2C_2)$, then
$t-\mathsf T_{m,n}\geq t/2$. Consequently,
\[
 \min\left\{\frac{(t-\mathsf T_{m,n})^2}{N},
                      |t-\mathsf T_{m,n}|\right\}
 \geq \min\{C_2/2,1/2\}\,t.
\]
It follows from \eqref{eq:ap-green-global} that
$p_{E,\theta}(t;n,m)\leq C_4e^{-C_5t}$ in this case, for some
$C_4,C_5>0$. This gives the required bound because
$\sup_{t\geq1}\sqrt t\,e^{-C_5t}<\infty$.

It remains to consider $n-m\leq1$. When $m\geq n$,
\eqref{eq:uniform-tail} gives
$\phi_E(m;\theta)/\phi_E(n;\theta)\leq C_6$.
When $m=n-1$, the same ratio is $r_E(n-1;\theta)^{-1}$ and is uniformly
bounded by Lemma~\ref{lem:ratios}. By the self-adjoint spectral estimate,
\[
 |\mathcal H_\theta(t;n,m)|\leq e^{\lambda_1(V)t}
 \text{ for } t\geq0,\ n,m\in\Z.
\]
Substitution in \eqref{eq:intro-kernel} therefore yields
$p_{E,\theta}(t;n,m)\leq C_7e^{-\delta t}$. The three cases establish
\eqref{eq:uniform-time-smoothing}.
\end{proof}

\begin{proposition}\label{prop:weighted-data-upper}
Assume $\min_\T V>0$ and
$M_E(u_0;\theta)<\infty$ for some $E>\lambda_1(V)$. The solution of
\eqref{eq:main} with coefficient $a(n)=V(\theta+n\alpha)$ satisfies
\begin{equation}\label{eq:weighted-data-upper}
 u(t,n)\leq
 \min\left\{1,
    \frac{C_1 M_E(u_0;\theta)}{\sqrt{1+t}}
                   e^{Et-S_E(n;\theta)}\right\}
 \text{ for } t\geq0,\ n\in\Z,
\end{equation}
where $C_1$ depends on $V,\alpha,E$. For every
$\delta\in(0,1/2)$, there are $C_2>0$ and $N_1\in\N$ such that
\begin{equation}\label{eq:weighted-arrival-lower}
 \tau_\eta(n)\geq
 \frac{S_E(n;\theta)}{E}
       +\frac{\log(n+2)}{2E}-C_2
 \text{ for } n\geq N_1,\ \eta\in I_\delta.
\end{equation}
The constants $C_2,N_1$ may also depend on $u_0,\theta,\delta$.
\end{proposition}

\begin{proof}
Let $z$ solve $z_t=\mathcal L_\theta z$ with $z(0,\cdot)=u_0$.
Since $V(\theta+n\alpha)u(1-u)\leq V(\theta+n\alpha)u$ on $[0,1]$,
comparison gives $u\leq z$. For finitely supported truncations of $u_0$,
\eqref{eq:intro-kernel} gives
\[
 z(t,n)=e^{Et-S_E(n;\theta)}
       \sum_{m\in\Z}p_{E,\theta}(t;n,m)
                        e^{S_E(m;\theta)}u_0(m).
\]
Both sides converge monotonically as the truncation increases. The
bounded semigroup kernel gives the linear solution on the left, and the
series on the right is bounded by $M_E(u_0;\theta)$. Thus the identity
holds for the original datum. By Lemma~\ref{lem:uniform-time-smoothing},
it implies \eqref{eq:weighted-data-upper}.

By \eqref{eq:mu-mean}, $S_E(n;\theta)/n\to\mu_V(E)>0$. In view of
\eqref{eq:spectral-moment-general},
$u_0(n)\leq M_E(u_0;\theta)e^{-S_E(n;\theta)}\to0$ as $n\to\infty$.
Hence $u_0(n)<\delta$ for all sufficiently large $n$. At each such site,
Lemma~\ref{lem:local-invasion} and continuity in time show that
$\tau_\eta(n)$ is finite and
$u(\tau_\eta(n),n)=\eta$ for every $\eta\in I_\delta$.
Applying \eqref{eq:weighted-data-upper} at this time gives
\begin{equation}\label{eq:arrival-weighted-implicit}
 E\tau_\eta(n)\geq S_E(n;\theta)
       +\tfrac12\log(1+\tau_\eta(n))
       +\log\delta-\log\big(C_1M_E(u_0;\theta)\big).
\end{equation}
Since $\log(1+\tau_\eta(n))\geq0$, equation
\eqref{eq:arrival-weighted-implicit} first gives
$\tau_\eta(n)\geq\mu_V(E)n/(2E)$ for all sufficiently large $n$,
uniformly in $\eta\in I_\delta$. Substituting this lower bound into the
logarithm in \eqref{eq:arrival-weighted-implicit} proves
\eqref{eq:weighted-arrival-lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted-critical-data}]
Since $u_0\not\equiv0$, Lemma~\ref{lem:comparison} gives $u(1,0)>0$. Comparison from this time with
the solution whose datum is $u(1,0)\delta_0$ permits us to apply
\eqref{eq:internal-single-site-spread}. More explicitly, for
$0<c<c_*$ choose $w\in(c,c_*)$. For all sufficiently large $t$,
$ct\leq w(t-1)$, so the estimate for the single-site solution at time
$t-1$ covers every site $0\leq n\leq ct$. This proves
\eqref{eq:weighted-invasion}.
In particular, for each $c<c_*$ and all sufficiently large $t$,
$u(t,\lfloor ct\rfloor)\geq1-\delta$. Hence
$X_\eta(t)\geq\lfloor ct\rfloor$ for every $\eta\in I_\delta$.

For the upper bound, fix $c>c_*$ and choose $\varepsilon>0$ so that
$E_*-c(\mu_V(E_*)-\varepsilon)<0$. By \eqref{eq:mu-mean}, there is
$C_2>0$ such that
\[
 S_{E_*}(n;\theta)\geq
       (\mu_V(E_*)-\varepsilon)n-C_2
 \text{ for } n\geq0.
\]
By \eqref{eq:spectral-bound-general},
$u_0(n)\leq B_{E_*}(u_0;\theta)\phi_{E_*}(n;\theta)$ for every $n$.
Lemma~\ref{lem:spectral-super} therefore gives
\[
 \sup_{n\geq ct}u(t,n)
 \leq C_3
       e^{[E_*-c(\mu_V(E_*)-\varepsilon)]t}
       \to0 \text{ as }t\to\infty.
\]
The same bound shows that $u(t,n)\to0$ as $n\to\infty$ on each bounded
time interval. The level set is therefore bounded above, and local
invasion makes it nonempty at all sufficiently large times. Its largest
element belongs to $\Z$. Combining the lower and upper estimates and
letting $c$ approach $c_*$ from both sides gives
\eqref{eq:weighted-first-order}, uniformly over $I_\delta$.

Assume now that $M_{E_*}(u_0;\theta)<\infty$.
At $n=X_\eta(t)$ the value of $u$ is at least $\eta\geq\delta$.
Taking logarithms in \eqref{eq:weighted-data-upper} at this site gives
\eqref{eq:weighted-critical-half-log} directly.

To prove \eqref{eq:weighted-arrival-first-order} under the assumption
$B_{E_*}(u_0;\theta)<\infty$, fix $c>c_*$.
Since $E_*>0$, the spectral supersolution bounds all times before $n/c$:
\[
 \sup_{0\leq t\leq n/c}u(t,n)
 \leq B_{E_*}(u_0;\theta)
                 e^{E_*n/c-S_{E_*}(n;\theta)}
 \to0 \text{ as }n\to\infty.
\]
Indeed, the exponent divided by $n$ tends to
$E_*/c-\mu_V(E_*)<0$. Thus $\tau_\eta(n)\geq n/c$ for all
sufficiently large $n$, uniformly in $\eta\in I_\delta$.
For $0<w<c_*$, \eqref{eq:weighted-invasion} gives
$u(n/w,n)\geq1-\delta$ for every sufficiently large integer $n$.
Hence $\tau_\eta(n)\leq n/w$ uniformly over $I_\delta$.
Letting $c\downarrow c_*$ and $w\uparrow c_*$ proves
\eqref{eq:weighted-arrival-first-order}.

Finally, at phase zero and for each of the constructed coefficients,
\eqref{eq:spectral-bound-general} gives
\[
 u_0(n)\leq B_{E_*}(u_0;0)\phi_{E_*}(n;0)
 \text{ for } n\in\Z.
\]
Thus Lemma~\ref{lem:spectral-super} applies to these data. The proofs
of the upper and vanishing estimates in
Parts~\textup{(i)} and~\textup{(ii)} of Theorem~\ref{prop:any-rate} use precisely this
domination. Their lower first-order estimates follow from
\eqref{eq:weighted-invasion}, which completes the extension.
\end{proof}

\begin{proposition}\label{prop:weighted-necessary-condition}
Assume $\min_\T V>0$, $E>\lambda_1(V)$, and
$M_E(u_0;\theta)<\infty$. Put $\mu=\mu_V(E)$ and $c=E/\mu$.
If, for some $\eta\in(0,1)$ and $\kappa,C_1\in\R$,
\begin{equation}\label{eq:weighted-level-lower-hypothesis}
 X_\eta(t)\geq ct-\kappa\log t-C_1
 \text{ for all sufficiently large }t,
\end{equation}
then there are $C_2>0$ and $N_1\in\N$ such that
\begin{equation}\label{eq:weighted-necessary-condition}
 \chi_E(n;\theta)
       \leq(\mu\kappa-\tfrac12)\log(n+2)+C_2
 \text{ for }n\geq N_1.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:uniform-tail}, there is $C_3\geq1$ such that
$e^{-S_E(m;\theta)}\leq C_3e^{-S_E(n;\theta)}$ whenever $m\geq n$.
Choose a positive number $D$, to be fixed below, and define
\[
 s_n=\frac{S_E(n;\theta)+\tfrac12\log(n+2)-D}{E}
 \text{ for all sufficiently large integers }n.
\]
Equation~\eqref{eq:mu-mean} gives $s_n/n\to1/c$, so $s_n>0$ and
$\sqrt{(n+2)/(1+s_n)}\leq C_4$ for all sufficiently large $n$.
Using \eqref{eq:weighted-data-upper} and the bound on the spectral tail,
we obtain
\[
 \sup_{m\geq n}u(s_n,m)
 \leq C_5M_E(u_0;\theta)e^{-D}
             \sqrt{\frac{n+2}{1+s_n}}
 \leq C_4C_5M_E(u_0;\theta)e^{-D}.
\]
Choose $D$ so that the last expression is less than $\eta$. Then
$X_\eta(s_n)\leq n-1$. By \eqref{eq:weighted-level-lower-hypothesis},
\[
 n-1\geq
 \frac{S_E(n;\theta)+\tfrac12\log(n+2)-D}{\mu}
                    -\kappa\log s_n-C_1.
\]
Since $\log s_n=\log(n+2)+O(1)$ and
$S_E(n;\theta)=\mu n+\chi_E(n;\theta)$, rearranging this inequality
gives \eqref{eq:weighted-necessary-condition}.
\end{proof}

The next proposition characterises the bounded nonnegative initial
sequences for which the linear solution obeys
$e^{-Et+S_E(n;\theta)}z(t,n)\leq C_1(1+t)^{-1/2}$ for all
$t\geq0$ and $n\in\Z$, with one constant $C_1>0$.

\begin{proposition}\label{prop:linear-moment-exact-limit}
Let $V\in C(\T;\R)$ and $\alpha\notin\Q$. Fix
$E>\lambda_1(V)$ and $\theta\in\T$, and let $u_0$ be a
bounded nonnegative sequence. Let $z(t,\cdot)=e^{t\mathcal L_\theta}u_0$,
where the semigroup acts on $\ell^\infty(\Z)$, and put
$t_N=\partial_ES_E(N;\theta)$ for $N\geq1$.
Then $t_N>0$, $t_N/N\to\mu_V'(E)$, and
\begin{equation}\label{eq:linear-moment-exact-limit}
 \begin{split}
 &\lim_{N\to\infty}\sqrt{t_N}\,
 e^{-Et_N+S_E(N;\theta)}z(t_N,N)\\
 &\hspace{12mm}=
 \left(\frac{\mu_V'(E)}{-2\pi\mu_V''(E)}\right)^{1/2}
 \sum_{m\in\Z}g_m(E;\theta)e^{S_E(m;\theta)}u_0(m).
 \end{split}
\end{equation}
The equality is interpreted in $[0,\infty]$.
Consequently, $M_E(u_0;\theta)<\infty$ is equivalent to
\begin{equation}\label{eq:linear-moment-equivalent-bound}
 \sup_{\substack{t\geq0\\n\in\Z}}
 \sqrt{1+t}\,e^{-Et+S_E(n;\theta)}z(t,n)<\infty.
\end{equation}
\end{proposition}

We next characterize both the bound uniform in the phase and uniform
convergence in \eqref{eq:linear-moment-exact-limit}.
Let $V\in C(\T;\R)$ and $\alpha\notin\Q$.
Fix $E>\lambda_1(V)$ and a bounded nonnegative sequence $u_0$. For $\theta\in\T$, set
$z_\theta(t,\cdot)=e^{t\mathcal L_\theta}u_0$ on
$\ell^\infty(\Z)$. For integers $N\geq1$ and phases $\theta\in\T$,
define
\begin{equation}\label{eq:uniform-moment-normalizations}
 \begin{aligned}
 t_N(\theta)&=\partial_ES_E(N;\theta),\\
 \mathcal Z_{E,N}(\theta)
  &=\sqrt{t_N(\theta)}\,
    e^{-Et_N(\theta)+S_E(N;\theta)}
                   z_\theta(t_N(\theta),N),\\
 \mathcal Z_E(\theta)
  &=\left(\frac{\mu_V'(E)}{-2\pi\mu_V''(E)}\right)^{1/2}
       \sum_{m\in\Z}g_m(E;\theta)e^{S_E(m;\theta)}u_0(m)
 \end{aligned}.
\end{equation}
The last series has values in $[0,\infty]$.

\begin{corollary}\label{cor:uniform-moment-criteria}
Fix $V\in C(\T;\R)$, $\alpha\notin\Q$, $E>\lambda_1(V)$
and a bounded nonnegative sequence $u_0$. Use $z_\theta$,
$\mathcal Z_{E,N}$ and $\mathcal Z_E$ as defined in
\eqref{eq:uniform-moment-normalizations}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The condition
\begin{equation}\label{eq:uniform-moment-bounded}
 \sup_{\theta\in\T}M_E(u_0;\theta)<\infty
\end{equation}
is equivalent to
\begin{equation}\label{eq:uniform-moment-gaussian-bound}
 \sup_{\substack{\theta\in\T,\ t\geq0\\ n\in\Z}}
 \sqrt{1+t}\,e^{-Et+S_E(n;\theta)}z_\theta(t,n)<\infty.
\end{equation}
\item The condition
\begin{equation}\label{eq:uniform-moment-tails}
 \lim_{J\to\infty}\sup_{\theta\in\T}
       \sum_{|m|>J}e^{S_E(m;\theta)}u_0(m)=0
\end{equation}
is equivalent to finiteness of $\mathcal Z_E(\theta)$ for every
$\theta\in\T$ together with
\begin{equation}\label{eq:uniform-moment-central-limit}
 \lim_{N\to\infty}\sup_{\theta\in\T}
       |\mathcal Z_{E,N}(\theta)-\mathcal Z_E(\theta)|=0.
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Proposition~\ref{prop:linear-moment-exact-limit}]
Positivity of $\partial_E\sigma_E$ and its uniform ergodic average
give $t_N>0$ and $t_N/N\to\mu_V'(E)>0$, by
Lemma~\ref{lem:energy-analyticity}. For a fixed integer $m$,
\[
 t_N-\mathsf T_{m,N}=\partial_ES_E(m;\theta),\qquad
 \frac{\mathsf A_{m,N}}N\longrightarrow-\mu_V''(E)>0
 \text{ as }N\to\infty.
\]
For the fixed $m$ and $\theta$, the difference
$t_N-\mathsf T_{m,N}$ is independent of $N$, whereas
$\mathsf A_{m,N}$ grows linearly with $N$.
Applying \eqref{eq:ap-green-expansion} at $t=t_N$ therefore gives
\begin{equation}\label{eq:linear-moment-fixed-site-limit}
 \lim_{N\to\infty}\sqrt{t_N}\,p_{E,\theta}(t_N;N,m)
 =g_m(E;\theta)
   \left(\frac{\mu_V'(E)}{-2\pi\mu_V''(E)}\right)^{1/2}
 \text{ for each }m\in\Z.
\end{equation}
Indeed, the normalised displacement tends to zero, the leading
Gaussian tends to $1/\sqrt{2\pi}$, and the remaining terms vanish
after multiplication by $\sqrt{t_N}$.

The semigroup representation, first for finite truncations and then
by monotone convergence, yields
\begin{equation}\label{eq:linear-moment-kernel-sum}
 \sqrt{t_N}\,e^{-Et_N+S_E(N;\theta)}z(t_N,N)
 =\sum_{m\in\Z}\sqrt{t_N}\,p_{E,\theta}(t_N;N,m)
                         e^{S_E(m;\theta)}u_0(m).
\end{equation}
If $M_E(u_0;\theta)<\infty$, Lemma~\ref{lem:uniform-time-smoothing}
dominates each summand by $C_1e^{S_E(m;\theta)}u_0(m)$, with
$C_1$ independent of $N,m$. Dominated convergence and
\eqref{eq:linear-moment-fixed-site-limit} prove
\eqref{eq:linear-moment-exact-limit} in this case.

If $M_E(u_0;\theta)=\infty$, Lemma~\ref{lem:green} gives a
positive uniform lower bound for $g_m(E;\theta)$. Fix an integer
$J\geq1$ and retain only $|m|\leq J$ in the nonnegative sum
\eqref{eq:linear-moment-kernel-sum}. First let $N\to\infty$ and
apply \eqref{eq:linear-moment-fixed-site-limit} to this finite sum.
The lower limit of the left-hand side is at least
\[
 \left(\frac{\mu_V'(E)}{-2\pi\mu_V''(E)}\right)^{1/2}
 \sum_{|m|\leq J}g_m(E;\theta)e^{S_E(m;\theta)}u_0(m)
 \text{ for every }J\geq1.
\]
Letting $J\to\infty$ now makes this lower bound infinite.
Consequently, the left-hand side of
\eqref{eq:linear-moment-exact-limit} tends to infinity. This proves
the extended-valued equality.
Finally, Lemma~\ref{lem:uniform-time-smoothing} shows that finite $M_E$
implies \eqref{eq:linear-moment-equivalent-bound}.
Conversely, \eqref{eq:linear-moment-exact-limit} shows that this bound
implies finite $M_E$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:uniform-moment-criteria}]
We first prove the equivalence of the two bounds. The semigroup
identity and Lemma~\ref{lem:uniform-time-smoothing} give
\begin{equation}\label{eq:uniform-moment-smoothing-bound}
 \sqrt{1+t}\,e^{-Et+S_E(n;\theta)}z_\theta(t,n)
 \leq C_1 M_E(u_0;\theta)
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T,
\end{equation}
where $C_1$ depends only on $V,\alpha,E$. Hence
\eqref{eq:uniform-moment-bounded} implies
\eqref{eq:uniform-moment-gaussian-bound}.
Conversely, suppose the supremum in
\eqref{eq:uniform-moment-gaussian-bound} is $C_2<\infty$.
Since $\sqrt{t_N(\theta)}\leq\sqrt{1+t_N(\theta)}$,
Proposition~\ref{prop:linear-moment-exact-limit} yields
$\mathcal Z_E(\theta)\leq C_2$ for each $\theta\in\T$.
Lemma~\ref{lem:green}, with the full-line interval, gives a number $C_3>0$,
independent of $m,\theta$, such that $g_m(E;\theta)\geq C_3$.
By \eqref{eq:uniform-moment-normalizations},
\[
 M_E(u_0;\theta)
 \leq C_3^{-1}
       \left(\frac{-2\pi\mu_V''(E)}{\mu_V'(E)}\right)^{1/2}C_2
 \quad\text{for }\theta\in\T.
\]
This proves \eqref{eq:uniform-moment-bounded}.

We next assume \eqref{eq:uniform-moment-tails}. For each fixed
$m\in\Z$, the proof of
\eqref{eq:linear-moment-fixed-site-limit} is uniform in $\theta$.
Indeed, $\partial_ES_E(m;\theta)$ is bounded on $\T$, the
averages of the energy derivatives converge uniformly by
Lemmas~\ref{lem:mean} and \ref{lem:energy-analyticity}, and the remainder in
\eqref{eq:ap-green-expansion} is uniform in the phase. Consequently,
\begin{equation}\label{eq:uniform-moment-fixed-site}
 \lim_{N\to\infty}\sup_{\theta\in\T}
 \left|
 \sqrt{t_N(\theta)}\,
       p_{E,\theta}(t_N(\theta);N,m)
 -g_m(E;\theta)
       \left(\frac{\mu_V'(E)}{-2\pi\mu_V''(E)}\right)^{1/2}
 \right|=0
 \quad\text{for each }m\in\Z.
\end{equation}
For a fixed integer $J\geq1$, multiply
\eqref{eq:uniform-moment-fixed-site} by
$e^{S_E(m;\theta)}u_0(m)$ and sum over $|m|\leq J$.
The factors in this finite sum are bounded uniformly in the phase,
so the resulting difference tends to zero uniformly in $\theta$.
By Lemma~\ref{lem:uniform-time-smoothing} and the resolvent norm
bound $g_m(E;\theta)\leq(E-\lambda_1(V))^{-1}$, the absolute value of
the remaining difference is at most
\[
 C_4\sum_{|m|>J}e^{S_E(m;\theta)}u_0(m)
 \quad\text{for }N\geq1,\ \theta\in\T,
\]
with $C_4$ depending only on $V,\alpha,E$. First let $N\to\infty$
at fixed $J$, and then let $J\to\infty$. In view of
\eqref{eq:uniform-moment-tails} and
\eqref{eq:linear-moment-kernel-sum}, this proves
\eqref{eq:uniform-moment-central-limit}. The same tail bound and
the finite sum over $|m|\leq J$ show that $\mathcal Z_E$ is finite.

Finally, suppose that $\mathcal Z_E$ is finite at every phase and
\eqref{eq:uniform-moment-central-limit} holds. The map
$\theta\mapsto\mathcal L_\theta$ is continuous in operator norm
on $\ell^\infty(\Z)$. The exponential series therefore shows
that $(t,\theta)\mapsto e^{t\mathcal L_\theta}u_0$ is continuous
in $\ell^\infty(\Z)$ on each bounded time interval.
The functions $t_N$ and $S_E(N;\cdot)$ are continuous, by the
resolvent construction and Lemma~\ref{lem:energy-analyticity}.
It follows that $\mathcal Z_{E,N}$ is continuous on $\T$ for
each fixed $N$, and its uniform limit $\mathcal Z_E$ is continuous.

The finite partial sums defining $\mathcal Z_E$ in
\eqref{eq:uniform-moment-normalizations} are continuous and
increase pointwise to this continuous function. Their convergence
is uniform: for any $\varepsilon>0$, the open sets on which a
partial sum exceeds $\mathcal Z_E-\varepsilon$ form an increasing
cover of the compact space $\T$, so one of these sets is all of
$\T$. Thus the series with factors $g_m(E;\theta)$ has uniformly
vanishing tails. The lower bound $g_m(E;\theta)\geq C_3$ then
implies \eqref{eq:uniform-moment-tails}, completing the proof.
\end{proof}

\subsection{Decaying initial sequences}

We first assume that the spectral quotient has an interior minimiser
$E_*>\lambda_1(V)$ and write $\mu_*=\mu_V(E_*)$.
The initial sequence satisfies \eqref{eq:asymptotic-critical-tail}:
$\sup_{n\geq0}e^{(\mu_*-\kappa)n}u_0(n)<\infty$ for every
$\kappa\in(0,\mu_*)$.

\begin{lemma}\label{lem:asymptotic-critical-spectral-bounds}
Assume $\min_\T V>0$, and suppose that $E_*$ is an interior
minimiser of $E/\mu_V(E)$. Put $\mu_*=\mu_V(E_*)$. If
\eqref{eq:asymptotic-critical-tail} holds, then
\begin{equation}\label{eq:below-critical-spectral-bounds}
 \sup_{\theta\in\T}B_E(u_0;\theta)<\infty
 \text{ for every }E\in(\lambda_1(V),E_*).
\end{equation}
In fact,
\begin{equation}\label{eq:below-critical-spectral-moments}
 \sup_{\theta\in\T}M_E(u_0;\theta)<\infty
 \text{ for every }E\in(\lambda_1(V),E_*).
\end{equation}
\end{lemma}

\begin{proof}
Fix $E\in(\lambda_1(V),E_*)$. Strict increase of $\mu_V$ gives
$\mu_V(E)<\mu_*$. Choose
$\mu_V(E)<\beta_1<\beta_2<\mu_*$. By
\eqref{eq:asymptotic-critical-tail},
$u_0(n)\leq C_1e^{-\beta_2 n}$ for $n\geq0$. Uniform convergence
in \eqref{eq:mu-mean} gives $C_2>0$ such that
\[
 S_E(n;\theta)\leq\beta_1 n+C_2
 \text{ for }n\geq0,\ \theta\in\T.
\]
Therefore
$e^{S_E(n;\theta)}u_0(n)\leq C_1e^{C_2}e^{-(\beta_2-\beta_1)n}$
on the nonnegative integers. On the negative integers, the same uniform
convergence and $\mu_V(E)>0$ give
$S_E(n;\theta)\leq\mu_V(E)n/2+C_3$. Since $u_0\leq1$, this
gives a geometric bound on the remaining terms as well. Summing
the two bounds proves \eqref{eq:below-critical-spectral-moments}
uniformly in phase. Since $B_E\leq M_E$, equation
\eqref{eq:below-critical-spectral-bounds} follows.
\end{proof}

\begin{proof}[The interior-minimum case of Theorem~\ref{thm:all-potentials-critical-tails}]
Fix $c>c_*$. By continuity of $E/\mu_V(E)$ at $E_*$, there is
$E\in(\lambda_1(V),E_*)$ such that $E/\mu_V(E)<c$.
Choose $\beta\in(E/c,\mu_V(E))$. Uniform convergence in
\eqref{eq:mu-mean} gives
$S_E(n;\theta)\geq\beta n-C_1$ for $n\geq0$ and
$\theta\in\T$. Applying Lemma~\ref{lem:spectral-super} with
\eqref{eq:below-critical-spectral-bounds}, we obtain
\begin{equation}\label{eq:asymptotic-critical-exterior}
 \sup_{\substack{\theta\in\T\\n\geq ct}}u(t,n;\theta)
 \leq C_2e^{(E-c\beta)t}\longrightarrow0
 \text{ as }t\to\infty.
\end{equation}
The underlying estimate $u(t,n;\theta)\leq C_2e^{Et-\beta n}$
for $n\geq0$ also gives decay as $n\to\infty$, uniformly on every
bounded time interval and in phase. In particular, all right level
sets are bounded above.

Choose $m_0\in\Z$ with $u_0(m_0)>0$. Since the reaction is
nonnegative on $[0,1]$, comparison with the discrete heat equation gives
$u(1,0;\theta)\geq C_3>0$ uniformly in phase, where
$C_3=u_0(m_0)(e^\Delta\mathbf1_{\{m_0\}})(0)$.
Positivity follows from the positive heat kernel, as in
Lemma~\ref{lem:comparison}. Comparison from time one with datum
$C_3\mathbf1_{\{0\}}$ and Proposition~\ref{prop:interior-spread}
prove \eqref{eq:asymptotic-critical-invasion}: for each $c<c_*$,
choose $w\in(c,c_*)$ and use $ct\leq w(t-1)$ for large $t$ in
\eqref{eq:internal-single-site-spread}. Thus the right level sets
are nonempty for large times.
At $n=\lfloor c_1t\rfloor$, where $0<c_1<c_*$, the invasion
estimate yields $u(t,n;\theta)\geq1-\delta$ for large $t$,
uniformly in $\theta$. Combining this lower bound with
\eqref{eq:asymptotic-critical-exterior}, then letting $c_1\uparrow c_*$
and $c\downarrow c_*$, proves
\eqref{eq:asymptotic-critical-first-order}.

For the arrivals, the spectral bound used in
\eqref{eq:asymptotic-critical-exterior} gives
\[
 \sup_{\substack{\theta\in\T\\0\leq t\leq N/c}}u(t,N;\theta)
 \leq C_2e^{(E/c-\beta)N}\longrightarrow0
 \text{ as }N\to\infty.
\]
Here $E>0$, since $\lambda_1(V)\geq\min_\T V>0$.
This excludes every time before $N/c$, uniformly over levels in
$I_\delta$. Conversely, for $0<c_1<c_*$, applying
\eqref{eq:asymptotic-critical-invasion} at time $N/c_1$ with an
intermediate speed in $(c_1,c_*)$ gives
$u(N/c_1,N;\theta)\geq1-\delta$ for large $N$, uniformly in phase.
Hence $N/c\leq\tau_\eta(N;\theta)\leq N/c_1$ for large $N$.
Letting the two speeds approach $c_*$ proves
\eqref{eq:asymptotic-critical-arrival}.
\end{proof}

\begin{remark}\label{rem:asymptotic-critical-strict-extension}
For any fixed phase $\theta_0$, define
\begin{equation}\label{eq:critical-data-infinite-bound}
 u_0(n)=
 \begin{cases}
  \min\{1,(n+1)e^{-S_{E_*}(n;\theta_0)}\},&\text{for }n\geq0,\\
  0,&\text{for }n<0.
 \end{cases}
\end{equation}
Since $S_{E_*}(n;\theta_0)/n\to\mu_*>0$, the second argument of
the minimum is selected for all sufficiently large $n$.
Consequently, $B_{E_*}(u_0;\theta_0)=\infty$.
The same limit verifies \eqref{eq:asymptotic-critical-tail}, so
Theorem~\ref{thm:asymptotic-critical-data} applies to this datum.
\end{remark}

\subsection{Reflection and general exponential rates}

To transfer rightward estimates to the left, we use the reflected
potential $V^{\rm r}(\vartheta)=V(-\vartheta)$ from
\eqref{eq:reflected-potential} and the positive solutions
$\phi_E^\pm$ from \eqref{eq:left-mode-definition}.

\begin{lemma}\label{lem:reflection-exponent}
For every $E>\lambda_1(V)$, $n\in\Z$ and $\theta\in\T$,
\begin{equation}\label{eq:two-mode-product}
 \phi_E^+(n;\theta)\phi_E^-(n;\theta)
       =\frac{g_n(E;\theta)}{g_0(E;\theta)}.
\end{equation}
The reflected potential has the same spectral endpoint and exponent:
\begin{equation}\label{eq:reflected-exponent}
 \lambda_1(V^{\rm r})=\lambda_1(V),\qquad
 \mu_{V^{\rm r}}(E)=\mu_V(E)
 \quad\text{for }E>\lambda_1(V).
\end{equation}
In particular, its spectral spreading speed is $c_*$.
For $N\geq0$ the corresponding centred spectral sums satisfy
\begin{equation}\label{eq:reflected-centered-sum}
 S_E^-(-N;\theta)-\mu_V(E)N
 =-\chi_E(-N;\theta)
       -\log\frac{g_{-N}(E;\theta)}{g_0(E;\theta)}.
\end{equation}
The last logarithm is bounded uniformly in $N$ and $\theta$, and
uniformly in $E$ on each compact subinterval of
$(\lambda_1(V),\infty)$.
\end{lemma}

\begin{proof}
For the reflection $(\mathcal Rv)(n)=v(-n)$ defined in
\eqref{eq:reflected-potential}, one has the unitary identity
\[
 \mathcal R\mathcal L_\theta\mathcal R^{-1}
       =\mathcal L_{V^{\rm r},-\theta}
 \quad\text{on }\ell^2(\Z).
\]
The spectra therefore agree. Lemma~\ref{lem:positive-mode}, applied
to $V^{\rm r}$, shows that $\phi_E^-$ is positive, solves
$\mathcal L_\theta\phi_E^-=E\phi_E^-$, and decays at $-\infty$.

Write $G_E(n,m;\theta)$ for the kernel of
$(E-\mathcal L_\theta)^{-1}$. For $n\geq m$, the resolvent equation
and uniqueness of the positive mode at each end give
\begin{equation}\label{eq:two-mode-green}
 G_E(n,m;\theta)
 =g_m(E;\theta)\frac{\phi_E^+(n;\theta)}{\phi_E^+(m;\theta)}
 =g_n(E;\theta)\frac{\phi_E^-(m;\theta)}{\phi_E^-(n;\theta)}.
\end{equation}
Indeed, as a function of $n>m$, the kernel solves the homogeneous
recurrence and belongs to $\ell^2$ at $+\infty$. Its value at $m$
fixes the first coefficient. Self-adjointness gives
$G_E(n,m;\theta)=G_E(m,n;\theta)$, and the same argument at
$-\infty$ gives the second coefficient. Taking $m=0$ when $n\geq0$,
and taking the ordered pair $(0,n)$ when $n\leq0$, proves
\eqref{eq:two-mode-product}.

Set $M=4+\|V\|_\infty$. The spectral theorem gives
\begin{equation}\label{eq:diagonal-green-two-sided}
 \frac1{E+M}\leq g_n(E;\theta)
       \leq\frac1{E-\lambda_1(V)}
 \quad\text{for }n\in\Z,\ \theta\in\T.
\end{equation}
Consequently the logarithm of the ratio in
\eqref{eq:two-mode-product} is bounded uniformly in $n$ and $\theta$.
Taking logarithms at $n=-N$ yields
\[
 S_E^-(-N;\theta)
   =-S_E^+(-N;\theta)
      -\log\frac{g_{-N}(E;\theta)}{g_0(E;\theta)}
 \quad\text{for }N\geq0.
\]
By the two-sided uniform mean in Lemma~\ref{lem:mean}, division by
$N$ and passage to the limit gives the second equality in
\eqref{eq:reflected-exponent}. Subtracting $\mu_V(E)N$ instead gives
\eqref{eq:reflected-centered-sum}. The uniform assertion on compact
energy intervals follows directly from
\eqref{eq:diagonal-green-two-sided}.
\end{proof}

\begin{lemma}\label{lem:compact-tail}
Assume \eqref{eq:compact-data}, so that
$\supp u_0\subset\{L,L+1,\ldots,R\}$ for fixed integers $L\leq R$.
For $\lambda>0$, define
\[
 A_\lambda=\sum_{m=L}^R e^{\lambda|m|}u_0(m),\qquad
 \omega_\lambda=2\cosh\lambda-2+\max_\T V.
\]
Then
\begin{equation}\label{eq:compact-finite-time-tail}
 u(t,n;\theta)\leq
 A_\lambda\exp\big(\omega_\lambda t-\lambda|n|\big)
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T.
\end{equation}
For every $c>c_*$, there are $C_1,C_2,C_3>0$ such that
\begin{equation}\label{eq:compact-exterior-tail}
 u(t,n;\theta)\leq
 C_1e^{-C_2t-C_3(|n|-ct)}
 \quad\text{for }t\geq0,\ |n|\geq ct,\ \theta\in\T.
\end{equation}
The constants may depend on $V,\alpha,u_0$ and $c$.
\end{lemma}

\begin{proof}
Recall that $p_\Delta(t,k)$ is the kernel of $e^{t\Delta}$. Expanding the two
commuting shift operators gives
\[
 \sum_{k\in\Z}e^{\lambda k}p_\Delta(t,k)
   =\exp\big((2\cosh\lambda-2)t\big)
 \quad\text{for }t\geq0,\ \lambda\in\R.
\]
Since $p_\Delta\geq0$, this identity at $\lambda$ and $-\lambda$ implies
$p_\Delta(t,k)\leq\exp((2\cosh\lambda-2)t-\lambda|k|)$.
The inequality $V(\theta+n\alpha)u(1-u)\leq(\max V)u$ and
Lemma~\ref{lem:comparison} give
\[
 u(t,n;\theta)
 \leq e^{(\max V)t}\sum_{m=L}^R p_\Delta(t,n-m)u_0(m).
\]
Using $|n-m|\geq|n|-|m|$ proves
\eqref{eq:compact-finite-time-tail}.

Fix $c>c_*$. By \eqref{eq:speed}, choose $E>\lambda_1(V)$ with
$E<c\mu_V(E)$, and then choose $\rho\in(0,\mu_V(E))$ such that
$E<c(\mu_V(E)-\rho)$. Lemma~\ref{lem:mean} gives $C_4>0$ with
\[
 S_E^+(n;\theta)\geq(\mu_V(E)-\rho)n-C_4
 \quad\text{for }n\geq0,\ \theta\in\T.
\]
Continuity and positivity of $\phi_E^+$ on the finite support of
$u_0$ allow the comparison constant in
Lemma~\ref{lem:spectral-super} to be chosen uniformly in $\theta$.
Hence
\[
 u(t,n;\theta)\leq
 C_5\exp\big(Et-(\mu_V(E)-\rho)n\big)
 \quad\text{for }t\geq0,\ n\geq0,\ \theta\in\T.
\]
Applying the same estimate to $u(t,-n;\theta)$, with potential
$V^{\rm r}$ and phase $-\theta$, gives the corresponding bound for
$n\leq0$. Lemma~\ref{lem:reflection-exponent} identifies its exponent
with $\mu_V(E)$. Thus \eqref{eq:compact-exterior-tail} follows with
$C_2=c(\mu_V(E)-\rho)-E$ and $C_3=\mu_V(E)-\rho$.
\end{proof}

Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$, and let
$\alpha\notin\Q$. In the rate estimates below, we write
$\lambda_1=\lambda_1(V)$ and $\mu=\mu_V$.
Recall from \eqref{eq:full-rate-endpoint-definitions} that
$\mu_0=\lim_{E\downarrow\lambda_1}\mu(E)$,
$d_0=\lim_{E\downarrow\lambda_1}\mu'(E)$, and $v_0=1/d_0$,
with $1/\infty=0$.
By \eqref{eq:full-rate-definitions},
$\mathcal J(v)=\sup_{E>\lambda_1}\{v\mu(E)-E\}$ and
$\mathcal I(v)=\max\{0,\mathcal J(v)\}$ for $v\geq0$.

\begin{lemma}\label{lem:full-rate-properties}
The functions $\mathcal J$ and $\mathcal I$ are finite, continuous,
and convex on $[0,\infty)$. They satisfy
\begin{equation}\label{eq:full-rate-sign}
 \begin{aligned}
 \mathcal J(v)&<0 &&\text{for }0\leq v<c_*,\\
 \mathcal J(c_*)&=0,\\
 \mathcal I(v)=\mathcal J(v)&>0 &&\text{for }v>c_*.
 \end{aligned}
\end{equation}
For every $v>v_0$, there is a unique $E(v)>\lambda_1$ such that
$\mu'(E(v))=1/v$, and
\begin{equation}\label{eq:full-rate-piecewise-J}
 \mathcal J(v)=
 \begin{cases}
  v\mu_0-\lambda_1,&\text{for }0\leq v\leq v_0,\\
  v\mu(E(v))-E(v),&\text{for }v>v_0.
 \end{cases}
\end{equation}
On $(v_0,\infty)$,
\begin{equation}\label{eq:full-rate-derivatives}
 \mathcal J'(v)=\mu(E(v)),\qquad
 \mathcal J''(v)=-\frac1{v^3\mu''(E(v))}>0
 \quad\text{for }v>v_0.
\end{equation}
The functions $\mathcal I$ and $v\mapsto\mathcal I(v)/v$ are
strictly increasing on $(c_*,\infty)$, and
\begin{equation}\label{eq:full-rate-ratio-infinity}
 \lim_{v\to\infty}\frac{\mathcal I(v)}v=\infty.
\end{equation}
\end{lemma}

\begin{proof}
The resolvent formula \eqref{eq:sigma-derivatives} and the operator
inequality $R^2\leq\|R\|R$, applied to
$R=(E-B_0^+)^{-1}$, give
\begin{equation}\label{eq:full-rate-derivative-bound}
 0<\mu'(E)\leq\frac1{E-\lambda_1}
 \quad\text{for }E>\lambda_1.
\end{equation}
In particular, $\mu'(E)\to0$ as $E\to\infty$. Choose $C_1\geq1$
so that the norm of every half-line restriction is at most $C_1$.
The spectral theorem, followed by the definition of $\mu$, gives
\begin{equation}\label{eq:full-rate-large-energy}
 \log(E-C_1)\leq\mu(E)\leq\log(E+C_1)
 \quad\text{for }E>C_1.
\end{equation}
Thus $E/\mu(E)\to\infty$ as $E\to\infty$. On any bounded energy
interval, $\mu(E)$ is bounded above, whereas $E\geq\lambda_1\geq\min V>0$.
The growth at infinity and the positive lower bound on bounded
energy intervals show that $c_*>0$. Evaluating the quotient at
any fixed $E>\lambda_1$ proves finiteness.

Extend $\mu$ continuously to $E=\lambda_1$ by setting
$\mu(\lambda_1)=\mu_0$. For every fixed $A>0$, equation
\eqref{eq:full-rate-large-energy} shows that
$v\mu(E)-E\to-\infty$ as $E\to\infty$, uniformly for $0\leq v\leq A$.
Consequently the supremum in \eqref{eq:full-rate-definitions} can be
taken over one compact energy interval for all $v\in[0,A]$.
It follows that $\mathcal J$ is finite and continuous. Its convexity
follows from its definition as a supremum of affine functions.
The same properties hold for $\mathcal I=\max\{0,\mathcal J\}$.

By the definition of $c_*$, one has $\mu(E)\leq E/c_*$.
Therefore
\begin{equation}\label{eq:full-rate-subcritical-sign}
 v\mu(E)-E
 \leq-\left(1-\frac v{c_*}\right)\lambda_1<0
 \quad\text{for }E>\lambda_1,\ 0\leq v<c_*.
\end{equation}
This proves the first assertion of \eqref{eq:full-rate-sign}.
If $v>c_*$, some $E>\lambda_1$ satisfies $E/\mu(E)<v$, so
$\mathcal J(v)>0$. Continuity now gives $\mathcal J(c_*)=0$.

The strict decrease of $\mu'$ in Lemma~\ref{lem:concavity}, together
with \eqref{eq:full-rate-derivative-bound}, identifies its range as
$(0,d_0)$. For $v>v_0$, the function $E\mapsto v\mu(E)-E$
therefore has its unique maximum at $E(v)$, where
$\mu'(E(v))=1/v$. If $0\leq v\leq v_0$, its derivative is
nonpositive throughout $(\lambda_1,\infty)$, and its supremum is
its limit at $\lambda_1$. This proves
\eqref{eq:full-rate-piecewise-J}. Implicit differentiation gives
\begin{equation}\label{eq:full-rate-energy-derivative}
 E'(v)=-\frac1{v^2\mu''(E(v))}>0
 \quad\text{for }v>v_0.
\end{equation}
Equations \eqref{eq:full-rate-piecewise-J} and
\eqref{eq:full-rate-energy-derivative} imply
\eqref{eq:full-rate-derivatives}. If $v_0>0$, then
$E(v)\downarrow\lambda_1$ as $v\downarrow v_0$, so the right
derivative of $\mathcal J$ at $v_0$ equals $\mu_0$, the derivative
of its affine expression to the left.

For $c_*<v_1<v_2$, the definition of $\mathcal J$ yields
\begin{equation}\label{eq:full-rate-ratio-strict}
 \frac{\mathcal I(v_2)}{v_2}
 \geq\frac{\mathcal I(v_1)}{v_1}
       +\lambda_1\left(\frac1{v_1}-\frac1{v_2}\right)
 >\frac{\mathcal I(v_1)}{v_1}.
\end{equation}
Indeed, for every $E>\lambda_1$,
$\mu(E)-E/v_2$ exceeds $\mu(E)-E/v_1$ by at least the added
term in \eqref{eq:full-rate-ratio-strict}; taking suprema proves
the inequality. Since $\mathcal I(v_1)>0$, it also implies that
$\mathcal I(v_2)>\mathcal I(v_1)$. Finally, for every fixed
$E>\lambda_1$,
\[
 \frac{\mathcal I(v)}v\geq\mu(E)-\frac Ev
 \quad\text{for }v>c_*.
\]
First let $v\to\infty$, and then let $E\to\infty$ in view of
\eqref{eq:full-rate-large-energy}. This proves
\eqref{eq:full-rate-ratio-infinity}.
\end{proof}

\begin{remark}\label{rem:full-rate-endpoint-geometry}
If $E/\mu(E)$ attains its minimum at $E_*>\lambda_1$, then
$c_*=1/\mu'(E_*)>v_0$. Hence
\eqref{eq:full-rate-definitions} gives
$\mathcal I(v)=v\mu(E(v))-E(v)$ for every $v>c_*$.
This is the expression recorded in \eqref{eq:nonlinear-rate-definition}.
If its infimum is attained at the endpoint after continuous extension,
then $\mu_0>0$, $c_*=\lambda_1/\mu_0\leq v_0$, and
\begin{equation}\label{eq:full-rate-endpoint-I}
 \mathcal I(v)=
 \begin{cases}
  0,&\text{for }0\leq v\leq c_*,\\
  v\mu_0-\lambda_1,&\text{for }c_*<v\leq v_0,\\
  v\mu(E(v))-E(v),&\text{for }v>v_0.
 \end{cases}
\end{equation}
To justify these alternatives, set $G(E)=\mu(E)-E\mu'(E)$.
By Lemma~\ref{lem:concavity}, one has $G'(E)=-E\mu''(E)>0$.
If $G$ vanishes, Lemma~\ref{lem:minimizer} gives the first
alternative. Otherwise $G$ is positive, since
\eqref{eq:full-rate-derivative-bound} and
\eqref{eq:full-rate-large-energy} make it positive for large $E$.
The quotient $E/\mu(E)$ is then strictly increasing.
Its endpoint value is finite and positive, so $\mu_0>0$.
Passing to the endpoint in $E\mu'(E)<\mu(E)$ gives
$d_0\leq\mu_0/\lambda_1$, and therefore $c_*\leq v_0$.
These two alternatives cover all positive continuous potentials.
\end{remark}

\begin{lemma}\label{lem:uniform-spectral-waiting}
For every $\varepsilon>0$, there is $C_1>0$, depending only on
$V$, $\alpha$, and $\varepsilon$, such that
\begin{equation}\label{eq:uniform-spectral-waiting}
 \mathcal H_\theta(t;m,m)
 \geq C_1e^{(\lambda_1-\varepsilon)t}
 \quad\text{for }t\geq0,\ \theta\in\T,\ m\in\Z.
\end{equation}
\end{lemma}

\begin{proof}
For a positive integer $R$, let $\mathcal L_{\theta,R}$ be the
restriction of $\mathcal L_\theta$ to $\{-R,\ldots,R\}$ with zero
boundary values at $-R-1$ and $R+1$. Write $\lambda_R(\theta)$
for its largest eigenvalue. The Rayleigh quotient shows that
$\lambda_R(\theta)$ is continuous in $\theta$ and increases with $R$.
Since finitely supported sequences are dense in $\ell^2(\Z)$ and
$\mathcal L_\theta$ is bounded and self-adjoint,
\begin{equation}\label{eq:finite-interval-spectral-top}
 \lambda_R(\theta)\uparrow\lambda_1
 \quad\text{as }R\to\infty,\ \text{for every }\theta\in\T.
\end{equation}
The endpoint on the right is independent of $\theta$ by
Lemma~\ref{lem:spectral-top}.

By \eqref{eq:finite-interval-spectral-top}, for each $\theta$ choose
$R$ such that $\lambda_R(\theta)>\lambda_1-\varepsilon$.
Continuity gives a neighborhood of $\theta$ on which the same
strict inequality holds. A finite collection of these
neighborhoods covers $\T$. Taking the maximum of the finitely many
associated integers $R$ and using monotonicity in
\eqref{eq:finite-interval-spectral-top} gives
one integer $R$ such that
\begin{equation}\label{eq:uniform-finite-interval-top}
 \lambda_R(\theta)\geq\lambda_1-\varepsilon
 \quad\text{for }\theta\in\T.
\end{equation}

Let $\psi_{R,\theta}$ be the positive eigenvector for
$\lambda_R(\theta)$, normalised by
$\sum_{j=-R}^R\psi_{R,\theta}(j)^2=1$.
Its positivity and uniqueness follow from the positive off-diagonal
entries of the tridiagonal matrix. Indeed, replacing a maximizing
vector for the Rayleigh quotient by its absolute value preserves
maximality. The eigenvalue equation then forces every component
of that absolute value to be positive. Equality in the comparison
of Rayleigh quotients forces adjacent components of the original
vector to have the same sign. Every real eigenvector at the largest
eigenvalue therefore has one sign, which proves simplicity by
orthogonality. Compactness in finite dimension
and uniqueness of the positive normalisation show that
$\psi_{R,\theta}$ depends continuously on $\theta$. Hence
\begin{equation}\label{eq:finite-interval-eigenvector-lower}
 C_1:=\min_{\theta\in\T}\psi_{R,\theta}(0)^2>0.
\end{equation}

Adding $2\Id$ to both generators and comparing their exponential
series shows that the finite-interval semigroup is bounded above
entrywise by the full semigroup: every finite-interval path also
occurs in the full-line series. The spectral expansion on the finite interval
therefore gives
\begin{equation}\label{eq:finite-interval-return-lower}
 \begin{aligned}
 \mathcal H_\theta(t;0,0)
 &\geq(e^{t\mathcal L_{\theta,R}})(0,0)\\
 &\geq e^{\lambda_R(\theta)t}\psi_{R,\theta}(0)^2
 \geq C_1e^{(\lambda_1-\varepsilon)t}
 \end{aligned}
 \quad\text{for }t\geq0,\ \theta\in\T.
\end{equation}
All terms in the diagonal spectral expansion are nonnegative.
Finally, a lattice translation replaces $\theta$ by
$\theta+m\alpha$, so \eqref{eq:finite-interval-return-lower}
proves \eqref{eq:uniform-spectral-waiting} at every site $m$.
\end{proof}

\begin{lemma}\label{lem:full-linear-kernel-rate}
For every $A>0$,
\begin{equation}\label{eq:full-linear-kernel-rate}
 \lim_{t\to\infty}
 \sup_{\theta\in\T}
 \sup_{\substack{m,n\in\Z\\
                  |n-m|\leq At}}
 \left|
  \frac{\log\mathcal H_\theta(t;n,m)}t
      +\mathcal J\!\left(\frac{|n-m|}t\right)
 \right|=0.
\end{equation}
\end{lemma}

\begin{proof}
Lattice translation reduces the assertion to $m=0$.
We first take sequences $t_j\to\infty$, $\theta_j\in\T$, and
$n_j\geq0$ such that $n_j/t_j\to v\geq0$.
For every fixed $E>\lambda_1$, Lemma~\ref{lem:transition-kernel}
and \eqref{eq:intro-kernel} imply
\begin{equation}\label{eq:full-linear-spectral-upper}
 \mathcal H_\theta(t;n,0)\leq e^{Et-S_E(n;\theta)}
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T.
\end{equation}
If $v>0$, the uniform averaging in Lemma~\ref{lem:mean} gives
\[
 \limsup_{j\to\infty}
   \frac{\log\mathcal H_{\theta_j}(t_j;n_j,0)}{t_j}
 \leq E-v\mu(E)
 \quad\text{for }E>\lambda_1.
\]
Taking the infimum over $E$ gives the upper bound $-\mathcal J(v)$.
When $v=0$, the operator norm estimate
$\mathcal H_\theta(t;n,0)\leq e^{\lambda_1t}$ gives the same
conclusion because $\mathcal J(0)=-\lambda_1$.

Suppose $v>0$, and fix $E>\lambda_1$ with $v\mu'(E)<1$.
Set $P_j=P_E(n_j;\theta_j)$. By Lemmas~\ref{lem:mean} and
\ref{lem:clock},
\begin{equation}\label{eq:full-linear-clock-limit}
 \frac{P_j}{t_j}\longrightarrow v\mu'(E),\qquad
 \frac{S_E(n_j;\theta_j)}{t_j}\longrightarrow v\mu(E)
 \quad\text{as }j\to\infty.
\end{equation}
In particular, $0<P_j<t_j$ for all sufficiently large $j$.
By the semigroup identity, positivity of its terms,
Corollary~\ref{cor:central-kernel-lower}, and
Lemma~\ref{lem:uniform-spectral-waiting},
\begin{equation}\label{eq:full-linear-waiting-convolution}
 \begin{aligned}
 \mathcal H_{\theta_j}(t_j;n_j,0)
 &\geq
  \mathcal H_{\theta_j}(P_j;n_j,0)
  \mathcal H_{\theta_j}(t_j-P_j;0,0)\\
 &\geq C_2 n_j^{-1/2}
   \exp\!\left(
      EP_j-S_E(n_j;\theta_j)
        +(\lambda_1-\varepsilon)(t_j-P_j)
   \right)
 \end{aligned}
\end{equation}
for all sufficiently large $j$. Here $C_2>0$ depends on
$V$, $\alpha$, $E$, and $\varepsilon$, and is independent of
$j$ and of the phases. Taking logarithms, dividing by $t_j$, using
\eqref{eq:full-linear-clock-limit}, and then letting
$\varepsilon\downarrow0$ gives
\begin{equation}\label{eq:full-linear-lower-at-energy}
 \liminf_{j\to\infty}
  \frac{\log\mathcal H_{\theta_j}(t_j;n_j,0)}{t_j}
 \geq\lambda_1+v\big((E-\lambda_1)\mu'(E)-\mu(E)\big)
 \quad\text{if }v\mu'(E)<1.
\end{equation}

The energy and the number $\varepsilon$ are fixed while $j$
tends to infinity. If $v>v_0$, choose $E>E(v)$ and then let
$E\downarrow E(v)$ in \eqref{eq:full-linear-lower-at-energy}. Since
$v\mu'(E(v))=1$, the resulting bound is
$E(v)-v\mu(E(v))=-\mathcal J(v)$.
If $0<v\leq v_0$, then $d_0<\infty$ and the strict decrease of
$\mu'$ gives $v\mu'(E)<1$ for every $E>\lambda_1$.
Letting $E\downarrow\lambda_1$ in
\eqref{eq:full-linear-lower-at-energy} gives
$\lambda_1-v\mu_0=-\mathcal J(v)$, because
$(E-\lambda_1)\mu'(E)\to0$. This proves the lower bound for
every $v>0$.

For $v=0$, every subsequence has a further subsequence on which
$n_j$ is constant or tends to infinity. In the latter case, fix
any $E>\lambda_1$. The increments of $P_E$
and $S_E$ are bounded, so $P_j=O(n_j)=o(t_j)$ and
$S_E(n_j;\theta_j)=O(n_j)=o(t_j)$. The same estimate
\eqref{eq:full-linear-waiting-convolution} gives a lower limit
at least $\lambda_1-\varepsilon$. If $n_j$ remains bounded,
pass to a subsequence on which $n_j=n$ is constant. Since
$V>0$, heat comparison gives
$\mathcal H_\theta(1;n,0)\geq p_\Delta(1,n)>0$.
The semigroup identity and
\eqref{eq:uniform-spectral-waiting} then yield
\[
 \mathcal H_{\theta_j}(t_j;n,0)
 \geq p_\Delta(1,n)C_1
             e^{(\lambda_1-\varepsilon)(t_j-1)}
 \quad\text{for all sufficiently large }j.
\]
In either case, letting $\varepsilon\downarrow0$ proves the
lower bound $\lambda_1=-\mathcal J(0)$.

For negative displacements, reflection replaces $V$ by
$V^{\rm r}(\theta)=V(-\theta)$. Lemma~\ref{lem:reflection-exponent}
identifies its spectral endpoint and exponent with $\lambda_1$
and $\mu$. Thus the same sequential limit holds with $|n_j|/t_j$.
If \eqref{eq:full-linear-kernel-rate} failed for some $A$, a
sequence witnessing the failure would have a subsequence on which
$|n_j-m_j|/t_j$ converges in $[0,A]$. The limit just proved,
together with the continuity of $\mathcal J$, gives a contradiction.
\end{proof}

\begin{lemma}\label{lem:full-rate-fixed-blocks}
For every $s>0$ and $\varepsilon>0$, there are an integer $N\geq2$,
$T=N/s$, and $\beta_0\in(0,1)$, depending only on
$V$, $\alpha$, $s$, and $\varepsilon$, with the following property.
For any $\beta\in(0,\beta_0]$, let $w_\theta$ solve
\eqref{eq:main} with initial value $\beta\delta_0$. Then
\begin{equation}\label{eq:full-rate-block-values}
 w_\theta(kT,kN)
 \geq\beta\exp\!\left(-kT\max\{\mathcal J(s)+\varepsilon,0\}\right)
 \quad\text{for }k\in\N\cup\{0\},\ \theta\in\T.
\end{equation}
There is $C_1>0$, with the same allowed dependencies, such that
\begin{equation}\label{eq:full-rate-block-interpolation}
 \begin{aligned}
 w_\theta(t,kN+r)\geq C_1\beta
  \exp\!\big(&-kT\max\{\mathcal J(s)+\varepsilon,0\}\\
             &-2(t-kT-1)\big)
 \end{aligned}
\end{equation}
for $\theta\in\T$, integers $k\geq0$ and $0\leq r<N$, and
$t\geq kT+1$. The constant $C_1$ is independent of $\beta$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:full-linear-kernel-rate}, there is an integer
$N\geq2$ such that, with $T=N/s$,
\begin{equation}\label{eq:full-rate-fixed-linear-block}
 \mathcal H_\theta(T;N,0)
 \geq\exp\!\left(-T(\mathcal J(s)+\varepsilon/2)\right)
 \quad\text{for }\theta\in\T.
\end{equation}
Put $a_+=\max_\T V$ and $\kappa=\varepsilon/2$, and set
\begin{equation}\label{eq:full-rate-block-amplitude}
 \beta_0=e^{-a_+T}
                    \min\left\{\frac12,\frac\kappa{a_+}\right\}.
\end{equation}
Fix $\beta\in(0,\beta_0]$. For any phase $\vartheta$ and any
$b\in(0,\beta_0]$, define
\begin{equation}\label{eq:full-rate-small-linear-block}
 z(\tau,j)=b e^{-\kappa\tau}
                     \mathcal H_\vartheta(\tau;j,0)
 \quad\text{for }0\leq\tau\leq T,\ j\in\Z.
\end{equation}
Linear comparison gives
$\mathcal H_\vartheta(\tau;j,0)\leq e^{a_+\tau}$.
It follows from \eqref{eq:full-rate-block-amplitude} that
$0\leq z\leq\min\{1/2,\kappa/a_+\}$ throughout this fixed
time interval. Hence
\begin{equation}\label{eq:full-rate-small-linear-residual}
 z_\tau-\Delta z-V(\vartheta+j\alpha)z(1-z)
 =-\kappa z+V(\vartheta+j\alpha)z^2\leq0
 \quad\text{for }0\leq\tau\leq T,\ j\in\Z.
\end{equation}
Comparison and \eqref{eq:full-rate-fixed-linear-block} show that
a solution whose value at one site is at least $b$ has value at
least $b\exp(-T(\mathcal J(s)+\varepsilon))$ at the site $N$
steps to its right after time $T$.

Set $D=\max\{\mathcal J(s)+\varepsilon,0\}$ and
$b_k=\beta e^{-kTD}$ for integers $k\geq0$. Since $D\geq0$,
all these values lie in $(0,\beta_0]$. Starting with
$w_\theta(0,0)=\beta$, apply
\eqref{eq:full-rate-small-linear-residual} at time $kT$ and site
$kN$, with phase $\vartheta=\theta+kN\alpha$ and initial value
$b_k$. The resulting value after time $T$ is at least
$b_k e^{-T(\mathcal J(s)+\varepsilon)}\geq b_{k+1}$.
Induction proves \eqref{eq:full-rate-block-values}.
The integer $N$, the time $T$, and the upper bound $\beta_0$
are fixed before this induction begins.

The discrete heat kernel is strictly positive. Thus
\begin{equation}\label{eq:full-rate-interpolation-constant}
 C_1:=\min_{0\leq r<N}p_\Delta(1,r)>0.
\end{equation}
Since the reaction is nonnegative on $[0,1]$, heat comparison
and \eqref{eq:full-rate-block-values} imply
$w_\theta(kT+1,kN+r)\geq C_1b_k$ for $0\leq r<N$.
At each fixed site the equation gives $\partial_tw_\theta\geq-2w_\theta$.
Integrating from $kT+1$ to $t$ proves
\eqref{eq:full-rate-block-interpolation}. The constant in
\eqref{eq:full-rate-interpolation-constant} depends only on $N$.
\end{proof}

\begin{lemma}\label{lem:full-rate-interior-invasion}
Let $u_0:\Z\to[0,1]$ be a fixed nonzero sequence, and let
$u_\theta$ solve \eqref{eq:main} with coefficient
$V(\theta+n\alpha)$ and this initial value. Then
\begin{equation}\label{eq:full-rate-interior-invasion}
 \lim_{t\to\infty}
   \inf_{\theta\in\T}\ \inf_{\substack{n\in\Z\\
                                        |n|\leq wt}}
             u_\theta(t,n)=1
 \quad\text{for }0\leq w<c_*.
\end{equation}
\end{lemma}

\begin{proof}
Fix a site $m$ with $u_0(m)>0$, a number $0\leq w<c_*$, and a level
$\eta\in(0,1)$. Choose $s\in(w,c_*)$. By
\eqref{eq:full-rate-sign}, one can choose $\varepsilon>0$ such
that $\mathcal J(s)+\varepsilon<0$. Apply
Lemma~\ref{lem:full-rate-fixed-blocks} with
$0<\beta\leq\min\{\beta_0,u_0(m)\}$. Translation and comparison give
\begin{equation}\label{eq:full-rate-interior-seeds}
 u_\theta(kT+1,m+kN+r)\geq C_1\beta
 \quad\text{for }k\in\N\cup\{0\},\
 r\in\{0,\ldots,N-1\},\ \theta\in\T.
\end{equation}
By Lemma~\ref{lem:uniform-amplification} and
\eqref{eq:full-rate-interior-seeds}, there is $T_1>0$, independent
of $\theta$, $k$, and $r$, such that
$u_\theta(t,m+kN+r)\geq\eta$ for $t\geq kT+1+T_1$.
If $m\leq n\leq wt$ and $n=m+kN+r$ with $0\leq r<N$,
then
\[
 kT+1+T_1\leq\frac{wt-m}{s}+1+T_1<t
 \quad\text{for all sufficiently large }t.
\]
Thus $u_\theta(t,n)\geq\eta$ on this part of the interval,
uniformly in $\theta$. Apply the same argument to the reflected
equation, using Lemma~\ref{lem:reflection-exponent}, to cover
$-wt\leq n\leq m$. For this second application the corresponding
block time is bounded above by $(wt+m)/s$; hence its amplification
also finishes before $t$ for all sufficiently large $t$.
Since $\eta\in(0,1)$ was arbitrary,
\eqref{eq:full-rate-interior-invasion} follows from $u_\theta\leq1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:full-nonlinear-exponential-rate}]
We first take sequences $t_j\to\infty$, $\theta_j\in\T$,
and $n_j\geq0$ such that $n_j/t_j\to v\geq0$.
Strict positivity in Lemma~\ref{lem:comparison} makes the logarithm
well defined. Fix $E>\lambda_1$. Since $u_0$ has finite support
and $\phi_E(m;\theta)$ is positive and continuous in $\theta$
at each fixed site $m$, there is $C_1>0$ such that
$u_0(m)\leq C_1\phi_E(m;\theta)$ for every $m\in\Z$ and
$\theta\in\T$. Lemma~\ref{lem:spectral-super} gives
\begin{equation}\label{eq:full-nonlinear-spectral-upper}
 u_\theta(t,n)\leq\min\{1,C_1e^{Et-S_E(n;\theta)}\}
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T.
\end{equation}
If $v>0$, uniform averaging of $S_E$ yields
\[
 \limsup_{j\to\infty}\frac{\log u_{\theta_j}(t_j,n_j)}{t_j}
 \leq\min\{0,E-v\mu(E)\}
 \quad\text{for }E>\lambda_1.
\]
Taking the infimum over $E$ proves the upper bound
$-\mathcal I(v)$. For $v=0$, the bound $u_\theta\leq1$ gives
the same conclusion.

For the lower bound when $v>0$, fix $s>v$ and
$\varepsilon>0$. Choose a site $m$ with $u_0(m)>0$ and apply
Lemma~\ref{lem:full-rate-fixed-blocks} with
$0<\beta\leq\min\{\beta_0,u_0(m)\}$. Write
$n_j-m=k_jN+r_j$, where $0\leq r_j<N$. Since $v>0$,
$k_j\geq0$ for all sufficiently large $j$, and
\begin{equation}\label{eq:full-nonlinear-block-time-limit}
 \frac{k_jT}{t_j}\longrightarrow\frac vs<1
 \quad\text{as }j\to\infty.
\end{equation}
In particular, $t_j\geq k_jT+1$ eventually. Translation,
comparison, and \eqref{eq:full-rate-block-interpolation} give
\begin{equation}\label{eq:full-nonlinear-lower-at-s}
 \liminf_{j\to\infty}\frac{\log u_{\theta_j}(t_j,n_j)}{t_j}
 \geq-\frac vs\max\{\mathcal J(s)+\varepsilon,0\}
       -2\left(1-\frac vs\right).
\end{equation}
First let $\varepsilon\downarrow0$, and then let $s\downarrow v$.
The continuity in Lemma~\ref{lem:full-rate-properties} makes
the right side converge to $-\mathcal I(v)$.
Each choice of $s$ and $\varepsilon$ precedes the limit in $j$;
in particular, the block size and the initial amplitude are fixed
throughout that limit. If $v=0$, choose $w\in(0,c_*)$.
Lemma~\ref{lem:full-rate-interior-invasion} gives
$u_{\theta_j}(t_j,n_j)\to1$, which proves the required lower
bound at zero.

Reflection and Lemma~\ref{lem:reflection-exponent} give the
same sequential conclusion for $n_j\leq0$. Finally, if the
uniform limit \eqref{eq:full-nonlinear-exponential-rate} failed,
a sequence of phases and sites witnessing the failure would
have a subsequence with $|n_j|/t_j$ converging in $[0,A]$.
The sequential limit just proved and continuity of $\mathcal I$
contradict that failure. This proves
\eqref{eq:full-nonlinear-exponential-rate}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:full-exponentially-small-levels}]
Fix $\gamma>0$. For any fixed $E>\lambda_1$, uniform averaging
gives $S_E(n;\theta)\geq\mu(E)n/2$ for every sufficiently large
$n$, uniformly in $\theta$. Equation
\eqref{eq:full-nonlinear-spectral-upper} therefore puts the
right edge of the set in \eqref{eq:full-small-level-definitions}
below $At$ for one sufficiently large $A$, uniformly in phase
and for all large $t$. Reflection gives the corresponding
left bound. By Lemma~\ref{lem:full-rate-interior-invasion},
the set is nonempty for all large $t$.

Choose $0<\varepsilon<v_\gamma-c_*$. The strict increase of
$\mathcal I$ gives
$\mathcal I(v_\gamma-\varepsilon)<\gamma$
and $\mathcal I(v_\gamma+\varepsilon)>\gamma$.
By Corollary~\ref{thm:full-nonlinear-exponential-rate}, the site
$\lfloor(v_\gamma-\varepsilon)t\rfloor$ belongs to this set
for all large $t$, while $u_\theta(t,n)<e^{-\gamma t}$ for every site with
$(v_\gamma+\varepsilon)t\leq n\leq At$. Together with the preceding tail bound, these statements
give the first limit in \eqref{eq:full-small-level-positions}.
The second follows by reflection.

To prove the first-arrival limit, fix $w>w_\gamma$.
By \eqref{eq:small-level-speeds} and the strict increase
of $\mathcal I(v)/v$, some $E>\lambda_1$ satisfies
\begin{equation}\label{eq:full-small-level-early-energy}
 \mu(E)-\frac Ew>\gamma.
\end{equation}
Equations \eqref{eq:full-nonlinear-spectral-upper} and
\eqref{eq:full-small-level-early-energy}, together with uniform
averaging, give
\[
 u_\theta(t,N)
 \leq C_1e^{EN/w-S_E(N;\theta)}<e^{-\gamma N}
 \quad\text{for }0\leq t\leq N/w,\ \theta\in\T,
\]
for all sufficiently large $N$. Hence
$T_\gamma(N;\theta)>N/w$ uniformly in phase.
For $c_*<w<w_\gamma$, Corollary~\ref{thm:full-nonlinear-exponential-rate}
gives
\begin{equation}\label{eq:full-small-level-late-rate}
 \frac1N\log u_\theta(N/w,N)
 \longrightarrow-\frac{\mathcal I(w)}w> -\gamma
 \quad\text{as }N\to\infty,
\end{equation}
uniformly in $\theta$. Thus
$T_\gamma(N;\theta)\leq N/w$ for all sufficiently large $N$.
Let $w\downarrow w_\gamma$ in the first bound and
$w\uparrow w_\gamma$ in the second. This proves the first
limit in \eqref{eq:full-small-level-arrivals}; reflection proves
the other.
\end{proof}

Recall from \eqref{eq:all-potentials-critical-energy} that
$G_V(E)=\mu_V(E)-E\mu_V'(E)$ for $E>\lambda_1(V)$,
$E_{\mathrm c}=\inf\{E>\lambda_1(V):G_V(E)\geq0\}$, and
$\mu_{\mathrm c}=\mu_V(E_{\mathrm c})$, using the continuous extension
at the spectral endpoint. The condition on the initial sequence is
\eqref{eq:all-potentials-critical-tail}.

\begin{lemma}\label{lem:all-potentials-critical-energy}
The number $E_{\mathrm c}$ is the unique minimiser of
$E/\mu_V(E)$ on $[\lambda_1(V),\infty)$, where
$\mu_V(\lambda_1(V))=\mu_0$ and the quotient has value $+\infty$
at the endpoint when $\mu_0=0$. Moreover,
\begin{equation}\label{eq:all-potentials-critical-identities}
 \mu_{\mathrm c}>0,\qquad
 c_* =\frac{E_{\mathrm c}}{\mu_{\mathrm c}}.
\end{equation}
If $E_{\mathrm c}>\lambda_1(V)$, then $E_{\mathrm c}=E_*$
and $\mu_{\mathrm c}=\mu_V(E_*)$. If
$E_{\mathrm c}=\lambda_1(V)$, then $\mu_{\mathrm c}=\mu_0>0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:concavity},
\begin{equation}\label{eq:all-potentials-quotient-derivative}
 G_V'(E)=-E\mu_V''(E)>0,\qquad
 \left(\frac{E}{\mu_V(E)}\right)'
       =\frac{G_V(E)}{\mu_V(E)^2}
 \text{ for }E>\lambda_1(V).
\end{equation}
Here $E>0$ because $\lambda_1(V)\geq\min V>0$.
If $E_{\mathrm c}>\lambda_1(V)$, continuity and strict
increase give $G_V(E_{\mathrm c})=0$, with negative values
below $E_{\mathrm c}$ and positive values above it.
Consequently, the quotient strictly decreases and then strictly
increases, by \eqref{eq:all-potentials-quotient-derivative}.
Its endpoint limit is larger than its value at $E_{\mathrm c}$,
as follows by first choosing any energy strictly between these
two points. Thus $E_{\mathrm c}$ is its unique minimum on the
closed interval, and Lemma~\ref{lem:minimizer} identifies it with
$E_*$. Positivity of $\mu_{\mathrm c}$ follows from
$E_{\mathrm c}>\lambda_1(V)$.

If $E_{\mathrm c}=\lambda_1(V)$, then $G_V(E)>0$ throughout
the open energy interval. Equation
\eqref{eq:all-potentials-quotient-derivative} makes the quotient
strictly increasing there. Its endpoint limit is finite, being
bounded above by its value at any fixed energy, and is positive,
because $E\geq\lambda_1(V)>0$ and $\mu_V$ is bounded above
on a bounded energy interval. It follows that $\mu_0>0$ and
that its endpoint value equals $\lambda_1(V)/\mu_0$.
The endpoint is therefore the unique minimum. In both cases
the minimum equals the infimum over the open interval in
\eqref{eq:speed}, which proves
\eqref{eq:all-potentials-critical-identities}.
\end{proof}

\begin{lemma}\label{lem:two-sided-exponential-kernel}
For each $E>\lambda_1(V)$ and each $b\in(0,\mu_V(E))$, there
is $C_1>0$ such that
\begin{equation}\label{eq:two-sided-exponential-kernel}
 \mathcal H_\theta(t;n,m)
 \leq C_1e^{Et-b|n-m|}
 \text{ for }t\geq0,\ n,m\in\Z,\ \theta\in\T.
\end{equation}
The constant depends only on $V,\alpha,E,b$.
\end{lemma}

\begin{proof}
Uniform convergence in \eqref{eq:mu-mean} gives $C_2>0$ with
\[
 S_E(N;\vartheta)\geq bN-C_2
 \text{ for }N\geq0,\ \vartheta\in\T.
\]
For $n\geq m$, translation of the phase and the kernel
representation give
\begin{equation}\label{eq:two-sided-exponential-kernel-right}
 \begin{split}
 \mathcal H_\theta(t;n,m)
 &=e^{Et-S_E(n-m;\theta+m\alpha)}
       p_{E,\theta}(t;n,m)\\
 &\leq e^{C_2}e^{Et-b(n-m)}
 \text{ for }t\geq0,\ \theta\in\T.
 \end{split}
\end{equation}
The inequality uses $p_{E,\theta}(t;n,m)\leq1$ from
Lemma~\ref{lem:transition-kernel}. For $n<m$, self-adjointness
gives $\mathcal H_\theta(t;n,m)=\mathcal H_\theta(t;m,n)$.
Applying \eqref{eq:two-sided-exponential-kernel-right} to these
reversed indices proves \eqref{eq:two-sided-exponential-kernel}
with $C_1=e^{C_2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-potentials-critical-tails}]
Fix $c>c_*$. By \eqref{eq:all-potentials-critical-identities},
$E_{\mathrm c}/c<\mu_{\mathrm c}$. Choose
$E>E_{\mathrm c}$ sufficiently close to $E_{\mathrm c}$ that
$E/c<\mu_{\mathrm c}$. Strict increase of $\mu_V$ gives
$\mu_V(E)>\mu_{\mathrm c}$, so we can fix
\begin{equation}\label{eq:all-potentials-tail-parameters}
 \frac Ec<\beta<\mu_{\mathrm c},\qquad
 \beta<b<\mu_V(E).
\end{equation}
By \eqref{eq:all-potentials-critical-tail}, and by increasing
the constant to at least one on the negative integers, there
is $C_1\geq1$ such that
\begin{equation}\label{eq:all-potentials-tail-initial-bound}
 u_0(m)\leq C_1e^{-\beta m}
 \text{ for }m\in\Z.
\end{equation}

Let $z(t,\cdot)=e^{t\mathcal L_\theta}u_0$, with the semigroup
acting on $\ell^\infty(\Z)$. Linear comparison and
Lemma~\ref{lem:two-sided-exponential-kernel} give
\begin{equation}\label{eq:all-potentials-tail-convolution}
 \begin{split}
 u(t,n;\theta)&\leq z(t,n)
       =\sum_{m\in\Z}\mathcal H_\theta(t;n,m)u_0(m)\\
 &\leq C_2e^{Et-\beta n}
       \sum_{\ell\in\Z}e^{-b|\ell|+\beta\ell}
       =C_3e^{Et-\beta n}
 \text{ for }t\geq0,\ n\in\Z,\ \theta\in\T.
 \end{split}
\end{equation}
The series is finite because $0<\beta<b$.
The semigroup acts on the bounded datum $u_0$; the exponential
majorant is used term by term in its nonnegative kernel series.
By \eqref{eq:all-potentials-tail-parameters}, the last expression
in \eqref{eq:all-potentials-tail-convolution} tends to zero
uniformly for $n\geq ct$ and $\theta\in\T$.
It also tends to zero as $n\to\infty$, uniformly on bounded
time intervals and in phase, so the right level sets are bounded above.

Lemma~\ref{lem:full-rate-interior-invasion} gives
\eqref{eq:all-potentials-tail-invasion} and makes the level
sets nonempty for all sufficiently large times, uniformly in
$\theta$ and $\eta\in I_\delta$. For $0<c_1<c_*$ it also gives
$X_\eta^+(t;\theta)\geq\lfloor c_1t\rfloor$ for large $t$.
Combining this bound with
\eqref{eq:all-potentials-tail-convolution}, then letting
$c_1\uparrow c_*$ and $c\downarrow c_*$, proves
\eqref{eq:all-potentials-tail-speed}.

Since $E>0$, equation
\eqref{eq:all-potentials-tail-convolution} gives
\[
 \sup_{\substack{\theta\in\T\\0\leq t\leq N/c}}
 u(t,N;\theta)
 \leq C_3e^{(E/c-\beta)N}\longrightarrow0
 \text{ as }N\to\infty.
\]
Thus $\tau_\eta(N;\theta)>N/c$ for large $N$, uniformly in
phase and in $\eta\in I_\delta$. Conversely,
\eqref{eq:all-potentials-tail-invasion} at time $N/c_1$, with
$0<c_1<c_*$, gives $u(N/c_1,N;\theta)\geq1-\delta$ for large
$N$, uniformly in phase. Hence
$\tau_\eta(N;\theta)\leq N/c_1$. Letting $c\downarrow c_*$
and $c_1\uparrow c_*$ proves
\eqref{eq:all-potentials-tail-arrival}.
\end{proof}

\subsection{Exact speeds from the initial decay}

Recall that $\Lambda_V(p)=\inf\{E>\lambda_1(V):\mu_V(E)>p\}$ for $p>0$.
By \eqref{eq:tail-selected-speed},
$c_\beta=\Lambda_V(\beta)/\beta$ for $0<\beta<\mu_{\mathrm c}$,
and $c_\beta=c_*$ for $\beta\geq\mu_{\mathrm c}$.
For a fixed $\beta>0$, condition \eqref{eq:exact-exponential-tail-data}
requires $u_0$ to take values in $[0,1]$, to be positive at all
sufficiently large positive indices, and to satisfy
$-\log u_0(n)/n\to\beta$ as $n\to\infty$.
The estimates below relate the exponential rate of the linear kernel
to growth from these small initial values.

\begin{lemma}\label{lem:tail-inverse-speed-duality}
The function $\beta\mapsto c_\beta$ is continuous on $(0,\infty)$
and strictly decreasing on $(0,\mu_{\mathrm c})$. It satisfies
\begin{equation}\label{eq:tail-selected-speed-properties}
 c_\beta>c_*\text{ for }0<\beta<\mu_{\mathrm c},\qquad
 \lim_{\beta\downarrow0}c_\beta=\infty.
\end{equation}
Moreover,
\begin{equation}\label{eq:tail-rate-duality}
 \sup_{0\leq s<c_*}\{ps-\mathcal J(s)\}=\Lambda_V(p)
 \quad\text{for }0<p<\mu_{\mathrm c}.
\end{equation}
\end{lemma}

\begin{proof}
We write $\lambda_1=\lambda_1(V)$ and $\mu=\mu_V$.
By Lemma~\ref{lem:concavity} and
\eqref{eq:full-rate-large-energy}, $\mu$ is continuous and strictly
increasing, with endpoint limit $\mu_0$ and range $(\mu_0,\infty)$.
Thus \eqref{eq:tail-inverse-energy-branches} proves continuity of
$\Lambda_V$ on $(0,\infty)$, including at $\mu_0$ when $\mu_0>0$.
For $\mu_0<p<\mu_{\mathrm c}$, put $E_p=\Lambda_V(p)$.
Then $\lambda_1<E_p<E_{\mathrm c}$, and
\eqref{eq:all-potentials-quotient-derivative} gives
\begin{equation}\label{eq:tail-speed-derivative}
 \frac{\mathrm d}{\mathrm dp}\frac{\Lambda_V(p)}p
 =\frac{\mu(E_p)-E_p\mu'(E_p)}{p^2\mu'(E_p)}<0
 \quad\text{for }\mu_0<p<\mu_{\mathrm c}.
\end{equation}
For $0<p\leq\mu_0$, the quotient equals $\lambda_1/p$ and is
strictly decreasing. The two descriptions agree at $\mu_0$.
By \eqref{eq:all-potentials-critical-identities}, their limit as
$p\uparrow\mu_{\mathrm c}$ is $c_*$. This proves continuity,
strict decrease, and the first assertion in
\eqref{eq:tail-selected-speed-properties}. Since
$\Lambda_V(p)\geq\lambda_1>0$, the second assertion follows as well.

For $0<p\leq\mu_0$, the endpoint value in the supremum defining
$\mathcal J$ gives
\begin{equation}\label{eq:tail-duality-endpoint}
 ps-\mathcal J(s)
 \leq\lambda_1-(\mu_0-p)s\leq\lambda_1
 \quad\text{for }s\geq0.
\end{equation}
Equality holds at $s=0$, because $\mathcal J(0)=-\lambda_1$.
Hence \eqref{eq:tail-rate-duality} follows in this case.

If $\mu_0<p<\mu_{\mathrm c}$, then $E_{\mathrm c}>\lambda_1$.
With $E_p$ as above, define $s_p=1/\mu'(E_p)$. Strict concavity
and the critical identity give
\begin{equation}\label{eq:tail-duality-interior-speed}
 0<s_p<\frac1{\mu'(E_{\mathrm c})}=c_*,\qquad
 \mathcal J(s_p)=s_pp-E_p
 \quad\text{for }\mu_0<p<\mu_{\mathrm c},
\end{equation}
where the equality for $\mathcal J$ follows from
Lemma~\ref{lem:full-rate-properties}. For every $s\geq0$, its
definition also gives $\mathcal J(s)\geq sp-E_p$.
Together with \eqref{eq:tail-duality-interior-speed}, this proves
\eqref{eq:tail-rate-duality} in the remaining case.
\end{proof}

\begin{lemma}\label{lem:increasing-block-amplitudes}
Let $0<s<c_*$ and $0<\varepsilon<-\mathcal J(s)$.
There are an integer $N\geq2$ and a number $\rho_0\in(0,1)$
such that, with
$T=N/s$ and $A=\exp[-T(\mathcal J(s)+\varepsilon)]>1$,
every solution of \eqref{eq:main} with coefficient
$V(\theta+n\alpha)$ and values in $[0,1]$ satisfies
\begin{equation}\label{eq:increasing-block-amplitudes}
 u(t_0+kT,m+kN;\theta)\geq\min\{\rho_0,A^k b\}
 \quad\text{for integers }k\geq0,
\end{equation}
whenever $t_0\geq0$, $m\in\Z$, $\theta\in\T$,
$0<b\leq\rho_0$, and $u(t_0,m;\theta)\geq b$.
The choices of $N$ and $\rho_0$ depend only on $V,\alpha,s,
\varepsilon$.
\end{lemma}

\begin{proof}
Choose $N,T$ from \eqref{eq:full-rate-fixed-linear-block} and
set $\rho_0=\beta_0$, where $\beta_0$ is defined in
\eqref{eq:full-rate-block-amplitude}. Equations
\eqref{eq:full-rate-small-linear-block} and
\eqref{eq:full-rate-small-linear-residual} show that an initial
value $b\in(0,\rho_0]$ at one site produces a value at least
$Ab$ at the site $N$ steps to its right after time $T$.
This estimate is uniform under time translation, lattice translation,
and change of phase.

Define $b_0=b$ and $b_{j+1}=\min\{\rho_0,Ab_j\}$ for integers
$j\geq0$. Since $A>1$, induction gives
$b_j=\min\{\rho_0,A^j b\}$ and $0<b_j\leq\rho_0$.
Apply the preceding one-block estimate at time $t_0+jT$, at site
$m+jN$, and with initial value $b_j$. Comparison yields a value
at least $Ab_j\geq b_{j+1}$ at the next site and time.
Induction proves \eqref{eq:increasing-block-amplitudes}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:exact-exponential-tail-speed}]
Fix $c>c_\beta$. By Lemma~\ref{lem:tail-inverse-speed-duality},
we can choose
\begin{equation}\label{eq:exact-tail-upper-exponent}
 0<p<\min\{\beta,\mu_{\mathrm c}\},\qquad
 \frac{\Lambda_V(p)}p<c.
\end{equation}
Indeed, when $\beta<\mu_{\mathrm c}$ we let $p\uparrow\beta$,
and when $\beta\geq\mu_{\mathrm c}$ we let
$p\uparrow\mu_{\mathrm c}$. Choose $E>\Lambda_V(p)$ sufficiently
close to $\Lambda_V(p)$ that $E/p<c$. By
\eqref{eq:tail-inverse-energy-branches}, $\mu_V(E)>p$, so a number
$b$ can be fixed with $p<b<\mu_V(E)$.
Condition \eqref{eq:exact-exponential-tail-data} gives
$u_0(m)\leq C_1e^{-pm}$ for $m\geq0$ with some $C_1\geq1$.
The same inequality holds for $m<0$, since $u_0\leq1$.
Linear comparison and Lemma~\ref{lem:two-sided-exponential-kernel}
therefore give, for $t\geq0$, $n\in\Z$, and $\theta\in\T$,
\begin{equation}\label{eq:exact-tail-upper-convolution}
 u(t,n;\theta)
 \leq C_2e^{Et-pn}
       \sum_{\ell\in\Z}e^{-b|\ell|+p\ell}
   =C_3e^{Et-pn}.
\end{equation}
The series is finite because $b>p>0$. Since $E-pc<0$,
\eqref{eq:exact-tail-upper-convolution} proves the second limit
in \eqref{eq:exact-tail-invasion-exterior}. It also makes every
right level set bounded above at each fixed time.

If $\beta\geq\mu_{\mathrm c}$, then
\eqref{eq:exact-exponential-tail-data} implies
\eqref{eq:all-potentials-critical-tail}. Theorem~\ref{thm:all-potentials-critical-tails}
therefore gives the first limit in
\eqref{eq:exact-tail-invasion-exterior}, with $c_\beta=c_*$.
We now suppose that $0<\beta<\mu_{\mathrm c}$ and fix
$c\in(c_*,c_\beta)$. Continuity from
Lemma~\ref{lem:tail-inverse-speed-duality} gives
$p\in(\beta,\mu_{\mathrm c})$ such that $c<c_p$.
By \eqref{eq:tail-rate-duality} and continuity of $\mathcal J$,
there is $s\in(0,c_*)$ with $ps-\mathcal J(s)>pc$.
Choose $\varepsilon>0$ so small that
\begin{equation}\label{eq:exact-tail-lower-margin}
 d:=p(s-c)-\mathcal J(s)-\varepsilon>0,
 \qquad 0<\varepsilon<-\mathcal J(s).
\end{equation}
When the supremum in \eqref{eq:tail-rate-duality} is attained at
$s=0$, the strict inequality $pc<\Lambda_V(p)$ and continuity
give the required choice with $s>0$.

Take $N,T,\rho_0,A$ from Lemma~\ref{lem:increasing-block-amplitudes}
for these fixed $s$ and $\varepsilon$, and fix $w\in(s,c_*)$.
By \eqref{eq:exact-exponential-tail-data}, there are $N_1\in\N$
and $C_4\in(0,\rho_0]$ such that
\begin{equation}\label{eq:exact-tail-lower-initial}
 \min\{\rho_0,u_0(m)\}\geq C_4e^{-pm}
 \quad\text{for }m\geq N_1.
\end{equation}
Fix a level $\eta\in(0,1)$. By
Lemma~\ref{lem:uniform-amplification}, there is $T_\eta>0$
such that a value at least $\rho_0$ at any site gives a value
at least $\eta$ at that site after every elapsed time at least
$T_\eta$, uniformly in phase.
For $t\geq T_\eta$, define
\begin{equation}\label{eq:exact-tail-starting-site}
 k=\left\lfloor\frac{t-T_\eta}{T}\right\rfloor,
 \qquad m=n-kN
 \quad\text{for integers }n\text{ with }wt\leq n\leq ct.
\end{equation}
Since $kN=skT\leq s(t-T_\eta)$, this choice gives
$m\geq(w-s)t+sT_\eta$. In particular, $m\geq N_1$ for
all sufficiently large $t$, uniformly over the indicated sites.

Let $b=\min\{\rho_0,u_0(m)\}$. Equations
\eqref{eq:exact-tail-lower-initial} and
\eqref{eq:exact-tail-starting-site} imply
\begin{equation}\label{eq:exact-tail-growing-amplitude}
 \begin{aligned}
 A^k b
 &\geq C_4\exp\big(-pn+kT(ps-\mathcal J(s)-\varepsilon)\big)\\
 &\geq C_4\exp(dt-C_5)
 \quad\text{for }wt\leq n\leq ct,
 \end{aligned}
\end{equation}
where $C_5=(T_\eta+T)(ps-\mathcal J(s)-\varepsilon)>0$.
Here we used $kT\geq t-T_\eta-T$ and
$ps-\mathcal J(s)-\varepsilon=pc+d>0$.
By \eqref{eq:exact-tail-lower-margin}, the last expression
eventually exceeds $\rho_0$. Lemma~\ref{lem:increasing-block-amplitudes}
therefore yields $u(kT,n;\theta)\geq\rho_0$ throughout this
interval, uniformly in $\theta$. Since $t-kT\geq T_\eta$,
uniform amplification gives
\begin{equation}\label{eq:exact-tail-invasion-strip}
 u(t,n;\theta)\geq\eta
 \quad\text{for }\theta\in\T,\ wt\leq n\leq ct,
 \text{ and all sufficiently large }t.
\end{equation}
All parameters in the construction were fixed before $t$ and $n$
were chosen.

Lemma~\ref{lem:full-rate-interior-invasion} gives the same lower
bound for $0\leq n\leq wt$. Combining it with
\eqref{eq:exact-tail-invasion-strip}, and then letting
$\eta\uparrow1$, proves invasion on $0\leq n\leq ct$.
The argument holds for every $c\in(c_*,c_\beta)$, and restriction
to a smaller interval proves the first limit in
\eqref{eq:exact-tail-invasion-exterior} for every $0<c<c_\beta$.

For $\delta\in(0,1/2)$ and $0<c_1<c_\beta<c_2$, the two limits
in \eqref{eq:exact-tail-invasion-exterior} give
\begin{equation}\label{eq:exact-tail-edge-bounds}
 \lfloor c_1t\rfloor\leq X_\eta^+(t;\theta)<c_2t
 \quad\text{for }\theta\in\T,\ \eta\in I_\delta,
 \text{ and all sufficiently large }t.
\end{equation}
The invasion estimate makes the right level sets nonempty, while
\eqref{eq:exact-tail-upper-convolution} bounds them above.
Thus their rightmost sites are finite integers. Letting
$c_1\uparrow c_\beta$ and $c_2\downarrow c_\beta$ proves
\eqref{eq:exact-tail-level-speed}.

Finally, choose $p,E$ as in the upper estimate with $c=c_2$.
Since $E>0$, \eqref{eq:exact-tail-upper-convolution} implies
\begin{equation}\label{eq:exact-tail-early-arrival}
 \sup_{\substack{\theta\in\T\\0\leq t\leq M/c_2}}
 u(t,M;\theta)\leq C_3e^{(E/c_2-p)M}\longrightarrow0
 \quad\text{as }M\to\infty.
\end{equation}
The first limit in \eqref{eq:exact-tail-invasion-exterior}, applied
at $t=M/c_1$, gives $u(M/c_1,M;\theta)\geq1-\delta$ for all
large $M$, uniformly in phase. Together with
\eqref{eq:exact-tail-early-arrival}, it follows that
$M/c_2<\tau_\eta(M;\theta)\leq M/c_1$ uniformly for
$\theta\in\T$ and $\eta\in I_\delta$.
The limits $c_1\uparrow c_\beta$ and $c_2\downarrow c_\beta$
prove \eqref{eq:exact-tail-arrival-speed}.
\end{proof}

For $0<\beta<\infty$, recall from \eqref{eq:tail-rate-functions} that
$\mathcal J_\beta(v)=\min_{0\leq s\leq v}\{\beta(v-s)+\mathcal J(s)\}$
for $v\geq0$. We use $\mathcal J_\infty=\mathcal J$ and
$\mathcal I_\beta=\max\{0,\mathcal J_\beta\}$ for $0<\beta\leq\infty$.

\begin{lemma}\label{lem:tail-rate-formulas}
For every $0<\beta\leq\infty$, the functions $\mathcal J_\beta$
and $\mathcal I_\beta$ are continuous and convex on $[0,\infty)$,
and
\begin{equation}\label{eq:tail-rate-dual-formula}
 \mathcal J_\beta(v)
   =\sup_{0<p<\beta}\{pv-\Lambda_V(p)\}
 \quad\text{for }0<\beta\leq\infty,\ v\geq0.
\end{equation}
For $0<\beta\leq\mu_0$,
\begin{equation}\label{eq:tail-rate-endpoint-formula}
 \mathcal J_\beta(v)=\beta v-\lambda_1
 \quad\text{for }v\geq0.
\end{equation}
For finite $\beta>\mu_0$, set
$s_\beta=1/\mu'(\Lambda_V(\beta))$. Then
\begin{equation}\label{eq:tail-rate-interior-formula}
 \mathcal J_\beta(v)=
 \begin{cases}
  \mathcal J(v),&\text{for }0\leq v\leq s_\beta,\\
  \beta v-\Lambda_V(\beta),&\text{for }v\geq s_\beta.
 \end{cases}
\end{equation}
Moreover,
\begin{equation}\label{eq:tail-rate-sign}
 \begin{aligned}
 \mathcal J_\beta(v)&<0&&\text{for }0\leq v<c_\beta,\\
 \mathcal J_\beta(c_\beta)&=0,\\
 \mathcal I_\beta(v)=\mathcal J_\beta(v)&>0
                      &&\text{for }v>c_\beta.
 \end{aligned}
\end{equation}
Both $\mathcal I_\beta$ and $v\mapsto\mathcal I_\beta(v)/v$
are strictly increasing on $(c_\beta,\infty)$. Their limits satisfy
\begin{equation}\label{eq:tail-rate-growth}
 \lim_{v\to\infty}\mathcal I_\beta(v)=\infty,
 \qquad
 \lim_{v\to\infty}\frac{\mathcal I_\beta(v)}v=\beta
 \quad\text{for }0<\beta\leq\infty.
\end{equation}
For finite $\beta$, the ratio in \eqref{eq:tail-rate-growth}
is strictly less than $\beta$ at every $v>c_\beta$.
\end{lemma}

\begin{proof}
We write $\mu=\mu_V$ and $\lambda_1=\lambda_1(V)$.
By \eqref{eq:full-rate-piecewise-J} and
\eqref{eq:full-rate-derivatives}, the derivative of $\mathcal J$
equals $\mu_0$ on $(0,v_0)$ and increases strictly from $\mu_0$
to infinity on $(v_0,\infty)$. The two expressions agree at
$v_0$ when $v_0>0$.

If $0<\beta\leq\mu_0$, the function
$s\mapsto\mathcal J(s)-\beta s$ attains its minimum over
$[0,v]$ at zero. Since $\mathcal J(0)=-\lambda_1$, definition
\eqref{eq:tail-rate-functions} gives
\eqref{eq:tail-rate-endpoint-formula}.
If $\mu_0<\beta<\infty$, that function decreases up to $s_\beta$ and
increases thereafter, because
$\mathcal J'(s_\beta)=\mu(\Lambda_V(\beta))=\beta$.
Its value at $s_\beta$ is $-\Lambda_V(\beta)$ by
\eqref{eq:full-rate-piecewise-J}. This proves
\eqref{eq:tail-rate-interior-formula}.

To obtain \eqref{eq:tail-rate-dual-formula}, first observe that
the change of variable $p=\mu(E)$ in
\eqref{eq:full-rate-definitions}, together with
\eqref{eq:tail-inverse-energy-branches}, gives
\begin{equation}\label{eq:tail-unrestricted-duality}
 \mathcal J(v)=\sup_{p>0}\{pv-\Lambda_V(p)\}
 \quad\text{for }v\geq0.
\end{equation}
Indeed, the values $0<p\leq\mu_0$ contribute at most
$v\mu_0-\lambda_1$, which is the limit of the terms with
$p>\mu_0$. If $\mu_0=0$, the same endpoint value follows by
letting $p\downarrow0$.
For $0<\beta\leq\mu_0$, the supremum restricted to $p<\beta$
is $\beta v-\lambda_1$. For $\mu_0<\beta<\infty$, the unrestricted
maximizing value is at most $\beta$ when $v\leq s_\beta$;
when $v\geq s_\beta$, the restricted supremum is its limit
as $p\uparrow\beta$. Thus
\eqref{eq:tail-rate-endpoint-formula} and
\eqref{eq:tail-rate-interior-formula} prove
\eqref{eq:tail-rate-dual-formula} for finite $\beta$.
For $\beta=\infty$, it is \eqref{eq:tail-unrestricted-duality}.
This representation proves
convexity; the explicit formulas prove continuity.
Taking the maximum with zero gives the same properties for
$\mathcal I_\beta$.

For $\beta\leq\mu_0$, the zero in
\eqref{eq:tail-rate-endpoint-formula} is
$\lambda_1/\beta=c_\beta$. For
$\mu_0<\beta<\mu_{\mathrm c}$, equation
\eqref{eq:tail-duality-interior-speed} gives $s_\beta<c_*$,
so \eqref{eq:full-rate-sign} makes
$\mathcal J(s_\beta)<0$. The affine expression in
\eqref{eq:tail-rate-interior-formula} then vanishes at
$\Lambda_V(\beta)/\beta=c_\beta$. If
$\mu_{\mathrm c}\leq\beta<\infty$ and $\beta>\mu_0$, one has
$s_\beta\geq c_*$. In the interior case this follows from
$\Lambda_V(\beta)\geq E_{\mathrm c}$ and the decrease of
$\mu'$. In the endpoint case it follows from
$s_\beta>v_0\geq c_*$, as stated in
Remark~\ref{rem:full-rate-endpoint-geometry}. Consequently
\eqref{eq:tail-rate-interior-formula} retains the zero $c_*$.
These observations and \eqref{eq:full-rate-sign} prove
\eqref{eq:tail-rate-sign}; the case $\beta=\infty$ is exactly
\eqref{eq:full-rate-sign}.

For $c_\beta<v_1<v_2$, equation
\eqref{eq:tail-rate-dual-formula} and
$\Lambda_V(p)\geq\lambda_1>0$ give
\begin{equation}\label{eq:tail-rate-strict-ratio}
 \frac{\mathcal I_\beta(v_2)}{v_2}
 \geq\frac{\mathcal I_\beta(v_1)}{v_1}
       +\lambda_1\left(\frac1{v_1}-\frac1{v_2}\right)
 >\frac{\mathcal I_\beta(v_1)}{v_1}.
\end{equation}
The positivity in \eqref{eq:tail-rate-sign} then also makes
$\mathcal I_\beta$ strictly increasing. For finite $\beta$,
the eventual affine expression in
\eqref{eq:tail-rate-endpoint-formula} or
\eqref{eq:tail-rate-interior-formula} proves
\eqref{eq:tail-rate-growth}. The choice $s=0$ in
\eqref{eq:tail-rate-functions} gives
$\mathcal J_\beta(v)\leq\beta v-\lambda_1$, so the ratio is
strictly less than $\beta$. For $\beta=\infty$,
\eqref{eq:full-rate-ratio-infinity} completes the proof.
\end{proof}

\begin{lemma}\label{lem:tail-rate-capped-blocks}
For every $s>0$ and $\varepsilon>0$, there are an integer
$N\geq2$, $T=N/s$, and $\rho_0\in(0,1)$, depending only on
$V,\alpha,s,\varepsilon$, such that the following estimate holds.
If $u$ solves \eqref{eq:main}, has values in $[0,1]$, and
$u(t_0,m;\theta)\geq b$ for some $t_0\geq0$, $m\in\Z$,
$\theta\in\T$, and $b\in(0,\rho_0]$, then
\begin{equation}\label{eq:tail-rate-capped-blocks}
 u(t_0+kT,m+kN;\theta)
 \geq\min\{\rho_0,b e^{-kT(\mathcal J(s)+\varepsilon)}\}
 \quad\text{for integers }k\geq0.
\end{equation}
\end{lemma}

\begin{proof}
Choose $N,T$ as in \eqref{eq:full-rate-fixed-linear-block},
and set $\rho_0=\beta_0$, with $\beta_0$ defined in
\eqref{eq:full-rate-block-amplitude}. By
\eqref{eq:full-rate-small-linear-block} and
\eqref{eq:full-rate-small-linear-residual}, an initial value
$a\in(0,\rho_0]$ at one site gives a value at least
$a e^{-T(\mathcal J(s)+\varepsilon)}$ at the site $N$ steps
to its right after time $T$, uniformly under changes of phase
and translations in space and time. Starting with $b_0=b$, set
\begin{equation}\label{eq:tail-rate-amplitude-recursion}
 b_{k+1}=\min\{\rho_0,b_k e^{-T(\mathcal J(s)+\varepsilon)}\}
 \quad\text{for integers }k\geq0.
\end{equation}
If the exponential factor is at most one, the sequence decreases
and its terms equal $b e^{-kT(\mathcal J(s)+\varepsilon)}$.
If the factor is at least one, induction gives its minimum with
$\rho_0$. Thus in both cases
$b_k=\min\{\rho_0,b e^{-kT(\mathcal J(s)+\varepsilon)}\}$.
Applying the one-block estimate successively proves
\eqref{eq:tail-rate-capped-blocks}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:exact-tail-logarithmic-rates}]
For any $p\in(0,\beta)$, condition
\eqref{eq:tail-rate-data-extended} and $0\leq u_0\leq1$ give
$u_0(m)\leq C_1e^{-pm}$ for every $m\in\Z$, with some
$C_1\geq1$ depending on $u_0$ and $p$. Fix
$E>\Lambda_V(p)$ and choose $b$ with $p<b<\mu_V(E)$.
By Lemma~\ref{lem:two-sided-exponential-kernel}, for $t\geq0$,
$n\in\Z$, and $\theta\in\T$,
\begin{equation}\label{eq:tail-rate-global-upper}
 z_\theta(t,n)
 \leq C_2 e^{Et-pn}
            \sum_{\ell\in\Z}e^{-b|\ell|+p\ell}
 \leq C_3e^{Et-pn}.
\end{equation}
The constants depend on the displayed choices and on $V,\alpha$,
and the series converges because $b>p$. Linear comparison also gives
$u_\theta\leq\min\{1,z_\theta\}$.

Take sequences $t_j\to\infty$, $\theta_j\in\T$, and
$n_j\geq0$ with $n_j/t_j\to v\geq0$. Positivity of the heat
kernel and the nonzero initial sequence make both logarithms
well defined. Applying \eqref{eq:tail-rate-global-upper}, then
letting $E\downarrow\Lambda_V(p)$ and optimizing over
$0<p<\beta$, yields
\begin{equation}\label{eq:tail-rate-sequential-upper}
 \begin{aligned}
 \limsup_{j\to\infty}\frac{\log z_{\theta_j}(t_j,n_j)}{t_j}
   &\leq-\mathcal J_\beta(v),\\
 \limsup_{j\to\infty}\frac{\log u_{\theta_j}(t_j,n_j)}{t_j}
   &\leq-\mathcal I_\beta(v).
 \end{aligned}
\end{equation}
Here we used \eqref{eq:tail-rate-dual-formula}; every choice of
$p$ and $E$ precedes the limit in $j$.

Suppose first that $0<\beta<\infty$ and $v>0$.
For $0\leq s<v$, put
$m_j=n_j-\lfloor st_j\rfloor$. Then
$m_j/t_j\to v-s>0$, so \eqref{eq:tail-rate-data-extended}
implies
\begin{equation}\label{eq:tail-rate-initial-cost}
 \frac{\log u_0(m_j)}{t_j}\to-\beta(v-s)
 \quad\text{as }j\to\infty.
\end{equation}
Retaining the term with index $m_j$ in the linear convolution
and applying Lemma~\ref{lem:full-linear-kernel-rate} gives
\begin{equation}\label{eq:tail-rate-linear-lower-at-s}
 \liminf_{j\to\infty}\frac{\log z_{\theta_j}(t_j,n_j)}{t_j}
 \geq-\beta(v-s)-\mathcal J(s)
 \quad\text{for }0\leq s<v.
\end{equation}
Continuity of $\mathcal J$ permits $s\uparrow v$, and taking
the supremum over these bounds gives $-\mathcal J_\beta(v)$.

For the nonlinear lower bound, fix $0<s<v$ and
$\varepsilon>0$, and choose $N,T,\rho_0$ from
Lemma~\ref{lem:tail-rate-capped-blocks}. For all sufficiently large $j$, set
\begin{equation}\label{eq:tail-rate-block-start}
 k_j=\lfloor t_j/T\rfloor,\qquad
 m_j=n_j-k_jN,\qquad
 b_j=\min\{\rho_0,u_0(m_j)\}.
\end{equation}
Then $k_jT/t_j\to1$, $m_j/t_j\to v-s>0$, and
$\log b_j/t_j\to-\beta(v-s)$ by
\eqref{eq:tail-rate-data-extended}. Formula
\eqref{eq:tail-rate-capped-blocks} gives a lower bound at
time $k_jT$ and site $n_j$. Since
$\partial_tu_\theta(t,n)\geq-2u_\theta(t,n)$ and
$0\leq t_j-k_jT<T$, this bound implies
\begin{equation}\label{eq:tail-rate-nonlinear-lower-at-s}
 \liminf_{j\to\infty}\frac{\log u_{\theta_j}(t_j,n_j)}{t_j}
 \geq-\max\{0,\beta(v-s)+\mathcal J(s)+\varepsilon\}
 \quad\text{for }0<s<v.
\end{equation}
First let $\varepsilon\downarrow0$, and then take the
supremum over $0<s<v$. By continuity, the infimum of
$\beta(v-s)+\mathcal J(s)$ over this open interval equals
its minimum over $[0,v]$. Equation
\eqref{eq:tail-rate-functions} therefore turns the resulting
bound into $-\mathcal I_\beta(v)$.

For $v=0$, choose a fixed site $m$ with $u_0(m)>0$.
The lower bound
$z_{\theta_j}(t_j,n_j)\geq
u_0(m)\mathcal H_{\theta_j}(t_j;n_j,m)$ and
Lemma~\ref{lem:full-linear-kernel-rate} give a lower logarithmic
limit $\lambda_1=-\mathcal J_\beta(0)$. For the nonlinear
solution, Lemma~\ref{lem:full-rate-interior-invasion} gives
$u_{\theta_j}(t_j,n_j)\to1$. This yields the lower bound
$0=-\mathcal I_\beta(0)$.

If $\beta=\infty$, the same fixed site $m$ gives the linear
lower bound $-\mathcal J(v)$ for every $v\geq0$, by
Lemma~\ref{lem:full-linear-kernel-rate}. For the nonlinear
lower bound, compare with the solution having initial sequence
$u_0(m)\delta_m$. Corollary~\ref{thm:full-nonlinear-exponential-rate}
applied to that fixed sequence gives $-\mathcal I(v)$,
uniformly in phase. Together with
\eqref{eq:tail-rate-sequential-upper}, these arguments prove
the required sequential limits for every $\beta\in(0,\infty]$.
Finally, if either asserted uniform limit failed on $0\leq n\leq At$,
a sequence witnessing the failure would have a subsequence with
$n_j/t_j$ convergent in $[0,A]$. The sequential limits and
continuity in Lemma~\ref{lem:tail-rate-formulas} give a
contradiction. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exact-tail-small-levels}]
Fix $\gamma>0$. Lemma~\ref{lem:full-rate-interior-invasion}
gives $u_\theta(t,0)\geq1/2$ for all sufficiently large $t$,
uniformly in phase. Thus the level set defining $Y_\gamma^+$
is nonempty. Choose any $p\in(0,\beta)$ and
$E>\Lambda_V(p)$ in \eqref{eq:tail-rate-global-upper}.
If $A>(E+\gamma)/p$, then this estimate bounds the rightmost
site by $At$ for all sufficiently large $t$, uniformly in phase.
For $c_\beta<v_1<v_{\beta,\gamma}<v_2$, the strict increase
in Lemma~\ref{lem:tail-rate-formulas} and
\eqref{eq:exact-tail-nonlinear-rate} show that
$u_\theta(t,\lfloor v_1t\rfloor)>e^{-\gamma t}$ and
$u_\theta(t,n)<e^{-\gamma t}$ for $v_2t\leq n\leq At$,
uniformly in phase for all sufficiently large $t$.
The global upper bound covers $n>At$. Hence
\begin{equation}\label{eq:tail-small-level-position-bounds}
 \lfloor v_1t\rfloor\leq Y_\gamma^+(t;\theta)<v_2t
 \quad\text{for }\theta\in\T
 \text{ and all sufficiently large }t.
\end{equation}
Letting $v_1\uparrow v_{\beta,\gamma}$ and
$v_2\downarrow v_{\beta,\gamma}$ proves
\eqref{eq:exact-tail-small-level-positions}.

Now let $0<\gamma<\beta\leq\infty$, and choose
$c_\beta<w_1<w_{\beta,\gamma}<w_2$.
By \eqref{eq:tail-rate-strict-ratio},
$\mathcal I_\beta(w_2)>\gamma w_2$. The dual formula
\eqref{eq:tail-rate-dual-formula} therefore supplies
$p\in(0,\beta)$ and $E>\Lambda_V(p)$ such that
$p-E/w_2>\gamma$. Equation
\eqref{eq:tail-rate-global-upper} then yields
\begin{equation}\label{eq:tail-small-level-early-bound}
 \sup_{\substack{\theta\in\T\\0\leq t\leq N/w_2}}
 u_\theta(t,N)
 \leq C_3e^{-N(p-E/w_2)}<e^{-\gamma N}
 \quad\text{for all sufficiently large }N.
\end{equation}
On the other hand, \eqref{eq:exact-tail-nonlinear-rate} at
$t=N/w_1$ and
$\mathcal I_\beta(w_1)/w_1<\gamma$ imply
$u_\theta(N/w_1,N)>e^{-\gamma N}$ for all sufficiently
large $N$, uniformly in phase. Consequently
\begin{equation}\label{eq:tail-small-level-arrival-bounds}
 \frac N{w_2}<T_\gamma(N;\theta)\leq\frac N{w_1}
 \quad\text{for }\theta\in\T
 \text{ and all sufficiently large }N.
\end{equation}
Taking $w_1\uparrow w_{\beta,\gamma}$ and
$w_2\downarrow w_{\beta,\gamma}$ proves
\eqref{eq:exact-tail-small-level-arrivals}.

Finally, suppose $\beta<\infty$ and $\gamma\geq\beta$.
For every $w>c_\beta$, Lemma~\ref{lem:tail-rate-formulas}
gives $\mathcal I_\beta(w)/w<\beta\leq\gamma$.
Applying \eqref{eq:exact-tail-nonlinear-rate} at $t=N/w$
therefore gives $T_\gamma(N;\theta)\leq N/w$ uniformly in
phase for all sufficiently large $N$. Letting $w\to\infty$
proves \eqref{eq:exact-tail-small-level-zero-arrivals}.
If $\gamma>\beta$, condition
\eqref{eq:tail-rate-data-extended} gives
$u_0(N)>e^{-\gamma N}$ for all sufficiently large $N$,
so the defining infimum equals zero.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:zero-exponential-tail}]
For $E>\lambda_1(V)$, choose $b\in(0,\mu_V(E))$ in
Lemma~\ref{lem:two-sided-exponential-kernel}. Since $u_0\leq1$,
summing its bound over the initial site gives
\begin{equation}\label{eq:zero-tail-linear-upper}
 z_\theta(t,n)\leq C_1e^{Et}
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T.
\end{equation}
Consider sequences $t_j\to\infty$, $\theta_j\in\T$, and
$n_j\geq0$ with $n_j/t_j\to v\geq0$.
If $v>0$, retaining the initial site $n_j$ gives
$z_{\theta_j}(t_j,n_j)\geq
u_0(n_j)\mathcal H_{\theta_j}(t_j;n_j,n_j)$.
By \eqref{eq:zero-exponential-tail-data},
$\log u_0(n_j)/t_j\to0$; by
Lemma~\ref{lem:full-linear-kernel-rate}, the kernel has
logarithmic rate $\lambda_1(V)$.
If $v=0$, choose a fixed site $m$ with $u_0(m)>0$ and use
the term $u_0(m)\mathcal H_{\theta_j}(t_j;n_j,m)$ instead.
The same kernel lemma gives the same lower rate.
Combining these bounds with \eqref{eq:zero-tail-linear-upper}
and letting $E\downarrow\lambda_1(V)$ proves the sequential
limit. Compactness of $[0,A]$ then proves
\eqref{eq:zero-tail-linear-rate}.

Fix $A>0$. By \eqref{eq:tail-selected-speed-properties},
choose $p>0$ so small that $c_p>A$.
Condition \eqref{eq:zero-exponential-tail-data} gives an
integer $N_1\geq1$ such that $u_0(n)\geq e^{-pn}$ for $n\geq N_1$.
Define $u_0^p(n)=e^{-pn}$ for $n\geq N_1$ and $u_0^p(n)=0$
for $n<N_1$. Then $0\leq u_0^p\leq u_0$, and $u_0^p$
satisfies \eqref{eq:exact-exponential-tail-data} with exponent
$p$. Comparison and Corollary~\ref{thm:exact-exponential-tail-speed}
give \eqref{eq:zero-tail-invasion}. Applying that conclusion
at $t=N/A$ yields
$\tau_\eta(N;\theta)\leq N/A$ for all sufficiently large
$N$, uniformly for $\theta\in\T$ and $\eta\in I_\delta$.
Since $A>0$ is arbitrary, this proves
\eqref{eq:zero-tail-arrival}. For each $\gamma>0$, condition
\eqref{eq:zero-exponential-tail-data} also gives
$u_0(N)>e^{-\gamma N}$ for all sufficiently large $N$;
hence $T_\gamma(N;\theta)=0$.

Suppose now that $u_0(n)\to0$ as $n\to\infty$.
Linear comparison with the constant coefficient
$a_+=\max_\T V$ gives
\begin{equation}\label{eq:zero-tail-vanishing-at-fixed-time}
 u_\theta(t,n)
 \leq e^{a_+t}\sum_{\ell\in\Z}p_\Delta(t,\ell)u_0(n-\ell)
 \to0
 \quad\text{as }n\to\infty,\ \text{for each fixed }t\geq0,
\end{equation}
uniformly in phase. The convergence follows by dominated
convergence, since $0\leq u_0\leq1$ and the heat kernel has
sum one. This bounds every positive-level set above.
Equation \eqref{eq:zero-tail-invasion} makes these sets nonempty
for all sufficiently large times and gives
$X_\eta^+(t;\theta)\geq\lfloor At\rfloor$ uniformly in phase
and $\eta\in I_\delta$. Letting $A\to\infty$ proves
\eqref{eq:zero-tail-level-acceleration}.
\end{proof}

\subsection{The spreading interval and arrival times}

\begin{lemma}\label{lem:compact-interior}
Under the assumptions of Theorem~\ref{thm:compact-support},
\begin{equation}\label{eq:compact-interior}
 \lim_{t\to\infty}\inf_{\substack{\theta\in\T\\n\in\Z, |n|\leq ct}}
 u(t,n;\theta)=1
 \quad\text{for every }c\in(0,c_*).
\end{equation}
\end{lemma}

\begin{proof}
Choose $m\in\{L,\ldots,R\}$ such that $\beta=u_0(m)>0$.
For $c<c_1<c_*$, Lemma~\ref{lem:full-rate-interior-invasion} gives
\[
 \lim_{t\to\infty}\inf_{\substack{\vartheta\in\T\\0\leq j\leq c_1t}}
 v(t,j;\vartheta)=1,
\]
where $v(0,j;\vartheta)=\beta\delta_0(j)$. This is precisely the
phase-uniform single-site estimate recorded in
\eqref{eq:cited-spreading}, as proved in \cite[Proposition~4.4]{LWWZ}.
For an interior minimising energy, it also follows from
Proposition~\ref{prop:interior-spread}. Translation and
comparison yield
$u(t,m+j;\theta)\geq v(t,j;\theta+m\alpha)$ for $j\geq0$.
The reflected problem has the same $c_*$ by
Lemma~\ref{lem:reflection-exponent}, so applying the same single-site
estimate to $V^{\rm r}$ gives the corresponding lower bound at
$m-j$. Once $ct+|m|\leq c_1t$, these two intervals contain every
integer with $|n|\leq ct$. Their convergence is uniform in $\theta$,
which proves \eqref{eq:compact-interior}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:compact-support}]
By \eqref{eq:compact-finite-time-tail}, $u(t,n;\theta)\to0$ as
$|n|\to\infty$, uniformly for $\theta\in\T$ and $t$ in each bounded
interval. Thus $\mathcal E_\eta(t;\theta)$ is finite. Fix
$\delta\in(0,1/2)$ and $0<c<c_*<d$. In view of
\eqref{eq:compact-interior} and \eqref{eq:compact-exterior-tail},
there is $T>0$ such that
\begin{equation}\label{eq:compact-set-sandwich}
 \Z\cap[-ct,ct]\subset\mathcal E_\eta(t;\theta)
          \subset\Z\cap(-dt,dt)
 \quad\text{for }t\geq T,\ \theta\in\T,\ \eta\in I_\delta.
\end{equation}
The left inclusion proves nonemptiness. It also gives a lattice
point of $t^{-1}\mathcal E_\eta(t;\theta)$ within $1/t$ of every
point of $[-c,c]$. The right inclusion bounds the distance of every
point of the rescaled set from $[-c_*,c_*]$ by $d-c_*$. Therefore
\[
 d_{\mathrm H}\big(t^{-1}\mathcal E_\eta(t;\theta),[-c_*,c_*]\big)
 \leq\max\{c_*-c+t^{-1},d-c_*\}
 \quad\text{for }t\geq T.
\]
Letting $t\to\infty$, then $c\uparrow c_*$ and $d\downarrow c_*$,
proves \eqref{eq:compact-shape}. The extremal-point and counting
bounds in \eqref{eq:compact-edges-count} follow from the same
inclusions, using
$\#(\Z\cap[-ct,ct])=2\lfloor ct\rfloor+1$.

For the arrival times, \eqref{eq:compact-finite-time-tail} first
gives
$\inf_{\theta\in\T,\,\eta\in I_\delta}\tau_\eta(sN;\theta)\to\infty$
for each $s\in\{-1,1\}$. Local convergence to one, which follows
from \eqref{eq:compact-interior}, makes every such arrival time
finite. For $N>\max\{|L|,|R|\}$, continuity in time gives
$u(\tau_\eta(sN;\theta),sN;\theta)=\eta$.
Fix $T$ so that \eqref{eq:compact-set-sandwich} holds. By the preceding
uniform divergence, there is an integer
$N_0>\max\{|L|,|R|,cT\}$ such that
$\tau_\eta(sN;\theta)\geq T$ for $N\geq N_0$,
$\theta\in\T$, $\eta\in I_\delta$, and $s\in\{-1,1\}$.
The outer inclusion then gives $N<d\tau_\eta(sN;\theta)$.
Since $N/c\geq T$, the inner inclusion at time $N/c$ gives
$u(N/c,sN;\theta)\geq\eta$, and hence
\[
 \frac1d<\frac{\tau_\eta(sN;\theta)}N\leq\frac1c
 \quad\text{for all sufficiently large }N,
 \ \theta\in\T,\ \eta\in I_\delta,
 \ s\in\{-1,1\}.
\]
Let $c\uparrow c_*$ and $d\downarrow c_*$ to obtain
\eqref{eq:compact-arrival}.

The finite-time tail bound proves finiteness of every sum in
\eqref{eq:compact-moments}. For fixed $q\geq0$, the exterior estimate
also gives
\begin{equation}\label{eq:compact-moment-tail}
 \sup_{\theta\in\T}\sum_{|n|\geq dt}|n|^q u(t,n;\theta)
       \leq C_6(1+t)^q e^{-C_7t}
 \quad\text{for }t\geq1,
\end{equation}
where $C_6,C_7>0$ may depend on $q$ and $d$. To verify this,
write $|n|=\lceil dt\rceil+j$ and use
$(\lceil dt\rceil+j)^q\leq C_8((1+t)^q+j^q)$ in the convergent
geometric series from \eqref{eq:compact-exterior-tail}.
On $|n|\leq ct$, equation \eqref{eq:compact-interior} supplies the
lower bound $u\geq1-o(1)$ uniformly in phase. Since $0\leq u\leq1$,
the upper bound follows from the sum over $|n|<dt$ and
\eqref{eq:compact-moment-tail}. Riemann sums therefore give
\[
 \frac{2c^{q+1}}{q+1}
 \leq\liminf_{t\to\infty}\inf_\theta
       t^{-q-1}\sum_n|n|^q u(t,n;\theta)
 \leq\limsup_{t\to\infty}\sup_\theta
       t^{-q-1}\sum_n|n|^q u(t,n;\theta)
 \leq\frac{2d^{q+1}}{q+1}.
\]
Sending $c$ and $d$ to $c_*$ proves \eqref{eq:compact-moments}.

Finally, fix $p\in[1,\infty)$ and choose
$0<\varepsilon<c_*$. By \eqref{eq:compact-interior}, the integrand
in \eqref{eq:compact-Lp} converges uniformly to zero on
$[-c_*+\varepsilon,c_*-\varepsilon]$. By
\eqref{eq:compact-exterior-tail}, its integral over
$\{|x|\geq c_*+\varepsilon\}$ tends uniformly to zero, using
\eqref{eq:compact-exterior-tail} with $c=c_*+\varepsilon/2$. Here the
replacement of $tx$ by $\lfloor tx\rfloor$ changes the tail bound
by a fixed multiplicative constant, and $u^p\leq u$.
On the two remaining intervals the integrand is at most one and
their total length is $4\varepsilon$. Taking first $t\to\infty$
and then $\varepsilon\downarrow0$ proves \eqref{eq:compact-Lp}.
\end{proof}

\begin{proposition}\label{prop:compact-spectral-edges}
Assume the hypotheses of Theorem~\ref{thm:compact-support}, and let
$E>\lambda_1(V)$. For every $\delta\in(0,1/2)$ there are
$C_1>0$ and $T\geq1$ such that, for $t\geq T$, $\theta\in\T$,
and $\eta\in I_\delta$,
\begin{equation}\label{eq:compact-spectral-edges}
 \begin{split}
 S_E^+(X_\eta^+(t;\theta);\theta)
       &\leq Et-\tfrac12\log t+C_1,\\
 S_E^-(X_\eta^-(t;\theta);\theta)
       &\leq Et-\tfrac12\log t+C_1.
 \end{split}
\end{equation}
There are also $C_2>0$ and $N_0\in\N$ such that, for $N\geq N_0$,
$\theta\in\T$, and $\eta\in I_\delta$,
\begin{equation}\label{eq:compact-spectral-arrivals}
 \begin{split}
 \tau_\eta(N;\theta)&\geq
     E^{-1}\big(S_E^+(N;\theta)+\tfrac12\log N-C_2\big),\\
 \tau_\eta(-N;\theta)&\geq
     E^{-1}\big(S_E^-(-N;\theta)+\tfrac12\log N-C_2\big).
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
Let $z$ solve the linearised equation with initial value $u_0$.
Comparison and the definition of $p_{E,\theta}$ give
\begin{equation}\label{eq:compact-kernel-representation}
 u(t,n;\theta)\leq z(t,n;\theta)
  =e^{Et-S_E^+(n;\theta)}
       \sum_{m=L}^R e^{S_E^+(m;\theta)}
                      p_{E,\theta}(t;n,m)u_0(m).
\end{equation}
The Gaussian upper bound \eqref{eq:ap-green-global} and continuity
of the mode on the finite set $\{L,\ldots,R\}$ imply
\begin{equation}\label{eq:compact-kernel-tail}
 u(t,n;\theta)\leq
       C_3(n-R)^{-1/2}e^{Et-S_E^+(n;\theta)}
 \quad\text{for }t\geq0,\ n\geq R+2,\ \theta\in\T.
\end{equation}
For $0<c<c_*$, \eqref{eq:compact-edges-count} ensures
$X_\eta^+(t;\theta)\geq ct$ for all sufficiently large $t$,
uniformly in $\theta$ and $\eta\in I_\delta$. Substituting this
site into \eqref{eq:compact-kernel-tail}, and using
$u(t,X_\eta^+;\theta)\geq\delta$, proves the first inequality in
\eqref{eq:compact-spectral-edges}. Reflection gives the second
inequality with the same enlarged constant, by
Lemma~\ref{lem:reflection-exponent}.

At a first arrival to $N\geq R+2$, the value of $u$ equals $\eta$.
Taking logarithms in \eqref{eq:compact-kernel-tail} at that time
therefore gives
\[
 E\tau_\eta(N;\theta)
       \geq S_E^+(N;\theta)+\tfrac12\log(N-R)+\log\delta-\log C_3,
\]
for $N\in\Z$ with $N\geq R+2$, $\theta\in\T$, and $\eta\in I_\delta$.
For $N\geq2(|R|+1)$, the logarithms of $N-R$ and $N$ differ by
a bounded amount. This proves the first inequality in
\eqref{eq:compact-spectral-arrivals}; reflection proves the second.
\end{proof}

\begin{proposition}\label{prop:compact-gaussian-constraint}
Assume $\min_\T V>0$. Let $u_0:\Z\to[0,1]$ be nonzero and finitely
supported, and fix $E>\lambda_1(V)$. There are $C_1,C_2>0$ and an integer $N_1$ such that
\begin{equation}\label{eq:compact-gaussian-upper}
 u_\theta(t,n)\leq
 C_1 n^{-1/2}
 \exp\left(
 Et-S_E(n;\theta)
 -C_2\min\left\{\frac{(t-P_E(n;\theta))^2}{n},
                          |t-P_E(n;\theta)|\right\}
 \right)
\end{equation}
for $t\geq0$, $n\geq N_1$, and $\theta\in\T$.
If $E=E_*$ is the interior minimising energy, then for every
$\delta\in(0,1/2)$ there are $C_3>0$ and $T_1\geq1$ such that
\begin{equation}\label{eq:compact-gaussian-level-constraint}
 S_{E_*}(X_\eta(t;\theta);\theta)
 +C_2\frac{[t-P_{E_*}(X_\eta(t;\theta);\theta)]^2}
               {X_\eta(t;\theta)}
 \leq E_*t-\frac12\log t+C_3
\end{equation}
for $t\geq T_1$, $\theta\in\T$, and $\eta\in I_\delta$.
\end{proposition}

\begin{proof}
Let $K=\supp u_0$ and write $y=t-P_E(n;\theta)$.
For each $m\in K$,
$t-\mathsf T_{m,n}=y+P_E(m;\theta)$. Since $K$ is fixed and finite,
there is $C_4$ such that $|P_E(m;\theta)|\leq C_4$ for all
$m\in K$ and $\theta\in\T$. Increase $N_1$ so that
$n-m\in[n/2,2n]$ and $n-m\geq2$ for $n\geq N_1$ and $m\in K$.
The elementary inequalities
$|y+b|\geq|y|-|b|$ and $(y+b)^2\geq y^2/2-b^2$ then imply
\begin{equation}\label{eq:compact-gaussian-shift}
 \min\left\{\frac{(y+b)^2}{n-m},|y+b|\right\}
 \geq\frac14\min\left\{\frac{y^2}{n},|y|\right\}-C_5
\end{equation}
for $n\geq N_1$, $m\in K$, and $|b|\leq C_4$.
Indeed, since $n-m\in[n/2,2n]$, the two expressions inside the
minimum are bounded below by $y^2/(4n)-C_4^2/(n-m)$ and
$|y|/4-C_4$, respectively. Their minimum is at least one quarter
of $\min\{y^2/n,|y|\}$ minus $\max\{C_4^2,C_4\}$.

By Theorem~\ref{thm:ap-green}, \eqref{eq:compact-gaussian-shift}, and
the finite kernel representation,
\[
 u_\theta(t,n)\leq z(t,n;\theta)
 =e^{Et-S_E(n;\theta)}
   \sum_{m\in K}p_{E,\theta}(t;n,m)e^{S_E(m;\theta)}u_0(m).
\]
The finite sum of the remaining weights is bounded uniformly in
$\theta$. Absorbing this bound and $e^{C_5}$ into $C_1$ proves
\eqref{eq:compact-gaussian-upper}, with a smaller positive $C_2$
if necessary.

For the final assertion, Theorem~\ref{thm:compact-support} gives
$X_\eta(t;\theta)/t\to c_*$ uniformly over
$\theta\in\T$ and $\eta\in I_\delta$.
Since $P_{E_*}(n;\theta)=n/c_*+o(n)$ uniformly in $\theta$, we obtain
\[
 \frac{t-P_{E_*}(X_\eta(t;\theta);\theta)}
               {X_\eta(t;\theta)}\longrightarrow0
 \quad\text{as }t\to\infty
\]
with the same uniformity. Thus the minimum in
\eqref{eq:compact-gaussian-upper}, at $n=X_\eta(t;\theta)$,
equals its quadratic term for all sufficiently large $t$.
At that site $u_\theta(t,n)\geq\delta$, and
$\log X_\eta(t;\theta)=\log t+O(1)$ uniformly.
Taking logarithms in \eqref{eq:compact-gaussian-upper} proves
\eqref{eq:compact-gaussian-level-constraint}.
\end{proof}

\subsection{An interior minimising energy}

Throughout this subsection, $V\in C(\T;\R)$ satisfies $\min_\T V>0$,
and $E_*>\lambda_1(V)$ is the minimiser of $E/\mu_V(E)$.
We write $\mu=\mu_V$, $\mu_*=\mu(E_*)$, and $c_*=E_*/\mu_*$.
The logarithmic scaling of heterogeneous lattice solutions is treated
in \cite[Lemma~4.5 and Section~5]{LiangZhou}. We give a direct proof
in the present spectral variables, with uniformity in the phase.
The initial sequence $u_0:\Z\to[0,1]$ is nonzero and has finite support.
For $\theta\in\T$, let $u_\theta$ solve \eqref{eq:main} with
$a(n)=V(\theta+n\alpha)$ and this fixed initial sequence.

For $v\geq c_*$, the energy $E(v)$ from
Lemma~\ref{lem:full-rate-properties} belongs to $[E_*,\infty)$ and satisfies
\begin{equation}\label{eq:rate-energy-definition}
 \mu'(E(v))=\frac1v
 \quad\text{for }v\geq c_*.
\end{equation}
In the present case, \eqref{eq:full-rate-definitions} takes the form
\begin{equation}\label{eq:nonlinear-rate-definition}
 \mathcal I(v)=
 \begin{cases}
  0,&\text{for }0\leq v\leq c_*,\\
  v\mu(E(v))-E(v),&\text{for }v>c_*.
 \end{cases}
\end{equation}
The identity follows from Lemma~\ref{lem:full-rate-properties};
we record the energy derivatives and a proof using the passage times directly.

\begin{lemma}\label{lem:rate-function-properties}
The function $v\mapsto E(v)$ is continuously differentiable and strictly
increasing on $[c_*,\infty)$. The function $\mathcal I$ is continuous
on $[0,\infty)$, is strictly positive on $(c_*,\infty)$, and satisfies
\begin{equation}\label{eq:rate-function-derivatives}
 \mathcal I'(v)=\mu(E(v)),\qquad
 \mathcal I''(v)=-\frac1{v^3\mu''(E(v))}>0
 \quad\text{for }v>c_*.
\end{equation}
Moreover,
\begin{equation}\label{eq:rate-ratio-derivative}
 \frac{\mathrm d}{\mathrm dv}\frac{\mathcal I(v)}v
   =\frac{E(v)}{v^2}>0
 \quad\text{for }v>c_*,
 \qquad
 \lim_{v\to\infty}\frac{\mathcal I(v)}v=\infty.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:concavity}, the function $\mu'$ is positive and
strictly decreasing. At the minimising energy,
$\mu'(E_*)=1/c_*$. To determine its range on $[E_*,\infty)$, use
the half-line resolvent $R=(E-B_0^+)^{-1}$. The formula
$\partial_E\sigma_E=\langle\delta_1,R^2\delta_1\rangle/
\langle\delta_1,R\delta_1\rangle$ and the operator inequality
$R^2\leq\|R\|R$ give
\begin{equation}\label{eq:rate-mu-derivative-upper}
 0<\mu'(E)\leq\frac1{E-\lambda_1(V)}
 \quad\text{for }E>\lambda_1(V).
\end{equation}
It follows from \eqref{eq:rate-mu-derivative-upper} that $\mu'(E)$
tends to zero as $E\to\infty$. Consequently \eqref{eq:rate-energy-definition}
has exactly one solution for each $v\geq c_*$. Since $\mu''<0$, the
implicit function theorem gives
\begin{equation}\label{eq:rate-energy-derivative}
 E'(v)=-\frac1{v^2\mu''(E(v))}>0
 \quad\text{for }v\geq c_*.
\end{equation}

The relation $E_*=c_*\mu_*$ shows that the two expressions in
\eqref{eq:nonlinear-rate-definition} agree at $v=c_*$. Differentiating
the second expression and using $v\mu'(E(v))=1$ gives
$\mathcal I'(v)=\mu(E(v))$. A further differentiation, followed by
\eqref{eq:rate-energy-derivative}, gives
\eqref{eq:rate-function-derivatives}. In particular,
$\mathcal I(c_*)=0$ and $\mathcal I'(v)>0$ for $v>c_*$, which proves
strict positivity. The quotient rule now yields the first identity in
\eqref{eq:rate-ratio-derivative}.

For the last limit, choose $C_1\geq1$ so that every half-line operator
$B_j^+$ has norm at most $C_1$. The spectral theorem gives
\[
 \frac1{E+C_1}\leq r_E(\vartheta)\leq\frac1{E-C_1}
 \quad\text{for }E>C_1,\ \vartheta\in\T.
\]
After taking logarithms and averaging, we obtain
\begin{equation}\label{eq:rate-large-energy-mu}
 \log(E-C_1)\leq\mu(E)\leq\log(E+C_1)
 \quad\text{for }E>C_1.
\end{equation}
For $E\geq2(C_1+|\lambda_1(V)|+1)$, equations
\eqref{eq:rate-mu-derivative-upper} and \eqref{eq:rate-large-energy-mu}
therefore imply
\[
 \mu(E)-E\mu'(E)\geq\log(E-C_1)-2.
\]
Since $E(v)\to\infty$ as $v\to\infty$, the identity
$\mathcal I(v)/v=\mu(E(v))-E(v)\mu'(E(v))$ proves the last limit.
\end{proof}

\begin{lemma}\label{lem:decaying-populations}
Fix $s>c_*$ and $\varepsilon>0$, and write
$E=E(s)$ and $M=E\mu'(E)-\mu(E)<0$.
There are an integer $N\geq2$, numbers $\beta_0\in(0,1)$ and
$C_1,C_2>0$, and $B<0$ such that
\begin{equation}\label{eq:decaying-population-exponent}
 M-\varepsilon\leq B<M
\end{equation}
and the following assertion holds. If $w_\theta$ solves
\eqref{eq:main} with coefficient $V(\theta+n\alpha)$ and initial
value $\beta_0\delta_0$, then
\begin{equation}\label{eq:decaying-population-lower}
 w_\theta(t,kN+r)
 \geq C_1\exp\big(kNB-2(t-P_E(kN;\theta)-1)\big)
\end{equation}
for every $\theta\in\T$, integer $k\geq0$, integer $r$ with $0\leq r<N$,
and $t\geq P_E(kN;\theta)+1$. The increments of $P_E$ satisfy
\begin{equation}\label{eq:decaying-population-clock}
 C_2^{-1}kN\leq P_E(kN;\theta)\leq C_2kN
 \quad\text{for }\theta\in\T,\ k\geq0.
\end{equation}
The initial number $\beta_0$ may be chosen below any prescribed positive
number.
\end{lemma}

\begin{proof}
Since $E>E_*$, Lemma~\ref{lem:minimizer} gives
$E\mu'(E)-\mu(E)<0$. By Lemma~\ref{lem:clock}, there are positive
numbers $d_-,d_+$ such that
\[
 d_-\leq P_E(j+1;\theta)-P_E(j;\theta)\leq d_+
 \quad\text{for }j\in\Z,\ \theta\in\T.
\]
Uniform averaging of these increments and of those of $S_E$ gives
\begin{equation}\label{eq:decaying-block-averages}
 \frac{EP_E(N;\theta)-S_E(N;\theta)}N\longrightarrow M
 \quad\text{as }N\to\infty,
\end{equation}
uniformly for $\theta\in\T$. By the central lower bound in
Corollary~\ref{cor:central-kernel-lower},
\[
 \mathcal H_\theta(P_E(N;\theta);N,0)
 \geq C_3N^{-1/2}
       \exp\big(EP_E(N;\theta)-S_E(N;\theta)\big)
\]
for all sufficiently large $N$, uniformly in $\theta$. Fix an integer
$N\geq2$ so large that \eqref{eq:decaying-block-averages} and this estimate
give
\begin{equation}\label{eq:decaying-linear-block}
 \mathcal H_\theta(P_E(N;\theta);N,0)
       \geq\exp\big(N(M-\varepsilon/3)\big)
 \quad\text{for }\theta\in\T.
\end{equation}
Choose $\kappa>0$ with $\kappa d_+\leq\varepsilon/3$, and set
$B=M-\varepsilon/3-\kappa d_+$. Then $B<0$ and
\eqref{eq:decaying-population-exponent} holds.

Write $a_+=\max_\T V$. Choose $\beta_0>0$ small enough that
\begin{equation}\label{eq:decaying-amplitude}
 \beta_0\leq\frac12,\qquad
 \beta_0 e^{a_+d_+N}\leq\min\left\{\frac12,\frac{\kappa}{a_+}\right\}.
\end{equation}
For any $0<b\leq\beta_0$, define
$z(\tau,j)=b e^{-\kappa\tau}\mathcal H_\vartheta(\tau;j,0)$ for
$0\leq\tau\leq d_+N$. Since
$\mathcal H_\vartheta(\tau;j,0)\leq e^{a_+\tau}$,
\eqref{eq:decaying-amplitude} gives $0\leq z\leq\kappa/a_+$ and
$z\leq1/2$. Therefore
\begin{equation}\label{eq:decaying-subsolution-residual}
 z_\tau-\Delta z-V(\vartheta+j\alpha)z(1-z)
   =-\kappa z+V(\vartheta+j\alpha)z^2\leq0
 \quad\text{for }0\leq\tau\leq d_+N,\ j\in\Z.
\end{equation}
By comparison and \eqref{eq:decaying-linear-block}, a solution whose
value at one site is at least $b$ has value at least $b e^{NB}$ at
the site $N$ steps to the right after time $P_E(N;\vartheta)$.

Define $t_k=P_E(kN;\theta)$ and $b_k=\beta_0 e^{kNB}$ for integers
$k\geq0$. Since $B<0$, the numbers $b_k$ belong to $(0,\beta_0]$.
The additive identity for the signed sums gives
\begin{equation}\label{eq:decaying-restart-times}
 t_{k+1}-t_k=P_E(N;\theta+kN\alpha)
 \quad\text{for }k\geq0.
\end{equation}
Starting with $w_\theta(0,0)=\beta_0$, apply
\eqref{eq:decaying-subsolution-residual} at each successive site.
Induction using \eqref{eq:decaying-restart-times} yields
\begin{equation}\label{eq:decaying-seed-values}
 w_\theta(t_k,kN)\geq b_k
 \quad\text{for }k\geq0,\ \theta\in\T.
\end{equation}

Let $p_\Delta(t,j)$ denote the heat kernel of the discrete Laplacian.
Its positivity gives
$C_4:=\min_{0\leq r<N}p_\Delta(1,r)>0$. Since the reaction is
nonnegative on $[0,1]$, heat comparison and
\eqref{eq:decaying-seed-values} imply
\[
 w_\theta(t_k+1,kN+r)\geq C_4 b_k
 \quad\text{for }0\leq r<N.
\]
At every site, the equation also gives
$\partial_t w_\theta(t,j)\geq-2w_\theta(t,j)$. Integrating this
inequality from $t_k+1$ to $t$ proves
\eqref{eq:decaying-population-lower} with $C_1=C_4\beta_0$.
The bounds for the increments of $P_E$ give
\eqref{eq:decaying-population-clock}. Decreasing $\beta_0$ preserves
all preceding inequalities, which proves the last assertion.
\end{proof}

\begin{theorem}\label{thm:nonlinear-exponential-rate}
Let $V\in C(\T;\R)$ satisfy $\min_\T V>0$, let
$\alpha\notin\Q$, and assume \eqref{eq:compact-data}.
Suppose that $E_*>\lambda_1(V)$ minimises $E/\mu_V(E)$.
For every $A>0$,
\begin{equation}\label{eq:uniform-nonlinear-exponential-rate}
 \lim_{t\to\infty}\ 
 \sup_{\theta\in\T}\ 
 \sup_{\substack{n\in\Z\\ |n|\leq At}}
 \left|
       \frac{\log u_\theta(t,n)}t+
                       \mathcal I\!\left(\frac{|n|}t\right)
 \right|=0.
\end{equation}
\end{theorem}

\begin{proof}
We first consider sequences $t_j\to\infty$, $\theta_j\in\T$, and
integers $n_j\geq0$ such that $n_j/t_j\to v\geq0$.
The strict positivity in Lemma~\ref{lem:comparison} makes
$\log u_{\theta_j}(t_j,n_j)$ well defined.

Suppose first that $v>c_*$. Fix $E=E(v)$. Since $u_0$ has finite support,
there is a constant $C_1$ such that
$u_0(m)\leq C_1\phi_E(m;\theta)$ for every $m\in\Z$ and
$\theta\in\T$. Indeed, only the finitely many sites in $\supp u_0$
need to be considered, and their positive spectral values depend
continuously on the phase. By Lemma~\ref{lem:spectral-super},
\begin{equation}\label{eq:rate-ray-upper}
 \frac1{t_j}\log u_{\theta_j}(t_j,n_j)
 \leq \frac{\log C_1}{t_j}+E-\frac{S_E(n_j;\theta_j)}{t_j}.
\end{equation}
Uniform averaging gives $S_E(n_j;\theta_j)/t_j\to v\mu(E)$.
It follows from \eqref{eq:rate-ray-upper} that
\begin{equation}\label{eq:rate-ray-limsup}
 \limsup_{j\to\infty}\frac1{t_j}\log u_{\theta_j}(t_j,n_j)
 \leq-\mathcal I(v).
\end{equation}
For $0\leq v\leq c_*$, the bound $u_\theta\leq1$ gives the same
upper inequality with $\mathcal I(v)=0$.

For the lower bound, choose $m_0\in\Z$ with $u_0(m_0)>0$. Fix
$s>\max\{v,c_*\}$ and $\varepsilon>0$, and use
Lemma~\ref{lem:decaying-populations} with
$\beta_0\leq u_0(m_0)$. Spatial translation replaces the phase
$\theta_j$ by $\vartheta_j=\theta_j+m_0\alpha$. Comparison therefore
permits the lower estimates of that lemma at sites measured from $m_0$.
For $v>0$, write, for all sufficiently large $j$,
\[
 n_j-m_0=k_jN+r_j,\qquad
 k_j\geq0,\quad 0\leq r_j<N.
\]
By the uniform mean of the increments of $P_{E(s)}$,
\begin{equation}\label{eq:rate-ray-clock-limit}
 \frac{P_{E(s)}(k_jN;\vartheta_j)}{t_j}\longrightarrow\frac vs,
 \qquad
 \frac{k_jN}{t_j}\longrightarrow v.
\end{equation}
Because $v<s$, the first limit implies
$t_j\geq P_{E(s)}(k_jN;\vartheta_j)+1$ for all sufficiently large $j$.
Apply \eqref{eq:decaying-population-lower}, take logarithms, and use
\eqref{eq:rate-ray-clock-limit}. Since $B\geq E(s)/s-\mu(E(s))-\varepsilon$,
we obtain
\begin{equation}\label{eq:rate-ray-liminf}
 \liminf_{j\to\infty}\frac1{t_j}\log u_{\theta_j}(t_j,n_j)
 \geq v\left(\frac{E(s)}s-\mu(E(s))-\varepsilon\right)
                         -2\left(1-\frac vs\right).
\end{equation}

If $v>c_*$, first let $\varepsilon\downarrow0$ in
\eqref{eq:rate-ray-liminf}, then let $s\downarrow v$.
Continuity of $E(s)$ gives a lower bound
$E(v)-v\mu(E(v))=-\mathcal I(v)$. Together with
\eqref{eq:rate-ray-limsup}, this proves the limit for $v>c_*$.
If $v=c_*$, let $s\downarrow c_*$ instead. The identity
$E_*/c_*=\mu_*$ makes the resulting lower bound zero.

For $0\leq v<c_*$, choose $w$ with $v<w<c_*$. The single-site
spreading estimate, after translating the initial site, gives
$u_{\theta_j}(t_j,n_j)\to1$ whenever the sites lie eventually to the
right of $m_0$. If a subsequence remains to its left while $v=0$,
the reflected estimate gives the same conclusion. Both estimates
are uniform in the phase. Thus the logarithmic limit is zero for
$0\leq v<c_*$.

To treat negative sites, use $V^{\rm r}$ from
\eqref{eq:reflected-potential} and put
$\widetilde u_\vartheta(t,n)=u_{-\vartheta}(t,-n)$. Then
$\widetilde u$ solves the same lattice equation with coefficient
$V^{\rm r}(\vartheta+n\alpha)$ and initial sequence $u_0(-n)$.
The Green-function identity for the two positive spectral solutions
gives $\mu_{V^{\rm r}}=\mu_V$; see
Lemma~\ref{lem:reflection-exponent}. Hence $V^{\rm r}$ has the same
$E(v)$ and $\mathcal I(v)$. The preceding argument applies to
$\widetilde u$ and proves, for every sequence with $n_j/t_j\to v\in\R$,
\begin{equation}\label{eq:rate-sequential-limit}
 \frac1{t_j}\log u_{\theta_j}(t_j,n_j)
       \longrightarrow-\mathcal I(|v|).
\end{equation}

Finally, suppose \eqref{eq:uniform-nonlinear-exponential-rate} fails
for some $A>0$. There are then a positive number $\varepsilon_0$
and sequences $t_j\to\infty$, $\theta_j\in\T$, and
$n_j\in\Z$ with $|n_j|\leq At_j$ for which the absolute difference
in that formula is at least $\varepsilon_0$.
A subsequence has $n_j/t_j\to v\in[-A,A]$. By
\eqref{eq:rate-sequential-limit} and continuity of $\mathcal I$,
that difference tends to zero, a contradiction.
\end{proof}

\begin{corollary}\label{cor:exponentially-small-levels}
Under the assumptions of Theorem~\ref{thm:nonlinear-exponential-rate},
for every $\gamma>0$,
\begin{equation}\label{eq:small-time-level-limits}
 \lim_{t\to\infty}\sup_{\theta\in\T}
 \left|\frac{Y_\gamma^+(t;\theta)}t-v_\gamma\right|=0,\qquad
 \lim_{t\to\infty}\sup_{\theta\in\T}
 \left|\frac{Y_\gamma^-(t;\theta)}t+v_\gamma\right|=0.
\end{equation}
The corresponding first arrival times satisfy
\begin{equation}\label{eq:small-space-level-limits}
 \lim_{N\to\infty}\sup_{\theta\in\T}
 \max_{\epsilon\in\{-1,1\}}
 \left|\frac{T_\gamma(\epsilon N;\theta)}N-\frac1{w_\gamma}\right|=0,
\end{equation}
where $N$ tends to infinity through positive integers.
\end{corollary}

\begin{proof}
Fix $v>v_\gamma$, and take $E=E(v)$. Then
$v\mu(E)-E=\mathcal I(v)>\gamma$. Uniform averaging permits a number
$\varepsilon>0$ and a constant $C_1$ such that
$S_E(n;\theta)\geq(\mu(E)-\varepsilon)n-C_1$ for $n\geq0$ and
$v(\mu(E)-\varepsilon)-E>\gamma$. As in
\eqref{eq:rate-ray-upper}, a phase-independent spectral supersolution
therefore gives
\begin{equation}\label{eq:small-level-exterior}
 \sup_{\theta\in\T}\sup_{n\geq vt}u_\theta(t,n)
 \leq C_2e^{-[\gamma+C_3]t}
 \quad\text{for }t\geq0
\end{equation}
with $C_3>0$. Thus $Y_\gamma^+(t;\theta)<vt$ for all sufficiently
large $t$, uniformly in $\theta$.

For $c_*<v<v_\gamma$, Theorem~\ref{thm:nonlinear-exponential-rate}
and $\mathcal I(v)<\gamma$ imply
$u_\theta(t,\lfloor vt\rfloor)>e^{-\gamma t}$ for all large $t$,
uniformly in $\theta$. Hence
$Y_\gamma^+(t;\theta)\geq\lfloor vt\rfloor$ at those times.
Let $v$ tend to $v_\gamma$ from both sides to obtain the first limit
in \eqref{eq:small-time-level-limits}. Reflection proves the second.

For the arrival-time statement, fix $w>w_\gamma$ and take $E=E(w)$.
Then $\mu(E)-E/w=\mathcal I(w)/w>\gamma$. Uniform averaging gives
$\varepsilon>0$ and $C_4$ with
$\mu(E)-\varepsilon-E/w>\gamma$ and
$S_E(N;\theta)\geq(\mu(E)-\varepsilon)N-C_4$. The spectral upper
bound yields
\begin{equation}\label{eq:small-level-before-arrival}
 \sup_{\theta\in\T}\sup_{0\leq t\leq N/w}u_\theta(t,N)
 \leq C_5\exp\big(-[\mu(E)-\varepsilon-E/w]N\big)
 <e^{-\gamma N}
\end{equation}
for all sufficiently large $N$. The inequality covers the whole
time interval before $N/w$, and therefore gives
$T_\gamma(N;\theta)\geq N/w$.

If $c_*<w<w_\gamma$, apply
Theorem~\ref{thm:nonlinear-exponential-rate} at $t=N/w$.
Since $\mathcal I(w)/w<\gamma$, we have
$u_\theta(N/w,N)>e^{-\gamma N}$ for all large $N$, uniformly in
$\theta$. It follows that $T_\gamma(N;\theta)\leq N/w$.
Let $w\downarrow w_\gamma$ in the lower estimate and
$w\uparrow w_\gamma$ in the upper estimate. Reflection gives the
same bounds at $-N$, proving \eqref{eq:small-space-level-limits}.
\end{proof}

\subsection{Uniform estimates over the hull}

Throughout this subsection, $a:\Z\to\R$ is Bohr almost periodic and
$a_-=\inf_{n\in\Z}a(n)>0$. Recall that
$\mathscr H_a=\overline{\{\mathsf S^ka:k\in\Z\}}^{\,\ell^\infty(\Z)}$
in \eqref{eq:bohr-hull-definition}, where
$(\mathsf S b)(n)=b(n+1)$ for $n\in\Z$.

\begin{lemma}\label{lem:bohr-uniform-means}
There is a unique Borel probability measure $\nu_a$ on $\mathscr H_a$
that is invariant under $\mathsf S$. For every continuous
$F:\mathscr H_a\to\R$,
\begin{equation}\label{eq:bohr-uniform-means}
 \lim_{N\to\infty}\sup_{b\in\mathscr H_a}
 \left|\frac1N\sum_{j=0}^{N-1}F(\mathsf S^jb)
                  -\int_{\mathscr H_a}F\,\mathrm d\nu_a\right|=0.
\end{equation}
The convergence is also uniform over any compact subset of
$C(\mathscr H_a)$ with its uniform norm.
\end{lemma}

\begin{proof}
Let $K_a=\{k\in\Z:\mathsf S^ka=a\}$. The formula
\[
 d_a([k],[\ell])=\|\mathsf S^ka-\mathsf S^\ell a\|_\infty
 \quad\text{for }[k],[\ell]\in\Z/K_a
\]
defines a translation-invariant metric on the quotient group.
The map $[k]\mapsto \mathsf S^ka$ is an isometry onto the orbit of $a$.
Since $\mathscr H_a$ is compact and contains this orbit densely,
it is the metric completion of $\Z/K_a$.
The inequalities
\[
 d_a([k+\ell],[k'+\ell'])
 \leq d_a([k],[k'])+d_a([\ell],[\ell']),
 \qquad d_a([-k],[-\ell])=d_a([k],[\ell])
\]
for $k,\ell,k',\ell'\in\Z$ show that addition and inversion extend continuously to this
completion. Thus $\mathscr H_a$ is a compact abelian group,
with identity $a$. Its group operation, denoted by $\oplus$,
is determined by
$(\mathsf S^ka)\oplus(\mathsf S^\ell a)=\mathsf S^{k+\ell}a$ for $k,\ell\in\Z$.
The map $\mathsf S$ is addition by $\mathsf S a$, whose integer multiples are dense.

For $b\in\mathscr H_a$ and every positive integer $N$, define
the Borel probability measure $\nu_{N,b}$ by
\[
 \int_{\mathscr H_a}F\,\mathrm d\nu_{N,b}
 =\frac1N\sum_{j=0}^{N-1}F(\mathsf S^jb)
 \quad\text{for }F\in C(\mathscr H_a).
\]
Compactness of $\mathscr H_a$ gives a weakly convergent
subsequence of $\nu_{N,a}$. Indeed, diagonal extraction on
a countable dense subset of $C(\mathscr H_a)$ produces a
positive linear functional of mass one; the Riesz
representation theorem identifies its Borel probability measure.
For every continuous $F$, the averages of $F\circ\mathsf S-F$ tend to
zero by telescoping. Hence any subsequential limit is invariant
under $\mathsf S$. If a probability measure is invariant under $\mathsf S$, it
is invariant under its integer powers. For any $b\in\mathscr H_a$,
choose integers $k_j$ such that $\mathsf S^{k_j}a\to b$.
Uniform continuity of $F$ on the compact group gives
$F(\cdot\oplus \mathsf S^{k_j}a)\to F(\cdot\oplus b)$ uniformly.
Passage to the limit in the invariance identity proves invariance
under translation by $b$.

If $\nu$ and $\widetilde\nu$ are two such probability measures,
Fubini's theorem and translation invariance give
\[
 \int_{\mathscr H_a}F\,\mathrm d\nu
 =\int_{\mathscr H_a}\int_{\mathscr H_a}
       F(b\oplus c)\,\mathrm d\nu(b)\,\mathrm d\widetilde\nu(c)
 =\int_{\mathscr H_a}F\,\mathrm d\widetilde\nu
 \quad\text{for }F\in C(\mathscr H_a).
\]
The two measures therefore agree; denote their common value by
$\nu_a$. To prove \eqref{eq:bohr-uniform-means}, suppose that a
sequence $b_j\in\mathscr H_a$, $N_j\to\infty$ violates the
uniform convergence for some $F$. A weakly convergent subsequence
of $\nu_{N_j,b_j}$ has a
$\mathsf S$-invariant limit, by the same telescoping identity.
Uniqueness identifies that limit as $\nu_a$, contradicting the
choice of $b_j,N_j$. Finally, a finite uniform-norm
$\varepsilon$-net in a compact family of functions reduces its
uniform convergence to finitely many instances of
\eqref{eq:bohr-uniform-means}. The resulting error is at most
$2\varepsilon$, in addition to the errors of that finite collection.
Letting $\varepsilon\downarrow0$ proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:bohr-spectral-means}
Every $b\in\mathscr H_a$ has spectral maximum $\lambda_1(a)$.
The normalised positive solution $\phi_E(\cdot;b)$ exists for
$E>\lambda_1(a)$, depends continuously on $b$ at each fixed site,
and satisfies \eqref{eq:uniform-tail} uniformly over the hull.
The function $\mu_a$ in \eqref{eq:bohr-exponent-definition} is real
analytic and satisfies $\mu_a'>0$ and $\mu_a''<0$.
For each nonempty compact interval
$\mathcal K\subset(\lambda_1(a),\infty)$ and each integer $q\geq0$,
\begin{equation}\label{eq:bohr-derivative-means}
 \lim_{|n|\to\infty}
 \sup_{\substack{b\in\mathscr H_a\\E\in\mathcal K}}
 \left|\frac{\partial_E^qS_E(n;b)}n-\mu_a^{(q)}(E)\right|=0.
\end{equation}
For $a^{\rm r}(n)=a(-n)$, the reflected exponent satisfies
$\mu_{a^{\rm r}}(E)=\mu_a(E)$ for $E>\lambda_1(a)$.
\end{lemma}

\begin{proof}
The map $b\mapsto\mathcal L_b$ is continuous in operator norm,
with $\|\mathcal L_b-\mathcal L_c\|\leq\|b-c\|_\infty$.
Its spectral maximum is therefore continuous, by the Rayleigh
quotient, and constant on the orbit of $a$ by unitary lattice
translation. Density of the orbit proves constancy on
$\mathscr H_a$. The same quotient, tested on the indicator of
$[-N,N]$, gives $\lambda_1(a)\geq a_->0$.

Let $B_b^+$ be the restriction of $\mathcal L_b$ to
$\{1,2,\ldots\}$ with zero boundary value at zero, and define
\begin{equation}\label{eq:bohr-resolvent-increment}
 r_E(b)=\langle\delta_1,(E-B_b^+)^{-1}\delta_1\rangle,
 \qquad \sigma_E(b)=-\log r_E(b)
 \quad\text{for }b\in\mathscr H_a,\ E>\lambda_1(a).
\end{equation}
Every restriction has spectral maximum at most $\lambda_1(a)$.
The positive Neumann series and the bounded-weight resolvent
calculation in Lemma~\ref{lem:green} therefore give, uniformly
in $b$, positive diagonal entries and exponential off-diagonal
decay. The Schur complement at the first site gives
\[
 r_E(\mathsf S^nb)^{-1}=E+2-b(n+1)-r_E(\mathsf S^{n+1}b)
 \quad\text{for }n\in\Z,\ b\in\mathscr H_a.
\]
Define $S_E(0;b)=0$ and
$S_E(n+1;b)-S_E(n;b)=\sigma_E(\mathsf S^nb)$ for all $n\in\Z$.
This recurrence defines the signed sums uniquely. The preceding
identity proves that $\phi_E(n;b)=e^{-S_E(n;b)}$ solves
$\mathcal L_b\phi_E=E\phi_E$. Iterated Schur complements give
the product formula \eqref{eq:product-green} with the coefficient
$b$. Its uniform exponential bound proves
\eqref{eq:uniform-tail}. The finite-interval argument in
Lemma~\ref{lem:positive-mode} proves uniqueness.

The resolvent identity proves continuity in $b$. On every compact
energy interval it also gives one complex neighborhood on which
$r_E$, its principal logarithm, and every fixed number of energy
derivatives are uniformly bounded and continuous in $b$.
Indeed, the diagonal entries have a positive uniform lower bound,
and the resolvent expansion in Lemma~\ref{lem:energy-analyticity}
then applies with the common spectral gap.
For $E>\lambda_1(a)$ and $q\in\Z$ with $q\geq0$,
Lemma~\ref{lem:bohr-uniform-means} now yields
\begin{equation}\label{eq:bohr-integral-exponent}
 \mu_a(E)=\int_{\mathscr H_a}\sigma_E(b)\,\mathrm d\nu_a(b),
 \qquad
 \mu_a^{(q)}(E)=
  \int_{\mathscr H_a}\partial_E^q\sigma_E(b)\,\mathrm d\nu_a(b).
\end{equation}
The derivative identities follow from the uniform holomorphic
bounds. The same bounds make
$\{\partial_E^q\sigma_E:E\in\mathcal K\}$ compact in
$C(\mathscr H_a)$, so the last assertion of
Lemma~\ref{lem:bohr-uniform-means} proves
\eqref{eq:bohr-derivative-means} for positive $n$.
For $n=-N<0$, the identity
$S_E(-N;b)=-S_E(N;\mathsf S^{-N}b)$ gives the asserted negative-index
limit. The uniform exponential bound for $\phi_E$ gives
$\mu_a(E)>0$. Finally, the pointwise resolvent identities
\eqref{eq:sigma-derivatives}, followed by integration in
\eqref{eq:bohr-integral-exponent}, prove
$\mu_a'(E)>0$ and $\mu_a''(E)<0$.

For reflection, let $b^{\rm r}(n)=b(-n)$ and let
$\phi_E^-(n;b)=\phi_E(-n;b^{\rm r})$.
Self-adjointness of the full-line resolvent gives
\[
 \phi_E(n;b)\phi_E^-(n;b)
 =\frac{\langle\delta_n,(E-\mathcal L_b)^{-1}\delta_n\rangle}
        {\langle\delta_0,(E-\mathcal L_b)^{-1}\delta_0\rangle}
 \quad\text{for }n\in\Z,\ b\in\mathscr H_a,
\]
by the Green-function factorization used in
\eqref{eq:two-mode-green}. The quotient is bounded above and
below by positive constants, uniformly in $n,b$.
Taking logarithms at $n=-N$, dividing by $N$, and applying
\eqref{eq:bohr-derivative-means} with $q=0$ proves equality
of the two exponents. Reflection is unitary, so their spectral
maxima agree as well.
\end{proof}

\begin{lemma}\label{lem:bounded-coefficient-kernel}
Let $b:\Z\to\R$ be bounded, and let $\mathcal L_b$ and
$\lambda_1(b)$ be defined by \eqref{eq:linear-op}. Let
$\mathcal K\subset(\lambda_1(b),\infty)$ be a nonempty compact
interval. Define the positive spectral solution, the conjugated
kernel, the cumulants, and the diagonal resolvent as in
\eqref{eq:intro-kernel}--\eqref{eq:intro-green-diagonal}, with
coefficient $b$. The estimates
\eqref{eq:ap-green-moment-bounds}--\eqref{eq:ap-green-expansion}
hold with constants depending only on $\|b\|_\infty$,
$\mathcal K$, and $\min\mathcal K-\lambda_1(b)$.
In particular, these estimates are uniform for
$b\in\mathscr H_a$ at each fixed compact energy interval.
\end{lemma}

\begin{proof}
The half-line resolvent construction in
Lemma~\ref{lem:bohr-spectral-means} preceding the averaging step
applies to every bounded real coefficient. Its constants depend
only on the indicated norm and spectral gap.
For $n\in\Z$, let $B_{b,n}^+$ be the restriction of
$\mathcal L_b$ to $\{n+1,n+2,\ldots\}$ with zero boundary
value at $n$. Define
\[
 \begin{aligned}
 r_E(n;b)&=\frac{\phi_E(n+1;b)}{\phi_E(n;b)}
   =\langle\delta_{n+1},(E-B_{b,n}^+)^{-1}\delta_{n+1}\rangle,\\
 \sigma_E(n;b)&=-\log r_E(n;b)
 \end{aligned}
 \quad\text{for }n\in\Z,\ E>\lambda_1(b).
\]
For $b\in\mathscr H_a$, one has $r_E(n;b)=r_E(\mathsf S^nb)$.
The ratios and their reciprocals are uniformly bounded, and
the derivatives of $\sigma_E(n;b)$ have uniform holomorphic
bounds. Set $R=(E-B_{b,n}^+)^{-1}$ and
$m_j=\langle\delta_{n+1},R^j\delta_{n+1}\rangle$ for
$j=1,2,3$. The spectral theorem gives a uniform positive
lower bound for $m_2/m_1$ on $\mathcal K$.
By \eqref{eq:sigma-derivatives} and $m_2^2\leq m_1m_3$,
\[
 \partial_E\sigma_E(n;b)=\frac{m_2}{m_1},\qquad
 -\partial_E^2\sigma_E(n;b)
 =\frac{2m_3}{m_1}-\left(\frac{m_2}{m_1}\right)^2
 \geq\left(\frac{m_2}{m_1}\right)^2
 \quad\text{for }E\in\mathcal K,\ n\in\Z.
\]
These bounds prove \eqref{eq:increment-moment-bounds} for $b$.

The conjugation identity \eqref{eq:conjugation} defines a
nearest-neighbour Markov chain whose two jump rates are bounded
above and below by positive constants. The killed semigroup
calculation \eqref{eq:passage-density} gives the transform
$r_{E+s}(j;b)/r_E(j;b)$ for the passage from $j+1$ to $j$.
Its value at $s=0$ is one, and the common spectral gap gives a
uniform positive exponential moment. Successive passages are
independent by the restart property. The diagonal return kernel
has transform $g_m(E+s;b)$. Thus
\begin{equation}\label{eq:bounded-coefficient-laplace}
 \int_0^\infty e^{-st}p_{E,b}(t;n,m)\,\mathrm dt
 =g_m(E+s;b)
   e^{-\Sigma_{m,n}(E+s;b)+\Sigma_{m,n}(E;b)}
\end{equation}
for $n>m$, $E\in\mathcal K$, and $\operatorname{Re}s$ in a
fixed neighborhood of zero.

For the centred characteristic function $\Psi_N$ of the sum
of the $N=n-m$ passage times, the first exponential holding time
in each passage gives
\[
 |\Psi_N(\xi-ih)|
 \leq e^{C_1Nh^2}(1+\xi^2/C_2^2)^{-N/2}
 \quad\text{for }\xi\in\R,\ |h|\leq C_3.
\]
This is exactly the calculation in
\eqref{eq:characteristic-bound}; the uniform jump-rate bounds
and exponential moments just proved supply all its constants.
Formula \eqref{eq:bounded-coefficient-laplace} therefore admits
the Fourier inversion and contour shift in
\eqref{eq:kernel-fourier}. The shifted bound proves
\eqref{eq:ap-green-global}. Expanding its logarithmic transform
to third order gives
\eqref{eq:log-characteristic-expansion}, with fourth-order
remainder bounded by $C_4N|\zeta|^4$.
The return resolvent has the expansion
\eqref{eq:diagonal-transform-expansion}.
The integration estimate
\eqref{eq:complex-edgeworth-error} and the Gaussian derivative
identities then give \eqref{eq:ap-green-expansion}, with the same
uniform dependence of the constants.
\end{proof}

\begin{lemma}\label{lem:bohr-rate-inputs}
The functions $\mathcal J_a$ and $\mathcal I_a$ have the
properties in Lemma~\ref{lem:full-rate-properties}, with
$\mu_a$ and $\lambda_1(a)$ in place of $\mu_V$ and
$\lambda_1(V)$. The kernel satisfies
\eqref{eq:bohr-linear-kernel-rate}. For every fixed nonzero
sequence $u_0:\Z\to[0,1]$,
\begin{equation}\label{eq:bohr-interior-invasion}
 \lim_{t\to\infty}
 \inf_{\substack{b\in\mathscr H_a\\n\in\Z,\ |n|\leq ct}}u_b(t,n)=1
 \quad\text{for }0\leq c<c_*(a).
\end{equation}
\end{lemma}

\begin{proof}
The resolvent estimates give
$0<\mu_a'(E)\leq(E-\lambda_1(a))^{-1}$ and
$\log(E-C_1)\leq\mu_a(E)\leq\log(E+C_1)$ for $E>C_1$,
with $C_1$ fixed by $\|a\|_\infty$. These estimates and strict
concavity in Lemma~\ref{lem:bohr-spectral-means} are precisely
the inputs in the proof of Lemma~\ref{lem:full-rate-properties}.
That scalar maximization proves all its asserted properties,
including the spectral-endpoint branch of $\mathcal J_a$.

For every $\varepsilon>0$, the finite-interval argument in
Lemma~\ref{lem:uniform-spectral-waiting}, applied to $\mathscr H_a$, gives
\begin{equation}\label{eq:bohr-diagonal-waiting}
 \mathcal H_b(t;m,m)\geq C_2e^{(\lambda_1(a)-\varepsilon)t}
 \quad\text{for }t\geq0,\ m\in\Z,\ b\in\mathscr H_a.
\end{equation}
Indeed, the largest Dirichlet eigenvalues on $[-R,R]$ are
continuous in $b$ and increase pointwise to the common
$\lambda_1(a)$. A finite open cover of $\mathscr H_a$ gives
one $R$ for which they all exceed $\lambda_1(a)-\varepsilon$.
The positive normalised eigenvector has a continuous, strictly
positive central component. Its minimum over the hull is
positive. Its term in the diagonal spectral expansion, followed
by positivity comparison of the killed and full semigroups,
gives \eqref{eq:bohr-diagonal-waiting} at zero; translation gives
the estimate at every $m$.

To prove the kernel rate, translation first reduces to $m=0$.
Take $t_j\to\infty$, $b_j\in\mathscr H_a$, and
$n_j\geq0$ with $n_j/t_j\to v$. The row-sum bound for the
conjugated kernel gives
\mbox{$\mathcal H_b(t;n,0)\leq e^{Et-S_E(n;b)}$}.
Equation \eqref{eq:bohr-derivative-means}, followed by the
infimum over $E>\lambda_1(a)$, yields the upper rate
$-\mathcal J_a(v)$ for $v>0$.
For $v=0$, the operator norm bound
$\mathcal H_b(t;n,0)\leq e^{\lambda_1(a)t}$ gives the same result.

For the lower rate, fix $E>\lambda_1(a)$ with
$v\mu_a'(E)<1$, and put $P_j=\partial_ES_E(n_j;b_j)$.
Pass to a subsequence realizing the lower limit. It has a further
subsequence on which $n_j$ is constant or tends to infinity.
If $n_j\to\infty$, the central case of
Lemma~\ref{lem:bounded-coefficient-kernel}, followed by
\eqref{eq:bohr-diagonal-waiting}, gives
\[
 \mathcal H_{b_j}(t_j;n_j,0)
 \geq C_3n_j^{-1/2}
 e^{EP_j-S_E(n_j;b_j)
          +(\lambda_1(a)-\varepsilon)(t_j-P_j)}
 \quad\text{for all sufficiently large }j.
\]
Take logarithms, divide by $t_j$, use
\eqref{eq:bohr-derivative-means}, and then let
$\varepsilon\downarrow0$.
The resulting lower rate is
$\lambda_1(a)+v((E-\lambda_1(a))\mu_a'(E)-\mu_a(E))$.
Set $v_{a,0}=(\lim_{E\downarrow\lambda_1(a)}\mu_a'(E))^{-1}$,
with $1/\infty=0$; this limit exists by concavity.
For $v>v_{a,0}$, let $E$ decrease to the
unique energy satisfying $v\mu_a'(E)=1$.
For $0<v\leq v_{a,0}$, let $E$ decrease to
$\lambda_1(a)$. These limits give $-\mathcal J_a(v)$ by the
two branches in \eqref{eq:full-rate-piecewise-J}.
For $v=0$ and $n_j\to\infty$, fix $E$ and use
$P_j=O(n_j)=o(t_j)$ in the same bound.
If $n_j$ is bounded, pass to a constant subsequence and use
one unit of heat propagation followed by
\eqref{eq:bohr-diagonal-waiting}.
Reflection and Lemma~\ref{lem:bohr-spectral-means} cover
negative displacements. A sequence contradicting uniformity
has a subsequence on which $|n-m|/t$ converges in $[0,A]$;
the limits just established and continuity of $\mathcal J_a$
give a contradiction. This proves
\eqref{eq:bohr-linear-kernel-rate}.

Fix $s>0$ and $\varepsilon>0$. The kernel rate gives an integer
$N\geq2$ such that, for $T=N/s$,
$\mathcal H_b(T;N,0)\geq e^{-T(\mathcal J_a(s)+\varepsilon/2)}$
for all $b\in\mathscr H_a$.
With $\kappa=\varepsilon/2$, choose
\begin{equation}\label{eq:bohr-block-amplitude}
 \rho_0=e^{-\|a\|_\infty T}
           \min\{1/2,\kappa/\|a\|_\infty\}.
\end{equation}
For $0<d\leq\rho_0$, set
$w(\tau,j)=d e^{-\kappa\tau}\mathcal H_b(\tau;j,0)$ for
$0\leq\tau\leq T$ and $j\in\Z$.
Then $w\leq\min\{1/2,\kappa/\|a\|_\infty\}$, and
\[
 \partial_\tau w-\Delta w-b(j)w(1-w)
 =-\kappa w+b(j)w^2\leq0
 \quad\text{for }0\leq\tau\leq T,\ j\in\Z.
\]
Thus $w$ is a subsolution on this time interval.
Set $A_s=e^{-T(\mathcal J_a(s)+\varepsilon)}$.
Induction with $d_{k+1}=\min\{\rho_0,A_sd_k\}$ yields
\begin{equation}\label{eq:bohr-capped-block}
 u_b(t_0+kT,m+kN)\geq\min\{\rho_0,A_s^kd\}
 \quad\text{for integers }k\geq0,
\end{equation}
whenever $t_0\geq0$, $m\in\Z$, $u_b(t_0,m)\geq d$, and
$0<d\leq\rho_0$.
The formula for the iterates holds when $A_s\geq1$ by
induction, and when $A_s<1$ because $A_s^kd\leq\rho_0$.
All constants are uniform over the hull and under lattice
translation.

For $0<c<c_*(a)$, choose $c<s<c_*(a)$ and then
$\varepsilon>0$ with $\mathcal J_a(s)+\varepsilon<0$.
Choose $m\in\Z$ with $u_0(m)>0$ and set
$d=\min\{\rho_0,u_0(m)\}>0$. Since $A_s>1$,
\eqref{eq:bohr-capped-block} gives $u_b(kT,m+kN)\geq d$
for every integer $k\geq0$ and $b\in\mathscr H_a$.
Heat comparison over one unit of time gives a lower bound
$d\min_{r\in\{0,\ldots,N-1\}}p_\Delta(1,r)>0$ at each site $m+kN+r$
with $r\in\{0,\ldots,N-1\}$. Every coefficient in the hull satisfies
\eqref{eq:positive-a} with the same lower bound $a_-$.
For each $\eta\in(0,1)$, Lemma~\ref{lem:uniform-amplification}
gives a further time, independent of $b,k,r$, after which these
values are at least $\eta$.
For $m\leq n\leq ct$, write $n=m+kN+r$
with $r\in\{0,\ldots,N-1\}$.
Then $kT=kN/s\leq(ct+|m|)/s$. Since $c<s$, the heat comparison
and amplification both finish before $t$ for all sufficiently large $t$. Reflection gives the same
assertion on the other side. The value $c=0$ follows from
any positive choice of $c<c_*(a)$. This proves
\eqref{eq:bohr-interior-invasion}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{thm:bohr-hull-rates}]
The kernel assertion was proved in
Lemma~\ref{lem:bohr-rate-inputs}. For compactly supported
$u_0$, the spectral comparison gives the upper nonlinear rate
$-\mathcal I_a(v)$ on each rightward sequence
$n_j/t_j\to v\geq0$. Its constant is uniform over the hull,
because the positive spectral solution is continuous there
at each of the finitely many initial sites.
For the lower rate at $v>0$, fix $s>v$, use the blocks in
\eqref{eq:bohr-capped-block}, and write
$n_j-m=k_jN+r_j$ with $0\leq r_j<N$, where $u_0(m)>0$.
Heat comparison over one unit of time gives the corresponding lower
bound at $m+k_jN+r_j=n_j$, and $\partial_tu_b\geq-2u_b$
controls its decrease over the remaining time.
Since $k_jT/t_j\to v/s$, this gives
\[
 \liminf_{j\to\infty}\frac{\log u_{b_j}(t_j,n_j)}{t_j}
 \geq-\frac vs\max\{\mathcal J_a(s)+\varepsilon,0\}
       -2\left(1-\frac vs\right)
 \quad\text{for }s>v>0,\ \varepsilon>0.
\]
First let $\varepsilon\downarrow0$ and then $s\downarrow v$.
Continuity of $\mathcal I_a$ gives the asserted rate.
At $v=0$, use \eqref{eq:bohr-interior-invasion}.
For each $A>0$, reflection, compactness of $[-A,A]$, and
continuity of $\mathcal I_a$ give the uniform limit
\eqref{eq:bohr-compact-nonlinear-rate}.

We next assume the right-tail limit with
$0<\beta\leq\infty$. For $0<p<\beta$, there is $C_1>0$
such that $u_0(m)\leq C_1e^{-pm}$ for every $m\in\Z$.
Fix $E>\Lambda_a(p)$ and choose $q$ with
$p<q<\mu_a(E)$. Uniform averaging in
\eqref{eq:bohr-derivative-means}, the row-sum bound for the
conjugated kernel, and self-adjointness give
\begin{equation}\label{eq:bohr-two-sided-kernel-bound}
 \mathcal H_b(t;n,m)\leq C_2e^{Et-q|n-m|}
 \quad\text{for }t\geq0,\ n,m\in\Z,\ b\in\mathscr H_a.
\end{equation}
Indeed, for $n\geq m$ the spectral sum equals
$S_E(n-m;\mathsf S^mb)$ and is bounded below by
$q(n-m)-C_3$; symmetry gives the other ordering.
Convolution with the initial majorant therefore yields
\begin{equation}\label{eq:bohr-tail-upper}
 z_b(t,n)\leq C_4e^{Et-pn}
 \quad\text{for }t\geq0,\ n\in\Z,\ b\in\mathscr H_a,
\end{equation}
because $\sum_{\ell\in\Z}e^{-q|\ell|+p\ell}<\infty$.

For $v\geq0$ and $0<\beta\leq\infty$, strict concavity of $\mu_a$
gives the scalar identities
\begin{equation}\label{eq:bohr-tail-duality}
 \mathcal J_{a,\beta}(v)
   =\sup_{0<p<\beta}\{pv-\Lambda_a(p)\},
 \qquad
 \mathcal J_{a,\beta}(v)<0\ \Longleftrightarrow\ v<c_\beta(a).
\end{equation}
Write $\mu_{a,0}=\mu_a(\lambda_1(a)+)$.
Then $\Lambda_a(p)=\lambda_1(a)$ for $0<p\leq\mu_{a,0}$,
and $\Lambda_a(p)=\mu_a^{-1}(p)$ for $p>\mu_{a,0}$.
The derivative of $\mathcal J_a$ starts at $\mu_{a,0}$ and
increases thereafter. For finite $\beta$, the minimum in
\eqref{eq:bohr-tail-rate-definitions} is attained at zero
when $\beta\leq\mu_{a,0}$, at $v$ when
$v>0$ and $\mathcal J_a'(v)\leq\beta$, and at the unique point where
$\mathcal J_a' =\beta$ otherwise.
In these three cases its value is respectively
$\beta v-\lambda_1(a)$, $\mathcal J_a(v)$, and
$\beta v-\Lambda_a(\beta)$. These expressions prove the
first identity in \eqref{eq:bohr-tail-duality} and show that
there is exactly one zero, namely $c_\beta(a)$.
The case $\beta=\infty$ follows directly from the unrestricted
Legendre formula. In particular, the functions in
\eqref{eq:bohr-tail-rate-definitions} are continuous.
Letting $E\downarrow\Lambda_a(p)$ in
\eqref{eq:bohr-tail-upper} and then taking the infimum over
$0<p<\beta$ proves the upper linear rate. Comparison and
$u_b\leq1$ give the upper nonlinear rate.

For the linear lower rate with finite $\beta$ and $v>0$,
choose $0<s<v$ and, along $n_j/t_j\to v$, set
$m_j=n_j-\lfloor st_j\rfloor$. Then $m_j\to\infty$ and
$m_j/t_j\to v-s$. Keeping the single initial term at $m_j$
in the semigroup sum and using
\eqref{eq:bohr-linear-kernel-rate} gives
\[
 \liminf_{j\to\infty}\frac{\log z_{b_j}(t_j,n_j)}{t_j}
 \geq-\beta(v-s)-\mathcal J_a(s)
 \quad\text{for }0<s<v.
\]
Continuity allows $s$ to approach either endpoint and proves
the lower rate $-\mathcal J_{a,\beta}(v)$.
For $v=0$, one fixed initial site with positive value and
\eqref{eq:bohr-linear-kernel-rate} give the lower rate
$\lambda_1(a)=-\mathcal J_{a,\beta}(0)$.
The same fixed-site argument proves the linear lower rate
for $\beta=\infty$ at every $v\geq0$.

For the nonlinear lower rate with finite $\beta$ and $v>0$,
fix $0<s<v$ and $\varepsilon>0$. Choose $N,T,\rho_0,A_s$
as in \eqref{eq:bohr-capped-block}, and put
$k_j=\lfloor t_j/T\rfloor$, $m_j=n_j-k_jN$ and
$d_j=\min\{\rho_0,u_0(m_j)\}$. Then
$m_j/t_j\to v-s>0$ and
$\log d_j/t_j\to-\beta(v-s)$.
By \eqref{eq:bohr-capped-block}, the inequality
$\partial_tu_b\geq-2u_b$, and $0\leq t_j-k_jT<T$, we obtain
\[
 u_{b_j}(t_j,n_j)
 \geq e^{-2T}\min\{\rho_0,A_s^{k_j}d_j\}
 \quad\text{for all sufficiently large }j.
\]
Taking logarithms, passing to the lower limit, and then
letting $\varepsilon\downarrow0$ gives
$-\max\{0,\beta(v-s)+\mathcal J_a(s)\}$.
Optimize over $0<s<v$ and use continuity to include its
endpoints. This proves the lower rate
$-\mathcal I_{a,\beta}(v)$.
For $v=0$, use \eqref{eq:bohr-interior-invasion}.
For $\beta=\infty$, comparison with one fixed positive
initial site and \eqref{eq:bohr-compact-nonlinear-rate}
give the required lower rate. Compactness of the velocity
interval proves the uniform limits in
\eqref{eq:bohr-tail-logarithmic-rates}.

We finish with the fixed-level conclusions. The upper bound
in \eqref{eq:bohr-tail-invasion-exterior} follows by choosing
$p<\beta$ and $E>\Lambda_a(p)$ with $E/p<c$ in
\eqref{eq:bohr-tail-upper}.
When $c<c_*(a)$, the lower bound is already
\eqref{eq:bohr-interior-invasion}.
When $\beta$ is finite and $c_*(a)\leq c<c_\beta(a)$,
the strict inequality in
\eqref{eq:bohr-tail-duality} at $v=c$ allows a choice
$s\in(0,c_*(a))$ and $p>\beta$ sufficiently close to
$\beta$ such that
$p(c-s)+\mathcal J_a(s)+\varepsilon<0$.
Indeed, a negative value in the minimum defining
$\mathcal J_{a,\beta}(c)$ requires $\mathcal J_a(s)<0$,
because $\beta(c-s)\geq0$. Hence its minimising point lies
below $c_*(a)$. Continuity allows a positive $s$ to be chosen
when that point is zero, and then allows $p>\beta$ and
$\varepsilon>0$ while preserving the strict inequality.
Choose $w$ with $s<w<c_*(a)$. For sites $wt\leq n\leq ct$,
start the block argument at
$m=n-kN$, where $k=\lfloor(t-T_\eta)/T\rfloor$ and
$T_\eta$ is the amplification time from $\rho_0$ to
a fixed $\eta\in(0,1)$.
The tail hypothesis gives $u_0(m)\geq C_5e^{-pm}$ for
all such starting sites and all sufficiently large $t$.
Moreover,
\[
 \log(A_s^k C_5e^{-pm})
 \geq t\{-p(c-s)-\mathcal J_a(s)-\varepsilon\}-C_6
 \longrightarrow\infty
 \quad\text{as }t\to\infty,
\]
uniformly over that strip and over the hull.
Equation \eqref{eq:bohr-capped-block} supplies the value
$\rho_0$ at time $kT$, and
Lemma~\ref{lem:uniform-amplification} supplies the level
$\eta$ at time $t$. Combining this strip with
\eqref{eq:bohr-interior-invasion}, and then letting
$\eta\uparrow1$, proves
\eqref{eq:bohr-tail-invasion-exterior}.
For $\beta=\infty$, one has $c_\beta(a)=c_*(a)$,
so the interior estimate already covers every required $c$.

The two limits in \eqref{eq:bohr-tail-invasion-exterior} make the
right level sets nonempty and bounded above for all sufficiently
large $t$. Their rightmost sites are therefore finite, and the same
limits determine their asymptotic speeds uniformly for
$\eta\in I_\delta$.
For arrival times, take $c>c_\beta(a)$ and use
\eqref{eq:bohr-tail-upper} with $E/p<c$ to obtain
$\sup_{0\leq t\leq N/c,\ b\in\mathscr H_a}u_b(t,N)
 \leq C_4e^{-(p-E/c)N}\to0$.
For $0<c<c_\beta(a)$, the invasion estimate at time
$N/c$ gives a value above $1-\delta$ uniformly over the hull.
Hence the first arrival times lie between $N/c_+$ and
$N/c_-$ for every $0<c_-<c_\beta(a)<c_+$ and all large
$N$. Letting $c_-,c_+\to c_\beta(a)$ proves
\eqref{eq:bohr-tail-positions-arrivals}.
\end{proof}

\subsection{Minimal uniquely ergodic coefficient families}

Recall that $\mathscr X$ is a nonempty compact, shift-invariant subset
of $[a_-,a_+]^{\Z}$ for the metric $d_{\mathrm p}$ in
\eqref{eq:pointwise-coefficient-metric}. Convergence in this metric
means convergence at every lattice site. Condition
\eqref{eq:pointwise-family-minimal} says that the shift orbit of
each $b\in\mathscr X$ is dense in $\mathscr X$.

\begin{lemma}\label{lem:pointwise-family-spectral}
Under \eqref{eq:pointwise-family-minimal}, the operators
$\mathcal L_b$ on $\ell^2(\Z)$ have a common spectral maximum
$\lambda_{\mathscr X}\geq a_->0$ for $b\in\mathscr X$.
The normalised positive solutions $\phi_E(\cdot;b)$ exist for
$E>\lambda_{\mathscr X}$ and satisfy \eqref{eq:uniform-tail}
uniformly in $b$. At each fixed site, these solutions and all
their energy derivatives are continuous in $b$ for the metric
$d_{\mathrm p}$, locally uniformly in $E>\lambda_{\mathscr X}$.
For every $\varepsilon>0$, there is $C_1>0$ such that
\begin{equation}\label{eq:pointwise-family-waiting}
 \mathcal H_b(t;m,m)\geq C_1e^{(\lambda_{\mathscr X}-\varepsilon)t}
 \quad\text{for }t\geq0,\ m\in\Z,\ b\in\mathscr X.
\end{equation}
\end{lemma}

\begin{proof}
Fix $b,c\in\mathscr X$. By \eqref{eq:pointwise-family-minimal},
there are integers $k_j$ with $\mathsf S^{k_j}b\to c$
pointwise. For every finitely supported $v\in\ell^2(\Z)$,
\[
 \langle v,\mathcal L_c v\rangle
 =\lim_{j\to\infty}\langle v,\mathcal L_{\mathsf S^{k_j}b}v\rangle
 \leq\lambda_1(b)\|v\|_2^2
 \quad\text{for finitely supported }v\in\ell^2(\Z).
\]
The operator norms are bounded by $4+a_+$. Density of the finitely
supported sequences and the Rayleigh formula therefore give
$\lambda_1(c)\leq\lambda_1(b)$. Interchanging $b,c$ proves equality.
Testing on indicators of $[-N,N]$ and letting $N\to\infty$ gives
$\lambda_{\mathscr X}\geq a_-$.

The half-line construction in Lemma~\ref{lem:bounded-coefficient-kernel}
uses only the coefficient bound and the spectral gap. It therefore
gives the positive solutions, uniqueness, and \eqref{eq:uniform-tail}
with constants uniform over $\mathscr X$. We verify continuity for
the present topology. Let $B_b^+$ be the Dirichlet restriction to
$\{1,2,\ldots\}$, let $B_{b,N}$ be its restriction to $\{1,\ldots,N\}$,
and put
\[
 r_E(b)=\langle\delta_1,(E-B_b^+)^{-1}\delta_1\rangle,
 \qquad
 r_{E,N}(b)=\langle\delta_1,(E-B_{b,N})^{-1}\delta_1\rangle
 \quad\text{for }E>\lambda_{\mathscr X},\ N\geq1.
\]
On every compact energy interval, the resolvent identity across the
bond between $N$ and $N+1$ and Lemma~\ref{lem:green} give
\begin{equation}\label{eq:pointwise-resolvent-approximation}
 |r_E(b)-r_{E,N}(b)|\leq C_2e^{-C_3N}
 \quad\text{for }N\geq1,\ b\in\mathscr X.
\end{equation}
Indeed, the difference of the two diagonal entries is the product
of the half-line Green entry from $1$ to $N+1$ and the finite-interval
Green entry from $N$ to $1$. Each entry has a uniform exponential
bound. The same calculation holds in a fixed complex neighbourhood
of the energy interval: the real part stays above the common spectral
maximum, and the bounded-weight resolvent estimate retains a common
gap. Cauchy's integral formula thus proves
\eqref{eq:pointwise-resolvent-approximation} for every fixed number
of energy derivatives, with new constants.

For fixed $N$, the finite matrix resolvent is continuous in the
finitely many values $b(1),\ldots,b(N)$. The uniform approximation
therefore proves continuity of $r_E$ and its energy derivatives.
The diagonal resolvent is bounded below by a positive constant on
each compact energy interval. Consequently $\sigma_E(b)=-\log r_E(b)$
and its derivatives are continuous, with uniform bounds. The identity
\[
 S_E(n+1;b)-S_E(n;b)=\sigma_E(\mathsf S^n b)
 \quad\text{for }n\in\Z,\ b\in\mathscr X
\]
now proves the asserted continuity at every fixed site.

Let $\lambda_R(b)$ be the largest Dirichlet eigenvalue on $[-R,R]$.
It is continuous in $b$ and increases to $\lambda_{\mathscr X}$ as
$R\to\infty$, by density of finite supports. Compactness gives a
single $R$ for which $\lambda_R(b)>\lambda_{\mathscr X}-\varepsilon$
for all $b$: the open sets defined by these strict inequalities
increase to a cover of $\mathscr X$. The normalised positive
eigenvector has a continuous positive value at zero, whose minimum
over $\mathscr X$ is positive. Its term in the diagonal spectral
expansion, followed by comparison of the killed and full semigroups,
proves \eqref{eq:pointwise-family-waiting} at zero. Shift invariance
gives the assertion at every $m$ with the same constant.
\end{proof}

\begin{lemma}\label{lem:pointwise-family-means}
Assume \eqref{eq:pointwise-family-minimal} and the uniqueness
condition in \eqref{eq:pointwise-family-invariant}. The function
$\mu_{\mathscr X}$ is positive and real analytic on
$(\lambda_{\mathscr X},\infty)$, with
$\mu_{\mathscr X}'>0$ and $\mu_{\mathscr X}''<0$.
For every compact interval $\mathcal K\subset
(\lambda_{\mathscr X},\infty)$ and every integer $q\geq0$,
\begin{equation}\label{eq:pointwise-family-uniform-means}
 \lim_{|n|\to\infty}
 \sup_{\substack{b\in\mathscr X\\E\in\mathcal K}}
 \left|\frac{\partial_E^qS_E(n;b)}n-
                         \mu_{\mathscr X}^{(q)}(E)\right|=0.
\end{equation}
For $\mathscr X^{\rm r}=\{b^{\rm r}:b\in\mathscr X\}$, where
$b^{\rm r}(n)=b(-n)$ for $n\in\Z$, the corresponding spectral
maximum and exponent equal $\lambda_{\mathscr X}$ and
$\mu_{\mathscr X}$, respectively.
\end{lemma}

\begin{proof}
For $b\in\mathscr X$, let $\nu_{N,b}$ be the empirical probability
that assigns mass $1/N$ to each of $b,\mathsf S b,\ldots,\mathsf S^{N-1}b$,
counting repetitions. Every weak limit of $\nu_{N_j,b_j}$ with
$N_j\to\infty$ is invariant: for $F\in C(\mathscr X)$, telescoping
gives
\[
 \left|\int_{\mathscr X}(F\circ\mathsf S-F)\,\mathrm d\nu_{N,b}\right|
 \leq\frac{2\|F\|_\infty}N
 \quad\text{for }N\geq1,\ b\in\mathscr X.
\]
Weak compactness of probabilities on the compact metric space and
uniqueness in \eqref{eq:pointwise-family-invariant} imply that these
averages converge to $\nu_{\mathscr X}$ uniformly in $b$ when tested
against any continuous $F$. Otherwise a sequence violating uniformity
would have a weak limit equal to $\nu_{\mathscr X}$ and retain a
nonzero discrepancy. A finite uniform-norm net gives the same
uniformity over compact subsets of $C(\mathscr X)$.

By Lemma~\ref{lem:pointwise-family-spectral},
$\{\partial_E^q\sigma_E:E\in\mathcal K\}$ is compact in
$C(\mathscr X)$. Apply the preceding averaging argument to this
family and use the increment identity for $S_E$. Differentiation of
\eqref{eq:pointwise-family-exponent} is justified by its common
holomorphic neighbourhood and uniform derivative bounds. This proves
\eqref{eq:pointwise-family-uniform-means} for positive $n$.
The identity $S_E(-N;b)=-S_E(N;\mathsf S^{-N}b)$ gives negative $n$.
The uniform exponential decay of $\phi_E$ yields positivity of
$\mu_{\mathscr X}$, and the pointwise resolvent identities
\eqref{eq:sigma-derivatives}, integrated against $\nu_{\mathscr X}$,
give the strict derivative signs.

Reflection conjugates the shift to its inverse. It therefore preserves
minimality and unique ergodicity, and it preserves the spectral
maximum by unitary reflection on $\ell^2(\Z)$.
The Green-function identity \eqref{eq:two-mode-green} gives
\[
 \phi_E(n;b)\phi_E(-n;b^{\rm r})
 =\frac{\langle\delta_n,(E-\mathcal L_b)^{-1}\delta_n\rangle}
        {\langle\delta_0,(E-\mathcal L_b)^{-1}\delta_0\rangle}
 \quad\text{for }n\in\Z,\ b\in\mathscr X.
\]
The quotient is bounded above and below uniformly in $n,b$ on each
compact energy interval. Taking logarithms, dividing by $n$, and
using \eqref{eq:pointwise-family-uniform-means} proves equality of
the two exponents.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise-family-rates}]
We give the estimates that supply uniformity over $\mathscr X$.
Lemma~\ref{lem:bounded-coefficient-kernel} applies to every
$b\in\mathscr X$ with one coefficient bound and one spectral gap.
Together with \eqref{eq:pointwise-family-waiting} and
\eqref{eq:pointwise-family-uniform-means}, it provides the three
inputs to the kernel argument in Lemma~\ref{lem:bohr-rate-inputs}.
More explicitly, the upper estimate is
\[
 \mathcal H_b(t;n,m)
 \leq\exp\{Et-S_E(n;b)+S_E(m;b)\}
 \quad\text{for }t\geq0,\ n,m\in\Z,\ b\in\mathscr X.
\]
For positive displacements, the lower estimate first uses the central
kernel expansion at time
$\partial_E(S_E(n;b)-S_E(m;b))$ and then uses
\eqref{eq:pointwise-family-waiting} for the remaining time.
After taking logarithms and dividing by $t$,
\eqref{eq:pointwise-family-uniform-means} gives the same scalar
optimisation over $E>\lambda_{\mathscr X}$ as in that lemma. Bounded displacements use one fixed heat-propagation
time followed by \eqref{eq:pointwise-family-waiting}; reflection
handles negative displacements. The contradiction argument on a
compact velocity interval then proves
\eqref{eq:pointwise-family-kernel-rate}.

For the nonlinear lower bounds, fix $s>0$ and $\varepsilon>0$.
By \eqref{eq:pointwise-family-kernel-rate}, choose an integer
$N\geq2$ and $T=N/s$ such that
$\mathcal H_b(T;N,0)\geq
 e^{-T(\mathcal J_{\mathscr X}(s)+\varepsilon/2)}$
for every $b\in\mathscr X$. The choice
$\rho_0=e^{-a_+T}\min\{1/2,\varepsilon/(2a_+)\}$ makes
$d e^{-\varepsilon t/2}\mathcal H_b(t;n,0)$ a nonlinear
subsolution for $0\leq t\leq T$ and $0<d\leq\rho_0$.
Comparison and restarting therefore give
\begin{equation}\label{eq:pointwise-family-blocks}
 u_b(t_0+kT,m+kN)
 \geq\min\{\rho_0,d e^{-kT(\mathcal J_{\mathscr X}(s)+\varepsilon)}\}
 \quad\text{for }k\in\Z,\ k\geq0,
\end{equation}
whenever $t_0\geq0$, $m\in\Z$, $0<d\leq\rho_0$, and
$u_b(t_0,m)\geq d$.
The positive lower coefficient bound supplies the common amplification
time in Lemma~\ref{lem:uniform-amplification}.
Consequently the proof of \eqref{eq:bohr-interior-invasion}, with
\eqref{eq:pointwise-family-blocks}, proves uniform invasion at every
speed below $c_{\mathscr X,\infty}$.
For compact initial support, comparison with the linear solution
and \eqref{eq:pointwise-family-blocks} give the required upper bound
and the values at successive sites. The estimates for heat propagation
and subsequent waiting in the proof of
Corollary~\ref{thm:bohr-hull-rates} then give
\eqref{eq:pointwise-family-compact-rate}.

For the prescribed right-tail limit, fix $0<p<\beta$ and
$E>\Lambda_{\mathscr X}(p)$. Choose $p<q<\mu_{\mathscr X}(E)$.
Uniform averaging and symmetry give
\[
 \mathcal H_b(t;n,m)\leq C_1e^{Et-q|n-m|},\qquad
 z_b(t,n)\leq C_2e^{Et-pn}
 \quad\text{for }t\geq0,\ n,m\in\Z,\ b\in\mathscr X.
\]
The second inequality follows by convolution with
$u_0(m)\leq C_3e^{-pm}$. The scalar duality proof in
Lemma~\ref{lem:tail-rate-formulas} uses only positivity and strict
concavity of the exponent, the spectral endpoint, and the large-energy
resolvent bounds; Lemmas~\ref{lem:pointwise-family-spectral} and
\ref{lem:pointwise-family-means} supply these inputs. It therefore
identifies the resulting upper rate as
$-\mathcal J_{\mathscr X,\beta}$ for the linear solution and
$-\mathcal I_{\mathscr X,\beta}$ for the nonlinear solution.

For finite $\beta$ and $n_j/t_j\to v>0$, retaining the initial
site $m_j=n_j-\lfloor st_j\rfloor$ gives the linear lower
exponent $-\beta(v-s)-\mathcal J_{\mathscr X}(s)$ for $0<s<v$.
Using \eqref{eq:pointwise-family-blocks} from
$m_j=n_j-\lfloor t_j/T\rfloor N$ and then letting
$\varepsilon\downarrow0$ gives the lower exponent
$-\max\{0,\beta(v-s)+\mathcal J_{\mathscr X}(s)\}$ for the nonlinear
solution. Optimising over $0<s<v$ and using continuity includes
the two endpoints. At $v=0$, use one fixed site at which $u_0$ is
positive, together with the uniform kernel and invasion estimates. For $\beta=\infty$, the same fixed site gives
the lower bounds, while the upper bound allows every finite $p$.
These arguments prove \eqref{eq:pointwise-family-tail-rate}
uniformly on compact velocity intervals.

Finally, the negative sign of $\mathcal J_{\mathscr X,\beta}(c)$
for $c<c_{\mathscr X,\beta}$ gives a positive gain in
\eqref{eq:pointwise-family-blocks}. Apply \eqref{eq:pointwise-family-blocks} at the starting sites chosen
in the proof of Corollary~\ref{thm:bohr-hull-rates}, and then apply
Lemma~\ref{lem:uniform-amplification}. These estimates prove
the first assertion of \eqref{eq:pointwise-family-spreading}.
Its second assertion follows from the global exponential upper bound.
For $c>c_{\mathscr X,\beta}$, choose $p,E$ above with $E/p<c$.
That same bound gives
\[
 \sup_{\substack{b\in\mathscr X\\0\leq t\leq N/c}}u_b(t,N)
 \leq C_2e^{-(p-E/c)N}\to0
 \quad\text{as }N\to\infty.
\]
This controls the complete earlier time interval for the arrival
estimate. Uniform invasion supplies the complementary arrival bound.
The two bounds, together with boundedness above and nonemptiness
of the level sets at large times, prove \eqref{eq:pointwise-family-arrivals}.
\end{proof}

\subsection{Coefficients taking two values}

Fix $0<a_-<a_+$ and an irrational $\alpha\in(0,1)$. Write
$\{x\}=x-\lfloor x\rfloor$ for $x\in\R$, and define
\begin{equation}\label{eq:two-value-coefficients}
 \widehat b(n)=a_-+(a_+-a_-)\mathbf1_{[0,\alpha)}(\{n\alpha\})
 \quad\text{for }n\in\Z.
\end{equation}
Let $\mathscr X_\alpha$ be the closure of
$\{\mathsf S^k\widehat b:k\in\Z\}$ for the metric
$d_{\mathrm p}$ in \eqref{eq:pointwise-coefficient-metric}.
After an affine change of its values, \eqref{eq:two-value-coefficients}
is a Sturmian sequence; see \cite[Section~3.3]{Berthe}.

\begin{proposition}\label{prop:two-value-family}
The shift on $\mathscr X_\alpha$ is minimal and uniquely ergodic.
Every conclusion of Theorem~\ref{thm:pointwise-family-rates}
therefore applies to this coefficient family.
The orbit of $\widehat b$ has infinitely many distinct members, and
\begin{equation}\label{eq:two-value-uniform-separation}
 \|b-c\|_\infty=a_+-a_-
 \quad\text{for distinct }b,c\in\mathscr X_\alpha.
\end{equation}
\end{proposition}

\begin{proof}
Compactness follows because $\mathscr X_\alpha$ is a closed
subset of the compact product $\{a_-,a_+\}^{\Z}$; the shift and
its inverse are continuous in this topology.
For $\theta\in\T$, write
$b_\theta(n)=a_-+(a_+-a_-)\mathbf1_{[0,\alpha)}(\{\theta+n\alpha\})$
for $n\in\Z$. A condition specifying finitely many consecutive
coordinates of $b_\theta$ is constant on each interval of the
partition whose endpoints are the corresponding translates of
$0$ and $\alpha$. All intervals are taken with their left endpoint
included and their right endpoint excluded. Thus each nonempty
set of phases producing a specified coordinate pattern is a finite
union of such intervals and has positive measure.

For a continuous function on $\T$, the averages along the irrational
rotation converge uniformly to its integral. Indeed, finite geometric
sums prove this assertion for each Fourier mode, and uniform
approximation by trigonometric polynomials proves it for continuous
functions. Approximating the indicator of a finite union of intervals
from above and below by continuous functions with arbitrarily close
integrals gives the same uniform convergence for that indicator.

Fix a pattern $w$ of length $d\geq1$ that occurs in $\widehat b$,
and let $F_w(b)$ be one when $b(0),\ldots,b(d-1)$ form $w$,
and zero otherwise. This is a continuous function on
$\mathscr X_\alpha$. Let $I_w\subset\T$ be the finite union of
intervals producing this pattern in $b_\theta$. The preceding
averaging argument gives
\begin{equation}\label{eq:two-value-pattern-frequency}
 \lim_{N\to\infty}\sup_{k\in\Z}
 \left|\frac1N\sum_{j=0}^{N-1}
 F_w(\mathsf S^{j+k}\widehat b)-|I_w|\right|=0.
\end{equation}
For each fixed $N$, the sum depends on only finitely many
coordinates. Taking limits of translates in
\eqref{eq:two-value-pattern-frequency} therefore gives the same
bound for every $b\in\mathscr X_\alpha$, uniformly in $b$.

Since $|I_w|>0$, there is $N_w$ such that this pattern occurs
among every $N_w$ successive starting positions of each
$b\in\mathscr X_\alpha$. Every finite coordinate pattern appearing
in a member of $\mathscr X_\alpha$ already appears in
$\widehat b$, because convergence of a finite set of coordinates
in the two-value alphabet eventually means equality.
It follows that the orbit of each $b$ meets every nonempty
finite-coordinate neighbourhood in $\mathscr X_\alpha$.
This proves minimality.

A weak limit of empirical probabilities gives an invariant
probability measure, by the telescoping calculation in the proof
of Lemma~\ref{lem:pointwise-family-means}. For any invariant
probability $\nu$, integration of the uniform limit in
\eqref{eq:two-value-pattern-frequency} gives
$\int F_w\,\mathrm d\nu=|I_w|$. These equalities determine $\nu$
on every finite-coordinate set, and those sets generate the Borel
sigma algebra. Hence the invariant probability is unique.

The frequency of $a_+$ in $\widehat b$ is $\alpha$.
A period $p\in\N$ would make this frequency equal to an integer
divided by $p$. Irrationality of $\alpha$ therefore makes all
the translates $\mathsf S^k\widehat b$ distinct.
Finally, two distinct members of $\mathscr X_\alpha$ differ
at some coordinate, and their only possible values are $a_-$
and $a_+$. This proves \eqref{eq:two-value-uniform-separation}.
\end{proof}

\subsection{General Fisher--KPP reactions}

We now consider
$u_t(t,n)=\Delta u(t,n)+f(\theta+n\alpha,u(t,n))$ from
\eqref{eq:weak-kpp-equation}, under
\eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
The comparison estimates below allow us to apply the preceding
arguments to this reaction term.

\begin{lemma}\label{lem:weak-kpp-comparison}
Assume \eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
For every $u_0:\Z\to[0,1]$, problem \eqref{eq:weak-kpp-equation}
has a unique global solution with values in $[0,1]$, and the comparison
principle holds. If $u_0$ is nonzero, then
\begin{equation}\label{eq:weak-kpp-invasion}
 u(t,n)>0\quad\text{for }t>0,\ n\in\Z,
 \qquad
 \lim_{t\to\infty}u(t,n)=1\quad\text{for }n\in\Z.
\end{equation}
For every $\eta,\vartheta\in(0,1)$, there is $T_1>0$, independent
of the phase, initial sequence, initial time, and initial site, such that
\begin{equation}\label{eq:weak-kpp-amplification}
 u(s,m)\geq\eta
 \quad\Longrightarrow\quad
 u(s+t,m)\geq\vartheta
 \quad\text{for }s\geq0,\ m\in\Z,\ t\geq T_1.
\end{equation}
\end{lemma}

\begin{proof}
Extend $f(\vartheta,s)$ to real $s$ by composing its second variable
with $s\mapsto\min\{1,\max\{0,s\}\}$. The extension is uniformly
Lipschitz in $s$ by \eqref{eq:weak-kpp-lipschitz}. The contraction
argument and negative-part estimate in Lemma~\ref{lem:comparison}
therefore apply in $\ell^\infty(\Z)$. Since the constant sequences
zero and one solve the equation, comparison leaves the solution in
$[0,1]$ and yields global existence. The sign in
\eqref{eq:weak-kpp-sign} permits comparison with the heat equation,
so the path estimate in Lemma~\ref{lem:comparison} gives strict
positivity.

Fix $q\in(0,1)$. Define $f(\vartheta,s)/s$ at $s=0$ to be
$V(\vartheta)$. By \eqref{eq:weak-kpp-linearization}, this extension
is continuous on $\T\times[0,q]$. It is strictly positive there by
\eqref{eq:weak-kpp-sign} and $\min V>0$. Compactness gives a number
$b_q>0$ such that
\begin{equation}\label{eq:weak-kpp-logistic-comparison}
 f(\vartheta,s)\geq b_qs(1-s/q)
 \quad\text{for }\vartheta\in\T,\ 0\leq s\leq q.
\end{equation}
Choose $m\in\Z$ with $u_0(m)>0$ and $\beta\in(0,q)$ with
$\beta<u_0(m)$. Let $v$ solve
$v_t=\Delta v+b_qv(1-v/q)$ with datum $\beta\delta_m$.
The function $v/q$ solves a logistic equation with coefficient
$b_q$, so Lemma~\ref{lem:local-invasion} gives $v(t,n)\to q$ at
each fixed site. By \eqref{eq:weak-kpp-logistic-comparison} and
comparison, $u(t,n)\geq v(t,n)$. Hence
$\liminf_{t\to\infty}u(t,n)\geq q$. Letting $q\uparrow1$ proves
the second assertion in \eqref{eq:weak-kpp-invasion}.

For \eqref{eq:weak-kpp-amplification}, choose
$q\in(\vartheta,1)$ and use the same logistic solution with datum
$\min\{\eta,q/2\}\delta_0$. Since its value at zero tends to $q$,
there is $T_1$ after which that value is at least $\vartheta$.
The comparison \eqref{eq:weak-kpp-logistic-comparison} applies
after every time translation and every lattice translation.
Its coefficient $b_q$ is independent of the phase. This proves
\eqref{eq:weak-kpp-amplification} with the stated uniformity.
\end{proof}

\begin{lemma}\label{lem:weak-kpp-linear-subsolutions}
Assume \eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
For every $\kappa>0$, there is $\rho_\kappa\in(0,1)$ such that
\begin{equation}\label{eq:weak-kpp-small-lower}
 f(\vartheta,s)\geq(V(\vartheta)-\kappa)s
 \quad\text{for }\vartheta\in\T,\ 0\leq s\leq\rho_\kappa.
\end{equation}
For every $T>0$ and
$0<b\leq\rho_\kappa e^{-(\max V)T}$, the function
\begin{equation}\label{eq:weak-kpp-small-linear}
 z(t,n)=b e^{-\kappa t}\mathcal H_\theta(t;n,0)
 \quad\text{for }0\leq t\leq T,\ n\in\Z
\end{equation}
is a subsolution of \eqref{eq:weak-kpp-equation}.
\end{lemma}

\begin{proof}
The uniform limit in \eqref{eq:weak-kpp-linearization} gives
\eqref{eq:weak-kpp-small-lower}. By linear comparison,
$\mathcal H_\theta(t;n,0)\leq e^{(\max V)t}$, so the stated choice
of $b$ implies $0\leq z(t,n)\leq\rho_\kappa$ throughout the time
interval. Since $z_t=\Delta z+(V(\theta+n\alpha)-\kappa)z$,
equation \eqref{eq:weak-kpp-small-lower} yields
\[
 z_t-\Delta z-f(\theta+n\alpha,z)\leq0
 \quad\text{for }0\leq t\leq T,\ n\in\Z.
\]
This is the required differential inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weak-kpp-conclusions}\textup{(v)--(vii)}]
The linearization of \eqref{eq:weak-kpp-equation} at zero is
$\mathcal L_\theta$, by \eqref{eq:weak-kpp-linearization}.
Consequently the positive spectral solutions, their mean exponents,
and all kernel estimates are unchanged. The upper inequality in
\eqref{eq:weak-kpp-sign} also gives comparison with
$z_t=\mathcal L_\theta z$ for the same initial sequence.
The proof of Proposition~\ref{prop:weighted-data-upper} therefore
applies, giving its upper bound with the factor $(1+t)^{-1/2}$ and
its arrival-time consequence.

If $u_0\leq B_{E_*}(u_0;\theta)\phi_{E_*}$, the truncated spectral
function
$\min\{1,B_{E_*}(u_0;\theta)e^{E_*t}\phi_{E_*}\}$ is a
supersolution. At sites where it is below one, this follows from
$f(\vartheta,s)\leq V(\vartheta)s$; at sites where it equals one,
it follows from $f(\vartheta,1)=0$ and the sign of its discrete
Laplacian. The comparison argument in
Lemma~\ref{lem:spectral-super} applies at the transition times.
This gives the upper first-order bound and every upper estimate
used in the delay constructions.

For the lower first-order bound, fix $w<c_*$. In the proof of
Proposition~\ref{prop:interior-spread}, choose the energy
$E<E_*$ with $w<1/\mu_V'(E)<c_*$, then the fixed integer $N$ for
which the linear kernel has a positive exponential increase.
Set $T_1=\sup_{\theta\in\T}P_E(N;\theta)$, which is finite by
Lemma~\ref{lem:clock}. Lemma~\ref{lem:weak-kpp-linear-subsolutions}
permits the initial
amplitude to be chosen so that the same linear comparison function
is a subsolution throughout that interval. The induction at the
successive sites is unchanged, because its linear multiplier and
the additive identity for $P_E$ are the same. Heat comparison
remains valid by the positivity in \eqref{eq:weak-kpp-sign}.
Finally, Lemma~\ref{lem:weak-kpp-comparison} gives the uniform
amplification used to fill the intervals between consecutive sites.
This proves \eqref{eq:weighted-invasion}, and the spectral upper
bound gives \eqref{eq:weighted-first-order}. The same spectral supersolution
bounds every time before $n/c$ when $c>c_*$, and the interior
estimate reaches each fixed level by time $n/w$ when $0<w<c_*$.
The proof of \eqref{eq:weighted-arrival-first-order} therefore
applies as well. When the spectral
moment is finite, taking logarithms of the linear comparison at
$X_\eta(t)$ proves \eqref{eq:weighted-critical-half-log}.

For finitely supported initial data, reflection replaces
$f(\vartheta,s)$ by $f(-\vartheta,s)$. Conditions
\eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}
hold with the same constants and with $V$ replaced by
$V^{\rm r}$. Lemma~\ref{lem:reflection-exponent} identifies the
two spectral exponents. The resulting phase-uniform invasion
on both sides, together with the same exterior exponential
estimate, proves all conclusions of
Theorem~\ref{thm:compact-support}. The counting, moment, and
integral limits follow from its proved interval inclusions
and exponential tails.

The proof of Lemma~\ref{lem:decaying-populations} uses a smaller
amplitude at each successive site. Let $T_2$ be the fixed upper
bound for one block time in that proof. By
Lemma~\ref{lem:weak-kpp-linear-subsolutions}, choosing the first
amplitude below $\rho_\kappa e^{-(\max V)T_2}$ makes every
subsequent linear comparison function admissible. The lower
inequality $u_t\geq-2u$ follows from the nonnegative reaction.
Thus \eqref{eq:decaying-population-lower} holds, and the proof
of Theorem~\ref{thm:nonlinear-exponential-rate} gives the same
function $\mathcal I$. The spectral upper bounds before a
first arrival and the uniform logarithmic limits then prove
Corollary~\ref{cor:exponentially-small-levels}.

For the constructed coefficients, the equalities for
$S_{E_*}$ and the lower bounds for its sums depend only on
$V$. The spectral supersolution already proved therefore gives
the full-time or selected-time upper estimate specified by the
construction. The first-order lower estimate was established
above. Applying these two bounds to the definitions of
$X_\eta$, $\tau_\eta$, and the profile error gives the stated
consequences. In the construction for a prescribed function
$\Omega$, the same argument applies with the lower bound for
$\chi_{E_*}(n)/F(n)$ used in the proof of
Theorem~\ref{prop:any-rate}.
For the two-sided constructions, apply the same supersolution
argument to both $\phi_{E_*}^+$ and $\phi_{E_*}^-$. Their geometric
tail sums give \eqref{eq:bilateral-summed-tail} and
\eqref{eq:bilateral-analytic-sum-upper}. The proofs of
Theorem~\ref{thm:bilateral-full-time-delay} and
Corollary~\ref{cor:bilateral-analytic-delay} then use only these
two bounds, local invasion, and the interior spreading estimate
already established for \eqref{eq:weak-kpp-equation}. Thus they give
the stated conclusions with the same coefficient, phases, and,
in the analytic case, the same sequences of lengths and times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:full-rate-general-reactions}]
All spectral and kernel statements depend only on the derivative
$V$ at zero. Set $\kappa=\varepsilon/2$ as in
Lemma~\ref{lem:full-rate-fixed-blocks}, and choose $\rho_\kappa$ as in
\eqref{eq:weak-kpp-small-lower}. In
Lemma~\ref{lem:full-rate-fixed-blocks}, replace
\eqref{eq:full-rate-block-amplitude} by
$\beta_0=\rho_\kappa e^{-(\max V)T}$.
Lemma~\ref{lem:weak-kpp-linear-subsolutions} then gives the same
subsolution on $[0,T]$. The induction in
Lemma~\ref{lem:full-rate-fixed-blocks} therefore proves
\eqref{eq:full-rate-block-values}. Since $f\geq0$ on $[0,1]$,
heat comparison and $u_t\geq-2u$ give
\eqref{eq:full-rate-block-interpolation}.
The amplification statement in Lemma~\ref{lem:weak-kpp-comparison}
proves \eqref{eq:full-rate-interior-invasion} by the same fixed
blocks. Finally, $f(\vartheta,s)\leq V(\vartheta)s$ gives
\eqref{eq:full-nonlinear-spectral-upper}. Every upper and lower estimate in the proofs of
Corollaries~\ref{thm:full-nonlinear-exponential-rate}
and~\ref{cor:full-exponentially-small-levels} is therefore valid
under the stated assumptions.

The proof of Lemma~\ref{lem:compact-tail} uses the linear upper
comparison and therefore gives the same exponential tails here.
Together with \eqref{eq:full-rate-interior-invasion}, these estimates
give the interval inclusions used in Theorem~\ref{thm:compact-support}.
Its proofs of the counting, arrival, moment, and integral limits
then apply with the same bounds.

For the coefficients in Proposition~\ref{prop:large-phase-delay},
the spectral estimates \eqref{eq:large-phase-mode-upper} and
\eqref{eq:large-phase-summed-tail} depend on the reaction through
the upper bound $f(\vartheta,s)\leq V(\vartheta)s$.
Lemma~\ref{lem:weak-kpp-comparison} supplies the uniform amplification,
and the fixed-block argument above supplies interior invasion.
Thus the level, arrival, and population estimates in that proposition
hold on the same phase sets, with the same sequences in the analytic
case and the stated uniformity for each fixed initial sequence
satisfying \eqref{eq:compact-data}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:all-potentials-critical-tails-reactions}]
The upper inequality $f(\vartheta,s)\leq V(\vartheta)s$ gives
the linear comparison in \eqref{eq:all-potentials-tail-convolution}.
Theorem~\ref{cor:full-rate-general-reactions} gives the uniform
interior invasion. These two bounds prove the speed and arrival
limits by the same inequalities in the proof of
Theorem~\ref{thm:all-potentials-critical-tails}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:exact-tail-general-reactions}]
The inequality $f(\vartheta,s)\leq V(\vartheta)s$ preserves
\eqref{eq:exact-tail-upper-convolution}. For the lower estimate,
suppose first that $0<\beta<\mu_{\mathrm c}$, and choose
$p,s,\varepsilon,N,T$ as in the proof of
Corollary~\ref{thm:exact-exponential-tail-speed}. Put
$\kappa=\varepsilon/2$, and choose
$\rho_0\in(0,\rho_\kappa e^{-(\max V)T}]$ as in
Lemma~\ref{lem:weak-kpp-linear-subsolutions}.
Its subsolution gives the one-block increase by
$A=\exp[-T(\mathcal J(s)+\varepsilon)]$.
The induction in Lemma~\ref{lem:increasing-block-amplitudes}
therefore applies with this $\rho_0$.
Lemma~\ref{lem:weak-kpp-comparison} gives the uniform
amplification, and Theorem~\ref{cor:full-rate-general-reactions}
gives invasion for $c<c_*$.
Consequently, \eqref{eq:exact-tail-lower-margin}--\eqref{eq:exact-tail-invasion-strip}
prove the lower limit for $0<\beta<\mu_{\mathrm c}$.
For $\beta\geq\mu_{\mathrm c}$, use
Theorem~\ref{cor:all-potentials-critical-tails-reactions}.
The level and arrival bounds follow from
\eqref{eq:exact-tail-edge-bounds} and
\eqref{eq:exact-tail-early-arrival} with these estimates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:exact-tail-log-rates-reactions}]
The upper bound \eqref{eq:weak-kpp-sign} gives linear comparison
with the same solution $z_\theta$, so
\eqref{eq:tail-rate-global-upper} applies unchanged. For each
$\kappa>0$, condition \eqref{eq:weak-kpp-linearization} gives
$\rho_\kappa>0$ such that
$f(\vartheta,a)\geq(V(\vartheta)-\kappa)a$ for
$\vartheta\in\T$ and $0\leq a\leq\rho_\kappa$.
In the proof of Lemma~\ref{lem:tail-rate-capped-blocks}, take
$\kappa=\varepsilon/2$ and choose
$0<\rho_0\leq e^{-T\max V}\min\{1/2,\rho_\kappa\}$.
Then $a e^{-\kappa t}\mathcal H_\vartheta(t;n,0)$, for
$0<a\leq\rho_0$ and $0\leq t\leq T$, is a subsolution
of \eqref{eq:weak-kpp-equation}. Thus
\eqref{eq:tail-rate-capped-blocks} holds with this choice of
$\rho_0$. The sign condition also gives
$\partial_tu_\theta\geq-2u_\theta$. These two facts prove
\eqref{eq:tail-rate-nonlinear-lower-at-s} as before.
Theorem~\ref{cor:full-rate-general-reactions} supplies the
case $v=0$ and the comparison with a fixed finitely supported
sequence when $\beta=\infty$. This proves
\eqref{eq:exact-tail-nonlinear-rate}. The proof of
Corollary~\ref{cor:exact-tail-small-levels} then applies with
the same upper bound and rate function.
For \eqref{eq:zero-exponential-tail-data}, comparison with the
sequences $u_0^p$ in the proof of
Corollary~\ref{cor:zero-exponential-tail} uses
Theorem~\ref{cor:exact-tail-general-reactions} and proves
the same invasion and arrival conclusions. The bound
\eqref{eq:zero-tail-vanishing-at-fixed-time} follows from
$f(\vartheta,a)\leq(\max V)a$, so its level-set conclusion
also holds.
\end{proof}

\section{Construction of the coefficients}\label{sec:prescribe}\label{sec:arithmetic}
\subsection{The critical spectral solution}

We construct the coefficient from a prescribed positive spectral
solution and choose its constant part so that this solution occurs at
the minimum of $E/\mu_V(E)$. This choice identifies the speed used
in the nonlinear level estimates.

Fix $\lambda>0$ and a real continuous function $h$ on $\T$ such that
\begin{equation}\label{eq:h-assumptions}
 \int_{\T}h(\theta)\dd\theta=0,
 \qquad \norm{h}_\infty\leq1.
\end{equation}
For a small number $\epsilon>0$, set
\begin{equation}\label{eq:prescribed-sigma}
 \sigma(\theta)=\lambda+\epsilon h(\theta),\qquad
 r(\theta)=e^{-\sigma(\theta)},
 \qquad
 B(\theta)=2-r(\theta)-\frac1{r(\theta-\alpha)}.
\end{equation}
We reserve $\epsilon$ for the amplitude used in the construction; it is
chosen below in terms of the prescribed tolerance $\varepsilon_0$.

\begin{lemma}\label{lem:B-negative}
If
\begin{equation}\label{eq:eps-basic}
 0<\epsilon<\min\{\lambda/2,\log(\cosh\lambda)\},
\end{equation}
then $\max_{\T}B<0$. The positive solution associated with $B$ at energy
zero is
\begin{equation}\label{eq:phi-prescribed}
 \phi(n;\theta)=\exp\left(-\lambda n
                  -\epsilon H(n;\theta)\right),
 \qquad
 H(n;\theta)=\sum_{j=0}^{n-1}h(\theta+j\alpha)
 \quad\text{for }n\geq1,
\end{equation}
with the signed-sum convention of \eqref{eq:signed-sum} for $n\leq0$.
In particular, $\mathcal L_B\phi=0$, its ratios are $r$, and
$\mu_B(0)=\lambda$.
\end{lemma}

\begin{proof}
From $\lambda-\epsilon\leq\sigma\leq\lambda+\epsilon$ we obtain
\[
 B(\theta)\leq2-e^{-(\lambda+\epsilon)}-e^{\lambda-\epsilon}
 =2-2e^{-\epsilon}\cosh\lambda<0.
\]
Thus zero lies strictly above the spectral maximum of $\mathcal L_B$ by
Lemma~\ref{lem:spectral-top}. The ratios of \eqref{eq:phi-prescribed} are
$r(\theta+n\alpha)$. At site $n$,
\[
 \frac{(\mathcal L_B\phi)(n;\theta)}{\phi(n;\theta)}
 =r(\theta+n\alpha)+\frac1{r(\theta+(n-1)\alpha)}-2
                  +B(\theta+n\alpha)=0.
\]
Also, $\sigma\geq\lambda-\epsilon>0$, so this solution decays at the
right and grows at the left. Uniqueness in
Lemma~\ref{lem:positive-mode} identifies it with the half-line resolvent
solution at energy zero. Averaging the logarithms of its ratios and using
\eqref{eq:h-assumptions} gives $\mu_B(0)=\lambda$.
\end{proof}

Let
\begin{equation}\label{eq:d-def}
 d(\theta)=\left.\partial_E\sigma_{B,E}(\theta)\right|_{E=0},
 \qquad D=\int_{\T}d(\theta)\dd\theta=\mu_B'(0)>0.
\end{equation}
The subscript $B,E$ specifies the coefficient and the energy in the
resolvent definition. In \eqref{eq:d-def}, the coefficient $B$, the
amplitude $\epsilon$, the function $h$, and the frequency $\alpha$
are fixed while $E$ varies.

\begin{lemma}\label{lem:d-series}
The function $d$ satisfies
\begin{equation}\label{eq:d-recursion}
 d(\theta)=r(\theta)
          +r(\theta)r(\theta+\alpha)d(\theta+\alpha).
\end{equation}
It has the uniformly convergent representation
\begin{equation}\label{eq:d-series}
 d(\theta)=r(\theta)\sum_{k=0}^\infty
              \prod_{j=1}^k r(\theta+j\alpha)^2,
\end{equation}
where an empty product is one. Consequently
\begin{equation}\label{eq:D-bounds}
 \frac1{2\sinh(\lambda+\epsilon)}
 \leq d(\theta),D
 \leq\frac1{2\sinh(\lambda-\epsilon)}.
\end{equation}
\end{lemma}

\begin{proof}
For the fixed coefficient $B$, the Riccati equation is
\[
 \frac1{r_{B,E}(\theta)}
   =E+2-B(\theta+\alpha)-r_{B,E}(\theta+\alpha)
 \quad\text{for }E>\lambda_1(B),\ \theta\in\T.
\]
Since $\partial_Er_{B,E}=-r_{B,E}\partial_E\sigma_{B,E}$,
differentiation at zero gives
\[
 \frac{d(\theta)}{r(\theta)}
       =1+r(\theta+\alpha)d(\theta+\alpha),
\]
which is \eqref{eq:d-recursion}. Put $r_j=r(\theta+j\alpha)$ for $j\geq0$.
Iteration gives, for every integer $K\geq1$,
\[
 d(\theta)=r_0\sum_{k=0}^{K-1}\prod_{j=1}^kr_j^2
       +r_0r_K\left(\prod_{j=1}^{K-1}r_j^2\right)d(\theta+K\alpha).
\]
Since $r_j\leq q=e^{-(\lambda-\epsilon)}<1$, the last term has
absolute value at most $\|d\|_\infty q^{2K}$.
Lemma~\ref{lem:concavity} gives boundedness of $d$ on $\T$.
The remainder therefore converges to zero uniformly, which proves
\eqref{eq:d-series}.

Put $q_-=e^{-(\lambda+\epsilon)}$ and
$q_+=e^{-(\lambda-\epsilon)}$. The series is bounded below by
$q_-\sum_{k\geq0}q_-^{2k}$ and above by
$q_+\sum_{k\geq0}q_+^{2k}$. The identity
$q/(1-q^2)=1/(2\sinh s)$ when $q=e^{-s}$ proves the bounds for $d$.
Integration gives the same bounds for $D$.
\end{proof}

\begin{lemma}\label{lem:calibration}
Define
\begin{equation}\label{eq:V-calibration}
 E_* =\frac{\lambda}{D},\qquad V(\theta)=B(\theta)+E_*.
\end{equation}
For all sufficiently small $\epsilon$, depending only on $\lambda$,
$\min V>0$ and $E_*>\max V$. Furthermore,
\begin{equation}\label{eq:calibration-identities}
 \mu_V(E_*)=\lambda,\qquad
 \mu_V'(E_*)=D,\qquad
 E_*\mu_V'(E_*)=\mu_V(E_*).
\end{equation}
Hence $E_*$ is the unique minimiser in \eqref{eq:speed}, and the strict
endpoint inequality \eqref{eq:endpoint-gap} holds. If
\begin{equation}\label{eq:rho}
 \rho(\lambda)=2\lambda\sinh\lambda-2\cosh\lambda+2,
\end{equation}
then
\begin{equation}\label{eq:V-bound}
 \norm{V-\rho(\lambda)}_\infty
 \leq2(\lambda+1)\epsilon e^\epsilon\cosh\lambda.
\end{equation}
\end{lemma}

\begin{proof}
The bounds on $D$ give
\begin{equation}\label{eq:E-bounds}
 2\lambda\sinh(\lambda-\epsilon)
 \leq E_*\leq2\lambda\sinh(\lambda+\epsilon).
\end{equation}
Thus
$|E_*-2\lambda\sinh\lambda|
 \leq2\lambda\epsilon\cosh(\lambda+\epsilon)$.
The definition of $B$ and the mean value theorem for the exponential give
\[
 \norm{B-(2-2\cosh\lambda)}_\infty
 \leq2\epsilon e^\epsilon\cosh\lambda.
\]
Adding these bounds and using
$\cosh(\lambda+\epsilon)\leq e^\epsilon\cosh\lambda$ proves
\eqref{eq:V-bound}.
The function $\rho$ is positive for $\lambda>0$, since $\rho(0)=0$ and
$\rho'(\lambda)=2\lambda\cosh\lambda>0$. Therefore $V$ is strictly
positive when $\epsilon$ is small enough. Since $B<0$,
$E_* -\max V=-\max B>0$.

By the constant-shift identities \eqref{eq:shift-spectral},
$\mu_V(E_*)=\mu_B(0)=\lambda$ and
$\mu_V'(E_*)=\mu_B'(0)=D$. Equation \eqref{eq:V-calibration} proves the
last identity in \eqref{eq:calibration-identities}. Lemma~\ref{lem:minimizer} now proves the minimum property on the
whole interval $(\lambda_1(V),\infty)$ and the strict endpoint
inequality \eqref{eq:endpoint-gap}.
\end{proof}

\begin{lemma}\label{lem:analytic-calibration}
If $h\in\mathcal A_r$ and $\norm{h}_r\leq1$, then $B,V\in\mathcal A_r$.
For the coefficient in \eqref{eq:V-calibration},
\begin{equation}\label{eq:analytic-V-bound}
 \norm{V-\rho(\lambda)}_r
 \leq2\lambda\epsilon\cosh(\lambda+\epsilon)
                  +2\epsilon e^\epsilon\cosh\lambda.
\end{equation}
This estimate is independent of the irrational frequency.
\end{lemma}

\begin{proof}
Translation by the real number $\alpha$ preserves the strip. The
exponential functions in \eqref{eq:prescribed-sigma} are holomorphic and
bounded there. For $|z|\leq\epsilon$,
$|e^z-1|\leq|z|e^{|z|}$. Therefore
\[
 \norm{B-(2-2\cosh\lambda)}_r
 \leq(e^{-\lambda}+e^\lambda)\epsilon e^\epsilon.
\]
The real number $E_*$ still satisfies \eqref{eq:E-bounds}, since its
definition uses the real phase. The bound for $E_*$ obtained in
Lemma~\ref{lem:calibration} completes the proof.
\end{proof}

For $V$ in \eqref{eq:V-calibration}, the prescribed spectral solution satisfies
\begin{equation}\label{eq:critical-mode}
 \mathcal L_V\phi=E_*\phi,\qquad
 -\log\phi(n;\theta)=\lambda n+\epsilon H(n;\theta).
\end{equation}
Because each increment $\lambda+\epsilon h$ is positive,
$\phi(n;\theta)$ decreases strictly with $n$, and
\begin{equation}\label{eq:monotone-mode}
 \sup_{m\geq n}\phi(m;\theta)=\phi(n;\theta).
\end{equation}
Equation \eqref{eq:monotone-mode} gives the spatial bound used in
Section~\ref{sec:comparison}. By Lemma~\ref{lem:mean} and $\int_\T h=0$,
$H(n;\theta)=o(|n|)$ uniformly in $\theta$ as $n\to\pm\infty$.
The following constructions prescribe lower bounds for $H(n;0)$,
either along a sequence or at every sufficiently large integer.

\begin{remark}\label{rem:critical-not-edge}
The inequalities
$E_*>\max_\T V\geq\lambda_1(V)$ give a fixed positive distance
between $E_*$ and the spectrum. Consequently the resolvents and their
energy derivatives are uniformly bounded near $E_*$. The accumulated
spatial correction in \eqref{eq:critical-mode} is exactly
$\epsilon H(n;\theta)$.
\end{remark}

The strict concavity of $\mu_V$ also determines the second derivative
of its local inverse at $\lambda$.

\begin{proposition}\label{prop:dispersion-curvature}
Let $V$ be obtained by Lemma~\ref{lem:calibration}. In a neighborhood of
$p=\lambda$, the function $E\mapsto\mu_V(E)$ has a twice continuously
differentiable inverse $k$. It satisfies
\begin{equation}\label{eq:inverse-derivatives}
 k(\lambda)=E_*,\qquad k'(\lambda)=\cstar,\qquad
 k''(\lambda)=-\frac{\mu_V''(E_*)}{\mu_V'(E_*)^3}>0.
\end{equation}
Consequently,
\begin{equation}\label{eq:double-root}
 k(p)-\cstar p
 =\frac{k''(\lambda)}2(p-\lambda)^2+o((p-\lambda)^2)
 \quad\text{as }p\to\lambda.
\end{equation}
In particular, there are constants $C_1,C_2,\delta>0$ such that
\[
 C_1(p-\lambda)^2\leq k(p)-\cstar p
 \leq C_2(p-\lambda)^2\quad\text{for }|p-\lambda|<\delta.
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:concavity} gives $\mu_V'(E_*)>0$ and
$\mu_V''(E_*)<0$, together with continuity of both derivatives on a
neighborhood of $E_*$. The inverse function theorem therefore applies.
Differentiating $\mu_V(k(p))=p$ once and twice gives
\[
 \mu_V'(k(p))k'(p)=1,\qquad
 \mu_V''(k(p))k'(p)^2+\mu_V'(k(p))k''(p)=0.
\]
At $p=\lambda$, the calibration identities give
$k'(\lambda)=1/D=\cstar$, and the second identity gives the stated
formula for $k''$. Since $E_*=\cstar\lambda$, the constant and linear
terms of $k(p)-\cstar p$ vanish at $\lambda$. Taylor's formula with a
continuous second derivative proves \eqref{eq:double-root}. Shrinking
$\delta$ if necessary, continuity and positivity of $k''(\lambda)$ give
the two-sided quadratic estimate.
\end{proof}

\subsection{A prescribed irrational frequency}

We construct the function $h$ that enters the prescribed spectral solution
in \eqref{eq:phi-prescribed}. For $n\in\Z$ and $\theta\in\T$, let
$H(n;\theta)$ denote its signed sum, with the convention in
\eqref{eq:signed-sum}. The elementary geometric-sum estimate is
\begin{equation}\label{eq:geometric-sum}
 \left|\sum_{j=0}^{N-1}e^{2\pi i j\beta}\right|
 \leq\frac{2}{|1-e^{2\pi i\beta}|}
 =\frac1{|\sin\pi\beta|}
 \text{ for }N\in\N\text{ and }\beta\in\R\setminus\Z.
\end{equation}
For the following rotation constructions, let $F:[1,\infty)\to[1,\infty)$ be nondecreasing and
satisfy
\begin{equation}\label{eq:F}
 \lim_{x\to\infty}\frac{F(x)}x=0.
\end{equation}
Taking $F(x)=\log(x+2)$ gives the logarithmic-delay cases of
parts~\textup{(i)} and~\textup{(ii)} of Theorem~\ref{prop:any-rate}.

\begin{lemma}\label{lem:continuous-sums}
For every irrational $\alpha$ and every $F$ satisfying \eqref{eq:F}, there
exist a nonconstant $h\in C(\T;\R)$ and strictly increasing positive
integers $N_k$ such that
\begin{equation}\label{eq:h-properties}
 \int_\T h(\theta)\dd\theta=0,\qquad
 \norm h_\infty\leq1,\qquad
 H(N_k;0)\geq\frac{k^2}{4}F(N_k)
 \text{ for }k\in\N.
\end{equation}
Moreover, $H(n;\theta)=o(|n|)$ as $n\to\pm\infty$, uniformly in
$\theta\in\T$.
\end{lemma}

\begin{proof}
Put $b_k=2^{-k}$ for $k\in\N$ and $N_0=0$. We choose strictly increasing
positive integers $q_k$, and define
\[
 \delta_k=\dist(q_k\alpha,\Z),\qquad
 N_k=\left\lfloor\frac1{8\delta_k}\right\rfloor
 \text{ for }k\in\N.
\]
Suppose that $q_1,\ldots,q_{k-1}$ have been chosen, and set
\[
 M_{k-1}=\sum_{j=1}^{k-1}\frac{b_j}{|\sin(\pi q_j\alpha)|},
 \qquad M_0=0.
\]
Choose $q_k$ so that $\delta_k<1/32$, so that
$\delta_k<\delta_{k-1}/4$ when $k\geq2$, and so that
\begin{equation}\label{eq:choose-continuous}
 b_kN_k\geq4M_{k-1},\qquad
 b_kN_k\geq k^2F(N_k),\qquad N_k>N_{k-1}.
\end{equation}
To justify this choice, partition $[0,1)$ into $M$ intervals of length
$1/M$. Two of the $M+1$ fractional parts of
$0,\alpha,\ldots,M\alpha$ belong to the same interval. Their difference
gives an integer $q\in\{1,\ldots,M\}$ with
$0<\dist(q\alpha,\Z)\leq1/M$. As $M\to\infty$, the integers obtained
with distances tending to zero are unbounded, since $\alpha$ is
irrational. The corresponding integers
$\lfloor1/(8\dist(q\alpha,\Z))\rfloor$ therefore tend to infinity.
By \eqref{eq:F}, both lower bounds in \eqref{eq:choose-continuous} hold
once this integer is sufficiently large. A further decrease of the
distance gives the remaining requirements.

Define
\begin{equation}\label{eq:h-continuous}
 h(\theta)=\sum_{k=1}^\infty b_k\cos(2\pi q_k\theta)
 \text{ for }\theta\in\T.
\end{equation}
Since $\sum_{k\geq1}b_k=1$, the series converges uniformly. Consequently,
$h$ is real and continuous, its integral vanishes, and
$\norm h_\infty\leq1$. The identity $h(0)=1$ shows that $h$ is
nonconstant.

Fix $k\in\N$. By \eqref{eq:geometric-sum}, the contribution to
$H(N_k;0)$ from the indices $j<k$ is at least $-M_{k-1}$. For $j\geq k$
and $0\leq n<N_k$, the choices of $\delta_j$ and $N_k$ give
$n\delta_j\leq1/8$. Hence
\[
 \cos(2\pi q_jn\alpha)\geq\cos(\pi/4)\geq\tfrac12
 \text{ for }j\geq k\text{ and }0\leq n<N_k.
\]
It follows from \eqref{eq:choose-continuous} that
\[
 H(N_k;0)\geq-M_{k-1}+\tfrac12b_kN_k
 \geq\tfrac14b_kN_k\geq\frac{k^2}{4}F(N_k)
 \text{ for }k\in\N.
\]
Uniform convergence in \eqref{eq:h-continuous} justifies its summation
along each finite orbit segment. Finally, Lemma~\ref{lem:mean}, applied
to the continuous function $h$ of mean zero, gives the asserted uniform
sublinearity.
\end{proof}

\subsection{A lower bound at every large length}

We next choose differences of nonnegative periodic functions. Their
signed sums at phase zero are nonnegative term by term. The construction
is a quantitative version of the argument of Fr\k{a}czek and
Lema\'nczyk \cite[Section~2]{FraczekLemanczyk}; the choice of scales below
produces the prescribed comparison with $F$.

\begin{lemma}\label{lem:all-length-sums}
For every irrational $\alpha$ and every $F$ satisfying \eqref{eq:F}, there
is a nonconstant $h\in C(\T;\R)$ such that
\begin{equation}\label{eq:all-length-h-properties}
 \begin{gathered}
 \int_\T h(\theta)\dd\theta=0,\qquad \norm h_\infty\leq1,\\
 H(n;0)=H(-n;0)\geq0\text{ for }n\in\Z,\qquad
 \lim_{n\to\infty}\frac{H(n;0)}{F(n)}=\infty.
 \end{gathered}
\end{equation}
Moreover, $H(n;\theta)=o(|n|)$ as $n\to\pm\infty$, uniformly in
$\theta\in\T$.
\end{lemma}

\begin{proof}
Recall from Section~\ref{sec:intro} that
$d_\T(x)=\dist(x,\Z)$ for $x\in\R$. Put $b_k=2^{-k}$ for $k\in\N$. Choose strictly increasing positive integers $q_k$, and set
\begin{equation}\label{eq:all-length-scales}
 \delta_k=\dist(q_k\alpha,\Z),\qquad
 L_k=(4\delta_k)^{-1}\text{ for }k\in\N.
\end{equation}
We require $L_1>1$, $L_k>4L_{k-1}$ for $k\geq2$, and
\begin{equation}\label{eq:all-length-scale-choice}
 (k+1)^2F(x)\leq b_{k+1}x
 \text{ for }k\in\N\text{ and every }x\geq L_k.
\end{equation}
For each fixed $k$, condition \eqref{eq:F} supplies a threshold beyond
which the last inequality holds. The approximation argument in the proof
of Lemma~\ref{lem:continuous-sums} supplies arbitrarily large $q$ with
arbitrarily small positive $\dist(q\alpha,\Z)$. It therefore permits the
choice of $q_k>q_{k-1}$ with $L_k$ beyond both this threshold and
$4L_{k-1}$.

For $k\in\N$, define
\begin{equation}\label{eq:all-length-building-functions}
 B_k(\theta)=\frac{b_k}{\delta_k}d_\T(q_k\theta),\qquad
 h_k(\theta)=B_k(\theta+\alpha)-B_k(\theta)
 \text{ for }\theta\in\T.
\end{equation}
Each $B_k$ is continuous, even, nonnegative, and zero at the origin.
Since $d_\T$ is one-periodic and has Lipschitz constant one,
\begin{equation}\label{eq:all-length-increment-bound}
 \norm{h_k}_\infty\leq b_k\text{ for }k\in\N.
\end{equation}
Thus $h=\sum_{k\geq1}h_k$ converges uniformly and defines a continuous
function with $\norm h_\infty\leq1$. Translation invariance of Lebesgue
measure gives $\int_\T h_k=0$ for every $k$, and hence $\int_\T h=0$.
Furthermore, $h_k(0)=b_k$ by \eqref{eq:all-length-scales}, so $h(0)=1$.
These identities show that $h$ is nonconstant.

For each fixed integer $n$, telescoping \eqref{eq:all-length-building-functions}
gives
\begin{equation}\label{eq:all-length-telescoping}
 H(n;\theta)=\sum_{k=1}^{\infty}
       \big(B_k(\theta+n\alpha)-B_k(\theta)\big)
 \text{ for }\theta\in\T.
\end{equation}
Indeed, the absolute value of the $k$th difference is at most $|n|b_k$
by \eqref{eq:all-length-increment-bound}. The resulting series converges
uniformly in $\theta$ for this fixed $n$, with the same calculation for
negative signed sums. At phase zero, it follows that
\begin{equation}\label{eq:all-length-nonnegative-sum}
 H(n;0)=\sum_{k=1}^{\infty}B_k(n\alpha)\geq0
 \text{ for }n\in\Z.
\end{equation}
Since the functions $B_k$ are even, this identity also gives
$H(-n;0)=H(n;0)$ for every integer $n$.

Let $n\geq L_1$ be an integer. There is a unique $k\geq2$ for which
$L_{k-1}\leq n<L_k$. Write $q_k\alpha=p_k+e_k$, where $p_k\in\Z$ and
$|e_k|=\delta_k$. By \eqref{eq:all-length-scales}, $n\delta_k<1/4$,
and therefore $d_\T(nq_k\alpha)=n\delta_k$. The $k$th term in
\eqref{eq:all-length-nonnegative-sum} is consequently $b_kn$. Using
\eqref{eq:all-length-scale-choice} at index $k-1$, we obtain
\begin{equation}\label{eq:all-length-lower-bound}
 H(n;0)\geq b_kn\geq k^2F(n)
 \text{ for }n\in\Z\text{ with }L_{k-1}\leq n<L_k.
\end{equation}
These intervals cover $[L_1,\infty)$, and their indices tend to infinity
with $n$. Thus \eqref{eq:all-length-lower-bound} proves the limit in
\eqref{eq:all-length-h-properties}.

To verify uniform sublinearity directly, fix $K\in\N$. By
\eqref{eq:all-length-telescoping} and
$0\leq B_k\leq b_k/(2\delta_k)$,
\begin{equation}\label{eq:all-length-uniform-sublinearity}
 \sup_{\theta\in\T}\frac{|H(n;\theta)|}{|n|}
 \leq\frac1{|n|}\sum_{k=1}^K\frac{b_k}{2\delta_k}
              +\sum_{k>K}b_k
 \text{ for }n\in\Z\setminus\{0\}.
\end{equation}
First let $|n|\to\infty$, and then let $K\to\infty$. Since
$\sum_{k\geq1}b_k<\infty$, the right-hand side tends to zero in this
order, which proves the last assertion.
\end{proof}

Both \eqref{eq:all-length-nonnegative-sum} and
\eqref{eq:all-length-lower-bound} concern the fixed phase $\theta=0$.
For every integer $n$, translation invariance gives
$\int_\T H(n;\theta)\dd\theta=0$.

\subsection{Analytic functions and a Liouville frequency}

For analytic $h$, the Fourier amplitudes decrease exponentially in their
frequencies. We choose the irrational rotation so that each retained mode
changes little along a sufficiently long orbit segment.

\begin{lemma}\label{lem:analytic-sums}
For every $r>0$ and every $F$ satisfying \eqref{eq:F}, there exist a
Liouville irrational number $\alpha$, a nonconstant $h\in\mathcal A_r$,
and strictly increasing positive integers $N_k$ such that
\begin{equation}\label{eq:analytic-h-properties}
 \int_\T h(\theta)\dd\theta=0,\qquad\norm h_r\leq1,\qquad
 H(N_k;0)\geq\frac{k^2}{4}F(N_k)
 \text{ for }k\in\N.
\end{equation}
\end{lemma}

\begin{proof}
Choose an integer $Q_1\geq64$. We construct positive integers $Q_k$ with
$Q_k\mid Q_{k+1}$, and then define
\begin{equation}\label{eq:alpha-construction}
 \alpha=\sum_{k=1}^{\infty}\frac1{Q_k},\qquad
 b_k=2^{-k}e^{-4\pi rQ_k},\qquad
 h(z)=\sum_{k=1}^{\infty}b_k\cos(2\pi Q_kz).
\end{equation}
Here $k\in\N$, and $z$ belongs to the closed strip
$|\operatorname{Im}z|\leq r$. At step $k$, the integers
$Q_1,\ldots,Q_k$ and the number $b_k$ are fixed. Put
\[
 M_{k-1}^*=\sum_{j=1}^{k-1}\frac{b_jQ_{j+1}}{2Q_j},
 \qquad M_0^*=0.
\]
Choose $Q_{k+1}$ to be a sufficiently large multiple of $Q_k$, and set
\begin{equation}\label{eq:N-analytic}
 N_k=\left\lfloor\frac{Q_{k+1}}{16Q_k}\right\rfloor.
\end{equation}
The required inequalities are
\begin{equation}\label{eq:choose-analytic}
 \begin{gathered}
 Q_{k+1}/Q_k\geq64,\qquad Q_{k+1}\geq Q_k^{k+2},\\
 Q_{k+1}/Q_k\geq4Q_k/Q_{k-1}\text{ for }k\geq2,\\
 b_kN_k\geq4M_{k-1}^*,\qquad b_kN_k\geq k^2F(N_k),\\
 N_k>N_{k-1}\text{ for }k\geq2.
 \end{gathered}
\end{equation}
For fixed $k$, all quantities other than $Q_{k+1}$ and $N_k$ in these
inequalities have already been chosen. Condition \eqref{eq:F} therefore
permits all the inequalities by taking $Q_{k+1}$ sufficiently large.

Write $\alpha_k=\sum_{j=1}^kQ_j^{-1}=p_k/Q_k$ with $p_k\in\Z$.
By the first inequality in \eqref{eq:choose-analytic},
\begin{equation}\label{eq:alpha-tail}
 \frac1{Q_{k+1}}\leq\alpha-\alpha_k\leq\frac2{Q_{k+1}}
 \text{ for }k\in\N.
\end{equation}
If $\alpha=p/q$ were rational, the strict inequality
$\alpha>\alpha_k$ would give $|\alpha-\alpha_k|\geq1/(qQ_k)$.
This contradicts \eqref{eq:alpha-tail} for large $k$, so $\alpha$ is
irrational. Moreover,
\[
 0<\left|\alpha-\frac{p_k}{Q_k}\right|
 \leq2Q_k^{-k-2}\text{ for }k\in\N.
\]
After reducing the fractions, their denominators remain unbounded because
the fractions converge to the irrational number $\alpha$. For each
prescribed positive power, the displayed estimate eventually gives a
strictly smaller error than the corresponding inverse power of the reduced
denominator. Thus $\alpha$ is a Liouville number.

Since $Q_k\alpha_k\in\Z$, the fractional part of $Q_k\alpha$ is
\begin{equation}\label{eq:delta-analytic}
 \delta_k=Q_k(\alpha-\alpha_k),\qquad
 \frac{Q_k}{Q_{k+1}}\leq\delta_k\leq\frac{2Q_k}{Q_{k+1}}<\frac1{16}
 \text{ for }k\in\N.
\end{equation}
The ratio condition in \eqref{eq:choose-analytic}, applied at the next
index, yields $\delta_{k+1}\leq\delta_k/2$. For $j<k$, the inequality
$\sin(\pi x)\geq2x$ on $[0,1/2]$ gives
\begin{equation}\label{eq:early-analytic}
 \frac1{|\sin(\pi Q_j\alpha)|}
 =\frac1{\sin(\pi\delta_j)}
 \leq\frac1{2\delta_j}\leq\frac{Q_{j+1}}{2Q_j}.
\end{equation}
By \eqref{eq:geometric-sum} and \eqref{eq:early-analytic}, the total
contribution of these indices to $H(N_k;0)$ is at least $-M_{k-1}^*$.

For $j\geq k$ and $0\leq n<N_k$, equations \eqref{eq:N-analytic} and
\eqref{eq:delta-analytic} imply $n\delta_j\leq1/8$. The corresponding
cosine terms are at least $1/2$. In view of
\eqref{eq:choose-analytic}, we conclude that
\[
 H(N_k;0)\geq-M_{k-1}^*+\tfrac12b_kN_k
 \geq\tfrac14b_kN_k\geq\frac{k^2}{4}F(N_k)
 \text{ for }k\in\N.
\]

Finally, $|\cos(2\pi Q_kz)|\leq e^{2\pi rQ_k}$ on the closed strip.
It follows from \eqref{eq:alpha-construction} that
\[
 \sum_{k=1}^{\infty}b_k
       \sup_{|\operatorname{Im}z|\leq r}|\cos(2\pi Q_kz)|
 \leq\sum_{k=1}^{\infty}2^{-k}e^{-2\pi rQ_k}\leq1.
\]
The series defining $h$ therefore converges uniformly on the closed strip
and is holomorphic in its interior. Its values on the real axis are real,
and its integral vanishes. The nonzero Fourier coefficient at each of the
distinct positive frequencies $Q_k$ shows that $h$ is nonconstant. This
proves \eqref{eq:analytic-h-properties}.
\end{proof}

\begin{remark}\label{rem:analytic-quantifiers}
The strip width $r$ and function $F$ are fixed before the construction.
At step $k$, the positive amplitude $b_k$ is fixed before $Q_{k+1}$ is
chosen. The length $N_k$ can consequently be made large enough to satisfy
\eqref{eq:choose-analytic}, while the norm of $h$ on the prescribed strip
remains at most one.
\end{remark}

\subsection{Even rotation sums}

For estimates in both spatial directions, we will choose $h$ even.
Lemma~\ref{lem:even-two-spectral-modes} below then bounds
$\phi_{E_*}^+(N;\theta)$ and $\phi_{E_*}^-(-N;\theta)$ by a constant
multiple of $e^{-\lambda N-\epsilon H(N;0)}$ for integers $N\geq0$, at each
fixed phase $\theta=k\alpha$ with $k\in\Z$.
We first estimate finite cosine sums.

\begin{lemma}\label{lem:cosine-sum-lower}
For $0<\delta<1/2$ and every positive integer $N$,
\begin{equation}\label{eq:cosine-sum-lower}
 \sum_{m=0}^{N-1}\cos(2\pi m\delta)\geq-\frac N3.
\end{equation}
\end{lemma}

\begin{proof}
The finite geometric-sum identity gives
\begin{equation}\label{eq:cosine-sum-exact}
 \sum_{m=0}^{N-1}\cos(2\pi m\delta)
 =\sin^2(\pi N\delta)
       +\frac12\cot(\pi\delta)\sin(2\pi N\delta).
\end{equation}
If $\sin(2\pi N\delta)\geq0$, the right-hand side is nonnegative
because $\cot(\pi\delta)>0$. If this sine is negative, then
$N\delta\geq1/2$. Since $\tan x\geq x$ for $0\leq x<\pi/2$,
we obtain
\[
 \frac12\cot(\pi\delta)\sin(2\pi N\delta)
 \geq-\frac1{2\pi\delta}\geq-\frac N\pi\geq-\frac N3.
\]
Together with the nonnegative first term in
\eqref{eq:cosine-sum-exact}, this proves
\eqref{eq:cosine-sum-lower}.
\end{proof}

\begin{lemma}\label{lem:even-all-length-sums}
Let $\alpha$ be irrational, and let $F:[1,\infty)\to[1,\infty)$ be
nondecreasing with $F(x)/x\to0$ as $x\to\infty$. There exists an even,
nonconstant function $h\in C(\T;\R)$ such that
\begin{equation}\label{eq:even-all-length-properties}
 \int_\T h(\theta)\dd\theta=0,\qquad \norm h_\infty\leq1,
 \qquad
 \lim_{N\to\infty}\frac{H(N;0)}{F(N)}=\infty.
\end{equation}
Here $H$ is the signed sum of $h$, and $N$ tends to infinity through
positive integers. In addition,
\begin{equation}\label{eq:even-signed-sum-identity}
 H(-N;0)=-H(N;0)+h(0)-h(N\alpha)
 \text{ for }N\geq0,
\end{equation}
and $H(n;\theta)=o(|n|)$ as $n\to\pm\infty$, uniformly in
$\theta\in\T$.
\end{lemma}

\begin{proof}
Put $b_j=2^{-j}$ for $j\geq1$. We choose strictly increasing positive
integers $q_j$ and define
\begin{equation}\label{eq:even-all-length-scales}
 \delta_j=\dist(q_j\alpha,\Z),\qquad L_j=(8\delta_j)^{-1},\qquad
 M_{j-1}=\sum_{i=1}^{j-1}\frac{b_i}{|\sin(\pi q_i\alpha)|}.
\end{equation}
The empty sum $M_0$ is zero. At step $j$, require
$0<\delta_j<1/32$, require $L_j>4L_{j-1}$ when $j\geq2$, and impose
\begin{equation}\label{eq:even-all-length-choices}
 L_j\geq\frac{12M_{j-1}}{b_j},\qquad
 b_jx\geq12(j+1)^2F(x)\text{ for every }x\geq L_j.
\end{equation}
At step $j$, the quantity $M_{j-1}$ is fixed by the previously selected
frequencies. Since $F(x)/x\to0$, there is a threshold beyond which the
second inequality in \eqref{eq:even-all-length-choices} holds. Irrational
approximation supplies arbitrarily large $q$ with arbitrarily small
positive $\dist(q\alpha,\Z)$, as proved in
Lemma~\ref{lem:continuous-sums}. Thus $q_j$ can be chosen so that $L_j$
exceeds this threshold, $12M_{j-1}/b_j$, and $4L_{j-1}$.

Define
\begin{equation}\label{eq:even-all-length-function}
 h(\theta)=\sum_{j=1}^{\infty}b_j\cos(2\pi q_j\theta)
 \text{ for }\theta\in\T.
\end{equation}
The series converges uniformly because $\sum_{j\geq1}b_j=1$.
It defines a continuous even real function of integral zero, with
$\norm h_\infty\leq1$. Since $h(0)=1$, the function is nonconstant.

Let $N\geq L_1$ be an integer, and choose the unique $j\geq1$ such that
$L_j\leq N<L_{j+1}$. The geometric-sum estimate
\eqref{eq:geometric-sum} bounds the contribution to $H(N;0)$ from
$i<j$ below by $-M_{j-1}$. By Lemma~\ref{lem:cosine-sum-lower}, the
contribution of the index $j$ is at least $-b_jN/3$. For $i\geq j+1$
and $0\leq m<N$, the scale choices give
$m\delta_i\leq N\delta_{j+1}<1/8$.
Since $q_i\alpha$ differs from an integer by $\delta_i$ or
$-\delta_i$, it follows that
$\cos(2\pi m q_i\alpha)\geq1/2$ on these index ranges. The total
contribution from $i\geq j+1$ is therefore at least
$(N/2)\sum_{i=j+1}^{\infty}b_i=b_jN/2$.
Combining the three contributions and using
\eqref{eq:even-all-length-choices}, we obtain
\begin{equation}\label{eq:even-all-length-lower}
 H(N;0)\geq-M_{j-1}-\frac{b_jN}{3}+\frac{b_jN}{2}
 \geq\frac{b_jN}{12}\geq(j+1)^2F(N)
\end{equation}
for $L_j\leq N<L_{j+1}$. Since $L_j\to\infty$, the index $j$ tends to
infinity with $N$. This proves the limit in
\eqref{eq:even-all-length-properties}.

Evenness of $h$ gives
\[
 H(-N;0)=-\sum_{m=1}^Nh(-m\alpha)
        =-\sum_{m=1}^Nh(m\alpha)
 \text{ for }N\geq1.
\]
Separating the first and last terms proves
\eqref{eq:even-signed-sum-identity}; the identity also holds at $N=0$.
Finally, for each fixed integer $J\geq1$, the geometric-sum bound gives
\[
 \sup_{\theta\in\T}\frac{|H(n;\theta)|}{|n|}
 \leq\frac1{|n|}\sum_{j=1}^{J}
           \frac{b_j}{|\sin(\pi q_j\alpha)|}
           +\sum_{j>J}b_j
 \text{ for }n\in\Z\setminus\{0\}.
\]
Letting $|n|\to\infty$ and then $J\to\infty$ proves uniform
sublinearity.
\end{proof}

\begin{lemma}\label{lem:fourier-calibration-bound}
Let $h\in C(\T;\R)$ have integral zero and satisfy
$\sum_{\ell\in\Z}|\widehat h(\ell)|\leq1$. For the coefficient
$V$ given by Lemma~\ref{lem:calibration},
\begin{equation}\label{eq:fourier-calibration-bound}
 \sum_{\ell\in\Z}\big|\widehat{V-\rho(\lambda)}(\ell)\big|
 \leq2(\lambda+1)\epsilon e^\epsilon\cosh\lambda.
\end{equation}
The function in Lemma~\ref{lem:even-all-length-sums} satisfies
$\sum_{\ell\in\Z}|\widehat h(\ell)|=1$.
\end{lemma}

\begin{proof}
The absolutely convergent Fourier series with coefficients
$\widehat h(\ell)$ represents $h$: its sum is continuous with the
same Fourier coefficients, so the difference has vanishing Fej\'er sums
and is zero. Products of these absolutely convergent series have
convolution coefficients. Hence, for every integer $m\geq1$,
\[
 \sum_{\ell\in\Z}|\widehat{h^m}(\ell)|
 \leq\left(\sum_{\ell\in\Z}|\widehat h(\ell)|\right)^m\leq1.
\]
The exponential power series consequently converges absolutely in its
Fourier coefficients as well as uniformly in the phase, and gives
\[
 \sum_{\ell\in\Z}|\widehat{e^{\pm\epsilon h}-1}(\ell)|
 \leq e^\epsilon-1.
\]
Translation by $\alpha$ multiplies each Fourier coefficient by a complex
number of modulus one. In view of the definition of $V$,
\[
 \begin{split}
 V(\theta)-\rho(\lambda)
 ={}&E_*-2\lambda\sinh\lambda
      -e^{-\lambda}\big(e^{-\epsilon h(\theta)}-1\big)\\
    &-e^\lambda\big(e^{\epsilon h(\theta-\alpha)}-1\big)
 \text{ for }\theta\in\T.
 \end{split}
\]
The preceding Fourier bound and \eqref{eq:E-bounds} therefore give
\[
 \begin{split}
 \sum_{\ell\in\Z}\big|\widehat{V-\rho(\lambda)}(\ell)\big|
 &\leq2\lambda\epsilon\cosh(\lambda+\epsilon)
                  +2\cosh\lambda(e^\epsilon-1)\\
 &\leq2(\lambda+1)\epsilon e^\epsilon\cosh\lambda.
 \end{split}
\]
For \eqref{eq:even-all-length-function}, the Fourier coefficients at
$q_j$ and $-q_j$ equal $b_j/2$, and the other coefficients vanish.
Their absolute sum is $\sum_{j\geq1}b_j=1$, which proves the last
assertion.
\end{proof}

\begin{lemma}\label{lem:even-two-spectral-modes}
Let $h\in C(\T;\R)$ be even, have integral zero, and satisfy
$\norm h_\infty\leq1$. Let $V$ be the coefficient obtained from $h$
by Lemma~\ref{lem:calibration}, with $0<\epsilon<\lambda/2$.
For every $k\in\Z$, there is a constant $C_1\geq1$ such that
\begin{equation}\label{eq:even-two-spectral-modes}
 \begin{split}
 C_1^{-1}e^{-\lambda N-\epsilon H(N;0)}
 &\leq\phi_{E_*}^+(N;k\alpha)
 \leq C_1e^{-\lambda N-\epsilon H(N;0)},\\
 C_1^{-1}e^{-\lambda N-\epsilon H(N;0)}
 &\leq\phi_{E_*}^-(-N;k\alpha)
 \leq C_1e^{-\lambda N-\epsilon H(N;0)}
 \end{split}
\end{equation}
for every integer $N\geq0$.
\end{lemma}

\begin{proof}
Additivity of signed sums gives
\[
 H(n;k\alpha)-H(n;0)=H(k;n\alpha)-H(k;0)
 \text{ for }n,k\in\Z.
\]
Consequently, the absolute value of this difference is at most $2|k|$.
The prescribed formula for $\phi_{E_*}^+$ therefore proves the first
line of \eqref{eq:even-two-spectral-modes}. For the second line,
Lemma~\ref{lem:reflection-exponent} gives
\[
 \phi_{E_*}^-(-N;k\alpha)
 =\frac{g_{-N}(E_*;k\alpha)}{g_0(E_*;k\alpha)}
       e^{-\lambda N+\epsilon H(-N;k\alpha)}
 \text{ for }N\geq0.
\]
The Green-function ratio is bounded above and below by positive
constants. By evenness, \eqref{eq:even-signed-sum-identity} holds for
this $h$, and the preceding phase comparison gives
\[
 |H(-N;k\alpha)+H(N;0)|\leq2+2|k|
 \text{ for }N\geq0.
\]
Substituting this bound in the formula for $\phi_{E_*}^-$ proves the
second line after increasing $C_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bilateral-full-time-delay}]
By Remark~\ref{cor:arbitrary-sublinear-scale}, it suffices to prove
the assertions for a nondecreasing scale
$\Omega:[1,\infty)\to[1,\infty)$. We assume this throughout the proof.

Let $\lambda=\lambda_0$ be determined by $a_0$ through
\eqref{eq:hom-parameters}. Choose $\epsilon>0$ so that
\eqref{eq:eps-basic} holds and
\[
 2(\lambda+1)\epsilon e^\epsilon\cosh\lambda
 <\min\{\varepsilon_0,a_0/2\}.
\]
Define
\begin{equation}\label{eq:bilateral-rate-choice}
 C_1=\max\{1,2/\sinh(\lambda/2)\},\qquad
 F(x)=\Omega(C_1x)+\log(x+2)\text{ for }x\geq1.
\end{equation}
The function $F$ is nondecreasing, is at least one, and satisfies
$F(x)/x\to0$. Apply Lemma~\ref{lem:even-all-length-sums} to this $F$
and the prescribed frequency. Construct $V$ from the resulting $h$
by Lemma~\ref{lem:calibration}, using the already chosen amplitude
$\epsilon$. That lemma gives positivity and the unique minimiser.
Lemma~\ref{lem:fourier-calibration-bound} gives the stronger Fourier
bound in \eqref{eq:bilateral-coefficient-properties}. We also have
\begin{equation}\label{eq:bilateral-critical-relations}
 \mu_V(E_*)=\lambda,\qquad c_*=E_*/\lambda,
 \qquad c_*\geq2\sinh(\lambda/2).
\end{equation}
The ratios of the prescribed spectral solution are
$e^{-\lambda-\epsilon h(n\alpha)}$. If $V$ were constant, uniqueness
of its normalised right-decaying solution would make these ratios
constant. Density of the irrational orbit would then make $h$ constant.
Since $h(0)=1$ and $\int_\T h=0$, the constructed $V$ is nonconstant.

Put $\chi(N)=\epsilon H(N;0)$ for $N\geq0$. By
Lemma~\ref{lem:even-all-length-sums},
\begin{equation}\label{eq:bilateral-sum-growth}
 \chi(N)=o(N),\qquad
 \frac{\chi(N)}{F(N)}\to\infty
 \text{ as }N\to\infty.
\end{equation}
The coefficient is now fixed. Fix $\theta=k\alpha$ with $k\in\Z$,
and let $u_0:\Z\to[0,1]$ be nonzero with
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$.
By \eqref{eq:two-sided-spectral-bounds}, there are
$C_2,C_3>0$ such that
\[
 u_0(n)\leq C_2\phi_{E_*}^+(n;\theta),\qquad
 u_0(n)\leq C_3\phi_{E_*}^-(n;\theta)
 \text{ for }n\in\Z.
\]
The spectral comparison principle and
Lemma~\ref{lem:even-two-spectral-modes} therefore give a constant
$C_4>0$ such that
\begin{equation}\label{eq:bilateral-pointwise-upper}
 u(t,N;\theta),\ u(t,-N;\theta)
 \leq C_4e^{E_*t-\lambda N-\chi(N)}
 \text{ for }t\geq0\text{ and integers }N\geq0.
\end{equation}
The signed sum $S(N)=\lambda N+\chi(N)$ has increments in
$[\lambda-\epsilon,\lambda+\epsilon]$. Since
$\lambda-\epsilon>0$, for integers $m\geq N\geq0$ we have
$S(m)\geq S(N)+(\lambda-\epsilon)(m-N)$. Summing
\eqref{eq:bilateral-pointwise-upper} over $m\geq N$ therefore gives
\begin{equation}\label{eq:bilateral-summed-tail}
 \sum_{|n|\geq N}u(t,n;\theta)
 \leq C_5e^{E_*t-\lambda N-\chi(N)}
 \text{ for }t\geq0\text{ and integers }N\geq1,
\end{equation}
where one may take $C_5=2C_4/(1-e^{-(\lambda-\epsilon)})$.
This proves finiteness of $\mathcal M(t;\theta)$ for every $t\geq0$.
The same increment bound gives
\begin{equation}\label{eq:bilateral-tail-upper}
 \sup_{|n|\geq N}u(t,n;\theta)
 \leq C_4e^{E_*t-\lambda N-\chi(N)}
 \text{ for }t\geq0\text{ and integers }N\geq0.
\end{equation}

Fix $R\geq0$, and set $N_R(t)=\lceil c_*t-R\Omega(t)\rceil$ for
all sufficiently large $t$. Since $\Omega(t)=o(t)$, one has
$N_R(t)\geq c_*t/2$. Equations \eqref{eq:bilateral-rate-choice} and
\eqref{eq:bilateral-critical-relations} then give
$t\leq C_1N_R(t)$. By monotonicity of $\Omega$,
\[
 \Omega(t)\leq\Omega(C_1N_R(t))\leq F(N_R(t)).
\]
Applying \eqref{eq:bilateral-tail-upper} at this integer, we obtain
\[
 \sup_{|n|\geq N_R(t)}u(t,n;\theta)
 \leq C_4\exp\big(\lambda R\Omega(t)-\chi(N_R(t))\big)\to0
 \text{ as }t\to\infty.
\]
The limit follows from \eqref{eq:bilateral-sum-growth}, because
$F(N_R(t))\to\infty$. Since the integer condition
$|n|\geq c_*t-R\Omega(t)$ is equivalent to $|n|\geq N_R(t)$,
this proves \eqref{eq:bilateral-full-exterior}.

Fix $\delta\in(0,1/2)$. Local invasion makes all the superlevel sets
with $\eta\in I_\delta$ nonempty for sufficiently large $t$.
For each fixed $R$, the preceding exterior bound is then less than
$\delta$, so
\begin{equation}\label{eq:bilateral-level-containment}
 \mathcal E_\eta(t;\theta)
 \subset\{-N_R(t)+1,\ldots,N_R(t)-1\}
 \text{ for }\eta\in I_\delta
\end{equation}
at every sufficiently large time. The elementary inequality
$\lceil y\rceil-1<y$ gives
\[
 c_*t-X_\eta^+(t;\theta)>R\Omega(t),\qquad
 c_*t+X_\eta^-(t;\theta)>R\Omega(t)
 \text{ for }\eta\in I_\delta.
\]
Because $R$ is arbitrary, these inequalities prove
\eqref{eq:bilateral-full-edges}. Taking the difference of the two
extreme-site bounds gives
$2c_*t-\operatorname{diam}\mathcal E_\eta(t;\theta)>2R\Omega(t)$.
Also, \eqref{eq:bilateral-level-containment} gives
$\#\mathcal E_\eta(t;\theta)\leq2N_R(t)-1$, and hence
\[
 2c_*t-\#\mathcal E_\eta(t;\theta)>2R\Omega(t)-1
 \text{ for }\eta\in I_\delta.
\]
Dividing by $\Omega(t)\geq1$ and letting $R$ be arbitrary proves
\eqref{eq:bilateral-full-size}.

At time zero, \eqref{eq:bilateral-pointwise-upper} and
\eqref{eq:bilateral-sum-growth} give $u_0(N),u_0(-N)\to0$ as
$N\to\infty$. Thus both initial values are less than $\delta$ for
all sufficiently large $N$. Local invasion makes the first arrival to
every level $\eta\in I_\delta$ finite. Continuity in time gives the
value $\eta$ at that first arrival. By \eqref{eq:bilateral-pointwise-upper},
\[
 \tau_\eta(sN;\theta)-\frac N{c_*}
 \geq\frac{\chi(N)-\log(C_4/\eta)}{E_*}
 \text{ for }s\in\{-1,1\}\text{ and }\eta\in I_\delta.
\]
The logarithmic term is bounded above by $\log(C_4/\delta)$.
Moreover, \eqref{eq:bilateral-rate-choice} gives
$\Omega(N)\leq F(N)$. Thus \eqref{eq:bilateral-sum-growth} proves
\eqref{eq:bilateral-full-arrivals}, uniformly over both signs and all
these levels.

For the total population, apply \eqref{eq:bilateral-summed-tail} at
$N=N_R(t)$. The same estimate that proved
\eqref{eq:bilateral-full-exterior} shows that this tail sum tends to
zero. Since $0\leq u\leq1$, we obtain
\[
 \mathcal M(t;\theta)\leq2N_R(t)-1+o(1)
 <2c_*t-2R\Omega(t)+1+o(1)
 \text{ as }t\to\infty.
\]
As $\Omega(t)\geq1$ and $R$ is arbitrary, this proves the first limit
in \eqref{eq:bilateral-total-population}. To prove its second limit,
fix $0<c<w<c_*$. Strict positivity permits a choice of
$\beta>0$ such that $\beta\delta_0(n)\leq u(1,n;\theta)$ for all
$n\in\Z$. Proposition~\ref{prop:interior-spread}, applied to $V$ at
phase $\theta$ and to $V^{\rm r}$ at phase $-\theta$, gives convergence
to one for this lower solution on both intervals of length $w(t-1)$.
By Lemma~\ref{lem:reflection-exponent}, the two spreading speeds agree.
Comparison and $ct\leq w(t-1)$ for large $t$ therefore give
\[
 \inf_{|n|\leq ct}u(t,n;\theta)\to1
 \text{ as }t\to\infty.
\] The preceding interior limit
gives $\liminf_{t\to\infty}\mathcal M(t;\theta)/t\geq2c$.
The upper estimate with $R=0$ gives a limit superior at most $2c_*$.
Letting $c\uparrow c_*$ proves the mass limit. The same interior
limit, together with \eqref{eq:bilateral-full-exterior} for $R=0$,
proves the two extreme-site limits uniformly on $I_\delta$.
For finitely supported data, Theorem~\ref{thm:compact-support} gives
the remaining stated conclusions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bilateral-analytic-delay}]
By Remark~\ref{cor:arbitrary-sublinear-scale}, it suffices to prove
the assertions for a nondecreasing scale
$\Omega:[1,\infty)\to[1,\infty)$. We assume this throughout the proof.

Let $\lambda=\lambda_0$ be determined by $a_0$ through
\eqref{eq:hom-parameters}. Define $C_1$ and $F$ by
\eqref{eq:bilateral-rate-choice}. Choose the fixed amplitude
$\epsilon>0$ small enough that \eqref{eq:eps-basic} holds and the
right-hand side of \eqref{eq:analytic-V-bound} is less than
$\min\{\varepsilon_0,a_0/2\}$. Apply
Lemma~\ref{lem:analytic-sums} with this $F$ and the prescribed strip
width. Its proof gives an even function $h$, a Liouville irrational
frequency $\alpha$, and integers $N_j$. Put
$\chi(N)=\epsilon H(N;0)$ for every integer $N\geq0$. Then
\begin{equation}\label{eq:bilateral-analytic-sum-growth}
 \norm h_r\leq1,\qquad
 \chi(N_j)\geq\frac{\epsilon j^2}{4}F(N_j)
 \text{ for }j\geq1.
\end{equation}
Lemmas~\ref{lem:calibration} and \ref{lem:analytic-calibration} give
$V$ and $E_*$ with the asserted positivity, analytic norm bound, and
minimisation property. The argument using nonconstant spectral ratios
in the proof of Theorem~\ref{thm:bilateral-full-time-delay} proves that
$V$ is nonconstant.

Set
\begin{equation}\label{eq:bilateral-analytic-time-definition}
 t_j=\frac{\lambda N_j+\chi(N_j)/2}{E_*}
 \text{ for }j\geq1.
\end{equation}
Since $|\chi(N)|\leq\epsilon N$ and
$E_*\geq2\lambda\sinh(\lambda/2)$, the choice of $C_1$ gives
$t_j\leq C_1N_j$. Also $t_j\to\infty$, because
$\lambda-\epsilon/2>0$ and $N_j\to\infty$. After discarding finitely many terms, we have $t_j\geq1$. Thus
$\Omega(t_j)\leq\Omega(C_1N_j)\leq F(N_j)$ for all sufficiently
large $j$. In view of \eqref{eq:bilateral-analytic-sum-growth},
\[
 \frac{c_*t_j-N_j}{\Omega(t_j)}
 =\frac{\chi(N_j)}{2\lambda\Omega(t_j)}
 \geq\frac{\epsilon j^2}{8\lambda}
 \text{ for all sufficiently large }j.
\]
This proves \eqref{eq:bilateral-analytic-times}. The same estimates,
with $\Omega(N_j)\leq F(N_j)$, give
$\chi(N_j)/\Omega(N_j)\to\infty$.

Fix a phase $\theta\in\mathcal O_\alpha$ and a datum satisfying the
hypotheses. The evenness of $h$ permits the application of
Lemma~\ref{lem:even-two-spectral-modes}. The two finite spectral bounds
and the spectral comparison principle give
\[
 u(t,N;\theta),\ u(t,-N;\theta)
 \leq C_2e^{E_*t-\lambda N-\chi(N)}
 \text{ for }t\geq0\text{ and integers }N\geq0.
\]
The increments of $\lambda N+\chi(N)$ are at least
$\lambda-\epsilon>0$. Summing the preceding bound as a geometric
series therefore gives
\begin{equation}\label{eq:bilateral-analytic-sum-upper}
 \sum_{|n|\geq N}u(t,n;\theta)
 \leq C_3e^{E_*t-\lambda N-\chi(N)}
 \text{ for }t\geq0\text{ and integers }N\geq1.
\end{equation}
In particular, the total population is finite. At the time in
\eqref{eq:bilateral-analytic-time-definition}, the right-hand side
with $N=N_j$ equals $C_3e^{-\chi(N_j)/2}$ and tends to zero. This
proves \eqref{eq:bilateral-analytic-tails}.

For fixed $\delta\in(0,1/2)$, local invasion makes all the superlevel
sets with $\eta\in I_\delta$ nonempty for large $j$. The tail sum in
\eqref{eq:bilateral-analytic-tails} is then less than $\delta$, so
\[
 \mathcal E_\eta(t_j;\theta)
 \subset\{-N_j+1,\ldots,N_j-1\}
 \text{ for }\eta\in I_\delta
\]
for all sufficiently large $j$. Each of the two extreme-site distances
in \eqref{eq:bilateral-analytic-edges} is at least
$c_*t_j-N_j+1$. This proves the edge conclusion by
\eqref{eq:bilateral-analytic-times}. The same inclusion gives
$\operatorname{diam}\mathcal E_\eta(t_j;\theta)\leq2N_j-2$ and
$\#\mathcal E_\eta(t_j;\theta)\leq2N_j-1$. Since $u\leq1$,
\eqref{eq:bilateral-analytic-tails} also gives
$\mathcal M(t_j;\theta)\leq2N_j-1+o(1)$. These three inequalities
and \eqref{eq:bilateral-analytic-times} prove
\eqref{eq:bilateral-analytic-sizes}.

For all sufficiently large $j$, both initial values at $N_j$ and
$-N_j$ are below $\delta$, by the pointwise spectral bound at time
zero. Evaluating that bound at the first arrival to
$\eta\in I_\delta$ gives
\[
 \tau_\eta(sN_j;\theta)-\frac{N_j}{c_*}
 \geq\frac{\chi(N_j)-\log(C_2/\eta)}{E_*}
 \text{ for }s\in\{-1,1\}.
\]
The logarithmic term is bounded uniformly over $I_\delta$. The limit
$\chi(N_j)/\Omega(N_j)\to\infty$ therefore proves
\eqref{eq:bilateral-analytic-arrivals}.

Finally, fix $d>c_*$. Uniform sublinearity of $H$ gives
$\lambda\lceil dt\rceil+\chi(\lceil dt\rceil)=\lambda dt+o(t)$.
Since $E_*<\lambda d$, equation
\eqref{eq:bilateral-analytic-sum-upper} implies
\[
 \sum_{|n|\geq dt}u(t,n;\theta)\to0
 \text{ as }t\to\infty.
\]
For $0<c<c_*$, a positive single-site comparison and
Proposition~\ref{prop:interior-spread}, applied to the coefficient and
its reflection, give $\inf_{|n|\leq ct}u(t,n;\theta)\to1$.
Consequently the two extreme sites are bounded between the corresponding
rays of speeds $c$ and $d$, uniformly for $\eta\in I_\delta$.
Also
\[
 2c\leq\liminf_{t\to\infty}\frac{\mathcal M(t;\theta)}t
 \leq\limsup_{t\to\infty}\frac{\mathcal M(t;\theta)}t\leq2d.
\]
Letting $c\uparrow c_*$ and $d\downarrow c_*$ proves the final
first-order assertions.
\end{proof}

\subsection{Proofs of the prescribed-delay statements}\label{sec:main-proofs}

We first choose the coefficient by applying
Lemma~\ref{lem:calibration} to the functions $h$ constructed above.
For that fixed coefficient at phase zero, the estimates of
Section~\ref{sec:comparison} apply to every datum satisfying
\eqref{eq:data}.

\begin{proof}[The case $\Omega(t)=\log(t+2)$ in Theorem~\ref{thm:continuous}]
Let $\lambda=\lambda_0$ be determined by \eqref{eq:hom-parameters}.
Apply Lemma~\ref{lem:all-length-sums} with $F(x)=\log(x+2)$, and
fix the resulting continuous function $h$. Choose $\epsilon>0$
satisfying \eqref{eq:eps-basic} and
\begin{equation}\label{eq:epsilon-selection}
 2(\lambda+1)\epsilon e^\epsilon\cosh\lambda
       <\min\{\varepsilon_0,a_0/2\}.
\end{equation}
Define $B,D,E_*,V$ by \eqref{eq:prescribed-sigma},
\eqref{eq:d-def} and \eqref{eq:V-calibration}. By
Lemma~\ref{lem:calibration}, one has $\min V\geq a_0/2$,
the norm bound \eqref{eq:close-real}, the identities
\eqref{eq:calibrated} and $E_*>\max V$. Lemma~\ref{lem:minimizer}
then shows that $E_*$ is the unique minimiser on
$(\lambda_1(V),\infty)$.

At phase zero, the prescribed spectral solution satisfies
\begin{equation}\label{eq:chi-constructed}
 S_{E_*}(n;0)=\lambda n+\chi(n),\qquad
 \chi(n)=\epsilon H(n;0)
 \text{ for }n\in\Z.
\end{equation}
Lemma~\ref{lem:all-length-sums} therefore gives
\begin{equation}\label{eq:constructed-full-phase-growth}
 \chi(n)=o(n),\qquad
 \frac{\chi(n)}{\log(n+2)}\to\infty
 \text{ as }n\to\infty.
\end{equation}
Every increment of $S_{E_*}$ belongs to
$[\lambda-\epsilon,\lambda+\epsilon]$. Since
$\epsilon<\lambda/2$, the spectral solution is strictly decreasing,
diverges at $-\infty$, and satisfies \eqref{eq:tail-mode} with
$C_1=1$. For any fixed datum satisfying \eqref{eq:data}, choose
$C_2>0$ with $u_0\leq C_2\phi_{E_*}(\cdot;0)$, as in
Lemma~\ref{lem:spectral-super}. Applying
Proposition~\ref{prop:alltime-spectral-delay} with $E=E_*$ and
$\mu=\lambda$ proves the exterior limit in
\eqref{eq:alltime-regions}. The coefficient and spectral solution
have already been fixed; $C_2$ and the eventual time threshold may
depend on the datum.

For the interior limit, Lemma~\ref{lem:comparison} gives
$u(1,0)>0$. Choose $\beta\in(0,1]$ such that
$\beta\delta_0(n)\leq u(1,n)$ for every $n\in\Z$, and let
$v$ be the solution with datum $\beta\delta_0$. Fix
$0<c<w<c_*$. By Proposition~\ref{prop:interior-spread},
\[
 \inf_{0\leq n\leq ws}v(s,n)\to1
 \text{ as }s\to\infty.
\]
Comparison gives $u(t,n)\geq v(t-1,n)$ for $t\geq1$ and
$n\in\Z$. Since $ct\leq w(t-1)$ for every sufficiently large
$t$, this proves the interior limit in \eqref{eq:alltime-regions}.

Given $\delta,c,R$ as in the theorem, choose $T$ so that the
interior infimum is at least $1-\delta$ and the exterior supremum
is less than $\delta$ for every $t\geq T$. The superlevel set of
each $\eta\in I_\delta$ then contains $\lfloor ct\rfloor$ and
is contained in
$\{n\in\Z:n<\lceil c_*t-R\log(t+2)\rceil\}$.
This proves \eqref{eq:alltime-level-interval}, with a common threshold
for all these levels. Taking $R=0$ gives
\[
 \limsup_{t\to\infty}\sup_{\eta\in I_\delta}
       \left|X_\eta(t)/t-c_*\right|\leq c_*-c
 \text{ for }0<c<c_*.
\]
Letting $c\uparrow c_*$ proves the first limit in
\eqref{eq:continuous-full-limit}. For arbitrary $R\geq0$, the
strict inequality
$\lceil c_*t-R\log(t+2)\rceil-1<c_*t-R\log(t+2)$
shows that the supremum in its second limit is less than $-R$
for all sufficiently large $t$. This proves that limit as well.

It remains to verify nonconstancy. A constant potential has a unique
normalised right-decaying solution above its spectral top, and the
consecutive ratios of that solution are constant, as follows from the
characteristic equation. In the present construction the ratios are
$e^{-\lambda-\epsilon h(n\alpha)}$. Their constancy would, by
density of the irrational orbit and continuity, make $h$ constant.
Lemma~\ref{lem:all-length-sums} gives a nonconstant $h$, so $V$ is
nonconstant. Moreover, an integer period $p$ of $V(n\alpha)$ would
give $V(\theta+p\alpha)=V(\theta)$ for every $\theta\in\T$.
For $p\ne0$, density of the rotation by $p\alpha$ would again
make $V$ constant. Hence its lattice sequence has only the period
$p=0$. Finally, Lemma~\ref{lem:minimizer} gives the strict endpoint
inequality used in the front existence assertion.
\end{proof}

\begin{proof}[The case $\Omega(t)=\log(t+2)$ in Theorem~\ref{thm:analytic}]
Fix $\lambda=\lambda_0$. Applying Lemma~\ref{lem:analytic-sums}
with the prescribed strip width $r$ and $F(x)=\log(x+2)$ gives
$\alpha$, $h$ and $N_k$, with $\|h\|_r\leq1$. Choose
$\epsilon>0$ so small that \eqref{eq:eps-basic} holds and
\[
 2\lambda\epsilon\cosh(\lambda+\epsilon)
       +2\epsilon e^\epsilon\cosh\lambda
       <\min\{\varepsilon_0,a_0/2\}.
\]
Define the coefficient by \eqref{eq:prescribed-sigma} and
\eqref{eq:V-calibration}. Lemmas~\ref{lem:calibration} and
\ref{lem:analytic-calibration} give positivity, the required analytic
norm bound and the unique interior minimiser. At phase zero,
$\chi(N_k)=\epsilon H(N_k;0)$ satisfies \eqref{eq:large-chi}.
With $t_k=(\lambda N_k+\chi(N_k)/2)/E_*$,
Proposition~\ref{prop:large-sum-delay} yields
\begin{equation}\label{eq:main-delay}
 \frac{\cstar t_k-N_k}{\log(t_k+2)}\to\infty,
 \qquad
 \sup_{n\geq N_k}u(t_k,n)\to0
 \text{ as }k\to\infty.
\end{equation}
The construction of $V$, $N_k$ and $t_k$ precedes the choice of
the datum and the level.

Fix $\delta\in(0,1/2)$. For all sufficiently large $k$, the
second expression in \eqref{eq:main-delay} is less than $\delta$,
and therefore $X_\eta(t_k)\leq N_k-1$ for every
$\eta\in I_\delta$. The first expression then proves
\eqref{eq:liminf}, with the supremum over levels inside the limit
inferior. By Proposition~\ref{prop:interior-spread}, both
$X_\delta(t)/t$ and $X_{1-\delta}(t)/t$ tend to $c_*$.
Equation \eqref{eq:level-order} now proves
\eqref{eq:analytic-first-order}.

To obtain the explicit interval, fix $c\in(0,c_*)$, $R\geq0$
and $T_0\geq1$. The single-site comparison in the preceding proof
gives $u(t,\lfloor ct\rfloor)\geq1-\delta$ for every sufficiently
large $t$. Choose $k$ so large that this estimate holds at
$t_k\geq T_0$, that the exterior supremum in
\eqref{eq:main-delay} is less than $\delta$, and that
$c_*t_k-N_k>R\log(t_k+2)$. These three inequalities give
\eqref{eq:analytic-level-interval} at $t=t_k$ for all
$\eta\in I_\delta$. Nonconstancy follows from the ratio argument
in the proof of Theorem~\ref{thm:continuous}, applied to the
nonconstant analytic function supplied by
Lemma~\ref{lem:analytic-sums}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:arrival-main}]
For either coefficient, write
$S_{E_*}(n;0)=\lambda_0n+\chi(n)$ for $n\in\Z$, and choose
$C_1>0$ with $u_0\leq C_1\phi_{E_*}(\cdot;0)$.
Lemma~\ref{lem:level-finite} gives finite first arrival times.
For $n\geq J$, continuity at the first arrival and
Lemma~\ref{lem:spectral-super} give
\begin{equation}\label{eq:arrival-excess-full-n}
 \tau_\eta(n)-\frac n{\cstar}
 \geq\frac{\chi(n)-\log(C_1/\eta)}{E_*}
 \text{ for }\eta\in(0,1).
\end{equation}
Fix $\delta\in(0,1/2)$. Since
$\log(C_1/\eta)\leq\log(C_1/\delta)$ for
$\eta\in I_\delta$, equation \eqref{eq:arrival-excess-full-n}
gives the same lower bound for the infimum of its left-hand side over
$I_\delta$, after replacing the logarithmic constant by
$\log(C_1/\delta)$. Consequently
\eqref{eq:constructed-full-phase-growth} proves
\eqref{eq:continuous-arrival-limit}. In the analytic construction,
the same inequality at the lengths of Lemma~\ref{lem:analytic-sums}
proves \eqref{eq:arrival-delay}. The estimate is uniform over the
levels before either limit is taken.

In both cases $\chi(n)=o(n)$, so
\eqref{eq:arrival-excess-full-n} gives the lower first-order bound
uniformly over $I_\delta$. For the upper bound, fix
$c\in(0,c_*)$. The single-site comparison at time one gives
$u(t,n)\geq1-\delta$ for $0\leq n\leq ct$ and all sufficiently
large $t$. Taking $t=n/c$ gives
$\tau_\eta(n)\leq n/c$ for every $\eta\in I_\delta$ and all
sufficiently large $n$. Letting $c\uparrow c_*$ and combining
the two bounds proves \eqref{eq:arrival-first-order-uniform}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:profile-main}]
For the continuous coefficient, choose $R>\max\{\kappa,0\}$ and
define $n_R(t)=\lceil c_*t-R\log(t+2)\rceil$ for all sufficiently
large $t$. Then $n_R(t)\geq0$, and
Theorem~\ref{thm:continuous} gives $u(t,n_R(t))\to0$. At these
sites, the first argument of $W$ satisfies
\[
 n_R(t)-c_*t+\kappa\log t+\zeta(t)
       =-(R-\kappa)\log(t+2)+O(1)\to-\infty
 \text{ as }t\to\infty.
\]
The uniform limit in \eqref{eq:W-rear} therefore makes the value of
$W$ tend to one along these sites through all sufficiently large real
times. Since both functions take values in $[0,1]$, their supremum
difference tends to one. This proves
\eqref{eq:continuous-profile-error} and \eqref{eq:no-profile} for
the continuous coefficient.

For the analytic coefficient, use the sites and times in
\eqref{eq:main-delay}. That equation gives $u(t_k,N_k)\to0$ and
$N_k-c_*t_k+\kappa\log t_k+\zeta(t_k)\to-\infty$.
By \eqref{eq:W-rear}, the corresponding values of $W$ tend to one.
Since both $u$ and $W$ take values in $[0,1]$, these limits prove
\eqref{eq:no-profile}.
\end{proof}

\begin{proposition}\label{prop:front-lower-speed}
Assume $\min V>0$ and that $E/\mu_V(E)$ has an interior minimiser.
If $w$ is an entire logistic solution satisfying
\eqref{eq:intro-front-definition}, then
\begin{equation}\label{eq:front-lower-speed}
 \liminf_{h\to\infty}\inf_{s\in\R}
       \frac{N(s+h)-N(s)}h\geq c_*.
\end{equation}
In particular, every average speed of such a front is at least $c_*$.
\end{proposition}

\begin{proof}
By \eqref{eq:intro-front-definition}, there is an integer $L\geq1$
such that $w(s,n)\geq1/2$ for $n\leq N(s)-L$ and
$w(s,n)\leq1/4$ for $n\geq N(s)+L$, uniformly for
$s\in\R$. Fix $c\in(0,c_*)$. At time $s$, compare $w(s,\cdot)$ with the initial sequence
$\tfrac12\mathbf1_{\{M\}}$, where $M=N(s)-L$.
Translation by $M$ replaces the phase $\theta$ by $\theta+M\alpha$.
Proposition~\ref{prop:interior-spread} supplies a time $T_c$,
uniform in this phase and in $s$, after which the single-site solution
is at least $3/4$ at $\lfloor ch\rfloor$. By comparison,
\[
 w(s+h,M+\lfloor ch\rfloor)\geq3/4
 \text{ for }s\in\R,\ h\geq T_c.
\]
The upper bound $w\leq1/4$ on the forward tail consequently gives
\[
 N(s+h)-N(s)>\lfloor ch\rfloor-2L
 \text{ for }s\in\R,\ h\geq T_c.
\]
Divide by $h$, take the lower limit as $h\to\infty$, and then
let $c\uparrow c_*$. This proves \eqref{eq:front-lower-speed}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:fronts-coexist}]
Lemmas~\ref{lem:calibration} and \ref{lem:minimizer} give
\eqref{eq:coexist-range} for both constructions. The hypotheses of
\cite[Theorem~1.1]{LWWZ} hold: $V$ is positive and continuous on
the torus, the frequency is irrational, and the speed infimum lies
strictly below its endpoint limit. Lemma~\ref{lem:lyapunov}
identifies $\mu_V$ with the Lyapunov exponent in that theorem.
Its first two assertions give the noncritical almost-periodic fronts
and the critical generalised transition front. The lower bound for
every average front speed also follows from
Proposition~\ref{prop:front-lower-speed}.

For the analytic conclusion, choose the nondecreasing scale
$\widetilde\Omega\geq1$ from
Remark~\ref{cor:arbitrary-sublinear-scale}. Apply
Lemma~\ref{lem:analytic-sums} with
\[
 F(x)=\widetilde\Omega(C_1x)+\log(x+2)
 \quad\text{for }x\geq1,
\]
where $C_1=\max\{1,2/\sinh(\lambda_0/2)\}$ is the constant used
below in \eqref{eq:rate-scaling-constant}. Retain the resulting
frequency $\alpha$, function $h$ and integers $N_k$. The proof of
\cite[Corollary~5.5]{LWWZ} gives a positive analytic norm threshold,
depending only on the strip width, under which the Lyapunov exponent
vanishes at the spectral top and is continuous there. By
\eqref{eq:analytic-V-bound}, we may choose the amplitude
$\epsilon>0$ to satisfy this threshold for $V-a_0$, together with
the positivity and norm requirements already imposed. Changing the
torus convention from $\R/\Z$ to $\R/(2\pi\Z)$ rescales the strip
width by a fixed factor.

With this amplitude fixed, define $B,D,E_*,V$ by
\eqref{eq:prescribed-sigma}, \eqref{eq:d-def} and
\eqref{eq:V-calibration}. The cited spectral conclusion applies to
$V-a_0$. By \eqref{eq:shift-spectral}, its vanishing endpoint
exponent transfers to $V$. Since
$\lambda_1(V)\geq\min V>0$, this proves
\eqref{eq:coexist-zero-edge}. Applying
\cite[Theorem~1.1]{LWWZ} to the positive coefficient $V$ now
gives fronts for every $c>c_*$.

The values $E_*$, $c_*$ and $t_k$ are computed using this final
amplitude. The fixed integers $N_k$ still satisfy
$\chi(N_k)=\epsilon H(N_k;0)$ and \eqref{eq:large-chi}.
Thus Proposition~\ref{prop:large-sum-delay}, with
$t_k=(\lambda_0N_k+\chi(N_k)/2)/E_*$, proves
\eqref{eq:main-delay} for this same coefficient and for every datum
satisfying \eqref{eq:data}. The prescribed-scale estimates proved below for
Theorem~\ref{prop:any-rate} apply to this choice of scale and amplitude,
since the amplitude is positive and fixed.
\end{proof}

\begin{corollary}\label{cor:no-loglog}
For either coefficient in parts~\textup{(i)} and~\textup{(ii)} of Theorem~\ref{prop:any-rate}, every solution with datum
satisfying \eqref{eq:data}, every $\eta\in(0,1)$ and every
$\kappa,\beta\in\R$ satisfy
\[
 \limsup_{t\to\infty}
 \left|X_\eta(t)-\cstar t+\kappa\log t-\beta\log\log t\right|
 =\infty.
\]
\end{corollary}

\begin{proof}
Choose $\delta\in(0,1/2)$ so that $\eta\in I_\delta$.
Equation \eqref{eq:continuous-full-limit} in the continuous case,
and \eqref{eq:liminf} in the analytic case, provide times
$t_k\to\infty$ for which
$(X_\eta(t_k)-c_*t_k)/\log t_k\to-\infty$.
Since $\log\log t/\log t\to0$, adding
$\kappa-\beta\log\log t_k/\log t_k$ preserves this limit.
The absolute value in the statement therefore tends to infinity
along these times.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:any-rate} for nondecreasing scales]
Assume first that $\Omega:[1,\infty)\to[1,\infty)$ is nondecreasing.
The reduction in Remark~\ref{cor:arbitrary-sublinear-scale} then gives
the conclusion for every positive sublinear scale.
Fix $\lambda=\lambda_0$ and choose $\epsilon>0$ so small that
\eqref{eq:eps-basic} and the desired norm tolerance hold. In
particular, $\epsilon<\lambda/2$. For every possible choice of
$h$ with norm at most one, \eqref{eq:E-bounds} gives
$E_*\geq2\lambda\sinh(\lambda/2)$ and
$c_*\geq2\sinh(\lambda/2)$. Define
\begin{equation}\label{eq:rate-scaling-constant}
 C_1=\max\{1,2/\sinh(\lambda/2)\},\qquad
 F(x)=\Omega(C_1x)+\log(x+2)
 \text{ for }x\geq1.
\end{equation}
Then $F$ is nondecreasing and satisfies \eqref{eq:F}.

For the continuous construction, apply
Lemma~\ref{lem:all-length-sums} to this $F$, and construct $V$ from
the resulting $h$ by Lemma~\ref{lem:calibration}. The function
$\chi(n)=\epsilon H(n;0)$ then satisfies
$\chi(n)/F(n)\to\infty$ as $n\to\infty$ through the positive
integers. Fix $R\geq0$ and set
$n_R(t)=\lceil c_*t-R\Omega(t)\rceil$ for all sufficiently
large $t$. Since $\Omega(t)=o(t)$, one has
$n_R(t)\geq c_*t/2$ and $t\leq C_1n_R(t)$ at these times.
Monotonicity of $\Omega$ therefore gives
\[
 \Omega(t)\leq\Omega(C_1n_R(t))\leq F(n_R(t))
 \text{ for all sufficiently large }t.
\]
Choose $C_2>0$ with $u_0\leq C_2\phi_{E_*}(\cdot;0)$.
The spectral solution is strictly decreasing, so
Lemma~\ref{lem:spectral-super} gives
\[
 \sup_{n\geq n_R(t)}u(t,n)
 \leq C_2\exp\big(\lambda R\Omega(t)-\chi(n_R(t))\big)\to0
 \text{ as }t\to\infty.
\]
Indeed, $\chi(n_R(t))/F(n_R(t))\to\infty$ and
$F(n_R(t))\geq\log(n_R(t)+2)\to\infty$. This proves
\eqref{eq:any-rate-full-tail}. For $\eta\in I_\delta$, the
last bound is less than $\delta$ at every sufficiently large time,
so $X_\eta(t)<c_*t-R\Omega(t)$ uniformly over those levels.
Letting $R$ be arbitrary proves \eqref{eq:any-rate-full-limit}.
The logarithmic term in $F$ also gives the growth required in
Theorem~\ref{thm:continuous}, and the interior spreading estimates
apply to the calibrated coefficient as before.

For the analytic construction, use Lemma~\ref{lem:analytic-sums}
with the same $F$ and define $t_k$ by \eqref{eq:times}. The bound
$|\chi(N)|\leq\epsilon N$ and \eqref{eq:E-bounds} imply
\[
 t_k\leq\frac{\lambda+\epsilon/2}
                  {2\lambda\sinh(\lambda/2)}N_k
       \leq C_1N_k
 \text{ for all sufficiently large }k.
\]
Moreover, $\chi(N_k)\geq\epsilon k^2F(N_k)/4$.
By Proposition~\ref{prop:large-sum-delay},
$X_\eta(t_k)\leq N_k-1$ for all sufficiently large $k$.
Consequently,
\[
 \frac{c_*t_k-X_\eta(t_k)}{\Omega(t_k)}
 \geq\frac{\chi(N_k)}{2\lambda\Omega(C_1N_k)}
 \geq\frac{\epsilon k^2}{8\lambda}
 \text{ for all sufficiently large }k.
\]
This proves \eqref{eq:any-rate}. The calibration preserves the
prescribed strip and norm requirements, and the logarithmic term
in $F$ preserves the conclusions of Theorem~\ref{thm:analytic}.
Both constructions select their coefficient before the initial datum
or level is fixed.
\end{proof}

\begin{remark}\label{rem:no-rate-assertion}
For any prescribed $\gamma\in(0,1)$, one may take
$\Omega(t)=t^\gamma$. The resulting continuous coefficient satisfies
$(c_*t-X_\eta(t))/t^\gamma\to\infty$ through all sufficiently
large real times, together with $X_\eta(t)/t\to c_*$. For the
analytic coefficient, the same quotient tends to infinity along a
sequence of times. In each statement, the coefficient is chosen for
the specified function $\Omega$.
\end{remark}

\begin{proposition}\label{prop:general-kpp-delays}
Fix a coefficient $V$ from Theorem~\ref{thm:continuous} or
Theorem~\ref{thm:analytic}, with its frequency
and phase zero. Let $f:\T\times[0,1]\to\R$ belong to
$C(\T;C^2([0,1]))$ and satisfy
\begin{equation}\label{eq:general-kpp-assumptions}
 \begin{gathered}
 f(\theta,0)=f(\theta,1)=0,\qquad
 \partial_u f(\theta,0)=V(\theta)>0,\qquad
 \partial_u f(\theta,1)<0
 \text{ for }\theta\in\T,\\
 0<f(\theta,u)\leq V(\theta)u
 \text{ for }\theta\in\T,\ 0<u<1.
 \end{gathered}
\end{equation}
Let $u$ solve
\begin{equation}\label{eq:general-kpp-equation}
 \partial_t u(t,n)=\Delta u(t,n)+f(n\alpha,u(t,n)),\qquad
 u(0,n)=u_0(n)
 \text{ for }t\geq0,\ n\in\Z,
\end{equation}
with datum satisfying \eqref{eq:data}. Then the corresponding
Cauchy conclusions of parts~\textup{(i)} and~\textup{(ii)} of Theorem~\ref{prop:any-rate} hold. In the continuous case, these include
\eqref{eq:alltime-regions}--\eqref{eq:continuous-full-limit},
\eqref{eq:continuous-arrival-limit} and the full-time conclusion
of Corollary~\ref{cor:profile-main}. In the analytic case, they
include \eqref{eq:main-delay}, \eqref{eq:liminf},
\eqref{eq:arrival-delay} and \eqref{eq:no-profile}, with the same
sites and times as for the logistic equation. In both cases,
$X_\eta(t)/t\to c_*$ as $t\to\infty$ for $\eta\in(0,1)$.
\end{proposition}

\begin{proof}
The regularity of $f$ gives a common Lipschitz constant on $[0,1]$.
The proof of Lemma~\ref{lem:comparison} therefore gives a unique
global solution with values in $[0,1]$. By Taylor's formula at
zero and compactness of the phase space, there is $C_1\geq1$ such
that
\begin{equation}\label{eq:general-kpp-quadratic}
 V(\theta)u-C_1u^2\leq f(\theta,u)\leq V(\theta)u
 \text{ for }\theta\in\T,\ 0\leq u\leq1.
\end{equation}
The quotient $f(\theta,u)/(u(1-u))$ extends continuously to
$\T\times[0,1]$, with endpoint values $V(\theta)$ and
$-\partial_u f(\theta,1)$. All of these values are strictly
positive by \eqref{eq:general-kpp-assumptions}. Its minimum is
therefore a number $C_2>0$, and
$f(\theta,u)\geq C_2u(1-u)$ on $\T\times[0,1]$.
Comparison with this constant-coefficient logistic equation proves
local invasion and the uniform amplification used in
Proposition~\ref{prop:interior-spread}.

The linearized operator is unchanged. For the small linear
subsolution in \eqref{eq:small-linear-subsolution}, the residual
in the present equation is at most
$-\kappa z_\theta+C_1z_\theta^2$, by
\eqref{eq:general-kpp-quadratic}. Choose its fixed initial
amplitude so that $z_\theta\leq\min\{1/2,\kappa/C_1\}$
throughout each block. The factor $e^{-a_+T_{\mathrm{max}}}$
used in the proof of Proposition~\ref{prop:interior-spread} makes
this choice uniform in the phase. The same comparison and induction
then propagate a fixed positive value. Positivity of $f$ gives the
one-unit heat comparison, and the amplification just proved raises
that value to every fixed level below one. Thus the lower spreading
estimate follows from the proof of
Proposition~\ref{prop:interior-spread}.

For the upper estimate, the bounded function
$\min\{1,C_3e^{Et}\phi_E(n)\}$ is a supersolution by the proof
of Lemma~\ref{lem:spectral-super}. At sites where it is below one,
use $f(\theta,u)\leq V(\theta)u$; at sites where it equals one,
use $f(\theta,1)=0$ and its nonpositive discrete Laplacian.
The resulting spectral bound proves the upper spreading estimate.
It also allows Proposition~\ref{prop:alltime-spectral-delay} to
be applied to the continuous coefficient with its same $S_{E_*}$.
For the analytic coefficient,
Proposition~\ref{prop:large-sum-delay} applies with the same
$S_{E_*}$, $N_k$ and $t_k$. Combining these estimates with the
lower spreading estimate and the preceding proofs for first arrivals
and profile differences proves all the stated conclusions.
\end{proof}

\begin{samepage}
\subsection{Phase sets and prescribed scales}

For each irrational $\alpha$, each compact set $\mathcal P_0$
constructed below, and each integer $L\geq0$, recall from
\eqref{eq:large-phase-sets-definition} that
$\mathcal P_L=\bigcup_{k=-L}^{L}(\mathcal P_0+k\alpha)$ and
$\mathcal P=\bigcup_{k\in\Z}(\mathcal P_0+k\alpha)$.

\begin{lemma}\label{lem:large-phase-cantor}
Let $q_0=1$, and let $(q_j)_{j\geq1}$ be positive integers such that
\begin{equation}\label{eq:large-phase-frequency-growth}
 \begin{gathered}
 q_{j-1}\mid q_j,\qquad
 \frac{q_j}{q_{j-1}}\geq384\pi
 \quad\text{for integers }j\geq1,\\
 \frac{\log q_j}{j}\longrightarrow\infty
 \quad\text{as }j\to\infty.
 \end{gathered}
\end{equation}
There is a compact set $\mathcal P_0\subset\T$ such that
\begin{equation}\label{eq:large-phase-cantor-properties}
 \begin{gathered}
 0\in \mathcal P_0,\qquad \mathcal P_0=-\mathcal P_0,\qquad |\mathcal P_0|=0,\qquad
 \dim_{\mathrm H}\mathcal P_0=1,\\
 \dist(q_j\theta,\Z)\leq\frac1{96\pi}
 \text{ for }\theta\in \mathcal P_0,\ j\geq1.
 \end{gathered}
\end{equation}
For every irrational $\alpha$, the set $\mathcal P$ is dense,
has Lebesgue measure zero, and has Hausdorff dimension one.
\end{lemma}
\end{samepage}

\begin{proof}
Put $C_1=1/(96\pi)$. Identify $[-C_1,C_1]\subset\R$ isometrically
with its image under the quotient map $\R\to\T$; the same notation
will denote each subset before and after this identification.
Let $\mathcal J_0=\{[-C_1,C_1]\}$. Inductively, let $\mathcal J_j$ consist
of every closed interval
\[
 \left[\frac{k-C_1}{q_j},\frac{k+C_1}{q_j}\right]
 \text{ for }k\in\Z
\]
that is contained in an interval of $\mathcal J_{j-1}$. Define
\begin{equation}\label{eq:large-phase-cantor-construction}
 \mathcal P_0=\bigcap_{j=0}^{\infty}\bigcup_{J\in\mathcal J_j}J.
\end{equation}
The intervals at any fixed generation are disjoint. Divisibility in
\eqref{eq:large-phase-frequency-growth} shows that each interval of
$\mathcal J_{j-1}$ contains exactly
\begin{equation}\label{eq:large-phase-child-count}
 m_j=2\left\lfloor C_1\left(\frac{q_j}{q_{j-1}}-1\right)\right\rfloor+1
 \text{ intervals of }\mathcal J_j.
\end{equation}
Indeed, after multiplying a parent interval by $q_j$, its centre is an
integer and its radius is $C_1 q_j/q_{j-1}$. A child centre can have any
integer displacement whose absolute value is at most
$C_1(q_j/q_{j-1}-1)$. It follows from
\eqref{eq:large-phase-frequency-growth} that
\begin{equation}\label{eq:large-phase-child-bounds}
 C_1\frac{q_j}{q_{j-1}}\leq m_j
 \leq3C_1\frac{q_j}{q_{j-1}}
 \text{ for }j\geq1.
\end{equation}
In particular, every interval has at least two children. The construction
is symmetric and retains the interval centred at zero at every generation.
Thus $\mathcal P_0$ is nonempty and compact, $\mathcal P_0=-\mathcal P_0$, and $0\in \mathcal P_0$. Membership
in the intervals of $\mathcal J_j$ proves the last assertion in
\eqref{eq:large-phase-cantor-properties}.

Put $\Pi_0=1$ and $\Pi_j=\prod_{i=1}^j m_i$ for $j\geq1$. By
\eqref{eq:large-phase-child-bounds},
\begin{equation}\label{eq:large-phase-products}
 C_1^j q_j\leq \Pi_j\leq(3C_1)^j q_j
 \text{ for }j\geq1.
\end{equation}
The union at generation $j$ has length $2C_1\Pi_j/q_j$, which is at most
$2C_1(3C_1)^j$. Since $3C_1<1$, equation
\eqref{eq:large-phase-cantor-construction} gives $|\mathcal P_0|=0$.

Assign each interval of $\mathcal J_j$ the mass $\Pi_j^{-1}$, dividing
each parent's mass equally among its children. These consistent
assignments define a probability measure $\nu$ supported on $\mathcal P_0$.
For example, take the product probability measure on the successive
finite choices of children and map each infinite sequence to the unique
point in its nested intervals; uniqueness follows from $q_j\to\infty$.
Let $I\subset\R$ be an interval of length $r\in(0,1)$, and choose
$j\geq1$ such that $q_j^{-1}\leq r<q_{j-1}^{-1}$. The centres of
the intervals in $\mathcal J_j$ belong to $q_j^{-1}\Z$. Hence $I$
meets at most $q_jr+2\leq3q_jr$ of them. In view of
\eqref{eq:large-phase-products},
\begin{equation}\label{eq:large-phase-mass-bound}
 \nu(I)\leq3C_1^{-j}r
 \text{ for }q_j^{-1}\leq r<q_{j-1}^{-1}.
\end{equation}
Fix $s\in(0,1)$. By the last condition in
\eqref{eq:large-phase-frequency-growth},
$C_1^{-j}q_{j-1}^{-(1-s)}$ is bounded in $j$. Since
$r^{1-s}\leq q_{j-1}^{-(1-s)}$ on the range in
\eqref{eq:large-phase-mass-bound}, there is $C_2(s)>0$ such that
$\nu(I)\leq C_2(s)|I|^s$ for every interval of length less than one.
Consequently, every countable cover of $\mathcal P_0$ by such intervals satisfies
$1\leq C_2(s)\sum |I|^s$. This is the defining lower bound for positive
$s$-dimensional Hausdorff content, so $\dim_{\mathrm H}\mathcal P_0\geq s$.
Letting $s\uparrow1$ gives $\dim_{\mathrm H}\mathcal P_0=1$.

Finally, $\mathcal P$ contains the dense orbit of zero.
It is a countable union of translates of $\mathcal P_0$, so its measure is zero.
It contains $\mathcal P_0$ and lies in $\T$, which proves that its Hausdorff
dimension is one.
\end{proof}

\begin{lemma}\label{lem:large-phase-continuous-sums}
Let $\alpha$ be irrational, and let $F:[1,\infty)\to[1,\infty)$ be
nondecreasing with $F(x)/x\to0$. The function $h$ in
Lemma~\ref{lem:even-all-length-sums} can be chosen together with a
compact set $\mathcal P_0$ satisfying \eqref{eq:large-phase-cantor-properties}
so that
\begin{equation}\label{eq:large-phase-continuous-growth}
 \lim_{N\to\infty}\inf_{\theta\in \mathcal P_L}
 \frac{\min\{H(N;\theta),-H(-N;\theta)\}}{F(N)}=\infty
 \text{ for every integer }L\geq0.
\end{equation}
The limit is taken through positive integers.
\end{lemma}

\begin{proof}
Put $C_1=1/(96\pi)$.
Retain $b_j=2^{-j}$, $\delta_j=\dist(q_j\alpha,\Z)$,
$L_j=(8\delta_j)^{-1}$ and $M_{j-1}$ from
\eqref{eq:even-all-length-scales}. In addition to
\eqref{eq:large-phase-frequency-growth}, impose
\begin{equation}\label{eq:large-phase-continuous-choices}
 \begin{gathered}
 0<\delta_j<1/32,\qquad L_j>4L_{j-1}\text{ for }j\geq2,\\
 L_j\geq12M_{j-1}/b_j,\qquad
 b_jx\geq16(j+1)^2F(x)\text{ for every }x\geq L_j,\\
 q_j\geq e^{j^2}\text{ for }j\geq1.
 \end{gathered}
\end{equation}
These conditions can be met recursively. At step $j$, multiples
$q=q_{j-1}\ell$ have arbitrarily small positive
$\dist(q\alpha,\Z)$ at arbitrarily large $\ell$, because
$q_{j-1}\alpha$ is irrational. The assumption $F(x)/x\to0$ supplies
the required threshold for the second line of
\eqref{eq:large-phase-continuous-choices}. Increasing the chosen multiple
therefore enforces the divisibility, growth and approximation conditions
at the same step.

Define $h$ by \eqref{eq:even-all-length-function}, and obtain $\mathcal P_0$ from
Lemma~\ref{lem:large-phase-cantor}. For $\theta\in \mathcal P_0$, choose
$\zeta_i\in[-C_1,C_1]$ congruent to $q_i\theta$ modulo one. If
$L_j\leq N<L_{j+1}$, the indices $i<j$ contribute at least
$-M_{j-1}$ to $H(N;\theta)$, by the geometric-sum estimate. For
$i=j$, the Lipschitz bound for cosine and
Lemma~\ref{lem:cosine-sum-lower} give
\begin{equation}\label{eq:large-phase-current-mode}
 \sum_{m=0}^{N-1}\cos(2\pi\zeta_j+2\pi m q_j\alpha)
 \geq-\frac N3-2\pi C_1N=-\frac{17N}{48}
 \text{ for }\theta\in \mathcal P_0.
\end{equation}
The estimate applies to either sign of the representative of
$q_j\alpha$ modulo one, since the unshifted cosine is even.
For $i\geq j+1$ and $0\leq m<N$, one has $m\delta_i<1/8$.
Thus the corresponding angle has a representative of absolute value
at most $\pi/4+2\pi C_1<\pi/3$, and each of these cosine terms is
at least $1/2$. As $\sum_{i>j}b_i=b_j$, we deduce that
\begin{equation}\label{eq:large-phase-positive-sum}
 \begin{split}
 H(N;\theta)&\geq-M_{j-1}-\frac{17b_jN}{48}
                         +\frac{b_jN}{2}\\
 &\geq\frac{b_jN}{16}\geq(j+1)^2F(N)
 \text{ for }\theta\in \mathcal P_0,\ L_j\leq N<L_{j+1}.
 \end{split}
\end{equation}

Evenness of $h$ gives the identity
\begin{equation}\label{eq:large-phase-negative-sum}
 -H(-N;\theta)=H(N;-\theta)-h(-\theta)+h(-\theta+N\alpha)
 \text{ for }N\geq0,\ \theta\in\T.
\end{equation}
Since $\mathcal P_0=-\mathcal P_0$ and $\norm h_\infty\leq1$, equations
\eqref{eq:large-phase-positive-sum} and
\eqref{eq:large-phase-negative-sum} prove
\eqref{eq:large-phase-continuous-growth} for $L=0$.
For any integer $k$, the signed-sum identity gives
\begin{equation}\label{eq:large-phase-translation}
 |H(n;\theta+k\alpha)-H(n;\theta)|\leq2|k|
 \text{ for }n\in\Z,\ \theta\in\T.
\end{equation}
Subtracting $2L$ from the lower bounds already obtained proves the
claimed uniform limit on $\mathcal P_L$. Uniform sublinearity of $H$ and the
remaining properties of $h$ follow from the finite Fourier truncation
argument in Lemma~\ref{lem:even-all-length-sums}.
\end{proof}

\begin{lemma}\label{lem:large-phase-analytic-sums}
Let $r>0$, and let $F$ satisfy \eqref{eq:F}. In
Lemma~\ref{lem:analytic-sums}, the Liouville number $\alpha$, the
even function $h$, and the integers $N_j$ can be chosen together
with a compact set $\mathcal P_0$ satisfying
\eqref{eq:large-phase-cantor-properties} for the frequencies $Q_j$.
With $b_j$ as in \eqref{eq:alpha-construction}, they satisfy, for
every integer $L\geq0$,
\begin{equation}\label{eq:large-phase-analytic-growth}
 \min\{H(N_j;\theta),-H(-N_j;\theta)\}
 \geq\frac18 b_jN_j-2-2L
 \text{ for }\theta\in \mathcal P_L,\ j\geq1,
\end{equation}
where $b_jN_j\geq j^2F(N_j)$.
\end{lemma}

\begin{proof}
Impose $Q_j/Q_{j-1}\geq384\pi$, with $Q_0=1$, in the construction
of Lemma~\ref{lem:analytic-sums}. Its recursive choices allow this
additional condition. The requirement
$Q_{j+1}\geq Q_j^{j+2}$ already gives $\log Q_j/j\to\infty$.
Lemma~\ref{lem:large-phase-cantor} therefore provides $\mathcal P_0$.

Fix $\theta\in \mathcal P_0$. The indices $i<j$ contribute at least
$-M_{j-1}^*$ to $H(N_j;\theta)$, by
\eqref{eq:early-analytic}. For $i\geq j$ and $0\leq m<N_j$,
equations \eqref{eq:N-analytic} and \eqref{eq:delta-analytic} give
$m\delta_i\leq1/8$. As in the preceding proof, the phase restriction
$\dist(Q_i\theta,\Z)\leq1/(96\pi)$ makes every corresponding cosine
at least $1/2$. Consequently,
\[
 H(N_j;\theta)\geq-M_{j-1}^*+\tfrac12 b_jN_j
       \geq\tfrac14 b_jN_j
 \text{ for }\theta\in \mathcal P_0,\ j\geq1.
\]
Equations \eqref{eq:large-phase-negative-sum} and
\eqref{eq:large-phase-translation} give
\eqref{eq:large-phase-analytic-growth} uniformly on $\mathcal P_L$.
The inequality $b_jN_j\geq j^2F(N_j)$ is one of the recursive
conditions in \eqref{eq:choose-analytic}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:large-phase-delay}]
By Remark~\ref{cor:arbitrary-sublinear-scale}, it suffices to prove
the assertions for a nondecreasing scale
$\Omega:[1,\infty)\to[1,\infty)$. We assume this throughout the proof.

In the continuous case, use Lemma~\ref{lem:large-phase-continuous-sums}
with $F$ from \eqref{eq:bilateral-rate-choice}, and construct $V$ from
the resulting $h$ by Lemma~\ref{lem:calibration}. The coefficient $V$
and its minimiser satisfy \eqref{eq:bilateral-coefficient-properties}
and \eqref{eq:bilateral-critical-relations}. Set
\begin{equation}\label{eq:large-phase-minimum-sum}
 A(N)=\min_{\theta\in \mathcal P_0}H(N;\theta)
 \text{ for integers }N\geq0.
\end{equation}
Continuity and compactness make this minimum well defined. By
\eqref{eq:large-phase-positive-sum}, uniform sublinearity, and
$\norm h_\infty\leq1$, respectively,
\begin{equation}\label{eq:large-phase-minimum-properties}
 \begin{aligned}
 \frac{A(N)}{F(N)}&\longrightarrow\infty,\qquad A(N)=o(N)
       &&\text{as }N\to\infty,\\
 |A(N+1)-A(N)|&\leq1
       &&\text{for integers }N\geq0.
 \end{aligned}
\end{equation}
The last inequality follows by taking the minimum of
$H(N;\theta)-1\leq H(N+1;\theta)\leq H(N;\theta)+1$.

Fix $L$. The prescribed right spectral mode, the reflection identity
\eqref{eq:reflected-centered-sum}, and
\eqref{eq:large-phase-negative-sum}--\eqref{eq:large-phase-translation}
give a constant $C_2(L)>0$ such that
\begin{equation}\label{eq:large-phase-mode-upper}
 \phi_{E_*}^+(N;\theta),\ \phi_{E_*}^-(-N;\theta)
 \leq C_2(L)e^{-\lambda N-\epsilon A(N)}
 \text{ for }\theta\in \mathcal P_L,\ N\geq0.
\end{equation}
For each fixed $\theta\in\mathcal P_L$ and each nonzero
$u_0:\Z\to[0,1]$ with
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$,
spectral comparison gives a constant $C_3>0$ such that
\begin{equation}\label{eq:large-phase-summed-tail}
 \sum_{|n|\geq N}u(t,n;\theta)
 \leq C_3 e^{E_*t-\lambda N-\epsilon A(N)}
 \text{ for }t\geq0,\ N\geq1.
\end{equation}
Here the sum is geometric because the successive increments of
$\lambda N+\epsilon A(N)$ are at least $\lambda-\epsilon>0$,
by \eqref{eq:large-phase-minimum-properties}. If $u_0$ has fixed
finite support, continuity and positivity of the spectral modes on
that support bound $B_{E_*}^\pm(u_0;\theta)$ uniformly for
$\theta\in\T$. Hence $C_3$ can then be chosen uniformly on $\mathcal P_L$.

For fixed $R\geq0$, take
$N_R(t)=\lceil c_*t-R\Omega(t)\rceil$. As in
\eqref{eq:bilateral-rate-choice}, one has
$\Omega(t)\leq F(N_R(t))$ for all sufficiently large $t$.
Equation \eqref{eq:large-phase-summed-tail} and
$A(N)/F(N)\to\infty$ give a tail tending to zero at these integers.
Local invasion then places every superlevel set with level in
$I_\delta$ inside $[-N_R(t)+1,N_R(t)-1]\cap\Z$. This proves the
two edge limits and, by subtraction and counting, the diameter and
cardinality limits. The same tail estimate gives
$\mathcal M(t;\theta)\leq2N_R(t)-1+o(1)$; since $R$ is arbitrary,
it proves the asserted population delay. Comparison with a single-site
datum gives the interior invasion required for
$\mathcal M(t;\theta)/t\to2c_*$ and for the two first-order edge
limits.

At the first arrival at $\pm N$, the corresponding bound preceding
\eqref{eq:large-phase-summed-tail} gives
\[
 E_*\tau_\eta(\pm N;\theta)
 \geq\lambda N+\epsilon A(N)-C_4
 \text{ for sufficiently large }N,\ \eta\in I_\delta.
\]
Since $F(N)\geq\Omega(N)$, this proves the arrival delay. For each fixed
$u_0$ satisfying \eqref{eq:compact-data}, all constants and the
single-site lower invasion are uniform on $\mathcal P_L$.
This proves the uniformity assertions as well.

In the analytic case, use Lemma~\ref{lem:large-phase-analytic-sums}
with the same choice of $F$. Define
\begin{equation}\label{eq:large-phase-common-times}
 t_j=\frac{\lambda N_j+\epsilon b_jN_j/16}{E_*}
 \text{ for }j\geq1.
\end{equation}
These times depend only on the construction. They tend to infinity
and satisfy $t_j/N_j\to1/c_*$, because $b_j\to0$. Pass to a
subsequence along which the times are strictly increasing.
Fix an integer $L\geq0$, a phase
$\theta\in\mathcal P_L$, and a nonzero $u_0:\Z\to[0,1]$ with
$B_{E_*}^+(u_0;\theta)+B_{E_*}^-(u_0;\theta)<\infty$.
By \eqref{eq:large-phase-analytic-growth}, reflection, and spectral
comparison, there is $C_5>0$ such that
\[
 \sum_{|n|\geq N_j}u(t_j,n;\theta)
 \leq C_5\exp(-\epsilon b_jN_j/16)
 \text{ for }j\geq1.
\]
For each fixed nonzero finitely supported datum, $C_5$ can be chosen
uniformly for $\theta\in\mathcal P_L$.
The geometric summation uses the increments of the right mode at
$\theta$ and $-\theta$, together with the uniformly bounded Green
function ratio in \eqref{eq:reflected-centered-sum}.
The estimate remains valid after increasing $C_5$ to absorb the fixed
terms $2+2L$ in \eqref{eq:large-phase-analytic-growth}.

By \eqref{eq:large-phase-common-times},
$c_*t_j-N_j=\epsilon b_jN_j/(16\lambda)$. Moreover,
$b_jN_j\geq j^2F(N_j)$ and
$\Omega(t_j)\leq F(N_j)$ for all sufficiently large $j$.
The preceding tail estimate therefore proves all the subsequential
edge, diameter, cardinality and population conclusions. At the sites
$\pm N_j$, the first-arrival inequality has an additional term at
least $\epsilon b_jN_j/8-C_6$, so the arrival conclusion follows
as well. Theorem~\ref{thm:weighted-critical-data} and reflection
give the two first-order edge limits for every fixed phase in
$\mathcal P$. To obtain the population limit, fix
$0<c<c_*<d$. Uniform sublinearity of the critical spectral sums,
together with the two finite bounds $B_{E_*}^\pm$, gives an
exponentially decreasing bound on
$\sum_{|n|\geq dt}u(t,n;\theta)$. Proposition~\ref{prop:interior-spread}
and reflection give $\inf_{|n|\leq ct}u(t,n;\theta)\to1$.
Consequently,
\[
 2c\leq\liminf_{t\to\infty}\frac{\mathcal M(t;\theta)}t
 \leq\limsup_{t\to\infty}\frac{\mathcal M(t;\theta)}t\leq2d
 \text{ for }0<c<c_*<d.
\]
Letting $c\uparrow c_*$ and $d\downarrow c_*$ proves the
population limit. For each fixed $u_0$ satisfying
\eqref{eq:compact-data}, these estimates are uniform on each
$\mathcal P_L$. All choices of subsequences precede the choice of phase,
datum and level.
\end{proof}

\begin{remark}\label{rem:large-phase-literature-scope}
Fr\k{a}czek and Lema\'nczyk~\cite{FraczekLemanczyk} studied the
Hausdorff dimension of phase sets on which signed sums of continuous
functions over irrational rotations diverge in both directions.
Dymek~\cite{Dymek} constructed such sets of Hausdorff dimension one
for every irrational rotation. Lemmas~\ref{lem:large-phase-continuous-sums}
and \ref{lem:large-phase-analytic-sums} supply the quantitative lower
bounds used here, with a prescribed function $F$ and uniform estimates
on each $\mathcal P_L$.

For any continuous real $h$ with integral zero, Atkinson's recurrence
theorem~\cite{Atkinson} gives
\[
 \liminf_{N\to\infty}|H(N;\theta)|=0
 \text{ for Lebesgue-almost every }\theta\in\T.
\]
The theorem applies because irrational rotation preserves Lebesgue
measure and is ergodic. Thus the set of phases satisfying
$H(N;\theta)/F(N)\to\infty$ has measure zero for every $F\geq1$.
\end{remark}

\begin{lemma}\label{lem:sublinear-majorant}
Let $\Omega:[1,\infty)\to(0,\infty)$ satisfy
$\Omega(t)/t\to0$ as $t\to\infty$. There is a nondecreasing function
$\widetilde\Omega:[1,\infty)\to[1,\infty)$ such that
$\widetilde\Omega(t)/t\to0$ as $t\to\infty$ and
$\Omega(t)\leq\widetilde\Omega(t)$ for all sufficiently large $t$.
\end{lemma}

\begin{proof}
Choose $T\geq1$ so that $\Omega(s)\leq s$ for every $s\geq T$, and
define
\begin{equation}\label{eq:sublinear-majorant-definition}
 \widetilde\Omega(t)
   =1+\sup_{T\leq s\leq\max\{t,T\}}\Omega(s)
 \quad\text{for }t\geq1.
\end{equation}
The supremum is finite because $\Omega(s)\leq s$ on its defining
interval, and hence it is at most $\max\{t,T\}$.
By \eqref{eq:sublinear-majorant-definition}, the function
$\widetilde\Omega$ is nondecreasing, takes values in $[1,\infty)$,
and dominates $\Omega$ on $[T,\infty)$.

Fix $\varepsilon>0$, and choose $T_\varepsilon\geq T$ so that
$\Omega(s)\leq\varepsilon s$ for $s\geq T_\varepsilon$.
Set $C_1=\sup_{T\leq s\leq T_\varepsilon}\Omega(s)$.
Splitting the supremum in \eqref{eq:sublinear-majorant-definition}
at $T_\varepsilon$ gives
\[
 0\leq\frac{\widetilde\Omega(t)}t
 \leq\frac1t+\max\left\{\frac{C_1}t,\varepsilon\right\}
 \quad\text{for }t\geq T_\varepsilon.
\]
Taking the upper limit as $t\to\infty$ and then letting
$\varepsilon\downarrow0$ proves the asserted sublinearity.
\end{proof}

\begin{proof}[The scale reduction in Remark~\ref{cor:arbitrary-sublinear-scale}]
Apply Lemma~\ref{lem:sublinear-majorant}, and use the indicated
construction with $\widetilde\Omega$. Every quotient whose numerator
tends to positive infinity relative to $\widetilde\Omega$ also tends
to positive infinity relative to $\Omega$, because
$0<\Omega\leq\widetilde\Omega$ eventually. Moreover, for every
$R>0$,
\[
 \{n\in\Z:|n|\geq c_*t-R\Omega(t)\}
 \subset
 \{n\in\Z:|n|\geq c_*t-R\widetilde\Omega(t)\}
 \quad\text{for }t\geq T.
\]
The sums over the first set are therefore bounded by the sums over
the second. The corresponding one-sided inclusion gives the same
conclusion for Theorem~\ref{prop:any-rate}. All first-order
limits depend on the constructed coefficient and remain valid.
\end{proof}

\begin{lemma}\label{lem:sublinear-scale-envelope}
Let $D:[1,\infty)\to\R$ be locally bounded and satisfy
$D(t)/t\to0$. There is a nondecreasing function
$\Omega_D:[1,\infty)\to[1,\infty)$ such that
\begin{equation}\label{eq:sublinear-scale-envelope}
 \frac{\Omega_D(t)}t\longrightarrow0,\qquad
 \frac{|D(t)|}{\Omega_D(t)}\longrightarrow0
 \text{ as }t\to\infty.
\end{equation}
\end{lemma}

\begin{proof}
Define
\[
 A_D(t)=1+\sup_{1\leq s\leq t}|D(s)|,\qquad
 \Omega_D(t)=\sqrt{tA_D(t)}
 \text{ for }t\geq1.
\]
Local boundedness makes these quantities finite, and both are
nondecreasing. Given $\varepsilon>0$, choose $T_\varepsilon$ such
that $|D(s)|\leq\varepsilon s$ for $s\geq T_\varepsilon$.
Splitting the supremum at $T_\varepsilon$ gives
$A_D(t)\leq A_D(T_\varepsilon)+\varepsilon t$ for large $t$.
Hence $A_D(t)/t\to0$. It follows that
\[
 \frac{\Omega_D(t)}t=\sqrt{\frac{A_D(t)}t}\longrightarrow0,
 \qquad
 \frac{|D(t)|}{\Omega_D(t)}
 \leq\sqrt{\frac{A_D(t)}t}\longrightarrow0
 \text{ as }t\to\infty,
\]
which proves the claim.
\end{proof}

\begin{remark}\label{rem:prescribed-scale-quantifiers}
For a fixed coefficient, fixed datum and fixed level with
$X_\eta^+(t)/t\to c_*$, the function
$D(t)=c_*t-X_\eta^+(t)$ satisfies $|D(t)|\leq t$ for all
$t\geq T$, after increasing $T\geq1$. Define $D(t)=0$ on
$[1,T)$, so the extended function is locally bounded and sublinear.
Applying Lemma~\ref{lem:sublinear-scale-envelope}
gives a nondecreasing sublinear $\Omega_D$ for which
$|c_*t-X_\eta^+(t)|/\Omega_D(t)\to0$.
In the construction the prescribed function $\Omega$ is therefore
fixed before the coefficient $V$ is chosen. For each such $\Omega$,
the resulting solution has a delay larger than every constant
multiple of $\Omega$ while retaining the limit
$X_\eta^+(t)/t\to c_*$.
\end{remark}

\subsection{Phase translates and common scales}

\begin{lemma}\label{lem:orbit-spectral-sums}
Let $h\in C(\T)$, and define $H$ by \eqref{eq:phi-prescribed},
with the signed-sum convention for nonpositive integers.
For every $k,n\in\Z$,
\begin{equation}\label{eq:orbit-signed-sum}
 H(n;k\alpha)=H(n+k;0)-H(k;0),\qquad
 |H(n;k\alpha)-H(n;0)|\leq2|k|\norm h_\infty.
\end{equation}
Consequently, the function in Lemma~\ref{lem:all-length-sums} satisfies
\begin{equation}\label{eq:orbit-full-sum-growth}
 \lim_{n\to\infty}\frac{H(n;k\alpha)}{F(n)}=\infty
 \text{ for every fixed }k\in\Z.
\end{equation}
For the function in Lemma~\ref{lem:analytic-sums},
$H(N_j;k\alpha)/F(N_j)\to\infty$ as $j\to\infty$ for every fixed
$k\in\Z$.
\end{lemma}

\begin{proof}
The additivity of signed sums gives
$H(n+k;0)=H(k;0)+H(n;k\alpha)$ for all integer pairs $(n,k)$, which
proves the first identity in \eqref{eq:orbit-signed-sum}. The same
additivity gives
$H(n+k;0)-H(n;0)=H(k;n\alpha)$. Since
$|H(k;\vartheta)|\leq|k|\norm h_\infty$ for every phase $\vartheta$,
subtracting $H(k;0)$ proves the second assertion. As $F\geq1$, the
bounded difference in \eqref{eq:orbit-signed-sum} preserves divergence
of $H(n;0)/F(n)$, both through all integers and along the sequence
$N_j$. This proves the remaining conclusions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dense-phase-delays}\textup{(i)}]
For the prescribed-scale assertions, first use the nondecreasing
dominating scale $\widetilde\Omega\geq1$ from
Remark~\ref{cor:arbitrary-sublinear-scale}. The conclusions for the
original $\Omega$ follow by comparison. Write $\Omega$ for the
dominating scale in this proof.
Fix $k\in\Z$ and put $\theta=k\alpha$. Define
$u_{0,k}(m)=u_0(m-k)$ for $m\in\Z$, and let $v$ solve \eqref{eq:main} at
phase zero with this datum. A change of lattice index gives
\begin{equation}\label{eq:phase-solution-translation}
 u_{k\alpha}(t,n;u_0)=v(t,n+k),\qquad
 X_{\eta,k\alpha}(t;u_0)=X_{\eta,0}(t;u_{0,k})-k
\end{equation}
for $t\geq0$, $n\in\Z$, and $\eta\in(0,1)$. Indeed, the coefficient
at the site $n+k$ is $V((n+k)\alpha)$, and the translated initial value
is $u_{0,k}(n+k)=u_0(n)$. Uniqueness in Lemma~\ref{lem:comparison} proves
the first identity, and translation of the superlevel set proves the
second.

The datum $u_{0,k}$ satisfies \eqref{eq:data}. Applying the corresponding
phase-zero theorem and then \eqref{eq:phase-solution-translation}
gives the first-order speed and the level-set delay. The additive
constant $k$ is uniform in the level. Its quotient by $\Omega(t)$ has
absolute value at most $|k|$, because $\Omega\geq1$. It therefore
preserves the asserted limit $-\infty$. The logarithmic conclusion
\eqref{eq:dense-phase-log-delay} follows in the same way.

For the continuous exterior estimate, fix $R\geq0$. If
$n\geq c_*t-R\Omega(t)$ and $m=n+k$, then
\[
 m\geq c_*t-(R+|k|)\Omega(t)
 \text{ for }t\geq1.
\]
The phase-zero exterior estimate with $R+|k|$ therefore gives the
asserted limit for $u_{k\alpha}$. For the analytic coefficient, write
$\chi(n)=\epsilon H(n;0)$ and retain the lengths $N_j$ and times
$t_j=(\lambda_0N_j+\chi(N_j)/2)/E_*$ from the phase-zero construction.
By Lemma~\ref{lem:orbit-spectral-sums},
\[
 S_{E_*}(N_j;k\alpha)
 =\lambda_0N_j+\chi(N_j)+O_k(1)
 \text{ as }j\to\infty.
\]
The increments of this spectral sum belong to
$[\lambda_0-\epsilon,\lambda_0+\epsilon]$. Thus the spectral
supersolution and the preceding identity give
\[
 \sup_{n\geq N_j}u_{k\alpha}(t_j,n;u_0)
 \leq C_1\exp\big(-\chi(N_j)/2+C_2\big)\to0
 \text{ as }j\to\infty,
\]
where $C_1$ may depend on the datum and phase, and $C_2$ may depend on
$k$. This proves the same exterior estimate at the same lengths and
times. The index after which it holds may depend on $k$ and $u_0$.
Together with \eqref{eq:phase-solution-translation}, it proves all the
assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:prescribed-phase-delays}]
If $V$ is the phase-zero coefficient, define
$\widetilde V(\theta)=V(\theta-\theta_0)$ for $\theta\in\T$.
Translation preserves its real or analytic norm, positivity, spectral
maximum, and mean exponent. Since
$\widetilde V(\theta_0+k\alpha+n\alpha)=V((n+k)\alpha)$,
Part~\textup{(i)} of Theorem~\ref{thm:dense-phase-delays} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:all-sublinear-powers}]
Choose $\Omega(t)=1+t/\log(t+2)$ for $t\geq1$.
The function $\Omega$ is nondecreasing, is at least one, and satisfies
$\Omega(t)/t\to0$. The continuous arbitrary-rate conclusion
\eqref{eq:any-rate-full-limit} therefore gives the full-time limit with
denominator $\Omega(t)$. Its proof gives this limit uniformly on
$I_\delta$. In the analytic construction, the same choice in
\eqref{eq:rate-scaling-constant}, followed by
Lemma~\ref{lem:analytic-sums}, gives the corresponding limit along the
construction times $t_j$, uniformly on $I_\delta$. By
Theorem~\ref{thm:dense-phase-delays}\textup{(i)}, these conclusions hold at each
fixed phase in $\mathcal O_\alpha$.

Since $\Omega(t)/(t/\log(t+2))\to1$, we obtain
\eqref{eq:near-linear-continuous-delay} and
\eqref{eq:near-linear-analytic-delay}. For each fixed $0<\gamma<1$,
\[
 \frac{t/\log(t+2)}{t^\gamma}
 =\frac{t^{1-\gamma}}{\log(t+2)}\to\infty
 \text{ as }t\to\infty.
\]
Multiplication by this positive factor proves the assertions for every
sublinear power, with the coefficient and analytic sequence already
chosen. The first-order limits follow from the corresponding main
theorems and \eqref{eq:phase-solution-translation}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:r6-smooth-arithmetic-delays}]
We first construct a mean-zero function $h\in C^m(\T;\R)$
with $\|h\|_\infty\leq1$. For $q\in\N$, put
$\delta(q)=\dist(q\alpha,\Z)$ and
$N(q)=\lfloor(8\delta(q))^{-1}\rfloor$ when
$\delta(q)<1/16$. Along a sequence of integers $q\to\infty$ for which the expression in
\eqref{eq:r6-smooth-resonance-condition} tends to zero,
\begin{equation}\label{eq:r6-smooth-resonance-gain}
\frac{q^{-m}N(q)}{\log(N(q)+2)}\to\infty.
\end{equation}
Indeed, $N(q)\geq(16\delta(q))^{-1}$ for these small
divisors, and
$\log(N(q)+2)\leq\log(2+\delta(q)^{-1})$.

Choose strictly increasing integers $q_j$, and put
\begin{equation}\label{eq:r6-smooth-cosine-parameters}
\delta_j=\dist(q_j\alpha,\Z),\qquad
N_j=\lfloor(8\delta_j)^{-1}\rfloor,\qquad
a_j=2^{-j}q_j^{-m}
\quad\text{for }j\geq1.
\end{equation}
At the $j$th choice, the earlier frequencies and amplitudes are
fixed. Equation~\eqref{eq:r6-smooth-resonance-gain} allows us to
require
\begin{equation}\label{eq:r6-smooth-frequency-choice}
\begin{gathered}
\delta_j<1/16,\qquad
\delta_j<\delta_{j-1}/4\quad\text{for }j\geq2,\\
a_jN_j\geq
4\sum_{i<j}\frac{a_i}{|\sin(\pi q_i\alpha)|},\qquad
a_jN_j\geq4j^2\log(N_j+2)
\quad\text{for }j\geq1.
\end{gathered}
\end{equation}
The same subsequence has $q\to\infty$ and $\delta(q)\to0$,
so these conditions and strict increase of $q_j$ can be imposed
simultaneously. The resulting $N_j$ are strictly increasing.

Define
\begin{equation}\label{eq:r6-smooth-cosine-function}
h(\theta)=\sum_{j\geq1}a_j\cos(2\pi q_j\theta).
\end{equation}
For every integer $r$ with $0\leq r\leq m$, the series of
$r$th derivatives converges uniformly, since
\[
\sum_{j\geq1}a_j(2\pi q_j)^r
\leq(2\pi)^m\sum_{j\geq1}2^{-j}<\infty.
\]
Thus $h\in C^m(\T)$, its integral is zero, and
$\|h\|_\infty\leq\sum_ja_j\leq1$. It is nonconstant because
$h(0)>0$ and its integral is zero.

Let $H(n;\theta)$ be its signed sums, defined by
\eqref{eq:phi-prescribed} and the convention in \eqref{eq:signed-sum}. At length $N_j$, the
contribution of frequencies with index $i<j$ is at least
$-\sum_{i<j}a_i/|\sin(\pi q_i\alpha)|$, by the geometric-sum
estimate. For every $i\geq j$ and $0\leq n<N_j$,
$n\delta_i<1/8$, so $\cos(2\pi n q_i\alpha)\geq1/2$.
Consequently the later frequencies have nonnegative contribution,
and
\begin{equation}\label{eq:r6-smooth-large-sums}
H(N_j;0)
\geq\frac{a_jN_j}{2}
   -\sum_{i<j}\frac{a_i}{|\sin(\pi q_i\alpha)|}
\geq\frac{a_jN_j}{4}
\geq j^2\log(N_j+2).
\end{equation}

Choose $\lambda>0$ such that
$2\lambda\sinh\lambda-2\cosh\lambda+2=a_0$.
This number exists uniquely: the expression vanishes at zero,
has positive derivative $2\lambda\cosh\lambda$ for
$\lambda>0$, and tends to infinity. Apply
Lemma~\ref{lem:calibration} to this $\lambda$, the function $h$,
and a sufficiently small amplitude $\epsilon>0$.
The resulting coefficient belongs to $C^m(\T)$ because its
formula uses only translations, exponentials, and addition of a
constant. For the function $h$ in \eqref{eq:r6-smooth-cosine-function},
the amplitudes $a_j=2^{-j}q_j^{-m}$ give
\[
\|h^{(r)}\|_\infty
\leq(2\pi)^r\sum_{j\geq1}2^{-j}q_j^{r-m}
\leq(2\pi)^r
\quad\text{for }0\leq r\leq m.
\]
These bounds are independent of the frequencies chosen in the
construction. On $C^m(\T)$, introduce the equivalent norm
\[
\mathcal N_m(f):=
 \sum_{r=0}^m\frac{\|f^{(r)}\|_\infty}{r!},
\qquad C_2:=\sum_{r=0}^m\frac{(2\pi)^r}{r!}.
\]
For $f,g\in C^m(\T)$, the product rule gives
$\mathcal N_m(fg)\leq
\mathcal N_m(f)\mathcal N_m(g)$,
and $\mathcal N_m(h)\leq C_2$.
The exponential series therefore converges in this norm and
satisfies
\[
\|e^{\pm\epsilon h}-1\|_{C^m}
\leq m!\,\mathcal N_m(e^{\pm\epsilon h}-1)
\leq m!\,\epsilon C_2 e^{\epsilon C_2}.
\]
Translations preserve both norms. With the calibrated coefficient
\eqref{eq:prescribed-sigma}--\eqref{eq:V-calibration}, it follows
that
\[
\|B-(2-2\cosh\lambda)\|_{C^m}
\leq2m!\cosh\lambda\,\epsilon C_2 e^{\epsilon C_2}.
\]
The calibration energy is a scalar. Its already established
bound \eqref{eq:E-bounds} gives
\[
|E_*-2\lambda\sinh\lambda|
\leq2\lambda\epsilon\cosh(\lambda+\epsilon)
\leq2\lambda\epsilon e^\epsilon\cosh\lambda.
\]
Since $a_0=2\lambda\sinh\lambda-2\cosh\lambda+2$, we obtain
\begin{equation}\label{eq:r6-cm-calibration-bound}
\|V-a_0\|_{C^m}
\leq2\epsilon\cosh\lambda
       \left(m!C_2 e^{\epsilon C_2}+\lambda e^\epsilon\right).
\end{equation}
Thus, for $0<\epsilon\leq1$, the left-hand side is at most
$C_3\epsilon$, with $C_3$ depending only on $m$ and $\lambda$.
Choose this fixed amplitude small enough for
$\|V-a_0\|_{C^m}<\varepsilon_0$, the basic calibration
conditions, and positivity of $V$.

Lemma~\ref{lem:calibration} also gives
\begin{equation}\label{eq:r6-smooth-critical-sums}
\mu_*:=\mu_V(E_*)=\lambda,\qquad
S_{E_*}(n;0)=\lambda n+\epsilon H(n;0),\qquad
c_*=E_*/\lambda.
\end{equation}
The increment $\lambda+\epsilon h$ is positive, so
$S_{E_*}(n;0)$ is strictly increasing in $n$.
The coefficient is nonconstant. Otherwise the unique normalized
right-decaying spectral solution for a constant coefficient would
have constant ratio, contradicting the nonconstant prescribed
increment $\lambda+\epsilon h$.

Put $\chi_j=\epsilon H(N_j;0)$ and define
\begin{equation}\label{eq:r6-smooth-test-times}
t_j=\frac{\lambda N_j+\chi_j/2}{E_*}
    =\frac{\lambda N_j+S_{E_*}(N_j;0)}{2E_*}.
\end{equation}
Both terms in the numerator of the second expression increase
strictly with $j$, so the times are strictly increasing.
Lemma~\ref{lem:mean} gives $H(N_j;0)=o(N_j)$; hence
$t_j/N_j\to\lambda/E_*=1/c_*$.
Equation~\eqref{eq:r6-smooth-large-sums} gives
$\chi_j/\log(N_j+2)\to\infty$.

For the fixed initial sequence, Lemma~\ref{lem:spectral-super}
provides $C_1<\infty$ such that
\[
u(t,n;0)\leq C_1e^{E_*t-S_{E_*}(n;0)}
\quad\text{for }t\geq0,\ n\in\Z.
\]
By monotonicity of the spectral sum and
\eqref{eq:r6-smooth-test-times},
\[
\sup_{\substack{0\leq t\leq t_j\\n\geq N_j}}u(t,n;0)
\leq C_1e^{-\chi_j/2}\to0.
\]
This proves \eqref{eq:r6-smooth-delayed-region}. For every fixed
$\delta\in(0,1/2)$, the right-hand side is below $\delta$
for all sufficiently large $j$. Local invasion from Lemma~\ref{lem:uniform-amplification} and the
preceding spectral upper bound then give
\[
X_\eta^+(t_j;0)\leq N_j-1,\qquad
\tau_\eta(N_j;0)>t_j
\quad\text{for }\eta\in I_\delta
\]
for all such $j$. Therefore
\[
c_*t_j-X_\eta^+(t_j;0)\geq\frac{\chi_j}{2\lambda}+1,
\qquad
\tau_\eta(N_j;0)-N_j/c_*\geq\frac{\chi_j}{2E_*}.
\]
Since $t_j/N_j\to1/c_*$, division by the respective logarithms
proves \eqref{eq:r6-smooth-position-delay} and
\eqref{eq:r6-smooth-arrival-delay}, uniformly over the indicated
level interval.
\end{proof}

\section{Regularity and bounded spectral sums}\label{sec:bounded}

We now estimate the signed sums of $\sigma_E-\mu_V(E)$ under additional
regularity and arithmetic assumptions. A continuous solution of the
equation $\sigma_E-\mu_V(E)=b_E(\cdot+\alpha)-b_E$ gives a bounded
correction to the mean exponential decay. We first prove a Fourier
criterion for this equation, and then transfer the regularity of $V$ to
$\sigma_E$ through the half-line resolvent.

\subsection{A Fourier criterion}

For $g\in L^1(\T)$ and $k\in\Z$, we use
$\widehat g(k)=\int_0^1g(\theta)e^{-2\pi i k\theta}\dd\theta$,
as in \eqref{eq:torus-fourier-coefficients}.

\begin{lemma}\label{lem:coboundary}
Let $g\in C(\T;\R)$ have integral zero. If
\begin{equation}\label{eq:fourier-condition}
 \sum_{k\in\Z\setminus\{0\}}
       \frac{|\widehat g(k)|}{|e^{2\pi i k\alpha}-1|}<\infty,
\end{equation}
then there is a real continuous function $b$ on $\T$ such that
\begin{equation}\label{eq:cohomology}
 g(\theta)=b(\theta+\alpha)-b(\theta)
 \text{ for }\theta\in\T.
\end{equation}
Consequently,
\begin{equation}\label{eq:bounded-sums}
 \left|\sum_{j=0}^{n-1}g(\theta+j\alpha)\right|
 \leq2\norm b_\infty
 \text{ for }n\in\N\text{ and }\theta\in\T.
\end{equation}
The same bound holds for negative signed sums.
\end{lemma}

\begin{proof}
Define
\begin{equation}\label{eq:b-fourier}
 b(\theta)=\sum_{k\in\Z\setminus\{0\}}
 \frac{\widehat g(k)}{e^{2\pi i k\alpha}-1}e^{2\pi i k\theta}
 \text{ for }\theta\in\T.
\end{equation}
By \eqref{eq:fourier-condition}, the series converges absolutely and
uniformly. The coefficients at $k$ and $-k$ are complex conjugates, so
$b$ is real. Its difference $b(\theta+\alpha)-b(\theta)$ has Fourier
coefficients $\widehat g(k)$ for $k\ne0$ and has zero mean. The difference
between this continuous function and $g$ therefore has all Fourier
coefficients zero. Its Fej\'er sums vanish and converge uniformly to that
difference, which proves \eqref{eq:cohomology}. Telescoping now gives
$b(\theta+n\alpha)-b(\theta)$ for every signed sum. Taking absolute
values proves \eqref{eq:bounded-sums}.
\end{proof}

The square-sum estimate below uses the Diophantine bound
$\dist(k\alpha,\Z)\geq\gamma|k|^{-\tau}$ for $k\in\Z\setminus\{0\}$
from \eqref{eq:DC}. Its proof uses the one-dimensional small-divisor argument
from the R\"ussmann estimates; see
Figueras, Haro and Luque~\cite[Section~2.1]{FiguerasHaroLuque}
for its analytic formulation. We give the finite-regularity proof.

\begin{lemma}\label{lem:DC-sums}
Assume \eqref{eq:DC}. If $g\in C^m(\T)$ has integral zero and the
integer $m$ satisfies $m>\tau$, then
\eqref{eq:fourier-condition} holds. More precisely, there is a constant
$C_1>0$, depending only on $m,\tau,\gamma$, such that
\begin{equation}\label{eq:DC-fourier-tail}
\sum_{|k|\geq2^J}
 \frac{|\widehat g(k)|}{|e^{2\pi i k\alpha}-1|}
\leq C_1 2^{-J(m-\tau)}\|g^{(m)}\|_{L^2(\T)}
\quad\text{for every integer }J\geq0.
\end{equation}
The Fourier condition also holds if $g\in\mathcal A_s$ for some
$s>0$ and has integral zero.
\end{lemma}

\begin{proof}
For an integer $N\geq1$, put $\delta_N=\gamma N^{-\tau}$.
The points $0,\alpha,\ldots,N\alpha$ on the circle have pairwise
distance at least $\delta_N$: their index differences are between
one and $N$, so \eqref{eq:DC} applies. On each side of zero, order
the points whose distance from zero is at most $1/2$.
The $j$th point on either side has distance at least $j\delta_N$.
Since $|e^{2\pi i x}-1|\geq4\dist(x,\Z)$, it follows that
\begin{equation}\label{eq:DC-square-divisor-sum}
\sum_{0<|k|\leq N}\frac1{|e^{2\pi i k\alpha}-1|^2}
\leq C_2N^{2\tau},
\qquad C_2=\frac{\pi^2}{24\gamma^2}.
\end{equation}
Indeed, the two sides of zero give
$\sum_{k=1}^N\dist(k\alpha,\Z)^{-2}
\leq2\delta_N^{-2}\sum_{j\geq1}j^{-2}$; division by $16$ and
inclusion of the negative indices yield the displayed constant.

Let $A_j=\{k\in\Z:2^j\leq|k|<2^{j+1}\}$ and put
\[
a_j^2=\sum_{k\in A_j}(2\pi|k|)^{2m}|\widehat g(k)|^2
\quad\text{for }j\geq0.
\]
Integration by parts and Parseval's identity give
$\sum_{j\geq0}a_j^2=\|g^{(m)}\|_{L^2(\T)}^2$.
On each dyadic set, Cauchy--Schwarz and
\eqref{eq:DC-square-divisor-sum} imply
\[
\sum_{k\in A_j}\frac{|\widehat g(k)|}{|e^{2\pi i k\alpha}-1|}
\leq C_2^{1/2}2^\tau(2\pi)^{-m}
       2^{-j(m-\tau)}a_j.
\]
Apply Cauchy--Schwarz once more to the sum over $j\geq J$.
Since $m>\tau$, the geometric series converges, and
\eqref{eq:DC-fourier-tail} follows with
\[
C_1=C_2^{1/2}2^\tau(2\pi)^{-m}
          \bigl(1-2^{-2(m-\tau)}\bigr)^{-1/2}.
\]
Taking $J=0$ proves \eqref{eq:fourier-condition}. A function
in $\mathcal A_s$ belongs to $C^m(\T)$ for every integer $m$,
so choosing one integer $m>\tau$ proves the final assertion.
\end{proof}

\begin{lemma}\label{lem:r6-holder-fourier-sums}
Assume \eqref{eq:DC}, let $r\in\N_0$ and $0<\beta\leq1$, and
suppose that $r+\beta>\tau$. There is $C_1>0$, depending only
on $r,\beta,\tau,\gamma$, such that
\begin{equation}\label{eq:r6-holder-fourier-tail}
\sum_{|k|\geq2^J}
 \frac{|\widehat g(k)|}{|e^{2\pi i k\alpha}-1|}
\leq C_1[g^{(r)}]_\beta
             2^{-J(r+\beta-\tau)}
\quad\text{for }J\in\N_0,
\end{equation}
for every $g\in C^{r,\beta}(\T)$.
In particular, a mean-zero such function satisfies
\eqref{eq:fourier-condition}.
\end{lemma}

\begin{proof}
The spacing estimate \eqref{eq:DC-square-divisor-sum} gives
\begin{equation}\label{eq:r6-holder-square-divisors}
 \sum_{0<|k|\leq N}|e^{2\pi i k\alpha}-1|^{-2}
 \leq C_2N^{2\tau},\qquad C_2=\frac{\pi^2}{24\gamma^2}
 \quad\text{for }N\in\N.
\end{equation}

Put $A_j=\{k\in\Z:2^j\leq|k|<2^{j+1}\}$,
$s_j=2^{-j-2}$, and
\[
a_j^2=\sum_{k\in A_j}(2\pi|k|)^{2r}|\widehat g(k)|^2
\quad\text{for }j\geq0.
\]
For $k\in A_j$, one has $1/4\leq |k|s_j<1/2$ and hence
$|e^{2\pi i k s_j}-1|^2\geq2$.
Parseval's identity applied to
$g^{(r)}(\cdot+s_j)-g^{(r)}$ gives
\[
2a_j^2\leq
 \|g^{(r)}(\cdot+s_j)-g^{(r)}\|_{L^2(\T)}^2
\leq[g^{(r)}]_\beta^2\,2^{-2(j+2)\beta}.
\]
For $r=0$ this is simply the translation estimate for $g$;
for $r\geq1$ the Fourier coefficients of $g^{(r)}$ are
$(2\pi i k)^r\widehat g(k)$, by integration by parts.
Cauchy--Schwarz and \eqref{eq:r6-holder-square-divisors} now yield
\[
\begin{split}
\sum_{k\in A_j}
 \frac{|\widehat g(k)|}{|e^{2\pi i k\alpha}-1|}
&\leq C_2^{1/2}2^\tau(2\pi)^{-r}
              2^{j(\tau-r)}a_j\\
&\leq C_2^{1/2}2^{\tau-2\beta-1/2}(2\pi)^{-r}
       [g^{(r)}]_\beta\,2^{-j(r+\beta-\tau)}.
\end{split}
\]
Sum over $j\geq J$. The geometric series converges because
$r+\beta>\tau$, and proves \eqref{eq:r6-holder-fourier-tail}
with
\[
C_1=\frac{C_2^{1/2}2^{\tau-2\beta-1/2}(2\pi)^{-r}}
           {1-2^{-(r+\beta-\tau)}}.
\]
\end{proof}

\begin{lemma}\label{lem:ratio-regularity}
If $V\in C^m(\T)$ and $E>\lambda_1(V)$, then
$\sigma_E\in C^m(\T)$. If $V\in\mathcal A_r$ and
$E>\lambda_1(V)$, then $\sigma_E$ extends to a bounded holomorphic
function on a strip of positive width. The width may depend on $V$ and
$E-\lambda_1(V)$.
\end{lemma}

\begin{proof}
Translate the half-line operator to
$\ell^2(\{1,2,\ldots\})$, and denote the resulting operator by
$B^+(\theta)$. For $V\in C^m(\T)$, the map
$\theta\mapsto B^+(\theta)$ is $C^m$ in operator norm. Its first derivative
is multiplication by $V'(\theta+n\alpha)$; uniform continuity of the
successive derivatives of $V$ gives the operator-norm remainders in the
corresponding Taylor formulas. The resolvent identity gives
\[
 \partial_\theta(E-B^+(\theta))^{-1}
 =(E-B^+(\theta))^{-1}(\partial_\theta B^+(\theta))
                    (E-B^+(\theta))^{-1}
 \text{ for }\theta\in\T.
\]
Iterating this identity gives all phase derivatives up to order $m$,
locally uniformly for $E>\lambda_1(V)$. Taking the $(1,1)$
entry of the resolvent proves $r_E\in C^m(\T)$. Since $r_E$ has a positive lower bound,
$\sigma_E=-\log r_E$ has the same regularity.

For $V\in\mathcal A_r$, extend $B^+(\theta)$ to the complex phase $z$.
This gives a holomorphic bounded-operator-valued function on every smaller
strip. Put $\delta=E-\lambda_1(V)>0$. By uniform continuity of $V$ near
the real axis, there exists $s\in(0,r)$ such that
\[
 \sup_{x\in\R,\ |y|\leq s}
       \norm{B^+(x+iy)-B^+(x)}<\delta/2.
\]
The real-phase resolvent has norm at most $1/\delta$. Its Neumann series
therefore defines an analytic inverse at $x+iy$, with norm at most
$2/\delta$ throughout the smaller strip. The corresponding diagonal
entry $r_E(z)$ is holomorphic and converges uniformly to $r_E(x)$ as the
strip width tends to zero. Shrinking $s$ further, the positive lower bound
of $r_E$ on the real axis gives $\operatorname{Re}r_E(z)>0$ on the closed
smaller strip. The principal logarithm is bounded and holomorphic there.
It is periodic in the real direction and agrees with the real logarithm
on $\R$. Thus $-\log r_E(z)$ is the asserted extension of $\sigma_E$.
\end{proof}

For a continuous function $V$ on $\T$, define its modulus of continuity
for $0\leq r\leq1$ by
\begin{equation}\label{eq:coefficient-modulus}
 \omega_V(r)=\sup\big\{|V(\theta)-V(\vartheta)|:
          \theta,\vartheta\in\T,\ d_\T(\theta-\vartheta)\leq r\big\}.
\end{equation}
The next estimate bounds the spectral sums at positive integers $q$
for which there is an integer $p$ relatively prime to $q$ satisfying
$|\alpha-p/q|<q^{-2}$.

\begin{lemma}\label{lem:modulus-return-sums}
Let $V\in C(\T;\R)$ and let
$\mathcal K\subset(\lambda_1(V),\infty)$ be nonempty and compact.
There is a constant $C_1>0$, depending on $V,\alpha,\mathcal K$, such that
\begin{equation}\label{eq:modulus-return-sums}
 \sup_{\theta\in\T}|\chi_E(q;\theta)|
 \leq C_1q\,\omega_V(1/q)
 \text{ for }E\in\mathcal K,
\end{equation}
whenever $p,q$ are relatively prime integers, $q\geq1$, and
$|\alpha-p/q|<q^{-2}$. In particular, if
$|V(\theta)-V(\vartheta)|\leq C_2d_\T(\theta-\vartheta)^\beta$ for all
$\theta,\vartheta\in\T$ and some $0<\beta\leq1$, then the right-hand
side in \eqref{eq:modulus-return-sums} is at most
$C_1C_2q^{1-\beta}$.
\end{lemma}

\begin{proof}
Set $\delta=\min\mathcal K-\lambda_1(V)>0$. By positivity and continuity
of the half-line resolvent entry, there is $C_3>0$ such that
$r_E(\theta)\geq C_3$ for all $(E,\theta)\in\mathcal K\times\T$.
The resolvent identity and the bound $\|(E-B^+(\theta))^{-1}\|\leq\delta^{-1}$
give
\[
 |r_E(\theta)-r_E(\vartheta)|
 \leq\delta^{-2}\omega_V(d_\T(\theta-\vartheta))
 \text{ for }E\in\mathcal K\text{ and }\theta,\vartheta\in\T.
\]
The real logarithm has Lipschitz constant $C_3^{-1}$ on $[C_3,\infty)$.
For $g_E=\sigma_E-\mu_V(E)$, it follows that
\begin{equation}\label{eq:spectral-modulus}
 |g_E(\theta)-g_E(\vartheta)|
 \leq C_3^{-1}\delta^{-2}\omega_V(d_\T(\theta-\vartheta))
 \text{ for }E\in\mathcal K\text{ and }\theta,\vartheta\in\T.
\end{equation}
For $0\leq j<q$, the approximation hypothesis gives
$d_\T(j\alpha-jp/q)<1/q$. By \eqref{eq:spectral-modulus},
\[
 \left|\sum_{j=0}^{q-1}g_E(\theta+j\alpha)
       -\sum_{j=0}^{q-1}g_E(\theta+jp/q)\right|
 \leq C_3^{-1}\delta^{-2}q\,\omega_V(1/q).
\]
Since $p$ and $q$ are relatively prime, the second sum equals
$\sum_{j=0}^{q-1}g_E(\theta+j/q)$. Also $\int_\T g_E=0$. Comparing each
value with its integral over the adjacent interval of length $1/q$ and
using \eqref{eq:spectral-modulus}, we obtain
\[
 \left|\sum_{j=0}^{q-1}g_E(\theta+j/q)\right|
 \leq C_3^{-1}\delta^{-2}q\,\omega_V(1/q).
\]
Adding the last two estimates proves
\eqref{eq:modulus-return-sums} with $C_1=2C_3^{-1}\delta^{-2}$.
The H\"older conclusion follows by substituting
$\omega_V(r)\leq C_2r^\beta$.
\end{proof}

\begin{lemma}\label{lem:regular-return-sums}
Let $g\in C^1(\T;\R)$ have integral zero. If $p,q$ are relatively prime,
$q\geq1$, and $|\alpha-p/q|<q^{-2}$, then
\begin{equation}\label{eq:regular-return-bound}
 \sup_{\theta\in\T}\left|\sum_{j=0}^{q-1}g(\theta+j\alpha)\right|
 \leq\norm{g'}_\infty.
\end{equation}
Consequently, if $V\in C^1(\T)$ and $E>\lambda_1(V)$, there are
arbitrarily large such denominators $q$ for which
\begin{equation}\label{eq:spectral-regular-return}
 \sup_{\theta\in\T}|\chi_E(q;\theta)|
 \leq\norm{\partial_\theta\sigma_E}_\infty.
\end{equation}
\end{lemma}

\begin{proof}
Put $M=\norm{g'}_\infty$. The mean value theorem for the periodic
extension of $g$ gives
\[
 \left|\sum_{j=0}^{q-1}g(\theta+j\alpha)
       -\sum_{j=0}^{q-1}g(\theta+jp/q)\right|
 \leq M|\alpha-p/q|\frac{q(q-1)}2\leq\frac M2
 \text{ for }\theta\in\T.
\]
The second sum equals $\sum_{j=0}^{q-1}g(\theta+j/q)$ because
$p$ and $q$ are relatively prime. Comparing each term with the integral
on its adjacent interval, we find
\[
 \left|\sum_{j=0}^{q-1}g(\theta+j/q)-q\int_\T g\right|
 \leq q\sum_{j=0}^{q-1}\int_0^{1/q}Ms\dd s=\frac M2
 \text{ for }\theta\in\T.
\]
Since the integral of $g$ is zero, the preceding two bounds prove
\eqref{eq:regular-return-bound}.

The pigeonhole argument gives rational approximations
$|\alpha-p/q|\leq1/(qQ)$ with $q\leq Q$ at arbitrarily large orders
$Q$. Reducing the fractions preserves the estimate
$|\alpha-p/q|<q^{-2}$; strictness follows from the irrationality of
$\alpha$. Their reduced denominators are unbounded, since the errors
tend to zero. By Lemma~\ref{lem:ratio-regularity}, the function
$g=\sigma_E-\mu_V(E)$ belongs to $C^1(\T)$ and has integral zero.
Applying \eqref{eq:regular-return-bound} gives
\eqref{eq:spectral-regular-return}.
\end{proof}

Return estimates for functions of finite total variation are recorded in
\cite[equation~(1)]{FraczekLemanczyk}. The next resolvent argument transfers
finite variation from the coefficient to the spectral ratio; a direct
rational-grid comparison then gives the required return bound.

For a continuous one-periodic real function $g$, define its total variation
on the circle by
\[
 \operatorname{Var}_\T(g)=
 \sup\left\{\sum_{j=1}^m|g(\theta_j)-g(\theta_{j-1})|:
      0=\theta_0<\theta_1<\cdots<\theta_m=1\right\}.
\]
The supremum is taken over all positive integers $m$ and all such
partitions. For a real interval $[a,b]$, the notation
$\operatorname{Var}_{[a,b]}(g)$ denotes the corresponding supremum
over partitions with endpoints $a$ and $b$. Periodicity makes
$\operatorname{Var}_\T(g)$ invariant under translation.

\begin{lemma}\label{lem:variation-spectral-ratios}
Suppose that $V\in C(\T;\R)$ and
$\operatorname{Var}_\T(V)<\infty$. For every nonempty compact interval
$\mathcal K\subset(\lambda_1(V),\infty)$, there is a constant $C_1>0$
such that
\begin{equation}\label{eq:variation-spectral-ratios}
 \operatorname{Var}_\T(\sigma_E)
 \leq C_1\operatorname{Var}_\T(V)
 \text{ for }E\in\mathcal K.
\end{equation}
\end{lemma}

\begin{proof}
Let $R_E(\theta)=(E-B^+(\theta))^{-1}$ be the half-line resolvent on
$\ell^2(\{1,2,\ldots\})$. By Lemma~\ref{lem:green}, there are
$C_2,C_3,C_4>0$ such that
\[
 |R_E(\theta;1,j)|\leq C_2e^{-C_3(j-1)},\qquad
 r_E(\theta)=R_E(\theta;1,1)\geq C_4
\]
for $E\in\mathcal K$, $\theta\in\T$, and $j\geq1$. The resolvent
identity gives
\begin{equation}\label{eq:variation-resolvent-difference}
 \begin{split}
 |r_E(\theta)-r_E(\vartheta)|
 \leq C_2^2\sum_{j=1}^{\infty}e^{-2C_3(j-1)}
       |V(\theta+j\alpha)-V(\vartheta+j\alpha)|
 \end{split}
\end{equation}
for $E\in\mathcal K$ and $\theta,\vartheta\in\T$. The series converges
absolutely by the boundedness of $V$.

Fix a partition $0=\theta_0<\cdots<\theta_m=1$. Sum
\eqref{eq:variation-resolvent-difference} over its adjacent pairs.
For each fixed $j$, the values $\theta_i+j\alpha$ form a translated
partition of one period. Translation invariance of total variation
therefore gives
\[
 \sum_{i=1}^m|r_E(\theta_i)-r_E(\theta_{i-1})|
 \leq\frac{C_2^2}{1-e^{-2C_3}}\operatorname{Var}_\T(V)
 \text{ for }E\in\mathcal K.
\]
Taking the supremum over partitions proves the same bound for
$\operatorname{Var}_\T(r_E)$. Since the logarithm has Lipschitz constant
$C_4^{-1}$ on $[C_4,\infty)$, it follows that
\[
 \operatorname{Var}_\T(\sigma_E)
 \leq\frac{C_2^2}{C_4(1-e^{-2C_3})}\operatorname{Var}_\T(V)
 \text{ for }E\in\mathcal K.
\]
This proves \eqref{eq:variation-spectral-ratios}.
\end{proof}

\begin{lemma}\label{lem:variation-return-sums}
Let $g\in C(\T;\R)$ satisfy $\int_\T g=0$ and
$\operatorname{Var}_\T(g)<\infty$. If $p,q$ are relatively prime
integers, $q\geq1$, and $|\alpha-p/q|<q^{-2}$, then
\begin{equation}\label{eq:variation-return-sums}
 \sup_{\theta\in\T}\left|\sum_{j=0}^{q-1}g(\theta+j\alpha)\right|
 \leq2\operatorname{Var}_\T(g).
\end{equation}
\end{lemma}

\begin{proof}
Put $e=\alpha-p/q$. The irrational orbit point
$\theta+j\alpha$ differs from the rational orbit point
$\theta+jp/q$ by $je$, for $0\leq j<q$. All these displacements have
the same orientation, and their lengths are less than $1/q$. Because
$p$ and $q$ are relatively prime, the rational orbit points form the
grid $\{\theta+\ell/q:0\leq\ell<q\}$ on the circle. The arcs joining
each grid point to its displaced point therefore have disjoint interiors:
for $e>0$ each arc lies in the cell to the right of its grid point, and
for $e<0$ it lies in the cell to the left. The definition of total
variation consequently gives
\[
 \left|\sum_{j=0}^{q-1}g(\theta+j\alpha)
       -\sum_{j=0}^{q-1}g(\theta+jp/q)\right|
 \leq\operatorname{Var}_\T(g)
 \text{ for }\theta\in\T.
\]
The second sum equals the sum over the rational grid. Comparing each
value $g(\theta+\ell/q)$ with its integral on the adjacent cell yields
\[
 \left|\sum_{\ell=0}^{q-1}g(\theta+\ell/q)-q\int_\T g\right|
 \leq\sum_{\ell=0}^{q-1}
        \operatorname{Var}_{[\theta+\ell/q,\,\theta+(\ell+1)/q]}(g)
 =\operatorname{Var}_\T(g).
\]
Here $g$ denotes its one-periodic extension to $\R$.
Since $\int_\T g=0$, adding the last two inequalities proves
\eqref{eq:variation-return-sums}.
\end{proof}

\begin{corollary}\label{cor:variation-spectral-returns}
Suppose that $V\in C(\T;\R)$ and
$\operatorname{Var}_\T(V)<\infty$. For every nonempty compact interval
$\mathcal K\subset(\lambda_1(V),\infty)$, there is a constant $C_1>0$
such that
\begin{equation}\label{eq:variation-spectral-returns}
 \sup_{\theta\in\T}|\chi_E(q;\theta)|
 \leq C_1\operatorname{Var}_\T(V)
 \text{ for }E\in\mathcal K,
\end{equation}
whenever $p,q$ are relatively prime, $q\geq1$, and
$|\alpha-p/q|<q^{-2}$. In particular, there are positive integers
$q_j\to\infty$ for which
\[
 \lim_{j\to\infty}\sup_{E\in\mathcal K}\sup_{\theta\in\T}
 \frac{|\chi_E(q_j;\theta)|}{\log(q_j+2)}=0.
\]
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:variation-return-sums} to
$g=\sigma_E-\mu_V(E)$. This function has integral zero, and its total
variation equals that of $\sigma_E$. Lemma~\ref{lem:variation-spectral-ratios}
therefore gives \eqref{eq:variation-spectral-returns}, uniformly in
$E\in\mathcal K$. The irrational approximation argument in the proof
of Lemma~\ref{lem:regular-return-sums} supplies an unbounded sequence of
denominators satisfying the approximation condition. Dividing the uniform bound by
$\log(q_j+2)$ proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:constructed-infinite-variation}
The coefficients chosen in the proofs of
Theorem~\ref{thm:continuous}, the continuous case of
Theorem~\ref{prop:any-rate}, and
Theorem~\ref{thm:bilateral-full-time-delay} satisfy
\begin{equation}\label{eq:constructed-infinite-variation}
 \operatorname{Var}_\T(V)=\infty.
\end{equation}
\end{corollary}

\begin{proof}
For each listed coefficient, the minimising energy satisfies
$E_*>\lambda_1(V)$ and
\[
 \lim_{N\to\infty}
 \frac{\chi_{E_*}(N;0)}{\log(N+2)}=\infty.
\]
For Theorem~\ref{thm:continuous}, this is
\eqref{eq:constructed-full-phase-growth}. For the continuous case of
Theorem~\ref{prop:any-rate}, it follows from
Lemma~\ref{lem:all-length-sums} and the inequality
$F(N)\geq\log(N+2)$ in \eqref{eq:rate-scaling-constant}.
For Theorem~\ref{thm:bilateral-full-time-delay}, the same limit follows
from \eqref{eq:bilateral-sum-growth} and
\eqref{eq:bilateral-rate-choice}.

If $\operatorname{Var}_\T(V)<\infty$, apply
Corollary~\ref{cor:variation-spectral-returns} on the compact energy
interval $\mathcal K=\{E_*\}$. It gives positive integers
$q_j\to\infty$ such that
\[
 \lim_{j\to\infty}
 \frac{|\chi_{E_*}(q_j;0)|}{\log(q_j+2)}=0.
\]
The preceding full-sequence limit therefore forces
\eqref{eq:constructed-infinite-variation}.
\end{proof}

The bound \eqref{eq:spectral-regular-return} gives a sequence $q_j\to\infty$
along which $\chi_E(q_j;\theta)/\log(q_j+2)\to0$, uniformly in the
phase. The bounded-variation Denjoy--Koksma inequality gives a related
return estimate; see \cite[equation~(1)]{FraczekLemanczyk}.

\begin{proposition}\label{prop:bounded-critical}
Assume \eqref{eq:DC}. Suppose that $V\in C^m(\T)$ with
$m>\tau$, or that $V\in\mathcal A_r$ for some $r>0$. For every
$E>\lambda_1(V)$, there is a continuous real function $b_E$ such that
\begin{equation}\label{eq:Bloch-form}
 \begin{aligned}
 S_E(n;\theta)&=\mu_V(E)n+b_E(\theta+n\alpha)-b_E(\theta),\\
 \phi_E(n;\theta)&=
 e^{-\mu_V(E)n-b_E(\theta+n\alpha)+b_E(\theta)}
 \end{aligned}
 \text{ for }n\in\Z\text{ and }\theta\in\T.
\end{equation}
In particular, $\chi_E$ is bounded uniformly in $n$ and $\theta$.
The conclusion applies at every interior minimiser $E_*$ of
\eqref{eq:speed}.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:ratio-regularity}, the function
$g=\sigma_E-\mu_V(E)$ has the asserted phase regularity and has integral
zero. Lemmas~\ref{lem:DC-sums} and \ref{lem:coboundary} therefore give
$g(\theta)=b_E(\theta+\alpha)-b_E(\theta)$. Its signed sums telescope for
every $n\in\Z$, which proves the first identity in
\eqref{eq:Bloch-form}. Exponentiating that identity gives the second one.
The difference of the two values of $b_E$ has absolute value at most
$2\norm{b_E}_\infty$, as required.
\end{proof}

\begin{proposition}\label{prop:derivative-correctors}
Under the assumptions of Proposition~\ref{prop:bounded-critical}, the
zero-mean function $b_E$ in \eqref{eq:Bloch-form} may be chosen smoothly
in $E$ with values in $C(\T)$, on every compact interval
$\mathcal K\subset(\lambda_1(V),\infty)$.
For each fixed integer $j\geq0$,
\begin{equation}\label{eq:derivative-correctors}
\begin{split}
\partial_E^jS_E(n;\theta)
={}&\mu_V^{(j)}(E)n
  +(\partial_E^jb_E)(\theta+n\alpha)
  -(\partial_E^jb_E)(\theta)
\end{split}
\end{equation}
for $n\in\Z$, $\theta\in\T$, and $E\in\mathcal K$.
The last two terms are bounded uniformly over these variables.
In the $C^m$ case, for each $j\geq0$ there is $C_{j+1}<\infty$ such that
\begin{equation}\label{eq:energy-corrector-fourier-tail}
\sup_{E\in\mathcal K}
\sum_{|k|\geq2^J}
 \frac{|\widehat{\partial_E^j\sigma_E}(k)|}
      {|e^{2\pi i k\alpha}-1|}
\leq C_{j+1}2^{-J(m-\tau)}
\quad\text{for integers }J\geq0.
\end{equation}
At an interior minimizing energy $E_*$, the function
$P_{E_*}-S_{E_*}/E_*$ is bounded uniformly on the lattice and
in the phase.
\end{proposition}

\begin{proof}
We first justify the joint phase and energy regularity used below.
In the notation of Lemma~\ref{lem:ratio-regularity},
$\theta\mapsto B^+(\theta)$ is $C^m$ in operator norm.
The map $(E,\theta)\mapsto E-B^+(\theta)$ takes values in the invertible
bounded operators for $E>\lambda_1(V)$. Operator inversion is smooth
there; its derivatives follow by differentiating the resolvent identity.
In particular,
\[
\partial_E^j(E-B^+(\theta))^{-1}
=(-1)^j j!(E-B^+(\theta))^{-j-1}.
\]
Each of these expressions is $C^m$ in $\theta$, and its phase
derivatives of order at most $m$ depend continuously on $(E,\theta)$.
The resolvent norm is uniformly bounded on
$\mathcal K\times\T$. Taking the $(1,1)$ entry of the resolvent gives
the same mixed regularity for $r_E$, whose positive lower bound on
$\mathcal K\times\T$ permits composition with the real logarithm.
Consequently $E\mapsto\sigma_E$ is smooth with values in
$C^m(\T)$, and
\[
\sup_{E\in\mathcal K}
\|\partial_\theta^m\partial_E^j\sigma_E\|_{L^2(\T)}<\infty
\quad\text{for every fixed }j\geq0.
\]

Apply \eqref{eq:DC-fourier-tail} to
$\partial_E^j\sigma_E-\mu_V^{(j)}(E)$.
Differentiation of the mean is justified by the mixed regularity just
proved. Its $m$th phase derivative equals that of
$\partial_E^j\sigma_E$, so the preceding uniform bound proves
\eqref{eq:energy-corrector-fourier-tail}. Choose $b_E$ from
\eqref{eq:b-fourier} with $g=\sigma_E-\mu_V(E)$ and zero constant
Fourier coefficient. The Fourier series and each fixed number of its
energy derivatives converge uniformly in $(E,\theta)$, by
\eqref{eq:energy-corrector-fourier-tail}. Termwise differentiation in
energy is therefore valid, and it proves the stated smooth dependence
with values in $C(\T)$. Differentiating the telescoping identity for
each fixed integer $n$ gives \eqref{eq:derivative-correctors}.
The uniform Fourier bounds control its last two terms independently
of $n$.

For $V\in\mathcal A_r$, the restriction of $V$ to the real circle
belongs to $C^m(\T)$ for an integer $m>\tau$, so the same proof
applies. Finally, at $E_*$ the coefficient of $n$ in
$P_{E_*}-S_{E_*}/E_*$ is
$\mu_V'(E_*)-\mu_V(E_*)/E_*=0$. The remaining two differences are
uniformly bounded by \eqref{eq:derivative-correctors}.
\end{proof}

\begin{lemma}\label{lem:r6-holder-spectral-regularity}
Let $V\in C^{r,\beta}(\T;\R)$, where $r\in\N_0$ and
$0<\beta\leq1$. Then $E\mapsto\sigma_E$ is smooth with
values in $C^{r,\beta}(\T)$ for $E>\lambda_1(V)$.
For each compact interval
$\mathcal K\subset(\lambda_1(V),\infty)$ and integer $j\geq0$,
\begin{equation}\label{eq:r6-holder-mixed-spectral-bound}
\sup_{E\in\mathcal K}
 \|\partial_E^j\sigma_E\|_{C^{r,\beta}(\T)}<\infty.
\end{equation}
\end{lemma}

\begin{proof}
Write $B^+(\theta)$ for the half-line operator in the proof of
Lemma~\ref{lem:ratio-regularity} and
$R_E(\theta)=(E-B^+(\theta))^{-1}$.
The phase derivatives of $B^+$ through order $r$ are the
diagonal operators with entries
$V^{(k)}(\theta+n\alpha)$, and their operator norms are bounded
by $\|V^{(k)}\|_\infty$. Their highest phase derivative has
H\"older seminorm at most $[V^{(r)}]_\beta$.
For $r=0$, this assertion refers directly to $B^+$.
Thus $B^+$ belongs to the corresponding operator-valued
$C^{r,\beta}$ space.

Let $\delta=\min\mathcal K-\lambda_1(V)>0$.
The spectral theorem gives $\|R_E(\theta)\|\leq\delta^{-1}$.
The resolvent identity gives
\[
R_E(\theta)-R_E(\vartheta)
=R_E(\theta)\bigl(B^+(\theta)-B^+(\vartheta)\bigr)
 R_E(\vartheta).
\]
For $r=0$ this proves the required H\"older bound on the
resolvent directly. For $r\geq1$, the phase derivative formula
$\partial_\theta R_E=R_E(\partial_\theta B^+)R_E$ and
its iterates express each derivative of order at most $r$ as
a finite sum of products of resolvents and phase derivatives
of $B^+$. The elementary product inequality
\[
[FG]_\beta\leq\|F\|_\infty[G]_\beta
                       +[F]_\beta\|G\|_\infty
\]
holds for $F,G\in C^{0,\beta}(\T)$ with values in the
bounded operators on the same Hilbert space.
Together with the product rule, it bounds all these derivatives
and their required seminorms uniformly on $\mathcal K$.
In particular, $\sup_{E\in\mathcal K}\|R_E\|_{C^{r,\beta}}<\infty$.

We next justify energy differentiability in the $C^{r,\beta}$ norm. On a slightly larger compact energy interval,
the same bounds hold. For $h$ sufficiently small, the finite
resolvent expansion is
\[
R_{E+h}=\sum_{k=0}^{J}(-h)^kR_E^{k+1}
             +(-h)^{J+1}R_E^{J+1}R_{E+h}
\quad\text{for every integer }J\geq0.
\]
Products are bounded in $C^{r,\beta}$ by the product rule and
the displayed seminorm inequality. The remainder is therefore
$O(|h|^{J+1})$ in $C^{r,\beta}$, uniformly on the smaller
interval. The identity with $J=0$ first gives continuity in
that norm; successive difference quotients then give
\[
\partial_E^jR_E=(-1)^j j!R_E^{j+1}
\]
in $C^{r,\beta}$ for every $j\geq0$, with uniform bounds.

Taking the diagonal entry at the first half-line site is a
bounded linear functional, so the same conclusions hold for
$r_E(\theta)$. This positive scalar function has a common
positive lower bound on $\mathcal K\times\T$.
The product and reciprocal rules in $C^{r,\beta}$ therefore
apply to $-\log r_E$. For example,
$\partial_E\sigma_E=-(\partial_Er_E)/r_E$;
each higher derivative is a finite sum of products of energy
derivatives of $r_E$ and negative powers of $r_E$.
The same product estimates justify these derivatives in the
$C^{r,\beta}$ norm and bound them uniformly.
This proves \eqref{eq:r6-holder-mixed-spectral-bound} and the
asserted smooth dependence.
\end{proof}

\begin{proposition}\label{prop:r6-holder-spectral-correctors}
Assume \eqref{eq:DC}, and let
$V\in C^{r,\beta}(\T;\R)$ with
$r\in\N_0$, $0<\beta\leq1$, and $r+\beta>\tau$.
There is a zero-mean continuous function $b_E$
for every $E>\lambda_1(V)$, smooth in $E$ with values in
$C(\T)$, such that
\begin{equation}\label{eq:r6-holder-all-correctors}
\partial_E^jS_E(n;\theta)
=\mu_V^{(j)}(E)n+
  (\partial_E^jb_E)(\theta+n\alpha)
 -(\partial_E^jb_E)(\theta)
\end{equation}
for every $j\in\N_0$, $n\in\Z$, and $\theta\in\T$.
On each compact interval $\mathcal K\subset(\lambda_1(V),\infty)$,
the last two terms are bounded uniformly for $E\in\mathcal K$,
$n\in\Z$, and $\theta\in\T$, for every fixed $j$.
\end{proposition}

\begin{proof}
For each $j\geq0$, Lemma~\ref{lem:r6-holder-spectral-regularity}
gives uniform $C^{r,\beta}$ bounds for
$g_{E,j}=\partial_E^j\sigma_E-\mu_V^{(j)}(E)$ on compact
energy intervals. Differentiation of the mean is justified by
the established smooth dependence in $C(\T)$, so these
functions have mean zero. If $r=0$, the H\"older seminorm is invariant under subtraction
of the mean; if $r\geq1$, the mean has zero $r$th phase derivative. In either case,
Lemma~\ref{lem:r6-holder-fourier-sums} gives a uniform tail
bound of order $2^{-J(r+\beta-\tau)}$ for the series in
\eqref{eq:b-fourier} with $g=g_{E,j}$.

Define $b_E$ by \eqref{eq:b-fourier}, with
$g=\sigma_E-\mu_V(E)$ and zero constant Fourier coefficient.
The uniform tail estimates prove uniform convergence of this
series and every fixed number of its energy derivatives.
Termwise differentiation is valid and makes $E\mapsto b_E$
smooth in $C(\T)$. Lemma~\ref{lem:coboundary} gives the
telescoping identity for $j=0$, and differentiation at each
fixed signed integer $n$ gives
\eqref{eq:r6-holder-all-correctors}. The same Fourier bounds
are uniform in the energy and phase, so the last two terms in
\eqref{eq:r6-holder-all-correctors} are bounded independently of $n$.
\end{proof}

\begin{corollary}\label{cor:physical-kernel}
Under the assumptions of Proposition~\ref{prop:derivative-correctors},
fix $E>\lambda_1(V)$ and define
\begin{equation}\label{eq:physical-kernel-parameters}
 v_E=\frac1{\mu_V'(E)},\qquad
 D_E=\frac{-\mu_V''(E)}{\mu_V'(E)^3}>0.
\end{equation}
For every $L>0$, the following expansion holds as $t\to\infty$:
\begin{equation}\label{eq:physical-kernel}
 \begin{split}
 p_{E,\theta}(t;n,m)
 ={}&\frac{v_Eg_m(E;\theta)}{\sqrt{2\pi D_Et}}
 \exp\left(-\frac{(n-m-v_Et)^2}{2D_Et}\right)
 \big(1+O_L(t^{-1/2})\big).
 \end{split}
\end{equation}
The error is uniform for $\theta\in\T$ and $n,m\in\Z$ satisfying
$|n-m-v_Et|\leq L\sqrt t$. At an interior minimising energy,
$v_{E_*}=c_*$ and $D_{E_*}=k''(\mu_V(E_*))$, where $k$ is the local
inverse of $\mu_V$.
\end{corollary}

\begin{proof}
Put $N=n-m$, $d=\mu_V'(E)>0$, and $a=-\mu_V''(E)>0$.
By Proposition~\ref{prop:derivative-correctors},
$\mathsf T_{m,n}=dN+O(1)$ and $\mathsf A_{m,n}=aN+O(1)$ uniformly in
$m$ and $\theta$. On the stated window,
$N=v_Et+O(\sqrt t)$, and hence $N\to\infty$ and
$t-\mathsf T_{m,n}=O_L(\sqrt N)$.

The leading term of \eqref{eq:ap-green-expansion} is bounded below by a
positive multiple of $N^{-1/2}$ on this window. Each correction term is
$O_L(N^{-1})$. Keeping the leading term therefore gives a relative error
$O_L(N^{-1/2})$. Replacing $\mathsf T_{m,n}$ by $dN$ and
$\mathsf A_{m,n}$ by $aN$ changes the Gaussian by the same relative order.
Finally,
\[
 aN=av_Et\big(1+O_L(t^{-1/2})\big),\qquad
 t-dN=-d(N-v_Et),\qquad D_E=av_E^3.
\]
Substituting these identities gives \eqref{eq:physical-kernel}, including
the factor $v_Eg_m$. At $E_*$, the minimising relation gives
$v_{E_*}=c_*$. Differentiating $\mu_V(k(p))=p$ twice gives
$D_{E_*}=k''(\mu_V(E_*))$, as in
Proposition~\ref{prop:dispersion-curvature}.
\end{proof}

For the continuous coefficients of Theorem~\ref{thm:continuous},
\eqref{eq:constructed-full-phase-growth} and Lemma~\ref{lem:coboundary}
show that the series in \eqref{eq:fourier-condition} diverges for
$g=\sigma_{E_*}-\mu_V(E_*)$.

\subsection{Prescribing either spectral correction}

For either coefficient $V$ constructed in
Proposition~\ref{prop:coefficient-independent-corrections},
write $E_*$ for its interior minimising energy.
The first construction requires large signed sums of
$\partial_E\sigma_{E_*}-\mu_V'(E_*)$ at phase zero, and the second
requires large signed sums of $\sigma_{E_*}-\mu_V(E_*)$ there.
The next two lemmas provide the common perturbation argument.

Fix $\alpha\in\R\setminus\Q$.
Let $I$ be the identity on $C(\T;\C)$, and let
$R:C(\T;\C)\to C(\T;\C)$ be the isometry given by
$(Rg)(\theta)=g(\theta+\alpha)$ for $g\in C(\T;\C)$ and $\theta\in\T$.
We use the same notation for their restrictions to $C(\T;\R)$.
For $k\in\N$, define $M_k:C(\T;\C)\to C(\T;\C)$ by
$(M_kv)(\theta)=e^{2\pi i k\theta}v(\theta)$ for
$v\in C(\T;\C)$ and $\theta\in\T$.
For bounded linear operators $A,B$ on $C(\T;\C)$, put $[A,B]=AB-BA$.
For $f\in C(\T;\R)$, put
$\overline f=\int_{\T}f(\theta)\,d\theta$.

\begin{lemma}\label{lem:coefficient-large-sums}
Let $\mathscr O$ be an open subset of $C(\T;\R)$, and let
$F:\mathscr O\to C(\T;\R)$ be twice continuously
Fr\'echet differentiable. Suppose that $g_0\in\mathscr O$ and
$w\in C(\T;\R)$ satisfy $\|w\|_\infty\leq1$ and
$\overline{DF(g_0)[w]}>0$. Suppose also that a neighborhood
$\mathcal V\subset\mathscr O$ of $g_0$ and a constant $C_1>0$ satisfy
\begin{equation}\label{eq:coefficient-modulation}
 \big\|DF(g)[w\cos(2\pi k\,\cdot)]
       -\cos(2\pi k\,\cdot)DF(g)[w]\big\|_\infty
 \leq C_1|e^{2\pi i k\alpha}-1|
 \quad\text{for }g\in\mathcal V,\ k\in\N.
\end{equation}
Let $\Psi:[1,\infty)\to[1,\infty)$ satisfy $\Psi(t)/t\to0$ as
$t\to\infty$. Every neighborhood of $g_0$ contains a function
$g\in\mathscr O$ for which there are $C_2>0$, positive numbers
$\varepsilon_j\to0$, and increasing positive integers $N_j\to\infty$
such that
\begin{equation}\label{eq:coefficient-large-positive-sums}
 \begin{gathered}
 \sum_{n=0}^{N_j-1}\big(F(g)(n\alpha)-\overline{F(g)}\big)
 \geq C_2\varepsilon_jN_j
 \quad\text{for }j\in\N,\\
 \frac{\varepsilon_j^2N_j}{\Psi(N_j)}\longrightarrow\infty
 \quad\text{as }j\to\infty.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Choose a closed ball $\mathcal B$ about $g_0$ contained in the prescribed
neighborhood and in $\mathcal V$. By continuity of the first two
derivatives, its radius can be decreased so that
\begin{equation}\label{eq:coefficient-derivative-bounds}
 \overline{DF(h)[w]}\geq C_3>0,\qquad
 \|DF(h)\|\leq C_4,\qquad
 \|D^2F(h)\|\leq C_5
 \quad\text{for }h\in\mathcal B.
\end{equation}
Here and below the norms of derivatives are operator norms for the
supremum norm. Take $q\in(0,1)$ and $\varepsilon_1>0$ so small that
$\varepsilon_j=\varepsilon_1q^{j-1}$ satisfies
\begin{equation}\label{eq:coefficient-amplitudes}
 \sum_{j=1}^{\infty}\varepsilon_j
 <\operatorname{radius}(\mathcal B),\qquad
 C_5\varepsilon_j\leq C_3/32,\qquad
 2C_4\sum_{l>j}\varepsilon_l\leq C_3\varepsilon_j/32
 \quad\text{for }j\geq1.
\end{equation}
Set $N_0=0$. We shall choose integers $k_j\to\infty$ and set
\begin{equation}\label{eq:coefficient-iterates}
 g_j=g_{j-1}+\varepsilon_jw\cos(2\pi k_j\,\cdot)
 \quad\text{for }j\geq1.
\end{equation}
By \eqref{eq:coefficient-amplitudes}, all these functions, and their
uniform limit $g$, belong to $\mathcal B$.

Suppose that $g_{j-1}$ has been chosen. Put
$D_j=DF(g_{j-1})[w]$, $A_j=\overline{D_j}$, and
$f_j=F(g_{j-1})-\overline{F(g_{j-1})}$.
For a positive integer $k$, write
$\tau_k=\|k\alpha\|_{\R/\Z}$ and
$N(k)=\lfloor(8\tau_k)^{-1}\rfloor$ whenever $\tau_k<1/16$.
There is a sequence $k\to\infty$ with $\tau_k\to0$, since $\alpha$
is irrational. Along this sequence, $N(k)\to\infty$ and, for $n\in\Z$ with
$0\leq n<N(k)$,
\begin{equation}\label{eq:coefficient-slow-cosine}
 h_{k,n}:=\cos(2\pi k n\alpha)\geq\tfrac12,
 \qquad h_{k,0}\geq h_{k,1}\geq\cdots\geq h_{k,N(k)-1}.
\end{equation}

By Lemma~\ref{lem:mean}, uniform averaging for the irrational
rotation gives
\begin{equation}\label{eq:coefficient-old-sum}
 \left|\sum_{n=0}^{N-1}f_j(n\alpha)\right|
 \leq \frac{C_3\varepsilon_jN}{32}
 \quad\text{for all sufficiently large }N.
\end{equation}
It also gives
\begin{equation}\label{eq:coefficient-partial-sums}
 \max_{1\leq m\leq N}
 \left|\sum_{n=0}^{m-1}(D_j(n\alpha)-A_j)\right|
 \leq\frac{C_3N}{32}
 \quad\text{for all sufficiently large }N.
\end{equation}
Indeed, divide the inner sum by $m$ for $m$ above a fixed threshold;
the remaining finitely many sums are absorbed by increasing $N$.
By summation by parts, \eqref{eq:coefficient-slow-cosine} and
\eqref{eq:coefficient-partial-sums} imply
\begin{equation}\label{eq:coefficient-weighted-sum}
 \sum_{n=0}^{N(k)-1}h_{k,n}D_j(n\alpha)
 \geq\frac{C_3N(k)}2-\frac{C_3N(k)}{16}
 \quad\text{for all sufficiently large such }k.
\end{equation}
Here the endpoint term and the total variation of
$(h_{k,n})_{0\leq n<N(k)}$ have sum at most two. The estimate uses only $A_j\geq C_3$ from
\eqref{eq:coefficient-derivative-bounds}.

Define $H_{j,k}=DF(g_{j-1})[w\cos(2\pi k\,\cdot)]$.
By \eqref{eq:coefficient-modulation},
$\|H_{j,k}-\cos(2\pi k\,\cdot)D_j\|_\infty\to0$ along the chosen
sequence. Moreover, $\overline{H_{j,k}}\to0$: the integral of
$\cos(2\pi k\,\cdot)D_j$ tends to zero by uniform trigonometric
approximation of $D_j$, and the preceding norm difference tends to
zero. Consequently \eqref{eq:coefficient-weighted-sum} yields
\begin{equation}\label{eq:coefficient-linear-gain}
 \sum_{n=0}^{N(k)-1}
       \big(H_{j,k}(n\alpha)-\overline{H_{j,k}}\big)
 \geq\frac{C_3N(k)}4
 \quad\text{for all sufficiently large such }k.
\end{equation}
Since $\Psi(N)/N\to0$, we may now choose $k_j$ so large along this
sequence that \eqref{eq:coefficient-old-sum} and
\eqref{eq:coefficient-linear-gain} hold for $N_j=N(k_j)$, that
$N_j>N_{j-1}$, and that
\begin{equation}\label{eq:coefficient-scale-choice}
 \frac{\varepsilon_j^2N_j}{\Psi(N_j)}\geq j
 \quad\text{for }j\geq1.
\end{equation}

Taylor's theorem, \eqref{eq:coefficient-derivative-bounds}, and
\eqref{eq:coefficient-iterates} give
\[
 F(g_j)=F(g_{j-1})+\varepsilon_jH_{j,k_j}+Z_j,
 \qquad
 \|Z_j\|_\infty\leq\tfrac12C_5\varepsilon_j^2
 \quad\text{for }j\geq1.
\]
After subtracting means, the sum of $Z_j$ over $N_j$ iterates has
absolute value at most $C_5\varepsilon_j^2N_j$.
By $\|DF\|\leq C_4$ in \eqref{eq:coefficient-derivative-bounds},
the sum of $F(g)-F(g_j)$ over the same iterates, after subtracting
its mean, has absolute value at most
$2C_4N_j\sum_{l>j}\varepsilon_l$. Therefore, by
\eqref{eq:coefficient-old-sum}, \eqref{eq:coefficient-linear-gain},
and \eqref{eq:coefficient-amplitudes},
\[
 \sum_{n=0}^{N_j-1}\big(F(g)(n\alpha)-\overline{F(g)}\big)
 \geq\left(\frac14-\frac3{32}\right)
          C_3\varepsilon_jN_j
 \geq\frac{C_3\varepsilon_jN_j}{8}
 \quad\text{for }j\geq1.
\]
Together with \eqref{eq:coefficient-scale-choice}, this proves
\eqref{eq:coefficient-large-positive-sums}.
\end{proof}

\begin{lemma}\label{lem:coefficient-large-sums-compact-phases}
Assume the hypotheses on $F,g_0,w$ in
Lemma~\ref{lem:coefficient-large-sums}.
Let $\Psi:[1,\infty)\to[1,\infty)$ satisfy
$\Psi(t)/t\to0$ as $t\to\infty$.
Every neighborhood of $g_0$ contains a function $g\in\mathscr O$
for which there are $C_1>0$, positive numbers
$\varepsilon_j\to0$, increasing positive integers $N_j\to\infty$,
and a compact set $\mathcal P_0\subset\T$ such that
\begin{gather}
 0\in\mathcal P_0,\qquad \mathcal P_0=-\mathcal P_0,\qquad
 |\mathcal P_0|=0,\qquad \dim_{\mathrm H}\mathcal P_0=1,
 \label{eq:coefficient-compact-phase-properties}\\
 \inf_{\theta\in\mathcal P_0}
 \sum_{n=0}^{N_j-1}
 \bigl(F(g)(\theta+n\alpha)-\overline{F(g)}\bigr)
 \geq C_1\varepsilon_jN_j
 \quad\text{for }j\geq1,
 \label{eq:coefficient-compact-positive-sums}\\
 \frac{\varepsilon_j^2N_j}{\Psi(N_j)}\longrightarrow\infty
 \quad\text{as }j\to\infty.
 \label{eq:coefficient-compact-scales}
\end{gather}
\end{lemma}

\begin{proof}
Choose a closed ball $\mathcal B$ about $g_0$, contained in
$\mathscr O$, in the prescribed neighborhood, and in the neighborhood where
\eqref{eq:coefficient-modulation} holds. As in the proof of
Lemma~\ref{lem:coefficient-large-sums}, decrease its radius so that
\[
 \overline{DF(h)[w]}\geq C_2>0,\qquad
 \|DF(h)\|\leq C_3,\qquad \|D^2F(h)\|\leq C_4
 \quad\text{for }h\in\mathcal B.
\]
Choose $q\in(0,1)$ and $\varepsilon_1>0$ so that
$\varepsilon_j=\varepsilon_1q^{j-1}$ satisfies
\begin{equation}\label{eq:coefficient-compact-amplitudes}
 \sum_{j\geq1}\varepsilon_j<\operatorname{radius}(\mathcal B),\qquad
 C_4\varepsilon_j\leq C_2/32,\qquad
 2C_3\sum_{l>j}\varepsilon_l\leq C_2\varepsilon_j/32
 \quad\text{for }j\geq1.
\end{equation}
We shall choose positive integers $k_j$ and set
$g_j=g_{j-1}+\varepsilon_jw\cos(2\pi k_j\,\cdot)$ for $j\geq1$.
Equation~\eqref{eq:coefficient-compact-amplitudes} then places
every $g_j$, and their uniform limit $g$, in $\mathcal B$.

Suppose that $g_{j-1}$ and $k_{j-1}$ have been chosen, with
$k_0=1$. Put $D_j=DF(g_{j-1})[w]$, $A_j=\overline{D_j}$, and
$f_j=F(g_{j-1})-\overline{F(g_{j-1})}$.
By Lemma~\ref{lem:mean}, there is an integer $L_j\geq1$ such that
\begin{equation}\label{eq:coefficient-compact-uniform-means}
 \begin{aligned}
 \left|\sum_{n=0}^{N-1}f_j(\theta+n\alpha)\right|
   &\leq C_2\varepsilon_jN/32,\\
 \max_{1\leq m\leq N}
 \left|\sum_{n=0}^{m-1}\bigl(D_j(\theta+n\alpha)-A_j\bigr)\right|
   &\leq C_2N/32
 \end{aligned}
 \quad\text{for }N\geq L_j,\ \theta\in\T.
\end{equation}
For the second bound, the uniform mean estimate controls the
partial sums above a fixed length; the finitely many shorter
lengths have uniformly bounded sums and are absorbed by increasing
$L_j$.

Restrict $k$ to positive multiples of $k_{j-1}$. Since
$k_{j-1}\alpha$ is irrational, these multiples contain an
unbounded sequence with
$\tau_k=\|k\alpha\|_{\R/\Z}\to0$.
For $\tau_k<1/16$, put $N(k)=\lfloor(8\tau_k)^{-1}\rfloor$ and
$h_{k,n}(\theta)=\cos(2\pi k(\theta+n\alpha))$ for $0\leq n<N(k)$.
If $\dist(k\theta,\Z)\leq1/(96\pi)$, choose representatives
$\zeta,\beta\in\R$ of $k\theta,k\alpha$ with
$|\zeta|\leq1/(96\pi)$ and $|\beta|=\tau_k$.
Then $|2\pi(\zeta+n\beta)|\leq1/48+\pi/4<\pi/3$.
Consequently
\begin{equation}\label{eq:coefficient-compact-cosine}
 \begin{gathered}
 h_{k,n}(\theta)\geq\tfrac12
 \quad\text{for }0\leq n<N(k),\\
 |h_{k,N(k)-1}(\theta)|+
 \sum_{n=0}^{N(k)-2}|h_{k,n+1}(\theta)-h_{k,n}(\theta)|
 \leq1+2\pi\tau_k(N(k)-1)<2,
 \end{gathered}
\end{equation}
for $\dist(k\theta,\Z)\leq1/(96\pi)$.
The variation bound follows from $|\cos x-\cos y|\leq|x-y|$.
Applying summation by parts to
\eqref{eq:coefficient-compact-uniform-means} and using
$A_j\geq C_2$, we obtain
\[
 \sum_{n=0}^{N(k)-1}h_{k,n}(\theta)D_j(\theta+n\alpha)
 \geq C_2N(k)/2-C_2N(k)/16
 \quad\text{for }N(k)\geq L_j,\
 \dist(k\theta,\Z)\leq1/(96\pi).
\]

Set $H_{j,k}=DF(g_{j-1})[w\cos(2\pi k\,\cdot)]$.
By \eqref{eq:coefficient-modulation},
$\|H_{j,k}-\cos(2\pi k\,\cdot)D_j\|_\infty\to0$
along the selected sequence of integers $k$. Also $\overline{H_{j,k}}\to0$:
uniform trigonometric approximation of the fixed function $D_j$
shows that the mean of $\cos(2\pi k\,\cdot)D_j$ tends to zero.
The preceding bounds therefore give
\begin{equation}\label{eq:coefficient-compact-linear-gain}
 \sum_{n=0}^{N(k)-1}
 \bigl(H_{j,k}(\theta+n\alpha)-\overline{H_{j,k}}\bigr)
 \geq C_2N(k)/4
 \quad\text{for }\dist(k\theta,\Z)\leq1/(96\pi)
\end{equation}
for every sufficiently large $k$ in this sequence.

Set $N_0=0$. Choose $k_j$ from this sequence so that, with $N_j=N(k_j)$,
\begin{equation}\label{eq:coefficient-compact-frequency-choice}
 \begin{gathered}
 k_{j-1}\mid k_j,\qquad k_j/k_{j-1}\geq384\pi,\qquad
 k_j\geq e^{j^2},\qquad N_j>\max\{N_{j-1},L_j\},\\
 \varepsilon_j^2N_j/\Psi(N_j)\geq j
 \quad\text{for }j\geq1,
 \end{gathered}
\end{equation}
These choices are possible because the available
$k$ and $N(k)$ both tend to infinity and $\Psi(N)/N\to0$.
Lemma~\ref{lem:large-phase-cantor}, applied to $(k_j)$, gives a
compact set $\mathcal P_0$ with
\eqref{eq:coefficient-compact-phase-properties} and
$\dist(k_j\theta,\Z)\leq1/(96\pi)$ for every
$\theta\in\mathcal P_0$ and $j\geq1$.

After subtracting means, Taylor's theorem bounds the absolute value
of the sum of its second-order remainder by $C_4\varepsilon_j^2N_j$.
The bound $\|DF\|\leq C_3$ gives an absolute bound
$2C_3N_j\sum_{l>j}\varepsilon_l$ for the sum of $F(g)-F(g_j)$
after subtracting its mean.
Both sums are over $N_j$ iterates, and both estimates hold at every
phase because they use supremum norms. Combining them with
\eqref{eq:coefficient-compact-amplitudes},
\eqref{eq:coefficient-compact-uniform-means}, and
\eqref{eq:coefficient-compact-linear-gain}, we find
\[
 \sum_{n=0}^{N_j-1}
 \bigl(F(g)(\theta+n\alpha)-\overline{F(g)}\bigr)
 \geq\left(\tfrac14-\tfrac3{32}\right)C_2\varepsilon_jN_j
 \geq C_2\varepsilon_jN_j/8
 \quad\text{for }\theta\in\mathcal P_0,\ j\geq1.
\]
This proves \eqref{eq:coefficient-compact-positive-sums} with
$C_1=C_2/8$, while
\eqref{eq:coefficient-compact-frequency-choice} proves
\eqref{eq:coefficient-compact-scales}.
\end{proof}

Fix $\lambda>0$, and put
\begin{equation}\label{eq:coefficient-reference-constants}
 r_0=e^{-\lambda},\qquad s=r_0^2,\qquad
 D_0=\frac{r_0}{1-s}=\frac1{2\sinh\lambda},\qquad
 w(\theta)=\cos(2\pi\theta)
 \quad\text{for }\theta\in\T.
\end{equation}

\begin{lemma}\label{lem:coefficient-prescribed-spatial}
For $g\in C(\T;\R)$, define
\begin{equation}\label{eq:coefficient-spatial-map}
 r_g=r_0e^{Rg-g},\qquad \sigma_g=-\log r_g=\lambda+g-Rg,
 \qquad
 F_1(g)=r_0\sum_{j=0}^{\infty}s^j
          \exp(2R^{j+1}g-g-Rg).
\end{equation}
For $g$ sufficiently close to zero, one has $0<r_g<1$, and the
uniformly convergent series $d_g=F_1(g)$ is the unique bounded solution of
\begin{equation}\label{eq:coefficient-increment-recursion}
 d_g=r_g+r_g(Rr_g)(Rd_g).
\end{equation}
The map $F_1$ is twice continuously Fr\'echet differentiable.
It satisfies \eqref{eq:coefficient-modulation} on every sufficiently
small ball, and
\begin{equation}\label{eq:coefficient-spatial-mean-variation}
 \overline{DF_1(\epsilon w)[w]}>0
 \quad\text{for every sufficiently small }\epsilon>0.
\end{equation}
\end{lemma}

\begin{proof}
For $\|g\|_\infty<\lambda/4$, the first formula in
\eqref{eq:coefficient-spatial-map} gives $0<r_g<e^{-\lambda/2}<1$.
Iteration of \eqref{eq:coefficient-increment-recursion}, followed
by telescoping the exponents, gives
\[
 d_g=r_g\sum_{j=0}^{\infty}\prod_{l=1}^j(R^lr_g)^2
     =r_0\sum_{j=0}^{\infty}s^j
         \exp(2R^{j+1}g-g-Rg).
\]
The products decay uniformly. They also show that two bounded
solutions of \eqref{eq:coefficient-increment-recursion} coincide.

Put $L_j=2R^{j+1}-I-R$ for $j\geq0$. Since $\|L_j\|\leq4$,
the series and its first two differentiated series converge uniformly
on each bounded set. In particular,
\begin{equation}\label{eq:coefficient-spatial-derivative}
 DF_1(g)[v]=r_0\sum_{j=0}^{\infty}s^je^{L_jg}L_jv
 \quad\text{for }g,v\in C(\T;\R).
\end{equation}
For fixed real $g$, the series in
\eqref{eq:coefficient-spatial-derivative} also defines the
complex-linear extension of $DF_1(g)$ to $C(\T;\C)$. The identity
$RM_k=e^{2\pi i k\alpha}M_kR$ gives
\[
 \|L_jM_k-M_kL_j\|
 \leq(2j+3)|e^{2\pi i k\alpha}-1|
 \quad\text{for }j\geq0,\ k\in\N.
\]
Multiplication by $e^{L_jg}$ commutes with $M_k$. Thus
\eqref{eq:coefficient-spatial-derivative}, the convergence of
$\sum_{j\geq0}(2j+3)s^j$, and taking real parts prove
\eqref{eq:coefficient-modulation}.

Finally, $L_jw(\theta+1/2)=-L_jw(\theta)$. By
\eqref{eq:coefficient-spatial-derivative},
\[
 \overline{DF_1(\epsilon w)[w]}
 =r_0\sum_{j=0}^{\infty}s^j
       \int_{\T}(L_jw)\sinh(\epsilon L_jw)\,d\theta>0
 \quad\text{for }\epsilon>0.
\]
Each integral is nonnegative, and the term $j=0$ is positive because
$L_0w=Rw-w$ is nonzero. This proves
\eqref{eq:coefficient-spatial-mean-variation}.
\end{proof}

\begin{lemma}\label{lem:coefficient-prescribed-derivative}
For every $g\in C(\T;\R)$ sufficiently close to zero,
put $d_g=D_0+Rg-g$. There is a unique $r_g$ in a fixed small
supremum-norm ball about $r_0$ satisfying
\begin{equation}\label{eq:coefficient-derivative-map}
 r_g=\frac{d_g}{1+(Rr_g)(Rd_g)}.
\end{equation}
It satisfies $0<r_g<1$, and $d_g$ is the unique bounded solution of
\eqref{eq:coefficient-increment-recursion}. The map
$F_2(g)=-\log r_g$ is twice continuously Fr\'echet differentiable
and satisfies \eqref{eq:coefficient-modulation} on a neighborhood
of zero. Moreover,
\begin{equation}\label{eq:coefficient-derivative-mean-variation}
 \overline{DF_2(\epsilon w)[w]}>0
 \quad\text{for every sufficiently small }\epsilon>0.
\end{equation}
\end{lemma}

\begin{proof}
At $g=0$, equation \eqref{eq:coefficient-derivative-map} has the
constant solution $r_0$, and the derivative of its right-hand side
with respect to $Rr_g$ is $-s$. Since $s<1$, continuity gives
fixed balls about $0$ and $r_0$ on which this right-hand side is
a uniform contraction in $r_g$. Decreasing the first ball makes
the second ball invariant. The contraction theorem therefore
gives $r_g$, and the balls can be chosen so that $d_g>0$ and
$0<r_g<1$. Multiplication of
\eqref{eq:coefficient-derivative-map} by its denominator gives
\eqref{eq:coefficient-increment-recursion}. Its bounded solution
is unique by the product estimate used in
Lemma~\ref{lem:coefficient-prescribed-spatial}.

To record the differentiability and its uniform bounds, define
\begin{equation}\label{eq:coefficient-linearized-coefficients}
 a_g=\frac{r_g^2Rd_g}{d_g},\qquad
 b_g=\frac{r_g}{d_g},\qquad
 c_g=\frac{r_g^2Rr_g}{d_g}.
\end{equation}
On sufficiently small balls, $\|a_g\|_\infty\leq q_0<1$.
For $g$ in such a ball and $v\in C(\T;\R)$, put
$\dot r=\left.\partial_\epsilon r_{g+\epsilon v}\right|_{\epsilon=0}$.
Differentiation of \eqref{eq:coefficient-derivative-map} gives
\begin{equation}\label{eq:coefficient-derivative-linearization}
 \dot r=(I+a_gR)^{-1}(b_gI-c_gR)(R-I)v,
 \qquad
 DF_2(g)[v]=-r_g^{-1}\dot r.
\end{equation}
The inverse is the uniformly convergent Neumann series. Difference
quotients in the fixed-point equation first give
\eqref{eq:coefficient-derivative-linearization}; differentiating
it once more gives continuous bounded second derivatives on a
smaller ball. This proves the asserted differentiability.

For fixed real $g$, the same formula in
\eqref{eq:coefficient-derivative-linearization} defines the
complex-linear extension of $DF_2(g)$ to $C(\T;\C)$.
Its multiplication operators commute with $M_k$, whereas
$\|RM_k-M_kR\|=|e^{2\pi i k\alpha}-1|$. The identity
\[
 [(I+a_gR)^{-1},M_k]
 =-(I+a_gR)^{-1}[I+a_gR,M_k](I+a_gR)^{-1}
\]
and $\|(I+a_gR)^{-1}\|\leq(1-q_0)^{-1}$ therefore show that the
commutator of $DF_2(g)$ and $M_k$ has norm at most a fixed multiple
of $|e^{2\pi i k\alpha}-1|$. Taking real parts gives
\eqref{eq:coefficient-modulation}.

For the mean variation, write
$\Lambda(\epsilon)=\overline{F_2(\epsilon w)}$, and put
$v=Rw-w$ and
$p=\left.\partial_\epsilon F_2(\epsilon w)\right|_{\epsilon=0}$.
Differentiating
$D_0+\epsilon v=e^{-F_2(\epsilon w)}
+e^{-F_2(\epsilon w)-RF_2(\epsilon w)}(D_0+\epsilon Rv)$
once gives
\begin{equation}\label{eq:coefficient-first-variation}
 D_0(I+sR)p=-(I-sR)v,
 \qquad \Lambda'(0)=0.
\end{equation}
The mean of its second derivative gives
\begin{equation}\label{eq:coefficient-second-variation}
 D_0(1+s)\Lambda''(0)
 =r_0\overline{p^2}+sD_0\overline{(p+Rp)^2}
       -2s\overline{(p+Rp)Rv}.
\end{equation}
Let $z=e^{2\pi i\alpha}$ and $x=\operatorname{Re}z$.
Equation \eqref{eq:coefficient-first-variation} yields
\[
 \begin{gathered}
 m(z)=-\frac{1-sz}{D_0(1+sz)},\\
 p(\theta)=\operatorname{Re}\big(m(z)(z-1)e^{2\pi i\theta}\big)
 \quad\text{for }\theta\in\T.
 \end{gathered}
\]
Substitution in \eqref{eq:coefficient-second-variation} gives
\begin{equation}\label{eq:coefficient-positive-second-variation}
 \Lambda''(0)
 =\frac{|z-1|^2(1-s)(1+s^2+4s+2sx)}
        {2D_0^2(1+s)(1+s^2+2sx)}>0.
\end{equation}
The numerator in \eqref{eq:coefficient-positive-second-variation}
simplifies by the identity
\[
 \begin{split}
 &(1+s+2sx)(1+s^2-2sx)
       +2s(1+x)(1-s^2-2s+2sx)\\
 &\hspace{20mm}=(1-s)(1+s^2+4s+2sx).
 \end{split}
\]
The denominator in \eqref{eq:coefficient-positive-second-variation}
is positive because $0<s<1$, and its last numerator factor is at
least $(1+s)^2$. Also $z\ne1$ because $\alpha$ is irrational.
Since $\Lambda$ is twice continuously differentiable, equations
\eqref{eq:coefficient-first-variation} and
\eqref{eq:coefficient-positive-second-variation} prove
\eqref{eq:coefficient-derivative-mean-variation}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:coefficient-independent-corrections}]
Choose the unique $\lambda>0$ satisfying
$2\lambda\sinh\lambda-2\cosh\lambda+2=a_0$; the left-hand side
has derivative $2\lambda\cosh\lambda>0$ and ranges from zero to
infinity. Retain \eqref{eq:coefficient-reference-constants}.
For any positive $r\in C(\T;\R)$ sufficiently close to $r_0$
in the supremum norm, define
\begin{equation}\label{eq:coefficient-general-calibration}
 \begin{gathered}
 \sigma=-\log r,\qquad B=2-r-\frac1{R^{-1}r},\\
 d=r\sum_{j=0}^{\infty}\prod_{l=1}^j(R^lr)^2,\\
 \mu=\overline\sigma,\quad D=\overline d,\quad
 E_*=\frac\mu D,\quad V=B+E_*.
 \end{gathered}
\end{equation}
At $r=r_0$, one has $B=2-2\cosh\lambda<0$, $D=D_0$, and $V=a_0$.
The series in \eqref{eq:coefficient-general-calibration} converges
locally uniformly in $r$, so $B,d,\mu,D,E_*$, and $V$ depend
continuously on $r$. Thus $r$ can be restricted to a neighborhood
of $r_0$ in which $B<0$, $V>0$, and
$\|V-a_0\|_\infty<\varepsilon_0$.

The positive-mode construction and its derivative recursion
(Lemmas~\ref{lem:B-negative} and~\ref{lem:d-series}) give
$\mu_B(0)=\mu$ and $\mu'_B(0)=D$. The constant-shift identities
\eqref{eq:shift-spectral} then yield
\[
 \mu_V(E_*)=\mu,\qquad \mu'_V(E_*)=D,
 \qquad E_*\mu'_V(E_*)=\mu_V(E_*).
\]
Here the same positive-mode proof applies to an arbitrary
$\sigma$ sufficiently close to $\lambda$: its increments are
positive, their mean is $\mu$, and $B<0$ puts zero above the
spectrum. By Lemma~\ref{lem:minimizer}, $E_*$ is the unique global
minimizer. Moreover, $E_* >\max V$ because $B<0$, and $c_*=1/D$.

Apply Lemma~\ref{lem:coefficient-large-sums} to $F_1$ at
$g_0=\epsilon w$, with $\epsilon>0$ sufficiently small.
Use $r_g,d_g,\sigma_g$ from
Lemma~\ref{lem:coefficient-prescribed-spatial}, which verifies all
the required hypotheses. The resulting function $g$ may be taken so close to
zero that \eqref{eq:coefficient-general-calibration} applies to
$r_g$. The identity $\sigma_g=\lambda+g-Rg$ gives
\[
 S_{E_*}(n;\theta)-\lambda n
 =g(\theta)-g(\theta+n\alpha)
 \quad\text{for }n\in\Z,\ \theta\in\T.
\]
On the other hand, $d_g=F_1(g)$ is exactly the energy derivative
at the calibrated energy by \eqref{eq:coefficient-increment-recursion}
and uniqueness of its bounded solution. Thus
\eqref{eq:coefficient-large-positive-sums} is the asserted positive
growth of $P_{E_*}(N_j;0)-DN_j$. This constructs $V_1$ and proves
\eqref{eq:coefficient-first-independent}.

Apply the same lemma to $F_2$ at an arbitrarily small
$g_0=\epsilon w$, using
Lemma~\ref{lem:coefficient-prescribed-derivative}.
Use $r_g,d_g$ from that lemma, and put $\sigma_g=-\log r_g$.
For the resulting $g$, equation \eqref{eq:coefficient-derivative-map} and uniqueness
in \eqref{eq:coefficient-increment-recursion} identify
$d_g=D_0+Rg-g$ with the energy derivative. Consequently
\[
 P_{E_*}(n;\theta)-D_0n
 =g(\theta+n\alpha)-g(\theta)
 \quad\text{for }n\in\Z,\ \theta\in\T.
\]
The function $F_2(g)=\sigma_g$ supplies the positive sums in
\eqref{eq:coefficient-large-positive-sums}. Calibration by
\eqref{eq:coefficient-general-calibration}, now with
$\mu=\overline{F_2(g)}$ and $D=D_0$, constructs $V_2$ and proves
\eqref{eq:coefficient-second-independent}. The same construction
with the prescribed $\Psi$ proves the final assertion.
\end{proof}

\begin{proof}[Phase-zero comparison for Corollary~\ref{cor:coefficient-phase-data-delays}]
Assume first that $\Omega$ is nondecreasing and takes values in $[1,\infty)$.
Choose $\lambda$ and $D_0$ as in the proof of
Proposition~\ref{prop:coefficient-independent-corrections}.
Restrict the domains of $F_1$ and $F_2$ to sufficiently small balls
about zero so that the resulting means satisfy
\begin{equation}\label{eq:coefficient-delay-v2-parameter-bounds}
 \lambda/2\leq\mu_i\leq2\lambda,\qquad
 D_0/2\leq D_i:=1/c_i\leq2D_0
 \quad\text{for }i\in\{1,2\}.
\end{equation}
Set $C_1=1+4D_0$ and apply
Lemma~\ref{lem:coefficient-large-sums} separately to $F_1$ and $F_2$ with
\begin{equation}\label{eq:coefficient-delay-v2-scale}
 \Psi(x)=\Omega(C_1x)+\log(x+2)
 \quad\text{for }x\geq1.
\end{equation}
Thus $\Psi$ and the bounds
\eqref{eq:coefficient-delay-v2-parameter-bounds} are fixed before
the amplitudes and frequencies are selected. The coefficients $V_i$
and their minimising energies $E_i$ are then fixed.

Consider first $V_1$, and suppress the index $i=1$. Write $E=E_1$, $\mu=\mu_1$, $c=c_1$, and $D=1/c$. Set
$S(n)=S_{E,V_1}(n;0)$ and $P(n)=P_{E,V_1}(n;0)$ for $n\in\Z$.
In this case, $u=u_1$ and the transition kernel is the one
associated with $V_1$.
Proposition~\ref{prop:coefficient-independent-corrections} gives constants $C_2,C_3>0$, amplitudes
$\varepsilon_j\to0$, and increasing integers $N_j\to\infty$
such that
\begin{equation}\label{eq:coefficient-delay-v2-first-sums}
 \begin{gathered}
 |S(n)-\mu n|\leq C_2
 \quad\text{for }n\in\Z,\\
 P(N_j)-DN_j\geq C_3\varepsilon_jN_j
 \quad\text{for }j\in\N,\\
 \frac{\varepsilon_j^2N_j}{\Psi(N_j)}\longrightarrow\infty
 \quad\text{as }j\to\infty.
 \end{gathered}
\end{equation}
For a fixed number $q_1>0$ to be chosen below, put
\begin{equation}\label{eq:coefficient-delay-v2-first-times}
 t_j=DN_j+q_1\varepsilon_j^2N_j
 \quad\text{for }j\geq1.
\end{equation}
Since $t_j/N_j\to D>0$, a subsequence makes the $t_j$ strictly
increasing; retain its indices for the sequences $N_j$ and
$\varepsilon_j$ as well.

Fix a finitely supported initial sequence $u_0$, and take
$M\in\N$ such that $u_0(m)=0$ for $|m|>M$.
The comparison principle and \eqref{eq:intro-kernel} give
\begin{equation}\label{eq:coefficient-delay-v2-comparison}
 u(t,n;0)\leq
 \sum_{|m|\leq M}u_0(m)e^{Et-S(n)+S(m)}p_{E,0}(t;n,m)
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}
The increment of $P$ is positive. For integers
$N_j\leq n\leq2N_j$ and $|m|\leq M$, and for $0\leq t\leq t_j$,
\eqref{eq:coefficient-delay-v2-first-sums} gives
\begin{equation}\label{eq:coefficient-delay-v2-time-difference}
 P(n)-P(m)-t
 \geq C_3\varepsilon_jN_j-q_1\varepsilon_j^2N_j-P(m)
 \geq\tfrac12C_3\varepsilon_jN_j,
\end{equation}
for all sufficiently large $j$.
The last step uses
$\varepsilon_j\to0$ and
$\varepsilon_jN_j\to\infty$, which follow from
\eqref{eq:coefficient-delay-v2-first-sums}.
On the same range, $N_j/2\leq n-m\leq3N_j$ for large $j$.
Writing $y=P(n)-P(m)-t$, we obtain
\[
 \min\left\{\frac{y^2}{n-m},|y|\right\}
 \geq\min\left\{\frac{C_3^2}{12},\frac{C_3}{2}\right\}
       \varepsilon_j^2N_j,
\]
for all sufficiently large $j$.
Consequently the global bound \eqref{eq:ap-green-global} supplies
constants $C_4,C_5>0$, depending only on the coefficient and
the fixed construction, such that, on the same range,
\begin{equation}\label{eq:coefficient-delay-v2-kernel}
 p_{E,0}(t;n,m)\leq C_4N_j^{-1/2}
                         e^{-C_5\varepsilon_j^2N_j},
\end{equation}
for all sufficiently large $j$.
The threshold for $j$ may depend
on $M$, whereas $C_5$ is fixed before $u_0$ is chosen.

Since $ED=\mu$, equations
\eqref{eq:coefficient-delay-v2-first-sums} and
\eqref{eq:coefficient-delay-v2-first-times} imply
\[
 Et-S(n)+S(m)\leq Eq_1\varepsilon_j^2N_j+C_2+S(m)
 \quad\text{for }0\leq t\leq t_j,\ n\geq N_j,\ |m|\leq M.
\]
Choose $q_1\leq C_5/(2E)$. From
\eqref{eq:coefficient-delay-v2-comparison} and
\eqref{eq:coefficient-delay-v2-kernel}, we then deduce
\[
 \sup_{\substack{0\leq t\leq t_j\\N_j\leq n\leq2N_j}}
 u(t,n;0)
 \leq C_6N_j^{-1/2}e^{-C_5\varepsilon_j^2N_j/2}
 \longrightarrow0
 \quad\text{as }j\to\infty.
\]
For $n>2N_j$, the bound $p_{E,0}\leq1$ in
\eqref{eq:coefficient-delay-v2-comparison} gives
\[
 \sup_{\substack{0\leq t\leq t_j\\n>2N_j}}u(t,n;0)
 \leq C_7e^{-\mu N_j+Eq_1\varepsilon_j^2N_j}
 \longrightarrow0
 \quad\text{as }j\to\infty.
\]
This proves \eqref{eq:coefficient-single-bound-time-region}
for $V_1$. The choice of $q_1$ uses only constants of the fixed
coefficient and the construction.

For $V_2$, use its corresponding sequences and set
$E=E_2$, $\mu=\mu_2$, $c=c_2$, and $D=1/c$. Here
$u=u_2$ and the transition kernel is associated with $V_2$. Set
$S(n)=S_{E,V_2}(n;0)$ for $n\in\Z$. Its positive increment
$\sigma$ makes $S$ increasing, and
Proposition~\ref{prop:coefficient-independent-corrections} gives
\begin{equation}\label{eq:coefficient-delay-v2-second-sums}
 \begin{gathered}
 S(N_j)-\mu N_j\geq C_8\varepsilon_jN_j
 \quad\text{for }j\in\N,\\
 \frac{\varepsilon_j^2N_j}{\Psi(N_j)}\longrightarrow\infty
 \quad\text{as }j\to\infty.
 \end{gathered}
\end{equation}
Choose $q_2\in(0,C_8/(2E)]$, and set
\begin{equation}\label{eq:coefficient-delay-v2-second-times}
 t_j=DN_j+q_2\varepsilon_jN_j
 \quad\text{for }j\geq1.
\end{equation}
As above, take an increasing subsequence of the $t_j$ and retain
the same indices in the other sequences. Monotonicity of $S$ yields
\[
 Et-S(n)\leq(Eq_2-C_8)\varepsilon_jN_j
 \leq-\tfrac12C_8\varepsilon_jN_j,
\]
for $j\in\N$, $0\leq t\leq t_j$, and $n\in\Z$ with $n\geq N_j$.
Applying \eqref{eq:coefficient-delay-v2-comparison} with
$p_{E,0}\leq1$ proves
\[
 \sup_{\substack{0\leq t\leq t_j\\n\geq N_j}}u(t,n;0)
 \leq C_9e^{-C_8\varepsilon_jN_j/2}\longrightarrow0
 \quad\text{as }j\to\infty.
\]
This proves \eqref{eq:coefficient-single-bound-time-region}
for $V_2$.

For either $i\in\{1,2\}$, restore the corresponding sequences
and put $\Delta_j=t_{i,j}-N_{i,j}/c_i$. Suppress the index $i$
in $N_{i,j},t_{i,j}$ in the next estimate.
Equations \eqref{eq:coefficient-delay-v2-first-times} and
\eqref{eq:coefficient-delay-v2-second-times} show that
$t_j/N_j\to1/c_i$. Hence \eqref{eq:coefficient-delay-v2-parameter-bounds}
implies $t_j\leq C_1N_j$ for large $j$. By monotonicity of
$\Omega$, \eqref{eq:coefficient-delay-v2-scale}, and the scale
conditions in \eqref{eq:coefficient-delay-v2-first-sums} and
\eqref{eq:coefficient-delay-v2-second-sums},
\begin{equation}\label{eq:coefficient-delay-v2-final-scale}
 \frac{\Delta_j}
 {\Omega(t_j)+\Omega(N_j)+\log(1+t_j)+\log(1+N_j)}
 \longrightarrow\infty
 \quad\text{as }j\to\infty.
\end{equation}
The level sets are eventually nonempty and have finite rightmost
sites by Lemmas~\ref{lem:local-invasion} and~\ref{lem:level-finite}.
For any $\delta\in(0,1/2)$,
\eqref{eq:coefficient-single-bound-time-region} is eventually
less than $\delta$. Thus
\[
 X_{\eta,i}^+(t_j;0)<N_j,\qquad
 \tau_{\eta,i}(N_j;0)>t_j
 \quad\text{for }\eta\in I_\delta
       \text{ and all sufficiently large }j.
\]
Since
$b_i(t_j)-N_j=c_i\Delta_j-(3/(2\mu_i))\log(1+t_j)$,
equation \eqref{eq:coefficient-delay-v2-final-scale} proves
\eqref{eq:coefficient-single-bound-position} and
\eqref{eq:coefficient-single-bound-arrival}. All subsequences and
times were chosen from the fixed coefficients before $u_0$ or
$\delta$ was specified.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:coefficient-compact-phase-delays}]
Choose a nondecreasing majorant $\widetilde\Omega\geq1$ by
Lemma~\ref{lem:sublinear-majorant}. Retain $\lambda,D_0$ and the
small neighborhoods used in the phase-zero comparison above, so that
\eqref{eq:coefficient-delay-v2-parameter-bounds} holds.
Set $C_1=1+4D_0$ and
$\Psi(x)=\widetilde\Omega(C_1x)+\log(x+2)$ for $x\geq1$.
Apply Lemma~\ref{lem:coefficient-large-sums-compact-phases}
at $g_0=\epsilon w$, with $\epsilon>0$ sufficiently small,
separately to the maps $F_1$ and $F_2$ from
Lemmas~\ref{lem:coefficient-prescribed-spatial}
and~\ref{lem:coefficient-prescribed-derivative}.
The calibration \eqref{eq:coefficient-general-calibration}
preserves the bounded corrections and identifies the two centered
sums with the required spectral sums. It therefore gives
$V_i,\mathcal P_i$, positive amplitudes $\varepsilon_{i,j}\to0$,
and increasing integers $N_{i,j}\to\infty$ such that
\begin{gather}
 P_{E_1,V_1}(N_{1,j};\theta)-N_{1,j}/c_1
   \geq C_2\varepsilon_{1,j}N_{1,j}
 \quad\text{for }\theta\in\mathcal P_1,\ j\geq1,
 \label{eq:coefficient-compact-first-sum}\\
 S_{E_2,V_2}(N_{2,j};\theta)-\mu_2N_{2,j}
   \geq C_3\varepsilon_{2,j}N_{2,j}
 \quad\text{for }\theta\in\mathcal P_2,\ j\geq1,
 \label{eq:coefficient-compact-second-sum}\\
 \frac{\varepsilon_{i,j}^2N_{i,j}}{\Psi(N_{i,j})}
   \longrightarrow\infty
 \quad\text{as }j\to\infty,\ \text{for }i\in\{1,2\}.
 \label{eq:coefficient-compact-calibrated-scale}
\end{gather}
Here $C_2,C_3>0$ depend only on the two constructions. All
coefficient properties in
Proposition~\ref{prop:coefficient-independent-corrections}
are retained; the positive sums at phase zero follow because
$0\in\mathcal P_i$.

We verify the phase uniformity of the nonlinear estimates.
For every fixed integer $M\geq1$, continuity of the spectral
increments and their energy derivatives gives
\begin{equation}\label{eq:coefficient-compact-finite-source}
 \sup_{\substack{\theta\in\T\\m\in\Z,\ |m|\leq M}}
 \bigl(|S_{E_i,V_i}(m;\theta)|+|P_{E_i,V_i}(m;\theta)|\bigr)
 \leq C_4(M)
 \quad\text{for }i\in\{1,2\}.
\end{equation}
For $V_1$, write $S=S_{E_1,V_1}$ and $P=P_{E_1,V_1}$, and put
$T_{1,j}=N_{1,j}/c_1+q_1\varepsilon_{1,j}^2N_{1,j}$,
where $q_1>0$ will be fixed below.
The positive increments of $P$,
\eqref{eq:coefficient-compact-first-sum}, and
\eqref{eq:coefficient-compact-finite-source} imply
\[
 P(n;\theta)-P(m;\theta)-t
 \geq\tfrac12C_2\varepsilon_{1,j}N_{1,j}
 \quad\text{for }\theta\in\mathcal P_1,\ 0\leq t\leq T_{1,j},\
 N_{1,j}\leq n\leq2N_{1,j},\ |m|\leq M
\]
for all sufficiently large $j$. The threshold may depend on $M$.
On this range $N_{1,j}/2\leq n-m\leq3N_{1,j}$ for large $j$.
The global kernel estimate \eqref{eq:ap-green-global} is uniform
in the phase, so it gives constants $C_5,C_6>0$, independent of
$M$ and $q_1$, such that
\[
 p_{E_1,\theta}(t;n,m)
 \leq C_5N_{1,j}^{-1/2}
              e^{-C_6\varepsilon_{1,j}^2N_{1,j}}
 \quad\text{on the preceding range for all sufficiently large }j.
\]
Choose $q_1\leq C_6/(2E_1)$.
Using the uniform bound on $S(n;\theta)-\mu_1n$, linear
comparison as in \eqref{eq:coefficient-delay-v2-comparison}
now yields, for each fixed datum supported in $[-M,M]$,
\begin{equation}\label{eq:coefficient-compact-first-smallness}
 \begin{aligned}
 &\sup_{\substack{\theta\in\mathcal P_1\\0\leq t\leq T_{1,j}\\
                         n\in\Z,\ n\geq N_{1,j}}}
                  u_1(t,n;\theta,u_0)\\
 &\quad\leq C_7\left(
 N_{1,j}^{-1/2}e^{-C_6\varepsilon_{1,j}^2N_{1,j}/2}
 +e^{-\mu_1N_{1,j}+E_1q_1\varepsilon_{1,j}^2N_{1,j}}
 \right)\longrightarrow0
 \quad\text{as }j\to\infty.
 \end{aligned}
\end{equation}
The second term uses $p_{E_1,\theta}\leq1$ for $n>2N_{1,j}$.
For $|m|\leq M$, the factors $e^{S(m;\theta)}$ are bounded uniformly
in $\theta$ by \eqref{eq:coefficient-compact-finite-source}.

For $V_2$, choose $0<q_2\leq C_3/(2E_2)$ and put
$T_{2,j}=N_{2,j}/c_2+q_2\varepsilon_{2,j}N_{2,j}$.
Since $S_{E_2,V_2}$ has positive increments,
\eqref{eq:coefficient-compact-second-sum} gives
$E_2t-S_{E_2,V_2}(n;\theta)
\leq-C_3\varepsilon_{2,j}N_{2,j}/2$ whenever
$\theta\in\mathcal P_2$, $n\geq N_{2,j}$, and
$0\leq t\leq T_{2,j}$. By linear comparison,
$p_{E_2,\theta}\leq1$, and
\eqref{eq:coefficient-compact-finite-source},
\begin{equation}\label{eq:coefficient-compact-second-smallness}
 \sup_{\substack{\theta\in\mathcal P_2\\0\leq t\leq T_{2,j}\\
                         n\in\Z,\ n\geq N_{2,j}}}
 u_2(t,n;\theta,u_0)
 \leq C_8e^{-C_3\varepsilon_{2,j}N_{2,j}/2}\longrightarrow0
 \quad\text{as }j\to\infty.
\end{equation}
The constants $C_7,C_8$ may depend on the fixed datum; the choices
of $q_1,q_2$ and both time sequences precede that datum.

For each $i$, retain an increasing subsequence of $T_{i,j}$.
Since $T_{i,j}/N_{i,j}\to1/c_i$, the argument leading to
\eqref{eq:coefficient-delay-v2-final-scale}, with
\eqref{eq:coefficient-compact-calibrated-scale}, gives
\begin{equation}\label{eq:coefficient-compact-final-scale}
 \frac{T_{i,j}-N_{i,j}/c_i}
 {\widetilde\Omega(T_{i,j})+\widetilde\Omega(N_{i,j})
       +\log(1+T_{i,j})+\log(1+N_{i,j})}
 \longrightarrow\infty
 \quad\text{as }j\to\infty,\ \text{for }i\in\{1,2\}.
\end{equation}
Discard finitely many further indices so that $T_{i,j}\geq2$,
and set $t_{i,j}=T_{i,j}-1$. By monotonicity of
$\widetilde\Omega$ and its eventual domination of $\Omega$,
\eqref{eq:coefficient-compact-final-scale} remains valid with
$T_{i,j}$ replaced by $t_{i,j}$ and
$\widetilde\Omega$ replaced by $\Omega$.

Fix an integer $L\geq0$ and a nonzero finitely supported $u_0$.
For $|k|\leq L$, put $w_{0,k}(m)=u_0(m-k)$ for $m\in\Z$.
Translation and uniqueness give
\[
 u_i(t,n;\vartheta+k\alpha,u_0)
   =u_i(t,n+k;\vartheta,w_{0,k})
 \quad\text{for }t\geq0,\ n\in\Z,\ \vartheta\in\T.
\]
Define the positive time-one heat weights by
$h_k=(e^\Delta\mathbf1_{\{0\}})(k)
=e^{-2}\sum_{r\geq0}(r!(r+|k|)!)^{-1}$ for $k\in\Z$.
The reaction is nonnegative on $[0,1]$. Variation of constants
and symmetry of these weights therefore imply
\[
 u_i(t,n+k;\vartheta,w_{0,k})
 \leq h_k^{-1}u_i(t+1,n;\vartheta,w_{0,k})
 \quad\text{for }t\geq0,\ n\in\Z,\ \vartheta\in\T.
\]
By \eqref{eq:coefficient-compact-first-smallness} and
\eqref{eq:coefficient-compact-second-smallness}, it follows that
\begin{equation}\label{eq:coefficient-compact-translated-smallness}
 \begin{aligned}
 &\sup_{\substack{\theta\in\mathcal P_{i,L}\\0\leq t\leq t_{i,j}\\
                         n\in\Z,\ n\geq N_{i,j}}}
                     u_i(t,n;\theta,u_0)\\
 &\quad\leq\max_{|k|\leq L}\left[h_k^{-1}
 \sup_{\substack{\vartheta\in\mathcal P_i\\0\leq s\leq T_{i,j}\\
                         n\in\Z,\ n\geq N_{i,j}}}
                     u_i(s,n;\vartheta,w_{0,k})\right]
 \longrightarrow0
 \quad\text{as }j\to\infty,\ \text{for }i\in\{1,2\}.
 \end{aligned}
\end{equation}
There are only finitely many shifted data in this maximum.
This proves \eqref{eq:coefficient-compact-time-region}.

Fix $\delta\in(0,1/2)$. Comparison with the homogeneous logistic equation having
coefficient $\min V_i$ and initial value $u_0$, followed by
Lemma~\ref{lem:local-invasion}, gives local invasion uniformly
in phase. The exponential bound in the proof of
Lemma~\ref{lem:level-finite}, with coefficient $\max V_i$,
is also uniform in phase. Thus the rightmost level sites at
$t_{i,j}$ are finite integers for all sufficiently large $j$,
uniformly for $\theta\in\mathcal P_{i,L}$ and $\eta\in I_\delta$.
Once \eqref{eq:coefficient-compact-translated-smallness} is less
than $\delta$, we have
\[
 X^+_{\eta,i}(t_{i,j};\theta,u_0)<N_{i,j},\qquad
 \tau_{\eta,i}(N_{i,j};\theta,u_0)>t_{i,j}
 \quad\text{for }\theta\in\mathcal P_{i,L},\ \eta\in I_\delta.
\]
Since $b_i(t)=c_it-(3/(2\mu_i))\log(1+t)$,
\eqref{eq:coefficient-compact-final-scale}, in its shifted form,
now proves \eqref{eq:coefficient-compact-position} and
\eqref{eq:coefficient-compact-arrival}.
All subsequences and discarded indices were selected before
$L,u_0$, and $\delta$. Finally, each fixed phase in
$\mathcal P_i^\infty$ belongs to some $\mathcal P_{i,L}$;
this union is dense because $0\in\mathcal P_i$ and $\alpha$
is irrational. This proves Corollary~\ref{cor:coefficient-compact-phase-delays}.
Taking $\theta=0$ also gives Corollary~\ref{prop:coefficient-single-bound-delays}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:coefficient-exponential-data-delays}]
Fix $i$ and a number $\beta>0$ for which
\eqref{eq:coefficient-exponential-data-sum} is finite.
Uniform averaging of the spectral increments gives
$S_{E_i,V_i}(m;\theta)=\mu_i m+o(|m|)$ as $m\to\pm\infty$,
uniformly for $\theta\in\T$; see Lemma~\ref{lem:mean}.
Consequently there is $C_9>0$ such that
\begin{equation}\label{eq:coefficient-exponential-data-spectral-envelope}
 \begin{aligned}
 S_{E_i,V_i}(m;\theta)&\leq(\mu_i+\beta/2)m+C_9
 &&\text{for }m\in\Z,\ m\geq0,\ \theta\in\T,\\
 S_{E_i,V_i}(m;\theta)&\leq(\mu_i/2)m+C_9
 &&\text{for }m\in\Z,\ m<0,\ \theta\in\T.
 \end{aligned}
\end{equation}
By \eqref{eq:coefficient-exponential-data-sum},
\eqref{eq:coefficient-exponential-data-spectral-envelope}, and
$0\leq u_0\leq1$, there is $C_{10}>0$ such that
\begin{equation}\label{eq:coefficient-exponential-data-critical-sum}
 \sup_{\theta\in\T}\sum_{m\in\Z}
 e^{S_{E_i,V_i}(m;\theta)}u_0(m)\leq C_{10}.
\end{equation}
These constants may depend on the fixed datum and on $\beta$.
The positive linear kernel representation and comparison give
\begin{equation}\label{eq:coefficient-exponential-data-comparison}
 u_i(t,n;\theta,u_0)
 \leq e^{E_it-S_{E_i,V_i}(n;\theta)}
       \sum_{m\in\Z}e^{S_{E_i,V_i}(m;\theta)}u_0(m)
                      p_{E_i,\theta}(t;n,m),
\end{equation}
for $t\geq0$, $n\in\Z$, and $\theta\in\T$.
The series is finite by
\eqref{eq:coefficient-exponential-data-critical-sum} and
$0\leq p_{E_i,\theta}\leq1$.

Retain $T_{i,j}=t_{i,j}+1$, the amplitudes, and the constants
chosen in the proof of
Corollary~\ref{cor:coefficient-compact-phase-delays}.
Consider first $i=1$, and write
$E=E_1$, $\mu=\mu_1$, $N_j=N_{1,j}$,
$\varepsilon_j=\varepsilon_{1,j}$, and $T_j=T_{1,j}$.
Put $S(n;\theta)=S_{E_1,V_1}(n;\theta)$ and
$P(n;\theta)=P_{E_1,V_1}(n;\theta)$ for $n\in\Z$ and
$\theta\in\T$.
The bounded spatial correction gives $C_{11}>0$ such that
\begin{equation}\label{eq:coefficient-exponential-data-spatial-bound}
 |S(n;\theta)-\mu n|\leq C_{11}
 \quad\text{for }n\in\Z,\ \theta\in\T.
\end{equation}
By positivity and continuity of the increments of $P$, define
\[
 C_{12}=\max_{\theta\in\T}P(1;\theta)>0,
 \qquad C_{13}=\frac{C_2}{4C_{12}},
\]
where $C_2$ is the constant in
\eqref{eq:coefficient-compact-first-sum}.
Since $P(0;\theta)=0$, its increments imply
\begin{equation}\label{eq:coefficient-exponential-data-increment-bound}
 P(m;\theta)\leq C_{12}\max\{m,0\}
 \quad\text{for }m\in\Z,\ \theta\in\T.
\end{equation}

For $N_j\leq n\leq2N_j$ and $0\leq t\leq T_j$, split the
source sum in \eqref{eq:coefficient-exponential-data-comparison}
into $m<-N_j$, $-N_j\leq m\leq C_{13}\varepsilon_jN_j$, and
$m>C_{13}\varepsilon_jN_j$.
On the middle range, monotonicity of $P$,
\eqref{eq:coefficient-compact-first-sum}, and
\eqref{eq:coefficient-exponential-data-increment-bound} give
\begin{equation}\label{eq:coefficient-exponential-data-clock-gap}
 \begin{gathered}
 P(n;\theta)-P(m;\theta)-t
 \geq \tfrac34C_2\varepsilon_jN_j-q_1\varepsilon_j^2N_j
 \geq\tfrac12C_2\varepsilon_jN_j,\\
 N_j/2\leq n-m\leq3N_j,
 \end{gathered}
\end{equation}
for all sufficiently large $j$, $\theta\in\mathcal P_1$, $n,m\in\Z$ with $N_j\leq n\leq2N_j$ and $-N_j\leq m\leq C_{13}\varepsilon_jN_j$, and $0\leq t\leq T_j$.
Here $T_j=N_j/c_1+q_1\varepsilon_j^2N_j$, and the final
inequalities follow from $\varepsilon_j\to0$.

In the proof of
Corollary~\ref{cor:coefficient-compact-phase-delays}, the constants
$C_5,C_6$ were obtained from \eqref{eq:ap-green-global} using
precisely the lower bound on the time difference and the two bounds
on $n-m$ in \eqref{eq:coefficient-exponential-data-clock-gap}.
Indeed, those bounds give
\[
 \min\left\{
 \frac{(P(n;\theta)-P(m;\theta)-t)^2}{n-m},
 |P(n;\theta)-P(m;\theta)-t|\right\}
 \geq\min\{C_2^2/12,C_2/2\}\varepsilon_j^2N_j
\]
on the same range for all sufficiently large $j$.
Thus the same constants give
\begin{equation}\label{eq:coefficient-exponential-data-central-kernel}
 p_{E_1,\theta}(t;n,m)
 \leq C_5N_j^{-1/2}e^{-C_6\varepsilon_j^2N_j}
 \quad\text{on the range in }
 \eqref{eq:coefficient-exponential-data-clock-gap}.
\end{equation}
In particular, the existing choice $E_1q_1\leq C_6/2$ remains
valid.

The two outer source sums satisfy
\begin{equation}\label{eq:coefficient-exponential-data-source-tails}
 \begin{aligned}
 \sum_{m<-N_j}e^{S(m;\theta)}u_0(m)
 &\leq C_{14}e^{-\mu N_j},\\
 \sum_{m>C_{13}\varepsilon_jN_j}e^{S(m;\theta)}u_0(m)
 &\leq e^{C_{11}}\mathcal Q_{1,\beta}(u_0)
             e^{-\beta C_{13}\varepsilon_jN_j}
 \quad\text{for }\theta\in\T,\ j\in\N.
 \end{aligned}
\end{equation}
The first inequality follows by summing the geometric series in
\eqref{eq:coefficient-exponential-data-spatial-bound} on negative
integers. The second follows from
\eqref{eq:coefficient-exponential-data-sum} after factoring out
$e^{-\beta m}$.
Moreover, $E_1/c_1=\mu_1$ and
\eqref{eq:coefficient-exponential-data-spatial-bound} imply
\[
 Et-S(n;\theta)\leq Eq_1\varepsilon_j^2N_j+C_{11}
 \quad\text{for }0\leq t\leq T_j,\ n\in\Z,\ n\geq N_j,
 \ \theta\in\T.
\]
Using \eqref{eq:coefficient-exponential-data-critical-sum} for
the middle source sum, \eqref{eq:coefficient-exponential-data-central-kernel}
there, and $p_{E_1,\theta}\leq1$ on the outer source ranges, we obtain
\begin{equation}\label{eq:coefficient-exponential-data-first-smallness}
 \begin{aligned}
 &\sup_{\substack{\theta\in\mathcal P_1\\0\leq t\leq T_j\\
                  n\in\Z,\ N_j\leq n\leq2N_j}}
        u_1(t,n;\theta,u_0)\\
 &\quad\leq C_{15}\left(
 N_j^{-1/2}e^{-C_6\varepsilon_j^2N_j/2}
 +e^{-\mu N_j+Eq_1\varepsilon_j^2N_j}
 +e^{-\beta C_{13}\varepsilon_jN_j+Eq_1\varepsilon_j^2N_j}
 \right)\longrightarrow0
 \quad\text{as }j\to\infty.
 \end{aligned}
\end{equation}
By \eqref{eq:coefficient-compact-calibrated-scale},
$\varepsilon_j^2N_j\to\infty$, so the first term tends to zero.
For the second term, $\varepsilon_j\to0$ makes the exponent at most
$-\mu N_j/2$ for large $j$. For the third term, the same limit
makes its exponent at most
$-\beta C_{13}\varepsilon_jN_j/2$; the scale condition also gives
$\varepsilon_jN_j\to\infty$.
For $n>2N_j$, comparison and the summability bound
\eqref{eq:coefficient-exponential-data-critical-sum} give
\[
 \sup_{\substack{\theta\in\mathcal P_1\\0\leq t\leq T_j\\
                  n\in\Z,\ n>2N_j}}
 u_1(t,n;\theta,u_0)
 \leq C_{16}e^{-\mu N_j+Eq_1\varepsilon_j^2N_j}
 \longrightarrow0
 \quad\text{as }j\to\infty.
\]
Together with \eqref{eq:coefficient-exponential-data-first-smallness},
this proves the required time-interval estimate on $\mathcal P_1$
up to $T_{1,j}$.

For $i=2$, the monotonicity of $S_{E_2,V_2}$ and
\eqref{eq:coefficient-compact-second-sum} give
$E_2t-S_{E_2,V_2}(n;\theta)\leq-C_3\varepsilon_{2,j}N_{2,j}/2$
for $\theta\in\mathcal P_2$, $n\geq N_{2,j}$, and
$0\leq t\leq T_{2,j}$, as in the proof of
Corollary~\ref{cor:coefficient-compact-phase-delays}.
Applying \eqref{eq:coefficient-exponential-data-comparison},
\eqref{eq:coefficient-exponential-data-critical-sum}, and
$p_{E_2,\theta}\leq1$, we obtain
\begin{equation}\label{eq:coefficient-exponential-data-second-smallness}
 \sup_{\substack{\theta\in\mathcal P_2\\0\leq t\leq T_{2,j}\\
                  n\in\Z,\ n\geq N_{2,j}}}
 u_2(t,n;\theta,u_0)
 \leq C_{17}e^{-C_3\varepsilon_{2,j}N_{2,j}/2}
 \longrightarrow0
 \quad\text{as }j\to\infty,
\end{equation}
where $C_3$ is the constant in
\eqref{eq:coefficient-compact-second-sum}.

Fix an integer $L\geq0$ and, for $k\in\Z$, define
$w_{0,k}(m)=u_0(m-k)$ for $m\in\Z$.
A change of index in \eqref{eq:coefficient-exponential-data-sum}
gives
\[
 \mathcal Q_{i,\beta}(w_{0,k})
 \leq e^{(\mu_i+\beta)|k|}
       \bigl(\mathcal Q_{i,\beta}(u_0)+|k|\bigr)<\infty
 \quad\text{for }k\in\Z.
\]
The translation identity and the positive time-one heat estimate
used in the proof of
Corollary~\ref{cor:coefficient-compact-phase-delays} therefore
apply to each of the finitely many data $w_{0,k}$ with $|k|\leq L$.
Since $t_{i,j}=T_{i,j}-1$, the already established estimates on
$\mathcal P_i$ give
\eqref{eq:coefficient-compact-time-region} on $\mathcal P_{i,L}$.
This argument uses the original sequences for every fixed $L$.

It remains to justify the rightmost level sites for the present
initial sequence. Put $\gamma=\mu_i+\beta$ and
$C_{18}=\max\{1,\mathcal Q_{i,\beta}(u_0)\}$.
By \eqref{eq:coefficient-exponential-data-sum} and $u_0\leq1$,
$u_0(n)\leq C_{18}e^{-\gamma n}$ for $n\in\Z$.
Linear comparison with the heat semigroup gives
\begin{equation}\label{eq:coefficient-exponential-data-level-finiteness}
 u_i(t,n;\theta,u_0)
 \leq C_{18}
 e^{(\max_\T V_i+2\cosh\gamma-2)t-\gamma n},
\end{equation}
for $t\geq0$, $n\in\Z$, and $\theta\in\T$.
Thus each superlevel set is bounded on the right.
Choose $m_0\in\Z$ with $u_0(m_0)>0$. Comparison with the
homogeneous equation having coefficient $\min_\T V_i$ and
initial sequence $u_0(m_0)\mathbf1_{\{m_0\}}$, followed by
Lemma~\ref{lem:local-invasion}, gives convergence to one at
$m_0$, uniformly in the phase. Hence the rightmost level sites
are finite integers for all sufficiently large times, uniformly
for $\theta\in\T$ and $\eta\in I_\delta$.

Once \eqref{eq:coefficient-compact-time-region} is less than
$\delta$, its time-interval assertion gives
\[
 X^+_{\eta,i}(t_{i,j};\theta,u_0)<N_{i,j},\qquad
 \tau_{\eta,i}(N_{i,j};\theta,u_0)>t_{i,j},
\]
for $\theta\in\mathcal P_{i,L}$, $\eta\in I_\delta$, and all sufficiently large $j$.
Use \eqref{eq:coefficient-compact-final-scale} with
$T_{i,j}$ replaced by $t_{i,j}$ and $\widetilde\Omega$ by $\Omega$.
Since $b_i(t)=c_it-(3/(2\mu_i))\log(1+t)$, this scale relation gives
\eqref{eq:coefficient-compact-position} and
\eqref{eq:coefficient-compact-arrival}. The additional thresholds
in this proof may depend on $\beta,u_0,L$, and $\delta$; every
coefficient, compact set, and sequence was already fixed.
\end{proof}

\subsection{Conversion between positions}

For the coefficients obtained by Lemma~\ref{lem:calibration}, set
$S(n)=S_{E_*}(n;0)=\lambda n+\chi_{E_*}(n;0)$ for $n\in\Z$,
and extend $S$ by affine interpolation on each
interval $[n,n+1]$. Its slopes belong to
$[\lambda-\epsilon,\lambda+\epsilon]$. Thus $S$ is strictly increasing
on $\R$ and has a global inverse, denoted by $S^{-1}$.

\begin{lemma}\label{lem:coordinate-conversion}
Suppose that $S:\R\to\R$ is the affine interpolation of a signed sum
whose increments lie in $[s_-,s_+]$, where
$0<s_-\leq s_+<\infty$. Suppose also that
$S(x)=\mu x+o(|x|)$ as $x\to\pm\infty$, with $\mu>0$. For $E>0$ and
$p\in\R$, define
\begin{equation}\label{eq:reference-position}
 m_p(t)=S^{-1}\big(Et-p\log(t+1)\big),\qquad c=E/\mu
 \text{ for }t\geq0.
\end{equation}
Then $m_p(t)/t\to c$ as $t\to\infty$. For every function $X:[0,\infty)\to\Z$,
\begin{equation}\label{eq:equiv-coordinate}
 \begin{split}
 |S(X(t))-Et+p\log(t+1)|=O(1)
 \quad\Longleftrightarrow\quad
 |X(t)-m_p(t)|=O(1)
 \end{split}
\end{equation}
as $t\to\infty$. If $S(x)-\mu x$ is bounded, either assertion gives
\begin{equation}\label{eq:physical-conversion}
 X(t)=ct-\frac p\mu\log(t+1)+O(1)
 \text{ as }t\to\infty.
\end{equation}
If $S(x)-\mu x=o(\log(x+2))$ as $x\to\infty$, either assertion gives
$X(t)=ct-(p/\mu)\log(t+1)+o(\log t)$ as $t\to\infty$.
\end{lemma}

\begin{proof}
The bounds on the slopes give
\[
 s_-|x-y|\leq|S(x)-S(y)|\leq s_+|x-y|
 \text{ for }x,y\in\R.
\]
They prove existence of the global inverse and, after taking
$y=m_p(t)$, the equivalence in \eqref{eq:equiv-coordinate}. By
$S(x)/x\to\mu$ as $x\to\infty$, the defining identity in
\eqref{eq:reference-position} yields $m_p(t)/t\to E/\mu$.
If $S(x)-\mu x$ is bounded, substitution in
\eqref{eq:equiv-coordinate} gives
$\mu X(t)=Et-p\log(t+1)+O(1)$, which is
\eqref{eq:physical-conversion}. Under the final hypothesis, the same
equivalence first gives $X(t)/t\to c>0$. Hence
$\log(X(t)+2)=\log t+O(1)$, and substitution now gives the claimed
$o(\log t)$ remainder.
\end{proof}

The choice $p=3/2$ is the coefficient that appears in the homogeneous
nonlinear correction. Formula \eqref{eq:equiv-coordinate} states the
precise estimate in $S$ that corresponds to a bounded error in the
position $m_p(t)$. In the constructed examples, the correction
$S(n)-\lambda n$ is sublinear and has the growth specified in the main
theorems. The comparison estimates in Section~\ref{sec:comparison}
transfer its positive values to upper bounds on the nonlinear level sets.

\section{Logarithmic displacement and arrival times}\label{sec:comparison-BFRZ}

Under \eqref{eq:curved-bounded-corrections}, we prove the position
and arrival estimates in
Theorem~\ref{thm:bounded-corrections-logarithmic}.
Estimates for sums of independent passage durations give the bounds
for the linear equation with moving Dirichlet boundaries. We use
these bounds to obtain the nonlinear upper estimate and a lower
bound at a distance proportional to $\sqrt t$ from $c_*t$.
Comparison with an entire critical solution then gives the lower
estimate at fixed levels.

\subsection{Independent passage durations}

The following estimates are uniform over the ordered arrays in their
statements. Fix $0<C_4\leq C_5<\infty$. For $j\in\N$, let
$H_j$ be independent positive random variables with
\begin{equation}\label{eq:curved-array-mixtures}
 \mathbb P(H_j>s)=\int_{C_4}^{C_5}e^{-qs}\,d\nu_j(q)
 \quad\text{for }s\geq0,\ j\in\N,
\end{equation}
where each $\nu_j$ is a probability measure on $[C_4,C_5]$.
Write $m_j=\mathbb EH_j$ and $Y_j=\varepsilon_j(H_j-m_j)$
for $j\in\N$, where the signs $\varepsilon_j\in\{-1,1\}$ are fixed. An arbitrary change of order or of
the signs preserves this class of arrays. In particular,
\begin{equation}\label{eq:curved-array-moments}
 C_5^{-2}\leq\mathbb EY_j^2\leq2C_4^{-2},\qquad
 \mathbb P(H_j>s+r\mid H_j>s)\leq e^{-C_4r}
 \quad\text{for }s,r\geq0.
\end{equation}
Every fixed absolute moment of $Y_j$ is uniformly bounded. At an
exit across either endpoint of an interval, the conditional first
and second moments of the overshoot are uniformly bounded. To see
the latter assertion, one direction of the increment has magnitude
at most $m_j\leq C_4^{-1}$. In the other direction the asserted
bound follows by integrating the last inequality in
\eqref{eq:curved-array-moments}.

\begin{lemma}\label{lem:curved-free-density}
Let $f_N$ be the density of $\sum_{j=1}^NY_j$, and put
$A_N=\sum_{j=1}^N\mathbb EY_j^2$. There are constants $C_6,C_7>0$
such that
\begin{equation}\label{eq:curved-free-density}
 \|f_N\|_\infty\leq\frac{C_6}{\sqrt{N+1}},\qquad
 \left|f_N(z)-\frac{e^{-z^2/(2A_N)}}{\sqrt{2\pi A_N}}\right|
 \leq\frac{C_7}{N}
 \quad\text{for }z\in\R,\ N\in\N.
\end{equation}
Consequently, for each fixed $L>0$, there are $C_8>0$ and $N_0$
such that
\begin{equation}\label{eq:curved-local-lower}
 f_N(z)\geq C_8N^{-1/2}
 \quad\text{for }|z|\leq L\sqrt N,\ N\geq N_0.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:curved-array-mixtures},
\begin{equation}\label{eq:curved-characteristic-bound}
 \left|\mathbb Ee^{i\xi Y_j}\right|
 \leq(1+\xi^2/C_5^2)^{-1/2}
 \quad\text{for }\xi\in\R.
\end{equation}
For $N\geq2$, Fourier inversion and integration of the product
bound in \eqref{eq:curved-characteristic-bound} give the first
estimate in \eqref{eq:curved-free-density}. For $N=1$, the density
is bounded by $C_5$. The moment bounds imply, on a fixed interval
about zero,
\[
 \log\mathbb Ee^{i\xi Y_j}
 =-\tfrac12\mathbb EY_j^2\xi^2+O(|\xi|^3),\qquad
 \operatorname{Re}\log\mathbb Ee^{i\xi Y_j}\leq-C_9\xi^2
 \quad\text{for }|\xi|\leq C_{10}.
\]
The difference between the product of characteristic functions and
$e^{-A_N\xi^2/2}$ is therefore bounded by
$C_{11}N|\xi|^3e^{-C_{12}N\xi^2}$ on this interval. Its integral
is at most $C_{13}/N$. Outside the interval,
\eqref{eq:curved-characteristic-bound} makes the integral
exponentially small in $N$. Fourier inversion proves the second
estimate in \eqref{eq:curved-free-density} for $N\geq2$.
For $N=1$, that estimate follows from the bounded density and
the variance lower bound after increasing $C_7$.
Finally, \eqref{eq:curved-array-moments} bounds $A_N/N$ above and below by
positive constants, so \eqref{eq:curved-local-lower} follows.
\end{proof}

\begin{lemma}\label{lem:curved-log-survival}
Fix $A\geq0$. There is $L_0\geq1$ such that, for every $L\geq L_0$,
\begin{equation}\label{eq:curved-log-survival}
 \mathbb P\left(x+\sum_{j=1}^kY_j+
                A\log(1+k/L)>0\text{ for }1\leq k\leq N\right)
 \leq\frac{C_{14}(1+x)}{\sqrt{N+1}}
 \quad\text{for }x\geq0,\ N\in\N.
\end{equation}
The constant $C_{14}$ depends only on $A,C_4,C_5$.
\end{lemma}

\begin{proof}
Put $g(k)=A\log(1+k/L)$, $d_k=g(k)-g(k-1)$, and
$Z_k=x+\sum_{j=1}^kY_j+g(k)$ for $k\geq0$. Let
$\kappa=\inf\{k\geq1:Z_k<0\}$ and
$F_N(x)=\mathbb P(\kappa>N)$, with $F_0(x)=1$.
Since $d_k\geq0$, the exit overshoot below zero has uniformly
bounded conditional mean, by \eqref{eq:curved-array-moments}.
Stopping the centred sum at $\kappa\wedge N$ gives
\begin{equation}\label{eq:curved-stopped-first-moment}
 \mathbb E[Z_N;\kappa>N]
 \leq x+C_{15}+\sum_{j=1}^Nd_jF_{j-1}(x)
 \quad\text{for }x\geq0,\ N\in\N.
\end{equation}
Here $\{\kappa\geq j\}$ is determined by the first $j-1$
increments, so the contribution of the deterministic drift is
$d_jF_{j-1}(x)$. All stopping times used at this step are bounded.

For $N\geq2$, split $\{\kappa>N\}$ according to whether
$Z_N>\epsilon\sqrt N$. Markov's inequality and
\eqref{eq:curved-stopped-first-moment} bound
$\mathbb P(\kappa>N,\ Z_N>\epsilon\sqrt N)$.
For the part with $Z_N\leq\epsilon\sqrt N$, condition on the first
$h=\lfloor N/2\rfloor$ increments and apply
\eqref{eq:curved-free-density} to the last $N-h$ increments.
The deterministic drift only translates their density. Thus
\begin{equation}\label{eq:curved-survival-recursion}
 F_N(x)\leq
 \frac{x+C_{15}+\sum_{j=1}^Nd_jF_{j-1}(x)}{\epsilon\sqrt N}
 +C_{16}\epsilon F_h(x)
 \quad\text{for }N\geq2,\ x\geq0.
\end{equation}
Moreover, $d_j\leq A/(L+j-1)$ and an integral comparison gives
\begin{equation}\label{eq:curved-drift-smallness}
 \sum_{j=1}^\infty\frac{d_j}{\sqrt j}
 \leq\frac{C_{17}A}{\sqrt L}
 \quad\text{for }L\geq1.
\end{equation}
Choose $\epsilon>0$ such that
$2C_{16}\epsilon\leq1/4$, and then choose $L_0$ such that
$2C_{17}A/(\epsilon\sqrt{L_0})\leq1/4$. If
$F_j(x)\leq M(1+x)/\sqrt{j+1}$ for $j<N$, substitution in
\eqref{eq:curved-survival-recursion}, followed by
\eqref{eq:curved-drift-smallness}, gives
\[
 F_N(x)\leq
 \frac{C_{18}(1+x)+\tfrac12M(1+x)}{\sqrt{N+1}}
 \quad\text{for }N\geq2,\ x\geq0.
\]
Taking $M\geq2C_{18}$ and increasing it to cover $N=0,1$ closes
the induction. Equality with zero at a positive integer time has
probability zero, because the increments have densities. This
proves \eqref{eq:curved-log-survival}.
\end{proof}

For the increments $Y_j$ defined after \eqref{eq:curved-array-mixtures},
let $K_N(x,y)$ be the density of $x+\sum_{j=1}^NY_j$ at $y$,
restricted to positivity after each
of the first $N$ steps. Reversing the product of increment
densities gives
\begin{equation}\label{eq:curved-kernel-reversal}
 K_N(x,y)=\widehat K_N(y,x)
 \quad\text{for }x,y>0,
\end{equation}
where the array for $\widehat K_N$ is
$-Y_N,-Y_{N-1},\ldots,-Y_1$.

\begin{lemma}\label{lem:curved-flat-lower}
Fix $0<a_0<a_1<\infty$ and $0<b_0<b_1<\infty$. There are
$C_{19},C_{20}>0$ and $N_1$ such that
\begin{align}
 K_N(x,y)&\geq C_{19}N^{-1/2}
 &&\text{for }x,y\in[a_0\sqrt N,a_1\sqrt N],\ N\geq N_1,
 \label{eq:curved-interior-lower}\\
 K_N(x,y)&\geq C_{20}N^{-1}
 &&\text{for }x\in[b_0,b_1],\
                 y\in[a_0\sqrt N,a_1\sqrt N],\ N\geq N_1.
 \label{eq:curved-boundary-interior-lower}
\end{align}
\end{lemma}

\begin{proof}
For a block of length $R\geq2$, the maximal inequality for
independent centred increments, \eqref{eq:curved-free-density},
and \eqref{eq:curved-kernel-reversal} imply
\begin{equation}\label{eq:curved-hitting-loss}
 0\leq f_R(z-v)-K_R(v,z)
 \leq\frac{C_{21}}{\sqrt R}
       \left(\frac{R}{v^2}+\frac{R}{z^2}\right)
 \quad\text{for }v,z>0.
\end{equation}
Indeed, a hit during the first half has probability at most
$C_{22}R/v^2$, and the density contributed by the remaining
half is at most $C_{23}/\sqrt R$. Reversing both the order and
the signs bounds paths hitting during the second half with $z$
in place of $v$. This proves the asserted endpoint-density bound.

To prove \eqref{eq:curved-interior-lower}, divide the array into
a fixed large number $J$ of blocks with lengths comparable to
$N/J$. Join $x$ and $y$ by a linear sequence of centres, and
integrate each intermediate endpoint over an interval of radius
$\epsilon\sqrt{N/J}$ about its centre, with $\epsilon>0$ fixed
and small. Choose $J$ so large that all intervals lie above
$a_0\sqrt N/2$ and consecutive endpoints differ by at most a
fixed multiple of the square root of the intervening block length.
By \eqref{eq:curved-local-lower}, every free block density is
bounded below by a positive constant times $\sqrt{J/N}$.
The expression in parentheses in \eqref{eq:curved-hitting-loss}
is at most $C_{24}/(Ja_0^2)$. Increasing $J$ therefore makes
$f_R(z-v)-K_R(v,z)$ less than $f_R(z-v)/2$. Integrating the product
over the $J-1$ intermediate intervals proves
\eqref{eq:curved-interior-lower}. The same proof applies when
the number of steps lies between $3N/4$ and $N$, and each
endpoint lies between fixed positive multiples of $\sqrt N$.

For \eqref{eq:curved-boundary-interior-lower}, start at
$x\in[b_0,b_1]$. Extend a finite array, if necessary, by
independent centred exponential variables whose rate lies in
$[C_4,C_5]$. Put $Z_k=x+\sum_{j=1}^kY_j$ for $k\geq0$.
Let $\zeta_H$ be the first exit of this walk from
$(0,H)$, where $H>b_1+1$. The conditional overshoot bounds
following \eqref{eq:curved-array-moments}, applied first at
$\zeta_H\wedge k$, imply $\mathbb E\zeta_H\leq C_{25}(H+1)^2$.
In fact, the stopped position has second moment at most
$C_{26}(H+1)^2$, whereas its quadratic variation is at least
$C_5^{-2}\mathbb E(\zeta_H\wedge k)$. Thus $\zeta_H$ is finite
almost surely, and the stopped positions are uniformly integrable.
Optional stopping of their first moment gives
\begin{equation}\label{eq:curved-exit-probability}
 \frac{x}{H+C_{27}}\leq
 \mathbb P_x(Z_{\zeta_H}\geq H)
 \leq\frac{x+C_{27}}{H}
 \quad\text{for }0<x<H.
\end{equation}
The upper bound in \eqref{eq:curved-exit-probability} and the
conditional second moment bounds on the two overshoots give
$\mathbb E_x[Z_{\zeta_H}^2]\leq C_{28}(H+1)(x+1)$. Passing to the
limit in the squared-martingale identity yields
\begin{equation}\label{eq:curved-exit-time}
 \mathbb E_x\zeta_H\leq C_{29}(H+1)(x+1)
 \quad\text{for }0<x<H.
\end{equation}
For this passage, the stopped square is bounded by
$H^2+Z_{\zeta_H}^2$, which is integrable.

Take $H=\epsilon\sqrt N$ with $\epsilon>0$ sufficiently small.
By \eqref{eq:curved-exit-probability}, the upper-exit probability
is at least $b_0/(\epsilon\sqrt N+C_{27})$. By
\eqref{eq:curved-exit-time}, the probability of
$\zeta_H>N/4$ is at most
$4C_{29}(\epsilon\sqrt N+1)(b_1+1)/N$. Finally, the probability
of an upper overshoot larger than $H$ is at most
$C_{30}(b_1+1)/H^2$, by conditioning on an upper exit. It follows
that
\begin{equation}\label{eq:curved-early-ascent}
 \mathbb P_x(\zeta_H\leq N/4,\ H\leq Z_{\zeta_H}\leq2H)
 \geq C_{31}N^{-1/2}
 \quad\text{for }x\in[b_0,b_1],\ N\geq N_2.
\end{equation}
Condition on the stopping index and position in
\eqref{eq:curved-early-ascent}. Independence leaves between
$3N/4$ and $N$ increments with the same uniform bounds. Applying \eqref{eq:curved-interior-lower} to the remaining
increments gives a killed density at least $C_{32}N^{-1/2}$
for the required endpoints. Multiplying this bound by the
probability in \eqref{eq:curved-early-ascent} proves
\eqref{eq:curved-boundary-interior-lower}.
\end{proof}

\begin{lemma}\label{lem:straight-killed-density}
For the independent arrays in \eqref{eq:curved-array-mixtures},
there is $C_1>0$ such that
\begin{equation}\label{eq:straight-killed-density-upper}
 K_N(x,y)\leq C_1(1+x)(1+y)(N+1)^{-3/2}
 \quad\text{for }x,y>0,\ N\in\N.
\end{equation}
For every $0<a_0<a_1$ and $0<b_0<b_1$, there are $C_2>0$
and $N_0\in\N$ such that
\begin{equation}\label{eq:straight-killed-density-lower}
 K_N(x,y)\geq C_2N^{-1}
 \quad\text{for }a_0\sqrt N\leq x\leq a_1\sqrt N,
 \ b_0\leq y\leq b_1,\ N\geq N_0.
\end{equation}
All constants are uniform over the arrays with the fixed rate bounds.
\end{lemma}

\begin{proof}
For $N\geq6$, divide the increments into three consecutive blocks
whose lengths differ by at most one. Integrate the first block over
its surviving endpoint, and reverse the order and signs in the last
block as in \eqref{eq:curved-kernel-reversal}. By
Lemma~\ref{lem:curved-log-survival} with $A=0$, the two integrals
are bounded by $C_3(1+x)N^{-1/2}$ and
$C_3(1+y)N^{-1/2}$, respectively. By
Lemma~\ref{lem:curved-free-density}, the middle density is at most
$C_4N^{-1/2}$ at every displacement. Their product bounds the
integral defining $K_N(x,y)$ and proves
\eqref{eq:straight-killed-density-upper} for $N\geq6$.
For the five remaining values of $N$, the free-density upper bound
proves the same estimate after increasing $C_1$. Finally,
\eqref{eq:curved-boundary-interior-lower}, applied to the reversed
array, gives \eqref{eq:straight-killed-density-lower}.
\end{proof}

\subsection{The logarithmically shifted Dirichlet boundary}

Throughout this subsection, write $E=E_*$, $\mu=\mu_*$,
$c=c_*$, $S=S_E$, and $P=P_E$. Recall from
\eqref{eq:curved-bounded-corrections} that
$|S(n;\theta)-\mu n|+|P(n;\theta)-n/c|\leq C_1$
for $n\in\Z$ and $\theta\in\T$, with $C_1$ fixed.
The critical-point identity and the definition of $c$ give
$E=\mu c$ and $\mu_V'(E)=1/c$.
The chain with generator \eqref{eq:Q} is denoted by $X_s$.
Its row transition probabilities start at the first site index.
The construction of a supersolution from a Dirichlet problem
with a logarithmically shifted boundary follows the approach
of \cite[Section~2.2.2]{HNRRperiodic}. The estimates below
establish the required bounds for the lattice equation and
the present almost-periodic coefficients.

\begin{lemma}\label{lem:curved-passage-mixture}
Successive downward passage durations of $X_s$ belong to the
class \eqref{eq:curved-array-mixtures}, with rates in one fixed
positive interval independent of the site and phase. If $T_k$
is the first visit to $n-k$ for a chain started at $n$, then
\begin{equation}\label{eq:curved-passage-means}
 D_k:=\mathbb E_nT_k=P(n;\theta)-P(n-k;\theta),\qquad
 |D_k-k/c|\leq2C_1
 \quad\text{for }k\in\N,\ n\in\Z,\ \theta\in\T.
\end{equation}
\end{lemma}

\begin{proof}
Let $B_j^+$ be the restriction of $\mathcal L_\theta$ to
$\{j+1,j+2,\ldots\}$ with zero boundary value, and let
$\omega_j$ be its spectral measure at $\delta_{j+1}$. By
\eqref{eq:ratio-resolvent} and \eqref{eq:passage-density}, the
passage duration from $j+1$ to $j$ has density
\begin{equation}\label{eq:curved-passage-mixture}
 h_j(s)=\frac{1}{r_E(j;\theta)}
       \int e^{-(E-\xi)s}\,d\omega_j(\xi)
 =\int (E-\xi)e^{-(E-\xi)s}\,d\nu_j(\xi)
 \quad\text{for }s>0,
\end{equation}
where
$d\nu_j(\xi)=d\omega_j(\xi)/[r_E(j;\theta)(E-\xi)]$.
The resolvent identity shows that $\nu_j$ has total mass one.
The support of $\omega_j$ lies below $\lambda_1(V)$ and in a
fixed bounded interval. Thus $E-\xi$ lies in a fixed positive
interval. The strong Markov property gives independence of the
successive durations. Summing the means in \eqref{eq:passage-cumulants} gives the
identity in \eqref{eq:curved-passage-means}; the bound there
then follows from \eqref{eq:curved-bounded-corrections}.
\end{proof}

Put
\begin{equation}\label{eq:curved-boundary-definition}
 \rho=\frac{3}{2\mu},\qquad y=c(2C_1+4),\qquad \ell=-y,
 \qquad b(t)=\ell+ct-\rho\log(1+t/T)
 \quad\text{for }t\geq0,
\end{equation}
where $T\geq\max\{1,2\rho/c\}$ will be chosen below. In
particular, $c/2\leq b'(t)\leq c$ for $t\geq0$. Let
$D(t)=\{n\in\Z:n>b(t)\}$ for $t\geq0$. Let $W_\theta$ solve
the linear equation $\partial_tW_\theta=\mathcal L_\theta W_\theta$
on $D(t)$, with initial value $\mathbf1_{\{0\}}$ and zero
extension outside $D(t)$. At a time when $b$ passes an integer,
the value at that site is set to zero. On bounded time intervals
there are finitely many such times; the intervening evolutions
are bounded linear Dirichlet evolutions.

\begin{lemma}\label{lem:curved-linear-bounds}
There are choices of $T$, $K>2$, $t_1>0$, and positive constants
$C_{33},C_{34}$, independent of $\theta$, such that
\begin{gather}
 W_\theta(t,n)\leq C_{33}(1+x)e^{-\mu x}
 \quad\text{for }t\geq t_1,\ n\in\Z,\ x=n-b(t)>0,\ \theta\in\T,
 \label{eq:curved-linear-upper}\\
 W_\theta(t,n)\geq C_{34}
 \quad\text{for }t\geq t_1,\ n\in\Z,\ K-1\leq n-b(t)\leq K+1,
                  \ \theta\in\T.
 \label{eq:curved-linear-strip-lower}
\end{gather}
\end{lemma}

\begin{proof}
The spectral conjugation \eqref{eq:conjugation} commutes with
each site-removal projection. Reading the evolution product in
row order therefore gives
\begin{equation}\label{eq:curved-row-kernel}
 \begin{aligned}
 W_\theta(t,n)&=e^{Et-S(n;\theta)}p^D_\theta(t;n,0)
               &&\text{for }t>0,\ n>b(t),\\
 p^D_\theta(t;n,0)&=\mathbb P_n\left(
 X_s>b(t-s)\text{ for }0\leq s\leq t,\ X_t=0\right).
 \end{aligned}
\end{equation}
For the chain started at $n$, the boundary $b(t-s)$ decreases
as $s$ increases. The same formula follows directly by restricting
the absolutely convergent path expansion in the proof of
Lemma~\ref{lem:transition-kernel} to paths satisfying the displayed
inequality. In particular, the reversal of the time argument in
$b(t-s)$ is required by the row convention.

For $t$ sufficiently large and $n>b(t)$, let $N=n>0$ and
$x=n-b(t)>0$. Write
\begin{equation}\label{eq:curved-centred-passages}
 R_j=T_j-D_j\quad\text{for }0\leq j\leq N,\qquad T_0=D_0=R_0=0.
\end{equation}
By Lemma~\ref{lem:curved-passage-mixture}, the increments of
$R_j$ are independent and have the laws prescribed for $Y_j$
after \eqref{eq:curved-array-mixtures}. Survival in \eqref{eq:curved-row-kernel}
requires, at every first visit before $T_N$,
\begin{equation}\label{eq:curved-first-visit-constraint}
 n-j>b(t-T_j)\quad\text{for }1\leq j\leq N.
\end{equation}
Conversely, these inequalities imply survival up to $T_N$.
Between successive new minima, the chain stays at or above its
most recent minimum while $b(t-s)$ decreases. This proves the
converse pathwise.

We first obtain an upper bound for the density of $T_N$ with
these restrictions. Since $b(t)-b(t-T_j)\leq cT_j$, condition
\eqref{eq:curved-first-visit-constraint} implies
\begin{equation}\label{eq:curved-left-relaxed-constraint}
 R_j>-x/c-2C_1
 \quad\text{for }1\leq j\leq N.
\end{equation}
For the reversed last increments, fix $s=T_N\leq t$ and put
$\widehat R_k=-(R_N-R_{N-k})$. Let $v_k=b^{-1}(k)$ for
$k\geq0$; this inverse is defined since $b(0)=\ell<0$. By
\eqref{eq:curved-boundary-definition},
\begin{equation}\label{eq:curved-inverse-boundary}
 v_k=\frac{y+k}{c}+\frac{\rho}{c}\log(1+v_k/T),\qquad
 \frac{y+k}{c}\leq v_k\leq\frac{2(y+k)}{c}
 \quad\text{for }k\geq0.
\end{equation}
The condition at the visit to site $k$ is $T_{N-k}>t-v_k$.
By \eqref{eq:curved-passage-means}, it yields
\begin{align}
 \widehat R_k
 &>t-s-v_k+(D_N-D_{N-k})\nonumber\\
 &\geq t-s-y/c-2C_1
        -\frac{\rho}{c}\log\left(1+\frac{2(y+k)}{cT}\right)
 \quad\text{for }0\leq k\leq N.
 \label{eq:curved-right-relaxed-constraint}
\end{align}
Set
\begin{equation}\label{eq:curved-log-survival-parameters}
 A=\rho/c,\qquad L=cT/2+y,\qquad
 z=y/c+2C_1+1+A\log(1+2y/(cT)).
\end{equation}
Dropping the nonnegative term $t-s$ in
\eqref{eq:curved-right-relaxed-constraint} shows that the last
increments, reversed in order and sign, satisfy
$z+\widehat R_k+A\log(1+k/L)>0$. Choose $T$ large enough that
$L\geq L_0$ in Lemma~\ref{lem:curved-log-survival}. The same
lemma with $A=0$ applies to \eqref{eq:curved-left-relaxed-constraint}
with initial height $x/c+2C_1+1$.

Divide $N$ into three consecutive blocks whose lengths differ
by at most one. At a specified total duration $s\leq t$, retain
only the relaxed constraints on the first and last blocks and
integrate the two intermediate endpoints. The first-block
integral is at most $C_{35}(1+x)/\sqrt N$, and the reversed
last-block integral is at most $C_{36}/\sqrt N$, by
Lemma~\ref{lem:curved-log-survival}. The middle-block density is
at most $C_{37}/\sqrt N$, by Lemma~\ref{lem:curved-free-density}.
Reversal here is reversal of the product of independent
increment densities, as in \eqref{eq:curved-kernel-reversal}.
Consequently, the density of $T_N$ at $s$, restricted by
\eqref{eq:curved-first-visit-constraint}, is bounded by
\begin{equation}\label{eq:curved-restricted-density-upper}
 C_{38}(1+x)N^{-3/2}
 \quad\text{for }0<s\leq t,\ N\geq6.
\end{equation}
After the first visit to zero, drop the boundary restriction and
use the return kernel at zero. In view of
\eqref{eq:return-estimates}, its integral is at most
$(E-\lambda_1(V))^{-1}$. The strong Markov property and
\eqref{eq:curved-restricted-density-upper} give
\begin{equation}\label{eq:curved-row-upper}
 p^D_\theta(t;n,0)\leq C_{39}(1+x)N^{-3/2}
 \quad\text{for }n>b(t),\ t\geq t_2.
\end{equation}
The lower bound $N\geq ct/2$ holds after increasing $t_2$.
Moreover, \eqref{eq:curved-bounded-corrections} and
\eqref{eq:curved-boundary-definition} give, for $x=n-b(t)$ and $t\geq0$,
\begin{equation}\label{eq:curved-spectral-factor}
 e^{-\mu\ell-C_1}(1+t/T)^{3/2}e^{-\mu x}
 \leq e^{Et-S(n;\theta)}
 \leq e^{-\mu\ell+C_1}(1+t/T)^{3/2}e^{-\mu x}.
\end{equation}
Combining \eqref{eq:curved-row-kernel}, \eqref{eq:curved-row-upper}
and \eqref{eq:curved-spectral-factor} proves
\eqref{eq:curved-linear-upper}.

We next prove the lower bound. Choose $K>2$ large enough that
\begin{equation}\label{eq:curved-fixed-height-choice}
 X(x):=x/c-2C_1-(\rho/c)\log3>1
 \quad\text{for }K-1\leq x\leq K+1.
\end{equation}
Restrict to this range of $x$ and to total durations
$s\in[t-1,t]$. For $1\leq j\leq N$, put
$q_j=t-b^{-1}(n-j)$. Condition
\eqref{eq:curved-first-visit-constraint} is equivalent to
$T_j>q_j$. In the first block, $j\leq\lceil N/3\rceil$, the
inverse value $b^{-1}(n-j)$ is at least $t/2$ for large $t$,
uniformly in the present bounded range of $x$. Indeed,
$n-j\geq2n/3-1=2ct/3+O(\log t)$, whereas
$b(t/2)=ct/2+O(\log t)$. The identity defining the inverse and
\eqref{eq:curved-passage-means} then give
\begin{equation}\label{eq:curved-first-block-sufficient}
 q_j-D_j\leq-x/c+2C_1+(\rho/c)\log3=-X(x)
 \quad\text{for }1\leq j\leq\lceil N/3\rceil,\ t\geq t_3.
\end{equation}
Thus positivity of $X(x)+R_j$ suffices on that block, and
$X(x)$ lies in a fixed compact subinterval of $(0,\infty)$.

For the reversed last block, the exact constraint is the first
line of \eqref{eq:curved-right-relaxed-constraint}. Using the
lower bound on $v_k$ in \eqref{eq:curved-inverse-boundary},
$t-s\leq1$, and \eqref{eq:curved-passage-means}, we obtain
\begin{equation}\label{eq:curved-last-block-sufficient}
 t-s-v_k+(D_N-D_{N-k})
 \leq1-y/c+2C_1=-3
 \quad\text{for }0\leq k\leq N.
\end{equation}
It therefore suffices to require $3+\widehat R_k>0$ on that
block. For all the intermediate indices, the inverse identity
also gives the uniform bound
\begin{equation}\label{eq:curved-middle-constraint}
 q_j-D_j\leq B_t:=\frac{\rho}{c}\log(1+t/T)+2C_1+1
 \quad\text{for }1\leq j\leq N.
\end{equation}
For example, writing $v=b^{-1}(n-j)\geq0$, the left side is
at most $-x/c+2C_1+(\rho/c)\log[(1+t/T)/(1+v/T)]$, which
is bounded above by the right side of
\eqref{eq:curved-middle-constraint}.

Let the first, middle, and last block lengths be $N_1,N_2,N_3$,
each comparable to $N/3$. Set $h=s-D_N$; by
\eqref{eq:curved-passage-means} and
\eqref{eq:curved-boundary-definition},
\begin{equation}\label{eq:curved-terminal-sum}
 h=\frac{\rho}{c}\log(1+t/T)+O(1),\qquad N/t\longrightarrow c
 \quad\text{as }t\to\infty,
\end{equation}
uniformly for $s\in[t-1,t]$, $K-1\leq x\leq K+1$, and
$\theta\in\T$. Integrate over
$R_{N_1}=v\in[\sqrt N,2\sqrt N]$ and
$\widehat R_{N_3}=z\in[\sqrt N,2\sqrt N]$.
By \eqref{eq:curved-boundary-interior-lower}, the first block
restricted to $X(x)+R_j>0$ has endpoint density at least
$C_{40}/N$. The reversed last block restricted to
$3+\widehat R_k>0$ has the same lower bound, with a possibly
smaller constant. The middle block starts at $v$ and ends at
$h+z$, since its last $N_3$ centred increments sum to $-z$.
After subtracting $B_t$, both endpoints lie between fixed positive
multiples of $\sqrt N$, by \eqref{eq:curved-terminal-sum}. The
interior estimate \eqref{eq:curved-interior-lower} gives a
middle-block density at least $C_{41}/\sqrt N$ when that block
is restricted to values above $B_t$.

All the imposed restrictions imply the exact passage constraints
by \eqref{eq:curved-first-block-sufficient},
\eqref{eq:curved-last-block-sufficient}, and
\eqref{eq:curved-middle-constraint}. The product of the three
restricted densities has integral at least $C_{42}N^{-3/2}$,
because the two endpoint intervals have total area $N$.
Thus the surviving first-visit density at zero is at least
$C_{42}N^{-3/2}$ for $s\in[t-1,t]$. Require no jump after
that visit. The jump rates are uniformly bounded, so this
additional event has probability bounded below by a positive
constant. The boundary keeps decreasing and the site zero was
admissible at the visit, so it remains admissible. We conclude
that
\begin{equation}\label{eq:curved-row-lower}
 p^D_\theta(t;n,0)\geq C_{43}N^{-3/2}
 \quad\text{for }K-1\leq n-b(t)\leq K+1,\ t\geq t_4.
\end{equation}
Now \eqref{eq:curved-row-kernel}, \eqref{eq:curved-spectral-factor},
and $N/t\to c$ prove \eqref{eq:curved-linear-strip-lower}.
Taking $t_1$ to dominate the finite time thresholds completes
the proof.
\end{proof}

\subsection{The nonlinear upper bound}

\begin{proposition}\label{thm:curved-sharp-upper-position}
Assume \eqref{eq:intro-phase-potential} and
\eqref{eq:curved-bounded-corrections}. Let $u_0$ satisfy
\eqref{eq:data}, and let $u(t,n;\theta)$ solve \eqref{eq:main}
with coefficient $a_\theta$. For each $\delta\in(0,1/2)$, there
is $C_2>0$ such that
\begin{equation}\label{eq:curved-sharp-upper-position}
 X_\eta^+(t;\theta)
 \leq c_*t-\frac{3}{2\mu_*}\log(1+t)+C_2
 \quad\text{for }t\geq0,\ \theta\in\T,\ \eta\in I_\delta.
\end{equation}
There is also $C_3>0$ such that
\begin{equation}\label{eq:curved-sharp-arrival-lower}
 \tau_\eta(N;\theta)
 \geq \frac{N}{c_*}+\frac{3}{2\mu_*c_*}\log(1+N)-C_3
 \quad\text{for }N\in\N,\ \theta\in\T,\ \eta\in I_\delta.
\end{equation}
The constants are independent of the phase and the indicated level.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{thm:curved-sharp-upper-position}]
Choose $A_0\geq C_{34}^{-1}$ and, for $t\geq t_1$, define
\begin{equation}\label{eq:curved-capped-supersolution}
 \overline u_\theta(t,n)=
 \begin{cases}
  1,&\text{if }n\leq b(t)+K,\\
  \min\{1,A_0W_\theta(t,n)\},&\text{if }n>b(t)+K.
 \end{cases}
\end{equation}
We verify the supersolution inequality, including every time at
which $b(t)$ or $b(t)+K$ crosses an integer. By
\eqref{eq:curved-linear-strip-lower}, $A_0W_\theta(t,n)\geq1$
whenever $K-1\leq n-b(t)\leq K+1$. Thus the two definitions
in \eqref{eq:curved-capped-supersolution} agree near every
time at which $b(t)+K$ is an integer.
Every removal at the boundary $b(t)$ occurs in the region
where $\overline u_\theta$ equals one. Consequently
$\overline u_\theta(t,n)$ is continuous in $t$ for every $n$.
On each bounded time interval its coordinates are absolutely
continuous, with a uniform local bound on their derivatives.
Indeed, $W_\theta$ is uniformly bounded there, the generator
has bounded rates, and there are finitely many site changes.

At a point where $\overline u_\theta=A_0W_\theta<1$, every
neighbouring value of $\overline u_\theta$ is at most the
corresponding value of $A_0W_\theta$. This includes a neighbour
in the region prescribed to equal one: such a neighbour lies
in the fixed strip and its value of $A_0W_\theta$ is at least
one. Hence the linear equation for $W_\theta$ implies
\begin{equation}\label{eq:curved-supersolution-active}
 \partial_t\overline u_\theta-\Delta\overline u_\theta
 -a_\theta\overline u_\theta(1-\overline u_\theta)
 \geq a_\theta\overline u_\theta^2\geq0
 \quad\text{where }\overline u_\theta<1.
\end{equation}
Where $\overline u_\theta=1$, its derivative vanishes almost
everywhere on this level set, and its neighbours are at most
one. Thus the supersolution inequality also holds there almost
everywhere. The chain rule for the minimum of a differentiable
function and a constant justifies these assertions where
$A_0W_\theta=1$. The continuity already proved preserves the
inequality in its integral form across all site changes.
This establishes a global supersolution for $t\geq t_1$.

Let $J$ be as in \eqref{eq:data}. Since $b(t)\to\infty$,
choose $t_0\geq t_1$ with $b(t_0)+K\geq J$. Then
$u_0(n)\leq\overline u_\theta(t_0,n)$ for every $n$ and
$\theta$: for $n<J$ the latter equals one, while for $n\geq J$
the initial value is zero. Comparison for the bounded lattice
equation gives
\begin{equation}\label{eq:curved-nonlinear-comparison}
 u(t,n;\theta)\leq\overline u_\theta(t+t_0,n)
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T.
\end{equation}
For this comparison, take the positive part of the difference
in $\ell^\infty$ and apply Gronwall's inequality to its integral
form. The reaction is uniformly Lipschitz on $[0,1]$, and the
continuity at site changes preserves this integral inequality.

Fix $\delta\in(0,1/2)$. By
\eqref{eq:curved-linear-upper}, choose $L_\delta>K+1$ such
that $A_0C_{33}(1+x)e^{-\mu x}<\delta$ for every
$x\geq L_\delta$. In view of
\eqref{eq:curved-nonlinear-comparison},
\begin{equation}\label{eq:curved-pointwise-location}
 u(t,n;\theta)<\delta
 \quad\text{for }n\geq b(t+t_0)+L_\delta,\ t\geq0,\ \theta\in\T.
\end{equation}
Substitution of \eqref{eq:curved-boundary-definition} proves
\eqref{eq:curved-sharp-upper-position}, since the difference
between $\log(1+(t+t_0)/T)$ and $\log(1+t)$ is bounded on
$[0,\infty)$. The convention for the supremum of the empty
level set is consistent with this inequality.

For the arrival estimate, fix $N\in\N$, $\eta\in I_\delta$,
and $\theta\in\T$. Local invasion and temporal continuity,
as stated after \eqref{eq:arrival}, give a finite first arrival.
If it is positive, the value at arrival is $\eta$; if it is
zero, the initial value is at least $\eta$. In either case,
\eqref{eq:curved-pointwise-location} gives
\begin{equation}\label{eq:curved-arrival-implicit}
 N\leq c\tau_\eta(N;\theta)
       -\rho\log\big(1+(\tau_\eta(N;\theta)+t_0)/T\big)
       +C_{44}
 \quad\text{for }N\in\N,\ \theta\in\T,\ \eta\in I_\delta.
\end{equation}
First discard the nonpositive logarithmic term to obtain
$\tau_\eta(N;\theta)\geq(N-C_{44})/c$. It follows that
$\log(1+(\tau_\eta(N;\theta)+t_0)/T)
\geq\log(1+N)-C_{45}$, uniformly over the stated parameters.
Inserting this lower bound into
\eqref{eq:curved-arrival-implicit} proves
\eqref{eq:curved-sharp-arrival-lower}.
\end{proof}

\subsection{A lower bound at a diffusive distance}

We use $E=E_*$, $\mu=\mu_*$, $c=c_*$, and the correction bound
\eqref{eq:curved-bounded-corrections}. In this subsection, $C_1$
denotes the constant in that correction bound. Fix $m_0\in\Z$, and put
\begin{equation}\label{eq:straight-boundary-definition}
 y=c(4C_1+4),\qquad \ell=m_0-y,\qquad
 D_0(t)=\{n\in\Z:n>\ell+ct\}
 \quad\text{for }t\geq0.
\end{equation}
Let $w_\theta$ solve $\partial_tw_\theta=\mathcal L_\theta w_\theta$
on $D_0(t)$, with initial value $\mathbf1_{\{m_0\}}$ and zero
extension outside $D_0(t)$. At each boundary crossing, set the
value at the removed site to zero. This defines the evolution by
successive bounded Dirichlet semigroups.

\begin{lemma}\label{lem:straight-dirichlet-bounds}
There is $C_2>0$ such that
\begin{equation}\label{eq:straight-dirichlet-upper}
 0\leq w_\theta(t,n)\leq
 C_2(1+x)e^{-\mu x}(1+t)^{-3/2}
 \quad\text{for }t\geq0,\ x=n-\ell-ct>0,\ \theta\in\T.
\end{equation}
For each $\sigma>0$, there are $C_3>0$ and $T_0\geq1$ such that
\begin{equation}\label{eq:straight-dirichlet-lower}
 w_\theta(t,\lceil\ell+ct+\sigma\sqrt t\rceil)
 \geq C_3t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T_0,\ \theta\in\T.
\end{equation}
If $u_0(m_0)>0$, the solution of \eqref{eq:main} satisfies
\begin{equation}\label{eq:straight-nonlinear-comparison}
 u(t,n;\theta)\geq C_4w_\theta(t,n)
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T
\end{equation}
for a constant $C_4>0$ depending on $u_0(m_0)$ and the fixed
parameters $V,\alpha,E_*,C_1$.
\end{lemma}

\begin{proof}
The conjugation and the order of the site-removal projections give
\begin{equation}\label{eq:straight-row-representation}
 \begin{split}
 w_\theta(t,n)={}&e^{Et-S(n;\theta)+S(m_0;\theta)}\\
 &\times\mathbb P_n\bigl(X_s>\ell+c(t-s)\text{ for }0\leq s\leq t,
                       \ X_t=m_0\bigr)
 \quad\text{for }t>0,\ n>\ell+ct.
 \end{split}
\end{equation}
Indeed, the row path starts at $n$ and reads the forward evolution
in reverse temporal order, exactly as in
\eqref{eq:curved-row-kernel}. For large $t$, put $N=n-m_0>0$,
and let $T_j$ be its first visit to $n-j$ for $0\leq j\leq N$.
Write $D_j=\mathbb E_nT_j$ and $R_j=T_j-D_j$. By
Lemma~\ref{lem:curved-passage-mixture},
\begin{equation}\label{eq:straight-passage-corrections}
 |D_j-j/c|\leq2C_1
 \quad\text{for }0\leq j\leq N,\ \theta\in\T,
\end{equation}
and the increments of $R_j$ form an independent array of the
class used in Lemma~\ref{lem:straight-killed-density}.

Writing $x=n-\ell-ct$, the survival condition at successive new
minima is
\begin{equation}\label{eq:straight-passage-constraint}
 T_j>(j-x)/c
 \quad\text{for }1\leq j\leq N.
\end{equation}
These inequalities are also sufficient up to $T_N$: between two
successive new minima, the chain stays above the current minimum
and the boundary in \eqref{eq:straight-row-representation}
decreases. Set $X_+=x/c+2C_1+1$. By
\eqref{eq:straight-passage-corrections}, survival implies
$X_++R_j>0$ for $1\leq j\leq N$. At a specified terminal
duration $s=T_N\leq t$, the endpoint height is
\begin{equation}\label{eq:straight-upper-terminal-height}
 X_++s-D_N=s-t+y/c+2C_1+1-(D_N-N/c)
 \leq y/c+4C_1+1.
\end{equation}
When this height is positive,
\eqref{eq:straight-killed-density-upper} bounds the surviving
density of $T_N=s$ by $C_5(1+x)(N+1)^{-3/2}$; when the
height is nonpositive, that relaxed event has probability zero.
After the first visit to $m_0$, dropping the boundary restriction
leaves a return kernel with integral at most
$(E-\lambda_1(V))^{-1}$, by \eqref{eq:return-estimates}.
The strong Markov property therefore bounds the probability in
\eqref{eq:straight-row-representation} by
$C_6(1+x)(N+1)^{-3/2}$.

For large $t$, one has $N=ct+x-y\geq ct/2$. The spatial
correction in \eqref{eq:curved-bounded-corrections} also gives
\begin{equation}\label{eq:straight-spectral-factor}
 e^{\mu y-2C_1}e^{-\mu x}
 \leq e^{Et-S(n;\theta)+S(m_0;\theta)}
 \leq e^{\mu y+2C_1}e^{-\mu x}
 \quad\text{for }t\geq0,\ x=n-\ell-ct>0.
\end{equation}
The last two estimates prove \eqref{eq:straight-dirichlet-upper}
for large $t$. On a bounded initial time interval,
\eqref{eq:straight-row-representation} and the upper bound in
\eqref{eq:straight-spectral-factor} prove the same estimate after
increasing $C_2$.

For the lower bound, take
$n=\lceil\ell+ct+\sigma\sqrt t\rceil$ and
$s\in[t-1,t]$. Set $X_-=x/c-2C_1-1$. Then positivity of
$X_-+R_j$ for $1\leq j\leq N$ implies
\eqref{eq:straight-passage-constraint}, by
\eqref{eq:straight-passage-corrections}. Its endpoint height obeys
\begin{equation}\label{eq:straight-lower-terminal-height}
 2\leq X_-+s-D_N
       =s-t+y/c-2C_1-1-(D_N-N/c)\leq4C_1+3
 \quad\text{for }s\in[t-1,t].
\end{equation}
Moreover, $N/t\to c$ and $X_-/\sqrt N\to\sigma/(c\sqrt c)$,
uniformly in $\theta$. Thus
\eqref{eq:straight-killed-density-lower} gives a surviving
first-visit density at least $C_7/N$ throughout $[t-1,t]$.
Requiring no further jump up to $t$ has probability bounded below
by a fixed positive constant, because the jump rates are uniformly
bounded. The decreasing boundary preserves admissibility of
$m_0$ during this holding interval. Integrating over $[t-1,t]$
and using \eqref{eq:straight-spectral-factor} proves
\eqref{eq:straight-dirichlet-lower}.

It remains to compare with the nonlinear solution. By
\eqref{eq:straight-dirichlet-upper}, choose $C_8\geq1$ with
$\sup_{n,\theta}w_\theta(t,n)\leq C_8(1+t)^{-3/2}$ for
$t\geq0$. For $t\geq0$, set
\begin{equation}\label{eq:straight-scalar-factor}
 C_9=\min\{u_0(m_0),1/(2C_8)\},\qquad
 A(t)=\left(C_9^{-1}+a_+C_8\int_0^t(1+s)^{-3/2}\,\mathrm ds\right)^{-1},
\end{equation}
where $a_+=\max_\T V$. The function $A$ is bounded below
by $(C_9^{-1}+2a_+C_8)^{-1}>0$, and $0\leq Aw_\theta\leq1/2$.
At a surviving site, its nonlinear residual is
\begin{equation}\label{eq:straight-damped-residual}
 \partial_t(Aw_\theta)-\Delta(Aw_\theta)
       -a_\theta Aw_\theta(1-Aw_\theta)
 =A'w_\theta+a_\theta A^2w_\theta^2\leq0.
\end{equation}
Indeed, \eqref{eq:straight-scalar-factor} gives
$A'=-a_+C_8(1+t)^{-3/2}A^2$, while
$a_\theta\leq a_+$ and $w_\theta\leq C_8(1+t)^{-3/2}$. Outside the domain, the zero extension has
nonnegative discrete Laplacian, and each removal produces a
downward jump. The comparison principle therefore applies
between consecutive removal times and preserves the order at
each removal. Since $A(0)w_\theta(0,\cdot)\leq u_0$, it gives
$u\geq Aw_\theta$ for all $t\geq0$. The positive lower bound
for $A$ proves \eqref{eq:straight-nonlinear-comparison}.
\end{proof}

\subsection{A critical front and a logarithmic lower bound}
\label{subsec:critical-front-logarithmic-lower}

We retain the coefficient family and the bounded corrections in
\eqref{eq:curved-bounded-corrections}. Set
\begin{equation}\label{eq:critical-front-parameters}
E=E_*,\qquad \mu=\mu_V(E_*),\qquad c=c_*=
 \frac E\mu=\frac1{\mu_V'(E_*)}.
\end{equation}
In this subsection, $C_1\geq1$ denotes the constant in
\eqref{eq:curved-bounded-corrections}, and
$a_-=\min_\T V$, $a_+=\max_\T V$.
For $n\geq ct$, the entire solution constructed below is bounded
above and below by positive multiples of
$(1+n-ct)e^{-\mu(n-ct)}$, uniformly in the phase.

Write $S(n;\theta)=S_E(n;\theta)$ and $P(n;\theta)=P_E(n;\theta)$.
Define
\begin{equation}\label{eq:critical-front-coordinates}
 \begin{aligned}
 q_\theta(t,n)&=e^{Et-S(n;\theta)},&
 \zeta_\theta(t,n)&=P(n;\theta)-t,\\
 \xi(t,n)&=n-ct,&N(t)&=\lfloor ct\rfloor
 \quad\text{for }t\in\R,\ n\in\Z,\ \theta\in\T.
 \end{aligned}
\end{equation}
For a map $w:\R\to\ell^\infty(\Z)$ that is locally Lipschitz,
let
\begin{equation}\label{eq:critical-front-residual}
 (\mathcal R_\theta w)(t,n)=\partial_t w(t,n)-\Delta w(t,n)
              -a_\theta(n)w(t,n)(1-w(t,n))
 \quad\text{for a.e. }t\in\R,\ n\in\Z.
\end{equation}
All constants below are uniform in $\theta$.

\begin{lemma}\label{lem:critical-front-barriers}
Under \eqref{eq:curved-bounded-corrections}, there are bounded
locally Lipschitz maps $\underline U_\theta,\overline U_\theta:
\R\to\ell^\infty(\Z)$ such that
\begin{equation}\label{eq:critical-front-barrier-order}
 0\leq\underline U_\theta\leq\overline U_\theta\leq1,
 \qquad
 \mathcal R_\theta\underline U_\theta\leq0
       \leq\mathcal R_\theta\overline U_\theta
 \quad\text{for a.e. }t\in\R,\ n\in\Z.
\end{equation}
The map $t\mapsto\overline U_\theta(t,n)$ is nondecreasing
for each $n$. There are positive constants $C_6,C_7,C_8$ and a
function $G:\R\to[0,\infty)$ with
\begin{equation}\label{eq:critical-front-G-bounds}
 G(z)=0\ \text{for }z\leq0,\qquad
 \frac z2\leq G(z)\leq z\ \text{for }z\geq0,
\end{equation}
for which the two maps have the form
\begin{equation}\label{eq:critical-front-barriers}
 \begin{split}
 \underline U_\theta(t,n)&=C_6q_\theta(t,n)
                         G(\zeta_\theta(t,n)),\\
 \overline U_\theta(t,n)&=
 \begin{cases}
  1,&\text{for }\zeta_\theta(t,n)\leq0,\\
  \min\{1,C_8q_\theta(t,n)(\zeta_\theta(t,n)+C_7)\},
       &\text{for }\zeta_\theta(t,n)>0,
 \end{cases}
 \end{split}
\end{equation}
for $t\in\R$, $n\in\Z$, and $\theta\in\T$.
\end{lemma}

\begin{proof}
By the coefficient bounds following \eqref{eq:Q} and
Lemma~\ref{lem:clock}, the sequences
\begin{equation}\label{eq:critical-front-increments}
 r_\theta(n)=\frac{\phi_E(n+1;\theta)}{\phi_E(n;\theta)},
 \qquad d_\theta(n)=P(n+1;\theta)-P(n;\theta)
 \quad\text{for }n\in\Z,\ \theta\in\T
\end{equation}
admit a constant $C_2\geq1$ such that $r_\theta(n)$,
$r_\theta(n)^{-1}$, and $d_\theta(n)$ belong to
$[C_2^{-1},C_2]$. The same lemma gives $Q_EP=-1$.
In view of \eqref{eq:critical-front-parameters} and
\eqref{eq:curved-bounded-corrections}, the constant
$C_3=(E+1)C_1$ satisfies
\begin{equation}\label{eq:critical-front-q-bound}
 \begin{gathered}
 |EP(n;\theta)-S(n;\theta)|\leq C_3,\\
 e^{-C_3-E\zeta_\theta(t,n)}\leq q_\theta(t,n)
       \leq e^{C_3-E\zeta_\theta(t,n)}
 \quad\text{for }t\in\R,\ n\in\Z,\ \theta\in\T.
 \end{gathered}
\end{equation}

Set $\varepsilon=E/2$ and
$C_4=(2\varepsilon e^{\varepsilon C_2})^{-1}$. Define
\begin{equation}\label{eq:critical-front-F}
 F(z)=z+C_4(e^{-\varepsilon z}-1),\qquad
 G(z)=
 \begin{cases}
  0,&\text{for }z\leq0,\\
  F(z),&\text{for }z>0,
 \end{cases}
 \quad\text{for }z\in\R.
\end{equation}
Since $F(0)=0$ and $1/2\leq F'(z)\leq1$ for $z\geq-C_2$,
we have $F(z)\leq0$ for $-C_2\leq z\leq0$, and
\eqref{eq:critical-front-G-bounds} follows for $z\geq0$.
The lower bound on $F'$ follows from the choice of $C_4$;
the upper bound follows from
$F'(z)=1-C_4\varepsilon e^{-\varepsilon z}$.

For brevity, suppress $\theta$ in the next calculation. At a site
where $\zeta=P(n)-t>0$, the two neighbouring arguments in $G$
are $\zeta+d(n)$ and $\zeta-d(n-1)$. Both belong to
$[-C_2,\infty)$. By \eqref{eq:critical-front-F}, replacing $F$
by $G$ at either neighbour increases its value, whereas
$G(\zeta)=F(\zeta)$. Hence
\begin{equation}\label{eq:critical-front-convex-remainder}
 \begin{aligned}
 &-G'(\zeta)-Q_E(G(P-t))(n)\\
 &\quad\leq -F'(\zeta)-Q_E(F(P-t))(n)\\
 &\quad=-C_4e^{-\varepsilon\zeta}\big[
 r(n)(e^{-\varepsilon d(n)}-1+\varepsilon d(n))\\
 &\qquad\qquad
 +r(n-1)^{-1}(e^{\varepsilon d(n-1)}-1-\varepsilon d(n-1))
 \big]\\
 &\quad\leq -C_4C_5e^{-\varepsilon\zeta}
 \quad\text{for }\zeta>0.
 \end{aligned}
\end{equation}
Here $C_5=\varepsilon^2e^{-\varepsilon C_2}/(2C_2^3)>0$.
The equality uses $Q_EP=-1$. For the last inequality, the first
term in brackets is at least $C_5$, because
$e^{-x}-1+x\geq x^2e^{-x}/2$ for $x\geq0$; the second term
is nonnegative by convexity of the exponential.

Choose $C_6\in(0,1]$ so small that
\begin{equation}\label{eq:critical-front-small-amplitude}
 a_+C_6e^{C_3}\frac{4}{e^2(E-\varepsilon)^2}\leq C_4C_5,
 \qquad \frac{C_6e^{C_3}}{eE}\leq\frac12.
\end{equation}
Define $\underline U_\theta$ by
\eqref{eq:critical-front-barriers}. By
\eqref{eq:critical-front-G-bounds} and
\eqref{eq:critical-front-q-bound}, its values lie in $[0,1/2]$.
The conjugation identity \eqref{eq:conjugation} gives, for $t\in\R$ and $n\in\Z$,
\begin{equation}\label{eq:critical-front-product-identity}
 (\partial_t-\mathcal L_\theta)
       \big(q_\theta(t,n)F(\zeta_\theta(t,n))\big)
 =q_\theta(t,n)\big[-F'(\zeta_\theta(t,n))
                    -Q_E(F(P-t))(n)\big].
\end{equation}
The same identity holds for $G$ at times when it is differentiable.
Thus, at a site where $\zeta=\zeta_\theta(t,n)>0$,
\eqref{eq:critical-front-convex-remainder} yields
\begin{equation}\label{eq:critical-front-lower-residual}
 \mathcal R_\theta\underline U_\theta(t,n)
 \leq-C_6C_4C_5q_\theta(t,n)e^{-\varepsilon\zeta}
       +a_+C_6^2q_\theta(t,n)^2\zeta^2
 \leq0.
\end{equation}
Indeed, after division by $C_6q_\theta(t,n)e^{-\varepsilon\zeta}$,
the positive term is at most
$a_+C_6e^{C_3}\zeta^2e^{-(E-\varepsilon)\zeta}$, whose
supremum is bounded by the first expression in
\eqref{eq:critical-front-small-amplitude}. At a site where
$\zeta<0$, the value and time derivative of $\underline U_\theta$
are zero, and its discrete Laplacian is nonnegative. The residual
therefore has the required sign at those sites as well.

Choose $C_7>C_2+1+1/E$ and $C_8\geq1$ so that
\begin{equation}\label{eq:critical-front-upper-constants}
 C_8e^{-C_3}(C_7-C_2)\geq1.
\end{equation}
Define $\overline U_\theta$ by
\eqref{eq:critical-front-barriers}. The affine expression
$C_8q_\theta(\zeta_\theta+C_7)$ solves
$\partial_t w=\mathcal L_\theta w$ by
\eqref{eq:critical-front-product-identity} and $Q_EP=-1$.
At a site where $\zeta_\theta>0$ and this expression is below
one, each neighbouring value of $\overline U_\theta$ is at
most the corresponding affine expression. For a neighbour with
$\zeta_\theta>0$, this follows from the minimum in
\eqref{eq:critical-front-barriers}. For a neighbour with
$-C_2\leq\zeta_\theta\leq0$, it follows from
\eqref{eq:critical-front-q-bound} and
\eqref{eq:critical-front-upper-constants}. Consequently
$\mathcal R_\theta\overline U_\theta\geq
a_\theta\overline U_\theta^2\geq0$ on the affine branch.
At a site where $\overline U_\theta=1$, its neighbouring
values are at most one, so its residual is nonnegative for
almost every time at which this branch is selected.

At $\zeta_\theta=0$, the affine expression is strictly larger
than one, by \eqref{eq:critical-front-upper-constants} and
$C_7>C_2$. Thus the two formulas defining
$\overline U_\theta$ agree in a neighbourhood of this change
of cases. On its affine branch,
\begin{equation}\label{eq:critical-front-upper-monotonicity}
 \partial_t\big[C_8q_\theta(t,n)(\zeta_\theta(t,n)+C_7)\big]
 =C_8q_\theta(t,n)
       [E(\zeta_\theta(t,n)+C_7)-1]>0
 \quad\text{for }\zeta_\theta(t,n)>0.
\end{equation}
While $\zeta_\theta>0$, the affine expression increases, so
the cap remains one once it is reached. For $\zeta_\theta\leq0$
the value remains one. This proves time monotonicity on $\R$.
Both maps in \eqref{eq:critical-front-barriers} are continuous.
Their time derivatives on each branch are uniformly bounded by
\eqref{eq:critical-front-q-bound}; hence they are locally
Lipschitz with values in $\ell^\infty(\Z)$. The changes of
branches create no jumps, so the almost-everywhere residual
inequalities are also valid in the integral comparison of
Lemma~\ref{lem:comparison}. Finally,
$C_6\leq C_8$, $G(\zeta)\leq\zeta$ for $\zeta\geq0$, and
$\underline U_\theta\leq1/2$ give
$\underline U_\theta\leq\overline U_\theta$. This proves
\eqref{eq:critical-front-barrier-order}.
\end{proof}

\begin{proposition}\label{thm:critical-front-polynomial-tail}
Assume \eqref{eq:curved-bounded-corrections}. For each
$\theta\in\T$, there is an entire classical solution
$U_\theta:\R\times\Z\to(0,1)$ of
\begin{equation}\label{eq:critical-front-equation}
 \partial_t U_\theta(t,n)=\Delta U_\theta(t,n)
       +a_\theta(n)U_\theta(t,n)(1-U_\theta(t,n))
 \quad\text{for }t\in\R,\ n\in\Z.
\end{equation}
It satisfies $\partial_tU_\theta(t,n)>0$ for all $t\in\R$
and $n\in\Z$. There is $C_9\geq1$ such that
\begin{equation}\label{eq:critical-front-polynomial-tail}
 C_9^{-1}(1+\xi(t,n))e^{-\mu\xi(t,n)}
 \leq U_\theta(t,n)
 \leq C_9(1+\xi(t,n))e^{-\mu\xi(t,n)},
\end{equation}
for $\theta\in\T$, $t\in\R$, and $n\in\Z$ with $\xi(t,n)\geq0$.
Moreover,
\begin{equation}\label{eq:critical-front-left-limit}
 \lim_{R\to\infty}
 \sup_{\substack{t\in\R,\ n\in\Z,\ \theta\in\T\\ n-ct\leq-R}}
       |1-U_\theta(t,n)|=0.
\end{equation}
In particular, $U_\theta$ is a generalised transition front
with position $N$ defined in
\eqref{eq:critical-front-coordinates}, uniformly in $\theta$.
\end{proposition}

\begin{proof}
For every real $T>0$, let $U_\theta^T$ solve
\eqref{eq:critical-front-equation} on $[-T,\infty)$ with
initial value $\overline U_\theta(-T,\cdot)$.
By Lemmas~\ref{lem:comparison} and
\ref{lem:critical-front-barriers},
\begin{equation}\label{eq:critical-front-pullback-bounds}
 \underline U_\theta(t,n)\leq U_\theta^T(t,n)
           \leq\overline U_\theta(t,n)
 \quad\text{for }t\geq-T,\ n\in\Z.
\end{equation}
If $T_2>T_1$, the upper bound at time $-T_1$ and comparison
give $U_\theta^{T_2}(t,n)\leq U_\theta^{T_1}(t,n)$ for
$t\geq-T_1$. Hence
\begin{equation}\label{eq:critical-front-pullback-limit}
 U_\theta(t,n)=\lim_{T\to\infty}U_\theta^T(t,n)
 \quad\text{for }t\in\R,\ n\in\Z
\end{equation}
exists through all real $T>0$ and satisfies the same bounds.
Since all these solutions
take values in $[0,1]$, their time derivatives are bounded by
$2+a_+/4$. The limit is therefore Lipschitz in time, with the
same bound. Passing to the limit in the integral equation at
each site is justified by dominated convergence; the equation
involves only that site and its two neighbours. It follows that
$U_\theta$ is an entire classical solution. Its uniform time
continuity and the locally Lipschitz vector field in
$\ell^\infty(\Z)$ also give the time differentiability needed
below.

To prove monotonicity, let $\mathscr S_\theta(s)$ denote the
nonlinear solution map after elapsed time $s\geq0$.
For $h\geq0$ and $t\geq-T-h$, the monotonicity of
$\overline U_\theta$ in time and the order preservation of
$\mathscr S_\theta$ give
\begin{equation}\label{eq:critical-front-limit-monotonicity}
 \begin{split}
 U_\theta^T(t+h,\cdot)
 &=\mathscr S_\theta(t+T+h)
                       \overline U_\theta(-T,\cdot)\\
 &\geq\mathscr S_\theta(t+T+h)
                       \overline U_\theta(-T-h,\cdot)
 =U_\theta^{T+h}(t,\cdot).
 \end{split}
\end{equation}
Passing to the limit as $T\to\infty$ gives
$U_\theta(t+h,n)\geq U_\theta(t,n)$.

At any fixed time, $\underline U_\theta$ is positive at all
sufficiently large sites, while $\overline U_\theta$ is below
one at all sufficiently large sites. Applying the strict heat
comparison in Lemma~\ref{lem:comparison} from an earlier
time to $U_\theta$ and to $1-U_\theta$ yields
$0<U_\theta<1$ everywhere. Set
$v_\theta(t,n)=\partial_tU_\theta(t,n)\geq0$. Differentiation
of \eqref{eq:critical-front-equation} gives
\begin{equation}\label{eq:critical-front-derivative-equation}
 \partial_t v_\theta(t,n)=\Delta v_\theta(t,n)
       +a_\theta(n)(1-2U_\theta(t,n))v_\theta(t,n)
 \quad\text{for }t\in\R,\ n\in\Z.
\end{equation}
If $v_\theta(t,n)=0$ at one point, positivity of the discrete
heat kernel in this linear equation implies
$v_\theta(t-h,m)=0$ for every $h>0$ and $m\in\Z$.
Consequently $U_\theta(s,m)$ is constant for $s<t$.
By \eqref{eq:critical-front-pullback-bounds}, its value tends
to zero as $s\to-\infty$ at each fixed $m$, which contradicts
$U_\theta>0$. This proves strict time monotonicity.

For the right tail, \eqref{eq:curved-bounded-corrections}
and \eqref{eq:critical-front-coordinates} give, for $t\in\R$, $n\in\Z$,
and $\theta\in\T$,
\begin{equation}\label{eq:critical-front-physical-coordinates}
 |\zeta_\theta(t,n)-\xi(t,n)/c|\leq C_1,\qquad
 e^{-C_1-\mu\xi(t,n)}\leq q_\theta(t,n)
          \leq e^{C_1-\mu\xi(t,n)}.
\end{equation}
If $\xi\geq0$ and $\zeta_\theta>0$, the upper function in
\eqref{eq:critical-front-barriers} is bounded by a constant
times $(1+\xi)e^{-\mu\xi}$. If $\xi\geq0$ and
$\zeta_\theta\leq0$, then $0\leq\xi\leq cC_1$, so the
same estimate follows after enlarging the constant, using
$U_\theta\leq1$.

For the lower estimate, put $h=C_1+1$. Time monotonicity and
\eqref{eq:critical-front-pullback-bounds} imply
\begin{equation}\label{eq:critical-front-tail-lower}
 \begin{split}
 U_\theta(t,n)&\geq U_\theta(t-h,n)\\
 &\geq C_6e^{-Eh}q_\theta(t,n)
                      G(\zeta_\theta(t,n)+h)\\
 &\geq \frac{C_6e^{-Eh-C_1}}2
                       (1+\xi(t,n)/c)e^{-\mu\xi(t,n)}
 \quad\text{for }\xi(t,n)\geq0.
 \end{split}
\end{equation}
Here \eqref{eq:critical-front-physical-coordinates} gives
$\zeta_\theta+h\geq1+\xi/c$, and
\eqref{eq:critical-front-G-bounds} supplies the last step.
The upper and lower estimates give
\eqref{eq:critical-front-polynomial-tail} with a single
$C_9\geq1$.

To prove \eqref{eq:critical-front-left-limit}, fix
$\eta\in(0,1)$. At time $s=P(n;\theta)-1$,
\eqref{eq:critical-front-q-bound} and
\eqref{eq:critical-front-pullback-bounds} give
\begin{equation}\label{eq:critical-front-positive-value}
 U_\theta(s,n)\geq C_{10}:=
        C_6e^{-C_3-E}G(1)>0
 \quad\text{for }n\in\Z,\ \theta\in\T.
\end{equation}
Apply Lemma~\ref{lem:uniform-amplification} after translating
the initial time to $s$. There is $T_\eta>0$, independent
of $n$ and $\theta$, such that $U_\theta(t,n)\geq\eta$
whenever $t-s\geq T_\eta$. Since
$t-s=1-\zeta_\theta(t,n)$, this holds whenever
$n-ct\leq-c(T_\eta+C_1+1)$, by
\eqref{eq:critical-front-physical-coordinates}. Letting
$\eta\uparrow1$ proves \eqref{eq:critical-front-left-limit}.
Together with \eqref{eq:critical-front-polynomial-tail}, it
also gives the defining limits of a generalised transition
front with $N(t)=\lfloor ct\rfloor$.
\end{proof}

The next proposition converts the lower bound at distance
$\sigma\sqrt t$ from $\ell+ct$ into a lower bound for fixed levels. The corresponding comparison in a
periodic differential equation appears in
\cite[Section~2.1.3]{HNRRperiodic}. Here multiplication by a
constant below one preserves the required subsolution inequality
for the logistic reaction.

\begin{proposition}\label{prop:critical-front-logarithmic-lower}
Assume \eqref{eq:curved-bounded-corrections}, and let
$u_\theta$ solve \eqref{eq:main} with a fixed, nonzero,
finitely supported datum $0\leq u_0\leq1$.
Suppose that there are $\ell\in\R$, $\sigma>0$,
$C_{11}>0$, and $T_0\geq1$ such that
\begin{equation}\label{eq:critical-front-diffusive-input}
 u_\theta(t,\lceil\ell+ct+\sigma\sqrt t\rceil)
      \geq C_{11}t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T_0,\ \theta\in\T.
\end{equation}
Then, for every $\delta\in(0,1/2)$, there are
$C_{16}>0$ and $T_1\geq1$ such that
\begin{equation}\label{eq:critical-front-logarithmic-region}
 u_\theta(t,n)\geq1-\delta
 \quad\text{for }t\geq T_1,\ \theta\in\T,\quad
 0\leq n\leq ct-\frac3{2\mu}\log(t+1)-C_{16},\ n\in\Z.
\end{equation}
In particular, the level positions defined in \eqref{eq:level}
satisfy
\begin{equation}\label{eq:critical-front-logarithmic-position}
 X_\eta(t;\theta)\geq ct-\frac3{2\mu}\log(t+1)-C_{16}
 \quad\text{for }t\geq T_1,\ \theta\in\T,\ \eta\in I_\delta.
\end{equation}
\end{proposition}

\begin{proof}
Fix $\delta\in(0,1/2)$ and set $\kappa=1-\delta/2$.
Define
\begin{equation}\label{eq:critical-front-comparison-boundary}
 B(t)=\ell+ct+\sigma\sqrt t,\qquad
 J(t)=\lfloor B(t)\rfloor
 \quad\text{for }t\geq1.
\end{equation}
Let $p_\Delta(s,k)=(e^{s\Delta}\delta_0)(k)$ denote the
discrete heat kernel. It is strictly positive for $s>0$ and
$k\in\Z$, by the exponential series of the adjacency
operator. Since the reaction is nonnegative on $[0,1]$,
comparison with the heat equation and
\eqref{eq:critical-front-diffusive-input} give, for
$t\geq\max\{T_0+1,2\}$, $\theta\in\T$, and $n\in\Z$ with $|n-B(t)|\leq2$,
\begin{equation}\label{eq:critical-front-adjacent-boundary}
 \begin{split}
 u_\theta(t,n)
 &\geq p_\Delta(1,n-\lceil B(t-1)\rceil)
          u_\theta(t-1,\lceil B(t-1)\rceil)\\
 &\geq C_{12}t^{-1}e^{-\mu\sigma\sqrt t},
 \end{split}
\end{equation}
where one may take
\[
 C_{12}=C_{11}
 \min_{\substack{k\in\Z\\|k|\leq\lceil c+\sigma+3\rceil}}
       p_\Delta(1,k)>0.
\]
Indeed, $0<B(t)-B(t-1)\leq c+\sigma$ for $t\geq2$,
so the heat-kernel argument belongs to the indicated finite set.
Also $(t-1)^{-1}\geq t^{-1}$ and
$e^{-\mu\sigma\sqrt{t-1}}\geq e^{-\mu\sigma\sqrt t}$.

Choose a site $m$ with $u_0(m)>0$. Heat comparison gives
$u_\theta(1,0)\geq p_\Delta(1,-m)u_0(m)>0$, uniformly in
$\theta$. By Lemma~\ref{lem:uniform-amplification}, there
is $T\geq\max\{T_0+1,2\}$ such that
\begin{equation}\label{eq:critical-front-left-boundary}
 u_\theta(t,0)\geq\kappa
 \quad\text{for }t\geq T,\ \theta\in\T.
\end{equation}
Increase $T$ so that $J(t)\geq1$ and
$\ell+\sigma\sqrt t\geq2$ for $t\geq T$.

For a constant $C_{14}\geq0$, to be chosen below, define
\begin{equation}\label{eq:critical-front-delayed-solution}
 \tau(t)=t-\frac3{2E}\log(t+1)-C_{14},\qquad
 v_\theta(t,n)=\kappa U_\theta(\tau(t),n)
 \quad\text{for }t\geq T,\ n\in\Z.
\end{equation}
By \eqref{eq:critical-front-equation},
\begin{equation}\label{eq:critical-front-delayed-residual}
 \begin{split}
 \mathcal R_\theta v_\theta(t,n)
 ={}&-\frac{3\kappa}{2E(t+1)}
                 \partial_tU_\theta(\tau(t),n)\\
    &-a_\theta(n)\kappa(1-\kappa)
                 U_\theta(\tau(t),n)^2\leq0
 \quad\text{for }t\geq T,\ n\in\Z.
 \end{split}
\end{equation}
The sign follows from the strict time monotonicity of $U_\theta$
in Proposition~\ref{thm:critical-front-polynomial-tail}.
Equation \eqref{eq:critical-front-left-boundary} already gives
$v_\theta(t,0)\leq u_\theta(t,0)$.

For $|n-B(t)|\leq2$, write $\omega(t,n)=n-B(t)\in[-2,2]$.
Then
\begin{equation}\label{eq:critical-front-boundary-coordinate}
 n-c\tau(t)
 =\ell+\omega(t,n)+\sigma\sqrt t
       +\frac3{2\mu}\log(t+1)+cC_{14}
 \quad\text{for }t\geq T,\ n\in\Z,\ |n-B(t)|\leq2.
\end{equation}
This quantity is nonnegative by the choice of $T$. Therefore
\eqref{eq:critical-front-polynomial-tail} and
\eqref{eq:critical-front-boundary-coordinate} yield a constant
$C_{13}>0$, independent of $C_{14}\geq0$, such that
\begin{equation}\label{eq:critical-front-boundary-upper}
 v_\theta(t,n)
 \leq C_{13}(1+C_{14})e^{-EC_{14}}
                    t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T,\ \theta\in\T,\ n\in\Z,\ |n-B(t)|\leq2.
\end{equation}
To verify the factor $t^{-1}$, the exponential in the front
estimate contributes $(t+1)^{-3/2}$, and its linear factor
is at most a constant times $(1+C_{14})\sqrt t$.
The latter bound uses $\log(t+1)\leq2\sqrt t$ for $t\geq1$.

Choose $C_{14}\geq1/E$ so large that
$C_{13}(1+C_{14})e^{-EC_{14}}\leq C_{12}$.
Equations \eqref{eq:critical-front-adjacent-boundary} and
\eqref{eq:critical-front-boundary-upper} then give the
required order throughout $|n-B(t)|\leq2$ for every
$t\geq T$, including the right boundary $J(t)+1$.
At time $T$, heat comparison gives
\[
 u_\theta(T,n)\geq p_\Delta(T,n-m)u_0(m)>0
 \quad\text{for }0\leq n\leq J(T),\ n\in\Z,\ \theta\in\T.
\]
The minimum of the right-hand side over these finitely many
sites is positive. On the same finite set,
$v_\theta(T,n)\to0$ uniformly in $\theta$ as
$C_{14}\to\infty$, by
\eqref{eq:critical-front-polynomial-tail}. Increasing
$C_{14}$ therefore gives $v_\theta(T,n)\leq u_\theta(T,n)$
for $0\leq n\leq J(T)$. The same increase keeps
$v_\theta(t,n)\leq u_\theta(t,n)$ for $t\geq T$ and
$|n-B(t)|\leq2$ because
$(1+C_{14})e^{-EC_{14}}$ is decreasing for $C_{14}\geq1/E$.

Apply comparison on the finite interval $1\leq n\leq J(t)$.
On every open time interval where $J$ is constant,
\eqref{eq:critical-front-delayed-residual} and the two
boundary inequalities give $v_\theta\leq u_\theta$.
The function $B$ is increasing, so $J$ increases by one at
each jump. A site entering the interval was its right
boundary immediately before entry. At the entry time it
satisfies $n=B(t)$, so the order there follows directly from
the estimate on $|n-B(t)|\leq2$. Since only finitely many
jumps occur on a bounded time interval, successive
applications of finite-interval comparison prove
\begin{equation}\label{eq:critical-front-interval-comparison}
 u_\theta(t,n)\geq\kappa U_\theta(\tau(t),n)
 \quad\text{for }t\geq T,\ \theta\in\T,\ 0\leq n\leq J(t),\ n\in\Z.
\end{equation}

By \eqref{eq:critical-front-left-limit}, choose $C_{15}>0$
such that $U_\theta(s,n)\geq(1-\delta)/\kappa$ whenever
$n-cs\leq-C_{15}$. Thus
\eqref{eq:critical-front-delayed-solution} and
\eqref{eq:critical-front-interval-comparison} give
$u_\theta(t,n)\geq1-\delta$ for every integer
\[
 0\leq n\leq ct-\frac3{2\mu}\log(t+1)-cC_{14}-C_{15},
 \quad\text{for all sufficiently large }t.
\]
The upper endpoint belongs to the comparison interval for
all sufficiently large $t$, by
\eqref{eq:critical-front-comparison-boundary}.
Set $C_{16}=cC_{14}+C_{15}+1$ and increase $T_1\geq T$
so that the endpoint is nonnegative. The preceding estimate
proves \eqref{eq:critical-front-logarithmic-region}. Taking
the integer part of that endpoint loses at most one, and
therefore proves \eqref{eq:critical-front-logarithmic-position}
for every $\eta\in I_\delta$.
\end{proof}

\subsection{Initial sequences with a finite weighted first moment}

\begin{lemma}\label{lem:curved-initial-first-moment}
Assume \eqref{eq:curved-bounded-corrections}. Use the parameters
$\rho$, $\ell$, and $T$ and the boundary $b$ from
\eqref{eq:curved-boundary-definition}, with
$D(t)=\{n\in\Z:n>b(t)\}$ for $t\geq0$. Increase $T$ if necessary. Let $f:\Z\to[0,1]$ satisfy
$f(m)=0$ for $m\leq\ell$, $f(0)>0$, and $M_{*,1}(f)<\infty$.
Let $W_{f,\theta}$ solve the same moving Dirichlet problem as
$W_\theta$, with initial value $f$. Then there are $C_1,C_2>0$
and $t_1\geq1$ such that
\begin{gather}
 W_{f,\theta}(t,n)\leq C_1(1+x)e^{-\mu_*x}
 \quad\text{for }t\geq t_1,\ n\in\Z,\ x=n-b(t)>0,\ \theta\in\T,
 \label{eq:curved-initial-first-moment-upper}\\
 W_{f,\theta}(t,n)\geq C_2
 \quad\text{for }t\geq t_1,\ n\in\Z,\ K-1\leq n-b(t)\leq K+1,
                    \ \theta\in\T,
 \label{eq:curved-initial-first-moment-lower}
\end{gather}
where $K$ is the constant in Lemma~\ref{lem:curved-linear-bounds}.
\end{lemma}

\begin{proof}
Write $E=E_*$, $\mu=\mu_*$, and $c=c_*$. Let
$H^D_\theta(t;n,m)$ denote the linear evolution kernel with the
boundary $D(t)$, and set
$p^D_\theta(t;n,m)=e^{-Et+S(n;\theta)-S(m;\theta)}
H^D_\theta(t;n,m)$ for $m>\ell$, $n>b(t)$, and $t>0$.
The path representation gives $0\leq p^D_\theta\leq p_{E,\theta}$.
We first make the dependence on $m$ explicit in the proof of
\eqref{eq:curved-restricted-density-upper}.

Fix $m>\ell$, put $y_m=m-\ell>0$, and suppose that
$N=n-m\geq6$. Choose $C_3\geq1$ so that the left-hand side of
\eqref{eq:curved-bounded-corrections} is at most $C_3$.
The relaxed first-block starting height is then $x/c+2C_3+1$. At the visit to $m+k$,
the inverse boundary time $v_k=b^{-1}(m+k)$ satisfies
\begin{equation}\label{eq:curved-general-terminal-inverse}
 v_k=\frac{y_m+k}{c}+\frac{\rho}{c}\log(1+v_k/T),\qquad
 \frac{y_m+k}{c}\leq v_k\leq\frac{2(y_m+k)}c
 \quad\text{for }k\geq0,
\end{equation}
where $\rho=3/(2\mu)$. Consequently the reversed last block
has the relaxed survival condition in
Lemma~\ref{lem:curved-log-survival}, with
\begin{equation}\label{eq:curved-general-terminal-parameters}
 A=\rho/c,\qquad L_m=cT/2+y_m,\qquad
 z_m=y_m/c+2C_3+1+A\log(1+2y_m/(cT)).
\end{equation}
Choose $T$ so that $cT/2\geq L_0$ in that lemma. Its constant
is uniform for $L_m\geq L_0$, and $z_m\leq C_4(1+y_m)$.
The first-block survival, middle free density, and reversed
last-block survival therefore give
\begin{equation}\label{eq:curved-general-terminal-density}
 p^D_\theta(t;n,m)\leq
 C_5(1+x)(1+y_m)N^{-3/2}
 \quad\text{for }t>0,\ m>\ell,\ n>b(t),\ N=n-m\geq6.
\end{equation}
As in \eqref{eq:curved-row-upper}, integration against the
unrestricted return kernel is bounded by
$(E-\lambda_1(V))^{-1}$. This gives the same constant for every
initial site $m$. The derivation uses the actual first-visit
constraints and the product reversal of the last independent
increments, with $m$ replacing zero throughout.

For large $t$, split the sum defining $W_{f,\theta}$ at
$m=\ell+ct/4$. In its first part, $n>b(t)$ gives
$n-m\geq ct/2$, after increasing the time threshold. By
\eqref{eq:curved-general-terminal-density} and the bounded
spatial correction,
\begin{equation}\label{eq:curved-initial-near-sum}
 \begin{split}
 \sum_{\ell<m\leq\ell+ct/4}H^D_\theta(t;n,m)f(m)
 &\leq C_6(1+x)t^{-3/2}e^{Et-S(n;\theta)}
                  \sum_{m>\ell}(1+y_m)e^{\mu m}f(m)\\
 &\leq C_7(1+x)e^{-\mu x}M_{*,1}(f)
 \quad\text{for }x=n-b(t)>0,\ t\geq t_2.
 \end{split}
\end{equation}
Here $(1+y_m)\leq C_8(1+m_+)$ for $m>\ell$, and
\eqref{eq:curved-spectral-factor} bounds
$t^{-3/2}e^{Et-S(n;\theta)}$ by $C_9e^{-\mu x}$.

For the remaining initial sites, Lemma~\ref{lem:uniform-time-smoothing}
and $p^D_\theta\leq p_{E,\theta}$ give
\begin{equation}\label{eq:curved-initial-far-sum}
 \begin{split}
 \sum_{m>\ell+ct/4}H^D_\theta(t;n,m)f(m)
 &\leq C_{10}t^{-1/2}e^{Et-S(n;\theta)}
                       \sum_{m>\ell+ct/4}e^{\mu m}f(m)\\
 &\leq C_{11}t^{-3/2}e^{Et-S(n;\theta)}M_{*,1}(f)\\
 &\leq C_{12}e^{-\mu x}M_{*,1}(f)
 \quad\text{for }x=n-b(t)>0,\ t\geq t_3.
 \end{split}
\end{equation}
The second inequality uses $m\geq ct/8>0$ on this summation
range for sufficiently large $t$. The two sums are convergent
by the stated moment condition. They prove
\eqref{eq:curved-initial-first-moment-upper}.
Finally, positivity gives $W_{f,\theta}\geq f(0)W_\theta$.
The strip lower bound in Lemma~\ref{lem:curved-linear-bounds}
proves \eqref{eq:curved-initial-first-moment-lower}.
\end{proof}

\begin{proposition}\label{prop:critical-first-moment-upper}
Assume \eqref{eq:curved-bounded-corrections}. Let
$u_0:\Z\to[0,1]$ be fixed and nonzero, with
$M_{*,1}(u_0)<\infty$. For each $\delta\in(0,1/2)$, there
are $C_1,C_2>0$ such that
\begin{align}
 X_\eta^+(t;\theta)&\leq
 c_*t-\frac{3}{2\mu_*}\log(1+t)+C_1
 &&\text{for }t\geq0,\ \theta\in\T,\ \eta\in I_\delta,
 \label{eq:critical-first-moment-upper}\\
 \tau_\eta(N;\theta)&\geq
 \frac N{c_*}+\frac{3}{2\mu_*c_*}\log(1+N)-C_2
 &&\text{for }N\in\N,\ \theta\in\T,\ \eta\in I_\delta.
 \label{eq:critical-first-moment-arrival-lower}
\end{align}
\end{proposition}

\begin{proof}
Choose $m_0\in\Z$ with $u_0(m_0)>0$. Translation by $m_0$
replaces the phase by $\theta+m_0\alpha$ and preserves the
finiteness of \eqref{eq:critical-first-moment}. The shift in
the position is fixed. We may therefore take $m_0=0$ and
absorb that fixed shift into the final constants.

Put $f(n)=u_0(n)\mathbf1_{\{n>\ell\}}$ for $n\in\Z$.
Lemma~\ref{lem:curved-initial-first-moment} applies. Choose
$t_0\geq t_1$ with $b(t_0)+K>\ell$, and then choose
$A_0\geq\max\{C_2^{-1},e^{2t_0}\}$, using the strip constant
in that lemma. Cap $A_0W_{f,\theta}$ at one to the right
of $b(t)+K$, and set it equal to one to the left, as in
\eqref{eq:curved-capped-supersolution}. The two bounds in
Lemma~\ref{lem:curved-initial-first-moment} give precisely the
spatial decay and strip agreement used to verify the
supersolution in \eqref{eq:curved-supersolution-active}.
Thus that verification, including every cap crossing and removal,
applies to this function.

At a site $n>b(t_0)+K$, the path staying at $n$ for the whole
time interval $[0,t_0]$ survives. Its contribution to the linear
kernel gives
\begin{equation}\label{eq:curved-first-moment-initial-order}
 W_{f,\theta}(t_0,n)\geq
 e^{(a_\theta(n)-2)t_0}u_0(n)\geq e^{-2t_0}u_0(n)
 \quad\text{for }n>b(t_0)+K,\ \theta\in\T.
\end{equation}
The choice of $A_0$ therefore orders the initial values on this
side; on the other side the supersolution equals one.
Comparison gives the analogue of
\eqref{eq:curved-nonlinear-comparison}. The decay in
\eqref{eq:curved-initial-first-moment-upper} then proves
\eqref{eq:critical-first-moment-upper} exactly as in
\eqref{eq:curved-pointwise-location}. Applying this pointwise
bound at the first arrival and inverting it as in
\eqref{eq:curved-arrival-implicit} proves
\eqref{eq:critical-first-moment-arrival-lower}.
\end{proof}

\subsection{Proofs of the logarithmic position formulas}

\begin{lemma}\label{lem:bounded-corrections-reflection}
If $V$ satisfies \eqref{eq:curved-bounded-corrections}, then
$V^{\rm r}$ from \eqref{eq:reflected-potential} satisfies the
same condition, with a possibly larger constant and the same
$E_*,\mu_*,c_*$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:reflection-exponent} gives the common spectral
endpoint and exponent. Write $S_E^{\rm r}=-\log\phi_{E,V^{\rm r}}^+$ and
$P_E^{\rm r}=\partial_ES_E^{\rm r}$ for the reflected potential. The product identity
\eqref{eq:two-mode-product} yields
\begin{equation}\label{eq:bounded-reflection-logarithm}
 S_E^{\rm r}(n;-\theta)
 =-S_E(-n;\theta)-\log\frac{g_{-n}(E;\theta)}{g_0(E;\theta)}
 \quad\text{for }E>\lambda_1(V),\ n\in\Z,\ \theta\in\T.
\end{equation}
The bounds in \eqref{eq:diagonal-green-two-sided} control the
last logarithm uniformly at $E_*$. The spectral theorem also gives
\begin{equation}\label{eq:bounded-reflection-green-derivative}
 |\partial_Eg_n(E;\theta)|\leq(E-\lambda_1(V))^{-2}
 \quad\text{for }E>\lambda_1(V),\ n\in\Z,\ \theta\in\T.
\end{equation}
Together with the positive lower bound for $g_n$, this controls
$\partial_E\log(g_{-n}/g_0)$ uniformly at $E_*$.
Differentiate \eqref{eq:bounded-reflection-logarithm}, and then
apply \eqref{eq:curved-bounded-corrections} at $-n$.
The resulting estimates give the required bounds for
$S_{E_*}^{\rm r}(n;-\theta)-\mu_*n$ and
$P_{E_*}^{\rm r}(n;-\theta)-n/c_*$. The phase $-\theta$
ranges over the whole circle, which proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bounded-corrections-logarithmic}]
Fix $\delta\in(0,1/2)$ and a site $m_0$ with $u_0(m_0)>0$.
Let $\widetilde u$ solve \eqref{eq:main} with initial value
$u_0(m_0)\mathbf1_{\{m_0\}}$. By comparison,
$\widetilde u(t,n;\theta)\leq u(t,n;\theta)$ for
$t\geq0$, $n\in\Z$, and $\theta\in\T$.
Lemma~\ref{lem:straight-dirichlet-bounds} gives
\eqref{eq:critical-front-diffusive-input} for $\widetilde u$,
with a fixed $\ell$, any fixed $\sigma>0$, and constants
uniform in $\theta$.
Proposition~\ref{prop:critical-front-logarithmic-lower} therefore
gives \eqref{eq:logarithmic-right-region}, after increasing
its constant and time threshold. Taking the integer part of
the right endpoint gives the lower half of
\eqref{eq:logarithmic-right-position}.
Proposition~\ref{prop:critical-first-moment-upper} gives its
upper half. For large $t$, the right region contains zero. At each such
time, the pointwise upper estimate puts all sufficiently large
sites below $\delta$. Thus each level set is nonempty and
bounded above, and its supremum is a finite integer.

The lower arrival bound is
\eqref{eq:critical-first-moment-arrival-lower}. For the upper
bound, abbreviate $\rho=3/(2\mu_*)$. Choose a fixed $C_3>0$ and set
\begin{equation}\label{eq:logarithmic-arrival-test-time}
 t_N=\frac N{c_*}+\frac\rho{c_*}\log(1+N)+C_3
 \quad\text{for }N\in\N.
\end{equation}
Since $(1+t_N)/(1+N)\to1/c_*$,
\begin{equation}\label{eq:logarithmic-arrival-test-position}
 b_*(t_N)-N
 =c_*C_3-\rho\log\frac{1+t_N}{1+N}
 \longrightarrow c_*C_3+\rho\log c_*
 \quad\text{as }N\to\infty.
\end{equation}
Choose $C_3$ so that this limit exceeds the constant in
\eqref{eq:logarithmic-right-region} by one. For all sufficiently
large $N$, that estimate gives
$u(t_N,N;\theta)\geq1-\delta$ uniformly in $\theta$.
Consequently $\tau_\eta(N;\theta)\leq t_N$ for $\eta\in I_\delta$.
For the finitely many smaller positive sites, heat comparison
from $m_0$ supplies a common positive value at one fixed time.
Lemma~\ref{lem:uniform-amplification} then supplies a common
upper bound for their first arrivals at $1-\delta$.
Enlarging the constant covers these sites as well and proves
\eqref{eq:logarithmic-right-arrival}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:bounded-corrections-two-directions}]
The function $\widetilde u(t,n;-\theta)=u(t,-n;\theta)$
solves \eqref{eq:main} with potential $V^{\rm r}$ and initial
value $u_0^{\rm r}$. By Lemma~\ref{lem:bounded-corrections-reflection},
Theorem~\ref{thm:bounded-corrections-logarithmic} applies to
both $u$ and $\widetilde u$. Their rightmost level sites are
$X_\eta^+(t;\theta)$ and $-X_\eta^-(t;\theta)$, respectively,
and the first arrival at $N$ for $\widetilde u$ is
$\tau_\eta(-N;\theta)$. Combining the position and arrival
estimates proves \eqref{eq:logarithmic-bilateral-position} and
\eqref{eq:logarithmic-bilateral-arrival}. The two right-region
estimates cover the positive and negative halves of
$|n|\leq b_*(t)-C_3$ and give \eqref{eq:logarithmic-bilateral-region}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:diophantine-logarithmic-position}]
Apply Proposition~\ref{prop:r6-holder-spectral-correctors}
with $j=0,1$ at $E_*$. The critical-point identity gives
$\mu_V'(E_*)=1/c_*$, and hence
\eqref{eq:curved-bounded-corrections}.
Theorem~\ref{thm:bounded-corrections-logarithmic} and
Corollary~\ref{cor:bounded-corrections-two-directions} now apply. For the final assertion, a $C^m$ function
belongs to $C^{m-1,1}$, since its derivative of order $m-1$
has Lipschitz constant at most $\|V^{(m)}\|_\infty$.
Take $r=m-1$ and $\beta=1$.
\end{proof}

\subsection{Estimates for tilted passage durations}

Write $E=E_*$, $\mu=\mu_*$, $c=c_*$, and $\rho=3/(2\mu)$
throughout these proofs.
The following estimates retain the endpoint displacement in the
passage-density comparisons.

\begin{lemma}\label{lem:r6-small-drift-survival}
Let $Y_j$ be an ordered array of independent centred signed mixtures
of exponentials as in \eqref{eq:curved-array-mixtures}, with fixed
rate bounds $0<q_-\leq q_+<\infty$. Fix $A\geq0$. There are
$C_1\geq1$ and $C_2>0$, depending only on $A,q_-,q_+$, such that
\begin{equation}\label{eq:r6-small-drift-survival}
 \mathbb P\left(x+\sum_{j=1}^kY_j+
       \sum_{j=1}^k d_j+A\log(1+k/L)>0\text{ for }1\leq k\leq N\right)
 \leq C_2(1+x)\bigl((N+1)^{-1/2}+d\bigr)
\end{equation}
for $x\geq0$, $d\geq0$, $N\in\N$, $L\geq C_1$, and every deterministic
sequence with $0\leq d_j\leq d$.
\end{lemma}

\begin{proof}
Write $g(k)=A\log(1+k/L)$ and
$Z_k=x+\sum_{j=1}^k(Y_j+d_j)+g(k)$. Let
$\tau=\inf\{k\geq1:Z_k<0\}$ and $F_N=\mathbb P(\tau>N)$,
with $F_0=1$. The conditional mean overshoot below zero is uniformly
bounded. For an increment $H_j-\mathbb EH_j$, a downward overshoot
is at most $\mathbb EH_j\leq q_-^{-1}$. For an increment
$\mathbb EH_j-H_j$, the residual exponential tail in
\eqref{eq:curved-array-moments} gives the same conditional mean
bound at every nonnegative crossing threshold. The nonnegative
deterministic drift preserves these bounds. Stopping the centred sum at
$\tau\wedge N$ gives
\[
 \mathbb E[Z_N;\tau>N]
 \leq x+C_3+\sum_{j=1}^N
       \bigl(d_j+g(j)-g(j-1)\bigr)F_{j-1}.
\]
Split the event $\{\tau>N\}$ according to whether
$Z_N>\varepsilon\sqrt N$. On $Z_N\leq\varepsilon\sqrt N$,
condition on the first $\lfloor N/2\rfloor$ increments. This gives
\begin{equation}\label{eq:r6-drift-recursion}
 F_N\leq
 \frac{x+C_3+\sum_{j=1}^N
       (d_j+g(j)-g(j-1))F_{j-1}}{\varepsilon\sqrt N}
       +C_4\varepsilon F_{\lfloor N/2\rfloor}
 \quad\text{for }N\geq2.
\end{equation}
The density upper bound in Lemma~\ref{lem:curved-free-density}
applies to the remaining centred increments; deterministic drift
only translates their density.

We show first that
\begin{equation}\label{eq:r6-drift-short-survival}
 F_N\leq C_6(1+x)(N+1)^{-1/2}
 \quad\text{for }d\sqrt N\leq\varepsilon_0,
\end{equation}
where $C_6$ and $\varepsilon_0>0$ are fixed constants. If the
estimate holds for indices below $N$, then
\[
 \sum_{j=1}^N(d_j+g(j)-g(j-1))F_{j-1}
 \leq C_6(1+x)\left(2d\sqrt N+\frac{C_5A}{\sqrt L}\right).
\]
Here we used $\sum_{j=1}^Nj^{-1/2}\leq2\sqrt N$ and the
summability estimate \eqref{eq:curved-drift-smallness}. After
substitution into \eqref{eq:r6-drift-recursion} and multiplication
by $\sqrt{N+1}/(1+x)$, the terms involving $C_6$ are bounded by
\[
 C_6\left(\frac{4d\sqrt N}{\varepsilon}
      +\frac{2C_5A}{\varepsilon\sqrt L}
      +\sqrt2C_4\varepsilon\right).
\]
Choose $\varepsilon>0$ first, then $C_1$, and then
$\varepsilon_0>0$, so that the three respective terms in
parentheses are at most $1/8$ whenever
$d\sqrt N\leq\varepsilon_0$ and $L\geq C_1$. A sufficiently
large $C_6$ absorbs the term independent of $C_6$ and the cases
$N=0,1$. Induction proves \eqref{eq:r6-drift-short-survival}.

For $d=0$ this proves the lemma. If $0<d\leq\varepsilon_0/2$,
put $N_d=\lfloor\varepsilon_0^2/d^2\rfloor$. For $N>N_d$, the inclusion
$\{\tau>N\}\subset\{\tau>N_d\}$ and
\eqref{eq:r6-drift-short-survival} give
\[
 F_N\leq F_{N_d}\leq
 \frac{C_6(1+x)}{\sqrt{N_d+1}}
 \leq\frac{C_6}{\varepsilon_0}(1+x)d.
\]
For $d>\varepsilon_0/2$, the same conclusion with constant
$2/\varepsilon_0$ follows from $F_N\leq1$. Combining these
cases proves \eqref{eq:r6-small-drift-survival}.
\end{proof}

\begin{lemma}\label{lem:r6-curved-gaussian-upper}
Under \eqref{eq:curved-bounded-corrections}, the parameters
in \eqref{eq:curved-boundary-definition} can be chosen so that
there are constants $C_1,C_2>0$ and $t_2\geq1$ with
\begin{equation}\label{eq:r6-curved-gaussian-upper}
 W_\theta(t,n)\leq
 C_1(1+x)e^{-\mu x}
       \exp\left(-C_2\frac{x^2}{1+t+x}\right),
\end{equation}
for $t\geq t_2$, $\theta\in\T$, and $n\in\Z$ with $x=n-b(t)>0$.
The constants depend only on $V,\alpha,E_*$ and the
bound in \eqref{eq:curved-bounded-corrections}.
\end{lemma}

\begin{proof}
Let $C_3$ denote the fixed correction bound in
\eqref{eq:curved-bounded-corrections}. Let $q_-,q_+$ be fixed rate bounds for the independent passage
increments $Y_j=H_j-\mathbb EH_j$ in
Lemma~\ref{lem:curved-passage-mixture}. The argument also uses
their sign reversals. Put $\lambda_0=q_-/2$ and
$\psi_j(\lambda)=\log\mathbb E e^{\lambda Y_j}$
for $|\lambda|\leq\lambda_0$.
Exponential tilting preserves the mixture class after centring.
To verify this, write a signed increment as
$Y_j=\epsilon_j(H_j-m_j)$, where $m_j=\mathbb EH_j$
and $\epsilon_j\in\{-1,1\}$.
If $H_j$ has mixing law $\nu_j$ on $[q_-,q_+]$, its law after
tilting by $e^{\lambda Y_j}$ is a mixture with rates
$q-\epsilon_j\lambda$ and mixing measure proportional to
$\frac{q}{q-\epsilon_j\lambda}\,d\nu_j(q)$.
The normalizing factor is the integral of this measure. Thus every tilted, centred increment belongs to the same
class with rate bounds $q_-/2$ and $q_++q_-/2$.
In particular, for one fixed $C_4<\infty$,
\begin{equation}\label{eq:r6-tilt-bounds}
 0<\psi_j''(\lambda)\leq C_4,\qquad
 |\psi_j'(\lambda)|\leq C_4|\lambda|,\qquad
 \psi_j(\lambda)\leq\tfrac12C_4\lambda^2,
 \quad\text{for }|\lambda|\leq\lambda_0.
\end{equation}
Here $\psi_j(0)=\psi_j'(0)=0$, and
$\psi_j''(\lambda)$ is the variance under the tilted law.
For example $C_4=8q_-^{-2}$ suffices. Also
$\psi_j'(\lambda)\leq0$ for $\lambda\leq0$.

Choose $T$ in the curved boundary large enough to apply
Lemma~\ref{lem:r6-small-drift-survival} to this enlarged rate
class, with $A=\rho/c$ and $L=cT/2+y$ as in
\eqref{eq:curved-log-survival-parameters}. Fix a sufficiently
large $t$, a site $n>b(t)$, and put $N=n$ and $x=n-b(t)$.
Then $N\geq ct/2$. Let $T_j,D_j,R_j$ be the passage times,
their means, and their centred sums as in
\eqref{eq:curved-centred-passages}.

We bound the density of $T_N=s\leq t$ restricted to the exact
survival constraints. They imply the first-block condition
\eqref{eq:curved-left-relaxed-constraint} and, after reversing
the last increments, the logarithmic survival condition following
\eqref{eq:curved-log-survival-parameters}. Choose a parameter
$\lambda\in[-\lambda_0,0]$ and tilt all $N$ independent increments.
At the specified total centred sum $h=s-D_N$, the product of
their original densities is the product of their tilted densities
multiplied by
\begin{equation}\label{eq:r6-product-tilt-factor}
 \exp\left(-\lambda h+\sum_{j=1}^N\psi_j(\lambda)\right).
\end{equation}
Under the tilted law, write an increment as its centred part plus
$\psi_j'(\lambda)$. On the first block these deterministic
drifts are nonpositive. Dropping them relaxes the survival event,
so its integral is at most $C_5(1+x)N^{-1/2}$ by the zero-drift
survival bound. After reversing order and sign on the last block,
the deterministic drifts are nonnegative and at most
$C_4|\lambda|$. Lemma~\ref{lem:r6-small-drift-survival}
bounds that block's integral by
$C_5(N^{-1/2}+|\lambda|)$. The fixed starting height is the
constant in \eqref{eq:curved-log-survival-parameters}; it is
independent of $x,t,n,\theta$ and $s$. Finally, the tilted middle
block has density at most $C_5N^{-1/2}$ by
Lemma~\ref{lem:curved-free-density} for the enlarged rate class.

Integrating the two intermediate endpoints, just as in
\eqref{eq:curved-restricted-density-upper}, therefore bounds the
restricted first-visit density by
\begin{equation}\label{eq:r6-tilted-restricted-density}
 C_5(1+x)N^{-3/2}(1+|\lambda|\sqrt N)
 \exp\left(-\lambda(s-D_N)+\tfrac12C_4N\lambda^2\right),
\end{equation}
for $0<s\leq t$ and $-\lambda_0\leq\lambda\leq0$.
All three blocks have lengths comparable to $N$. Reversal acts on
products of the independent increment densities.

Write $L_t=\rho\log(1+t/T)$ and $B_0=y+2cC_3$, and put
$d=\frac{(x-L_t-B_0)_+}{c}$.
If $d>0$, the passage-mean bound gives
$t-D_N\leq-d$. Furthermore,
$N=ct+x-y-L_t$ shows $d\leq N/c$. Choose
$C_6\geq\max\{1,C_4,(c\lambda_0)^{-1}\}$ and set
$\lambda=-d/(C_6N)$; take $\lambda=0$ when $d=0$.
Then $|\lambda|\leq\lambda_0$, and for every $s\leq t$,
\[
 -\lambda(s-D_N)+\tfrac12C_4N\lambda^2
 \leq-\frac{d^2}{2C_6N}.
\]
The factor $1+d/(C_6\sqrt N)$ in
\eqref{eq:r6-tilted-restricted-density} is absorbed by half of
this Gaussian exponent. Consequently the restricted density is
at most
\begin{equation}\label{eq:r6-restricted-gaussian-density}
 C_5(1+x)N^{-3/2}\exp(-C_7d^2/N)
 \quad\text{for }0<s\leq t,
\end{equation}
with $C_7>0$ independent of all the stated variables.
After the first visit to zero, integrate the unrestricted return
kernel, whose integral is at most
$(E-\lambda_1(V))^{-1}$. The strong Markov property preserves
the bound \eqref{eq:r6-restricted-gaussian-density} for the
surviving row transition probability. Multiplying by the spectral
factor in \eqref{eq:curved-spectral-factor}, and using
$N\geq ct/2$, gives
\begin{equation}\label{eq:r6-curved-pre-gaussian}
 W_\theta(t,n)\leq C_5(1+x)e^{-\mu x}
                         \exp(-C_7d^2/N).
\end{equation}

To put this in the stated form, set $C_8=\max\{c,1\}$.
Since $N\leq ct+x\leq C_8(1+t+x)$ and
$(x-v)_+^2\geq x^2/2-v^2$ for $x,v\geq0$,
\[
 \frac{d^2}{N}
 \geq \frac{x^2/2-(L_t+B_0)^2}
                 {c^2C_8(1+t+x)}.
\]
The quantity $(L_t+B_0)^2/(1+t)$ is uniformly bounded for
$t\geq0$. Absorbing its contribution into the prefactor in
\eqref{eq:r6-curved-pre-gaussian} proves
\eqref{eq:r6-curved-gaussian-upper}.
\end{proof}

\begin{lemma}\label{lem:r6-tilted-killed-lower}
Let $H_1,\ldots,H_N$ be independent positive mixtures of
exponentials with rates in a fixed interval $[q_-,q_+]\subset(0,\infty)$.
Put $Y_j=H_j-\mathbb EH_j$, $D_N=\sum_{j=1}^N\mathbb EH_j$,
and let $K_N(x,y)$ be the density of $x+\sum_{j=1}^NY_j$ at
$y$, restricted to positivity at every integer step.
Fix $a>0$, $0<b_0<b_1<\infty$, and $\eta>0$.
There are $C_1,C_2>0$ and $N_0$ such that
\begin{equation}\label{eq:r6-tilted-killed-lower}
 K_N(x,y)\geq C_1(1+x)N^{-3/2}
                      \exp(-C_2x^2/N)
\end{equation}
for $N\geq N_0$, $x\geq a\sqrt N$,
$b_0\leq y\leq b_1$, and
\begin{equation}\label{eq:r6-tilted-killed-time-condition}
 D_N-x+y\geq\eta N.
\end{equation}
The constants are uniform over the ordered arrays with these rate
bounds.
\end{lemma}

\begin{proof}
Reverse the order and signs of the increments, as in
\eqref{eq:curved-kernel-reversal}. The resulting walk starts at
$y$, ends at $x$, and has increments
$Z_j=m_{N+1-j}-H_{N+1-j}$, where $m_j=\mathbb EH_j$.
For $\lambda\geq0$, define
$\psi_j(\lambda)=\log\mathbb E e^{\lambda Z_j}$.
Under this exponential tilt, the corresponding positive holding
time is again a mixture of exponentials, now with rates $q+\lambda$.
If $\nu$ is the mixing measure of this original holding time,
its tilted mixing measure is proportional to
$q(q+\lambda)^{-1}\,d\nu(q)$.
Write $m_j^\lambda$ for the mean of $H_j$ under this product tilt.
Then
\[
 \frac1{q_++\lambda}\leq m_j^\lambda
       \leq\frac1{q_-+\lambda},\qquad
 \psi_j'(\lambda)=m_{N+1-j}-m_{N+1-j}^\lambda
 \quad\text{for }1\leq j\leq N,\ \lambda\geq0.
\]

Choose $\Lambda=\max\{1,1/\eta\}$. On $0\leq\lambda\leq\Lambda$,
the variances of the tilted increments lie between two positive
constants $C_3,C_4$, depending only on $q_-,q_+,\eta$.
For example, one may use
$C_3=(q_++\Lambda)^{-2}$ and $C_4=2q_-^{-2}$.
Since $\psi_j'(0)=0$, it follows that
\begin{equation}\label{eq:r6-lower-tilt-drift-bounds}
 C_3\lambda\leq\psi_j'(\lambda)\leq C_4\lambda
 \quad\text{for }0\leq\lambda\leq\Lambda.
\end{equation}
Increase $N_0$ so that $x\geq a\sqrt N\geq2b_1$.
Then $x-y>0$. Set $s=D_N-x+y$. By the hypothesis,
$s\geq\eta N$, while $s<D_N$. The tilted total holding-time
mean is continuous and strictly decreasing in $\lambda$.
At $\lambda=0$ it equals $D_N$, and at $\lambda=\Lambda$ it
is at most $N/(q_-+\Lambda)\leq\eta N\leq s$.
There is therefore $\lambda\in(0,\Lambda]$ such that
\begin{equation}\label{eq:r6-lower-tilt-centering}
 \sum_{j=1}^N\psi_j'(\lambda)=x-y,
 \qquad
 \frac{x-y}{C_4N}\leq\lambda\leq\frac{x-y}{C_3N}.
\end{equation}

Under this tilted law, write $Z_j=\widetilde Z_j+d_j$,
where $d_j=\psi_j'(\lambda)>0$ and $\widetilde Z_j$ is centred.
The centred variables are signed mixtures of exponentials with
rates in the fixed interval $[q_-,q_++\Lambda]$. Put
$N_1=\lfloor N/2\rfloor$, $N_2=N-N_1$, and
$M_k=\sum_{j=1}^kd_j$. For $N\geq3$,
\[
 M_{N_1}\geq C_3N_1\lambda
 \geq\frac{C_3}{3C_4}(x-y)
 \geq\frac{C_3}{6C_4}x
 \geq\delta\sqrt N,
 \qquad \delta=\frac{C_3a}{6C_4}>0.
\]
All $M_k$ are nondecreasing, and $M_N=x-y$.

We construct a positive path under the tilted law. In the first
block require the centred position
$y+\sum_{j=1}^k\widetilde Z_j$ to remain positive and to end
at $r\in[\sqrt N,2\sqrt N]$. Since $M_k\geq0$, these
conditions ensure positivity of the actual tilted position on
that block. The boundary-to-interior estimate
\eqref{eq:curved-boundary-interior-lower}, applied to its fixed
enlarged rate class, gives an endpoint density at least $C_5/N$.

On the second block require the centred position to stay above
$-\delta\sqrt N/2$ and to end at $y$. Since
$M_k\geq\delta\sqrt N$ there, this also ensures positivity
of the actual position. After adding $\delta\sqrt N/2$,
both endpoints of this centred block lie between fixed positive
multiples of $\sqrt N$: its first endpoint is
$r+\delta\sqrt N/2$, and its last is
$y+\delta\sqrt N/2$. The interior estimate
\eqref{eq:curved-interior-lower} gives a density at least
$C_6/\sqrt N$, uniformly in $r$ in the indicated interval.
Since $M_N=x-y$, the actual terminal position is
$y+M_N=x$.
Integrating over the interval of possible $r$, of length
$\sqrt N$, shows that the killed density under the tilted
law is at least $C_7/N$.

At the specified total increment $x-y$, the change of measure
back to the original reversed array contributes
\[
 \exp\left(-\lambda(x-y)+\sum_{j=1}^N\psi_j(\lambda)\right).
\]
Jensen's inequality gives $\psi_j(\lambda)\geq0$, since the
original $Z_j$ are centred. By
\eqref{eq:r6-lower-tilt-centering}, this factor is at least
$\exp[-(x-y)^2/(C_3N)]\geq\exp[-x^2/(C_3N)]$.
Product reversal therefore gives
\[
 K_N(x,y)\geq C_7N^{-1}\exp[-x^2/(C_3N)].
\]
Finally, $(1+x)N^{-1/2}e^{-x^2/N}$ is bounded uniformly in
$N\geq1$ and $x\geq0$. Absorbing this bounded factor proves
\eqref{eq:r6-tilted-killed-lower}, after increasing its exponent
constant.
\end{proof}

\begin{lemma}\label{lem:r6-straight-gaussian-lower}
Use the straight Dirichlet solution $w_\theta$ and boundary
$\ell+ct$ from \eqref{eq:straight-boundary-definition}.
For each $M>0$, there are $C_1,C_2>0$ and $T_M\geq1$ such that
\begin{equation}\label{eq:r6-straight-gaussian-lower}
 w_\theta(t,n)\geq C_1(1+x)t^{-3/2}e^{-\mu x}
                          \exp(-C_2x^2/t)
\end{equation}
for $t\geq T_M$, $\theta\in\T$, $n\in\Z$, and
$\sqrt t\leq x=n-\ell-ct\leq Mt$.
The constants depend only on $M,V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections}.
\end{lemma}

\begin{proof}
Let $C_4$ be the correction bound used in
\eqref{eq:straight-boundary-definition}. Put $y_0=m_0-\ell=c(4C_4+4)$ and $N=n-m_0=ct+x-y_0$.
For sufficiently large $t$, $ct/2\leq N\leq(c+M)t$.
Let $T_j$ be the first hitting time of $n-j$ by the $Q_E$-chain
started at $n$, and put $D_j=\mathbb E_nT_j$ and $R_j=T_j-D_j$
for $0\leq j\leq N$.
As in the lower proof of Lemma~\ref{lem:straight-dirichlet-bounds},
set $X=x/c-2C_4-1$. Positivity of $X+R_j$ implies the exact
straight-boundary survival constraints. If the total passage
duration is $s\in[t-1,t]$, its terminal centred height is
\[
 Y_s=X+s-D_N
     =s-t+y_0/c-2C_4-1-(D_N-N/c)
     \in[2,4C_4+3].
\]
For $t$ sufficiently large, $X\geq x/(2c)$ and hence
$X\geq C_5\sqrt N$ for one fixed $C_5>0$.
Moreover,
\[
 D_N-X+Y_s=s\geq t/2
       \geq\frac{N}{2(c+M+1)}.
\]
Lemma~\ref{lem:r6-tilted-killed-lower} applies uniformly for
$s\in[t-1,t]$. It gives a restricted first-visit density at least
\[
 C_1(1+x)t^{-3/2}\exp(-C_2x^2/t).
\]
Here $X\leq x/c$ and $N\geq ct/2$ control the exponent, while
$1+X$ and $1+x$ are comparable on the stated range.
Requiring no jump between this visit and time $t$ has a fixed
positive probability, because the jump rates are uniformly
bounded. The decreasing row boundary preserves the admissibility
of $m_0$ during this final holding interval. Integration over
$s\in[t-1,t]$, followed by the lower spectral factor in
\eqref{eq:straight-spectral-factor}, proves
\eqref{eq:r6-straight-gaussian-lower}.
\end{proof}

\subsection{Pointwise bounds and small levels}

\begin{proof}[Upper and diffusive estimates in Proposition~\ref{prop:r6-leading-edge}]
We first retain the dependence on the initial sequence in the
upper comparison. Let $\ell,T,K,t_1$ and $b$ be the parameters
of Lemma~\ref{lem:curved-linear-bounds}, increasing $T$ as in
Lemma~\ref{lem:curved-initial-first-moment}. Define
\[
 f(m)=
 \begin{cases}
  0,&m\leq\ell,\\
  1,&m=0,\\
  u_0(m),&m>\ell,\ m\ne0.
 \end{cases}
 \quad\text{for }m\in\Z.
\]
Since $\ell<0$, this definition gives $f(0)=1$, and
$M_{*,1}(f)\leq1+M_{*,1}(u_0)$. The proof of
Lemma~\ref{lem:curved-initial-first-moment}, specifically
\eqref{eq:curved-initial-near-sum} and
\eqref{eq:curved-initial-far-sum}, gives constants $C_3,t_1$
depending only on $V,\alpha,E_*$ and the bound in
\eqref{eq:curved-bounded-corrections}, such that
\begin{equation}\label{eq:r6-linear-data-dependence}
 W_{f,\theta}(s,n)\leq C_3M_{*,1}(f)(1+x)e^{-\mu x}
 \quad\text{for }s\geq t_1,\ \theta\in\T,\ n\in\Z,\ x=n-b(s)>0.
\end{equation}
Those two estimates are linear in the displayed moment; their time
thresholds are independent of $f$. Positivity and $f(0)=1$ also give
$W_{f,\theta}\geq W_\theta$, so the strip lower bound in
\eqref{eq:curved-linear-strip-lower} has the fixed constant $C_{34}$.

Choose $t_0\geq t_1$ with $b(t_0)+K>\ell$ and put
$A_0\geq\max\{C_{34}^{-1},e^{2t_0}\}$. Cap
$A_0W_{f,\theta}(s,n)$ at one for $n>b(s)+K$ and prescribe
the value one for $n\leq b(s)+K$. The strip bound makes the
two formulas agree near every time at which $b(s)+K$ is an integer. On an
uncapped site, every neighbouring prescribed value is at most the
corresponding value of $A_0W_{f,\theta}$; the nonlinear residual
is therefore nonnegative. At a capped site the same conclusion
follows because its value is one and its neighbours are at most one.
The function is continuous across all site changes and satisfies
the supersolution inequality almost everywhere.

For $n>b(t_0)+K$, the path with no jump survives up to $t_0$,
and hence
\[
 W_{f,\theta}(t_0,n)\geq
 e^{(a_\theta(n)-2)t_0}f(n)\geq e^{-2t_0}u_0(n).
\]
The prescribed value one orders the remaining initial values.
Comparison therefore bounds $u(t,n;\theta)$ by this capped
function at time $t+t_0$.

Put $d(t)=b(t+t_0)-b_*(t)$. The identity
\[
 d(t)=\ell+ct_0+
 \rho\log\frac{T(1+t)}{T+t+t_0}
\]
shows that $C_4:=\sup_{t\geq0}|d(t)|<\infty$, with $C_4$
depending only on $V,\alpha,E_*$, the bound in
\eqref{eq:curved-bounded-corrections}, and the fixed choices of
$\ell,T,t_0$.
If $z=n-b_*(t)\geq0$ and $n>b(t+t_0)+K$, then
$x=z-d(t)>0$, so
\[
 (1+x)e^{-\mu x}\leq (1+C_4)e^{\mu C_4}(1+z)e^{-\mu z}.
\]
In the complementary case $0\leq z\leq C_4+K$, the same upper
bound follows from $u\leq1$ after increasing the constant.
Together with \eqref{eq:r6-linear-data-dependence}, this proves
\eqref{eq:r6-leading-upper} for every $t\geq0$.

We next prove the lower bound, including the range needed for it.
Fix $A>0$, $m\in\Z$, and $0<a\leq u_0(m)$, and let
$\sigma=2A+1$. The straight Dirichlet construction in
Lemma~\ref{lem:straight-dirichlet-bounds}, followed by nonlinear
comparison from the datum $a\mathbf1_{\{m\}}$, supplies
$\ell_0\in\R$, $C_5>0$ and $T_0\geq1$ such that
\begin{equation}\label{eq:r6-diffusive-boundary-input}
 u(t,\lceil B(t)\rceil;\theta)
 \geq C_5t^{-1}e^{-\mu\sigma\sqrt t},\qquad
 B(t)=\ell_0+ct+\sigma\sqrt t,
 \quad\text{for }t\geq T_0,
\end{equation}
uniformly in $\theta$. These constants depend only on $A$, the
pair $(m,a)$, $V,\alpha,E_*$, and the bound in
\eqref{eq:curved-bounded-corrections}. Define
$J(t)=\lfloor B(t)\rfloor$. Heat comparison over one unit of
time implies, with a possibly smaller $C_6>0$,
\begin{equation}\label{eq:r6-boundary-strip-input}
 u(t,n;\theta)\geq C_6t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T_0+1,\ |n-B(t)|\leq2.
\end{equation}
Indeed, $B(t)-B(t-1)\leq c+\sigma$ for $t\geq2$, so
the required values of the strictly positive heat kernel
$p_\Delta(1,n-\lceil B(t-1)\rceil)$ range over a fixed finite
set of integers. The factors $(t-1)^{-1}$ and
$e^{-\mu\sigma\sqrt{t-1}}$ are bounded below by their values
with $t$ in place of $t-1$.

Take $\kappa=1/2$. Heat comparison from the initial sequence
$a\mathbf1_{\{m\}}$ and Lemma~\ref{lem:uniform-amplification}
give a time $T\geq T_0+1$
such that $u(t,0;\theta)\geq\kappa$ for $t\geq T$,
uniformly in phase. Increase $T$ so that $J(t)\geq1$ and
$\ell_0+\sigma\sqrt t\geq2$ for $t\geq T$.
Let $U_\theta$ be the entire solution in
Proposition~\ref{thm:critical-front-polynomial-tail}, and, for
$H\geq0$, put
\[
 \tau(t)=t-\frac{3}{2E}\log(1+t)-H,\qquad
 v_\theta(t,n)=\kappa U_\theta(\tau(t),n)
 \quad\text{for }t\geq T,\ n\in\Z,\ \theta\in\T.
\]
Its residual is
\begin{equation}\label{eq:r6-delayed-front-residual}
 \partial_tv_\theta-\Delta v_\theta
       -a_\theta v_\theta(1-v_\theta)
 =-\frac{3\kappa}{2E(1+t)}
       \partial_tU_\theta(\tau(t),n)
  -a_\theta\kappa(1-\kappa)U_\theta(\tau(t),n)^2\leq0.
\end{equation}
Here we use the time monotonicity of $U_\theta$. At $n=0$,
$v_\theta\leq\kappa\leq u$. If $|n-B(t)|\leq2$, then
\[
 n-c\tau(t)=\ell_0+n-B(t)+\sigma\sqrt t
                +\rho\log(1+t)+cH\geq0.
\]
The front upper estimate consequently gives
\begin{equation}\label{eq:r6-delayed-front-boundary}
 v_\theta(t,n)\leq C_7(1+H)e^{-EH}
                   t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T,\ |n-B(t)|\leq2,
\end{equation}
where $C_7$ is independent of $H\geq0$. The linear factor in
the front bound is at most $C_7(1+H)\sqrt t$, and its exponential
factor contributes $(1+t)^{-3/2}e^{-EH}$.
Choose $H\geq1/E$ so that the coefficient in
\eqref{eq:r6-delayed-front-boundary} is at most $C_6$.

At time $T$, heat comparison bounds $u(T,n;\theta)$ below by
$a p_\Delta(T,n-m)>0$ on the finite set $0\leq n\leq J(T)$.
The front upper estimate gives $v_\theta(T,n)\to0$ uniformly
in phase on this set as $H\to\infty$. Increase $H$ to order
these initial values. This preserves the boundary order because
$(1+H)e^{-EH}$ is decreasing for $H\geq1/E$.
Comparison now yields
\begin{equation}\label{eq:r6-full-interval-comparison}
 u(t,n;\theta)\geq\kappa U_\theta(\tau(t),n)
 \quad\text{for }t\geq T,\ 0\leq n\leq J(t),\ \theta\in\T.
\end{equation}
To justify \eqref{eq:r6-full-interval-comparison}, compare first
on each interval of times where $J$ is constant. At an increase
of $J$, the entering site lies
in $|n-B(t)|\leq2$ and is ordered by
\eqref{eq:r6-boundary-strip-input} and
\eqref{eq:r6-delayed-front-boundary}. There are finitely many
such increases on a bounded time interval, which proves the
displayed comparison for every $t\geq T$.

For $0\leq z=n-b_*(t)\leq A\sqrt{1+t}$ and sufficiently
large $t$, one has $0\leq n\leq B(t)$. This follows from
\[
 B(t)-\bigl(b_*(t)+A\sqrt{1+t}\bigr)
 =\ell_0+\rho\log(1+t)+\sigma\sqrt t-A\sqrt{1+t}
 \to\infty.
\]
Thus \eqref{eq:r6-full-interval-comparison} applies. Since
$n-c\tau(t)=z+cH\geq0$, the front lower estimate gives
\[
 u(t,n;\theta)\geq
 \kappa C_9^{-1}(1+z+cH)e^{-\mu(z+cH)}
 \geq\kappa C_9^{-1}e^{-EH}(1+z)e^{-\mu z}.
\]
This proves \eqref{eq:r6-leading-lower} with lower constant
$\kappa C_9^{-1}e^{-EH}$ and a sufficiently large $T_A$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-small-level-position-part}]
Write $L=\log(1/\eta)$ and put $r=\ell_\eta$. Then
$r=(L+\log(1+L))/\mu$ and $e^{-\mu r}=\eta/(1+L)$.
Let $C_2$ be the coefficient multiplying $(1+z)e^{-\mu z}$
in \eqref{eq:r6-leading-upper}. Choose $C_3>0$ such that
$C_3>\max\{0,1/\mu-1\}$ and
\[
 C_2e^{-\mu C_3}(1+C_3+2/\mu)<1.
\]
Since $r\leq2L/\mu$, the global upper bound gives
$u(t,n;\theta)<\eta$ whenever $z=n-b_*(t)\geq r+C_3$.
Indeed, $(1+z)e^{-\mu z}$ decreases on this range, and at
$z=r+C_3$ its ratio to $\eta$ is at most
$e^{-\mu C_3}(1+C_3+2/\mu)$. This proves the upper
position estimate and finiteness of the rightmost site.

Apply \eqref{eq:r6-leading-lower} with $A'=2A/\mu+1$ and
denote its lower constant by $C_4$. Choose $C_5>0$ so that
$C_4e^{\mu C_5}/(4\mu)\geq1$, and set
$C_6=\max\{1,2\mu(C_5+1)\}$. If $L\geq C_6$, let $n=\lfloor b_*(t)+r-C_5\rfloor$. Then $z=n-b_*(t)\geq r-C_5-1\geq r/2\geq0$, while
$z\leq r\leq2A\sqrt{1+t}/\mu<A'\sqrt{1+t}$.
Consequently
\[
 \frac{u(t,n;\theta)}\eta
 \geq C_4e^{\mu C_5}\frac{1+z}{1+L}
 \geq\frac{C_4e^{\mu C_5}}{4\mu}\geq1.
\]
We used $r\geq L/\mu$ and $L\geq1$ in the second inequality.
It follows that $X_\eta^+(t;\theta)\geq b_*(t)+r-C_5-1$.

When $L<C_6$ and $\eta\leq1-\delta$, the level lies in a
fixed compact subinterval of $(0,1)$. The lower position bound
of Theorem~\ref{thm:bounded-corrections-logarithmic} is uniform
on that interval, and $r\leq(C_6+\log(1+C_6))/\mu$ is bounded.
It therefore gives the same conclusion after increasing the
constant and the time threshold. These two cases also prove
that the level sets are nonempty throughout the stated range.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:r6-leading-gaussian-upper}]
Use the curved Dirichlet evolution from
Lemma~\ref{lem:r6-curved-gaussian-upper}, retaining its strip
lower bound from Lemma~\ref{lem:curved-linear-bounds}. Cap a
fixed multiple of $W_\theta$ at one and prescribe one to the left
of $b(s)+K$, as in \eqref{eq:curved-capped-supersolution}.
Choose $t_0\geq\max\{t_1,t_2\}$ with $b(t_0)+K\geq J$. The initial
sequence is then dominated by the capped function at time $t_0$,
so comparison gives the bound at time $s=t+t_0$.

As in the proof of Proposition~\ref{prop:r6-leading-edge},
$d(t)=b(t+t_0)-b_*(t)$ is bounded, say $|d(t)|\leq C_3$.
At an uncapped site write $x=n-b(t+t_0)=z-d(t)>K$.
Since $|x-z|\leq C_3$, the polynomial and exponential factors satisfy
\[
 (1+x)e^{-\mu x}\leq(1+C_3)e^{\mu C_3}(1+z)e^{-\mu z}.
\]
For $R\geq1$ and $r\geq0$, put $F(R,r)=r^2/(R+r)$.
Direct differentiation gives
\[
 0\leq\partial_rF(R,r)
       =1-\frac{R^2}{(R+r)^2}\leq1,\qquad
 -1\leq\partial_RF(R,r)
       =-\frac{r^2}{(R+r)^2}\leq0.
\]
Hence
\[
 \frac{x^2}{1+t+t_0+x}
 \geq\frac{z^2}{1+t+z}-C_3-t_0.
\]
This converts the Gaussian factor while preserving $C_2$;
only the multiplicative constant changes. In the remaining region
$0\leq z\leq C_3+K$, the bound follows from $u\leq1$ and
the positive lower bound for the right-hand side of
\eqref{eq:r6-leading-gaussian-upper} on this bounded interval.
This proves \eqref{eq:r6-leading-gaussian-upper}.

Finally, $z_j^2/(1+t_j+z_j)\to\infty$: if $z_j\leq1+t_j$,
it is at least $z_j^2/[2(1+t_j)]$, while if $z_j>1+t_j$,
it is at least $z_j/2$. Dividing
\eqref{eq:r6-leading-gaussian-upper} by
$(1+z_j)e^{-\mu z_j}$ proves
\eqref{eq:r6-beyond-diffusive-ratio}. 
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:r6-leading-gaussian-lower}]
Let $C_6$ be the fixed correction bound in
\eqref{eq:curved-bounded-corrections}. Fix a pair $(m,a)$ with
$m\in\Z$ and $0<a\leq u_0(m)$. Take $m_0=m$ in the straight
Dirichlet construction, and write $\ell=m-c(4C_6+4)$.
The nonlinear comparison \eqref{eq:straight-nonlinear-comparison}
gives $u\geq C_5 w_\theta$ everywhere, with $C_5>0$ independent
of time and phase. 

For $z=n-b_*(t)$, the straight-boundary distance is
\[
 x=n-\ell-ct=z-\rho\log(1+t)-\ell.
\]
Increase the time threshold so that
$\rho\log(1+t)+|\ell|\leq\sqrt t$. If
$2\sqrt t\leq z\leq Mt$, then
$z/2\leq x\leq3z/2$, and
$\sqrt t\leq x\leq(2M+1)t$.
Apply Lemma~\ref{lem:r6-straight-gaussian-lower} with the fixed
parameter $2M+1$. Since
\[
 e^{-\mu x}=e^{\mu\ell}(1+t)^{3/2}e^{-\mu z},
\]
the factors of order $t^{3/2}$ cancel. Also
$x^2/t\leq(9/2)z^2/(1+t)$ for $t\geq1$.
This proves \eqref{eq:r6-leading-gaussian-lower} on
$2\sqrt t\leq z\leq Mt$, with an exponent constant independent
of $(m,a)$.

For $0\leq z\leq2\sqrt t$, use
\eqref{eq:r6-leading-lower} with $A=2$. Multiplying its lower
bound by $e^{-C_2z^2/(1+t)}\leq1$ only decreases the right-hand
side. Taking the smaller lower constant and the larger time
threshold proves the proposition on its full stated range.
Finally, $1+t+z\leq(1+M)(1+t)$ when $z\leq Mt$, so the
Gaussian upper bound implies
\eqref{eq:r6-leading-two-gaussians}.
\end{proof}

\begin{proposition}\label{prop:r6-moderate-upper}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}. Let $u_0:\Z\to[0,1]$
be nonzero and satisfy $u_0(n)=0$ for $n\geq J$, where
$J\in\Z$. Let $u$ solve \eqref{eq:weak-kpp-equation} under the weak KPP conditions
\eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
For every sequence $t_j\to\infty$ and $n_j\in\Z$ such that
$z_j=n_j-b_*(t_j)>0$, $z_j/\sqrt{t_j}\to\infty$, and
$z_j/t_j\to0$, one has
\begin{equation}\label{eq:r6-moderate-upper}
 \limsup_{j\to\infty}\frac{t_j}{z_j^2}
 \log\left(\sup_{\theta\in\T}
 \frac{u(t_j,n_j;\theta)}{(1+z_j)e^{-\mu_*z_j}}\right)
 \leq-\frac{1}{2c_*^3[-\mu_V''(E_*)]}.
\end{equation}
\end{proposition}

\begin{proof}
We retain the exact cumulant in the change of measure used in
Lemma~\ref{lem:r6-curved-gaussian-upper}. Write
$E=E_*$, $\mu=\mu_*$, $c=c_*$ and $\rho=3/(2\mu)$.
Let $C_9$ be the fixed bound in \eqref{eq:curved-bounded-corrections}.
Let $q_-,q_+$ be the rate bounds for the independent passage
durations $H_k$ in Lemma~\ref{lem:curved-passage-mixture}, and put
$Y_k=H_k-\mathbb E H_k$ and
$\psi_k(h)=\log\mathbb E e^{hY_k}$ for $|h|\leq q_-/2$.
For the parameters $y,T$ in \eqref{eq:curved-boundary-definition},
set $B_0=y+2cC_9$. For the curved evolution $W_\theta$, put $N=n$,
$x=n-b(t)$ and $D_N=\mathbb E T_N$, with the notation of
\eqref{eq:curved-centred-passages}. Define
\[
 A_N(\theta)=\sum_{k=1}^N\psi_k''(0)
       =-\partial_E^2S_E(N;\theta),
 \qquad a=-\mu_V''(E_*)>0
 \quad\text{for }N\in\N,\ \theta\in\T.
\]
By \eqref{eq:cumulant-averages},
$A_N(\theta)/N\to a$ uniformly in $\theta$. The exponential
mixture representation gives a common exponential moment bound
on the enlarged rate class used in
\eqref{eq:r6-tilt-bounds}. Differentiation under the integral
therefore gives constants $C_1,C_2>0$ such that
\begin{equation}\label{eq:r6-exact-cumulant-upper}
 \left|\sum_{k=1}^N\psi_k(h)-\frac12 A_N(\theta)h^2\right|
 \leq C_1N|h|^3,
 \qquad C_2^{-1}N\leq A_N(\theta)\leq C_2N
 \quad\text{for }|h|\leq q_-/4.
\end{equation}
Here the bounds are uniform in $N\geq1$ and $\theta\in\T$;
the lower variance bound follows from the same mixture
representation.

Before replacing the product tilt factor by a quadratic bound,
the three-block argument in
\eqref{eq:r6-product-tilt-factor}--\eqref{eq:r6-tilted-restricted-density}
gives the restricted first-visit density at time $s$ at most
\begin{equation}\label{eq:r6-exact-tilted-density}
 C_3(1+x)N^{-3/2}(1+|h|\sqrt N)
 \exp\left(-h(s-D_N)+\sum_{k=1}^N\psi_k(h)\right),
\end{equation}
for $0<s\leq t$ and $-q_-/4\leq h\leq0$.
Indeed, its first survival factor is bounded by
$C_4(1+x)N^{-1/2}$, its reversed last factor by
$C_4(N^{-1/2}+|h|)$, and its middle density by
$C_4N^{-1/2}$. All constants are uniform for $-q_-/4\leq h\leq0$.

Consider a sequence with $x/\sqrt t\to\infty$ and $x/t\to0$.
As in the proof of Lemma~\ref{lem:r6-curved-gaussian-upper}, set
\[
 d=\frac{x-\rho\log(1+t/T)-B_0}{c},
 \qquad h=-\frac{d}{A_N(\theta)}.
\]
For all sufficiently large indices, uniformly in $\theta$,
$d>0$, $s-D_N\leq-d$ for $s\leq t$, and
$h\in[-q_-/4,0]$. Moreover, $d\sim x/c$, $N\sim ct$, and
$|h|\leq C_5d/N$. In view of
\eqref{eq:r6-exact-cumulant-upper}, the exponent in
\eqref{eq:r6-exact-tilted-density} is consequently at most
\[
 -\frac{d^2}{2A_N(\theta)}+C_6\frac{d^3}{N^2}.
\]
The return-kernel integral is bounded by
$(E-\lambda_1(V))^{-1}$, as in
\eqref{eq:r6-restricted-gaussian-density}. Multiplication by
the spectral factor \eqref{eq:curved-spectral-factor}, followed
by $N\sim ct$, therefore yields
\begin{equation}\label{eq:r6-moderate-curved-bound}
 \frac{W_\theta(t,n)}{(1+x)e^{-\mu x}}
 \leq C_7\left(1+\frac d{\sqrt N}\right)
 \exp\left(-\frac{d^2}{2A_N(\theta)}
                       +C_6\frac{d^3}{N^2}\right)
\end{equation}
along every such sequence, uniformly in $\theta$.

By $x^2/t\to\infty$ and $x/t\to0$, respectively,
\[
 \frac{t}{x^2}\log\left[C_7\left(1+\frac d{\sqrt N}\right)\right]
 \longrightarrow0,
 \qquad \frac{t}{x^2}\frac{d^3}{N^2}\longrightarrow0.
\]
Also, \eqref{eq:cumulant-averages} gives
$td^2/[2x^2A_N(\theta)]\to1/(2c^3a)$ uniformly in phase.
Taking logarithms in \eqref{eq:r6-moderate-curved-bound}
proves the asserted coefficient for $W_\theta$.

Finally, the capped comparison in
Proposition~\ref{prop:r6-leading-gaussian-upper} gives
$u(t,n;\theta)\leq C_8W_\theta(t+t_0,n)$ whenever
$n>b(t+t_0)+K$. Its residual is nonnegative under the weak KPP
upper bound $f(\vartheta,s)\leq V(\vartheta)s$, so this comparison
also applies to the stated general reaction. The time $t_0$ is
fixed, and $b(t+t_0)-b_*(t)$ is bounded. Thus, along the sequence
in the statement, $x=z_j+O(1)$ and $t+t_0\sim t_j$.
The logarithm of the ratio between
$(1+x)e^{-\mu x}$ and $(1+z_j)e^{-\mu z_j}$ is bounded.
These observations transfer the preceding limit to
\eqref{eq:r6-moderate-upper}.
\end{proof}

Put
\begin{equation}\label{eq:r6-critical-variance}
 \mathsf v_*=-\mu_V''(E_*)>0.
\end{equation}

\begin{proposition}\label{prop:r6-moderate-leading-lower}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}. Let $u$ solve
\eqref{eq:main} from a nonzero sequence $u_0:\Z\to[0,1]$.
For every sequence $t_k\to\infty$, $n_k\in\Z$ satisfying
\eqref{eq:r6-moderate-window},
\begin{equation}\label{eq:r6-moderate-leading-lower}
 \liminf_{k\to\infty}\inf_{\theta\in\T}
 \frac{t_k}{z_k^2}
 \log\left(\frac{u(t_k,n_k;\theta)}
                  {(1+z_k)e^{-\mu_*z_k}}\right)
 \geq-\frac1{2c_*^3\mathsf v_*}.
\end{equation}
\end{proposition}

\begin{proof}
Write $E=E_*$, $\mu=\mu_*$, $c=c_*$, and $\rho=3/(2\mu)$.
Let $C_2$ be the fixed correction bound in
\eqref{eq:curved-bounded-corrections}. Fix a site $m\in\Z$ with
$a=u_0(m)>0$. Heat comparison with the initial sequence
$a\mathbf1_{\{m\}}$ gives strict positivity of $u$ for positive times.
Use the straight Dirichlet solution $w_\theta$ with initial
value $\mathbf1_{\{m\}}$, and put
$\ell=m-c(4C_2+4)$ as in
\eqref{eq:straight-boundary-definition}.
Lemma~\ref{lem:straight-dirichlet-bounds} gives
\begin{equation}\label{eq:r6-moderate-nonlinear-comparison}
 u(t,n;\theta)\geq C_1 w_\theta(t,n)
 \quad\text{for }t\geq0,\ n\in\Z,\ \theta\in\T,
\end{equation}
where $C_1>0$. 

Suppress $k$ temporarily, and let $(t,n,z)=(t_k,n_k,z_k)$.
Put
\[
 x=n-\ell-ct=z-\rho\log(1+t)-\ell,\qquad
 N=n-m=ct-\rho\log(1+t)+z-m.
\]
The assumptions imply $N/t\to c$, $x/\sqrt t\to\infty$,
and $x/t\to0$.
Let $H_1,\ldots,H_N$ be the successive downward passage
durations from $n$ to $m$, let
$D_N=\sum_{j=1}^N\mathbb EH_j$, and put
$A_N=\sum_{j=1}^N\operatorname{Var}(H_j)$.
The passage laws are mixtures of exponentials with fixed positive
rate bounds, independent of the starting site and phase. The bound for $P_{E_*}(n;\theta)-n/c$ in
\eqref{eq:curved-bounded-corrections} and the variance average
\eqref{eq:cumulant-averages} give
\begin{equation}\label{eq:r6-moderate-clock-variance}
 |D_N-N/c|\leq2C_2,\qquad
 \frac{A_N}{N}\to\mathsf v_*
 \quad\text{uniformly in }\theta.
\end{equation}
The positivity of $\mathsf v_*$ also follows from the uniform
positive variance lower bound for these passage laws.

At a specified total passage duration $s\in[t-1,t]$, take
\[
 X=x/c-2C_2-1,\qquad Y=X+s-D_N.
\]
The straight-boundary calculation
\eqref{eq:straight-lower-terminal-height} gives
$2\leq Y\leq4C_2+3$. Positivity of the centred passage walk
starting at $X$ implies the exact straight-boundary constraints.
Moreover, $X/\sqrt N\to\infty$ and
\begin{equation}\label{eq:r6-moderate-target-displacement}
 d:=X-Y=D_N-s
    =\frac zc+O(\log(1+t)+|m|+1)>0
\end{equation}
for large $k$, uniformly in $\theta$ and $s\in[t-1,t]$.
In particular $d/N\to0$ uniformly over these variables.

Reverse the order and signs of the centred passage increments.
The reversed array starts at $Y$ and ends at $X$, and has increments
$Z_j=\mathbb EH_{N+1-j}-H_{N+1-j}$.
For $0\leq\lambda\leq1$, set
\[
 \psi_j(\lambda)=\log\mathbb E e^{\lambda Z_j},\qquad
 \Psi_N(\lambda)=\sum_{j=1}^N\psi_j(\lambda).
\]
Tilting by $e^{\lambda Z_j}$ changes the corresponding positive
holding time into an exponential mixture with rates $q+\lambda$.
After centring, these laws all belong to one fixed rate class.
Thus there are $C_3,C_4,C_5>0$, independent of $N$ and the phase, such that
\begin{equation}\label{eq:r6-moderate-cumulant-bounds}
 C_3\leq\psi_j''(\lambda)\leq C_4,
 \qquad |\psi_j'''(\lambda)|\leq C_5
 \quad\text{for }1\leq j\leq N,\ 0\leq\lambda\leq1.
\end{equation}
The second derivative is the tilted variance; the third is the
tilted third centred moment, bounded by the uniform third absolute
moment of these exponential mixtures. Since
$\psi_j(0)=\psi_j'(0)=0$, the expansions are
\begin{equation}\label{eq:r6-moderate-cumulant-expansions}
 \Psi_N(\lambda)=\tfrac12A_N\lambda^2+O(N\lambda^3),\qquad
 \Psi_N'(\lambda)=A_N\lambda+O(N\lambda^2),
\end{equation}
with uniform remainder constants.

For all sufficiently large $k$, $0<d<C_3N$.
There is a unique $\lambda\in(0,1)$ such that
$\Psi_N'(\lambda)=d$. The variance bounds imply
$d/(C_4N)\leq\lambda\leq d/(C_3N)$, and hence $\lambda\to0$
uniformly in phase and terminal duration. The expansions give
\begin{equation}\label{eq:r6-moderate-tilt-cost}
 \lambda=\frac d{A_N}+O(d^2/N^2),\qquad
 -\lambda d+\Psi_N(\lambda)
       =-\frac{d^2}{2A_N}+O(d^3/N^2).
\end{equation}

We verify that the killed density under this tilt is bounded
below by $C_6/N$, with $C_6>0$ independent of $k,\theta,s$.
Under the tilted law write
$Z_j=\widetilde Z_j+d_j$, where
$d_j=\psi_j'(\lambda)\in[C_3\lambda,C_4\lambda]$ and the
$\widetilde Z_j$ are centred. Let
$N_1=\lfloor N/2\rfloor$ and $M_j=\sum_{i=1}^jd_i$.
For all sufficiently large $k$, $X\geq\sqrt N$ and
$X-Y\geq X/2$. Therefore
\begin{equation}\label{eq:r6-moderate-first-half-drift}
 M_{N_1}\geq\frac{C_3}{3C_4}d
       \geq\frac{C_3}{6C_4}X
       \geq\delta\sqrt N,
 \qquad \delta=\frac{C_3}{6C_4}>0.
\end{equation}
The accumulated drift is bounded below on the diffusive scale
uniformly as $\lambda\to0$.

On the first block, require the centred position starting at $Y$
to remain positive and to end at $r\in[\sqrt N,2\sqrt N]$.
Its endpoint density is at least $C_7/N$ by
\eqref{eq:curved-boundary-interior-lower}, uniformly over the
fixed tilted rate class. The actual tilted position is positive
there because $M_j\geq0$.
On the second block, require the centred position to stay above
$-\delta\sqrt N/2$ and to end at $Y$. By
\eqref{eq:r6-moderate-first-half-drift}, the actual tilted
position remains positive as well. After shifting this flat barrier
to zero, the two endpoints lie between fixed positive multiples
of $\sqrt N$. Equation~\eqref{eq:curved-interior-lower} bounds this
second-block density below by $C_8/\sqrt N$.
Because $M_N=d=X-Y$, the centred terminal position $Y$ corresponds
exactly to the actual terminal position $X$.
Integration over the interval of possible $r$, of length
$\sqrt N$, proves the asserted bound $C_6/N$.
This construction uses one fixed negative centred barrier on the
second block; its constants are uniform for $X/\sqrt N\geq1$.

The density of the original reversed increments at this specified
endpoint is the tilted density multiplied by
$\exp[-\lambda d+\Psi_N(\lambda)]$.
By product reversal and \eqref{eq:r6-moderate-tilt-cost}, the
restricted first-visit density is therefore at least
\begin{equation}\label{eq:r6-moderate-passage-density}
 \frac{C_6}{N}
 \exp\left(-\frac{d^2}{2A_N}-C_5\frac{d^3}{N^2}\right)
 \quad\text{for }s\in[t-1,t].
\end{equation}
All bounds are uniform in the phase and in this terminal interval.

Equations \eqref{eq:r6-moderate-clock-variance} and
\eqref{eq:r6-moderate-target-displacement} imply
\begin{equation}\label{eq:r6-moderate-cost-limit}
 \frac{t}{z^2}\frac{d^2}{2A_N}
       \to\frac1{2c^3\mathsf v_*},\qquad
 \frac{t}{z^2}\frac{d^3}{N^2}\to0,
\end{equation}
uniformly in $\theta$ and $s\in[t-1,t]$.
For the first limit, $d/z\to1/c$, $N/t\to c$, and
$A_N/N\to\mathsf v_*$; for the second, the expression is
$O(z/t)$. The error $O(\log(1+t))$ in $d$ is negligible
because $z/\sqrt t\to\infty$.

After the first visit at a time $s\in[t-1,t]$, require no jump
until time $t$.
This event has probability bounded below by a positive constant.
For $s\leq r\leq t$, the boundary satisfies
$\ell+c(t-r)\leq\ell+c<m$, so the path remains above it. Integrating \eqref{eq:r6-moderate-passage-density}
over $[t-1,t]$ and multiplying by the spectral factor gives,
for every $\varepsilon>0$ and all sufficiently large $k$,
\[
 w_\theta(t,n)\geq C_9\sqrt t\,e^{-\mu z}
 \exp\left[-\left(\frac1{2c^3\mathsf v_*}+\varepsilon\right)
                                      \frac{z^2}{t}\right].
\]
Indeed, the spectral factor is bounded below by a fixed positive
multiple of $e^{-\mu x}
 =e^{\mu\ell}(1+t)^{3/2}e^{-\mu z}$, and $N/t\to c$.
The constant may depend on the fixed pair $(m,a)$.
Combine this bound with \eqref{eq:r6-moderate-nonlinear-comparison}.
The remaining prefactor has vanishing normalized logarithm:
\[
 \frac{t}{z^2}\log\frac{C_1 C_9\sqrt t}{1+z}
 =\frac{\log(C_1 C_9)-\log((1+z)/\sqrt t)}{z^2/t}
 \to0,
\]
since $z/\sqrt t\to\infty$.
Taking the infimum over the phase, the lower limit in $k$, and
then $\varepsilon\downarrow0$ proves
\eqref{eq:r6-moderate-leading-lower}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-exact-moderate-leading-edge}]
Strict heat comparison gives $u(t,n;\theta)>0$ for $t>0$.
For the sequence in the statement, set
\[
 a_k(\theta)=\frac{t_k}{z_k^2}
 \log\left(\frac{u(t_k,n_k;\theta)}
                  {(1+z_k)e^{-\mu_*z_k}}\right),\qquad
 C_1=\frac1{2c_*^3[-\mu_V''(E_*)]}.
\]
The logarithm is increasing and $t_k/z_k^2>0$, so
Proposition~\ref{prop:r6-moderate-upper} gives
$\limsup_{k\to\infty}\sup_{\theta\in\T}a_k(\theta)\leq-C_1$.
Proposition~\ref{prop:r6-moderate-leading-lower} gives
$\liminf_{k\to\infty}\inf_{\theta\in\T}a_k(\theta)\geq-C_1$.
For each $\varepsilon>0$, both inequalities imply
$-C_1-\varepsilon\leq a_k(\theta)\leq-C_1+\varepsilon$
for every phase and all sufficiently large $k$.
This proves \eqref{eq:r6-exact-moderate-leading-edge}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-moderate-level-position}]
Write $\mu=\mu_*$ and $c=c_*$, and put
\[
 C_1=\frac1{2c^3[-\mu_V''(E_*)]}>0,\qquad
 \ell(t)=\ell_{\eta(t)},\qquad a(t)=\frac{\ell(t)^2}{t}
 \quad\text{for }t\geq1.
\]
By \eqref{eq:r6-small-level-shift} and
\eqref{eq:r6-moderate-level-scale},
$\ell(t)\sim L(t)/\mu$, $a(t)\to\infty$, and
$\ell(t)/t\to0$. For all sufficiently large $t$, define
\begin{equation}\label{eq:r6-moderate-level-error}
 r(t)=\sup_{\substack{\theta\in\T,\ n\in\Z\\
                       \ell(t)/2\leq z(t,n)\leq2\ell(t)}}
 \left|
 \frac{t}{z(t,n)^2}
 \log\frac{u(t,n;\theta)}{(1+z(t,n))e^{-\mu z(t,n)}}+C_1
 \right|.
\end{equation}
The interval contains lattice sites because $\ell(t)\to\infty$.
Heat comparison from a fixed site $m$ with $u_0(m)>0$ gives a
positive lower bound for $u(t,n;\theta)$ over the finitely many
indicated sites and all phases at each fixed $t>0$. Thus the supremum is finite.
Corollary~\ref{cor:r6-exact-moderate-leading-edge} gives
$r(t)\to0$. Indeed, failure would produce times $t_k\to\infty$
and lattice sites in the displayed interval for which the
phase supremum stays bounded away from zero. Their distances
satisfy \eqref{eq:r6-moderate-window}, contradicting
\eqref{eq:r6-exact-moderate-leading-edge}.
Consequently,
\begin{equation}\label{eq:r6-moderate-level-envelopes}
 (1+z)e^{-\mu z-(C_1+r(t))z^2/t}
 \leq u(t,n;\theta)
 \leq(1+z)e^{-\mu z-(C_1-r(t))z^2/t},
\end{equation}
for all sufficiently large $t$, $\theta\in\T$, and $n\in\Z$ with $\ell(t)/2\leq z=z(t,n)\leq2\ell(t)$.

Fix $\varepsilon>0$ and set
\[
 Z_-(t)=\ell(t)-\left(\frac{C_1}{\mu}+\varepsilon\right)a(t),
 \qquad
 Z_+(t)=\ell(t)-\left(\frac{C_1}{\mu}-\varepsilon\right)a(t)
 \quad\text{for }t\geq1.
\]
Since $a(t)/\ell(t)=\ell(t)/t\to0$, both functions are
asymptotic to $\ell(t)$. At $z=Z_-(t)$ or $z=Z_+(t)$,
and after any bounded rounding error, one has
\begin{equation}\label{eq:r6-moderate-level-expansion}
 \log\frac{1+z}{1+L(t)}=O(1),\qquad
 \frac{z^2}{t}=a(t)+o(a(t))
 \quad\text{as }t\to\infty.
\end{equation}
Let $n_-(t)=\lfloor b_*(t)+Z_-(t)\rfloor$.
The identity $\mu\ell(t)=L(t)+\log(1+L(t))$, the lower
bound in \eqref{eq:r6-moderate-level-envelopes}, and
\eqref{eq:r6-moderate-level-expansion} give
\[
 \log\frac{u(t,n_-(t);\theta)}{\eta(t)}
 \geq\mu\varepsilon a(t)+o(a(t))>0
 \quad\text{for all sufficiently large }t,\ \theta\in\T,
\]
where the error is uniform in the phase. Hence the level set
contains $n_-(t)$.

For the upper estimate, define
\[
 F_t(z)=L(t)+\log(1+z)-\mu z-(C_1-r(t))z^2/t
 \quad\text{for all sufficiently large }t,\ z\geq0.
\]
Since $r(t)\to0$ and $\ell(t)\to\infty$, differentiation gives
\[
 F_t'(z)=\frac1{1+z}-\mu-2(C_1-r(t))z/t<0
 \quad\text{for all sufficiently large }t,\ z\geq\ell(t)/2.
\]
By \eqref{eq:r6-moderate-level-expansion},
$F_t(Z_+(t))=-\mu\varepsilon a(t)+o(a(t))<0$ for all
sufficiently large $t$. The upper bound in
\eqref{eq:r6-moderate-level-envelopes} therefore gives
$u(t,n;\theta)<\eta(t)$ at every site with
$Z_+(t)\leq z(t,n)\leq2\ell(t)$, uniformly in the phase.
The datum has a right cutoff, so $M_{*,1}(u_0)<\infty$.
The global upper bound \eqref{eq:r6-leading-upper} and the
eventual decrease of $(1+z)e^{-\mu z}$ give a constant $C_2>0$
such that, as $t\to\infty$,
\[
 \sup_{\substack{\theta\in\T,\ n\in\Z\\z(t,n)\geq2\ell(t)}}
 \frac{u(t,n;\theta)}{\eta(t)}
 \leq C_2(1+2\ell(t))e^{L(t)-2\mu\ell(t)}
 =C_2\frac{1+2\ell(t)}{(1+L(t))^2}e^{-L(t)}\longrightarrow0.
\]
Thus every site with $z(t,n)\geq Z_+(t)$ lies below the level
for all sufficiently large $t$. Together with the lower site
already obtained, this proves that the rightmost site is a finite
integer and yields
\[
 -\frac{C_1}{\mu}-\varepsilon-\frac1{a(t)}
 \leq\frac{X_{\eta(t)}^+(t;\theta)-b_*(t)-\ell(t)}{a(t)}
 <-\frac{C_1}{\mu}+\varepsilon
 \quad\text{for all sufficiently large }t,\ \theta\in\T.
\]
Letting $t\to\infty$ and then $\varepsilon\downarrow0$ proves
\eqref{eq:r6-moderate-level-position}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-uniform-family-leading-edge}]
The global upper estimate \eqref{eq:r6-leading-upper} is uniform
because $M_{*,1}(u_0)\leq M_{\mathcal U}$. For the lower bound,
we find, for every $u_0\in\mathcal U$, a site in a fixed finite
set at which $u_0$ is bounded below by the same positive constant.
Choose an integer $R\geq1$ so large that
\[
 \frac{M_{\mathcal U}}{1+R}\leq\frac{m_{\mathcal U}}{4},\qquad
 \sum_{k<-R}e^{\mu_*k}\leq\frac{m_{\mathcal U}}{4}.
\]
Since every datum takes values in $[0,1]$, these choices give
\[
 \sum_{|k|\leq R}e^{\mu_*k}u_0(k)\geq\frac{m_{\mathcal U}}{2}
 \quad\text{for every }u_0\in\mathcal U.
\]
There is therefore a site $m=m(u_0)\in[-R,R]\cap\Z$ with
\[
 u_0(m)\geq C_2:=
     \frac{m_{\mathcal U}}{2(2R+1)e^{\mu_*R}}>0.
\]
The lower comparison in Proposition~\ref{prop:r6-leading-edge} depends on the
initial sequence only through a pair $(m,a)$.
Apply it to each of the finitely many pairs $(m,C_2)$,
$|m|\leq R$. The minimum of the positive lower constants and
the maximum of the time thresholds give a common estimate for
all data in the family.

The inversion for small levels uses only these uniform leading
edge constants and a uniform lower bound for levels in a fixed
compact subinterval of $(0,1)$. The latter follows by comparison with the initial sequences
$C_2\mathbf1_{\{m\}}$ for $|m|\leq R$: the interval comparison
and the front's uniform left limit give a positive value throughout
$0\leq n\leq b_*(t)-C_1$, and the uniform amplification lemma
raises it to any fixed level below one. Taking the minimum of
the positive lower bounds and the respective maxima of the time
thresholds and spatial offsets gives constants common to every
initial sequence in the family.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-polynomial-small-levels}]
For sufficiently large $t$, uniformly in the indicated range,
$\gamma\log t\leq\sqrt{1+t}$ and $t^{-\gamma}\leq1/2$.
Thus \eqref{eq:r6-small-level-position} applies with $A=1$
and $\delta=1/2$. Its correction equals
\[
 \frac{\gamma}{\mu_*}\log t+
 \frac1{\mu_*}\log(1+\gamma\log t).
\]
Since
$\log(1+\gamma\log t)-\log\log t
 =\log(\gamma+1/\log t)$ is uniformly bounded on
$[\gamma_0,\gamma_1]$, and
$\log(1+t)-\log t\to0$, substitution gives
\eqref{eq:r6-polynomial-small-levels}. The uniform-family
statement follows from Corollary~\ref{cor:r6-uniform-family-leading-edge}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-small-level-arrival}]
The capped linear comparison in the proof of
Proposition~\ref{prop:r6-leading-edge} uses only
$f(\vartheta,s)\leq V(\vartheta)s$ and
$f(\vartheta,1)=0$. On an uncapped site its residual is at least
$V(\vartheta)v-f(\vartheta,v)\geq0$; on a capped site
its value is one and every neighbouring value is at most one.
Its initial comparison is unchanged. Thus
\eqref{eq:r6-leading-upper} holds for all $t\geq0$ under
the weak KPP hypotheses as well, with the same dependence on
the initial moment.

Write $c=c_*$, $\mu=\mu_*$, $\rho=3/(2\mu)$, and set
\[
 T_\eta(N)=\frac N c+\frac\rho c\log(1+N)
                     -\frac{\ell_\eta}c
 \quad\text{for }N\in\N,\ 0<\eta<1.
\]
On the level range in \eqref{eq:r6-small-level-arrival},
$\ell_\eta=O(\sqrt N)$ uniformly. Hence
$T_\eta(N)/N\to1/c$ uniformly, and
\begin{equation}\label{eq:r6-arrival-reference-error}
 b_*(T_\eta(N))+\ell_\eta-N
 =\rho\log\frac{1+N}{1+T_\eta(N)}
 =\rho\log c+o(1)
 \quad\text{as }N\to\infty.
\end{equation}
In particular, its absolute value is bounded by a constant $C_2$
independent of $N,\eta$ and $\theta$.

We first exclude attainment before $T_\eta(N)-C_3$.
For $0\leq s\leq N/(2c)$, one has
$N-b_*(s)\geq N/2$. The global upper estimate
\eqref{eq:r6-leading-upper} and the eventual decrease of
$(1+z)e^{-\mu z}$ give
\[
 u(s,N;\theta)\leq C_4(1+N)e^{-\mu N/2}
             <e^{-A\sqrt{1+N}}\leq\eta
 \quad\text{for }0\leq s\leq N/(2c),\ N\geq N_1.
\]
For $s\geq N/(2c)$, the prescribed level range is contained
in $[e^{-A'\sqrt{1+s}},1-\delta]$, where
$A'=A\sqrt{\max\{1,2c\}}$. The upper estimate in
\eqref{eq:r6-small-level-position} therefore gives
$X_\eta^+(s;\theta)\leq b_*(s)+\ell_\eta+C_5$.
For large $N$, $b_*'(s)\geq c/2$ throughout the interval
from $N/(2c)$ to $2N/c$. Choose
$C_3>2(C_2+C_5+1)/c$. It follows from
\eqref{eq:r6-arrival-reference-error} that
\[
 X_\eta^+(s;\theta)<N
 \quad\text{for }N/(2c)\leq s\leq T_\eta(N)-C_3
\]
when $N$ is sufficiently large. Thus the value at site $N$
is below $\eta$ at every earlier time, and
$\tau_\eta(N;\theta)\geq T_\eta(N)-C_3$.

For the reverse inequality we estimate $u$ at the site $N$
itself. Choose $A''>4A\sqrt{\max\{1,2c\}}/\mu+1$, and
let $C_6>0$ be a lower constant in
\eqref{eq:r6-leading-lower} on the interval of length
$A''\sqrt{1+t}$. Put $L=\log(1/\eta)$, so that
$\ell_\eta=[L+\log(1+L)]/\mu$. For a fixed $D>0$ and
$s=T_\eta(N)+D$, \eqref{eq:r6-arrival-reference-error} and
$c/2\leq b_*'(s)\leq c$ for large $N$ give
\begin{equation}\label{eq:r6-arrival-site-distance}
 \ell_\eta-C_2-cD
 \leq z:=N-b_*(s)
 \leq \ell_\eta+C_2-cD/2.
\end{equation}
Choose $D$ so large that
$C_6e^{\mu(cD/2-C_2)}/(4\mu)\geq1$.
If $L\geq L_0:=\max\{1,2\mu(C_2+cD+1)\}$, then
\eqref{eq:r6-arrival-site-distance} implies
$\ell_\eta/2\leq z\leq A''\sqrt{1+s}$ for all sufficiently
large $N$. Consequently, by \eqref{eq:r6-leading-lower},
\[
 \frac{u(s,N;\theta)}\eta
 \geq C_6e^{\mu(\ell_\eta-z)}\frac{1+z}{1+L}
 \geq\frac{C_6e^{\mu(cD/2-C_2)}}{4\mu}\geq1.
\]
This proves attainment by $T_\eta(N)+D$ for these small levels.

For $L<L_0$, the quantity $\ell_\eta$ is bounded by
$[L_0+\log(1+L_0)]/\mu$. The interior region estimate in
Theorem~\ref{thm:bounded-corrections-logarithmic} supplies a
constant $C_7$ such that $u(s,N;\theta)\geq1-\delta$ whenever
$0\leq N\leq b_*(s)-C_7$ and $s$ is sufficiently large.
Choose a further fixed $D_1$ so that
$\ell_\eta+C_2-cD_1/2\leq-C_7$ for every $L<L_0$.
Equation~\eqref{eq:r6-arrival-site-distance}, now used with
$D_1$, gives attainment by $T_\eta(N)+D_1$ in this remaining
range. Taking the larger of the two upper time shifts and the
lower time shift proves \eqref{eq:r6-small-level-arrival}.

The proof uses only the global upper estimate, the diffusive
lower estimate and the interior region estimate. Theorem~\ref{thm:r6-log-reaction-displacement}, proved below,
establishes these bounds under the logarithmic reaction hypothesis. Their uniform versions for
families with $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$ give
common constants at every step above.
\end{proof}

\subsection{The initial moment condition}
\label{subsec:critical-moment-necessity}

We prove Theorem~\ref{prop:bounded-corrections-moment-characterisation}
by using a positive spectral solution as a weight in the nonlinear
equation. For the homogeneous continuous equation, Berestycki,
Brunet and Derrida~\cite[Section~4]{BBD2018} obtained an exact
integral identity by integrating against an exponential weight.
The constants in each of the next two lemmas are fixed
within that lemma and its proof.

\begin{lemma}\label{lem:dual-critical-weight-bounds}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, and fix
$\theta_0\in\T$. Define
\begin{equation}\label{eq:dual-critical-weight-definitions}
 \begin{aligned}
 a(n)&=V(\theta_0+n\alpha),&
 \Phi_E(n)&=\phi_E^-(n;\theta_0),\\
 A_E(n)&=\log\Phi_E(n),&
 B_E(n)&=\partial_EA_E(n)
 \end{aligned}
 \quad\text{for }n\in\Z,\ E>\lambda_1(V).
\end{equation}
There are $\delta_0>0$ and $C_1,C_2,C_3,C_4>0$,
with $E_*-\delta_0>\lambda_1(V)$, such that the following
assertions hold for
$\mathcal K=[E_*-\delta_0,E_*]$.
One has
\begin{equation}\label{eq:dual-critical-positive-increments}
 C_1^{-1}\le B_E(n+1)-B_E(n)\le C_1,
 \qquad
 |B_E(n)|\le C_1|n|
 \quad\text{for }E\in\mathcal K,\ n\in\Z.
\end{equation}
At the critical energy,
\begin{equation}\label{eq:dual-critical-correctors}
 |A_{E_*}(n)-\mu_*n|+|B_{E_*}(n)-n/c_*|\le C_3
 \quad\text{for }n\in\Z.
\end{equation}
For $0\le\delta\le\delta_0$, put
\begin{equation}\label{eq:dual-subcritical-exponent}
 E=E_*-\delta,\qquad
 k_\delta=\mu_*-\frac{\delta}{c_*}-C_2\delta^2.
\end{equation}
Then $k_\delta\ge\mu_*/2$, and, for $0\le\delta\le\delta_0$ and
$n\in\Z$ with $n\ge0$,
\begin{equation}\label{eq:dual-subcritical-weight-bounds}
 A_E(n)\le C_3+k_\delta n,\qquad
 C_1^{-1}n\le B_E(n)
       \le\frac{n}{c_*}+C_3(1+\delta n).
\end{equation}
On the negative half-line,
\begin{equation}\label{eq:dual-negative-half-line}
 B_E(n)<0,\qquad
 0<\Phi_E(n)\le C_4e^{-|n|/C_4}
 \quad\text{for }E\in\mathcal K,\ n\in\Z,\ n<0.
\end{equation}
For each fixed $E\in\mathcal K$, the relations
\begin{equation}\label{eq:dual-weight-uniform-means}
 \begin{aligned}
 A_E(n+j)-A_E(n)&=\mu_V(E)j+o(|j|),\\
 B_E(n+j)-B_E(n)&=\mu_V'(E)j+o(|j|)
 \end{aligned}
 \quad\text{as }j\to\pm\infty
\end{equation}
hold uniformly for $n\in\Z$.
\end{lemma}

\begin{proof}
By \eqref{eq:left-mode-definition},
\[
 A_E(n)=-S_{E,V^{\rm r}}(-n;-\theta_0),
 \qquad
 B_E(n)=-P_{E,V^{\rm r}}(-n;-\theta_0)
 \quad\text{for }n\in\Z,\ E>\lambda_1(V).
\]
The reflected coefficient has the same exponent, by
Lemma~\ref{lem:reflection-exponent}, and satisfies the bounded
critical corrections, by
Lemma~\ref{lem:bounded-corrections-reflection}.
This gives \eqref{eq:dual-critical-correctors}.
The increments of $A_E$ are
\[
 A_E(n+1)-A_E(n)
 =\sigma_{E,V^{\rm r}}(-\theta_0-(n+1)\alpha)
 \quad\text{for }n\in\Z,\ E>\lambda_1(V).
\]
Lemma~\ref{lem:energy-analyticity} and
\eqref{eq:increment-moment-bounds}, applied to the reflected
potential on a compact energy interval about $E_*$, therefore
give \eqref{eq:dual-critical-positive-increments}.
Here $B_E(0)=0$.
They also give constants $C_2>0$ and $C_5>0$ such that
\begin{equation}\label{eq:dual-weight-energy-concavity}
 -C_5n\le\partial_E^2A_E(n)\le-2C_2n
 \quad\text{for }n\in\Z,\ n\ge0,\ E\in\mathcal K.
\end{equation}
For $n\ge0$, Taylor's formula at $E_*$ now yields
\[
 A_{E_*-\delta}(n)
 \le A_{E_*}(n)-\delta B_{E_*}(n)-C_2\delta^2n
 \le k_\delta n+C_3(1+\delta)
 \quad\text{for }n\in\Z,\ n\ge0,\ 0\le\delta\le\delta_0.
\]
Integration of the first inequality in
\eqref{eq:dual-weight-energy-concavity} gives
\[
 B_{E_*-\delta}(n)
 \le B_{E_*}(n)+C_5\delta n
 \le n/c_*+C_3+C_5\delta n
 \quad\text{for }n\in\Z,\ n\ge0,\ 0\le\delta\le\delta_0.
\]
Increasing $C_3$ gives
\eqref{eq:dual-subcritical-weight-bounds}.
Decrease $\delta_0$ so that $k_\delta\ge\mu_*/2$.
The sign in \eqref{eq:dual-negative-half-line} follows from
$B_E(0)=0$ and the positive increments.
The uniform exponential decay in \eqref{eq:uniform-tail},
applied to the reflected mode on $\mathcal K$, gives the
second assertion after increasing $C_4$.

Finally, the increments just displayed and their first
energy derivatives are continuous functions on the circle.
Apply Lemma~\ref{lem:mean}, or the mean assertion in
Lemma~\ref{lem:clock} for the derivative, at every translated
phase. The exponent identity in
Lemma~\ref{lem:reflection-exponent} gives the two means in
\eqref{eq:dual-weight-uniform-means}.
\end{proof}

\begin{lemma}\label{lem:one-level-subcritical-leading-tail}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}.
Fix $\theta_0\in\T$, let $u_0:\Z\to[0,1]$ be nonzero,
and let $u(t,n)=u(t,n;\theta_0)$ be the solution of
\eqref{eq:main} with coefficient $a_{\theta_0}$ and initial
value $u_0$.
Suppose that, for some $\eta_0\in(0,1)$ and $C_1\ge0$,
\begin{equation}\label{eq:one-level-tail-all-times}
 X_{\eta_0}^+(t;\theta_0)\le b_*(t)+C_1
 \quad\text{for every }t\ge0.
\end{equation}
Then, for each $\kappa\in(0,\mu_*)$, there is $C_2(\kappa)>0$
such that
\begin{equation}\label{eq:one-level-subcritical-leading-tail}
 u(t,n)\le C_2(\kappa)e^{-\kappa(n-b_*(t))}
 \quad\text{for }t\ge0,\quad n\in\Z.
\end{equation}
\end{lemma}

\begin{proof}
Put $a_-=\min_\T V$ and $a_+=\max_\T V$.
For every $\eta\in(0,\eta_0)$,
Lemma~\ref{lem:uniform-amplification} gives
$T_\eta>0$, depending only on $\eta,\eta_0,a_-$,
such that $u(t,n)\ge\eta$ implies
$u(t+T_\eta,n)\ge\eta_0$.
Put $C_3(\eta)=C_1+c_*T_\eta$. Since
$b_*(t+T_\eta)-b_*(t)\le c_*T_\eta$,
\eqref{eq:one-level-tail-all-times} gives
\begin{equation}\label{eq:one-level-smaller-level-region}
 u(t,n)<\eta
 \quad\text{for }t\ge0,\ n\in\Z,\ n>b_*(t)+C_3(\eta).
\end{equation}

Use the spectral functions in
\eqref{eq:dual-critical-weight-definitions}, and abbreviate
$\mu(E)=\mu_V(E)$.
For $E\in(E_*-\delta_0,E_*)$, define
\begin{equation}\label{eq:dual-subcritical-drift-gain}
 w(E)=\frac1{\mu'(E)},\qquad
 g(E)=E-w(E)\mu(E).
\end{equation}
Lemma~\ref{lem:concavity} gives
$w'(E)=-\mu''(E)/\mu'(E)^2>0$ and
$g'(E)=-\mu(E)w'(E)$.
The critical identity in Lemma~\ref{lem:clock} gives
$w(E_*)=c_*$ and $g(E_*)=0$.
Consequently, for $E<E_*$ sufficiently close to $E_*$,
$w(E)<c_*$, $g(E)>0$, and
\begin{equation}\label{eq:dual-subcritical-gain-ratio}
 \frac{g(E)}{c_*-w(E)}
 =\frac{\int_E^{E_*}\mu(r)w'(r)\dd r}
        {\int_E^{E_*}w'(r)\dd r}
 \to\mu_*
 \quad\text{as }E\uparrow E_*.
\end{equation}

Fix $\kappa\in(0,\mu_*)$. Choose one energy
$E\in(E_*-\delta_0,E_*)$, then numbers
$\eta\in(0,\eta_0)$ and $\varepsilon_0>0$ sufficiently small,
and finally $\vartheta\in(0,1)$ sufficiently close to one, so that
\begin{equation}\label{eq:dual-tube-parameter-choice}
 g_0:=g(E)-a_+\eta-\varepsilon_0>0,\qquad
 \frac{\vartheta g_0}{c_*-w(E)}>\kappa.
\end{equation}
In the rest of this proof $E,\eta,\varepsilon_0,\vartheta$ are
fixed; write $w=w(E)$.

Consider the continuous-time nearest-neighbour chain $Z_s$
with generator defined, for a sequence $f:\Z\to\R$, by
\begin{equation}\label{eq:dual-weight-generator}
 (Q_E^-f)(n)
 =\sum_{\epsilon\in\{-1,1\}}
     \frac{\Phi_E(n+\epsilon)}{\Phi_E(n)}
                   \big(f(n+\epsilon)-f(n)\big)
 \quad\text{for }n\in\Z.
\end{equation}
Its rates have positive upper and lower bounds, by the
reflected form of \eqref{eq:Q}.
Write $\mathbb P_n^E$ and $\mathbb E_n^E$ for its probability
and expectation when $Z_0=n$.
Differentiation of
$(\Delta+a)\Phi_E=E\Phi_E$ gives
$(\Delta+a-E)(B_E\Phi_E)=\Phi_E$.
Conjugation, as in Lemma~\ref{lem:conjugation}, therefore gives
\begin{equation}\label{eq:dual-weight-clock-equation}
 Q_E^-B_E=1.
\end{equation}
The process $M_s=B_E(Z_s)-B_E(n)-s$ for $s\ge0$
is thus a square-integrable martingale.
Indeed, one may first stop on finite intervals.
The rates and the increments of $B_E$ are bounded, and its
predictable quadratic variation is
\[
 \int_0^s\sum_{\epsilon\in\{-1,1\}}
  \frac{\Phi_E(Z_q+\epsilon)}{\Phi_E(Z_q)}
      \big(B_E(Z_q+\epsilon)-B_E(Z_q)\big)^2\dd q
 \le C_4s
 \quad\text{for }s\ge0.
\]
The number of jumps on a bounded time interval is dominated
by a Poisson variable with fixed rate.
These bounds allow the stopped martingales to converge in
$L^2$. Doob's $L^2$ maximal inequality gives
\begin{equation}\label{eq:dual-clock-maximal-bound}
 \mathbb P_n^E\left(\sup_{0\le q\le s}|M_q|>\zeta s\right)
 \le\frac{4C_4}{\zeta^2s}
 \quad\text{for }\zeta>0,\quad s>0,\quad n\in\Z.
\end{equation}

We translate this estimate into the physical coordinate.
Fix $\varepsilon>0$.
Choose $\zeta\in(0,1]$ so that
$w\zeta\le\varepsilon/2$.
On the event $\sup_{q\le s}|M_q|\le\zeta s$,
the positive lower bound for the increments of $B_E$ implies
$|Z_q-n|\le C_5s$ for every $q\le s$, with $C_5$ independent
of $s$ and $n$.
The second relation in
\eqref{eq:dual-weight-uniform-means} gives
\[
 R(s):=\sup_{\substack{n\in\Z,\ j\in\Z\\|j|\le C_5s}}
   |B_E(n+j)-B_E(n)-j/w|=o(s)
 \quad\text{as }s\to\infty.
\]
For all sufficiently large $s$,
\[
 |Z_q-n-wq|
 \le w\big(R(s)+|M_q|\big)
 \le\varepsilon s\quad\text{for }0\le q\le s.
\]
Together with \eqref{eq:dual-clock-maximal-bound}, this proves
\begin{equation}\label{eq:dual-physical-tube-exit}
 \mathbb P_n^E\left(
   \sup_{0\le q\le s}|Z_q-n-wq|>\varepsilon s\right)
 \le\frac{C_6(\varepsilon)}s
 \quad\text{for all sufficiently large }s,
\end{equation}
uniformly in $n$.

For $s>0$ and $n\in\Z$, choose the endpoint
\begin{equation}\label{eq:dual-inverse-clock-endpoint}
 m=m(n,s):=\min\{j\in\Z:B_E(j)-B_E(n)\ge s\}.
\end{equation}
The positive, bounded increments make this well defined and
give $m>n$ and
\begin{equation}\label{eq:dual-inverse-clock-error}
 0\le B_E(m)-B_E(n)-s\le C_7,\qquad
 C_8^{-1}s\le m-n\le C_8s
 \quad\text{for }s\ge1,\ n\in\Z.
\end{equation}
The uniform mean in
\eqref{eq:dual-weight-uniform-means} also gives
\begin{equation}\label{eq:dual-inverse-clock-speed}
 m(n,s)-n=ws+o(s)
 \quad\text{as }s\to\infty,
\end{equation}
uniformly in $n$.
Reflection identifies
$\mathbb P_n^E(Z_s=m)$ with the kernel for $V^{\rm r}$,
at initial site $-n$ and terminal site $-m$.
Its mean passage time is $B_E(m)-B_E(n)$.
The time error in \eqref{eq:dual-inverse-clock-error} is
bounded. Apply the full expansion
\eqref{eq:ap-green-expansion} in
Theorem~\ref{thm:ap-green} to the reflected potential.
Its leading term is bounded below by a positive multiple
of $(m-n)^{-1/2}$; the correction and error terms are
$O((m-n)^{-3/2})$ on this bounded time window.
Thus there is $C_9>0$ such that
\begin{equation}\label{eq:dual-inverse-clock-local-lower}
 \mathbb P_n^E(Z_s=m(n,s))\ge C_9s^{-1/2}
 \quad\text{for all sufficiently large }s,
\end{equation}
uniformly in $n$.

Define
\[
 \mathcal A_{n,s}=
 \left\{Z_s=m(n,s),\quad
       \sup_{0\le q\le s}|Z_q-n-wq|\le\varepsilon s\right\}
 \quad\text{for }n\in\Z,\ s>0.
\]
Subtract \eqref{eq:dual-physical-tube-exit} from
\eqref{eq:dual-inverse-clock-local-lower}. For all sufficiently
large $s$,
\begin{equation}\label{eq:dual-tube-probability-lower}
 \mathbb P_n^E(\mathcal A_{n,s})\ge C_{10}s^{-1/2}
 \quad\text{for every }n\in\Z.
\end{equation}
The first relation in
\eqref{eq:dual-weight-uniform-means}, together with
\eqref{eq:dual-inverse-clock-speed}, gives
\[
 A_E(m(n,s))-A_E(n)=w\mu(E)s+o(s)
 \quad\text{as }s\to\infty,
\]
uniformly in $n$. Hence, increasing the time threshold,
\begin{equation}\label{eq:dual-endpoint-weight-ratio}
 \frac{\Phi_E(n)}{\Phi_E(m(n,s))}
 \ge e^{-(w\mu(E)+\varepsilon_0)s}
 \quad\text{for every }n\in\Z.
\end{equation}

Apply the preceding estimates with
\[
 \varepsilon=\frac{(1-\vartheta)(c_*-w)}{2\vartheta}>0.
\]
For $t\ge0$ and $n\in\Z$ with
$z=n-b_*(t)-C_3(\eta)>0$, put
$s=\vartheta z/(c_*-w)$.
On $\mathcal A_{n,s}$, for $0\le q\le s$,
\begin{equation}\label{eq:dual-tube-ahead-of-front}
 \begin{aligned}
 Z_q-b_*(t+q)-C_3(\eta)
 &\ge z-(c_*-w)q-\varepsilon s\\
 &\ge\frac{1-\vartheta}{2}z>0.
 \end{aligned}
\end{equation}
By \eqref{eq:one-level-smaller-level-region},
$u(t+q,Z_q)<\eta$ along these paths, including at the endpoint.

We use the forward kernel of the equation with its actual
potential $a(n)(1-u(t,n))$.
To check the path weight, compare the chain in
\eqref{eq:dual-weight-generator} with the symmetric walk
whose two jump rates are one.
For a path from $n$ to $m$ in time $s$, telescoping the
jump rates and using the spectral equation gives the
likelihood ratio
\begin{equation}\label{eq:dual-forward-path-likelihood}
 \frac{\Phi_E(m)}{\Phi_E(n)}
       \exp\left(-Es+\int_0^sa(Z_q)\dd q\right)
 \quad\text{for }n,m\in\Z,\ s>0.
\end{equation}
The total rate of the transformed chain at $j$ is
$E+2-a(j)$, which gives the holding factor in this identity.
The forward kernel for the symmetric walk, weighted by
$a(1-u)$, is the solution kernel: its terminal variable
satisfies the equation with generator $\Delta+a(1-u)$.
This follows by conditioning on the last time interval,
or by the absolutely convergent path expansion used in
Lemma~\ref{lem:transition-kernel}.
Retain the initial site $n$ and the event $\mathcal A_{n,s}$
in this representation. Equations
\eqref{eq:dual-tube-ahead-of-front} and
\eqref{eq:dual-forward-path-likelihood} give
\[
 \begin{aligned}
 u(t+s,m(n,s))
 &\ge u(t,n)e^{Es}
       \frac{\Phi_E(n)}{\Phi_E(m(n,s))}
       \mathbb E_n^E\left[
          e^{-\int_0^s a(Z_q)u(t+q,Z_q)\dd q}
          \mathbf1_{\mathcal A_{n,s}}\right]\\
 &\ge u(t,n)e^{(E-a_+\eta)s}
       \frac{\Phi_E(n)}{\Phi_E(m(n,s))}
                 \mathbb P_n^E(\mathcal A_{n,s}).
 \end{aligned}
\]
The left side is at most $\eta$.
Using \eqref{eq:dual-tube-probability-lower} and
\eqref{eq:dual-endpoint-weight-ratio}, we obtain
\[
 u(t,n)\le C_{11}\sqrt{s}\,e^{-g_0s}
         \le C_{12}e^{-\kappa z}
\]
for all sufficiently large $z$, uniformly in $t$ and $n$.
The last inequality uses
\eqref{eq:dual-tube-parameter-choice}.
The bound $u\le1$ covers bounded and negative $z$.
Absorbing the fixed shift $C_3(\eta)$ proves
\eqref{eq:one-level-subcritical-leading-tail}.
\end{proof}

\begin{proof}[Proof of
Theorem~\ref{prop:bounded-corrections-moment-characterisation}]
If $M_{*,1}(u_0)<\infty$, Theorem~\ref{thm:bounded-corrections-logarithmic}
gives \eqref{eq:moment-characterisation-one-level}.
For the converse, fix $\theta_0,\eta_0,C_5,T_1$ satisfying
\eqref{eq:moment-characterisation-one-level}. Put
$v(t,n)=u(t+T_1,n;\theta_0)$ for $t\ge0$ and $n\in\Z$.
Since $b_*(t+T_1)-b_*(t)\le c_*T_1$, the solution $v$
satisfies $v(t,n)<\eta_0$ for $t\ge0$ and
$n>b_*(t)+C_5+c_*T_1$, by
\eqref{eq:moment-characterisation-one-level}.
Heat comparison gives
\begin{equation}\label{eq:general-moment-time-shift}
 v(0,n)\ge e^{-2T_1}u_0(n)\quad\text{for }n\in\Z.
\end{equation}
It is therefore enough to prove $M_{*,1}(v(0,\cdot))<\infty$.
The preceding pointwise bound allows us to apply
Lemma~\ref{lem:one-level-subcritical-leading-tail} to $v$.

Use the notation and constants of
Lemma~\ref{lem:dual-critical-weight-bounds}.
For $E=E_*-\delta$ with $0<\delta\le\delta_0$,
define
\[
 F(E,t)=\sum_{n\in\Z}\Phi_E(n)v(t,n),\qquad
 G(E,t)=\sum_{n\in\Z}a(n)\Phi_E(n)v(t,n)^2
 \quad\text{for }t\ge0.
\]
For each fixed $E\in[E_*-\delta_0,E_*)$, choose
$\kappa\in(k_\delta,\mu_*)$. Denote the constant in
\eqref{eq:one-level-subcritical-leading-tail} for $v$ by
$C_{15}(\kappa)$. That estimate and
\eqref{eq:dual-subcritical-weight-bounds} give
\begin{equation}\label{eq:general-moment-weighted-growth}
 F(E,t)\le C_6(E)e^{k_\delta b_*(t)}
 \quad\text{for }t\ge0.
\end{equation}
To see this on $n\ge0$, put $x=n-b_*(t)$ and sum
$e^{k_\delta x}\min\{1,C_{15}(\kappa)e^{-\kappa x}\}$
over the translated lattice.
The negative-half-line sum is uniformly bounded by
\eqref{eq:dual-negative-half-line}.
It is absorbed into the right side because $b_*$ is bounded
below on $[0,\infty)$.
The same estimates and their one-site translates justify
differentiation in time on every compact time interval.
Summation of the nonlinear equation, using
$(\Delta+a)\Phi_E=E\Phi_E$ and symmetry of $\Delta$, gives
\[
 \partial_tF(E,t)=EF(E,t)-G(E,t)
 \quad\text{for }t>0,\ E_*-\delta_0\le E<E_*.
\]
Since
\begin{equation}\label{eq:general-moment-quadratic-damping}
 E-c_*k_\delta=c_*C_2\delta^2>0
 \quad\text{for }0<\delta\le\delta_0,
\end{equation}
\eqref{eq:general-moment-weighted-growth} implies
$e^{-Et}F(E,t)\to0$ as $t\to\infty$.
Consequently
\begin{equation}\label{eq:general-moment-exact-identity}
 F(E,0)=\int_0^\infty e^{-Et}G(E,t)\dd t
 \quad\text{for }E_*-\delta_0\le E<E_*.
\end{equation}

Fix one exponent $\kappa_0\in(\mu_*/2,\mu_*)$ for the
square $v^2$.
The tail estimate with this exponent, the bounds
\eqref{eq:dual-subcritical-weight-bounds} and
\eqref{eq:dual-critical-positive-increments}, and the
exponential estimate on $n<0$ imply the following
domination. On every closed energy interval contained in
$(E_*-\delta_0,E_*)$, the integrand in
\eqref{eq:general-moment-exact-identity} and its energy
derivative are bounded in absolute value by
$C_7(1+t)e^{-C_8t}$ for some $C_7,C_8>0$.
Indeed, on $n\ge0$, their absolute sums are at most
\[
 C_9(1+t)e^{-Et}e^{k_\delta b_*(t)}
 \quad\text{for }t\ge0\text{ and }E\text{ in the chosen interval}.
\]
Here $|B_E(n)|\le C_1n$ and the additional factor $n$
is controlled by $|b_*(t)|+|n-b_*(t)|$; the spatial
sum with the latter factor converges because
$2\kappa_0-k_\delta\ge2\kappa_0-\mu_*>0$ and
$k_\delta\ge\mu_*/2$.
Equation \eqref{eq:general-moment-quadratic-damping} is
uniformly positive on the chosen closed energy interval.
For $n<0$, the absolute sum is at most
$C_{10}(1+t)e^{-Et}$, which has the required exponential
decay since $E>\lambda_1(V)\ge\min_\T V>0$.
Termwise energy differentiation in $F(E,0)$ follows
from the leading-tail bound with an exponent larger than
all the $k_\delta$ in a sufficiently small neighbourhood
of the chosen $E$.
We may therefore differentiate
\eqref{eq:general-moment-exact-identity} at every
$E\in(E_*-\delta_0,E_*)$, obtaining
\begin{equation}\label{eq:general-moment-energy-derivative}
 \partial_EF(E,0)
 =\int_0^\infty e^{-Et}
       \sum_{n\in\Z}a(n)\Phi_E(n)v(t,n)^2
                         \big(B_E(n)-t\big)\dd t
 \quad\text{for }E_*-\delta_0<E<E_*.
\end{equation}

For $n<0$, the summands on the right are nonpositive,
by \eqref{eq:dual-negative-half-line}.
For $n\ge0$, put $x=n-b_*(t)$, $x_+=\max\{x,0\}$,
and $\rho=3/(2\mu_*)$. The upper bound for $B_E$ in
\eqref{eq:dual-subcritical-weight-bounds} gives
\[
 \begin{aligned}
 B_E(n)-t
 &\le C_3+C_3c_*\delta t\\
 &\quad-\rho(1/c_*+C_3\delta)\log(1+t)
       +(1/c_*+C_3\delta)x\\
 &\le C_{11}(1+\delta t+x_+),
 \end{aligned}
\]
for $t\ge0$, $n\in\Z$ with $n\ge0$, and $0<\delta\le\delta_0$.
Use the tail estimate with the fixed exponent $\kappa_0$
and sum over the translated lattice. There are
$\delta_1\in(0,\delta_0)$ and $C_{12}>0$ such that
\[
 \sum_{n\ge0}a(n)\Phi_E(n)v(t,n)^2(B_E(n)-t)
 \le C_{12}e^{k_\delta b_*(t)}(1+\delta t)
 \quad\text{for }t\ge0,\ 0<\delta\le\delta_1.
\]
Thus \eqref{eq:general-moment-energy-derivative} and
\eqref{eq:general-moment-quadratic-damping} imply
\begin{equation}\label{eq:general-moment-critical-derivative-upper}
 \partial_EF(E_*-\delta,0)
 \le C_{12}\int_0^\infty
       e^{-c_*C_2\delta^2t}
       (1+t)^{-\rho k_\delta}(1+\delta t)\dd t
 \le C_{13}
 \quad\text{for }0<\delta\le\delta_1,
\end{equation}
after decreasing $\delta_1$ if necessary, with $C_{13}$
independent of $\delta$.
For the last inequality, put
\[
 q_\delta=\rho\left(\frac{\delta}{c_*}+C_2\delta^2\right),
 \qquad \rho k_\delta=\frac32-q_\delta
 \quad\text{for }0<\delta\le\delta_1.
\]
Decrease $\delta_1$ so that $q_\delta\le1/4$ for
$0<\delta\le\delta_1$.
The integral without the factor $\delta t$ is at most four.
The part of the other term with $t\le1$ is bounded.
Define $\Gamma(s)=\int_0^\infty y^{s-1}e^{-y}\dd y$
for $s>0$, and put $d=c_*C_2>0$. For the part with $t\ge1$,
we obtain
\begin{equation}\label{eq:general-moment-gamma-estimate}
 \begin{aligned}
 \delta\int_1^\infty
 t(1+t)^{-3/2+q_\delta}e^{-d\delta^2t}\dd t
 &\le\delta\int_0^\infty
                t^{-1/2+q_\delta}e^{-d\delta^2t}\dd t\\
 &=d^{-1/2-q_\delta}\delta^{-2q_\delta}
                 \Gamma(1/2+q_\delta)\le C_{14}
 \end{aligned}
 \quad\text{for }0<\delta\le\delta_1.
\end{equation}
The last inequality follows from $q_\delta=O(\delta)$
and $\delta\log(1/\delta)\to0$ as $\delta\downarrow0$.

The negative part of the differentiated initial sum satisfies
\[
 \sum_{n<0}\Phi_E(n)|B_E(n)|v(0,n)
 \le C_1C_4\sum_{j\ge1}j e^{-j/C_4}<\infty
 \quad\text{for }E\in\mathcal K.
\]
Equation \eqref{eq:general-moment-critical-derivative-upper}
therefore gives a common upper bound for
\[
 \sum_{n\ge1}\Phi_{E_*-\delta}(n)
                  B_{E_*-\delta}(n)v(0,n)
 \quad\text{for }0<\delta\le\delta_1.
\]
These summands are nonnegative.
Continuity in $E$ and Fatou's lemma imply
\[
 \sum_{n\ge1}\Phi_{E_*}(n)B_{E_*}(n)v(0,n)<\infty.
\]
By \eqref{eq:dual-critical-correctors} and
\eqref{eq:dual-critical-positive-increments},
$\Phi_{E_*}(n)\ge e^{-C_3}e^{\mu_*n}$ and
$B_{E_*}(n)\ge C_1^{-1}n$ for $n\ge1$.
Thus $\sum_{n\ge1}n e^{\mu_*n}v(0,n)<\infty$.
The term at zero and the negative-half-line sum are finite
because $0\le v\le1$.
This proves $M_{*,1}(v(0,\cdot))<\infty$ for the shifted
solution, and \eqref{eq:general-moment-time-shift} gives
$M_{*,1}(u_0)<\infty$ for the original datum.
\end{proof}

\begin{lemma}\label{lem:uniform-one-level-moment-bound}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}.
Fix $\eta_0\in(0,1)$, $C_1\ge0$, and $T_1\ge0$.
There is $C_2>0$ such that every nonzero $u_0:\Z\to[0,1]$
and every phase $\theta_0\in\T$ satisfying
\[
 X_{\eta_0,\theta_0}(t;u_0)\le b_*(t)+C_1
 \quad\text{for }t\ge T_1
\]
also satisfy $M_{*,1}(u_0)\le C_2$.
The constant depends only on $V,\alpha,E_*$,
$\eta_0,C_1,T_1$, and the bound in
\eqref{eq:curved-bounded-corrections}.
\end{lemma}

\begin{proof}
Put $v(t,n)=u_{\theta_0}(t+T_1,n;u_0)$.
The time shift used in \eqref{eq:general-moment-time-shift} gives
\begin{equation}\label{eq:uniform-family-time-shift}
 v(0,n)\ge e^{-2T_1}u_0(n),\qquad
 v(t,n)<\eta_0\ \text{if }n>b_*(t)+C_1+c_*T_1,
 \quad\text{for }t\ge0,\ n\in\Z.
\end{equation}
The constants in Lemma~\ref{lem:one-level-subcritical-leading-tail}
are uniform for these solutions. Indeed, its amplification time
depends only on the two fixed levels and $\min_\T V$. The energy
and path parameters in \eqref{eq:dual-tube-parameter-choice}
depend only on the chosen exponent and the coefficient. The clock,
kernel, and path estimates are uniform in the site and phase.
Consequently, for every $\kappa\in(0,\mu_*)$, there is
$C_3(\kappa)$, with the stated dependence, such that
\begin{equation}\label{eq:uniform-family-leading-tail}
 v(t,n)\le C_3(\kappa)e^{-\kappa(n-b_*(t))}
 \quad\text{for }t\ge0,\ n\in\Z.
\end{equation}

Apply the weighted identity
\eqref{eq:general-moment-energy-derivative} to each such $v$.
Choose the same exponent $\kappa_0\in(\mu_*/2,\mu_*)$ in
\eqref{eq:uniform-family-leading-tail} for the entire family.
Let $\Phi_E$ and $B_E$ be the dual weights in
Lemma~\ref{lem:dual-critical-weight-bounds} at the fixed phase
$\theta_0$. Choose $0<\delta_1\le\delta_0$, where $\delta_0$
is the spectral interval parameter in that lemma. Its bounds
are uniform in the phase.
It follows from \eqref{eq:general-moment-critical-derivative-upper}
and \eqref{eq:general-moment-gamma-estimate} that
\begin{equation}\label{eq:uniform-family-derivative-bound}
 \partial_E\sum_{n\in\Z}\Phi_E(n)v(0,n)\le C_4
 \quad\text{for }E_* -\delta_1<E<E_*.
\end{equation}
After decreasing $\delta_1$ if needed, $\delta_1$ and $C_4$
are common to the family: the
spatial sum uses only $C_3(\kappa_0)$, and the remaining integral
is bounded solely in terms of the coefficient and $\delta_1$.
The absolute value of the negative-half-line part of the derivative
is uniformly bounded by \eqref{eq:dual-negative-half-line} and
$0\le v(0,n)\le1$.

The positive-half-line summands are nonnegative. Taking
$E\uparrow E_*$ in \eqref{eq:uniform-family-derivative-bound}
and applying Fatou's lemma therefore gives
\[
 \sum_{n\ge1}\Phi_{E_*}(n)B_{E_*}(n)v(0,n)\le C_5.
\]
By \eqref{eq:dual-critical-correctors} and
\eqref{eq:dual-critical-positive-increments}, this bounds
$\sum_{n\ge1}n e^{\mu_*n}v(0,n)$ uniformly. The term at zero
is at most one, and the negative-half-line part of $M_{*,1}$ is
at most $\sum_{n<0}e^{\mu_*n}$. Thus $M_{*,1}(v(0,\cdot))\le C_6$.
The first inequality in \eqref{eq:uniform-family-time-shift}
proves the assertion with $C_2=e^{2T_1}C_6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:uniform-initial-family-moments}]
Suppose first that $M_{\mathcal U}<\infty$.
For $u_0\in\mathcal U$, define
\[
 g_{u_0}(n)=\max\{u_0(n),\mathbf1_{\{0\}}(n)\}
 \quad\text{for }n\in\Z.
\]
Then $g_{u_0}(0)=1$ and
$M_{*,1}(g_{u_0})\le M_{\mathcal U}+1$.
Use the curved boundary and $\ell<0$ from
\eqref{eq:curved-boundary-definition}, and put
$f_{u_0}(n)=g_{u_0}(n)\mathbf1_{\{n>\ell\}}$ for $n\in\Z$.
Apply the proof of Proposition~\ref{prop:critical-first-moment-upper}
to this family. In Lemma~\ref{lem:curved-initial-first-moment},
the upper bound depends on $f_{u_0}$ only through its first
moment. The strip lower bound follows from
$W_{f_{u_0},\theta}\ge f_{u_0}(0)W_\theta$. Since
$f_{u_0}(0)=1$, both bounds,
the initial comparison time, and the cap multiplier can be chosen
uniformly. Therefore, for each fixed $\delta\in(0,1/2)$,
\begin{equation}\label{eq:uniform-family-upper-bounds}
 \begin{gathered}
 X_{\eta,\theta}(t;u_0)\le b_*(t)+C_3
 \quad\text{for }t\ge0,\\
 \tau_{\eta,\theta}(N;u_0)\ge
 \frac N{c_*}+\frac{3}{2\mu_*c_*}\log(1+N)-C_3
 \quad\text{for }N\in\N,
 \end{gathered}
\end{equation}
uniformly for $u_0\in\mathcal U$, $\theta\in\T$, and
$\eta\in I_\delta$.
The comparison $u_\theta(\cdot,\cdot;u_0)
\le u_\theta(\cdot,\cdot;g_{u_0})$ transfers these estimates to
the original initial sequences. This proves
\eqref{eq:uniform-family-one-sided-test}. Conversely,
Lemma~\ref{lem:uniform-one-level-moment-bound} applied with the
common level, constant, and time threshold in
\eqref{eq:uniform-family-one-sided-test} gives
$M_{\mathcal U}<\infty$, even when the phase varies with $u_0$.

Assume now that $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$.
Choose an integer $N_0\ge1$ large enough that
\begin{equation}\label{eq:uniform-family-tail-choices}
 \sum_{n<-N_0}e^{\mu_*n}\le m_{\mathcal U}/4,\qquad
 \frac{M_{\mathcal U}}{N_0+1}\le m_{\mathcal U}/4.
\end{equation}
The first inequality controls the negative tail of $M_{*,0}$
because $u_0\le1$. The second controls the positive tail because
$(1+n)\ge N_0+1$ there. Hence
\[
 \sum_{|n|\le N_0}e^{\mu_*n}u_0(n)\ge m_{\mathcal U}/2
 \quad\text{for }u_0\in\mathcal U.
\]
With
\begin{equation}\label{eq:uniform-family-seed-size}
 \varepsilon_0=
 \frac{m_{\mathcal U}}{2\sum_{|n|\le N_0}e^{\mu_*n}}>0,
\end{equation}
every $u_0\in\mathcal U$ satisfies $u_0(j)\ge\varepsilon_0$
for some integer $j\in[-N_0,N_0]$.
In particular, $\varepsilon_0\le1$.
The finite family of initial sequences
$\varepsilon_0\mathbf1_{\{j\}}$, $|j|\le N_0$, satisfies
Theorem~\ref{thm:bounded-corrections-logarithmic} with common
constants and a common time threshold, by taking the largest of
its finitely many constants. Comparison with the appropriate
member gives the lower position bound, the interior bound, and
the upper arrival bound uniformly for $u_0\in\mathcal U$.
Together with \eqref{eq:uniform-family-upper-bounds}, these are
all the claimed uniform conclusions, including
\eqref{eq:uniform-family-two-sided-test}.

Finally, assume \eqref{eq:uniform-family-two-sided-test}.
Its upper half and the first equivalence already prove
$M_{\mathcal U}<\infty$. The critical spectral conjugation,
the bound on the row kernel, and
\eqref{eq:curved-bounded-corrections} give
\begin{equation}\label{eq:uniform-family-mass-linear-bound}
 u_\theta(t,n;u_0)
 \le C_4 e^{E_*t-\mu_*n}M_{*,0}(u_0)
 \quad\text{for }t\ge0,\ n\in\Z,\ \theta\in\T,\ u_0\in\mathcal U.
\end{equation}
Indeed, the linear comparison formula has summands
$e^{E_*t-S(n;\theta)+S(j;\theta)}p_{E_*,\theta}(t;n,j)u_0(j)$,
and each row probability is at most one. At $t=T_3$, let
$n=X_{\eta_0,\theta_0}(T_3;u_0)$ for the phase supplied by
\eqref{eq:uniform-family-two-sided-test}. This is a finite level
site, and $n\ge b_*(T_3)-C_7$. Thus
\eqref{eq:uniform-family-mass-linear-bound} implies
\[
 M_{*,0}(u_0)\ge
 \frac{\eta_0}{C_4}
 e^{-E_*T_3+\mu_*(b_*(T_3)-C_7)}>0
 \quad\text{for }u_0\in\mathcal U.
\]
The right side is independent of $u_0$, which proves
$m_{\mathcal U}>0$ and completes the proof.
\end{proof}

\subsection{Logarithmic estimates for general reactions}

Retain the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic}, including
\eqref{eq:curved-bounded-corrections}, and write
$\mu=\mu_*$ and $c=c_*$ throughout this subsection.
Write $S(n;\theta)=S_{E_*}(n;\theta)$ and
$P(n;\theta)=P_{E_*}(n;\theta)$ for $n\in\Z$ and $\theta\in\T$.
Recall from \eqref{eq:rx-loss-definition} that
$R_f(\vartheta,s)=V(\vartheta)s-f(\vartheta,s)$ for
$\vartheta\in\T$ and $s\in[0,1]$.
We first assume the power bound \eqref{eq:rx-power-assumption}. A lower bound at a distance
proportional to $\sqrt t$ from $ct$, followed by comparison with
a critical front, gives the interior estimate. We then treat
the logarithmic condition \eqref{eq:r6-log-reaction-assumption}.

\begin{lemma}\label{lem:power-loss-killed-occupation}
Assume \eqref{eq:curved-bounded-corrections}, and abbreviate
$E=E_*$, $\mu=\mu_*$, $c=c_*$, and $P=P_{E_*}$.
Fix $\ell\in\R$ and $\theta\in\T$, and let $X$ have
generator $Q_{E_*}$ from \eqref{eq:Q} at phase $\theta$. Define
\[
 p^D_\theta(t,s;n,j)=
 \mathbb P_n\{X_r>\ell+c(t-r)\text{ for }0\le r\le t-s,
                         \ X_{t-s}=j\},
\]
for $0\le s\le t$ and $n,j\in\Z$ with $n>\ell+ct$ and $j>\ell+cs$.
For every $\nu>0$, put
$F_\nu(z)=(1+z)^{1+\nu}e^{-\mu\nu z}$ for $z\ge0$.
There is $C_1>0$ such that
\begin{equation}\label{eq:power-loss-occupation}
 \int_0^t\sum_{\substack{j\in\Z\\j>\ell+cs}}
 p^D_\theta(t,s;n,j)F_\nu(j-\ell-cs)\,\mathrm ds\le C_1
 \quad\text{for }t\ge0,\ n\in\Z,\ n>\ell+ct,\ \theta\in\T.
\end{equation}
For each $\sigma>0$, put
$n_t=\lceil\ell+ct+\sigma\sqrt t\rceil$ for $t\ge1$.
There are $C_2>0$ and $T_0\ge1$ such that
\begin{equation}\label{eq:power-loss-early-kernel}
 \sum_{\substack{j\in\Z\\j>\ell+cs}}p^D_\theta(t,s;n_t,j)F_\nu(j-\ell-cs)
 \le C_2t^{-1}
 \quad\text{for }t\ge T_0,\ 0\le s\le t/2,\ \theta\in\T.
\end{equation}
The constant $C_1$ may depend on $\nu$, and $C_2,T_0$ may
also depend on $\sigma$. They are independent of $\ell$ and $\theta$.
\end{lemma}

\begin{proof}
Let $C_3$ bound $|P(k;\theta)-k/c|$, and let
$C_4\ge1$ bound the jump rates, their reciprocals, the increments
$P(k+1;\theta)-P(k;\theta)$, and their reciprocals. These bounds
follow from \eqref{eq:curved-bounded-corrections} and
Lemma~\ref{lem:clock}. In particular, $Q_{E_*}P=-1$.
For a row path starting at $n>\ell+ct$, set
\[
 \tau=\inf\{r\ge0:X_r\le\ell+c(t-r)\},\qquad
 h_r=P(X_r;\theta)+r-t-\ell/c
 \quad\text{for }r\ge0.
\]
For $r<\tau$, put $z_r=X_r-\ell-c(t-r)$. The correction bound gives
\begin{equation}\label{eq:power-loss-clock-height}
 |h_r-z_r/c|\le C_3,\qquad h_r\ge-C_3
 \quad\text{for }0\le r<\tau.
\end{equation}
The boundary decreases in $r$, so exit occurs at a left jump.
Consequently $h_\tau\ge-C_3-C_4$ whenever $\tau<\infty$.

Choose $L=C_3+C_4+1$ and $\gamma=\mu c\nu/2$. Define
$H(h)=1-e^{-\gamma(h+L)}$ for $h\ge-L$, and extend $H$ by zero
for $h<-L$. Before exit, $h_r$ and the two possible values after a
jump belong to $[-L+1,\infty)$, where this formula is smooth.
Writing $q(k,k+\varepsilon)$ for the two jump rates and
$d_\varepsilon(k)=P(k+\varepsilon;\theta)-P(k;\theta)$, we obtain
\begin{equation}\label{eq:power-loss-occupation-generator}
 \begin{aligned}
 (\partial_r+Q_{E_*})H(h_r)
 &=-e^{-\gamma(h_r+L)}
   \sum_{\varepsilon\in\{-1,1\}}q(X_r,X_r+\varepsilon)
   \bigl(e^{-\gamma d_\varepsilon(X_r)}-1
                         +\gamma d_\varepsilon(X_r)\bigr)\\
 &\le-C_5e^{-\gamma(h_r+L)}
 \quad\text{for }r<\tau,
 \end{aligned}
\end{equation}
with $C_5>0$ independent of the site and phase. Indeed,
$e^v-1-v\ge v^2e^{-|v|}/2$ for $v\in\R$, and the rate and
increment bounds give a positive lower bound for the sum.
The first equality uses $Q_{E_*}P=-1$ to cancel the linear terms.

The stopped function $H(h_{r\wedge\tau})$ takes values in $[0,1]$.
Its generator and time derivative are bounded on the states visited
before exit. Dynkin's formula, first up to $R\wedge\tau$ with
$R<\infty$, therefore gives
\[
 \mathbb E_n\int_0^{R\wedge\tau}e^{-\gamma h_r}\,\mathrm dr
 \le e^{\gamma L}/C_5
 \quad\text{for }R>0.
\]
By \eqref{eq:power-loss-clock-height} and the choice of $\gamma$,
$F_\nu(z_r)\le C_6e^{-\gamma h_r}$ before exit. Integrating the
row transition probabilities and changing variables $r=t-s$ now
proves \eqref{eq:power-loss-occupation} by Tonelli's theorem.

For \eqref{eq:power-loss-early-kernel}, write
$x=n_t-\ell-ct$ and $z=j-\ell-cs$. First consider
$0<z\le ct/4$ and $0\le s\le t/2$. Then
\[
 N=n_t-j=c(t-s)+x-z\ge ct/4
 \quad\text{for }t\ge1.
\]
Let $T_k$ be the successive first visits to $n_t-k$, and put
$D_k=\mathbb E_{n_t}T_k$, $R_k=T_k-D_k$.
By \eqref{eq:curved-passage-means},
$|D_k-k/c|\le2C_3$ for $0\le k\le N$.
Survival up to $T_N$ requires $T_k>(k-x)/c$. Thus it implies
$X_++R_k>0$, where $X_+=x/c+2C_3+1$.
At a specified first-visit time $r=T_N\le t-s$, the final height
in this relaxed event satisfies
\[
 X_++r-D_N
 =r-(t-s)+z/c+2C_3+1-(D_N-N/c)
 \le z/c+4C_3+1
 \quad\text{for }0<r\le t-s.
\]
If that height is positive, Lemma~\ref{lem:straight-killed-density}
bounds the restricted first-visit density by
$C_7(1+x)(1+z)(N+1)^{-3/2}$. The event has zero density when
the height is nonpositive. After the first visit, the integral of
the unrestricted return kernel is bounded by
$(E_* -\lambda_1(V))^{-1}$, according to
\eqref{eq:return-estimates}. The strong Markov property gives
\[
 p^D_\theta(t,s;n_t,j)
 \le C_8(1+x)(1+z)(N+1)^{-3/2}
 \le C_9t^{-1}(1+z),
\]
for $0<z\le ct/4$, $0\le s\le t/2$, and $t\ge T_0$.
Here $x\in[\sigma\sqrt t,\sigma\sqrt t+1]$.
The sum of $(1+z)F_\nu(z)$ over any translate of the positive
integers is uniformly bounded. For the remaining sites, the row
sum of $p^D_\theta$ is at most one, and
\[
 \sup_{z>ct/4}F_\nu(z)\le C_{10}e^{-\mu\nu ct/8}
 \quad\text{for }t\ge1.
\]
Adding the two contributions proves
\eqref{eq:power-loss-early-kernel}.
\end{proof}

\begin{lemma}\label{lem:rx-diffusive-nonlinear-lower}
Assume \eqref{eq:curved-bounded-corrections}. Let
$f:\T\times[0,1]\to\R$ be continuous and uniformly Lipschitz in
its second variable, with $f(\theta,0)=f(\theta,1)=0$ and
$f(\theta,s)\ge0$ for $\theta\in\T$, $s\in[0,1]$.
Suppose that $\nu>0$ and that $C_1\ge1$ is chosen so that
\eqref{eq:curved-bounded-corrections} holds with this constant and
\begin{equation}\label{eq:power-loss-assumption}
 0\le V(\theta)s-f(\theta,s)\le C_1s^{1+\nu}
 \quad\text{for }\theta\in\T,\ 0\le s\le1.
\end{equation}
Let $u$ solve $\partial_tu=\Delta u+f(\theta+n\alpha,u)$
with $u_0:\Z\to[0,1]$ and $u_0(m_0)>0$ at a fixed site
$m_0\in\Z$. Set $\ell=m_0-c_*(4C_1+4)$.
For each $\sigma>0$, there are $C_2>0$ and $T_0\ge1$ such that
\begin{equation}\label{eq:rx-diffusive-nonlinear-lower}
 u(t,\lceil\ell+c_*t+\sigma\sqrt t\rceil;\theta)
 \ge C_2t^{-1}e^{-\mu_*\sigma\sqrt t}
 \quad\text{for }t\ge T_0,\ \theta\in\T.
\end{equation}
\end{lemma}

\begin{proof}
Use $E=E_*$, $\mu=\mu_*$, and $c=c_*$. Define
$D_0(t)=\{n\in\Z:n>\ell+ct\}$ for $t\ge0$.
Apply the linear estimates of Lemma~\ref{lem:straight-dirichlet-bounds}
with the correction bound $C_1$ just chosen, and denote the linear
Dirichlet solution on these domains by $w_\theta$.
Let $\mathcal H^D_\theta(t,s;n,j)$ be its evolution kernel, with
the value at each removed site set to zero. Spectral conjugation gives, for $0\le s<t$, $n\in D_0(t)$, and $j\in D_0(s)$,
\begin{equation}\label{eq:power-loss-linear-kernel}
 \mathcal H^D_\theta(t,s;n,j)
 =e^{E(t-s)-S(n;\theta)+S(j;\theta)}p^D_\theta(t,s;n,j).
\end{equation}
Choose $\kappa>0$ with $\kappa\le u_0(m_0)$ and
$\kappa\sup_{t,n,\theta}w_\theta(t,n)\le1/2$.
Let $z_\theta$ solve the nonlinear Dirichlet problem on $D_0(t)$
with initial value $\kappa\mathbf1_{\{m_0\}}$ and zero extension.
Comparison and \eqref{eq:power-loss-assumption} yield
$0\le z_\theta\le\kappa w_\theta$ and $z_\theta\le u$.
The comparison is preserved at each removal, since the removed
value of $z_\theta$ is set to zero.

On each interval between consecutive removals, variation of
constants applies to bounded operators on $\ell^\infty(D_0(t))$.
Concatenating these identities gives, by
\eqref{eq:power-loss-assumption},
\begin{equation}\label{eq:power-loss-duhamel-lower}
 \begin{aligned}
 z_\theta(t,n)&\ge\kappa w_\theta(t,n)
                          -C_1\kappa^{1+\nu}\mathcal D_\theta(t,n),\\
 \mathcal D_\theta(t,n)
 &=\int_0^t\sum_{j\in D_0(s)}
       \mathcal H^D_\theta(t,s;n,j)w_\theta(s,j)^{1+\nu}
                                                \,\mathrm ds
 \quad\text{for }t>0,\ n\in D_0(t).
 \end{aligned}
\end{equation}
All summands are nonnegative. The linear bound
\eqref{eq:straight-dirichlet-upper} and the bounded spatial
correction show that, with $\beta=3(1+\nu)/2$ and
$x=n-\ell-ct$,
\begin{equation}\label{eq:power-loss-duhamel-weight}
 \mathcal D_\theta(t,n)
 \le C_3e^{-\mu x}\int_0^t(1+s)^{-\beta}
       \sum_{\substack{j\in\Z\\j>\ell+cs}}p^D_\theta(t,s;n,j)
                         F_\nu(j-\ell-cs)\,\mathrm ds
 \quad\text{for }t>0,\ n\in D_0(t).
\end{equation}
Indeed, writing $z=j-\ell-cs$, the exponential factor in each
summand is bounded by
$C_4e^{E(t-s)-\mu(n-j)}e^{-(1+\nu)\mu z}
 =C_4e^{-\mu x}e^{-\mu\nu z}$, because $E=\mu c$.

Take $n=n_t=\lceil\ell+ct+\sigma\sqrt t\rceil$.
For $s\le t/2$, \eqref{eq:power-loss-early-kernel} bounds the
sum in \eqref{eq:power-loss-duhamel-weight} by $C_5t^{-1}$.
For $s\ge t/2$, \eqref{eq:power-loss-occupation} bounds its
time integral by a constant. Since $\beta>1$, we obtain
\begin{equation}\label{eq:power-loss-duhamel-relative}
 \begin{aligned}
 \mathcal D_\theta(t,n_t)
 &\le C_6e^{-\mu(n_t-\ell-ct)}
 \left(t^{-1}\int_0^{t/2}(1+s)^{-\beta}\,\mathrm ds
                                     +(1+t)^{-\beta}\right)\\
 &\le C_7t^{-1}e^{-\mu\sigma\sqrt t}
 \le C_8w_\theta(t,n_t)
 \quad\text{for }t\ge T_0,\ \theta\in\T.
 \end{aligned}
\end{equation}
The last inequality is \eqref{eq:straight-dirichlet-lower}.
Decrease $\kappa$, if needed, so that $C_1C_8\kappa^\nu\le1/2$.
By \eqref{eq:power-loss-duhamel-lower} and
\eqref{eq:power-loss-duhamel-relative},
$u(t,n_t;\theta)\ge\kappa w_\theta(t,n_t)/2$ for $t\ge T_0$.
The lower bound \eqref{eq:straight-dirichlet-lower} proves
\eqref{eq:rx-diffusive-nonlinear-lower}.
\end{proof}

\begin{lemma}\label{lem:rx-power-critical-front}
Assume \eqref{eq:curved-bounded-corrections}, and fix $\nu>0$.
For every $\theta\in\T$, there is an entire solution
$U_{\nu,\theta}:\R\times\Z\to(0,1)$ of
\begin{equation}\label{eq:rx-power-front-equation}
 \partial_tU_{\nu,\theta}
 =\Delta U_{\nu,\theta}
      +a_\theta(n)U_{\nu,\theta}(1-U_{\nu,\theta}^{\nu})
 \quad\text{for }t\in\R,\ n\in\Z.
\end{equation}
It satisfies $\partial_tU_{\nu,\theta}(t,n)>0$ for
$t\in\R$, $n\in\Z$, and $\theta\in\T$.
Put $\xi=n-ct$ for $t\in\R$ and $n\in\Z$.
There is $C_1\geq1$ such that
\begin{equation}\label{eq:rx-power-front-tail}
 C_1^{-1}(1+\xi)e^{-\mu\xi}
 \leq U_{\nu,\theta}(t,n)
 \leq C_1(1+\xi)e^{-\mu\xi},
\end{equation}
for $\theta\in\T$, $t\in\R$, and $n\in\Z$ with $\xi=n-ct\geq0$.
Moreover,
\begin{equation}\label{eq:rx-power-front-left}
 \lim_{R\to\infty}
 \sup_{\substack{t\in\R,\ n\in\Z,\ \theta\in\T\\
                  n-ct\leq-R}}
       |1-U_{\nu,\theta}(t,n)|=0.
\end{equation}
\end{lemma}

\begin{proof}
Set $E=E_*$, and use $q_\theta$ and $\zeta_\theta$ from
\eqref{eq:critical-front-coordinates}, and $r_\theta,d_\theta$ from
\eqref{eq:critical-front-increments}. The coefficient and clock
bounds give $C_2,C_3\geq1$ with
\begin{equation}\label{eq:rx-front-basic-bounds}
 \begin{gathered}
 C_2^{-1}\leq r_\theta(n),\ r_\theta(n)^{-1},\
       d_\theta(n)\leq C_2,\qquad Q_EP=-1,\\
 e^{-C_3-E\zeta_\theta(t,n)}
 \leq q_\theta(t,n)
 \leq e^{C_3-E\zeta_\theta(t,n)}
 \quad\text{for }t\in\R,\ n\in\Z,\ \theta\in\T.
 \end{gathered}
\end{equation}
Choose
$\varepsilon=\nu E/2$ and
$C_4=(2\varepsilon e^{\varepsilon C_2})^{-1}$, and define
\[
 F(z)=z+C_4(e^{-\varepsilon z}-1),\qquad
 G(z)=
 \begin{cases}0,&\text{for }z\leq0,\\F(z),&\text{for }z>0.
 \end{cases}
 \quad\text{for }z\in\R.
\]
Then $1/2\leq F'(z)\leq1$ on $[-C_2,\infty)$,
$F(z)\leq0$ on $[-C_2,0]$, and $z/2\leq G(z)\leq z$
on $[0,\infty)$. Exactly expanding the two exponential
increments, and using $Q_EP=-1$, gives
\begin{equation}\label{eq:rx-front-convex-remainder}
 \begin{split}
 -G'(\zeta)-Q_E(G(P-t))(n)
 &\leq-C_4e^{-\varepsilon\zeta}
   \big[r_\theta(n)
      (e^{-\varepsilon d_\theta(n)}-1+\varepsilon d_\theta(n))\\
 &\hspace{24mm}
  +r_\theta(n-1)^{-1}
      (e^{\varepsilon d_\theta(n-1)}-1-\varepsilon d_\theta(n-1))\big]\\
 &\leq-C_4C_5e^{-\varepsilon\zeta}
 \quad\text{for }\zeta=\zeta_\theta(t,n)>0,
 \end{split}
\end{equation}
where $C_5=\varepsilon^2e^{-\varepsilon C_2}/(2C_2^3)$.
The first inequality uses $G\geq F$ at the neighbours,
whose arguments belong to $[-C_2,\infty)$.
The last follows from
$e^{-x}-1+x\geq x^2e^{-x}/2$ for $x\geq0$.

Write $a_+=\max_{\T}V$. Choose $C_6\in(0,1]$ so small
that
\begin{equation}\label{eq:rx-front-amplitude-choice}
 \begin{gathered}
 a_+C_6^\nu e^{\nu C_3}
 \left(\frac{1+\nu}{e(\nu E-\varepsilon)}\right)^{1+\nu}
 \leq C_4C_5,\qquad
 \frac{C_6e^{C_3}}{eE}\leq\frac12.
 \end{gathered}
\end{equation}
Define $\underline U_\theta=C_6q_\theta G(\zeta_\theta)$.
By \eqref{eq:rx-front-basic-bounds}, it takes values in
$[0,1/2]$. Spectral conjugation gives
\[
 (\partial_t-\mathcal L_\theta)(q_\theta G(\zeta_\theta))
 =q_\theta[-G'(\zeta_\theta)-Q_E(G(P-t))]
 \quad\text{at every differentiability time}.
 \]
Consequently, at a site with $\zeta=\zeta_\theta(t,n)>0$,
the residual in \eqref{eq:rx-power-front-equation} is at most
\[
 -C_6C_4C_5q_\theta e^{-\varepsilon\zeta}
     +a_+C_6^{1+\nu}q_\theta^{1+\nu}\zeta^{1+\nu}\leq0.
\]
For the last inequality, divide by
$C_6q_\theta e^{-\varepsilon\zeta}$ and apply
\eqref{eq:rx-front-amplitude-choice}; the remaining factor
$\zeta^{1+\nu}e^{-(\nu E-\varepsilon)\zeta}$ has the displayed
maximum. Where $\zeta<0$, the value and time derivative
are zero and the discrete Laplacian is nonnegative.
Thus $\underline U_\theta$ is a subsolution.

Choose $C_7>C_2+1+1/E$ and $C_8\geq1$ so that
$C_8e^{-C_3}(C_7-C_2)\geq1$, and set
\[
 \overline U_\theta(t,n)=
 \begin{cases}
 1,&\text{for }\zeta_\theta(t,n)\leq0,\\
 \min\{1,C_8q_\theta(t,n)(\zeta_\theta(t,n)+C_7)\},
       &\text{for }\zeta_\theta(t,n)>0.
 \end{cases}
 \quad\text{for }t\in\R,\ n\in\Z,\ \theta\in\T.
\]
The affine expression solves the linear equation, by
$Q_EP=-1$. At a site where this expression is below one,
the neighbouring values of $\overline U_\theta$ are at most
their affine expressions. This follows from the cap when
the neighbouring argument is positive, and from
$C_8e^{-C_3}(C_7-C_2)\geq1$ when that argument lies in
$[-C_2,0]$. The nonlinear residual is therefore at least
$a_\theta\overline U_\theta^{1+\nu}\geq0$.
At a site with value one, the neighbouring values are at
most one and the reaction vanishes, which gives the same
sign. The two formulas agree near $\zeta_\theta=0$.
Moreover, the affine expression has time derivative
$C_8q_\theta[E(\zeta_\theta+C_7)-1]>0$ on its active branch.
Thus $\overline U_\theta$ is a time-nondecreasing supersolution.
Both functions are bounded and Lipschitz in time with values in
$\ell^\infty(\Z)$; all derivative bounds follow from
\eqref{eq:rx-front-basic-bounds}. Their almost-everywhere residual
inequalities therefore hold in integral comparison. Also
$0\leq\underline U_\theta\leq\overline U_\theta\leq1$.

For $T>0$, let $U_\theta^T:[-T,\infty)\times\Z\to[0,1]$
solve \eqref{eq:rx-power-front-equation} with value
$\overline U_\theta(-T,\cdot)$ at time $-T$. Comparison gives
$\underline U_\theta\leq U_\theta^T\leq\overline U_\theta$
for $t\geq-T$, and $U_\theta^{T_2}(t,n)\leq U_\theta^{T_1}(t,n)$
for $T_2>T_1>0$, $t\geq-T_1$, and $n\in\Z$. Their pointwise decreasing limit
$U_{\nu,\theta}$ exists. The solutions have uniformly bounded
time derivatives, because the vector field is bounded on
$[0,1]^{\Z}$. Passing to the integral equation at each
site by dominated convergence yields an entire classical
solution. The reaction $a_\theta s(1-s^\nu)$ is continuously
differentiable with a uniform derivative bound on $[0,1]$,
so this limit has the time regularity used below.

The nonlinear solution map is order preserving. Since
$\overline U_\theta(-T)\geq\overline U_\theta(-T-h)$ for
$h\geq0$, comparison gives
$U_\theta^T(t+h)\geq U_\theta^{T+h}(t)$ for
$h\geq0$ and $t\geq-T-h$.
Passing to the limit yields $\partial_tU_{\nu,\theta}\geq0$.
Strict heat comparison, applied from an earlier time to $U_{\nu,\theta}$
and $1-U_{\nu,\theta}$, gives $0<U_{\nu,\theta}<1$: the lower function is positive
far to the right, and the upper function is below one there.
The function $v=\partial_tU_{\nu,\theta}$ satisfies
\[
 \partial_tv=\Delta v+
 a_\theta(n)\big(1-(1+\nu)U_{\nu,\theta}^{\nu}\big)v
 \quad\text{for }t\in\R,\ n\in\Z.
\]
Its potential is bounded. If $v$ vanished at one point,
positivity of the heat kernel would force $v$ to vanish at
every site at every earlier time. Then $U_{\nu,\theta}$ would be constant
in time on that earlier half-line. The upper barrier tends
to zero as $t\to-\infty$ at each fixed site, contradicting
$U_{\nu,\theta}>0$. Hence $\partial_tU_{\nu,\theta}>0$.

The bounded corrections give
$|\zeta_\theta-\xi/c|\leq C_9$ and
$C_{10}^{-1}e^{-\mu\xi}\leq q_\theta\leq
C_{10}e^{-\mu\xi}$ for $\xi=n-ct$.
These estimates and the upper barrier give the upper half
of \eqref{eq:rx-power-front-tail}. For the lower half,
choose $h=C_9+1$ and use time monotonicity:
\[
 U_{\nu,\theta}(t,n)
 \geq C_6e^{-Eh}q_\theta(t,n)G(\zeta_\theta(t,n)+h)
 \geq C_{11}(1+\xi)e^{-\mu\xi},
\]
for $\theta\in\T$, $t\in\R$, and $n\in\Z$ with $\xi=n-ct\geq0$.
Here $\zeta_\theta+h\geq1+\xi/c$ and $G(z)\geq z/2$.
At time $s=P(n;\theta)-1$, the same lower barrier gives
$U_{\nu,\theta}(s,n)\geq C_{12}>0$, uniformly in $n$ and
$\theta$. The power reaction satisfies the weak KPP
assumptions, so Lemma~\ref{lem:weak-kpp-comparison} amplifies
this value to any prescribed $\eta\in(0,1)$ after a time
independent of $n$ and $\theta$. Since $t-s=1-\zeta_\theta(t,n)$,
the bounded correction gives \eqref{eq:rx-power-front-left}.
\end{proof}

\begin{lemma}\label{lem:rx-diffusive-to-region}
Assume \eqref{eq:curved-bounded-corrections}, the weak KPP
conditions \eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization},
and \eqref{eq:rx-power-assumption}. Suppose a solution of
\eqref{eq:weak-kpp-equation} with a fixed nonzero initial
sequence satisfies \eqref{eq:rx-diffusive-nonlinear-lower}.
Then, for every $\delta\in(0,1/2)$, there are $C_1>0$ and
$T_1\geq1$ such that
\begin{equation}\label{eq:rx-right-region}
 u(t,n;\theta)\geq1-\delta
 \quad\text{for }t\geq T_1,\ \theta\in\T,\
 n\in\Z,\ 0\leq n\leq b_*(t)-C_1.
\end{equation}
\end{lemma}

\begin{proof}
Set $E=E_*$. Fix $\sigma>0$, and retain the value of $\ell$ in the assumed
estimate \eqref{eq:rx-diffusive-nonlinear-lower}.
Choose $m_0\in\Z$ with $u_0(m_0)>0$.
Let $C_2$ be the constant in \eqref{eq:rx-power-assumption},
put $a_-=\min_{\T}V$, and choose
$\kappa=\min\{1/2,(a_-/C_2)^{1/\nu}\}>0$.
Define $B(t)=\ell+ct+\sigma\sqrt t$ and $J(t)=\lfloor B(t)\rfloor$
for $t\geq1$. Heat comparison over an elapsed time one and
\eqref{eq:rx-diffusive-nonlinear-lower} give
\begin{equation}\label{eq:rx-adjacent-diffusive-boundary}
 u(t,n;\theta)\geq C_3t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T_2,\ \theta\in\T,\
 n\in\Z,\ |n-B(t)|\leq2.
\end{equation}
Indeed, the difference between such an $n$ and
$\lceil B(t-1)\rceil$ belongs to a fixed finite set, and
the time-one heat kernel has a positive minimum on that
set. The nonnegative reaction permits this heat comparison.
Heat comparison from a site with $u_0(m_0)>0$, followed by
Lemma~\ref{lem:weak-kpp-comparison}, also gives
$u(t,0;\theta)\geq\kappa$ for all sufficiently large $t$,
uniformly in $\theta$. Fix $T_3\geq T_2$ so that this
holds, $J(t)\geq1$, and $\ell+\sigma\sqrt t\geq2$ for
$t\geq T_3$.

For $C_4\geq0$, set
\begin{equation}\label{eq:rx-delayed-power-front}
 \tau(t)=t-\frac{3}{2E}\log(1+t)-C_4,\qquad
 v_\theta(t,n)=\kappa U_{\nu,\theta}(\tau(t),n)
 \quad\text{for }t\geq T_3,\ n\in\Z.
\end{equation}
For $t\geq T_3$ and $n\in\Z$, using
$a_\theta(n)\kappa^{-\nu}\geq C_2$ gives
\begin{equation}\label{eq:rx-delayed-general-residual}
 \begin{split}
 &\partial_tv_\theta-\Delta v_\theta
          -f(\theta+n\alpha,v_\theta)\\
 &=-\frac{3\kappa}{2E(1+t)}
           \partial_tU_{\nu,\theta}(\tau(t),n)
       +R_f(\theta+n\alpha,v_\theta)
       -a_\theta(n)\kappa^{-\nu}v_\theta^{1+\nu}
 \leq0.
 \end{split}
\end{equation}
Here \eqref{eq:rx-power-assumption} and
Lemma~\ref{lem:rx-power-critical-front} give the final sign.
At the left boundary,
$v_\theta(t,0)\leq\kappa\leq u(t,0;\theta)$ for $t\geq T_3$.

For $|n-B(t)|\leq2$, the coordinate in the front tail equals
\[
 n-c\tau(t)=\ell+[n-B(t)]+\sigma\sqrt t
                  +\frac{3}{2\mu}\log(1+t)+cC_4\geq0.
\]
By \eqref{eq:rx-power-front-tail}, there is $C_5>0$,
independent of $C_4\geq0$, such that
\begin{equation}\label{eq:rx-delayed-boundary-upper}
 v_\theta(t,n)\leq
 C_5(1+C_4)e^{-EC_4}t^{-1}e^{-\mu\sigma\sqrt t}
 \quad\text{for }t\geq T_3,\ n\in\Z,\
       |n-B(t)|\leq2,\ \theta\in\T.
\end{equation}
The exponential contributes $(1+t)^{-3/2}$, while its
linear prefactor is at most $C_6(1+C_4)\sqrt t$.
Choose $C_4\geq1/E$ so large that the constant in
\eqref{eq:rx-delayed-boundary-upper} is at most $C_3$.
The right boundary $J(t)+1$ is then ordered by
\eqref{eq:rx-adjacent-diffusive-boundary}. At time $T_3$,
heat comparison supplies a positive lower bound for $u$
on the finite set $0\leq n\leq J(T_3)$, uniformly in
$\theta$. The upper tail in \eqref{eq:rx-power-front-tail}
shows that $v_\theta(T_3,n)$ tends to zero uniformly on
this set as $C_4\to\infty$. Increasing $C_4$ orders the
initial values and preserves the boundary order.

Finite-interval comparison applies on every interval
where $J$ is constant. When $J$ increases, the entering
site lies in $|n-B(t)|\leq2$, so its order follows from
the boundary estimates. Only finitely many entries occur
on a bounded time interval. Hence
\begin{equation}\label{eq:rx-power-interval-order}
 u(t,n;\theta)\geq\kappa U_{\nu,\theta}(\tau(t),n)
 \quad\text{for }t\geq T_3,\ \theta\in\T,\
 0\leq n\leq J(t),\ n\in\Z.
\end{equation}
The uniform limit \eqref{eq:rx-power-front-left} gives
$C_7>0$ with $U_{\nu,\theta}(s,n)\geq1/2$ whenever
$n-cs\leq-C_7$. Thus \eqref{eq:rx-power-interval-order}
yields
$u(t,n;\theta)\geq\kappa/2$ for
$0\leq n\leq b_*(t)-cC_4-C_7$ and sufficiently large $t$.

By Lemma~\ref{lem:weak-kpp-comparison}, choose a fixed
$T_\delta>0$ so that a value at least $\kappa/2$ at a site
becomes at least $1-\delta$ there after elapsed time
$T_\delta$, uniformly in the initial time, site, and phase.
Since $b_*(t+T_\delta)-b_*(t)\leq cT_\delta$, the last
estimate gives \eqref{eq:rx-right-region} with, for example,
$C_1=cC_4+C_7+cT_\delta+1$ and an increased time threshold.
\end{proof}

\begin{lemma}\label{lem:rx-general-upper}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic} and the
weak KPP conditions
\eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
For a fixed nonzero initial sequence with $M_{*,1}(u_0)<\infty$,
the solution of \eqref{eq:weak-kpp-equation} satisfies
\eqref{eq:critical-first-moment-upper} and
\eqref{eq:critical-first-moment-arrival-lower}.
\end{lemma}

\begin{proof}
Translate a site with positive initial value to zero. This changes
the phase by a fixed amount, preserves the moment condition, and
changes the final constants by a fixed amount. Use the parameters
$\ell,\rho,T$ and the curved boundary $b$ from
\eqref{eq:curved-boundary-definition}, and let $K$ be the constant
in Lemma~\ref{lem:curved-linear-bounds}.
Set $q_0(n)=u_0(n)\mathbf1_{\{n>\ell\}}$ for $n\in\Z$.
Since $\ell<0$, one has $q_0(0)=u_0(0)>0$.
Lemma~\ref{lem:curved-initial-first-moment} supplies the linear
Dirichlet solution $W_{q_0,\theta}$, a time $t_1$, and a strip
lower-bound constant $C_2>0$. Choose $t_0\geq t_1$ with
$b(t_0)+K>\ell$, and then choose
$A_0\geq\max\{C_2^{-1},e^{2t_0}\}$.
For $t\geq t_0$, $n\in\Z$, and $\theta\in\T$, define
$\overline u_\theta(t,n)$ to equal one on $n\leq b(t)+K$ and
to equal $\min\{1,A_0W_{q_0,\theta}(t,n)\}$ on the
remaining sites. By the strip lower bound, these definitions agree whenever
$K-1\leq n-b(t)\leq K+1$.

Where the cap is inactive, replacing neighbouring linear
values by smaller capped values can only increase the
supersolution residual. That residual is at least
$R_f(\theta+n\alpha,\overline u_\theta(t,n))\geq0$.
Where its value is one, the reaction vanishes and the
neighbouring values are at most one, so its residual is
nonnegative. At changes of the cap, the function is continuous
and piecewise differentiable, and the same inequalities hold
in the integral equation. The value of $\overline u_\theta$ is
one at sites adjacent to $b(t)+K$, while the underlying Dirichlet
evolution removes sites at $b(t)$. Consequently the same
supersolution comparison holds across all changes of the moving
domain.

At time $t_0$, a path staying at a site $n>b(t_0)+K$ is
admissible and gives
$W_{q_0,\theta}(t_0,n)\geq e^{-2t_0}u_0(n)$.
The choice of $A_0$ orders the initial sequence on these
sites, while the value one orders it elsewhere. Comparison gives
$u(t,n;\theta)\leq\overline u_\theta(t+t_0,n)$ for $t\geq0$,
$n\in\Z$, and $\theta\in\T$.
The linear upper estimate in
Lemma~\ref{lem:curved-initial-first-moment} then places all
levels $\eta\in[\delta,1-\delta]$ to the left of
$b_*(t)+C_1$, uniformly in $t\geq0$ and $\theta$.
This is \eqref{eq:critical-first-moment-upper}.
At a first arrival at $N$, the same pointwise estimate gives
$N\leq c_*\tau-\frac{3}{2\mu_*}\log(1+\tau)+C_3$.
First obtain $\tau\geq(N-C_3)/c_*$, then substitute this
bound in the logarithm. After increasing the constant for
bounded $N$, this proves
\eqref{eq:critical-first-moment-arrival-lower}.
\end{proof}

\begin{proof}[The power-bound case of Theorem~\ref{thm:rx-general-logarithmic}]
Lemma~\ref{lem:rx-diffusive-nonlinear-lower} gives the
diffusive lower bound, and
Lemma~\ref{lem:rx-diffusive-to-region} gives
\eqref{eq:rx-theorem-region}. Taking the integer part of
the right endpoint loses at most one and gives the lower
position bound. Lemma~\ref{lem:rx-general-upper} gives
the upper position bound and the lower arrival estimate.
For sufficiently large $t$, the region in
\eqref{eq:rx-theorem-region} contains zero. The pointwise
upper bound makes every site beyond a finite upper endpoint
smaller than $\delta$. Each relevant level set is therefore
nonempty and bounded above, so its supremum is a finite integer.

Put $\rho=3/(2\mu_*)$ and choose
$t_N=N/c_*+(\rho/c_*)\log(1+N)+C_3$ for $N\in\N$.
Direct substitution gives
$b_*(t_N)-N\to c_*C_3+\rho\log c_*$ as $N\to\infty$.
Choose $C_3$ so that this limit exceeds the constant in
\eqref{eq:rx-theorem-region}. For all large $N$,
that estimate yields $u(t_N,N;\theta)\geq1-\delta$,
uniformly in $\theta$. Thus $\tau_\eta(N;\theta)\leq t_N$
for $\eta\in[\delta,1-\delta]$. Heat comparison gives a
positive value, uniform in phase, on the finitely many
remaining sites at one fixed time. Uniform amplification
in Lemma~\ref{lem:weak-kpp-comparison} then gives a common
upper bound for their arrival times. Increasing $C_2$
proves \eqref{eq:rx-theorem-arrival}.
\end{proof}

\begin{lemma}\label{lem:rx-general-leading-tail}
Assume the hypotheses on $V$, $\alpha$ and $E_*$ in
Theorem~\ref{thm:bounded-corrections-logarithmic} and the weak
KPP conditions
\eqref{eq:weak-kpp-lipschitz}--\eqref{eq:weak-kpp-linearization}.
Fix $\theta_0\in\T$. Suppose a solution $u$ of
\eqref{eq:weak-kpp-equation} satisfies
$X_{\eta_0}^+(t;\theta_0)\leq b_*(t)+C_1$ for all $t\geq0$,
where $\eta_0\in(0,1)$ and $C_1\geq0$.
Then, for every $\kappa\in(0,\mu_*)$, there is $C_2(\kappa)>0$
such that
\begin{equation}\label{eq:rx-general-leading-tail}
 u(t,n;\theta_0)\leq C_2(\kappa)e^{-\kappa(n-b_*(t))}
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}
\end{lemma}

\begin{proof}
Suppress the fixed phase in $u$. Uniform amplification in
Lemma~\ref{lem:weak-kpp-comparison} implies that, for every
$\eta\in(0,\eta_0)$, there is $T_\eta>0$ such that
$u(t,n)\geq\eta$ implies $u(t+T_\eta,n)\geq\eta_0$.
Since $b_*(t+T_\eta)-b_*(t)\leq c_*T_\eta$, it follows that
\begin{equation}\label{eq:rx-small-level-region}
 u(t,n)<\eta
 \quad\text{for }t\geq0,\ n>b_*(t)+C_3(\eta),\qquad
 C_3(\eta)=C_1+c_*T_\eta.
\end{equation}
Define
\[
 \omega(\eta)=
 \sup_{\substack{\vartheta\in\T\\0<s\leq\eta}}
       \frac{R_f(\vartheta,s)}s
 \quad\text{for }\eta\in(0,1).
\]
The weak KPP conditions give $0\leq\omega(\eta)\to0$ as
$\eta\downarrow0$.

Use the positive spectral function $\Phi_E$ and its logarithms
$A_E=\log\Phi_E$, $B_E=\partial_EA_E$ from
Lemma~\ref{lem:dual-critical-weight-bounds}. Put
$w(E)=1/\mu_V'(E)$ and $g(E)=E-w(E)\mu_V(E)$.
For $E<E_*$ sufficiently close to $E_*$, concavity of
$\mu_V$ and the critical identity give $w(E)<c_*$,
$g(E)>0$, and
$g(E)/(c_*-w(E))\to\mu_*$ as $E\uparrow E_*$.
Thus, for a fixed $\kappa\in(0,\mu_*)$, we may choose
$E<E_*$, $\eta>0$, $\varepsilon_0>0$, and
$\beta\in(0,1)$ such that
\begin{equation}\label{eq:rx-tail-parameter-choice}
 g_0=g(E)-\omega(\eta)-\varepsilon_0>0,\qquad
 \frac{\beta g_0}{c_*-w(E)}>\kappa.
\end{equation}

The path estimates in the proof of
Lemma~\ref{lem:one-level-subcritical-leading-tail} depend only
on the spectral operator. To apply them at the chosen energy,
let $Z$ have generator
$Q_E^-$ from \eqref{eq:dual-weight-generator}. Its rates
are bounded above and below, $Q_E^-B_E=1$, and
$B_E(Z_s)-B_E(Z_0)-s$ has quadratic variation at most
$C_4s$. The uniform spatial means for $A_E$ and $B_E$
therefore give \eqref{eq:dual-physical-tube-exit} by Doob's
inequality. Define
$m(n,s)=\min\{j:B_E(j)-B_E(n)\geq s\}$.
The bounded positive increments give
$m(n,s)-n=w(E)s+o(s)$, uniformly in $n$.
The Green expansion in Theorem~\ref{thm:ap-green}, applied
to the reflected potential at this bounded clock error,
gives \eqref{eq:dual-inverse-clock-local-lower}.
For a fixed $\varepsilon>0$, define
\[
 \mathcal A_{n,s}=
 \left\{Z_s=m(n,s),\
    \sup_{0\leq q\leq s}|Z_q-n-w(E)q|\leq\varepsilon s\right\}
 \quad\text{for }n\in\Z,\ s>0.
\]
Subtracting the tube exit probability $O(s^{-1})$ from
its endpoint probability of order $s^{-1/2}$ yields
\begin{equation}\label{eq:rx-tail-path-estimates}
 \mathbb P_n^E(\mathcal A_{n,s})\geq C_5s^{-1/2},\qquad
 \frac{\Phi_E(n)}{\Phi_E(m(n,s))}
       \geq e^{-(w(E)\mu_V(E)+\varepsilon_0)s},
\end{equation}
for $n\in\Z$ and all sufficiently large $s$.
The constants and time threshold are uniform in the site and phase.
The second estimate follows from the uniform mean for
$A_E$ and $m(n,s)-n=w(E)s+o(s)$.

Choose
$\varepsilon=(1-\beta)(c_*-w(E))/(2\beta)$.
For $z=n-b_*(t)-C_3(\eta)>0$, set
$s=\beta z/(c_*-w(E))$.
On $\mathcal A_{n,s}$,
\[
 Z_q-b_*(t+q)-C_3(\eta)
 \geq z-(c_*-w(E))q-\varepsilon s
 \geq(1-\beta)z/2>0
 \quad\text{for }0\leq q\leq s.
\]
Thus $u(t+q,Z_q)<\eta$ on these paths, by
\eqref{eq:rx-small-level-region}.

For $u(t,n)>0$, write the equation as a linear equation
with its actual bounded potential
$V(\theta_0+n\alpha)-R_f(\theta_0+n\alpha,u(t,n))/u(t,n)$.
At a point with $u=0$, define the ratio to be zero.
It is bounded and extends continuously at zero by the
uniform linearization assumption. Comparing the path law
of $Z$ with the symmetric walk gives the likelihood ratio
in \eqref{eq:dual-forward-path-likelihood}; it depends only
on $\Phi_E$ and $V$. The forward solution kernel therefore
gives, after retaining the starting site $n$ and the event
$\mathcal A_{n,s}$,
\begin{equation}\label{eq:rx-general-forward-kernel}
 \begin{split}
 u(t+s,m(n,s))
 &\geq u(t,n)e^{Es}
       \frac{\Phi_E(n)}{\Phi_E(m(n,s))}
       \mathbb E_n^E\!\left[
        e^{-\int_0^s R_f(\theta_0+\alpha Z_q,u(t+q,Z_q))
                                 /u(t+q,Z_q)\,\mathrm dq}
                      \mathbf1_{\mathcal A_{n,s}}\right]\\
 &\geq u(t,n)e^{(E-\omega(\eta))s}
       \frac{\Phi_E(n)}{\Phi_E(m(n,s))}
                         \mathbb P_n^E(\mathcal A_{n,s}),
 \end{split}
\end{equation}
for $t\geq0$ and $n\in\Z$ with $z=n-b_*(t)-C_3(\eta)>0$, where $s=\frac{\beta z}{c_*-w(E)}$.
This forward kernel solves the equation in its terminal
variable because the underlying walk is symmetric; conditioning
on the final short time interval proves the assertion directly.
The definition of the ratio at zero makes the formula valid
also for initial zero values. The left side of
\eqref{eq:rx-general-forward-kernel} is at most $\eta$.
By \eqref{eq:rx-tail-path-estimates},
$u(t,n)\leq C_6\sqrt s\,e^{-g_0s}$ for all large $z$.
The strict inequality in \eqref{eq:rx-tail-parameter-choice}
absorbs the factor $\sqrt s$ and gives
$u(t,n)\leq C_7e^{-\kappa z}$. The bound $u\leq1$ covers
bounded and negative $z$. Absorbing the fixed shift
$C_3(\eta)$ proves \eqref{eq:rx-general-leading-tail}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rx-exact-moment}]
Sufficiency follows from Lemma~\ref{lem:rx-general-upper}.
For necessity, define
$v(t,n)=u(t+T_1,n;\theta_0)$ for $t\geq0$.
Since $b_*(t+T_1)-b_*(t)\leq c_*T_1$, this solution
satisfies the hypothesis of Lemma~\ref{lem:rx-general-leading-tail}
at every $t\geq0$. The nonnegative reaction and the no-jump
term of the heat kernel give
\begin{equation}\label{eq:rx-time-shift-lower}
 v(0,n)\geq e^{-2T_1}u_0(n)
 \quad\text{for }n\in\Z.
\end{equation}
It is therefore enough to prove $M_{*,1}(v(0,\cdot))<\infty$.

Use the weights $\Phi_E$ and $B_E$ of
Lemma~\ref{lem:dual-critical-weight-bounds} at phase $\theta_0$.
Choose $C_2>0$ and $\delta_0>0$ as in that lemma. Put
$E=E_*-\delta$ and $k_\delta=\mu_*-\delta/c_*-C_2\delta^2$
for $0<\delta\leq\delta_0$.
Decrease $\delta_0$ so that $E_*-\delta_0>\lambda_1(V)$ and
$k_\delta\geq\mu_*/2$ throughout this interval.
Choose $C_3,C_4,C_5>0$ large enough that the weight bounds read
\begin{equation}\label{eq:rx-spectral-weight-bounds}
 \begin{gathered}
 \Phi_E(n)\leq C_3e^{k_\delta n},\qquad
 0\leq B_E(n)\leq n/c_*+C_3(1+\delta n)
 \quad\text{for }n\geq0,\\
 B_E(n)<0,\qquad |B_E(n)|\leq C_4|n|,\qquad
 \Phi_E(n)\leq C_5e^{-|n|/C_5}
 \quad\text{for }n<0,\\
 E-c_*k_\delta=c_*C_2\delta^2>0
 \quad\text{for }0<\delta\leq\delta_0.
 \end{gathered}
\end{equation}
For $t\geq0$ and $E_*-\delta_0\leq E<E_*$, define the absolutely convergent sums
\begin{equation}\label{eq:rx-weighted-sums}
 \begin{split}
 F(E,t)&=\sum_{n\in\Z}\Phi_E(n)v(t,n),\\
 G(E,t)&=\sum_{n\in\Z}
       \Phi_E(n)R_f(\theta_0+n\alpha,v(t,n)).
 \end{split}
\end{equation}
For fixed $E$, choose $\kappa\in(k_\delta,\mu_*)$ in
\eqref{eq:rx-general-leading-tail}. On $n\geq0$, write
$x=n-b_*(t)$ and sum
$e^{k_\delta x}\min\{1,C_6(\kappa)e^{-\kappa x}\}$.
The sum is uniformly bounded over all translates of the
integer lattice. The negative-half-line sum is bounded
by \eqref{eq:rx-spectral-weight-bounds}. Since $b_*$ is
bounded below, these estimates give
\begin{equation}\label{eq:rx-weighted-growth}
 F(E,t)\leq C_7(E)e^{k_\delta b_*(t)}
 \quad\text{for }t\geq0.
\end{equation}
They also justify time differentiation on compact time
intervals: the equation bounds $|\partial_tv(t,n)|$ by a
constant times $v(t,n-1)+v(t,n)+v(t,n+1)$, and the same
exponential bound applies after each one-site translation.
All shifted sums are absolutely convergent. Summing the
equation and using the symmetry of $\Delta$ and
$\mathcal L_{\theta_0}\Phi_E=E\Phi_E$ therefore gives
\begin{equation}\label{eq:rx-weighted-time-identity}
 \partial_tF(E,t)=EF(E,t)-G(E,t)
 \quad\text{for }t>0,\ E_*-\delta_0\leq E<E_*.
\end{equation}
By the last line of \eqref{eq:rx-spectral-weight-bounds}
and \eqref{eq:rx-weighted-growth},
$e^{-Et}F(E,t)\to0$ as $t\to\infty$.
Integrating \eqref{eq:rx-weighted-time-identity} gives
the exact identity
\begin{equation}\label{eq:rx-exact-weighted-identity}
 F(E,0)=\int_0^\infty e^{-Et}G(E,t)\,\mathrm dt
 \quad\text{for }E_*-\delta_0\leq E<E_*.
\end{equation}

Fix one exponent
$\kappa_0\in(\mu_* /(1+\nu),\mu_*)$.
By \eqref{eq:rx-power-assumption} and
\eqref{eq:rx-general-leading-tail}, there is $C_8>0$ with
\begin{equation}\label{eq:rx-loss-spatial-domination}
 R_f(\theta_0+n\alpha,v(t,n))
 \leq C_8\min\{1,e^{-(1+\nu)\kappa_0(n-b_*(t))}\}
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}
On every compact energy interval contained in
$(E_*-\delta_0,E_*)$, the integrand in
\eqref{eq:rx-exact-weighted-identity} and its formal energy
derivative are dominated in absolute value by
$C_9(1+t)e^{-C_{10}t}$, with positive constants depending
on that interval. To verify this, on $n\geq0$ combine
\eqref{eq:rx-spectral-weight-bounds} and
\eqref{eq:rx-loss-spatial-domination}, and sum
$(1+|x|)e^{k_\delta x}
       \min\{1,e^{-(1+\nu)\kappa_0x}\}$
over $x=n-b_*(t)$. This sum is uniformly finite because
$k_\delta\geq\mu_*/2$ and
$(1+\nu)\kappa_0-k_\delta\geq
 (1+\nu)\kappa_0-\mu_*>0$.
The factor $|B_E(n)|+t$ is at most
$C_{11}(1+t+|x|)$. Multiplying by
$e^{-Et}e^{k_\delta b_*(t)}$ gives exponential decay
uniformly on the chosen energy interval.
On $n<0$, the absolute sum is bounded by
$C_{12}(1+t)e^{-Et}$, using
\eqref{eq:rx-spectral-weight-bounds} and $0\leq v\leq1$.
Here $E>\lambda_1(V)\geq\min_{\T}V>0$.

Termwise differentiation of $F(E,0)$ is justified by choosing
in \eqref{eq:rx-general-leading-tail} an exponent larger
than all $k_\delta$ in a small neighbourhood of the fixed
energy. The derivative is
$\sum_n\Phi_E(n)B_E(n)v(0,n)$, with an absolutely convergent
sum. Since the nonlinear solution and $R_f$ are independent
of $E$, the preceding domination justifies differentiation
of the integral and sum in \eqref{eq:rx-exact-weighted-identity}.
Thus, for $E_*-\delta_0<E<E_*$,
\begin{equation}\label{eq:rx-energy-derivative}
 \partial_EF(E,0)=
 \int_0^\infty e^{-Et}
 \sum_{n\in\Z}
 \Phi_E(n)R_f(\theta_0+n\alpha,v(t,n))
                          (B_E(n)-t)\,\mathrm dt.
\end{equation}

The terms with $n<0$ in \eqref{eq:rx-energy-derivative}
are nonpositive. For $n\geq0$, let
$x=n-b_*(t)$, $x_+=\max\{x,0\}$, and $\rho=3/(2\mu_*)$. The bound for $B_E$
gives
\begin{equation}\label{eq:rx-clock-time-difference}
 \begin{split}
 B_E(n)-t
 &\leq C_3+C_3c_*\delta t
   -\rho(1/c_*+C_3\delta)\log(1+t)
   +(1/c_*+C_3\delta)x\\
 &\leq C_{13}(1+\delta t+x_+)
 \quad\text{for }t\geq0,\ n\geq0,\ 0<\delta\leq\delta_0.
 \end{split}
\end{equation}
Combining this estimate with
\eqref{eq:rx-loss-spatial-domination}, and using the same
uniform translated-lattice sum, yields
\[
 \sum_{n\geq0}\Phi_E(n)R_f(\theta_0+n\alpha,v(t,n))
                 (B_E(n)-t)
 \leq C_{14}e^{k_\delta b_*(t)}(1+\delta t)
 \quad\text{for }t\geq0,\ 0<\delta\leq\delta_0.
\]
Put $C_{15}=c_*C_2>0$ and
$q_\delta=\rho(\delta/c_*+C_2\delta^2)$ for $0<\delta\leq\delta_0$.
Consequently \eqref{eq:rx-energy-derivative} gives
\begin{equation}\label{eq:rx-uniform-energy-derivative}
 \partial_EF(E_*-\delta,0)
 \leq C_{14}\int_0^\infty e^{-C_{15}\delta^2t}
                 (1+t)^{-3/2+q_\delta}(1+\delta t)\,\mathrm dt
 \quad\text{for }0<\delta\leq\delta_0,
\end{equation}
Decrease $\delta_0$ so that $0\leq q_\delta\leq1/4$.
The integral without $\delta t$ is at most four, and the
portion of the other term with $t\leq1$ is bounded.
Define $\Gamma(s)=\int_0^\infty y^{s-1}e^{-y}\,\mathrm dy$
for $s>0$. For the remaining part,
\begin{equation}\label{eq:rx-gamma-damping}
 \begin{split}
 \delta\int_1^\infty
 t(1+t)^{-3/2+q_\delta}e^{-C_{15}\delta^2t}\,\mathrm dt
 &\leq
 \delta\int_0^\infty t^{-1/2+q_\delta}
                          e^{-C_{15}\delta^2t}\,\mathrm dt\\
 &=C_{15}^{-1/2-q_\delta}\delta^{-2q_\delta}
                      \Gamma(1/2+q_\delta)\leq C_{16}
 \quad\text{for }0<\delta\leq\delta_0.
 \end{split}
\end{equation}
The final bound follows from $q_\delta=O(\delta)$
and $\delta\log(1/\delta)\to0$. Thus
$\partial_EF(E_*-\delta,0)\leq C_{17}$ uniformly as
$\delta\downarrow0$.

The negative part of the differentiated initial sum is
uniformly bounded in absolute value:
\[
 \sum_{n<0}\Phi_E(n)|B_E(n)|v(0,n)
 \leq C_4C_5\sum_{j\geq1}j e^{-j/C_5}<\infty
 \quad\text{for }E_*-\delta_0\leq E\leq E_*.
\]
Therefore the nonnegative sums
$\sum_{n\geq1}\Phi_{E_*-\delta}(n)
 B_{E_*-\delta}(n)v(0,n)$ have a common finite upper bound.
Continuity in energy and Fatou's lemma give
$\sum_{n\geq1}\Phi_{E_*}(n)B_{E_*}(n)v(0,n)<\infty$.
By the critical weight bounds,
$\Phi_{E_*}(n)\geq C_{18}^{-1}e^{\mu_*n}$ and
$B_{E_*}(n)\geq C_{19}^{-1}n$ for $n\geq1$.
It follows that
$\sum_{n\geq1}ne^{\mu_*n}v(0,n)<\infty$.
The term at zero and the negative-half-line sum are finite
because $0\leq v\leq1$. Thus $M_{*,1}(v(0,\cdot))<\infty$.
Finally, \eqref{eq:rx-time-shift-lower} gives
$M_{*,1}(u_0)<\infty$, as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rx-moment-criteria}\textup{(i)}]
If $M_{\mathcal U}<\infty$, define
$g_{u_0}(n)=\max\{u_0(n),\mathbf1_{\{0\}}(n)\}$ for $n\in\Z$.
Then $g_{u_0}(0)=1$ and
$M_{*,1}(g_{u_0})\le M_{\mathcal U}+1$.
In Lemma~\ref{lem:rx-general-upper}, the strip lower bound,
the cap multiplier, and the initial comparison time are therefore
common to $\{g_{u_0}:u_0\in\mathcal U\}$. Its linear upper bound depends on
the initial sequence only through that common first-moment bound.
Comparison gives the common upper position and lower arrival
estimates for the original family.

Conversely, suppose that \eqref{eq:uniform-family-one-sided-test}
holds with a common level, constant, and time threshold.
The time shift \eqref{eq:rx-time-shift-lower} is uniform in the
datum and phase. The proof of Lemma~\ref{lem:rx-general-leading-tail}
then gives a common constant for each fixed exponent
$0<\kappa<\mu_*$: its amplification time depends only on the fixed
reaction and the two levels, while its spectral path estimates
are uniform in the phase. Choose one
$\kappa_0\in(\mu_* /(1+\nu),\mu_*)$ for the entire family.
The spatial domination \eqref{eq:rx-loss-spatial-domination},
the derivative bound \eqref{eq:rx-uniform-energy-derivative}, and
the integral estimate \eqref{eq:rx-gamma-damping} have common
constants. Fatou's lemma in the proof of
Proposition~\ref{prop:rx-exact-moment} consequently gives a common
bound for $M_{*,1}(u_0)$. This proves the first equivalence
even when the phase in \eqref{eq:uniform-family-one-sided-test}
depends on $u_0$.

If also $m_{\mathcal U}>0$, the tail estimates
\eqref{eq:uniform-family-tail-choices} and the finite sum in
\eqref{eq:uniform-family-seed-size} provide a common positive
value at some site in a fixed finite set. Apply
Theorem~\ref{thm:rx-general-logarithmic} to the corresponding
finite family of single-site initial sequences and then use
comparison. This gives the uniform lower position, interior,
and upper arrival estimates. For the converse, the inequality
$f(\vartheta,s)\le V(\vartheta)s$ preserves the linear comparison
\eqref{eq:uniform-family-mass-linear-bound}. Evaluating it at
the common time and a level site supplied by
\eqref{eq:uniform-family-two-sided-test} gives the same positive
lower bound for $M_{*,0}(u_0)$ as in the proof of
Theorem~\ref{prop:uniform-initial-family-moments}.
Thus $m_{\mathcal U}>0$, which completes both the second
equivalence and the uniform estimates.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-power-reaction-leading-edge}]
The upper comparisons in Proposition~\ref{prop:r6-leading-edge}
and Proposition~\ref{prop:r6-leading-gaussian-upper} use the
same linear Dirichlet evolutions. At an uncapped site their
supersolution residual is now at least
$V(\theta+n\alpha)v-f(\theta+n\alpha,v)\geq0$.
At a capped site $v=1$, its reaction vanishes and its neighbours
are at most one. The initial order and the comparisons across cap changes and
site removals remain valid. Thus both upper estimates have the
asserted constants;
these constants use only the linear upper bound on the reaction.

Enlarge the constant $C_1$ in \eqref{eq:rx-power-assumption}
so that $C_1\geq1$ also bounds \eqref{eq:curved-bounded-corrections}.
Fix $A>0$ and a pair $(m,a)$ with $m\in\Z$ and
$0<a\leq u_0(m)$, and set $\ell_0=m-c_*(4C_1+4)$. Under
\eqref{eq:rx-power-assumption},
Lemma~\ref{lem:rx-diffusive-nonlinear-lower} supplies
\eqref{eq:r6-diffusive-boundary-input} with $\sigma=2A+1$.
Let $U_{\nu,\theta}$ be the solution of
\eqref{eq:rx-power-front-equation} given by
Lemma~\ref{lem:rx-power-critical-front}. Write
$a_-=\min_\T V$, and choose
\[
 \kappa=\min\{1/2,(a_-/C_1)^{1/\nu}\}>0.
\]
Set $\tau(t)=t-3\log(1+t)/(2E_*)-H$ and
$v_\theta(t,n)=\kappa U_{\nu,\theta}(\tau(t),n)$.
By \eqref{eq:rx-loss-definition}, its residual in the general
reaction equation is exactly
\[
 -\frac{3\kappa}{2E_*(1+t)}
       \partial_tU_{\nu,\theta}(\tau(t),n)
 +R_f(\theta+n\alpha,v_\theta)
 -a_\theta(n)\kappa^{-\nu}v_\theta^{1+\nu}\leq0.
\]
This follows from the time monotonicity of the power front and
$a_\theta(n)\kappa^{-\nu}\geq C_1$.
The nonnegative reaction permits heat comparison; the weak KPP
amplification lemma gives $u(t,0;\theta)\geq\kappa$ after a
fixed time. The two-sided polynomial tail of $U_{\nu,\theta}$
then supplies precisely the boundary and initial comparisons
proved in \eqref{eq:r6-boundary-strip-input}--\eqref{eq:r6-full-interval-comparison}.
Consequently, for a suitable $H$ and $T$,
\[
 u(t,n;\theta)\geq\kappa U_{\nu,\theta}(\tau(t),n)
 \quad\text{for }t\geq T,\ 0\leq n\leq
 \lfloor\ell_0+c_*t+(2A+1)\sqrt t\rfloor.
\]
On $0\leq z=n-b_*(t)\leq A\sqrt{1+t}$, the front coordinate
is $z+c_*H$. Its lower tail proves
\eqref{eq:r6-leading-lower}, with exactly the same range argument
as before. Every constant is uniform in phase and depends on the
datum only through $(m,a)$.

For the small-level position formula, repeat the explicit
inversion in Corollary~\ref{cor:r6-small-level-position-part}. The final
bounded range of levels uses
Theorem~\ref{thm:rx-general-logarithmic} in place of the logistic
theorem. The remaining inversion uses the same two pointwise bounds.
\end{proof}

\begin{lemma}\label{lem:r6-log-reaction-diffusive-lower}
Assume \eqref{eq:curved-bounded-corrections}, the weak KPP conditions,
and \eqref{eq:r6-log-reaction-assumption}. Fix $m_0\in\Z$ with
$u_0(m_0)>0$. Enlarge $C_1\geq1$ to include the bound in
\eqref{eq:curved-bounded-corrections}, and put
$\ell=m_0-c_*(4C_1+4)$. For every $\sigma>0$, there are
$C_2>0$ and $T\geq1$ such that
\begin{equation}\label{eq:r6-log-reaction-diffusive-lower}
 u(t,\lceil\ell+c_*t+\sigma\sqrt t\rceil;\theta)
 \geq C_2t^{-1}e^{-\mu_*\sigma\sqrt t}
 \quad\text{for }t\geq T,\ \theta\in\T.
\end{equation}
The constants depend on the initial sequence only through
$m_0$ and the positive value $u_0(m_0)$.
\end{lemma}

\begin{proof}
Write $E=E_*$, $\mu=\mu_*$, and $c=c_*$, and set
$P(n;\theta)=P_{E_*}(n;\theta)$ for $n\in\Z$ and $\theta\in\T$.
Let $w_\theta$ be
the linear Dirichlet solution with initial value
$\mathbf1_{\{m_0\}}$ on the domains
$D_0(s)=\{j\in\Z:j>\ell+cs\}$, as in
Lemma~\ref{lem:straight-dirichlet-bounds}. Use its row kernel
$p^D_\theta$ from Lemma~\ref{lem:power-loss-killed-occupation},
and denote its linear evolution kernel by $\mathcal H^D_\theta$,
as in \eqref{eq:power-loss-linear-kernel}.
Choose $p_0$ with $2<p_0<\min\{p,3\}$, and put
$\varepsilon=p-p_0>0$. For $z=j-\ell-cs>0$, define
$W_\theta(s,j)=e^{\mu z}w_\theta(s,j)$.
The straight-boundary upper bound and the unrestricted Green estimate
give $C_3,C_4>0$ such that
\begin{equation}\label{eq:r6-log-reaction-two-linear-bounds}
 W_\theta(s,j)\leq C_3\min\left\{
  \frac{1+z}{(1+s)^{3/2}},
  \frac{1}{\sqrt{1+s}}
       \exp\left(-\frac{C_4z^2}{1+s+z}\right)\right\},
\end{equation}
for $s\geq0$, $j\in D_0(s)$, and $\theta\in\T$.
Here is the deduction of the second estimate. For large $s$, the
distance $N=j-m_0=cs+z-(m_0-\ell)$ is positive and comparable
to $s+z$. Moreover,
$P(j;\theta)-P(m_0;\theta)-s=(z-(m_0-\ell))/c+O(1)$,
uniformly in the phase. Therefore \eqref{eq:ap-green-global} gives
the exponential factor in \eqref{eq:r6-log-reaction-two-linear-bounds}
when $z$ exceeds a fixed constant. For bounded $z$, its prefactor follows from the
same estimate with its exponential factor replaced by one.
Conjugation contributes a bounded factor times $e^{-\mu z}$.
For bounded $s$, the same reasoning applies when $N$ is large;
the remaining bounded values of $N$ and $z$ are covered by
the bounded linear semigroup. This proves
\eqref{eq:r6-log-reaction-two-linear-bounds} on its full range.

Choose a fixed $B\geq1$ so large that
\begin{equation}\label{eq:r6-log-reaction-log-lower}
 w_\theta(s,j)\leq B/2,\qquad
 1+\log\frac{B}{w_\theta(s,j)}
 \geq C_5\bigl(1+z+\log(1+s)\bigr),
\end{equation}
for $s\geq0$, $j\in D_0(s)$, and $\theta\in\T$
whenever $w_\theta(s,j)>0$, with some $C_5>0$.
Indeed, the first estimate in
\eqref{eq:r6-log-reaction-two-linear-bounds} and the boundedness
of $(1+z)e^{-\mu z/2}$ give this choice. Values with $w_\theta=0$
will contribute zero to the expressions below.

We first prove the occupation estimate
\begin{equation}\label{eq:r6-log-reaction-occupation}
 \int_0^t\sum_{j\in D_0(s)}p^D_\theta(t,s;n,j)
              (1+j-\ell-cs)^{1-p_0}\,\mathrm ds
 \leq C_6(1+x)^{3-p_0},
\end{equation}
for $t\geq0$, $n\in D_0(t)$, and $\theta\in\T$, with $x=n-\ell-ct$.
For the row path $X$ with generator $Q_{E_*}$, let
$\tau=\inf\{r\geq0:X_r\leq\ell+c(t-r)\}$ and set
$h_r=P(X_r;\theta)+r-t-\ell/c$. The clock identity $Q_{E_*}P=-1$
cancels the linear part of the generator applied to a function of
$h_r$. The rate and increment bounds in Lemma~\ref{lem:clock}
and the bounded clock correction give a fixed $L>1$ such that
$h_r+L\geq1$ before exit and at exit, and
$h_r+L\leq C_7(1+X_r-\ell-c(t-r))$ before exit.
For $h\geq1-L$, put $H(h)=(h+L)^{3-p_0}-1$.
Its second derivative is
$-(3-p_0)(p_0-2)(h+L)^{1-p_0}$.
Taylor's formula for the two bounded jumps consequently gives
\[
 (\partial_r+Q_{E_*})H(h_r)
 \leq-C_8(1+X_r-\ell-c(t-r))^{1-p_0}
 \quad\text{for }r<\tau.
\]
The constant is positive because both jump rates and the absolute
clock increments have uniform positive lower bounds. Stop first
at $\tau$, a fixed time, and a finite spatial boundary. Dynkin's
formula and $H\geq0$ bound the expected occupation by
$C_8^{-1}H(h_0)\leq C_6(1+x)^{3-p_0}$.
Fatou's lemma removes the spatial stopping boundary, since the
bounded jump rates give nonexplosion. Tonelli's theorem and the
change of variables $s=t-r$ prove
\eqref{eq:r6-log-reaction-occupation}.

Define
\begin{equation}\label{eq:r6-log-reaction-duhamel-weight}
 \mathcal D_\theta(t,n)=
 \int_0^t\sum_{j\in D_0(s)}
 \mathcal H^D_\theta(t,s;n,j)
 \frac{w_\theta(s,j)}{(1+\log(B/w_\theta(s,j)))^{p_0}}
 \,\mathrm ds,
\end{equation}
for $t>0$, $n\in D_0(t)$, and $\theta\in\T$,
with the quotient defined as zero when $w_\theta(s,j)=0$.
For $t>0$ and $n\in D_0(t)$, with $x=n-\ell-ct$,
the conjugation formula \eqref{eq:power-loss-linear-kernel} and
\eqref{eq:r6-log-reaction-log-lower} imply
\begin{equation}\label{eq:r6-log-reaction-duhamel-reduction}
 \mathcal D_\theta(t,n)
 \leq C_9e^{-\mu x}\int_0^t
 \sum_{j\in D_0(s)}p^D_\theta(t,s;n,j)
       \frac{W_\theta(s,j)}{(1+z+\log(1+s))^{p_0}}\,\mathrm ds,
 \quad z=j-\ell-cs.
\end{equation}

Take $n=n_t:=\lceil\ell+ct+\sigma\sqrt t\rceil$ and
$x_t=n_t-\ell-ct$. On $0\leq s\leq t/2$ and
$0<z\leq ct/4$, the first-visit calculation in the proof of
\eqref{eq:power-loss-early-kernel} gives
\begin{equation}\label{eq:r6-log-reaction-early-row}
 p^D_\theta(t,s;n_t,j)\leq C_{10}t^{-1}(1+z)
 \quad\text{for }t\geq T_0,\ 0\leq s\leq t/2,\ 0<z\leq ct/4.
\end{equation}
The two bounds in \eqref{eq:r6-log-reaction-two-linear-bounds}
give, uniformly over every translate of the positive integer lattice,
\begin{equation}\label{eq:r6-log-reaction-integrable-source}
 \sum_{j\in D_0(s)}
 \frac{(1+z)W_\theta(s,j)}{(1+z+\log(1+s))^{p_0}}
 \leq C_{11}\left[
 (1+s)^{-p_0/2}\bigl(\log(2+s)\bigr)^{3-p_0}
 +(1+s)^{-2}\right],
\end{equation}
for $s\geq0$ and $\theta\in\T$.
To verify this estimate, split at
$z=\sqrt{1+s}\log(2+s)$. Below this value, sum
$C_3(1+s)^{-3/2}(1+z)^{2-p_0}$; since $p_0<3$, the
result is the first term on the right. Above it, use the second
bound in \eqref{eq:r6-log-reaction-two-linear-bounds}.
For $z\leq1+s$, its exponential is at most
$\exp[-C_4z^2/(2(1+s))]$; for $z>1+s$, it is at most
$e^{-C_4z/2}$. The resulting tails are bounded by
$C_{12}(1+s)^{-2}$ after enlarging the constant on a bounded
interval of $s$. Both terms in
\eqref{eq:r6-log-reaction-integrable-source} are integrable
on $[0,\infty)$, because $p_0>2$.

For $z>ct/4$ and $s\leq t/2$, the same exponential bound is
at most $C_{13}e^{-C_{14}t}$. The row sum of $p^D_\theta$ is
at most one. By \eqref{eq:r6-log-reaction-early-row} and
\eqref{eq:r6-log-reaction-integrable-source}, the part of the
integral in \eqref{eq:r6-log-reaction-duhamel-reduction}
over $s\leq t/2$ is therefore bounded by $C_{15}t^{-1}$.
For $s\geq t/2$, the first linear bound and
\eqref{eq:r6-log-reaction-occupation} give instead
$C_{16}(1+t)^{-3/2}(1+x_t)^{3-p_0}$.
Since $x_t\leq\sigma\sqrt t+1$, this is at most
$C_{17}t^{-p_0/2}$. Consequently
\begin{equation}\label{eq:r6-log-reaction-duhamel-relative}
 \mathcal D_\theta(t,n_t)
 \leq C_{18}t^{-1}e^{-\mu\sigma\sqrt t}
 \leq C_{19}w_\theta(t,n_t)
 \quad\text{for }t\geq T_0,\ \theta\in\T,
\end{equation}
where the last step is \eqref{eq:straight-dirichlet-lower}.

Choose $\kappa>0$ so that $\kappa\leq u_0(m_0)$,
$\kappa B\leq e^{-1}$, and $\kappa w_\theta\leq1/2$.
Let $v_\theta$ solve the nonlinear Dirichlet equation on $D_0(t)$
with initial value $\kappa\mathbf1_{\{m_0\}}$ and zero extension.
Comparison gives $0\leq v_\theta\leq\kappa w_\theta$ and
$v_\theta\leq u$. The function
$s\mapsto s/(1+\log(1/s))^p$ is increasing on $(0,1]$.
Writing $L_\kappa=\log(1/(\kappa B))\geq1$, the elementary
inequality $(x+y)^p\geq x^{p-p_0}y^{p_0}$ gives
\[
 R_f(\theta+j\alpha,v_\theta(s,j))
 \leq C_1\kappa L_\kappa^{-\varepsilon}
       \frac{w_\theta(s,j)}{(1+\log(B/w_\theta(s,j)))^{p_0}}
 \quad\text{for }s\geq0,\ j\in D_0(s),\ \theta\in\T.
\]
Variation of constants between successive boundary removals,
followed by concatenation, now yields
$v_\theta(t,n)\geq\kappa w_\theta(t,n)
 -C_1\kappa L_\kappa^{-\varepsilon}\mathcal D_\theta(t,n)$.
Choose $\kappa$ smaller so that
$C_1C_{19}L_\kappa^{-\varepsilon}\leq1/2$.
By \eqref{eq:r6-log-reaction-duhamel-relative},
$u(t,n_t;\theta)\geq\kappa w_\theta(t,n_t)/2$ for
$t\geq T_0$. Applying \eqref{eq:straight-dirichlet-lower}
proves the assertion.
\end{proof}

For $p>2$ and $L\geq1$, define
\begin{equation}\label{eq:r6-log-reaction-model}
 f_{p,L}(\vartheta,0)=0,\qquad
 f_{p,L}(\vartheta,s)=V(\vartheta)s
 \left[1-\left(\frac{L}{L+\log(1/s)}\right)^p\right],
\end{equation}
for $\vartheta\in\T$ and $0<s\leq1$.

\begin{lemma}\label{lem:r6-log-reaction-critical-front}
Assume \eqref{eq:curved-bounded-corrections}, and fix $p>2$ and
$L\geq1$. For each $\theta\in\T$, there is an entire solution
$U_{p,L,\theta}:\R\times\Z\to(0,1)$ of
\[
 \partial_tU_{p,L,\theta}(t,n)
 =\Delta U_{p,L,\theta}(t,n)
   +f_{p,L}(\theta+n\alpha,U_{p,L,\theta}(t,n))
 \quad\text{for }t\in\R,\ n\in\Z.
\]
It is strictly increasing in time. With $\xi=n-c_*t$, there is
$C_1\geq1$ such that
\begin{equation}\label{eq:r6-log-reaction-front-tail}
 C_1^{-1}(1+\xi)e^{-\mu_*\xi}
 \leq U_{p,L,\theta}(t,n)
 \leq C_1(1+\xi)e^{-\mu_*\xi},
\end{equation}
for $\theta\in\T$, $t\in\R$, and $n\in\Z$ with $\xi=n-c_*t\geq0$.
Moreover,
\begin{equation}\label{eq:r6-log-reaction-front-left}
 \lim_{R\to\infty}
 \sup_{\substack{t\in\R,\ n\in\Z,\ \theta\in\T\\ n-c_*t\leq-R}}
 |1-U_{p,L,\theta}(t,n)|=0.
\end{equation}
\end{lemma}

\begin{proof}
Set $E=E_*$, $\mu=\mu_*$, and $c=c_*$. Use $q_\theta$ and
$\zeta_\theta$ from \eqref{eq:critical-front-coordinates}.
Let $C_2\geq1$ bound the rates, their reciprocals, the positive
clock increments, and their reciprocals. Let $C_3\geq1$ satisfy
$e^{-C_3-E\zeta_\theta}\leq q_\theta
 \leq e^{C_3-E\zeta_\theta}$ everywhere. These choices follow
from \eqref{eq:curved-bounded-corrections} and Lemma~\ref{lem:clock}.

Choose a positive $C_4$, to be specified below. Choose $B>2C_2+1$
so large that
$C_4(B-C_2)^{2-p}/(p-2)\leq1/2$, and define $F(z)$ for $z\geq-C_2$
and $G(z)$ by
\begin{equation}\label{eq:r6-log-reaction-convex-function}
 F(z)=\int_0^z\left[1-\frac{C_4}{p-2}(B+r)^{2-p}\right]\,\mathrm dr,
 \qquad
 G(z)=\begin{cases}F(z),&\text{for }z>0,\\0,&\text{for }z\leq0.
 \end{cases}
\end{equation}
Thus $1/2\leq F'\leq1$ on $[-C_2,\infty)$,
$F''(z)=C_4(B+z)^{1-p}$, and $z/2\leq G(z)\leq z$ for
$z\geq0$. At a site with $\zeta=\zeta_\theta(t,n)>0$,
Taylor's formula, the two positive rates, and $Q_EP=-1$ give
\begin{equation}\label{eq:r6-log-reaction-front-remainder}
 -G'(\zeta)-Q_E(G(P-t))(n)
 \leq-\frac{2^{1-p}C_4}{C_2^3}(B+\zeta)^{1-p}
 \quad\text{for }\zeta=\zeta_\theta(t,n)>0.
\end{equation}
For this calculation, each neighbour argument is at least $-C_2$,
and $G\geq F$ there. Each Taylor remainder is at least
$C_4d^2(B+\zeta+C_2)^{1-p}/2$, where $d$ is that jump's clock
increment. The two lower rate and increment bounds, followed by
$B\geq C_2$, prove \eqref{eq:r6-log-reaction-front-remainder}.

Since $\log z\leq E z/2+C_5$ for $z>0$ with a fixed $C_5$,
one can choose $\kappa_0>0$ sufficiently small that
$\underline U_\theta=\kappa_0q_\theta G(\zeta_\theta)$ takes
values in $[0,1/2]$ and
\[
 1+\log(1/\underline U_\theta)
 \geq (E/2)(B+\zeta_\theta)
 \quad\text{where }\zeta_\theta>0.
\]
For the model reaction, its difference from the linear term is
therefore at most
$C_6\kappa_0q_\theta(B+\zeta_\theta)^{1-p}$, with
$C_6=(\max_\T V)L^p(2/E)^p$. Choose $C_4$ so that
$2^{1-p}C_4/C_2^3\geq C_6$, and then make the choices of
$B$ and $\kappa_0$ just described. The product identity
\eqref{eq:critical-front-product-identity} and
\eqref{eq:r6-log-reaction-front-remainder} show that
$\underline U_\theta$ is a subsolution where $\zeta_\theta>0$.
Where $\zeta_\theta<0$, its value and time derivative vanish
and its discrete Laplacian is nonnegative, so the same conclusion
holds. The function is continuous at $\zeta_\theta=0$, and the
almost-everywhere differential inequality holds in the integral
comparison principle.

For the upper function, take the piecewise capped affine function
in \eqref{eq:critical-front-barriers}, with its constants enlarged
to lie above $\underline U_\theta$. Its affine branch solves
the linear equation, and the cap equals one. The nonnegative
difference between the linear term and $f_{p,L}$ makes the residual
nonnegative on the affine branch; on the cap, the neighbouring
values are at most one and $f_{p,L}(\vartheta,1)=0$.
The comparison at neighbouring sites and the monotonicity in
time follow from \eqref{eq:critical-front-upper-constants} and
\eqref{eq:critical-front-upper-monotonicity}, which depend only
on the spectral functions.

Start the nonlinear solution from this upper function at time $-T$.
Comparison places it between the two functions and makes it
decreasing as $T$ increases. Denote its pointwise limit as
$T\to\infty$ by $U_{p,L,\theta}$. Uniform bounds on the time derivatives
permit passage to the integral equation at each site, giving an
entire classical solution. Time monotonicity follows by comparing
the initial upper function at two different start times, as in
\eqref{eq:critical-front-limit-monotonicity}.
The strict heat comparison gives values in $(0,1)$.
The derivative of $f_{p,L}$ with respect to its second variable
is continuous and bounded on $[0,1]$. The nonnegative time
derivative thus solves a linear equation with bounded coefficient.
If it vanished at one point, heat positivity would force it to
vanish at every earlier site and time. The upper function tends
to zero at each fixed site as time tends to minus infinity, giving
a contradiction. Hence the time derivative is strictly positive.

The upper tail follows from the capped affine function and
\eqref{eq:critical-front-physical-coordinates}. For the lower tail,
choose $C_7\geq1$ with $|P(n;\theta)-n/c|\leq C_7$
for $n\in\Z$ and $\theta\in\T$, and shift time backwards
by $h=C_7+1$. Then
$\zeta_\theta(t,n)+h\geq1+(n-ct)/c$ whenever $n-ct\geq0$.
Time monotonicity, the lower function, and $G(z)\geq z/2$
then give \eqref{eq:r6-log-reaction-front-tail}.
At time $s=P(n;\theta)-1$, the lower function has a uniform
positive value. The model reaction satisfies the weak KPP
conditions. Lemma~\ref{lem:weak-kpp-comparison} therefore raises
that value to any prescribed level below one after a uniformly
bounded elapsed time. The bounded clock correction gives
\eqref{eq:r6-log-reaction-front-left}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:r6-log-reaction-displacement}]
Write $E=E_*$, $\mu=\mu_*$, and $c=c_*$. Fix a site $m_0$
with $u_0(m_0)>0$.
Lemma~\ref{lem:r6-log-reaction-diffusive-lower} supplies a shift $\ell$
and the estimate \eqref{eq:r6-log-reaction-diffusive-lower}
for every $\sigma>0$.
Choose $L\geq1$ so that $L^p\min_\T V\geq C_1$, where $C_1$
is the constant in \eqref{eq:r6-log-reaction-assumption}, and
choose $0<\kappa\leq\min\{1/2,e^{1-L}\}$.
For $s\in(0,1]$, the inequalities
$1+\log(1/(\kappa s))\geq L+\log(1/s)$ and
\eqref{eq:r6-log-reaction-assumption} give
\begin{equation}\label{eq:r6-log-reaction-scaled-comparison}
 f(\vartheta,\kappa s)\geq\kappa f_{p,L}(\vartheta,s)
 \quad\text{for }\vartheta\in\T,\ 0\leq s\leq1.
\end{equation}
Let $U_{p,L,\theta}$ be the front of
Lemma~\ref{lem:r6-log-reaction-critical-front}. For a large constant
$C_2\geq0$, put
\[
 \tau(t)=t-\frac{3}{2E}\log(1+t)-C_2,\qquad
 v_\theta(t,n)=\kappa U_{p,L,\theta}(\tau(t),n)
 \quad\text{for }t\geq1,\ n\in\Z.
\]
By \eqref{eq:r6-log-reaction-scaled-comparison} and the positivity
of the time derivative of $U_{p,L,\theta}$, the residual of
$v_\theta$ in \eqref{eq:weak-kpp-equation} is nonpositive.

Set $B(t)=\ell+ct+\sigma\sqrt t$ and $J(t)=\lfloor B(t)\rfloor$.
The positive time-one heat comparison and
\eqref{eq:r6-log-reaction-diffusive-lower} give a lower bound
$C_3t^{-1}e^{-\mu\sigma\sqrt t}$ for $u(t,n;\theta)$ on
$|n-B(t)|\leq2$, for every sufficiently large $t$.
The front upper tail gives on the same sites the upper bound
$C_4(1+C_2)e^{-EC_2}t^{-1}e^{-\mu\sigma\sqrt t}$ for
$v_\theta(t,n)$. Local invasion gives $u(t,0;\theta)\geq\kappa$
after a uniform time. Choose $T$ so that these bounds hold and
$J(t)\geq1$ for every $t\geq T$. Choose $C_2$ large enough to
order the right boundary and then the values on the finite initial
interval $0\leq n\leq J(T)$. The latter choice is possible by heat
positivity and the front's exponential upper tail.
Comparison on the intervals where $J$ is constant gives
$v_\theta\leq u$. Each entering site lies in $|n-B(t)|\leq2$,
where the boundary order already holds, and only finitely many
entries occur on a bounded time interval. Consequently
\begin{equation}\label{eq:r6-log-reaction-interval-order}
 u(t,n;\theta)\geq\kappa U_{p,L,\theta}(\tau(t),n)
 \quad\text{for }t\geq T,\ \theta\in\T,\ n\in\Z,
       \ 0\leq n\leq J(t).
\end{equation}

For a prescribed $A>0$, choose $\sigma>A+1$. The interval in
\eqref{eq:r6-log-reaction-interval-order} then contains all the
sites with $0\leq z=n-b_*(t)\leq A\sqrt{1+t}$ for sufficiently
large $t$. At such sites, $n-c\tau(t)=z+cC_2$.
The lower front tail in \eqref{eq:r6-log-reaction-front-tail}
proves the lower estimate in
\eqref{eq:r6-log-reaction-leading-edge}. Its upper estimate for all $t\geq0$ and $z\geq0$ follows from
the capped linear comparison in the proof of
Proposition~\ref{prop:r6-leading-edge}. At an uncapped site its
residual is at least $V(\vartheta)v-f(\vartheta,v)\geq0$;
at a capped site the value is one and its neighbours are at most one.
The initial ordering and the moment estimate are unchanged.
Those arguments use the weak KPP upper bound and the finite
initial moment.

By \eqref{eq:r6-log-reaction-front-left},
\eqref{eq:r6-log-reaction-interval-order} gives $u\geq\kappa/2$
on $0\leq n\leq b_*(t)-C_5$ after a fixed time.
Lemma~\ref{lem:weak-kpp-comparison} raises this value to $1-\delta$
after a further fixed time $T_\delta$; the inequality
$b_*(t+T_\delta)-b_*(t)\leq cT_\delta$ yields
\eqref{eq:rx-theorem-region}. Combining that region with the
upper estimate gives \eqref{eq:rx-theorem-position}.
For first arrivals, the upper comparison applies at every time
and gives the lower bound in \eqref{eq:rx-theorem-arrival}.
For its upper bound, choose
$t=N/c+3\log(1+N)/(2E)+C_6$. Then
$b_*(t)=N+cC_6+O(1)$ as $N\to\infty$.
Choose $C_6$ so that $N$ lies in the interval where
\eqref{eq:rx-theorem-region} applies.
The finitely many remaining positive sites are covered by uniform
local invasion. This proves the arrival bound.

Finally, suppose $M_{\mathcal U}<\infty$ and $m_{\mathcal U}>0$.
Choose an integer $K$ so large that
$\sum_{n<-K}e^{\mu n}+M_{\mathcal U}/(1+K)<m_{\mathcal U}/2$.
Every datum in $\mathcal U$ then has a site $m_0\in[-K,K]$
with
\[
 u_0(m_0)\geq
 \frac{m_{\mathcal U}}{2\sum_{|n|\leq K}e^{\mu n}}>0.
\]
All lower-bound constructions are uniform over this finite set of
possible sites and this common positive value. In the upper
comparison, replacing the datum at the origin by one bounds its
strip and time constants uniformly, while its weighted moment is
at most $1+M_{\mathcal U}$. Hence all the stated constants and
thresholds are uniform for the family.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:r6-log-reaction-levels}]
Theorem~\ref{thm:r6-log-reaction-displacement} supplies the global
upper bound and the interior region estimate. For each fixed $A>0$,
it also gives the lower bound on
$0\leq z=n-b_*(t)\leq A\sqrt{1+t}$. These are the three inputs to
the explicit inversions in the proofs of
Corollaries~\ref{cor:r6-small-level-position-part} and~\ref{cor:r6-small-level-arrival}.
Those proofs therefore apply to \eqref{eq:weak-kpp-equation} with
the same level ranges. Substituting $\eta=t^{-\gamma}$ gives
Corollary~\ref{cor:r6-polynomial-small-levels}, with its stated
uniformity in $\gamma$. The uniform estimates in
Theorem~\ref{thm:r6-log-reaction-displacement} give the final assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:r6-log-reaction-algebraic-obstruction}]
Write $\lambda=\lambda_0$ and $c=c_0$.
The reaction belongs to $C^1([0,1])$, with $f_p'(0)=a_0$,
and satisfies the weak KPP conditions. Indeed, if
$L_s=1+\log(1/s)$, then
\[
 f_p'(s)=a_0\left[1-L_s^{-p}-pL_s^{-p-1}\right]
 \quad\text{for }0<s\leq1.
\]
For every $\nu>0$,
$[a_0s-f_p(s)]/s^{1+\nu}
 =a_0s^{-\nu}L_s^{-p}\to\infty$ as $s\downarrow0$.
The number $\lambda$ exists uniquely because the left-hand
side of its defining equation vanishes at zero, has derivative
$2\lambda\cosh\lambda>0$ for $\lambda>0$, and tends to infinity.
It satisfies
\begin{equation}\label{eq:r6-algebraic-critical-identity}
 E:=\lambda c=2\cosh\lambda-2+a_0.
\end{equation}

Define the function
\begin{equation}\label{eq:r6-algebraic-reference-datum}
 g(x)=\min\{1,e^{-\lambda x}\}
 \quad\text{for }x\in\R.
\end{equation}
Let $U$ solve the homogeneous equation with initial sequence
$U(0,n)=g(n)$ for $n\in\Z$.
Linear comparison, \eqref{eq:r6-algebraic-critical-identity},
and $U\leq1$ give
\begin{equation}\label{eq:r6-algebraic-reference-upper}
 0<U(t,n)\leq g(n-ct)
 \quad\text{for }t>0,\ n\in\Z.
\end{equation}
The exponential comparison can be proved by applying the positive
heat semigroup to $g(n)\leq e^{-\lambda n}$ and using
$f_p(s)\leq a_0s$; the required heat-kernel exponential moment
is finite. Positivity and local invasion follow from
Lemma~\ref{lem:weak-kpp-comparison}. Write $X_\eta^{U,+}(t)=\sup\{n\in\Z:U(t,n)\geq\eta\}$
for $t\geq0$ and $0<\eta<1$, with $\sup\varnothing=-\infty$.
The preceding bounds and local invasion show that this supremum
is a finite attained integer for all sufficiently large times. At those times,
\begin{equation}\label{eq:r6-algebraic-reference-level-upper}
 X_\eta^{U,+}(t)\leq ct+K_\eta,
 \qquad K_\eta=\lambda^{-1}\log(1/\eta)
 \quad\text{for }0<\eta<1.
\end{equation}

Let $\mathscr S(t)$ be the nonlinear solution map for this
homogeneous equation, acting on initial sequences in $[0,1]^\Z$. For $t\geq s\geq0$, set
$k=\lceil c(t-s)\rceil$. Since $g$ is decreasing,
\eqref{eq:r6-algebraic-reference-upper} gives
$\mathscr S(t-s)g\leq g(\cdot-k)$. Comparison and commutation
with integer translations therefore imply
\begin{equation}\label{eq:r6-algebraic-reference-time-order}
 U(t,n)=\mathscr S(s)\mathscr S(t-s)g(n)
       \leq U(s,n-k)
 \quad\text{for }t\geq s\geq0,\ n\in\Z.
\end{equation}
In particular, if the rightmost levels are defined, then
\begin{equation}\label{eq:r6-algebraic-level-backward-bound}
 X_\eta^{U,+}(s)
 \geq X_\eta^{U,+}(t)-\lceil c(t-s)\rceil.
\end{equation}
The inequality also shows that a nonempty level set at time $t$
gives a nonempty level set at every earlier time $s$.

Put
\[
 C_7=c+3,\qquad C_4=2+C_7\log C_7,\qquad
 C_6=a_0(C_4+2)^{-p},\qquad C_5=2e\cosh\lambda,
\]
and choose
\begin{equation}\label{eq:r6-algebraic-constants}
 C_3=\min\{C_6/2,1/(4C_5)\}>0,
 \qquad C_2=C_3/(2\lambda),\qquad C_1=C_2/2.
\end{equation}
Fix $\eta\in(0,1)$. We show that, for all sufficiently large $t$,
\begin{equation}\label{eq:r6-algebraic-reference-delay}
 X_\eta^{U,+}(t)<ct-C_2t^{\gamma_p}.
\end{equation}
Take a large time $t$ at which the opposite inequality holds,
and put $n=X_\eta^{U,+}(t)$. Define
\begin{equation}\label{eq:r6-algebraic-tube-scale}
 R=t^{2/(p+2)},\qquad h=t/2.
\end{equation}
Then $R=o(t)$, $t^{\gamma_p}=o(R)$, and
\begin{equation}\label{eq:r6-algebraic-scale-balance}
 tR^{-p}=R^2/t=t^{\gamma_p}.
\end{equation}
By \eqref{eq:r6-algebraic-level-backward-bound}, for every
$s\in[0,t]$,
\begin{equation}\label{eq:r6-algebraic-terminal-seed-bound}
 X_\eta^{U,+}(s)
 \geq cs-C_2t^{\gamma_p}-1.
\end{equation}

For $\sigma\in[t/2,t]$ and an integer $k$ with
$|k-c\sigma|\leq R$, take
$m=X_\eta^{U,+}(\sigma-R)$. The time $\sigma-R$ tends
uniformly to infinity as $t\to\infty$, so this is an attained
maximum. Equations~\eqref{eq:r6-algebraic-reference-level-upper}
and \eqref{eq:r6-algebraic-terminal-seed-bound} give
\[
 c(\sigma-R)-C_2t^{\gamma_p}-1
 \leq m\leq c(\sigma-R)+K_\eta.
\]
Consequently $|k-m|\leq C_7R$ for all sufficiently large $t$,
uniformly over this range of $\sigma,k$. Since $f_p\geq0$,
heat comparison over the elapsed time $R$ gives
\begin{equation}\label{eq:r6-algebraic-tube-lower}
 U(\sigma,k)\geq\eta p_\Delta(R,k-m)
                    \geq\eta e^{-C_4R}.
\end{equation}
To verify the last bound, put $l=|k-m|$. The event of exactly
$l$ jumps in the required direction and no opposite jump has
probability $e^{-2R}R^l/l!$. For $l=0$ this is $e^{-2R}$.
For $1\leq l\leq C_7R$, use $l!\leq l^l$ and
$x\log x\leq C_7\log C_7$ on $0<x\leq C_7$ to obtain
$e^{-2R}R^l/l!\geq e^{-(2+C_7\log C_7)R}$.

For $s>0$ and $k\in\Z$, define the bounded nonnegative potential
\[
 q(s,k)=\frac{a_0}{(1+\log(1/U(s,k)))^p},
 \qquad f_p(U)=(a_0-q)U.
\]
For large $t$, one has $R\geq1+\log(1/\eta)$. Hence
\eqref{eq:r6-algebraic-tube-lower} implies
\begin{equation}\label{eq:r6-algebraic-potential-lower}
 q(\sigma,k)\geq C_6 R^{-p}
 \quad\text{for }\sigma\in[t/2,t],\ k\in\Z,
                         \ |k-c\sigma|\leq R.
\end{equation}

Set $w(s,k)=e^{\lambda(k-cs)}U(s,k)$, so that $0\leq w\leq1$.
Equation~\eqref{eq:r6-algebraic-critical-identity} gives
\begin{equation}\label{eq:r6-algebraic-tilted-equation}
 \partial_sw=Q_\lambda w-q(s,\cdot)w,
 \qquad
 (Q_\lambda v)(k)=e^{-\lambda}[v(k+1)-v(k)]
                  +e^\lambda[v(k-1)-v(k)].
\end{equation}
The row chain $X$ with generator $Q_\lambda$ is the difference
of independent Poisson processes of rates $e^{-\lambda}$ and
$e^\lambda$. Its centred displacement
$Z_r=X_r-X_0+cr$ is a martingale, and
\[
 \mathbb E e^{vZ_r}=e^{r\Psi(v)},\qquad
 \Psi(v)=e^{-\lambda}(e^v-1-v)
                 +e^\lambda(e^{-v}-1+v),
\]
for $r\geq0$ and $v\in\R$.
For $|v|\leq1$, the identities $\Psi(0)=\Psi'(0)=0$ and
$\Psi''(v)\leq C_5$ give $\Psi(v)\leq C_5v^2/2$.
The exponential martingale stopped at its first crossing yields
\begin{equation}\label{eq:r6-algebraic-poisson-exit}
 \mathbb P\left(\sup_{0\leq r\leq t/2}|Z_r|\geq R/2\right)
 \leq2\exp\left(-\frac{R^2}{4C_5t}\right)
\end{equation}
for all sufficiently large $t$. For each sign, take
$v=R/(C_5t)\leq1$ in
\[
 \mathbb P\left(\sup_{r\leq t/2}\pm Z_r\geq R/2\right)
 \leq\exp\bigl(-vR/2+(t/2)\Psi(\pm v)\bigr).
\]

At the terminal level site, the assumed lower bound and
\eqref{eq:r6-algebraic-reference-level-upper} imply
$|n-ct|\leq R/2$ for large $t$.
If $\sup_{r\leq t/2}|Z_r|<R/2$, the path therefore stays in
$|X_r-c(t-r)|\leq R$, where
\eqref{eq:r6-algebraic-potential-lower} applies.
Feynman--Kac for the bounded solution of
\eqref{eq:r6-algebraic-tilted-equation} over $[t/2,t]$ gives
\begin{align}
 w(t,n)
 &=\mathbb E_n\left[w(t/2,X_{t/2})
       \exp\left(-\int_0^{t/2}q(t-r,X_r)\,\mathrm dr\right)\right]
 \nonumber\\
 &\leq\exp\left(-\frac{C_6 t}{2R^p}\right)
           +2\exp\left(-\frac{R^2}{4C_5t}\right)
 \leq3e^{-C_3t^{\gamma_p}}.
 \label{eq:r6-algebraic-killing-bound}
\end{align}
The first term bounds paths remaining in the tube, and the
second bounds the complement by
\eqref{eq:r6-algebraic-poisson-exit}; the potential is
nonnegative on that complement. Since $n\geq ct-C_2t^{\gamma_p}$,
\[
 \eta\leq U(t,n)
 =e^{-\lambda(n-ct)}w(t,n)
 \leq3\exp\bigl(-(C_3-\lambda C_2)t^{\gamma_p}\bigr)
 =3e^{-C_3t^{\gamma_p}/2}.
\]
This is impossible for all sufficiently large $t$. It proves
\eqref{eq:r6-algebraic-reference-delay}. Since $\eta>0$ was
arbitrary, it follows that
\begin{equation}\label{eq:r6-algebraic-reference-vanishing}
 \lim_{t\to\infty}
 \sup_{\substack{n\in\Z\\n\geq ct-C_2t^{\gamma_p}}}U(t,n)=0.
\end{equation}

Now fix any datum in the statement. Choose an integer $k\geq0$
such that $B_\lambda(u_0)\leq e^{\lambda k}$. Then
$u_0(n)\leq g(n-k)$ for every $n$, and translation invariance
and comparison give $u(t,n)\leq U(t,n-k)$.
For all sufficiently large $t$, one has
$(C_2-C_1)t^{\gamma_p}\geq k$. Hence every integer
$n\geq ct-C_1t^{\gamma_p}$ satisfies
$n-k\geq ct-C_2t^{\gamma_p}$. Equation~\eqref{eq:r6-algebraic-reference-vanishing}
proves \eqref{eq:r6-algebraic-vanishing}. If the exponential
envelopes have a common finite upper bound, one common integer
$k$ works for all data, giving the asserted uniform convergence.

Fix $\delta\in(0,1/2)$. The exterior supremum is below $\delta$
for all sufficiently large $t$. Local invasion makes the levels
in $I_\delta$ nonempty eventually. Their rightmost sites are
finite because linear comparison gives
\begin{equation}\label{eq:r6-algebraic-exponential-upper}
 u(t,n)\leq B_\lambda(u_0)e^{-\lambda(n-ct)}
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}
Thus $X_\eta^+(t)\leq\lceil ct-C_1t^{\gamma_p}\rceil-1$
for $\eta\in I_\delta$, which proves
\eqref{eq:r6-algebraic-position}.

For arrivals, put $b(t)=ct-C_1t^{\gamma_p}$ for $t>0$.
Choose $T$ so large that $b$ is strictly increasing on
$[T,\infty)$ and the supremum in
\eqref{eq:r6-algebraic-vanishing} is below $\delta$ for $t\geq T$.
For every sufficiently large integer $N$, let $s_N\geq T$ be
the unique time satisfying $b(s_N)=N$. Then
$u(t,N)<\delta$ for every $T\leq t\leq s_N$.
Equation~\eqref{eq:r6-algebraic-exponential-upper} also gives
$u(t,N)<\delta$ for $0\leq t\leq T$ once $N$ is large enough.
Thus $\tau_\eta(N)\geq s_N$ for every $\eta\in I_\delta$.
These arrival times are finite by local invasion. Finally,
\[
 \frac{s_N}{N}\longrightarrow\frac1c,
 \qquad
 \frac{s_N-N/c}{N^{\gamma_p}}
 =\frac{C_1}{c}\left(\frac{s_N}{N}\right)^{\gamma_p}
 \longrightarrow\frac{C_1}{c^{1+\gamma_p}}.
\]
This proves \eqref{eq:r6-algebraic-arrival}.
Every datum in \eqref{eq:data} has a finite exponential
envelope, and a finite weighted first moment bounds the
supremum in \eqref{eq:r6-algebraic-envelope}. The last assertion
follows.
\end{proof}

\subsection{Time shifts and recurrence}

For the almost-periodic fronts constructed in~\cite{LWWZ},
the positive spectral solution determines an exact time shift
at each site. The following formulas describe the level times
and spatial recurrence of those fronts. First arrival times
also provide the normalisations used below for solutions of
the Cauchy problem.

Fix a noncritical front from Lemma~4.2 and Theorem~4.2
of~\cite{LWWZ}, and let $E>\lambda_1(V)$ be its spectral parameter.
The construction gives
\begin{equation}\label{eq:front-spectral-representation}
 w_E(t,n;\theta)
   =F_E\big(t-\mathcal T_E(n;\theta),\theta+n\alpha\big),
 \qquad \mathcal T_E(n;\theta)=S_E(n;\theta)/E,
\end{equation}
for $t\in\R$, $n\in\Z$ and $\theta\in\T$. The function
$F_E:\R\times\T\to(0,1)$ is continuous and strictly increasing
in its first variable. Lemma~4.3 of~\cite{LWWZ} gives
\begin{equation}\label{eq:front-temporal-ends}
 \lim_{s\to-\infty}\sup_{\theta\in\T}F_E(s,\theta)=0,
 \qquad
 \lim_{s\to\infty}\sup_{\theta\in\T}|F_E(s,\theta)-1|=0.
\end{equation}
Write $c_E^{\rm fr}=E/\mu_V(E)$ for its average speed.
For the jump process generated by $Q_E$, the reciprocal of the spatial
mean of the leftward one-step passage times is $v_E=1/\mu_V'(E)$.
At an interior minimiser $E_*$,
the relation $E_*\mu_V'(E_*)=\mu_V(E_*)$ gives
$c_{E_*}^{\rm fr}=v_{E_*}=c_*$.

\begin{proposition}\label{prop:front-level-times}
For each $\eta\in(0,1)$ there is a unique continuous function
$b_\eta^{\rm fr}:\T\to\R$ satisfying
$F_E(b_\eta^{\rm fr}(\theta),\theta)=\eta$ for $\theta\in\T$.
The map $(\eta,\theta)\mapsto b_\eta^{\rm fr}(\theta)$ is
continuous and continuously differentiable in $\eta$. Both
$b_\eta^{\rm fr}$ and $\partial_\eta b_\eta^{\rm fr}$ are bounded
uniformly for $\theta\in\T$ and $\eta$ in a compact subinterval
of $(0,1)$. The unique time at which $w_E(t,n;\theta)=\eta$ is
\begin{equation}\label{eq:front-level-time-formula}
 \tau_\eta^{\rm fr}(n;\theta)
   =\frac{S_E(n;\theta)}E+b_\eta^{\rm fr}(\theta+n\alpha)
 \quad\text{for }n\in\Z,\ \theta\in\T.
\end{equation}
Its increments satisfy
\begin{equation}\label{eq:front-level-time-increments}
 \begin{split}
 \tau_\eta^{\rm fr}(n+N;\theta)-\tau_\eta^{\rm fr}(n;\theta)
 &=\frac{N}{c_E^{\rm fr}}
     +\frac{\chi_E(N;\theta+n\alpha)}E\\
 &\quad+b_\eta^{\rm fr}(\theta+(n+N)\alpha)
                 -b_\eta^{\rm fr}(\theta+n\alpha)
 \end{split}
\end{equation}
for $n,N\in\Z$ and $\theta\in\T$. The one-site increments are
almost periodic in $n$. After division by $N$, the left-hand side
of \eqref{eq:front-level-time-increments} converges to
$1/c_E^{\rm fr}$ as $N\to\infty$, uniformly in $n$, $\theta$
and compact sets of levels. For fixed $\theta$ and $\eta$,
\[
 \sup_{n\in\Z}
       |\tau_\eta^{\rm fr}(n;\theta)-n/c_E^{\rm fr}|<\infty
 \quad\Longleftrightarrow\quad
 \sup_{n\in\Z}|\chi_E(n;\theta)|<\infty.
\]
\end{proposition}

\begin{proof}
The strict increase of $F_E$ and the limits in
\eqref{eq:front-temporal-ends} give a unique inverse value at every
$(\eta,\theta)$. For $\eta\in[\eta_-,\eta_+]\subset(0,1)$,
the same limits give a compact interval containing all these
inverse values. If $(\eta_j,\theta_j)\to(\eta,\theta)$, every
convergent subsequence of the inverse values has a limit $b$ with
$F_E(b,\theta)=\eta$, by continuity. Uniqueness then gives
$b=b_\eta^{\rm fr}(\theta)$ and proves joint continuity.

We next verify the strict derivative bound needed for differentiation
in $\eta$. Since $w_E$ is bounded, the equation bounds its first
time derivative uniformly. Differentiating the equation gives
\[
 \partial_t^2w_E
   =\Delta\partial_tw_E
     +V(\theta+n\alpha)(1-2w_E)\partial_tw_E
 \quad\text{for }(t,n)\in\R\times\Z.
\]
Thus the second time derivative is also bounded. Evaluating the
equation at $n=0$ and using
\eqref{eq:front-spectral-representation} at $n=\pm1$ shows that
$\partial_sF_E$ is jointly continuous. Moreover, temporal
monotonicity gives $\partial_tw_E\geq0$. The positive heat-kernel
comparison in Lemma~\ref{lem:comparison}, applied to its linear
equation, gives $\partial_tw_E>0$: a zero value would make the
derivative vanish at every earlier time and every site, and
uniqueness would then make the front stationary, contrary to
\eqref{eq:front-temporal-ends}. Hence $\partial_sF_E>0$ everywhere.
On the compact set of inverse values this derivative has a positive
minimum. The inverse function theorem now gives
\begin{equation}\label{eq:front-level-inverse-derivative}
 \partial_\eta b_\eta^{\rm fr}(\theta)
    =\frac1{\partial_sF_E(b_\eta^{\rm fr}(\theta),\theta)}
 \quad\text{for }\eta\in(0,1),\ \theta\in\T,
\end{equation}
with the asserted continuity and uniform bounds.

Solving \eqref{eq:front-spectral-representation} for $t$ gives
\eqref{eq:front-level-time-formula}. The signed-sum identity
\[
 S_E(n+N;\theta)-S_E(n;\theta)
      =S_E(N;\theta+n\alpha)
 \quad\text{for }n,N\in\Z,\ \theta\in\T
\]
then gives \eqref{eq:front-level-time-increments}. With $N=1$, its
right-hand side is a continuous function of $\theta+n\alpha$,
which proves almost periodicity. By Lemma~\ref{lem:mean},
$\chi_E(N;\vartheta)/N\to0$ uniformly in $\vartheta$.
Dividing \eqref{eq:front-level-time-increments} by $N$ and using
the bounds on $b_\eta^{\rm fr}$ proves the average-speed assertion.
Finally, \eqref{eq:front-level-time-formula} gives
$\tau_\eta^{\rm fr}(n;\theta)-n/c_E^{\rm fr}
 =\chi_E(n;\theta)/E+b_\eta^{\rm fr}(\theta+n\alpha)$,
which proves the equivalence.
\end{proof}

For $t\in\R$ and $\theta\in\T$, define the integer-valued position
\begin{equation}\label{eq:spectral-front-center}
 K_E(t;\theta)=\max\{n\in\Z:S_E(n;\theta)\leq Et\}.
\end{equation}
Its existence follows in the next proof. A subset of $\R$ or $\Z$
is relatively dense if every interval of some fixed length contains
one of its elements.

\begin{proposition}\label{prop:front-center-recurrence}
The maximum in \eqref{eq:spectral-front-center} is finite and
satisfies
\begin{equation}\label{eq:front-center-slack}
 0\leq Et-S_E(K_E(t;\theta);\theta)\leq\|\sigma_E\|_\infty
 \quad\text{for }t\in\R,\ \theta\in\T.
\end{equation}
The front $w_E$ satisfies \eqref{eq:intro-front-definition} with
position $K_E$, uniformly in $\theta$, and
\begin{equation}\label{eq:front-center-speed}
 \lim_{h\to\infty}\sup_{s\in\R,\,\theta\in\T}
 \left|\frac{K_E(s+h;\theta)-K_E(s;\theta)}h-c_E^{\rm fr}\right|=0.
\end{equation}
For every $t\in\R$, $n,k\in\Z$ and $\theta\in\T$,
\begin{equation}\label{eq:front-recurrence-identity}
 w_E(t+\mathcal T_E(k;\theta),n+k;\theta)
       =w_E(t,n;\theta+k\alpha).
\end{equation}
For every $\varepsilon>0$ and $\theta\in\T$, there is a relatively
dense set $\mathcal R_\varepsilon\subset\Z$ such that
\begin{equation}\label{eq:front-recurrence-uniform}
 \sup_{n\in\Z}
 |w_E(\mathcal T_E(k;\theta),n+k;\theta)-w_E(0,n;\theta)|
       <\varepsilon
 \quad\text{for }k\in\mathcal R_\varepsilon.
\end{equation}
The set $\{\mathcal T_E(k;\theta):k\in\mathcal R_\varepsilon\}$
is relatively dense in $\R$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:mean}, $S_E(n;\theta)\to\pm\infty$ as
$n\to\pm\infty$, uniformly in $\theta$. Thus the set in
\eqref{eq:spectral-front-center} is nonempty and bounded above,
and its maximum is an integer. Maximality gives
$S_E(K_E;\theta)\leq Et<S_E(K_E+1;\theta)$.
Since consecutive values of $S_E$ differ by at most
$\|\sigma_E\|_\infty$, this proves
\eqref{eq:front-center-slack}.

Lemma~\ref{lem:positive-mode} gives $C_1,C_2>0$ such that
\begin{equation}\label{eq:uniform-block-growth}
 S_E(n+q;\theta)-S_E(n;\theta)\geq C_1q-C_2
 \quad\text{for }n\in\Z,\ q\in\N\cup\{0\},\ \theta\in\T.
\end{equation}
For $n\geq K_E(t;\theta)+R$, equations
\eqref{eq:front-center-slack} and \eqref{eq:uniform-block-growth}
give
\[
 t-\mathcal T_E(n;\theta)
      \leq E^{-1}(\|\sigma_E\|_\infty+C_2-C_1R).
\]
For $n\leq K_E(t;\theta)-R$, the same equations give
$t-\mathcal T_E(n;\theta)\geq E^{-1}(C_1R-C_2)$.
In view of \eqref{eq:front-temporal-ends}, these bounds prove the
two uniform spatial limits.

Since $E>\lambda_1(V)\geq\min V>0$, the sets defining $K_E$
increase with $t$. Hence
$q=K_E(s+h;\theta)-K_E(s;\theta)\geq0$ for $h>0$.
Equation \eqref{eq:front-center-slack} gives
\[
 \left|S_E(K_E(s;\theta)+q;\theta)
       -S_E(K_E(s;\theta);\theta)-Eh\right|
       \leq2\|\sigma_E\|_\infty.
\]
The increment bound $|\sigma_E|\leq\|\sigma_E\|_\infty$ implies
$q\to\infty$ uniformly as $h\to\infty$, and
\eqref{eq:uniform-block-growth} gives $q\leq C_3(1+h)$.
Uniform averaging on this block yields
$Eh=\mu_V(E)q+o(q)+O(1)$, with errors uniform in $s$ and $\theta$.
Dividing by $h$ proves \eqref{eq:front-center-speed}.

The signed-sum identity gives
$\mathcal T_E(n+k;\theta)-\mathcal T_E(k;\theta)
 =\mathcal T_E(n;\theta+k\alpha)$. Substitution into
\eqref{eq:front-spectral-representation} proves
\eqref{eq:front-recurrence-identity}.
The map $\vartheta\mapsto w_E(0,\cdot;\vartheta)$ is continuous
from $\T$ to $\ell^\infty(\Z)$. Indeed, the uniform growth of
$S_E$ and \eqref{eq:front-temporal-ends} control both tails, and
continuity on the remaining finite set controls the middle sites.
Choose a neighbourhood $U$ of zero such that changing $\theta$ to
$\theta+\omega$, with $\omega\in U$, changes this sequence by
less than $\varepsilon$. Irrationality makes
$\mathcal R_\varepsilon=\{k\in\Z:k\alpha\in U\}$ relatively
dense: finitely many translates of $U$ by the dense orbit cover
$\T$, giving a common bound on the gaps between returns.
Equation \eqref{eq:front-recurrence-identity} now proves
\eqref{eq:front-recurrence-uniform}.

Finally, $\mathcal T_E(n;\theta)\to\pm\infty$ as $n\to\pm\infty$,
and consecutive values differ in absolute value by at most
$\|\sigma_E\|_\infty/E$. Given $s\in\R$, take the last integer
$n$ with $\mathcal T_E(n;\theta)\leq s$. Then
$|s-\mathcal T_E(n;\theta)|\leq\|\sigma_E\|_\infty/E$.
A return integer $k\in\mathcal R_\varepsilon$ lies within a fixed
number $J$ of $n$, so
\[
 |s-\mathcal T_E(k;\theta)|
       \leq(J+1)\|\sigma_E\|_\infty/E.
\]
This proves relative density of the corresponding times.
\end{proof}

The formulas identify the two spatial quantities used in the paper:
$\partial_ES_E(n;\theta)$ is the mean passage time, while
$S_E(n;\theta)/E$ is the temporal shift in
\eqref{eq:front-spectral-representation}. Their difference is
the signed sum of
$\partial_E\sigma_E-\sigma_E/E$. At $E_*$ its mean is
$\mu_V'(E_*)-\mu_V(E_*)/E_*=0$, by the minimising relation.

\subsection{Arrival times and normalised limits}

\begin{proposition}\label{prop:cauchy-arrival-speed}
Assume $\min V>0$ and that the speed infimum has an interior
minimiser. For every datum satisfying \eqref{eq:data},
\begin{equation}\label{eq:cauchy-arrival-speed}
 \lim_{n\to\infty}\frac{\tau_\eta(n)}n=\frac1{c_*}
 \quad\text{for each }\eta\in(0,1),
\end{equation}
uniformly when $\eta$ ranges over a compact subinterval of $(0,1)$.
For the choices of $V$ and $\alpha$ in parts~\textup{(i)} and~\textup{(ii)} of Theorem~\ref{prop:any-rate},
\eqref{eq:arrival-delay} holds together with this limit.
\end{proposition}

\begin{proof}
Fix $0<\eta_-<\eta_+<1$. The finite-time tail estimate in
Lemma~\ref{lem:level-finite} gives $\tau_{\eta_-}(n)\to\infty$.
For $c>c_*$, Proposition~\ref{prop:interior-spread} gives
$X_{\eta_-}(t)<ct$ for all sufficiently large $t$. Continuity in
time and $u_0(n)=0$ for $n\geq J$ imply
$u(\tau_{\eta_-}(n),n)=\eta_-$ for all sufficiently large $n$.
Consequently
$n\leq X_{\eta_-}(\tau_{\eta_-}(n))<c\tau_{\eta_-}(n)$.
Monotonicity of the first arrival time with respect to the level
therefore gives a lower bound $1/c$ for every
$\eta\in[\eta_-,\eta_+]$.

For $0<w<c_*$, choose $w<w_1<c_*$ and a site $m$ with
$u_0(m)>0$. Comparison with the single-site solution at $m$ and
\eqref{eq:internal-single-site-spread} give
$u(t,n)\geq\eta_+$ for $m\leq n\leq m+w_1t$ at all sufficiently
large times. Since $n\leq m+w_1n/w$ for all sufficiently large
$n$, it follows that $\tau_{\eta_+}(n)\leq n/w$.
Thus
\[
 \frac1c\leq\liminf_{n\to\infty}\inf_{\eta\in[\eta_-,\eta_+]}
       \frac{\tau_\eta(n)}n
 \leq\limsup_{n\to\infty}\sup_{\eta\in[\eta_-,\eta_+]}
       \frac{\tau_\eta(n)}n\leq\frac1w.
\]
Letting $c\downarrow c_*$ and $w\uparrow c_*$ proves
\eqref{eq:cauchy-arrival-speed}. The final assertion follows from
Corollary~\ref{cor:arrival-main}.
\end{proof}

For a positive solution $z$ of the linearised equation,
the logistic residual is
\begin{equation}\label{eq:wrong-sign}
 z_t-\Delta z-a(n)z(1-z)=a(n)z^2>0
 \quad\text{for }t>0,\ n\in\Z.
\end{equation}
Thus $z$ supplies an upper comparison. The lower comparison in
\eqref{eq:small-linear-subsolution} uses
$z_s=\Delta z+(a-\kappa)z$ and $0\leq z\leq\kappa/\max a$;
the extra term $-\kappa z$ controls $a(n)z^2$. Both signs are
used explicitly in Proposition~\ref{prop:interior-spread}.

At the integer position defined in \eqref{eq:level},
\begin{equation}\label{eq:integer-level}
 u(t,X_\eta(t))\geq\eta,\qquad
 u(t,n)<\eta
 \quad\text{for }n>X_\eta(t).
\end{equation}
The next formula quantifies the value at this site for a sampled
travelling profile.

For a function $w:\R\times\Z\to[0,1]$, define
\[
 X_\eta^w(t)=\sup\{n\in\Z:w(t,n)\geq\eta\}
 \quad\text{for }t\in\R,\ \eta\in(0,1),
\]
with $\sup\varnothing=-\infty$.

\begin{lemma}\label{lem:integer-example}
Let $U:\R\to(0,1)$ be continuous and strictly decreasing, with
$U(-\infty)=1$ and $U(+\infty)=0$, and let $c>0$.
For $w(t,n)=U(n-ct)$ and $\eta\in(0,1)$,
\[
 X_\eta^w(t)=\lfloor ct+U^{-1}(\eta)\rfloor
 \quad\text{for }t\in\R.
\]
The set of limit values of $w(t,X_\eta^w(t))$ as $t\to\infty$ is
$[\eta,U(U^{-1}(\eta)-1)]$.
\end{lemma}

\begin{proof}
By strict decrease, $w(t,n)\geq\eta$ is equivalent to
$n\leq ct+U^{-1}(\eta)$, which proves the formula.
Put $z=U^{-1}(\eta)$ and let $\rho(t)\in[0,1)$ be the fractional
part of $ct+z$. Then
$w(t,X_\eta^w(t))=U(z-\rho(t))$.
For every $\rho\in[0,1)$, the times
$t_k=(k+\rho-z)/c$ tend to infinity and give the constant value
$U(z-\rho)$. Choosing $\rho_k\uparrow1$ gives the endpoint
$U(z-1)$. Conversely, every sequence of fractional parts has a
subsequence converging in $[0,1]$, and continuity of $U$ places
the corresponding limit in $[U(z),U(z-1)]$.
\end{proof}

For the Cauchy problem, first arrivals at sites $n\geq J$ give the
exact equality $u(\tau_\eta(n),n)=\eta$. The translated coefficients
and solutions then converge as follows.

\begin{lemma}\label{lem:compactness}
Let $V\in C(\T)$ satisfy $\min V>0$, and let $u$ solve
\eqref{eq:main} with $a(n)=V(n\alpha)$ and
\eqref{eq:data}. Suppose $t_k\to\infty$ and $n_k\in\Z$.
There is a subsequence such that $n_k\alpha\to\theta_\infty$ in
$\T$ and
\begin{equation}\label{eq:translated-limit}
 u(t+t_k,n+n_k)\to v(t,n)
\end{equation}
uniformly on each bounded time interval and each finite set of
sites. The limit is an entire solution of
\begin{equation}\label{eq:hull-limit-equation}
 \partial_t v(t,n)=\Delta v(t,n)
       +V(\theta_\infty+n\alpha)v(t,n)(1-v(t,n))
 \quad\text{for }(t,n)\in\R\times\Z.
\end{equation}
If $u(t_k,n_k)\to\eta\in(0,1)$, then $v(0,0)=\eta$ and
$0<v(t,n)<1$ for every $(t,n)\in\R\times\Z$.
\end{lemma}

\begin{proof}
Compactness of $\T$ gives a subsequence with
$n_k\alpha\to\theta_\infty$. Since $0\leq u\leq1$, the equation
bounds $|\partial_tu|$ uniformly in $n$ and $t\geq0$.
On each bounded time interval and each finite set of sites, the
translated solutions are therefore bounded and equicontinuous.
They are defined on that interval for all sufficiently large $k$
because $t_k\to\infty$. A diagonal Arzel\`a--Ascoli argument gives
\eqref{eq:translated-limit}.

By uniform continuity of $V$,
\[
 \sup_{n\in\Z}
 |V(n_k\alpha+n\alpha)-V(\theta_\infty+n\alpha)|\to0
 \quad\text{as }k\to\infty.
\]
Write the equation in integral form at a fixed site, including
both neighbouring sites when applying local uniform convergence.
Passage to the limit proves \eqref{eq:hull-limit-equation}.
Now assume $u(t_k,n_k)\to\eta\in(0,1)$. Evaluation at $(0,0)$
then gives $v(0,0)=\eta$. For strict positivity under this
assumption, regard the equation for $v$ as the linear
equation $v_t=\Delta v+b(t,n)v$, with bounded
$b(t,n)=V(\theta_\infty+n\alpha)(1-v(t,n))$.
The positive kernel comparison in Lemma~\ref{lem:comparison}
implies that a zero value at one space-time point forces $v$ to
vanish at every earlier time and every site. Uniqueness then
contradicts $v(0,0)=\eta$. Apply the same argument to $1-v$,
whose zeroth-order coefficient is $-V(\theta_\infty+n\alpha)v$,
to obtain $v<1$.
\end{proof}

\begin{corollary}\label{cor:arrival-compactness}
Under the assumptions of Lemma~\ref{lem:compactness}, let
$n_k\to\infty$ and $t_k=\tau_\eta(n_k)$ for a fixed
$\eta\in(0,1)$. Then $t_k\to\infty$, and every subsequence has
a further subsequence for which \eqref{eq:translated-limit} holds,
together with convergence of the first time derivatives,
uniformly on bounded time intervals and finite sets of sites.
The limit solves \eqref{eq:hull-limit-equation} and satisfies
\begin{equation}\label{eq:arrival-limit-normalization}
 \begin{gathered}
 v(0,0)=\eta,\qquad
 0<v(t,n)<1\quad\text{for }(t,n)\in\R\times\Z,\\
 v(s,0)\leq\eta\quad\text{for }s\leq0,\qquad
 \partial_tv(0,0)\geq0.
 \end{gathered}
\end{equation}
\end{corollary}

\begin{proof}
The finite-time tail estimate in Lemma~\ref{lem:level-finite}
gives $t_k\to\infty$. For all sufficiently large $k$, one has
$n_k\geq J$, and continuity at the first arrival gives
$u(t_k,n_k)=\eta$. Its definition also gives
$u(t_k+s,n_k)<\eta$ for $-t_k\leq s<0$.
Apply Lemma~\ref{lem:compactness}. The locally uniform convergence
of the solutions and the uniform convergence of the translated
coefficients make the right-hand sides of their equations converge
uniformly on bounded time intervals and finite sets of sites.
Thus the first time derivatives converge there as well.
Passing to the limit yields $v(0,0)=\eta$ and
$v(s,0)\leq\eta$ for $s\leq0$.
The strict bounds follow from Lemma~\ref{lem:compactness}.
Finally, the left derivative at zero is
$\lim_{h\downarrow0}(v(0,0)-v(-h,0))/h\geq0$, proving the last
inequality in \eqref{eq:arrival-limit-normalization}.
\end{proof}

\appendix

\section{The homogeneous linear equation}\label{app:linear}

We compute the kernel for a constant reaction coefficient, with
diffusion coefficient and lattice spacing both equal to one, as in
\eqref{eq:main}. The calculation identifies its variance, its cubic
correction, and the level-set location for the linear Cauchy problem.

Fix $a_0>0$, and let $\lambda>0$ and $c>0$ satisfy
\[
 a_0=2\lambda\sinh\lambda-2\cosh\lambda+2,
 \qquad c=2\sinh\lambda.
\]
Set $D_0=\cosh\lambda$. Consider the bounded operator
\begin{equation}\label{eq:Q0}
 (Q_0w)(n)=e^{-\lambda}(w(n+1)-w(n))
                   +e^\lambda(w(n-1)-w(n))\quad\text{for }n\in\Z.
\end{equation}
Let $G(t,n)$ be the solution of $G_t=Q_0G$ with initial value
$G(0,n)=\mathbf 1_{\{0\}}(n)$. For a bounded initial sequence $w_0$, this convention gives
$(e^{tQ_0}w_0)(n)=\sum_{m\in\Z}G(t,n-m)w_0(m)$.
The Fourier calculation below places the centre of $G(t,\cdot)$ at
$n=ct$. The operator $Q_0$ acts on functions of the starting site,
with jump rates $e^{-\lambda}$ to the right and $e^\lambda$ to the
left. Its drift is therefore $e^{-\lambda}-e^\lambda=-c$.

\begin{lemma}\label{lem:hom-gaussian}
For $t>0$, $G(t,n)>0$ and $\sum_{n\in\Z}G(t,n)=1$. There is a constant
$C_1$, depending only on $\lambda$, such that for $t\geq1$,
\begin{equation}\label{eq:hom-gaussian-bound}
 \sup_{n\in\Z}G(t,n)\leq C_1t^{-1/2},
\end{equation}
and
\begin{equation}\label{eq:hom-gaussian-error}
 \sup_{n\in\Z}\left|G(t,n)
 -\frac1{\sqrt{4\pi D_0t}}
       \exp\left(-\frac{(n-ct)^2}{4D_0t}\right)\right|
 \leq C_1t^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
The two shift operators commute. Their exponential series show that the
semigroup of $Q_0$ preserves nonnegativity and the sum of an
$\ell^1$ sequence. The term corresponding to $|n|$ successive jumps in
the appropriate direction is strictly positive. This proves the first
assertions.

Use the Fourier convention
$\widehat w(\xi)=\sum_{n\in\Z}w(n)e^{-in\xi}$ for
$\xi\in[-\pi,\pi]$. The symbol of $Q_0$ is
\begin{equation}\label{eq:hom-symbol}
 q(\xi)=e^{-\lambda}(e^{i\xi}-1)+e^\lambda(e^{-i\xi}-1)
       =2D_0(\cos\xi-1)-ic\sin\xi.
\end{equation}
Fourier inversion gives
\begin{equation}\label{eq:hom-fourier}
 G(t,n)=\frac1{2\pi}\int_{-\pi}^{\pi}
 e^{-2D_0t(1-\cos\xi)}
 e^{i(n\xi-ct\sin\xi)}\dd\xi
 \quad\text{for }t>0,\ n\in\Z.
\end{equation}
Since $1-\cos\xi\geq2\xi^2/\pi^2$ for $|\xi|\leq\pi$,
taking absolute values in this integral proves
\eqref{eq:hom-gaussian-bound}.

The Gaussian in \eqref{eq:hom-gaussian-error} is the inverse Fourier
transform on $\R$ of
$\exp(-D_0t\xi^2-ict\xi)$. For sufficiently large $t$, split
the two Fourier integrals at
$|\xi|=t^{-2/5}$. Outside this interval, the preceding quadratic bound
and the corresponding Gaussian bound give a total contribution at most
$C_1\exp(-C_2 t^{1/5})$ for a constant $C_2>0$. This also bounds the Gaussian
integral outside $[-\pi,\pi]$.

On the interval $|\xi|\leq t^{-2/5}$, write
\[
 q(\xi)=-ic\xi-D_0\xi^2+R(\xi),
 \qquad |R(\xi)|\leq C_1|\xi|^3.
\]
For large $t$, $|tR(\xi)|\leq C_1t^{-1/5}\leq1$. Hence
$|e^{tR(\xi)}-1|\leq e|tR(\xi)|$. After factoring out
$e^{i(n-ct)\xi}$, whose modulus is one, the difference between the
integrands is bounded by
$C_1t|\xi|^3e^{-D_0t\xi^2}$. Its integral over $\R$ is at most
$C_1t^{-1}$, as follows by the substitution $y=\sqrt t\,\xi$.
Combining the central and outer estimates proves
\eqref{eq:hom-gaussian-error} for large $t$. Increasing $C_1$ makes
this estimate valid for all $t\geq1$. All estimates are independent
of $n$, which proves the asserted uniformity.
\end{proof}

\noindent\begin{minipage}{\linewidth}
Recall that $\mathcal G(x)=(2\pi)^{-1/2}e^{-x^2/2}$ for $x\in\R$.

\begin{corollary}\label{cor:homogeneous-cubic}
Let $G$ be the homogeneous kernel in \eqref{eq:Q0}, and keep
$c=2\sinh\lambda$, $D_0=\cosh\lambda$. For every $\vartheta>0$ and
$\alpha_0\in(0,1)$, uniformly for $|n-ct|\leq\vartheta t^{\alpha_0}$
as $t\to\infty$,
\begin{equation}\label{eq:homogeneous-cubic-reduction}
 \begin{split}
 G(t,n)&=\left[\frac1{\sqrt{2D_0t}}
     +\frac{c}{24D_0^2t}(z^3-3z)\right]\mathcal G(z)
       +O\big(t^{-3/2}e^{-C_2 z^2}\big),\qquad
 z=\frac{n-ct}{\sqrt{2D_0t}},
 \end{split}
\end{equation}
for some $C_2>0$. The coefficient $c/(24D_0^2)$ agrees with the homogeneous cubic
coefficient computed in \cite[Proposition~4.1]{BFRZ}.
\end{corollary}
\end{minipage}\par

\begin{proof}
The constant-coefficient exponent is
$\mu(E)=\arcosh((E+2-a_0)/2)$. The diagonal resolvent is
$g(E)=((E+2-a_0)^2-4)^{-1/2}$, obtained by solving the two constant
recurrences on the half-lines and matching at the origin.
With $g^{[2]}=-\partial_Eg$, differentiation at
$E=a_0+2\cosh\lambda-2$ gives
\[
 \mu'=\frac1c,\qquad -\mu''=\frac{2D_0}{c^3},\qquad
 \mu'''=\frac{8D_0^2+4}{c^5},\qquad
 g=\frac1c,\quad g^{[2]}=\frac{2D_0}{c^3}.
\]
In Theorem~\ref{thm:ap-green}, take $m=0$, $N=n$. Then
$\mathsf T=n/c$, $\mathsf A=2D_0n/c^3$ and
$\mathsf B=(8D_0^2+4)n/c^5$.
Since $n=ct+O(t^{\alpha_0})$ and $\alpha_0<1$,
$|t-\mathsf T|/n=|n-ct|/(cn)\to0$.
Thus the condition $|t-\mathsf T|\leq C_3N$ from
Theorem~\ref{thm:ap-green} holds for all sufficiently large $t$.

Set $\delta_0=(n-ct)/(ct)$, so that
$\delta_0=\sqrt{2D_0}\,z/(c\sqrt t)$ and $\delta_0\to0$ uniformly.
The Gaussian coordinate in \eqref{eq:ap-green-expansion} is
$x=-z/\sqrt{1+\delta_0}$. Expanding its leading term to first order
in $\delta_0$ gives the correction
$z(z^2-1)\mathcal G(z)/(2ct)$.
The term $g^{[2]}x\mathcal G(x)/\mathsf A$ in
\eqref{eq:ap-green-expansion} contributes $-z\mathcal G(z)/(ct)$,
and the term $g\mathsf B(x^3-3x)\mathcal G(x)/(6\mathsf A^2)$
contributes $-(2D_0^2+1)(z^3-3z)\mathcal G(z)/(6cD_0^2t)$.
Their sum is
\[
 \frac{D_0^2-1}{6cD_0^2t}(z^3-3z)\mathcal G(z)
 =\frac{c}{24D_0^2t}(z^3-3z)\mathcal G(z),
\]
where the last equality uses $c^2=4(D_0^2-1)$.

We estimate the remainder uniformly for
$|n-ct|\leq\vartheta t^{\alpha_0}$. For $|\delta_0|\leq1/2$,
the first two derivatives in $\delta_0$ of
$(1+\delta_0)^{-1/2}\exp[-z^2/(2(1+\delta_0))]$
are bounded by $C_1(1+|z|^4)e^{-z^2/3}$.
Taylor's remainder for the leading term is therefore at most
$C_1t^{-1/2}\delta_0^2(1+|z|^4)e^{-z^2/3}$.
The first derivatives of the two correction terms are likewise bounded
by a polynomial in $z$ times $e^{-z^2/3}$, with prefactor $t^{-1}$.
Their errors are bounded by
$C_1t^{-1}|\delta_0|(1+|z|^5)e^{-z^2/3}$.
Substitute $\delta_0=\sqrt{2D_0}z/(c\sqrt t)$ and absorb the resulting
polynomials into a Gaussian with smaller exponent.
The error in \eqref{eq:ap-green-expansion} also has size
$O(t^{-3/2}e^{-C_2 z^2})$, since $n/t\to c$ and $x^2=z^2/(1+\delta_0)$.
This proves \eqref{eq:homogeneous-cubic-reduction}.
\end{proof}

Now let $z$ solve the linear Cauchy problem
\begin{equation}\label{eq:linear-cauchy}
 \begin{cases}
 \partial_t z(t,n)=\Delta z(t,n)+a_0z(t,n),
       &\text{for }t>0,\ n\in\Z,\\
 z(0,n)=u_0(n),&\text{for }n\in\Z,
 \end{cases}
\end{equation}
with $u_0$ as in \eqref{eq:data}. Define
\begin{equation}\label{eq:weighted-mass}
 M_\lambda=\sum_{m\in\Z}e^{\lambda m}u_0(m)\in(0,\infty).
\end{equation}
The right cutoff leaves finitely many terms with $m\geq0$.
For the remaining terms, $0\leq u_0(m)\leq1$ gives domination by the
summable sequence $e^{\lambda m}$ on the negative half-line.
Thus $M_\lambda$ is finite, and it is positive because $u_0$ is nonzero.

\begin{lemma}\label{lem:hom-linear-asymptotic}
For every fixed $L>0$,
\begin{equation}\label{eq:linear-log-window}
 z(t,n)=\frac{M_\lambda}{\sqrt{4\pi D_0t}}
       e^{-\lambda(n-ct)}(1+o(1))
 \quad\text{as }t\to\infty,
\end{equation}
uniformly over integers satisfying $|n-ct|\leq L\log(t+2)$.
For all $t\geq1$ and $n\in\Z$ one also has
\begin{equation}\label{eq:linear-global}
 z(t,n)\leq C_1M_\lambda t^{-1/2}e^{-\lambda(n-ct)}.
\end{equation}
\end{lemma}

\begin{proof}
Set $w_0(m)=e^{\lambda m}u_0(m)$ for $m\in\Z$. Direct substitution in
\eqref{eq:linear-cauchy}, using
$a_0+2\cosh\lambda-2=c\lambda$, gives the representation
\begin{equation}\label{eq:linear-convolution}
 z(t,n)=e^{-\lambda(n-ct)}
           \sum_{m\in\Z}G(t,n-m)w_0(m)
 \quad\text{for }t\geq0,\ n\in\Z.
\end{equation}
To justify \eqref{eq:linear-convolution}, let $p_\Delta(t,j)$ be the
kernel of $\Delta$. Its absolutely convergent exponential series gives
\[
 G(t,j)=e^{\lambda j+(a_0-c\lambda)t}p_\Delta(t,j)
 \text{ for }t\geq0,\ j\in\Z.
\]
Substitution into the convolution formula for $e^{t(\Delta+a_0)}$
gives \eqref{eq:linear-convolution} first for finitely supported data.
For $K\in\N$, apply that formula to
$u_0\mathbf1_{\{-K,\ldots,K\}}$ and let $K\to\infty$.
The heat-kernel representation of the bounded linear solution and
summability of $w_0$ justify passage to the limit. Thus
\eqref{eq:linear-convolution} holds for the data used here.

By \eqref{eq:linear-convolution} and \eqref{eq:hom-gaussian-bound},
we obtain \eqref{eq:linear-global}. To prove
\eqref{eq:linear-log-window}, fix an integer $m$. By
\eqref{eq:hom-gaussian-error},
\[
 \sqrt t\,G(t,n-m)
 =\frac1{\sqrt{4\pi D_0}}
      e^{-(n-m-ct)^2/(4D_0t)}+O(t^{-1/2}).
\]
For $|n-ct|\leq L\log(t+2)$, the exponential on the right converges
to one uniformly in $n$, for each fixed $m$. The uniform bound
$\sqrt t\,G(t,n-m)\leq C_1$ permits summation against $w_0(m)$.
More explicitly, for $\varepsilon>0$, choose $K\in\N$ with
$\sum_{|m|>K}w_0(m)<\varepsilon$. The convergence is uniform for
$|m|\leq K$, and the contribution of $|m|>K$ is at most
$C_1\varepsilon$. It follows that
\[
 \sqrt t\sum_mG(t,n-m)w_0(m)
 \to\frac{M_\lambda}{\sqrt{4\pi D_0}}
\]
uniformly in the stated logarithmic window. The limit is strictly
positive. Dividing by it and using \eqref{eq:linear-convolution} proves
\eqref{eq:linear-log-window}.
\end{proof}

For the solution of \eqref{eq:linear-cauchy}, set
\begin{equation}\label{eq:linear-level-definition}
 Z_\eta(t)=\sup\{n\in\Z:z(t,n)\geq\eta\}
 \text{ for }t\geq0,\ \eta>0,
\end{equation}
with $\sup\varnothing=-\infty$.

\begin{proposition}\label{prop:linear-level}
For every $\eta>0$,
\begin{equation}\label{eq:linear-level-location}
 Z_\eta(t)=ct-\frac1{2\lambda}\log t+O(1)
 \quad\text{as }t\to\infty.
\end{equation}
For the nonlinear solution of \eqref{eq:main} with $a(n)\equiv a_0$,
this calculation gives the upper bound
\begin{equation}\label{eq:nonlinear-linear-upper}
 X_\eta(t)\leq ct-\frac1{2\lambda}\log t+O(1)
 \quad\text{as }t\to\infty,\ \text{for }\eta\in(0,1).
\end{equation}
\end{proposition}

\begin{proof}
Put $m_{\mathrm{lin}}(t)=ct-(2\lambda)^{-1}\log t$. If
$n\geq m_{\mathrm{lin}}(t)+C_2$, then \eqref{eq:linear-global} gives
$z(t,n)\leq C_1M_\lambda e^{-\lambda C_2}$.
Choose $C_2$ so that $C_1M_\lambda e^{-\lambda C_2}<\eta$. The estimate holds at every site to the right,
which gives $Z_\eta(t)\leq m_{\mathrm{lin}}(t)+C_2$.

For the lower bound, take
$n(t)=\lfloor m_{\mathrm{lin}}(t)-C_2\rfloor$. This integer lies in a
fixed logarithmic window about $ct$. Equation
\eqref{eq:linear-log-window} gives
\[
 z(t,n(t))\geq
 \frac{M_\lambda e^{\lambda C_2}}{2\sqrt{4\pi D_0}}
\]
for all sufficiently large $t$. Increasing $C_2$ makes this quantity
larger than $\eta$. Therefore the level set is nonempty, and
$Z_\eta(t)\geq m_{\mathrm{lin}}(t)-C_2-1$. Together with the upper bound
this proves \eqref{eq:linear-level-location}.

Finally, the nonlinear reaction satisfies $a_0u(1-u)\leq a_0u$ for
$u\in[0,1]$. Comparison gives $u(t,n)\leq z(t,n)$. Both solutions are
bounded on each finite time interval, as required for that comparison.
Thus $X_\eta(t)\leq Z_\eta(t)$ whenever the nonlinear level exists,
and \eqref{eq:nonlinear-linear-upper} follows.
\end{proof}

\subsection{Exponentially decaying initial sequences}

\begin{proposition}\label{prop:slower-exponential-data}
Let $V\equiv a_0>0$, let $\lambda_0$ be determined by
\eqref{eq:hom-parameters}, and let $0<\beta<\lambda_0$.
Define
\begin{equation}\label{eq:slower-exponential-data}
 u_0(n)=
 \begin{cases}e^{-\beta n},&\text{for }n\geq0,\\0,&\text{for }n<0,\end{cases}
 \qquad
 c_\beta=\frac{a_0+2\cosh\beta-2}{\beta}.
\end{equation}
Then $c_\beta>c_*$, and for every $\delta\in(0,1/2)$,
\begin{equation}\label{eq:slower-exponential-speed}
 \lim_{t\to\infty}\sup_{\eta\in I_\delta}
 \left|\frac{X_\eta^+(t)}t-c_\beta\right|=0.
\end{equation}
\end{proposition}

\begin{proof}
The derivative of $\beta\mapsto(a_0+2\cosh\beta-2)/\beta$ has
the sign of $2\beta\sinh\beta-2\cosh\beta+2-a_0$.
By \eqref{eq:hom-parameters}, this quantity is negative on
$(0,\lambda_0)$ and zero at $\lambda_0$. Thus $c_\beta>c_*$.
The function $e^{-\beta(n-c_\beta t)}$ solves the linear equation
and dominates the datum. Spectral comparison therefore gives the
upper bound in \eqref{eq:slower-exponential-speed}.

Choose $\beta_2\in(\beta,\min\{2\beta,\lambda_0\})$, and put
\[
 C_1=c_\beta\beta_2-(a_0+2\cosh\beta_2-2)>0,\qquad
 C_2=\min\{1,C_1/(2a_0)\}.
\]
The strict decrease proved above gives $C_1>0$. Define
\begin{equation}\label{eq:slower-exponential-subsolution}
 w(t,n)=\max\{0,C_2e^{-\beta(n-c_\beta t)}
                     -C_2e^{-\beta_2(n-c_\beta t)}\}
 \text{ for }t\geq0,\ n\in\Z.
\end{equation}
At a point with $\xi=n-c_\beta t>0$, applying
$\partial_t-\Delta-a_0$ to
$C_2(e^{-\beta\xi}-e^{-\beta_2\xi})$ gives
$-C_2C_1e^{-\beta_2\xi}$. Replacing a negative
neighbouring value by zero increases its discrete Laplacian.
Consequently,
\[
 w_t-\Delta w-a_0w(1-w)
 \leq-C_2C_1e^{-\beta_2\xi}+a_0C_2^2e^{-2\beta\xi}
 \leq0
 \text{ for }\xi>0.
\]
The last inequality uses $\beta_2<2\beta$ and $a_0C_2\leq C_1/2$.
Where $\xi<0$, the function $w$ is zero and its discrete Laplacian
is nonnegative. The inequality therefore holds for almost every time
at every site. The function is locally Lipschitz in time, takes values
in $[0,1]$, and satisfies $w(0,n)\leq u_0(n)$.
The integral comparison principle gives $u\geq w$.

For each time $s\geq0$, select
$n_s=\lceil c_\beta s+1\rceil$. Then
$1\leq n_s-c_\beta s<2$, so
\[
 u(s,n_s)\geq C_3,
 \qquad
 C_3=C_2\min_{1\leq\xi\leq2}
              (e^{-\beta\xi}-e^{-\beta_2\xi})>0.
\]
For any fixed $\delta\in(0,1/2)$, Lemma~\ref{lem:local-invasion}
applied to the datum $C_3\mathbf1_{\{0\}}$ gives a time $T_\delta$
at which the value at zero is at least $1-\delta$. Translation invariance and comparison
from time $s$ yield
$u(s+T_\delta,n_s)\geq1-\delta$. Thus
$X_\eta^+(t)\geq c_\beta(t-T_\delta)+1$ for
$t\geq T_\delta$ and $\eta\in I_\delta$.
Together with the exponential upper bound, this proves
\eqref{eq:slower-exponential-speed}.
\end{proof}

\end{document}